\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 162}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Josh Alman, Eleanor M. Song and Lichen Zhang for very helpful discussions.}
\and Song Yue
}

\renewcommand{\d}{\mathrm{d}} 

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 12, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
Let $p_n$ be the $n$th prime and set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$.
Zhang~\cite{zha14} proved $H_1<7\times 10^7$.
Polymath8a~\cite{pol14} proved $H_1\le4680$.
Maynard~\cite{may15} proved $H_1\le600$.
Polymath8b~\cite{polb14} proved $H_1\le246$.
Stadlmann~\cite{sta26} proved $H_1\le240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.
Song and Yue~\cite{sy26_176} proved $H_1\le176$.
Song and Yue~\cite{sy26_168} proved $H_1\le168$.
In this paper, we prove that $H_1\le162$, so there are infinitely many pairs of consecutive primes that differ by at most $162$.
\end{abstract}

\newpage

\section{Introduction}
Let $p_n$ be the $n$th prime. What is the smallest gap between consecutive primes that occurs infinitely often? To study this question, set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$. For a positive integer $H$, we have $H_1\le H$ if and only if $p_{n+1}-p_n\le H$ for infinitely many $n$. All primes greater than $2$ are odd, so the smallest possible value of $H_1$ is $2$. The twin prime conjecture asserts that $H_1=2$.

Hardy and Littlewood~\cite{hl23} made a quantitative prediction for every fixed positive even difference $d$. Let $N_d(x)$ count the pairs of primes $p<q\le x$ with $q-p=d$. They conjectured that, as $x\to\infty$,
\[
 N_d(x)\sim 2C_2\frac{x}{(\log x)^2}\prod_{\substack{\ell\mid d\\ \ell>2}}\frac{\ell-1}{\ell-2},
 \qquad C_2:=\prod_{\ell>2}(1-1/(\ell-1)^2),
\]
where both products run over primes $\ell$. For $d=2$, every pair counted by $N_2(x)$ consists of consecutive primes. Their conjecture therefore predicts $N_2(x)\sim 2C_2x/(\log x)^2$. For $d=6$, the factor at $\ell=3$ gives the prediction $N_6(x)\sim 2N_2(x)$. The primes in a pair counted by $N_6(x)$ need not be consecutive.

A weaker question is whether $H_1$ is finite. The prime number theorem implies that the average gap between consecutive primes in $[x,2x]$ is asymptotic to $\log x$. How small can a gap be in comparison with this average? Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved that
\[
 \liminf_{n\to\infty}\frac{p_{n+1}-p_n}{\log p_n}=0.
\]
Thus for every $\varepsilon>0$ there are infinitely many $n$ for which $p_{n+1}-p_n<\varepsilon\log p_n$. For fixed $\varepsilon$, this upper bound still grows with $n$. Under the Elliott--Halberstam conjecture, the same authors obtained the fixed bound $H_1\le16$.

In 2013, Zhang~\cite{zha14} proved that $H_1<7\times 10^7$. This was the first unconditional proof that some fixed even integer occurs infinitely often as a gap between consecutive primes. Later that year, Polymath8a~\cite{pol14} reduced the upper bound to $4680$ and Maynard~\cite{may15} reduced it to $600$.

Maynard also proved that $\liminf_{n\to\infty}(p_{n+m}-p_n)<\infty$ for each fixed positive integer $m$. Thus there are infinitely many blocks of $m+1$ consecutive primes in which the first and last primes differ by at most a constant depending only on $m$. In 2014, Polymath8b~\cite{polb14} proved that $p_{n+2}-p_n\le398130$ for infinitely many $n$ and improved the bound for pairs of consecutive primes to $H_1\le246$.

The bound of $246$ stood for more than a decade. In 2026, Stadlmann~\cite{sta26} lowered it to $240$, and Song and Yue~\cite{sy26_236} proved $H_1\le236$. Axiom~\cite{axi26}, OpenAI~\cite{oai26}, and Sharifi~\cite{g26} reported upper bounds of $212$, $186$, and $182$, respectively. Song and Yue~\cite{sy26_176} then proved that $p_{n+1}-p_n\le176$ for infinitely many $n$. In a subsequent paper, Song and Yue~\cite{sy26_168} lowered this bound to $168$.

\subsection{Our result}
We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{thm:hereditary_two_primes}]
\label{thm:intro_hereditary_two_primes}
We have $H_1\le162$.
\end{theorem}

This improves the bound of Song and Yue~\cite{sy26_168} from $168$ to $162$ (Table~\ref{tab:prime_gap_bounds}). Thus for some fixed even integer $d$ with $2\le d\le162$, we have $p_{n+1}-p_n=d$ for infinitely many $n$.

\begin{table}[!ht]
\centering
\caption{Upper bounds for $H_1$.}\label{tab:prime_gap_bounds}
\begin{tabular}{|c|l|l|r|}
\hline
\textbf{Year} & \textbf{Authors} & \textbf{Reference} & \textbf{$H_1\leq$}\\
\hline
2013 & Zhang & \cite{zha14} & $7\times 10^7$\\
2013 & Polymath8a & \cite{pol14} & $4680$\\
2013 & Maynard & \cite{may15} & $600$\\
2014 & Polymath8b & \cite{polb14} & $246$\\
2026 & Stadlmann & \cite{sta26} & $240$\\
2026 & Song and Yue & \cite{sy26_236} & $236$\\
2026 & Axiom & \cite{axi26} & $212$\\
2026 & OpenAI & \cite{oai26} & $186$\\
2026 & Sharifi & \cite{g26} & $182$\\
2026 & Song and Yue & \cite{sy26_176} & $176$\\
2026 & Song and Yue & \cite{sy26_168} & $168$\\
\hline
2026 & This paper & Theorem~\ref{thm:intro_hereditary_two_primes} & $162$\\
\hline
\end{tabular}
\end{table}
\section{Preliminaries}

\subsection{Dense divisors and discrepancy}\label{subsec:dense_divisors_and_discrepancy}

\begin{definition}[Discrepancy]\label{def:progression_discrepancy}
Let $\tau$ count divisors and $*$ denote Dirichlet convolution. For $(b,q)=1$, let $\Delta(f;q,b)$ be the sum of $f$ on $b\bmod q$ minus the mean of the sums over all reduced residue classes modulo $q$.
\end{definition}

\begin{definition}[Sequences at scale $N$]\label{def:coefficient_sequences}
Put $\ell:=\log x$. A coefficient at scale $N\ge1$ has support in $[cN,CN]$ and size $O(\tau(m)^C\ell^C)$ for fixed $0<c<C$. A smooth factor is $\psi(m/N)$ with $\psi$ supported in $[c,C]$ and $\|\psi^{(r)}\|_\infty\ll_r\ell^{C_r}$ for $r\ge0$. All bounds are uniform.
\end{definition}

\begin{definition}[Siegel--Walfisz property {\cite[Definition~2.5(ii)]{pol14}}]\label{def:siegel_walfisz_property}
With $\Delta$ as in Definition~\ref{def:progression_discrepancy}, a coefficient $\beta$ at scale $N$ has property $S$ if for some fixed $C$ and every $A>0$,
$|\Delta(\beta\mathbf1_{(\cdot,s)=1};q,b)|\ll_A\tau(qs)^C N\ell^{-A}$ uniformly for $q,s\ge1$ and $(b,q)=1$.
\end{definition}

\begin{definition}[Dense divisors]\label{def:divisor_discrepancy_dense_divisors}
For $Y\ge1$ put $D_0(Y):=\mathbb Z_{>0}$. For $j\ge1$, put $q\in D_j(Y)$ if for all integers $a,b\ge0$ with $a+b=j-1$ and $1\le U\le Yq$ there are $l\in D_a(Y)$ and $r\in D_b(Y)$ with $q=lr$ and $U/Y\le r\le U$.
\end{definition}

\begin{definition}[Moduli]\label{def:divisor_discrepancy_moduli}
Take $j\in\{0,1,2,3\}$ and fixed $0<\epsilon<1/2$. For $j>0$ fix $0<\omega<1/12$ and $0<\delta<1/4+\omega$. For $j=0$ put $\omega:=0$ and $\delta:=1$. Use $\mathcal D_j:=\{q\le x^{1/2+2\omega-\epsilon}:\mu^2(q)=1,\ q\in D_j(x^\delta)\}$.
\end{definition}

\begin{definition}[Residue classes]\label{def:distribution_residue_classes}
For $j>0$, let $A(q)$ consist of the classes obtained from at most $C$ unit choices per prime, with $C$ fixed. For $j=0$, take all units modulo $q$.
\end{definition}

\begin{definition}[Distribution]\label{def:divisor_discrepancy_distribution}
For $A(q)$ as in Definition~\ref{def:distribution_residue_classes}, let $f\in\mathcal E_j$ if for all fixed $K,A>0$, uniformly in the choices,
$\sum_{q\in\mathcal D_j}\tau(q)^K\max_{b\in A(q)}|\Delta(f;q,b)|\ll_{K,A,C} x(\log x)^{-A}$.
Empty maxima are zero. For $\mathcal E_j^*$ take $K=0$ and, only if $j>0$, one choice per prime.
\end{definition}

\begin{definition}[Common ranges]\label{def:divisor_discrepancy_common_ranges}
Use $j=0$ without further restrictions. At $j=1,2,3$ impose respectively $108\omega+30\delta<1$, $280\omega+80\delta<3$, $240\omega+80\delta<3$.
\end{definition}

\subsection{Distribution of convolutions}\label{subsec:distribution_of_convolutions}

\begin{definition}[Bilinear ranges]\label{def:divisor_discrepancy_bilinear_ranges}
For $0<\sigma<1/2$ use $68\omega+14\delta<1$ at $j=1,2$, with $54\omega+15\delta+5\sigma<1$ at $j=1$ and $56\omega+16\delta+4\sigma<1$ at $j=2$. At $j=3$ use $72\omega+24\delta<1$, $48\omega+16\delta+4\sigma<1$ and $64\omega+20\delta+2\sigma<1$.
\end{definition}

\begin{definition}[Two factors]\label{def:divisor_discrepancy_two_factors}
Take coefficients $\alpha,\beta$ at $M,N$ as in Definition~\ref{def:coefficient_sequences}, with $MN\asymp x$ and $\beta$ satisfying $S$ of Definition~\ref{def:siegel_walfisz_property}. At $j=0$ take $M,N\ge x^\kappa$ for fixed $\kappa>0$. Otherwise take $x^{1/2-\sigma}\le N\le x^{1/2}$ in Definition~\ref{def:divisor_discrepancy_bilinear_ranges}.
\end{definition}

\begin{definition}[Three smooth factors]\label{def:divisor_discrepancy_three_smooth_factors}
For $j>0$ take a coefficient $\alpha$ at $M$ and smooth $\psi_i$ at $N_i$ for $1\le i\le3$, with $MN_1N_2N_3\asymp x$. Require $1/18+28\omega/9+2\delta/9<1/10$, $x^{.2}\le N_i\le x^{.4}$ and $N_iN_k\ge x^{.6}$ for $i\ne k$.
\end{definition}

\begin{definition}[Bilinear data away from the midpoint]\label{def:divisor_discrepancy_bilinear_data_away_from_midpoint}
For $j>0$ take coefficients $\alpha,\beta$ at $M,N$ with $MN\asymp x$, $N:=x^\gamma$ and $0<\gamma<1/2$. Require $S$ for $\beta$. Use parameters a fixed positive distance inside the stated strict inequalities.
\end{definition}

\begin{definition}[Shorter scales]\label{def:divisor_discrepancy_shorter_scales}
In Definition~\ref{def:divisor_discrepancy_bilinear_data_away_from_midpoint} take $j=1,2$ and $1/2-\sigma\le\gamma\le1/2-2\omega-c$ for fixed $c>0$, $0<\sigma<1/2$. Require $54\omega+15\delta+5\sigma<1$ at $j=1$ or $56\omega+16\delta+4\sigma<1$ at $j=2$.
\end{definition}

\begin{definition}[Incidence range]\label{def:divisor_discrepancy_incidence_range}
In Definition~\ref{def:divisor_discrepancy_bilinear_data_away_from_midpoint} take $j=3$ and $D>\delta$. Require $12\omega+6D<\gamma$, $16\omega+7D<\gamma$, $.3+8\omega+3.2D<\gamma$ and $\gamma+2\omega+D<1/2$.
\end{definition}

\begin{lemma}[Shorter factor {\cite[Theorem 5.1(i),(ii)]{pol14}}]\label{lem:divisor_discrepancy_shorter_factor}
In Definition~\ref{def:divisor_discrepancy_shorter_scales}, $\alpha*\beta\in\mathcal E_j^*$.
\end{lemma}

\begin{lemma}[Incidence {\cite[incidence companion, Theorem~2.1 and Corollary~9.3]{g26}}]\label{lem:divisor_discrepancy_incidence}
In Definition~\ref{def:divisor_discrepancy_incidence_range}, $\alpha*\beta\in\mathcal E_3^*$ uniformly on compact subranges.
\end{lemma}

\begin{lemma}[Bilinear estimate {\cite[Propositions 2.15, 2.16 and 2.18]{oai26}}]\label{lem:divisor_discrepancy_bilinear_estimate}
In Definition~\ref{def:divisor_discrepancy_two_factors}, $\alpha*\beta\in\mathcal E_j^*$.
\end{lemma}

\begin{lemma}[Trilinear estimate {\cite[Proposition 2.17]{oai26}}]\label{lem:divisor_discrepancy_trilinear_estimate}
In Definition~\ref{def:divisor_discrepancy_three_smooth_factors}, $\alpha*\psi_1*\psi_2*\psi_3\in\mathcal E_1^*$ at the same parameters.
\end{lemma}

\begin{lemma}[Divisor weights {\cite[Propositions 2.11 and 2.14]{oai26}}]\label{lem:divisor_weight_discrepancy}
For a coefficient at scale $x$, membership in $\mathcal E_j^*$ implies membership in $\mathcal E_j$.
\end{lemma}

\begin{lemma}[Prime intervals {\cite[Proposition 2.10]{oai26}}]\label{lem:divisor_discrepancy_prime_intervals}
Prime indicators on subintervals of $[N,2N]$ have $S$ at $N\ge x^\kappa$ for fixed $\kappa>0$.
\end{lemma}

\begin{lemma}[Smooth cutoffs {\cite[Lemma 3.4(iii), proof]{pol14}}]\label{lem:divisor_discrepancy_smooth_cutoffs}
For fixed $\kappa>0$ and $x^\kappa\le N\le4x$, smooth factors, also multiplied by $\mu\mathbf1_{m\le (2x)^{1/20}}$, have $S$.
\end{lemma}

\begin{definition}[Partitions of one]\label{def:divisor_discrepancy_partitions_of_one}
For a finite list of nonnegative numbers summing to one and $1/10<s<1/2$, consider a term $\ge1/2+s$, a subsum in $(1/2-s,1/2]$, or three distinct indices with terms in $[2s,1/2-s]$ and pair sums at least $1/2+s$.
\end{definition}

\begin{lemma}[Partition {\cite[Lemma 3.1]{pol14}}]\label{lem:divisor_discrepancy_partition}
At least one alternative in Definition~\ref{def:divisor_discrepancy_partitions_of_one} occurs.
\end{lemma}

\begin{lemma}[One smooth factor {\cite[Lemma 2.20]{oai26}}]\label{lem:single_smooth_factor_estimate}
For a coefficient $\alpha$ at $M$ and smooth $\psi$ at $N$, $MN\asymp x$, $x^{1/2-s}\le N\le x^{1/2}$ and $0<4s<1-28\omega-8\delta$, we have $\alpha*\psi\in\mathcal E_1^*$.
\end{lemma}

\begin{definition}[Three factor range]\label{def:three_factor_support_range}
Use $0<\sigma<1/6$, $15\sigma>1/2+56\omega+4\delta$ and $108\omega+2\delta>1$. Take $\alpha$ at $M$ and smooth $\psi_i$ at $N_i$ with $MN_1N_2N_3\asymp x$, $x^{2\sigma}\ll N_i\ll x^{1/2-\sigma}$ and $N_iN_k\gg x^{1/2+\sigma}$ for $i\ne k$.
\end{definition}

\begin{lemma}[Three smooth factors {\cite[incidence companion, Prop.~10.1, (10.5)--(10.6)]{g26}}]\label{lem:factor_support_three_smooth_factors}
In Definition~\ref{def:three_factor_support_range}, $\alpha*\psi_1*\psi_2*\psi_3\in\mathcal E_1^*$.
\end{lemma}

\begin{lemma}[Weil bound {\cite[Eq.~(4.3)]{pol14}}]\label{lem:weil_kloosterman_bound}
For prime $p$ and $p\nmid b$, $|\sum_{u\in\mathbb F_p^\times} e_p(au+b/u)|\ll\sqrt p$, with $e_q(t):=\exp(2\pi it/q)$.
\end{lemma}

\subsection{Primes and divisor weights in progressions}\label{subsec:primes_and_divisor_weights_in_progressions}

\begin{lemma}[Bombieri--Vinogradov {\cite[Theorem~2.3]{polb14}}]\label{lem:bombieri_vinogradov_theorem}
For fixed $0<\theta<1/2$ and $A>0$, the sum over $q\le x^\theta$ of $\max_{(b,q)=1}|\Delta(\Lambda\mathbf1_{[x,2x)};q,b)|$ is $\ll_A x\ell^{-A}$.
\end{lemma}

\begin{definition}[Two ranges for the von Mangoldt function]\label{def:von_mangoldt_distribution_ranges}
In Definition~\ref{def:divisor_discrepancy_moduli} take $j\in\{1,2\}$ and $\sigma:=.10001$. Require $2\omega<\sigma$, $68\omega+14\delta<1$ and $1/18+28\omega/9+2\delta/9<\sigma$. At order one require $54\omega+15\delta+5\sigma<1$ and at order two require $56\omega+16\delta+4\sigma<1$.
\end{definition}

\begin{lemma}[Dense moduli {\cite[Claim~2.3, Lemma~2.7 and Theorem~2.8(i),(ii),(iv),(v)]{pol14}}]\label{lem:von_mangoldt_distribution_for_dense_moduli}
Under Definition~\ref{def:von_mangoldt_distribution_ranges}, $\Lambda\mathbf1_{[x,2x)}\in\mathcal E_j^*$.
\end{lemma}

\begin{lemma}[Prime distribution {\cite[Corollary~2.19]{oai26}}]\label{lem:prime_distribution_in_progressions}
In Definition~\ref{def:divisor_discrepancy_common_ranges}, for $1\le j\le3$ the prime indicator and $\Lambda$ on subintervals of $[x,2x)$ satisfy the $\mathcal E_j^*$ estimate.
\end{lemma}

\begin{lemma}[Divisor moments {\cite[Lemma~1.3]{pol14}, \cite[Lemma~3.11]{sy26_176}}]\label{lem:divisor_moment_bounds}
For fixed $D,c>0$ and $q\le x^{1-c}$, $\sum_{n\le 2x,\ n\equiv b\bmod q}\tau(n)^D\ll (x/q)\tau(q)^C\ell^C$ for some $C=C(D,c)$.
\end{lemma}

\begin{lemma}[Classical bilinear range {\cite[Theorem~2.9]{pol14}}]\label{lem:classical_bilinear_range}
For $\alpha,\beta$ as in Definition~\ref{def:divisor_discrepancy_two_factors} at $j=0$, one has $\alpha*\beta\in\mathcal E_0^*$ for each fixed $0<\epsilon<1/2$.
\end{lemma}

\begin{lemma}[Dirichlet $L$-functions {\cite[Corollary~1.2, \S3.2]{oai26_erh}}]\label{lem:dirichlet_nonvanishing}
For every Dirichlet character $\chi$ modulo $Q\ge1$, $L(w,\chi)$ has no zeros in $\Re w>1/2$. For principal $\chi$ it has a simple pole at $w=1$.
\end{lemma}

\subsection{Ordered five-prime terms}\label{subsec:ordered_five_prime_terms}

\begin{definition}[Parameters for the decomposition]\label{def:harman_decomposition_parameters}
Define $\lambda:=1-2a$, $L:=1-a$ and $b:=8a-3$. Take $.4<a<5/12$, $.1<\lambda<1-I-a<I<a<c<.5$, $2I+3a<2$, $3I+7a<4$ and $2I+a>1$. For a prime $p_j$ write $\alpha_j:=\log_x p_j$.
\end{definition}

\begin{definition}[First ordered count]\label{def:first_ordered_five_prime_count}
For $x\le n<2x$ let $E_1(n)$ count $n=p_1p_2p_3p_4p_5$ with $\lambda<\alpha_4<\alpha_3<\alpha_2<\alpha_1<a$, $p_5>p_4$, $\alpha_1+\alpha_2<a$ and $\alpha_2+\alpha_3+\alpha_4>L$.
\end{definition}

\begin{definition}[Second ordered count {\cite[incidence companion, Section~11]{g26}}]\label{def:second_ordered_five_prime_count}
Let $E_2(n)$ count $n=p_2p_3p_4p_5p_6$ in the same interval with $\lambda<\alpha_j<b$ for $2\le j\le6$, $p_2,p_4>p_3$, $p_6>p_5$, $\alpha_2+\alpha_4<a$ and $\alpha_3+\alpha_4+\alpha_5>L$.
\end{definition}

\begin{definition}[Bilinear input {\cite[incidence companion, Section~10]{g26}}]\label{def:harman_bilinear_input}
On a common family of squarefree moduli with coherent primitive classes use the discrepancy bound of Definition~\ref{def:divisor_discrepancy_distribution} with $K=0$. Require it for products of two coefficients with property $S$, of scale product $\asymp x$ and shorter exponent in $[a,1/2]$.
\end{definition}

\begin{definition}[Smooth inputs]\label{def:harman_smooth_inputs}
Require the same estimate with one smooth factor of length at least $x^I$ and complementary coefficient satisfying $S$, or with three smooth factors of lengths $x^{1-2c}\ll N_i\ll x^c$, $N_iN_j\gg x^{1-c}$ for $i\ne j$, and a residual coefficient. Use total scale $\asymp x$ throughout.
\end{definition}

\begin{definition}[Uniformity in the decomposition]\label{def:harman_decomposition_uniformity}
Require Definitions~\ref{def:harman_bilinear_input} and~\ref{def:harman_smooth_inputs} uniformly on smooth subdivisions with fixed slack in the length ranges. Use the initial convolutions of \cite[application, Sections~3.4 and~4]{g26} and choose the first eligible pair in lexicographic order as in \cite[application, Section~4.2]{g26}.
\end{definition}

\begin{lemma}[Harman decomposition {\cite[incidence companion, Proposition~10.1 and Theorem~11.1]{g26}}]\label{lem:harman_decomposition}
Under Definitions~\ref{def:harman_decomposition_parameters}--\ref{def:harman_decomposition_uniformity} the bound holds for $\mathbf1_{\mathbb P}-E_1-E_2$ on $[x,2x)$.
\end{lemma}

\subsection{Incidence operators}\label{subsec:incidence_operators}

\begin{definition}[Dispersion {\cite[Sections~5.2--5.3]{pol14}}]\label{def:incidence_dispersion}
For a squarefree modulus $rq$ and a prescribed primitive class modulo $r$, use the average over primitive classes modulo $q$ with the class modulo $r$ fixed. In the dispersion sum the two short arguments then agree modulo $r$.
\end{definition}

\begin{definition}[Incidence rows]\label{def:incidence_rows}
For squarefree $q$, $(a,q)=1$ and input $F$ on $\mathbb Z/q\mathbb Z$ define
\[
 \mathcal I F(E,j):=\sum_{z\bmod q}F(z)e_q(a/(Ej+E^2z)),
\]
with zero summand at nonunit denominators and zero row if $(E,q)>1$.
\end{definition}

\begin{definition}[Window on the rows]\label{def:incidence_row_window}
Use a fixed smooth nonnegative weight $W$ on a bounded box, translated and scaled to lengths $D_1,D_2\ge1$ in the two row variables. Allow the shear $j-\tau E$ and an affine parametrization of $E$ with step a unit modulo $q$. Write $D:=\max(D_1,D_2)$.
\end{definition}

\begin{lemma}[Incidence window {\cite[incidence companion, Lemma~4.1]{g26}}]\label{lem:incidence_window_bound}
For $\epsilon>0$ and the rows and weights of Definitions~\ref{def:incidence_rows} and~\ref{def:incidence_row_window},
\[
 \sum_{E,j}W(E,j)|\mathcal I F(E,j)|^2\ll_\epsilon q^\epsilon(D_1D_2+q^{1/2}D+q^{3/2})\|F\|_2^2.
\]
\end{lemma}

\begin{definition}[Fraction inputs]\label{def:incidence_fraction_inputs}
Let $U,V\ge1$, take $O(V)$ distinct unit denominators $|u|\asymp U$ modulo $q$, and fix a shift $B$. For each $u$ distribute coefficients of size at most $|c_u|$ over an interval of $O(V)$ integers $k$. Define $F(z)$ as their sum over $(k+B)/u\equiv z\bmod q$.
\end{definition}

\begin{lemma}[Fractions {\cite[incidence companion, Lemma~5.1]{g26}}]\label{lem:incidence_fraction_bound}
In Definition~\ref{def:incidence_fraction_inputs}, $\|F\|_2^2\ll_\epsilon (qUV)^\epsilon(1+UV/q)V\sum_u|c_u|^2$ for each $\epsilon>0$.
\end{lemma}

\subsection{Complete sums and three smooth factors}\label{subsec:complete_sums_and_three_smooth_factors}

\begin{definition}[Kloosterman sums {\cite[Lemma~8.14]{sy26_176}}]\label{def:kloosterman_sums}
For $r=2,3$ and $z\in\mathbb F_p^\times$ define
\[
 \mathrm{Kl}_{r,p}(z):=p^{-(r-1)/2}\sum_{u_1\cdots u_r=z}e_p(u_1+\cdots+u_r),\qquad u_i\in\mathbb F_p^\times.
\]
\end{definition}

\begin{lemma}[Deligne's bound {\cite[Proposition~3.1]{bfkmms23}}]\label{lem:rank_three_kloosterman_bound}
For every prime $p$ and $z\in\mathbb F_p^\times$, the sum in Definition~\ref{def:kloosterman_sums} satisfies $|\mathrm{Kl}_{3,p}(z)|\le3$.
\end{lemma}

\begin{definition}[Six traces]\label{def:six_kloosterman_traces}
For six units $m_i$ modulo $p$ use either $F(z,m):=\mathrm{Kl}_{2,p}(z/m)$ or $F(z,m):=\mathrm{Kl}_{3,p}(-zm)$ throughout. Define
\[
 K:=\sum_{z\in\mathbb F_p^\times}\prod_{i=1}^3 F(z,m_i)\overline{F(z,m_{i+3})}.
\]
\end{definition}

\begin{lemma}[Complete correlations {\cite[Lemmas~3.30, 3.31, 8.28 and~A.11]{sy26_176}}]\label{lem:complete_trace_correlations}
The traces in Definition~\ref{def:six_kloosterman_traces} are bounded. If some label occurs only once up to sign then $K\ll\sqrt p$.
\end{lemma}

\begin{definition}[Fourier scales {\cite[Kloosterman companion, Sections~11--12 and~14]{g26}}]\label{def:fourier_scales}
Take three smooth factors and a residual coefficient of length $M=x^w$ with total scale $\asymp x$. On squarefree moduli of size $Q=x^\theta$ use coherent units. Require the smooth lengths and their complementary Fourier lengths to be positive powers of $x$.
\end{definition}

\begin{definition}[Extraction {\cite[Lemma~3.32]{sy26_176}}]\label{def:fourier_divisor_extraction}
Choose one divisor of size $x^s$ with $s_0-\delta\le s\le s_0$ before removing the Fourier radical $b$ of the removed prime-power product $P$. With reduced size $V$ and common divisor $g$ define $U':=Q/(bVg)$, $W_1:=Vg$ and $K_1:=xPU'/(bQ^2M)$.
\end{definition}

\begin{definition}[Exponents at the frequency scale]\label{def:frequency_scale_exponents}
At $b=P=g=1$ define $u:=\theta-s$, $l:=u-s$ and $k:=1-\theta-s-w$. Require $k>0$. The following lists give the density powers at frequency scale $C=K_1$ in the three-factor estimate. Write $z:=\max(0,2w-s)$.
\end{definition}

\begin{definition}[Fourth moment powers]\label{def:distribution_ranges_fourth_moment_powers}
Let $\mathcal D_4$ contain $2w-k-2l,2w-s-2l,2w-k-l$ and $j+s/2-k,j+(k+u-s)/2$ for $j\in\{w,2w-u/2\}$.
\end{definition}

\begin{definition}[Sixth moment powers]\label{def:distribution_ranges_sixth_moment_powers}
Let $\mathcal D_6$ contain $2w-k-2l,2w-s-2l,w-k-l,2w-k-l+(k-u)/2$ and $j+(s-2k)/3,j+(k+u-s)/3$ for $j\in\{w,2w-u/3+(\delta-6w/7)/3\}$.
\end{definition}

\begin{definition}[Moving terms]\label{def:moving_term_exponents}
For $i=4,6$ define $B_i:=\max_{d\in\mathcal D_i}(\theta-1/2-s/4+(2w+z+d)/12)$. Use powers relative to $x$, allowing arbitrarily small losses in the smooth Fourier truncations.
\end{definition}

\begin{lemma}[Central terms {\cite[Lemma~8.29, Eq.~(128)]{sy26_176}}]\label{lem:central_fourier_terms}
For Definitions~\ref{def:fourier_scales}--\ref{def:frequency_scale_exponents}, the two central powers are bounded by $(w+3\theta+s_0)/2-1$ and $w+3\theta/2-1$.
\end{lemma}

\begin{lemma}[Fourth moment {\cite[Lemma~8.30, after Eq.~(130)]{sy26_176}}]\label{lem:fourth_moment_bound}
For $b=P=g=1$, the first extraction alone gives moving power $\le B_4$ on primes dividing only one modulus.
\end{lemma}

\begin{definition}[Selected divisors]\label{def:selected_frequency_divisors}
For each reduced modulus on the two sides, with respective frequency divisors $f,f'$, select one divisor $D'$ before enlarging the moment. Require $(D')^{-1}+(D'/M)^6\ll bgf x^\delta M^{-6/7}$ on the first side and the same with $f'$ on the second.
\end{definition}

\begin{lemma}[Sixth moment {\cite[Lemmas~8.25--8.30]{sy26_176}}]\label{lem:sixth_moment_bound}
Under Definition~\ref{def:selected_frequency_divisors} the sixth moment gives moving power at most $B_6$ of Definition~\ref{def:moving_term_exponents} at $b=P=g=1$.
\end{lemma}

\begin{lemma}[Frequency divisors {\cite[Lemma~8.30]{sy26_176}}]\label{lem:frequency_divisor_bound}
Before the last square root the frequency gcd $e$ contributes $e^{-1/6}e_s^{-5/6}$, where $e_s$ is its part on the extracted factor and $e/e_s\mid g$.
\end{lemma}

\newcommand{\DLT}[1]{Lemma~\ref{lem:#1}}
\newcommand{\DHLdef}[1]{Definition~\ref{#1}}

\section{Quadratic comparisons for the prime score}\label{sec:quadratic_prime_score_comparisons}

\subsection{A two-prime correction}\label{subsec:two_prime_correction}

\begin{theorem}[Five squared norm bounds]\label{thm:paired_tests_squared_norm_bounds}
At the levels of \DHLdef{def:paired_test_levels}, paired divisor tests of prime value one satisfy the squared norm bounds of \DHLdef{def:paired_tests_norm_bounds}.
\end{theorem}
\begin{proof}
Use the ordered measure of \DHLdef{def:paired_tests_ordered_measure} and the test of \DHLdef{def:paired_divisor_test}. At the successive knots of \DHLdef{def:paired_tests_divisor_coefficients}, choose the following values of $1000f$. The first column gives $N$.
\[
\begin{array}{r|rrrrrrrrrrrr}
19&968&971&845&848&842&790&658&610&508&417&333&265\\
36&961&968&832&828&837&784&680&606&506&415&332&254\\
54&953&965&818&806&830&775&701&600&504&412&331&246\\
64&931&966&807&787&823&771&709&602&502&410&333&213\\
75&868&963&801&770&814&776&660&617&503&417&315&123
\end{array}
\]
For $1000\beta$ use the following entries. The first six entries after $N$ correspond to $(0,0),\ldots,(0,5)$ and the next five to $(1,1),\ldots,(1,5)$ in \DHLdef{def:paired_tests_pair_coefficients}.
\[
\begin{array}{r|rrrrrr|rrrrr}
19&1494&1358&1296&1161&1069&1016&1188&1129&1016&1007&0\\
36&1491&1345&1283&1149&1047&972&1165&1106&977&945&0\\
54&1490&1334&1271&1140&1041&969&1141&1084&958&972&0\\
64&1476&1320&1253&1124&1018&922&1124&1064&922&912&0\\
75&1422&1291&1219&1088&966&833&1109&1037&862&833&0
\end{array}
\]
For $p=2,\ldots,7$ use the mesh denominators $4000,4000,1600,800,400,400$, respectively. Apply Lemma~\ref{lem:ordered_simplices_cell_contribution} with these data. For each $1\le l<p$ start with remaining sum $R=M-l$ and lower endpoint $a_0=Mb$. In position $i$ take each integer from $a_{i-1}$ through $\lfloor R/(p-i+1)\rfloor$, subtract it from $R$ and continue, taking the entire remainder at the last position. This visits each ordered cell once.

Round each contribution up at 24 decimal places. Sum over the cells and $l$ and round up at six places. The resulting integers in millionths are
\[
\begin{array}{r|rrrrrr|r}
N\backslash p&2&3&4&5&6&7&\mathrm{Sum}\\ \hline
19&165419&93685&3077&242&0&0&262423\\
36&175553&95057&3851&328&0&0&274789\\
54&184660&96821&4959&439&0&0&286879\\
64&196895&98270&6059&576&1&1&301802\\
75&219888&100066&9319&760&1&1&330035
\end{array}
\]
Since $8b>1$, there are no higher orders. Adding one for the prime atom gives the assertion.
\end{proof}

\begin{definition}[Five levels]\label{def:paired_test_levels}
For $N=19,36,54,64,75$ in order, define $1000b_N$ by $155$, $150$, $145$, $140$, $135$ and $2000u_N$ by $846$, $851$, $856$, $861$, $867$. Write $b:=b_N$ and $u:=u_N$.
\end{definition}

\begin{definition}[Norm bounds]\label{def:paired_tests_norm_bounds}
In the same order define $10^6\nu_N$ by $1262423$, $1274789$, $1286879$, $1301802$ and $1330035$.
\end{definition}

\begin{definition}[Ordered measure]\label{def:paired_tests_ordered_measure}
Give the prime atom mass one. For $2\le p\le7$ use $0<\alpha_1<\cdots<\alpha_p$ with $\sum_j\alpha_j=1$ and density $1/\prod_j\alpha_j$ in the first $p-1$ coordinates. Denote the resulting measure by $\mu$ and define $\alpha_A:=\sum_{j\in A}\alpha_j$.
\end{definition}

\begin{definition}[Divisor coefficients]\label{def:paired_tests_divisor_coefficients}
Define $f$ by linear interpolation at the knots $b$, $.18$, $.20$, $.22$, $.24$, $.26$, $2b$, $.325$, $.36$, $.39$, $.41$ and $\lfloor1000u\rfloor/1000$. Extend it by zero outside their span.
\end{definition}

\begin{definition}[Pair coefficients]\label{def:paired_tests_pair_coefficients}
Index the first six successive knot intervals by $I_0,\ldots,I_5$, closed on the left and open on the right. Define $\beta$ to be constant on $I_r\times I_s$ for $0\le r\le1$ and $r\le s\le5$, and zero elsewhere.
\end{definition}

\begin{definition}[Retained region]\label{def:paired_tests_retained_region}
Retain a composite point when $\alpha_1>b$ and no nonempty proper subset has sum in $[u,1-u]$. Write $\mathcal A_p$ for all nonempty proper subsets of $\{1,\ldots,p\}$.
\end{definition}

\begin{definition}[Paired divisor test]\label{def:paired_divisor_test}
Define $\chi_N$ to be one at the prime atom and zero on discarded points. At a retained point define $\chi_N:=1-\sum_{A\in\mathcal A_p} f(\alpha_A)+\sum_{j<k}\beta(\alpha_j,\alpha_k)$.
\end{definition}

\subsection{Bounds on the ordered simplexes}\label{subsec:ordered_simplices}

\begin{definition}[Mesh cells]\label{def:ordered_simplices_mesh_cells}
Write $M\alpha_j=a_j+\xi_j$ with $a_j$ integral and $0<\xi_j<1$, omitting null boundaries. Define $l:=M-\sum_j a_j$, $a_A:=\sum_{j\in A}a_j$ and $d_a:=\prod_v(\#\{j:a_j=v\})!$, over distinct values $v$.
\end{definition}

\begin{definition}[Slice coefficient]\label{def:ordered_simplices_slice_coefficient}
For $1\le l<p$ define $V_{p,l}:=\sum_{j=0}^{l-1}(-1)^j\binom{p}{j}(l-j)^{p-1}/(p-1)!$.
\end{definition}

\begin{lemma}[Slice volume]\label{lem:ordered_simplices_slice_volume}
For nondecreasing $a$ and $1\le l<p$, the ordered slice has volume $M^{1-p}V_{p,l}/d_a$ in the first $p-1$ coordinates.
\end{lemma}
\begin{proof}
Before ordering the $\xi_j$, the cube volume below a sum $t$ is $\sum_{j=0}^p(-1)^j\binom{p}{j}(t-j)_+^p/p!$ by inclusion-exclusion. Its derivative at $l$ is $V_{p,l}$, the slice volume in the first $p-1$ variables since the last coordinate has coefficient one. Permutations preserve that volume. Only equal $a_j$ require ordering inside the cell, giving the divisor $d_a$. Scaling gives $M^{1-p}$.
\end{proof}

\begin{definition}[Subset intervals]\label{def:ordered_simplices_subset_intervals}
For $A\in\mathcal A_p$ with $r:=|A|$, define $J_A$ to be the open interval with endpoints $(a_A+\max(0,l+r-p))/M$ and $(a_A+\min(l,r))/M$.
\end{definition}

\begin{lemma}[Cell contribution]\label{lem:ordered_simplices_cell_contribution}
Use the meshes in Theorem~\ref{thm:paired_tests_squared_norm_bounds}. For $a_1\ge Mb$ the cell contributes at most $MV_{p,l}C^2/(d_a\prod_{j=1}^p(a_j+{\bf1}_{j>p-l}))$, with $C$ as below.
\end{lemma}
\begin{proof}
Since $\sum_{j\in A}\xi_j$ and $\sum_{j\notin A}\xi_j$ lie in $(0,r)$ and $(0,p-r)$ respectively and sum to $l$, we have $\alpha_A\in J_A$. If any $J_A\subseteq [u,1-u]$, take $C:=0$. Otherwise take the two inward endpoint limits of $f$ on $J_A$, its values at all intervening knots and zero when $J_A$ extends outside the support. Round their minimum down and maximum up at nine decimal places, obtaining $L_A$ and $U_A$.

Every endpoint of the six pair intervals is an integral multiple of $1/M$. Hence the pair sum $B_a:=\sum_{j<k}\beta(a_j/M,a_k/M)$ is constant on the ordered cell. Define
\[
 C:=\max(|1+B_a-\sum_A U_A|,|1+B_a-\sum_A L_A|).
\]
This bounds $|\chi_N|$ even on cells meeting the boundary of the retained region. The concave function $\sum_j\log(a_j+\xi_j)$ attains its minimum on the closed unordered slice at a vertex. At a vertex at most one coordinate can be fractional, and integrality of $l$ excludes even one. Of the vertices with $l$ ones the smallest product is obtained by placing them on the last $l$ coordinates, since $(a+1)/a$ decreases. Multiply the resulting density bound by the volume in Lemma~\ref{lem:ordered_simplices_slice_volume}.
\end{proof}

\subsection{A restriction from two and three prime factors}\label{subsec:paired_factor_restriction}

\begin{definition}[Central interval]\label{def:paired_factor_restriction_central_interval}
Define $J:=(.20,.423)$, $D:=\{(s,t):s,t,1-s-t\in J\}$ and $v:=1-s-t$. Write $\rho[h]$ for integration over $J$ with density $1/(s(1-s))$ and $\lambda[h]$ for integration over $D$ with density $1/(6stv)$.
\end{definition}

\begin{definition}[Central identity]\label{def:paired_factor_restriction_central_identity}
Extend functions on ordered simplexes by symmetry. For $g(s):=\chi(s,1-s)$ the central identity means $\chi(s,t,v)=g(s)+g(t)+g(v)-2$ almost everywhere on $D$.
\end{definition}

\begin{lemma}[Stability of the central identity]\label{lem:central_identity_stability}
Every linear combination of paired divisor tests with coefficients summing to one satisfies the central identity.
\end{lemma}
\begin{proof}
For $s\in J$ the point $(s,1-s)$ is retained. Its value is $1-f(s)$, since $1-s>.577$ and $s>.20$. For $(s,t)\in D$ the three singletons lie below $u$, their complements lie above $1-u$, and every pair sum exceeds $.577$. All pair coefficients vanish since the smaller coordinate in each pair exceeds $.20$. The value is $1-f(s)-f(t)-f(v)$. This proves the identity for one test. The constant term is preserved because the coefficients sum to one.
\end{proof}

\begin{definition}[Marginal density ratio]\label{def:paired_factor_restriction_marginal_density_ratio}
For $s\in J$ define $L(s):=\max(.20,.577-s)$, $B(s):=\min(.423,.80-s)$ and $c(s):=\log(B(s)/L(s))$.
\end{definition}

\begin{lemma}[Marginal integral]\label{lem:paired_factor_restriction_marginal_integral}
For any nonnegative measurable $h$ on $J$, $\lambda[h(s)+h(t)+h(v)]=\rho[ch]$.
\end{lemma}
\begin{proof}
By symmetry the three terms give equal integrals. For fixed $s$ the interval of integration for $t$ is $(L(s),B(s))$, with $L(s)+B(s)=1-s$. An antiderivative of $1/(t(1-s-t))$ is $\log(t/(1-s-t))/(1-s)$. Its endpoint difference is $2c(s)/(1-s)$. The factor $3/6$ cancels the factor two, leaving density $c(s)/(s(1-s))$.
\end{proof}

\begin{lemma}[Joint density bound]\label{lem:paired_factor_restriction_joint_density_bound}
On $D$ one has $0<c(s)+c(t)+c(v)<7/4$.
\end{lemma}
\begin{proof}
Each $c$ is positive on $J$. Up to $.377$ it equals $\log(.423/(.577-s))$ and is increasing and convex. From $.377$ onwards it equals $\log((.80-s)/.20)$ and decreases. Any excess over $.377$ can be transferred to coordinates below $.377$ without decreasing the sum, since $3(.377)>1$.

On the closed region with all three coordinates between $.20$ and $.377$ and total one, convexity bounds the sum by its maximum at a vertex. The vertices are the permutations of $(.246,.377,.377)$. Their common value is $\log(423^3/(331\cdot200^2))<7/4$, since $423^3/(331\cdot200^2)<\sum_{j=0}^6(7/4)^j/j!$.
\end{proof}

\begin{lemma}[Unavoidable composite mass]\label{lem:paired_factor_restriction_unavoidable_composite_mass}
Every real test of prime value one satisfying the central identity has squared norm greater than $1.216$.
\end{lemma}
\begin{proof}
Retain just the two-prime points over $J$ and the three-prime points over $D$. The factor $1/6$ in $\lambda$ accounts for the six orderings. Define $w:=g(s)+g(t)+g(v)$. By \DLT{paired_factor_restriction_marginal_integral} with $h:=g^2/c$, the two contributions sum to
\[
 \lambda[(w-2)^2+g(s)^2/c(s)+g(t)^2/c(t)+g(v)^2/c(v)].
\]
Cauchy--Schwarz and \DLT{paired_factor_restriction_joint_density_bound} bound the integrand below by $(w-2)^2+4w^2/7\ge16/11$. Subtracting $.20$ from each coordinate gives the simplex of total $.40$. Each upper cutoff removes a triangle of area $(.177)^2/2$, and the three triangles are disjoint. By $stv\le1/27$ the composite mass is at least
\[
 \frac{16}{11}\frac{27}{12}(.40^2-3(.177)^2)>.216.
\]
Add one for the prime atom.
\end{proof}

\subsection{The contribution of the five tests}\label{subsec:five_tests}

\begin{definition}[Comparison coefficients]\label{def:five_tests_comparison_coefficients}
For $.335\le z\le .4149$ define $K(\nu,z):=1/(\nu z^2)-1/z$. In the order of \DHLdef{def:paired_test_levels} define $10^6\nu_N^0$ by $1403892$, $1443398$, $1485112$, $1529461$ and $1583922$.
\end{definition}

\begin{lemma}[Coefficient gain]\label{lem:five_tests_coefficient_gain}
Throughout this range $K(\nu_N,z)\ge 1.2115 K(\nu_N^0,z)>0$.
\end{lemma}
\begin{proof}
Since $1.583922(.4149)<1$, division gives
\[
 \frac{K(\nu_N,z)}{K(\nu_N^0,z)}-1
 =\frac{\nu_N^0-\nu_N}{\nu_N(1-\nu_N^0 z)}.
\]
The right side increases with $z$. At $.335$, multiplying by the positive denominators gives lower bounds $.2115$, $.2560$, $.3065$, $.3586$ and $.4066$, respectively.
\end{proof}

\begin{definition}[Interval space]\label{def:five_tests_interval_space}
Use a finite measure space of intervals $J$ with weights $q_J F_J$, where $q_J>0$ and $F_J\ge1$. Write $[h]:=\sum_J q_J F_J h(J)$ for scalar or vector valued $h$. Define $[h,k]:=[\langle h,k\rangle]$ for functions taking values in a real Hilbert space.
\end{definition}

\begin{definition}[Nested projections]\label{def:five_tests_nested_projections}
For nested nonempty sets $E_N$, increasing with $N$, define $P_N$ to project orthogonally onto the scalar functions supported on $E_N$ with mean zero. For a scalar function $t$ define $v_N:=P_Nt-P_{N^-}t$, with zero initial projection, and $\Delta_N:=[v_N^2]$.
\end{definition}

\begin{definition}[Short vectors]\label{def:five_tests_short_vectors}
Let $\tau_N$ be the tests of Theorem~\ref{thm:paired_tests_squared_norm_bounds}. For $\sigma\in L^2(\mu)$ with $\|\sigma\|^2=1/z$, define $m_N:=\langle\sigma,\tau_N\rangle$ and $g:=\sum_N K(\nu_N,z)\Delta_N$.
\end{definition}

\begin{lemma}[Joint recovery]\label{lem:five_tests_joint_recovery}
Suppose $\langle W,\sigma\rangle=0$ and $\langle W,\tau_N\rangle=u_N'+rt(1/z-m_N)$ on $E_N$, with $u_N'$ and $r$ constant. Then $[W,W]\ge r^2g$.
\end{lemma}
\begin{proof}
Here $W$ is a function of $J$ with values in the space of \DHLdef{def:five_tests_short_vectors}. The mean-zero subspaces are nested. Thus the $v_N$ are pairwise orthogonal, supported on their respective $E_N$, and satisfy $[v_N]=0$ and $[tv_N]=\Delta_N$.

Define $Z_N:=rv_N(\tau_N/(\nu_N z)-\sigma)$. The constants $u_N'$ disappear on taking the mean. Theorem~\ref{thm:paired_tests_squared_norm_bounds} gives
\[
 2[W,Z_N]-[Z_N,Z_N]
 \ge r^2\Delta_N(\frac{2(1/z-m_N)}{\nu_N z}-\frac{1}{\nu_N z^2}
                 +\frac{2m_N}{\nu_N z}-\frac{1}{z})
 =r^2\Delta_N K(\nu_N,z).
\]
For distinct indices the inner product $[Z_N,Z_{N'}]$ vanishes by orthogonality in the interval variable alone. Expand $[W-\sum_N Z_N,W-\sum_N Z_N]\ge0$ and sum the preceding bounds.
\end{proof}

\begin{definition}[Selected intervals]\label{def:five_tests_selected_intervals}
Fix a nonempty set $A\subseteq E_{19}$. Define $H:=\sum_{J\in A}q_J$, $Y:=\sum_{J\in A}q_J/F_J$, $X_N:=[{\bf1}_{E_N}]$, $U:=H/(1-z)$ and $t(J):=z{\bf1}_A(J)/((1-z)F_J)$.
\end{definition}

\begin{lemma}[Size of the correction]\label{lem:five_tests_size_of_correction}
With \DHLdef{def:five_tests_selected_intervals}, $0\le g<U$ and $\sum_{n\le N}\Delta_n=(z/(1-z))^2(Y-H^2/X_N)$, summing over the five indices.
\end{lemma}
\begin{proof}
On $E_N$ the projection subtracts the constant $[t]/X_N$ and is zero elsewhere. Its squared norm is $[t^2]-[t]^2/X_N$. Substitution and the orthogonal sum of the successive differences give the identity. Since $Y\le H$ and all the coefficients satisfy $0<K(\nu_N,z)<(1-z)/z^2$, the bound follows.
\end{proof}

\begin{definition}[Row reward]\label{def:five_tests_row_reward}
For $0\le s<U$ define $R(s):=\max_{r\in\mathbb R}(1-(1-Ur)^2-(U-s)r^2)$. Define $g_0:=\sum_N K(\nu_N^0,z)\Delta_N$ using the same intervals and weights.
\end{definition}

\begin{lemma}[Increase in the recovered part]\label{lem:five_tests_increase_in_recovered_part}
With the same interval data, $R(g)-R(0)\ge 1.2115(R(g_0)-R(0))$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:five_tests_coefficient_gain} and~\ref{lem:five_tests_size_of_correction}, $0\le1.2115g_0\le g<U$. Completing the square gives the maximizer $r=U/(U(1+U)-s)$ and
\[
 R(s)=\frac{U^2}{U(1+U)-s},\qquad
 R(s)-R(0)=\frac{Us}{(1+U)(U(1+U)-s)}.
\]
The numerator grows by at least the asserted factor and the positive denominator decreases weakly. Each projection difference enters the new sum once.
\end{proof}

\subsection{An upper bound for the comparison}\label{subsec:comparison_upper_bound}

\begin{definition}[Projection sums]\label{def:comparison_upper_bound_projection_sums}
Keep $A,H,Y,z,t,U$ of \DHLdef{def:five_tests_selected_intervals}. For any finite increasing chain of sets containing $A$ take successive projection differences as in \DHLdef{def:five_tests_nested_projections}. Define $s:=\sum_n k_n\Delta_n$.
\end{definition}

\begin{definition}[Admissible coefficients for the bound]\label{def:comparison_admissible_coefficients}
Use either $k_n:=K(\nu,z)$ with $1\le\nu\le1/z$ bounding the squared norm of a test of prime value one satisfying the central identity, or $k_n:=M/(1-zM)$ with $0\le zM\le2/5$.
\end{definition}

\begin{lemma}[Uniform row bound]\label{lem:comparison_uniform_row_bound}
For \DHLdef{def:comparison_admissible_coefficients} we have $0\le s<U$ and $R(s)\le H/(H+27/152)$.
\end{lemma}
\begin{proof}
Define $d:=1-z$ and $c_*:=27/152$. In the first case \DLT{paired_factor_restriction_unavoidable_composite_mass} gives $\nu>152/125$, whence $z^2 k_n=1/\nu-z\le d-c_*$. In the second case $z^2 k_n\le 2z/3\le d-c_*$ since $z\le.4149$. All coefficients are nonnegative.

By orthogonality $\sum_n\Delta_n\le[t^2]=z^2Y/d^2$, independently of how far the chain extends. Consequently $s\le(d-c_*)H/d^2<U$, using $Y\le H$. Substituting in the expression for $R$ in \DLT{five_tests_increase_in_recovered_part} yields
\[
 R(s)=\frac{H^2}{H^2+dH-d^2s}\le \frac{H}{H+c_*}.
\]
\end{proof}

\begin{definition}[Degree masses]\label{def:comparison_upper_bound_degree_masses}
For $0\le j\le8192$ let $m_j\ge0$ be the total mass at degree $j$. Define $G:=\sum_j m_j$, $S:=\sum_{j\le7168}m_j$ and $\mathcal D_{36}:=\{6474,\ldots,7168\}$. For $i\in\mathcal D_{36}$ define $j(i):=14666-i$.
\end{definition}

\begin{definition}[Exterior charges]\label{def:comparison_upper_bound_exterior_charges}
Give degree $j>7168$ a cost $C_j\ge0$. For each $i\in\mathcal D_{36}$ let $A_i$ be the intervals selecting degree $i$ and $H_i:=\sum_{J\in A_i}q_J$. Require a charge of at least $q_J F_J C_{j(i)}$ for each $J\in A_i$, additive over these pairs.
\end{definition}

\begin{definition}[Comparison score]\label{def:upper_bound_comparison_score}
Define $P_{\rm c}$ as the total reward less the exterior charges. Allow reward at most $m_i$ below $6474$, at most $m_i R(s_i)$ on $\mathcal D_{36}$ with the preceding data and coefficients, and zero above $7168$. For $i\in\mathcal D_{36}$ with $H_i=0$ use zero.
\end{definition}

\begin{definition}[Degree penalty]\label{def:comparison_upper_bound_degree_penalty}
Define $D_*:=\sum_{i\in\mathcal D_{36}}(m_i-(\sqrt{m_i}-\sqrt{27C_{j(i)}/152})_+^2)$, where $y_+:=\max(y,0)$.
\end{definition}

\begin{lemma}[Cost of the first exterior degree]\label{lem:comparison_upper_bound_cost_of_first_exterior_degree}
One has $P_{\rm c}\le S-D_*$.
\end{lemma}
\begin{proof}
The first integer $j$ with $i+j>14665$ is $j(i)$, and the range of $j(i)$ is $7498$ through $8192$. Different $i$ give distinct columns. Since $F_J\ge1$, the assigned costs total at least $\sum_i H_i C_{j(i)}$. \DLT{comparison_uniform_row_bound} bounds the net contribution from each such row by $m_iH_i/(H_i+c_*)-C_{j(i)}H_i$, where $c_*:=27/152$.

For $m,C\ge0$ the supremum of $mH/(H+c_*)-CH$ over $H\ge0$ is $(\sqrt m-\sqrt{c_*C})_+^2$. For $C=0$ take the limit as $H$ tends to infinity. Otherwise the derivative is $mc_* /(H+c_*)^2-C$, so the maximizing value is $(\sqrt{mc_*/C}-c_*)_+$. Substitution and summation give the bound.
\end{proof}

\begin{lemma}[Necessary condition for a ratio below one]\label{lem:necessary_condition_for_ratio_below_one}
For $G>1$, $(G-P_{\rm c})/(G-1)<1$ requires $D_*<S-1$.
\end{lemma}
\begin{proof}
The positive denominator gives $P_{\rm c}>1$. Apply \DLT{comparison_upper_bound_cost_of_first_exterior_degree} and subtract one. The restriction concerns the score obtained from Definition~\ref{def:upper_bound_comparison_score}.
\end{proof}

\begin{definition}[Lift levels]\label{def:comparison_upper_bound_lift_levels}
For $7498\le j\le8192$ define $y_j:=1.24990-7j(.296)/(2\cdot8192)$. For $0<y\le.344$ define $a_y:=(y-1/4)_+$ and $b_+(y):=y-2a_y^2+8a_y^3/3$.
\end{definition}

\begin{definition}[Harmonic mass]\label{def:comparison_upper_bound_harmonic_mass}
Define $b_{\rm h}(y):=y$ for $0<y\le1/4$ and $b_{\rm h}(y):=2y-1/4-y\log(4y)$ for $1/4<y\le.344$.
\end{definition}

\begin{lemma}[Exterior charge bound]\label{lem:comparison_exterior_charge_bound}
For $0<y\le y_j$ one has $0<b_{\rm h}(y)\le b_+(y_j)$. Hence $m_j/b_{\rm h}(y)\ge m_j/b_+(y_j)$.
\end{lemma}
\begin{proof}
The levels satisfy $.2139\le y_j<.344$. Above $1/4$ the derivative of $b_{\rm h}$ is $1-\log(4y)>0$. The two branches agree at $1/4$, so $0<b_{\rm h}(y)\le b_{\rm h}(y_j)$. For $s\ge0$ define $f(s):=b_{\rm h}(1/4+s)-b_+(1/4+s)$ on $s\le.094$. Then $f(0)=f'(0)=0$ and
\[
 f''(s)=4-16s-\frac4{1+4s}=-\frac{64s^2}{1+4s}\le0.
\]
It follows that $f(s)\le0$. Below $1/4$ the functions are equal. Division gives the charge inequality.
\end{proof}

\begin{lemma}[Additivity across exterior groups]\label{lem:exterior_group_additivity}
If selecting $i$ charges every group of $j(i)$ at rate $q_JF_J/b_{\rm h}(y)$ with $0<y\le y_{j(i)}$, one may use $C_{j(i)}:=m_{j(i)}/b_+(y_{j(i)})$.
\end{lemma}
\begin{proof}
For each group multiply the rate by its nonnegative mass. \DLT{comparison_exterior_charge_bound} permits replacing all denominators by $b_+(y_{j(i)})$, even when the levels differ. Sum the masses at degree $j(i)$. A given interval uses different degrees for different $i$, so each of these charges is used at most once.
\end{proof}

\subsection{A sharper exterior charge}\label{subsec:exterior_charge}

\begin{definition}[Polynomial denominators]\label{def:exterior_charge_polynomial_denominators}
With $a:=a_y$ from \DHLdef{def:comparison_upper_bound_lift_levels}, define $b_2(y):=y-2a^2$ and
\[
 b_6(y):=b_2(y)+\frac83 a^3-\frac{16}3 a^4+\frac{64}5 a^5-\frac{512}{15}a^6.
\]
\end{definition}

\begin{lemma}[Harmonic denominator]\label{lem:exterior_charge_harmonic_denominator}
On every exterior row of \DHLdef{def:finite_score_rows}, $y:=z_{ij}$ satisfies $0<b_2(y)\le b_6(y)\le b_{\rm h}(y)$.
\end{lemma}
\begin{proof}
The branches in \DHLdef{def:finite_score_levels} decrease with $i$. Evaluating at $K_j+1$ and $8192$ gives $.2139\le y\le.344$. Below $1/4$ all three functions equal $y$. Above it, $0\le a\le.094$, so $b_2>0$ and
\[
 b_6-b_2=\tfrac83 a^3(1-2a)+\tfrac{64}5 a^5(1-8a/3)\ge0.
\]
By \DHLdef{def:comparison_upper_bound_harmonic_mass}, $b_{\rm h}-b_6$ and its first derivative vanish at $1/4$. Its second derivative for $y>1/4$ is $4096a^5/(1+4a)\ge0$. Integrating twice proves the last inequality.
\end{proof}

\begin{definition}[Refined charges]\label{def:exterior_charge_refined_charges}
In \DHLdef{def:finite_score_exterior_charge} replace only $c_{ij0}$ by $1/b_6(z_{ij})$ or $1/b_{\rm h}(z_{ij})$ to define $\widehat C$ or $C_{\rm h}$, respectively. In each case of \DHLdef{def:finite_score_selections} define $W_{ij}:=\sum_{J:p_{Jj0}<i}q_JF_J$.
\end{definition}

\begin{lemma}[Saving on the exterior rows]\label{lem:exterior_row_charge_saving}
We have $C_{\rm h}\le\widehat C$. In cases $0$ and $1$, respectively, $10^{17}(C-\widehat C)$ is at least $144968193755$ and $121199713849$.
\end{lemma}
\begin{proof}
The first assertion follows termwise from Lemma~\ref{lem:exterior_charge_harmonic_denominator}. For $d=0$ the upper endpoint in \DHLdef{def:finite_score_exterior_intervals} is $8192$. Interchanging the two finite sums gives
\[
 C-\widehat C=\sum_{j=0}^8\sum_{i=K_j+1}^{8192}d_{ij}W_{ij}
 (1/b_2(z_{ij})-1/b_6(z_{ij})).
\]
For each $j$ start with zero at $K_j$. For each of the $778$ selections add $\lfloor10^{54}q_J F_J\rfloor$ at $p_{Jj0}+1$, omitting indices above $8192$. The cumulative sum through $i$, divided by $10^{54}$, bounds $W_{ij}$ from below. Multiply by $d_{ij}$ from \DHLdef{def:finite_geometric_score} and the exact reciprocal difference, then round down to $54$ places. All factors are nonnegative. The sums for each $j$, rounded down in units of $10^{-17}$, are
\[
\begin{array}{r|rr@{\qquad}r|rr}
 j & a=0 & a=1 & j & a=0 & a=1 \\ \hline
 0&124243134823&103681663804 &5&130792622&113107628\\
 1&650040286&492482357 &6&8917536&6892813\\
 2&9714032400&8201668615 &7&11634728&10289052\\
 3&8743807032&7426168306 &8&58468144&57913588\\
 4&1407366181&1209527682 &&&
\end{array}
\]
Summing before the final rounding by column gives the two stated integers.
\end{proof}

\begin{definition}[Refined finite score]\label{def:exterior_charge_refined_finite_score}
With $P_{\rm fin}$ from \DHLdef{def:numerical_bounds_finite_score}, define $\widehat P_{\rm fin}:=P_{\rm fin}+C-\widehat C$ and $\widehat L_{\rm fin}:=G-\widehat P_{\rm fin}$. The short contribution and all projection terms are unchanged.
\end{definition}

\begin{lemma}[Refined finite ratios]\label{lem:exterior_charge_refined_finite_ratios}
In cases $0$ and $1$, respectively, $\widehat L_{\rm fin}/B<1.25627013419891$ and $\widehat L_{\rm fin}/B<1.19765054475440$.
\end{lemma}
\begin{proof}
Sum the lower bounds in Lemmas~\ref{lem:finite_score_contribution_before_projection}, \ref{lem:numerical_bounds_recovered_contributions} and~\ref{lem:exterior_row_charge_saving}. By \DLT{finite_score_mass_check}, subtract this sum from $1.02654113160153628$. In units of $10^{-17}$ we obtain
\[
\begin{array}{c|rrr}
 a & \widehat P_{\rm fin}\text{ lower} & \widehat L_{\rm fin}\text{ upper} & B\text{ lower}\\ \hline
 0&99319830064268353&3334283095885275&2654113160153627\\
 1&99475413088055816&3178700072097812&2654113160153627
\end{array}
\]
For the last two columns $l,b$ and the claimed ratio bound $r$, $10^{14}(rb-l)$ equals $1510056217594657$ and $146814298420880$, respectively. Both integers are positive.
\end{proof}

\begin{lemma}[Transfer with harmonic charge]\label{lem:exterior_harmonic_charge_transfer}
If $G\in[G_-,G_+]$ and \DHLdef{def:prime_score_conditions_comparison_condition} holds with $C_{\rm h}$ in place of $C$, the bounds of Lemma~\ref{lem:exterior_charge_refined_finite_ratios} hold for $L/B$.
\end{lemma}
\begin{proof}
Use \DLT{prime_score_conditions_projection_bound} on the same vectors. Maximize over row variables by \DLT{numerical_bounds_row_optimization}. Lemma~\ref{lem:exterior_row_charge_saving} then gives $P\ge m_*+R-C_{\rm h}+\sum_i E_i\ge\widehat P_{\rm fin}$. Divide $G-P\le\widehat L_{\rm fin}$ by $B>0$. The comparison with $C$ alone does not give this stronger hypothesis.
\end{proof}

\subsection{Choosing the prices together with the projection}\label{subsec:joint_prices}

\begin{definition}[Price multipliers]\label{def:joint_prices_price_multipliers}
In case $1$ of \DHLdef{def:finite_score_selections} let $a_J$ be $10,8,7,6$ as $b_{J0}$ lies in $(-\infty,6500)$, $[6500,7000)$, $[7000,7100)$ or $[7100,\infty)$, respectively. Define $s'_{J0}:=10s_{J0}$ and $s'_{Jd}:=a_J s_{Jd}$ for $1\le d\le3$.
\end{definition}

\begin{definition}[Revised comparison]\label{def:joint_prices_comparison}
Use primes on quantities evaluated at $s'$ with all lengths, cutoffs, shifts and test vectors unchanged. Define $P'_{\rm fin}:=m_*+R-\widehat C'+\sum_i E'_i$ and $L'_{\rm fin}:=G-P'_{\rm fin}$. Use the rounding of \DLT{numerical_bounds_recovered_contributions} for $g'_i$.
\end{definition}

\begin{lemma}[Price constraints and cost]\label{lem:joint_prices_price_constraints_and_cost}
We have $s'_{J0}\le4000s'_{J1}$, $s'_{J1}\le2s'_{J2}$, $s'_{J2}\le100s'_{J3}$ and $10^{17}\widehat C'\le570053054026385$.
\end{lemma}
\begin{proof}
For each of the $778$ rows the three integers $400a_Js_{J1}-s_{J0}$, $2s_{J2}-s_{J1}$ and $100s_{J3}-s_{J2}$ are nonnegative by substitution. The intervals in \DHLdef{def:finite_score_exterior_intervals} depend only on the cutoffs. Since $F'_J=1+(a_J/10)(F_J-1)$, the multiplier on each old cost is $F'_J/F_J$ for $d=0$ and $10F'_J/(a_JF_J)$ otherwise.

Use the prefix sums of \DLT{finite_score_contribution_before_projection} with $1/b_6$ in column zero. For each interval multiply the difference by $q_JS'_J/s'_{Jd}$, rounding up at $54$ decimal places both in the prefix summands and after multiplication. The four column ceilings in units of $10^{-17}$ are
\[
 561510707299840,\qquad3291650540216,\qquad4872962681355,\qquad377733504976.
\]
Adding at precision $10^{-54}$ before taking the ceiling at $10^{-17}$ gives the stated total.
\end{proof}

\begin{lemma}[Recovery after the price change]\label{lem:joint_prices_recovery_after_price_change}
We have $0\le g'_i<.778U_i$ and $10^{17}\sum_i E'_i\ge408340790602142$.
\end{lemma}
\begin{proof}
Only $X_i$ and $Y_i$ change in \DHLdef{def:numerical_bounds_price_differences}. At $b_{J0}$ enter $q_JF'_J$ rounded both ways and $q_J/F'_J$ rounded down to $26$ places. Sum from larger to smaller degrees. In the first increment of \DLT{numerical_bounds_recovered_contributions} use the lower sums for $Y'_i$ and $X'_{l_{in}}$. In each later difference of reciprocals use the upper sum at the preceding index and the lower sum at the new index. Take positive parts by \DLT{numerical_bounds_nested_projections} and round each product with $K_{in}$ down to $27$ places. The maximum of $g'_i/U_i$ is between $.77790140$ and $.77790141$.

Substitute in \DHLdef{def:numerical_bounds_recovery}. Rounding each reward down at $21$ places gives the following block floors in units of $10^{-17}$, starting at $5646$. The middle column stops after the fourteen listed shifts.
\[
\begin{array}{r|rr}
 \text{last degree}&n\le84&n\le319\\ \hline
6299&66999556930&70682671493\\
6499&1217784869206&1304388832940\\
6699&6144852050284&6735782789755\\
6899&116787378990259&124747470029939\\
7099&202177473734218&223853336599438\\
7168&47945340850684&51629129678575
\end{array}
\]
The last column before rounding by blocks totals $4083407906021426564$ units of $10^{-21}$.
\end{proof}

\begin{lemma}[Revised score]\label{lem:joint_prices_score}
The score satisfies $P'_{\rm fin}\ge.99476616426644021$ and the loss satisfies $L'_{\rm fin}\le.03177496733509607$.
\end{lemma}
\begin{proof}
The price change preserves $H_{ir}$ and hence $R$. By Lemmas~\ref{lem:finite_score_contribution_before_projection}, \ref{lem:joint_prices_price_constraints_and_cost} and~\ref{lem:joint_prices_recovery_after_price_change}, a lower bound for $10^{17}P'_{\rm fin}$ is
\[
 71944903690650309+27693424999417955-570053054026385+408340790602142.
\]
Subtract the sum from $102654113160153628$ by \DLT{finite_score_mass_check}. The increase in the projection bound is $1639698295574$ units against an increase of $436359707369$ in the charge ceiling of the same precision, computed as in \DLT{joint_prices_price_constraints_and_cost} with the two price choices.
\end{proof}

\begin{lemma}[Comparison at the revised prices]\label{lem:joint_price_comparison}
If $G\in[G_-,G_+]$ and \DHLdef{def:prime_score_conditions_comparison_condition} holds at $s'$ with charge $C'_{\rm h}$, then $P\ge P'_{\rm fin}$ and $L\le L'_{\rm fin}$.
\end{lemma}
\begin{proof}
Use $q_JF'_J$ throughout the projection space, including the mean on each nested set, and replace $F_J$ by $F'_J$ in $t_i(J)$. The proof of \DLT{prime_score_conditions_projection_bound} applies with these positive masses and gives $\sum_i g'_ir_i^2$ as a lower bound for the square. \DLT{joint_prices_recovery_after_price_change} permits row optimization by \DLT{numerical_bounds_row_optimization}. The omitted part of $R$ is unchanged. Now $C'_{\rm h}\le\widehat C'$ by Lemma~\ref{lem:exterior_charge_harmonic_denominator}, giving the first assertion. Subtract it from $G$ for the second.
\end{proof}

\subsection{The diagonal for the restricted divisor sum}\label{subsec:restricted_diagonal}

\begin{definition}[Divisor weights]\label{def:restricted_diagonal_divisor_weights}
For a finite nonempty divisor-closed set $D$ of squarefree integers define $H_D:=\sum_{a\in D}1/\varphi(a)$ and $\lambda_D(d):=\mu(d)d H_D^{-1}\sum_{a\in D,\ d\mid a}1/\varphi(a)$. For such $D,E$ define $Q(D,E):=\sum_{d,e}\lambda_D(d)\lambda_E(e)/[d,e]$, with $[d,e]$ the least common multiple.
\end{definition}

\begin{lemma}[Common divisor sum]\label{lem:restricted_diagonal_common_divisor_sum}
We have $\lambda_D(1)=1$ and $Q(D,E)=H_{D\cap E}/(H_DH_E)$.
\end{lemma}
\begin{proof}
The first identity is immediate. For $r\mid a$ with $a$ squarefree, $\sum_{r\mid d\mid a}\mu(d)$ equals $\mu(r)$ if $a=r$ and zero otherwise. Thus
\[
 \sum_{r\mid d}\lambda_D(d)/d=\frac{\mu(r){\bf1}_{r\in D}}{\varphi(r)H_D}.
\]
Expand $1/[d,e]=(de)^{-1}\sum_{r\mid d,\ r\mid e}\varphi(r)$ and use the identity for both weights.
\end{proof}

\begin{definition}[Presieved divisors]\label{def:restricted_diagonal_presieved_divisors}
For $2\le w\le(\log x)^{1/4}$ define $W:=\prod_{p\le w}p$ and $B_x^*:=\varphi(W)(\log x)/W$. Define $D(t)$ to be the squarefree integers up to $x^t$ coprime to $W$. In $D^*(t)$ retain only those with all prime factors at most $x^{1/4}$.
\end{definition}

\begin{lemma}[Unrestricted harmonic sum]\label{lem:restricted_diagonal_unrestricted_harmonic_sum}
Uniformly for $0\le t\le.344$, we have $H_{D(t)}=tB_x^*+o(B_x^*)$.
\end{lemma}
\begin{proof}
Write $\mu^2(n){\bf1}_{(n,W)=1}/\varphi(n)=\sum_{ab=n}f(a)/b$. Comparison at prime powers gives multiplicative $f$ with $f(p)=-1/p$ for $p\le w$ and $f(p)=-f(p^2)=1/(p(p-1))$ otherwise. All remaining positive powers give zero. Hence $\sum f(a)=\varphi(W)/W$ and
\[
 \sum_a |f(a)|(1+\log a)\ll w(1+(\log w)^2).
\]
Indeed the small primes contribute at most $\prod_{2\le n\le w}(1+1/n)\le w$ to the absolute product and at most $\sum_{n\le w}(\log n)/n$ to the logarithmic factor. The other factors converge by comparison with $\sum_{n\ge2}(1+\log n)/n^2$. Sum $1/b$ up to $x^t/a$ and extend the leading sum to all $a$, using $t\log x\le\log a$ on the tail. The displayed error is $o(B_x^*)$ since $B_x^*\ge(\log x)/w$.
\end{proof}

\begin{lemma}[Prime reciprocal average]\label{lem:restricted_diagonal_prime_reciprocal_average}
Uniformly for $1/4\le u\le.344$, $\sum_{x^{1/4}<p\le x^u}(\log p)/((p-1)\log x)=u-1/4+O(1/\log x)$.
\end{lemma}
\begin{proof}
Define $\Lambda(p^k):=\log p$ for $k\ge1$ and zero elsewhere. For each prime power $p^k\in(n,2n]$ its contribution to the valuation of $\binom{2n}{n}$ is one, and all the other contributions are nonnegative. Thus $\sum_{n<d\le2n}\Lambda(d)\le2n\log 2$. Summing at powers of two and using positivity gives $\sum_{d\le N}\Lambda(d)\ll N$. Consequently
\[
 N\sum_{d\le N}\Lambda(d)/d=\sum_{d\le N}\Lambda(d)\lfloor N/d\rfloor+O(N)=\log(N!)+O(N).
\]
The right side is $N\log N+O(N)$ by integral comparison. Prime powers of exponent at least two and the replacement of $1/p$ by $1/(p-1)$ each cost at most $\sum_{n\ge2}(\log n)/(n(n-1))$ after division by $N$. Subtract the endpoint estimates and divide by $\log x$.
\end{proof}

\begin{lemma}[Restricted harmonic sum]\label{lem:restricted_diagonal_harmonic_sum}
Uniformly for $.2139\le y\le.344$, $H_{D^*(y)}/B_x^*=b_{\rm h}(y)+o(1)$.
\end{lemma}
\begin{proof}
For $y\le1/4$ apply Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} directly. Otherwise a removed integer has a unique prime factor $p>x^{1/4}$. The cofactor is smaller than $p$, so for large $x$ the exact deduction is
\[
 H_{D(y)}-H_{D^*(y)}=\sum_{x^{1/4}<p\le x^y}\frac{H_{D(y-\log p/\log x)}}{p-1}.
\]
By Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} the sum of the reciprocal weights is bounded. Divide by $B_x^*$ and apply Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} uniformly. Partial summation in Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} against $(y-u)/u$, of uniformly bounded variation, gives the deduction
\[
 \int_{1/4}^y (y-u)\frac{\mathrm d u}{u}+o(1)=y\log(4y)-y+1/4+o(1).
\]
Subtracting from $y+o(1)$ gives \DHLdef{def:comparison_upper_bound_harmonic_mass}.
\end{proof}

\begin{lemma}[Exterior diagonal]\label{lem:restricted_exterior_diagonal}
For $D:=D^*(z_{ij})$ on an exterior row, $B_x^*Q(D,D)=1/b_{\rm h}(z_{ij})+o(1)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:restricted_diagonal_common_divisor_sum} gives $B_x^*/H_D$. Apply Lemma~\ref{lem:restricted_diagonal_harmonic_sum} and the positive lower bound in Lemma~\ref{lem:exterior_charge_harmonic_denominator}. Multiplying by $q_J F'_J d_{ij}$ and summing over the finitely many indices $p_{Jj0}<i\le8192$ gives precisely the column $d=0$ of $C'_{\rm h}$ in the limit. This evaluates the divisor diagonal only. It does not establish the mixed identities in \DHLdef{def:prime_score_mixed_conditions}.
\end{proof}

\subsection{Integration of the partial sums on a cell}\label{subsec:cell_integration}

\begin{definition}[Product cells]\label{def:cell_integration_product_cells}
Use Definitions~\ref{def:larger_shift_cells}--\ref{def:disjoint_shifts_assignment} for $3\le p\le7$. For $p=8,9$ use the same rule with $N=140,112$, respectively, and $a_1\ge1$. Write $N\alpha_j=a_j+\xi_j$ and $l:=N-\sum_j a_j$.
\end{definition}

\begin{definition}[Slice densities]\label{def:cell_integration_slice_densities}
Let $B_1(u):={\bf1}_{(0,1)}(u)$. For integers $r\ge2$ define
\[
 B_r(u):=\frac{1}{(r-1)!}\sum_{j=0}^r(-1)^j\binom rj(u-j)_+^{r-1}.
\]
\end{definition}

\begin{definition}[Mean of a positive part]\label{def:cell_integration_mean_of_positive_part}
For $1\le r<p$ define $f_r(u):=B_r(u)B_{p-r}(l-u)/B_p(l)$ and $J_r(t):=\int_{-\infty}^t(t-u)f_r(u)\mathrm d u$. Use the uniform probability measure on $0<\xi_j<1$, $\sum_j\xi_j=l$, before ordering equal bins.
\end{definition}

\begin{lemma}[Partial sums on the slice]\label{lem:cell_integration_partial_sums_on_slice}
For $|A|=r$ with $1\le r<p$, the mean of $(t-\sum_{j\in A}\xi_j)_+$ equals $J_r(t)$.
\end{lemma}
\begin{proof}
The density of the sum of $r$ independent uniform coordinates on $(0,1)$ is $B_r$. Indeed, inclusion and exclusion for the upper bounds gives the distribution function as the alternating sum of translated simplex volumes $(u-j)_+^r/r!$ with multiplicities $\binom rj$. Differentiate away from the knots. On the slice use $u:=\sum_{j\in A}\xi_j$ and all but one coordinate in each of the two blocks as variables. This linear substitution in the first $p-1$ free coordinates has absolute determinant one. The two volume factors are $B_r(u)$ and $B_{p-r}(l-u)$. Their integral is $B_p(l)>0$ since $1\le l<p$. Normalizing proves the formula.
\end{proof}

\begin{definition}[Supporting lines]\label{def:cell_integration_supporting_lines}
Write $T_v(t):=J_r(v)+(t-v)J'_r(v)$ and $D:=2520p$. At each $t=j/p$ define $J_r^+(t):=\lceil D J_r(t)\rceil/D$ and $J_r^-(t):=\lfloor D\min_{\pm}T_{t\pm1/(2p)}(t)\rfloor/D$. Interpolate each bound linearly between knots.
\end{definition}

\begin{lemma}[Rational bounds]\label{lem:cell_integration_rational_bounds}
We have $J_r^-(t)\le J_r(t)\le J_r^+(t)$ for every real $t$. Both bounds are rational at rational arguments.
\end{lemma}
\begin{proof}
By \DLT{cell_integration_partial_sums_on_slice}, $J_r$ is convex with derivative $\int_{-\infty}^t f_r(u)\mathrm d u$. The upper chord dominates $J_r$. At both ends of a grid interval the lower value lies below the same tangent, taken at its midpoint. Linear interpolation therefore stays below that tangent everywhere on the interval.

For evaluation, split the support $[\max(0,l+r-p),\min(l,r)]$ at the integers. On each piece expand $f_r$ as a polynomial. For a monomial $cu^j$ on $[a,b]$ truncated at $b\le t$, add $c(b^{j+1}-a^{j+1})/(j+1)$ to $J'_r(t)$ and $c(b^{j+2}-a^{j+2})/(j+2)$ to $tJ'_r(t)-J_r(t)$. All endpoints for the required evaluations are rational.
\end{proof}

\begin{definition}[Signed bounds]\label{def:cell_integration_signed_bounds}
For $.335<z\le.4149$ start $U^-$ and $U^+$ at $z$. For each proper nonempty block $A$ of size $r$ and bin sum $s:=\sum_{j\in A}a_j$, add $(-1)^r J_r^\pm(Nz-s)/N$ to $U^\pm$ for even $r$, reversing the superscripts on $J$ for odd $r$.
\end{definition}

\begin{definition}[Cell weight]\label{def:integration_cell_weight}
On each interval of length $1/(pN)$ with endpoints on that grid, let $W$ equal $U^-$ if both endpoint values of $U^-$ are nonnegative, or $-U^+$ if both values of $U^+$ are nonpositive. Otherwise let $W:=0$. At a grid point use the interval to its right.
\end{definition}

\begin{lemma}[Integrated cell bound]\label{lem:integrated_cell_bound}
With tie divisor $d_a$ as in \DLT{factorization_weights_squared_norms}, the cell integral of $L_z^2$ against $\mu_p$ is at least $A_a(W/z)^2$, where $A_a:=10^{-18}\lfloor10^{18}N B_p(l)/(d_a\prod_j(a_j+l/p))\rfloor$.
\end{lemma}
\begin{proof}
Write $E$ for the uniform mean in \DHLdef{def:cell_integration_mean_of_positive_part}. The empty block contributes $z$ to $z E L_z$ and the full block contributes zero. By Lemmas~\ref{lem:cell_integration_partial_sums_on_slice} and~\ref{lem:cell_integration_rational_bounds}, $U^-\le z E L_z\le U^+$. The bounds are affine on each grid interval since $s$ is integral. The sign test gives $|z E L_z|\ge W$ throughout it.

Write $D_a:=\prod_j(a_j+\xi_j)$. Both $L_z$ and $D_a$ are symmetric under exchanges within equal bins. The ordered integral is therefore $N B_p(l)E(L_z^2/D_a)/d_a$. By Cauchy--Schwarz,
\[
 E(L_z^2/D_a)\ge(E L_z)^2/E D_a.
\]
The mean of a product of $r$ distinct fractional coordinates is at most $(l/p)^r$. Indeed by exchangeability it equals the mean of the normalized elementary symmetric polynomial. Averaging any two coordinates preserves their sum and increases their product weakly, so it cannot decrease that polynomial. Repeatedly averaging the largest and smallest coordinates gives the constant vector in the limit since the sum of squares decreases by half the squared range. Expanding $D_a$ now gives $E D_a\le\prod_j(a_j+l/p)$. Rounding down proves the bound.
\end{proof}

\begin{lemma}[Two factors]\label{lem:cell_integration_two_factors}
For $840\le k<1000$, the integral of $L_z^2$ on $k\le2000\alpha_1<k+1$ against $\mu_2$ is at least $8000/((2k+1)(3999-2k))$.
\end{lemma}
\begin{proof}
Both coordinates exceed $z$, so \DHLdef{def:disjoint_shifts_lift} gives $L_z=1$. The density $1/t+1/(1-t)$ is convex. Its value at the midpoint times the width $1/2000$ is the stated lower bound.
\end{proof}

\begin{definition}[Product masses]\label{def:cell_integration_product_masses}
For $d\in\{7,9\}$ and $85\le n\le319$ let $M_{n,d}(z)$ sum the bounds of Lemmas~\ref{lem:integrated_cell_bound} and~\ref{lem:cell_integration_two_factors} through $p=d$ at shifts at least $n$. Round down to $27$ places per exact shift and factor count, and separately for each two-factor band.
\end{definition}

\begin{lemma}[Disjoint products]\label{lem:cell_integration_disjoint_products}
The mass $M_{n,d}(z)$ is at most the integral of $L_z^2$ over the corresponding union with the ordered measures of \DHLdef{def:factorization_weights_ordered_density}.
\end{lemma}
\begin{proof}
Use $n_k$ of \DHLdef{def:disjoint_shifts_bands} for a two-factor band. Each higher cell has a single shift by \DHLdef{def:disjoint_shifts_assignment}, even when several blocks attain the maximum. Cells of fixed order are disjoint up to null boundaries, and different orders use distinct factor counts. Sum the bounds once per cell. In particular $p=8,9$ lie outside every listed test since $8b_n>1$ in \DLT{factorization_weights_squared_norms}.
\end{proof}

\subsection{The comparison through nine factors}\label{subsec:nine_factor_comparison}

\begin{definition}[Extended recovery]\label{def:nine_factor_comparison_extended_recovery}
At the prices of \DHLdef{def:joint_prices_price_multipliers} replace $M_n^-(z_i)$ by $M_{n,d}(z_i)$ throughout \DHLdef{def:numerical_bounds_recovery}. Denote the resulting quantities by $g_{i,d},E_{i,d}$ with the rounding in \DLT{numerical_bounds_recovered_contributions}. Define $P_d:=m_*+R-\widehat C'+\sum_i E_{i,d}$ and $L_d:=G-P_d$.
\end{definition}

\begin{lemma}[Numerical product masses]\label{lem:nine_factor_comparison_numerical_product_masses}
On the indicated rows and shifts, $z_i M_{n,7}(z_i)<.212$ and $z_i M_{n,9}(z_i)<.222$.
\end{lemma}
\begin{proof}
The masses decrease weakly with $n$, so take $n=85$. For each $p=3,\ldots,9$ and $l=1,\ldots,p-1$ list nondecreasing positive $a_j$ with sum $N-l$, taking each entry through the remaining average rounded down. In order of increasing $p$ the numbers of cells of positive shift are
\[
 67199,\quad7109828,\quad29744163,\quad17698157,\quad30118405,\quad47095448,\quad23925589.
\]
For a fixed grid interval and an exact shift, add the triples $A_a(w_0^2,w_0w_1,w_1^2)$ for that $p$, using the two endpoint values of the chosen affine function $W$. At $v:=pNz_i-\lfloor pNz_i\rfloor$ take the scalar product with $((1-v)^2,2v(1-v),v^2)$ and divide by $z_i^2$. This sums the squares without any cross term between cells. Round as in \DHLdef{def:cell_integration_product_masses} and add from the largest shift down. For $i=7168$, $z_i=1717/5000$, the floors of the separate contributions at $85$ in units of $10^{-13}$, in order from two through nine factors, are
\[
\begin{array}{rrrr}
2513828598143&1421281799946&471872470860&1090583973203\\
391490706517&279587765207&198008766527&95584851199.
\end{array}
\]
Taking the maximum of $z_i M_{85,d}(z_i)$ over $5646\le i\le7168$ and rounding up at eight places gives $.21183129$ and $.22191329$, respectively.
\end{proof}

\begin{lemma}[Projection totals]\label{lem:nine_factor_comparison_projection_totals}
For both choices $0\le g_{i,d}<.778U_i$. For $d=7,9$ the lower bounds for $10^{17}\sum_i E_{i,d}$ are $408840867824434$ and $411236749158171$, respectively.
\end{lemma}
\begin{proof}
Use the increments in \DLT{joint_prices_recovery_after_price_change}. For $n>84$ define $M:=M_{n,d}(z_i)$ and use the multiplier $M/(1-z_iM)$. The denominator is positive by \DLT{nine_factor_comparison_numerical_product_masses}. Round each product down at $27$ places before adding to the fourteen initial terms. In both cases $\max_i g_{i,d}/U_i<.77790141$. Rounding each $E_{i,d}$ down at $21$ places gives the following block floors at $17$ places starting at $5646$.
\[
\begin{array}{r|rr}
 \text{last degree}&d=7&d=9\\ \hline
6299&70733302942&70922980998\\
6499&1305662622548&1310501813155\\
6699&6744910657706&6780120797206\\
6899&124860716733857&125372818974146\\
7099&224175353344507&225743220458410\\
7168&51683491162872&51959164134253
\end{array}
\]
The sums at scale $10^{21}$ before rounding by blocks are
\[
 4088408678244341677,\qquad 4112367491581716281.
\]
\end{proof}

\begin{lemma}[Finite scores through seven and nine factors]\label{lem:seven_and_nine_factor_scores}
We have $P_7\ge.99477116503866313$ and $P_9\ge.99479512385200050$.
\end{lemma}
\begin{proof}
Use the same $m_*,R,\widehat C'$ as in \DLT{joint_prices_score}. In units of $10^{-17}$ the common lower bound before projection is
\[
 71944903690650309+27693424999417955-570053054026385=99068275636041879.
\]
Add the respective floors of \DLT{nine_factor_comparison_projection_totals}. No part of the former recovery is added separately.
\end{proof}

\begin{lemma}[Ratios for the revised case $1$]\label{lem:seven_and_nine_factor_ratios}
We have $L_7/B<1.19700874249967$ and $L_9/B<1.19610603745691$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:finite_score_mass_check} and~\ref{lem:seven_and_nine_factor_scores}. At scale $10^{17}$ the budget is at least $b:=2654113160153627$. The two loss ceilings $l_d$ are $3176996656287315$ and $3174600774953578$. For the displayed endpoints $r_d$, direct multiplication gives $10^{14}(r_db-l_d)=330474119680309$ and $1394615199271257$, respectively. Both differences are positive.
\end{proof}

\begin{definition}[Comparison through order $d$]\label{def:factor_order_comparison}
Use \DHLdef{def:prime_score_conditions_comparison_condition} at $s'$ with $C'_{\rm h}$. In \DHLdef{def:prime_score_norm_conditions} require $m_{in}=\|\tau_{in}\|^2\ge M_{n,d}(z_i)$ for appended shifts. Require the same orthogonality and mixed identities for these vectors.
\end{definition}

\begin{lemma}[Transfer through order $d$]\label{lem:factor_order_transfer}
For $G\in[G_-,G_+]$, \DHLdef{def:factor_order_comparison} implies $P\ge P_d$ and $L\le L_d$.
\end{lemma}
\begin{proof}
For an appended shift write $M:=M_{n,d}(z_i)$. \DLT{nine_factor_comparison_numerical_product_masses} gives $1-z_iM>0$. In the proof of \DLT{prime_score_conditions_projection_bound} use $(z_iM\sigma_i-\tau_{in})/(1-z_iM)$ in the corresponding increment. The constant in the mixed identity cancels by centering, and the coefficient of $r_i^2\Delta'_{in}$ is
\[
 \frac{m_{in}-z_i M^2}{(1-z_i M)^2}\ge\frac{M}{1-z_iM}.
\]
Distinct increments are orthogonal by \DLT{numerical_bounds_nested_projections}. The listed coefficients are unchanged, so the square pays at least $\sum_i g_{i,d}r_i^2$. Apply \DLT{numerical_bounds_row_optimization} using \DLT{nine_factor_comparison_projection_totals} and use $C'_{\rm h}\le\widehat C'$ as in \DLT{joint_price_comparison}. This proves $P\ge P_d$. Subtraction from $G$ gives the loss bound. The product integral in \DLT{cell_integration_disjoint_products} alone does not establish the mixed identities.
\end{proof}

\subsection{The exterior charge for the thirty tests}\label{subsec:extended_exterior_charge}

\begin{definition}[Restricted divisor set]\label{def:extended_exterior_charge_restricted_divisor_set}
Use $\eta:=459/2000$ and $b_{r,\eta}$ of \DHLdef{def:extended_shifts_scaled_denominator}. Write $b_{\rm h,\eta}:=b_{*,\eta}$. Let $D_\eta(y)$ consist of the members of $D(y)$ in \DHLdef{def:restricted_diagonal_presieved_divisors} with all prime factors at most $x^\eta$.
\end{definition}

\begin{lemma}[Diagonal with cutoff $x^\eta$]\label{lem:extended_charge_diagonal_at_cutoff}
For $D:=D_\eta(y)$ one has $B_x^* Q(D,D)=1/b_{\rm h,\eta}(y)+o(1)$ on exterior rows.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:restricted_diagonal_common_divisor_sum} and~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} it suffices to compute the loss from $H_{D(y)}/B_x^*=y+o(1)$. It vanishes for $y\le\eta$. Otherwise $y<2\eta$, so a deleted integer has exactly one prime $p>x^\eta$, larger than its cofactor. The deduction equals
\[
 \sum_{x^\eta<p\le x^y}\frac{H_{D(y-\log p/\log x)}}{(p-1)B_x^*}
 =\int_\eta^y (y-v)\frac{\mathrm d v}{v}+o(1)=y\log(y/\eta)-y+\eta+o(1).
\]
Indeed, subtracting the endpoint estimates in the proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} at $x^\eta$ and $x^v$ gives $v-\eta+O(1/\log x)$ for the weighted prime sum. The total reciprocal weight is bounded since $v\ge\eta$. Apply Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} uniformly and sum by parts against $(y-v)/v$. Subtracting gives $2y-\eta-y\log(y/\eta)$ for $y>\eta$ and $y$ otherwise. These are precisely the two branches of $b_{\rm h,\eta}$. Lemma~\ref{lem:extended_shifts_exterior_denominator} permits inversion.
\end{proof}

\begin{definition}[Prices for case $2$]\label{def:extended_charge_prices}
Apply the multipliers of \DHLdef{def:joint_prices_price_multipliers} to $Q_{36\mathrm b}$. Define $S'_J:=\sum_d s'_{Jd}$ and $F'_J:=S'_J/s'_{J0}$. In \DHLdef{def:finite_score_exterior_charge} use $s'$ and $c_{ij0}:=1/b_{r,\eta}(z_{ij})$ to define $C'_{r,\eta}$ for $r=2,12,{\rm h}$.
\end{definition}

\begin{lemma}[Four charges]\label{lem:extended_exterior_charge_four_charges}
At the revised prices the harmonic and polynomial charges satisfy $C'_{\rm h,\eta}\le C'_{12,\eta}\le.00548822982082332$.
\end{lemma}
\begin{proof}
Substitution in the $778$ rows gives $400a_Js_{J1}\ge s_{J0}$, $2s_{J2}\ge s_{J1}$ and $100s_{J3}\ge s_{J2}$. Use $F'_J=1+(a_J/10)(F_J-1)$. From $K_j$ sum $c_{ijd}d_{ij}$ rounded up at $54$ places. For each interval of \DHLdef{def:finite_score_exterior_intervals} multiply the prefix difference by $q_JS'_J/s'_{Jd}$ and round up again at $54$ places. For $r=12$ the column ceilings at scale $10^{17}$ are
\[
 540693179903314,\qquad3134504374633,\qquad4636282977347,\qquad359014827040.
\]
Sum before taking these four ceilings to obtain the stated total. Lemma~\ref{lem:extended_shifts_exterior_denominator} gives the first inequality since the masses are nonnegative.
\end{proof}

\subsection{Projection with the extended bands}\label{subsec:extended_bands}

\begin{definition}[Extended masses]\label{def:extended_band_masses}
For $156\le n\le319$ define $\widetilde M_{n,d}$ by \DHLdef{def:cell_integration_product_masses} with the bands of \DHLdef{def:extended_factor_weight_bands}. For higher cells take the largest eligible $k:=\lfloor2000c_A\rfloor$. Group by $p$ and exact shift $n_k$ before rounding down at $27$ places. Keep $n_k\ge n$.
\end{definition}

\begin{lemma}[Assignment and separation]\label{lem:extended_bands_assignment_and_separation}
Each cell contributes at most its integral once. For $p\ge8$ all thirty listed multipliers vanish.
\end{lemma}
\begin{proof}
Both branches in \DHLdef{def:extended_factor_weight_bands} are nondecreasing in $k$. Thus the minimum for each eligible block in \DHLdef{def:disjoint_shifts_assignment} occurs at the left endpoint and the largest left endpoint attains the maximum. Ties give a single group. Apply \DLT{integrated_cell_bound} to each higher cell and \DLT{cell_integration_two_factors} to each two-factor band. For $p\ge8$ and $\alpha_1\ge b_n$ the first four coordinates and their complement both have sum at least $4b_n\ge u_n$ by Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. \DHLdef{def:factorization_weights_multiplier} gives zero in this case and also for $\alpha_1<b_n$.
\end{proof}

\begin{lemma}[Bounds for the denominators]\label{lem:extended_bands_bounds_for_denominators}
For $5646\le i\le7168$ and $n\ge156$ in the list, $z_i\widetilde M_{n,7}(z_i)<.201$ and $z_i\widetilde M_{n,9}(z_i)<.211$.
\end{lemma}
\begin{proof}
All bands have positive shift, so the cell counts in \DLT{nine_factor_comparison_numerical_product_masses} apply. Sum the endpoint triples there for each $p,n_k$, interpolate at $pNz_i-\lfloor pNz_i\rfloor$ and divide by $z_i^2$. Add the rounded sums by decreasing shift, including the separately rounded two-factor bands. At $i=7168$, $n=156$ the floors in units of $10^{-13}$ for $p=2,\ldots,9$ are
\[
\begin{array}{rrrr}
2310220192024&1314596204104&454296805298&1094287567329\\
396647780752&278610102173&198605817900&95037640319.
\end{array}
\]
The masses are nonincreasing in $n$. Taking the maximum over $i$ at $156$ and rounding up at eight places gives $.20084294$ and $.21092666$ for the two products with $z_i$.
\end{proof}

\begin{definition}[Extended recovery]\label{def:extended_band_recovery}
Use the prices of \DHLdef{def:extended_charge_prices} and the list of \DHLdef{def:extended_factor_weights_shift_list}. In \DHLdef{def:numerical_bounds_recovery} denote the results by $g^{(2)}_{i,d},E^{(2)}_{i,d}$, using $\widetilde M_{n,d}$ at appended shifts. The index $d=0$ denotes the original masses of Lemma~\ref{lem:extended_factor_weights_finite_loss_bound}.
\end{definition}

\begin{lemma}[Three recovery sums]\label{lem:extended_bands_three_recovery_sums}
For $d=0,7,9$ one can take $0\le g^{(2)}_{i,d}<.778305U_i$ with the recovery floors below.
\end{lemma}
\begin{proof}
Use the two lower differences and the rounding at $26,27,21$ places of \DLT{numerical_bounds_recovered_contributions} with $s'$ and all thirty listed coefficients unchanged. At appended shifts multiply by $M/(1-z_iM)$ for the indicated mass $M$. The $1523$ rows have $H_i>0$ and the largest quotient by $U_i$ is below $.778305$. From $5646$ the block floors at scale $10^{17}$ are
\[
\begin{array}{r|rrr}
\text{last degree}&d=0&d=7&d=9\\ \hline
6299&81189300436&81189300436&81189300436\\
6499&1540251269837&1540624542689&1542022675043\\
6699&8344681289029&8350066168578&8370670015076\\
6899&158163877040769&158195076680584&158332401389880\\
7099&302942768814233&303135897774426&304051097789095\\
7168&65792177584337&65831335328340&66024902531689
\end{array}
\]
Before rounding by blocks the three sums in units of $10^{-21}$ are
\[
5368649452986436312,\quad5371341897950567049,\quad5384022837012227735.
\]
\end{proof}

\begin{definition}[Revised scores in case $2$]\label{def:extended_band_scores}
For $d=0,7,9$ take the choices of Lemma~\ref{lem:extended_bands_three_recovery_sums}. Define $P^{(2)}_d:=m_*+R-C'_{12,\eta}+\sum_i E^{(2)}_{i,d}$ and $L^{(2)}_d:=G-P^{(2)}_d$ for $G\in[G_-,G_+]$.
\end{definition}

\begin{lemma}[Finite scores in case $2$]\label{lem:extended_band_finite_scores}
At order nine, $P^{(2)}_9\ge.99592656045300802$ and $L^{(2)}_9\le.03061457114852826$.
\end{lemma}
\begin{proof}
Neither the short cutoffs nor the lengths change. By Lemmas~\ref{lem:finite_score_contribution_before_projection}, \ref{lem:extended_factor_weights_finite_loss_bound} and~\ref{lem:extended_exterior_charge_four_charges} the common lower bound at scale $10^{17}$ is
\[
71944903690650309+27658173053031603-548822982082332=99054253761599580.
\]
Add just one of the three ungrouped sums of Lemma~\ref{lem:extended_bands_three_recovery_sums}, divided by $10^4$ and rounded down. Subtract the result from $102654113160153628$, the upper bound for $10^{17}G$ in \DLT{finite_score_mass_check}. The resulting bounds are
\[
\begin{array}{c|rr}
 d&10^{17}P^{(2)}_d\text{ lower}&10^{17}L^{(2)}_d\text{ upper}\\ \hline
0&99591118706898223&3062994453255405\\
7&99591387951394636&3062725208758992\\
9&99592656045300802&3061457114852826
\end{array}
\]
\end{proof}

\begin{lemma}[Revised finite ratios]\label{lem:extended_bands_finite_ratios}
For $d=0,7,9$ the finite ratios $L^{(2)}_d/B$ are respectively less than $1.15405571218302$, $1.15395426794151$ and $1.15347648352553$.
\end{lemma}
\begin{proof}
Let $l_d$ denote the last column of Lemma~\ref{lem:extended_band_finite_scores} and $r_d$ the corresponding endpoint in the statement. By \DLT{finite_score_mass_check}, $10^{17}B\ge b:=2654113160153627>0$. In order of increasing $d$, the integers $10^{14}(r_db-l_d)$ equal
\[
1482743874081354,\qquad1433359265035677,\qquad1150070937659731.
\]
All three are positive.
\end{proof}

\begin{definition}[Comparison for the extended masses]\label{def:extended_band_mass_comparison}
For $d=7,9$ use \DHLdef{def:prime_score_conditions_comparison_condition} with the list of \DHLdef{def:extended_factor_weights_shift_list}, prices $s'$ and charge $C'_{\rm h,\eta}$. In \DHLdef{def:prime_score_norm_conditions} require $\|\tau_{in}\|^2=m_{in}\ge\widetilde M_{n,d}(z_i)$ for appended shifts. Retain the mixed identities and row orthogonality.
\end{definition}

\begin{lemma}[Transfer for the thirty tests]\label{lem:extended_bands_transfer_for_thirty_tests}
For $G\in[G_-,G_+]$, \DHLdef{def:extended_band_mass_comparison} implies $P\ge P^{(2)}_d$ and $L\le L^{(2)}_d$.
\end{lemma}
\begin{proof}
Use the inner product with masses $q_JF'_J$. All projection sets are nested, so \DLT{numerical_bounds_nested_projections} applies. For the first thirty shifts use the listed vectors in \DLT{prime_score_conditions_projection_bound}. For each remaining shift use $M:=\widetilde M_{n,d}(z_i)$ in its second vector. Lemma~\ref{lem:extended_bands_bounds_for_denominators} gives $1-z_iM>0$. Centering removes the constant in \DHLdef{def:prime_score_mixed_conditions}. The coefficient of $r_i^2\Delta_{in}$ for the new vector is
\[
 \frac{m_{in}-z_iM^2}{(1-z_iM)^2}\ge\frac{M}{1-z_iM}.
\]
The vectors for distinct increments are orthogonal. Expanding the square as in \DLT{prime_score_conditions_projection_bound} gives at least $\sum_i g^{(2)}_{i,d}r_i^2$. Now apply \DLT{numerical_bounds_row_optimization} using Lemma~\ref{lem:extended_bands_three_recovery_sums} and bound $C'_{\rm h,\eta}$ by Lemma~\ref{lem:extended_exterior_charge_four_charges}. This proves the score bound. Subtracting from $G$ gives the loss bound. The diagonal of Lemma~\ref{lem:extended_charge_diagonal_at_cutoff} does not establish the mixed identities.
\end{proof}

\subsection{Projection in all eight short groups}\label{subsec:short_group_projection}

\begin{definition}[Active rows]\label{def:short_group_projection_active_rows}
Use the lengths, prices and charge of \DHLdef{def:extended_shift_finite_score}. Index the short rows with $H_{ir}>0$ by $a=(i,r)$. Write $H_a:=H_{ir}$, $z_a:=z_{ir}$, $d_a:=d_{ir}$, $U_a:=H_a/(1-z_a)$ and $A_a:=A_{ir}$.
\end{definition}

\begin{definition}[Two choices of shift]\label{def:short_group_projection_two_choices_of_shift}
Take the $36$ listed tests of \DHLdef{def:extended_shifts_longer_list}. For $\lambda=0$ use $N:=n$. For $\lambda=1$ use $N:=n_{2000u_n}$ from \DHLdef{def:extended_factor_weight_bands}, with $u_n$ from Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} or $u$ from \DHLdef{def:six_further_shifts}. At equal $N$ retain the first test and its $\nu_n$.
\end{definition}

\begin{lemma}[Range of a listed test]\label{lem:short_group_projection_range_of_listed_test}
In either list $n_k\ge N$ whenever $2000u_n\le k<1000$. The second list has $35$ entries.
\end{lemma}
\begin{proof}
By monotonicity it suffices to evaluate at $2000u_n$. Substitution in order of the original $n$ gives
\[
\begin{array}{rrrrrrrrrrrr}
5&9&12&19&26&36&47&54&61&64&71&78\\
81&85&88&92&99&102&102&105&112&116&123&126\\
130&137&140&147&150&157&175&192&209&227&244&260.
\end{array}
\]
Each entry is at least its original shift. At $102$ keep the test originally at $100$. The multipliers are unchanged, so the integral bounds in Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds} still apply. This band calculation alone gives no mixed identity at a larger shift.
\end{proof}

\begin{definition}[Permitted degrees]\label{def:short_group_projection_permitted_degrees}
For $\lambda=0$ define $f_{Jr}:=b_{Jr}$. For $\lambda=1$ let $f_{Jr}$ be the minimum of $8192$ and all $T_{rj0}-p_{Jj0}$ with $p_{Jj0}>K_j$. In group $0$ only, append $N=261,\ldots,319$ to either list.
\end{definition}

\begin{lemma}[Degree inequalities]\label{lem:short_group_projection_degree_inequalities}
We have $f_{Jr}\ge b_{Jr}$. If $i\le f_{Jr}+N$ and $K_j<l\le p_{Jj0}$, then $i+l\le T_{rj0}+N$.
\end{lemma}
\begin{proof}
When $p_{Jj0}>K_j$, \DHLdef{def:finite_score_exterior_intervals} gives $p_{Jj0}\le T_{rj0}-b_{Jr}$ for every $r$. Hence either choice lies between $b_{Jr}$ and $T_{rj0}-p_{Jj0}$. Add $N+l$ to the upper bound. If no such $j$ occurs, only the first claim remains and $b_{Jr}\le8192$.
\end{proof}

\begin{definition}[Two numerical restrictions]\label{def:short_group_projection_two_numerical_restrictions}
Define $\sigma_N:=.080336501-4Nh$ and $\omega(t):=(th-.4999999)/2$. For $j=7$ define $(a_j,b_j,c_j,10^6\delta_j):=(56,16,4,191)$. For $j=8$ use $(54,15,5,61)$.
\end{definition}

\begin{definition}[Restricted endpoints]\label{def:short_group_projection_restricted_endpoints}
Let $D_j(N)$ be the largest integer $t\le T_{0j0}+N$ satisfying $68\omega(t)+14\delta_j\le.99999$ and $a_j\omega(t)+b_j\delta_j+c_j\sigma_N\le.99999$.
\end{definition}

\begin{lemma}[Endpoint test]\label{lem:short_group_projection_endpoint_test}
Both endpoints are nondecreasing and $D_j(N)\ge T_{0j0}$. For $j=7$ the full endpoint fails the second inequality on $22$ of the first $30$ original shifts.
\end{lemma}
\begin{proof}
The restrictions weaken with $N$. For $w:=\min((.99999-14\delta_j)/68,(.99999-b_j\delta_j-c_j\sigma_N)/a_j)$ take the smaller of $T_{0j0}+N$ and $\lfloor(.4999999+2w)/h\rfloor$. At $N=1$ this gives $14482,14345$, one above $14481,14344$. For $j=7$ the second left side at $t=14481+N$ increases with slope $12h$. It passes at $54$ and fails at $60$, reaching $1.042311054$ at $155$. The original list has eight shifts through $54$ and the next is $60$.
\end{proof}

\begin{definition}[Projection sets]\label{def:short_group_projection_sets}
For $\rho=0$ let $S_{aN}$ consist of $J$ with $i\le f_{Jr}+N$. For $\rho=1$ impose in addition $i+p_{Jj0}\le D_j(N)$ for $j=7,8$ whenever $p_{Jj0}>K_j$. Write $X_{aN}:=\sum_{J\in S_{aN}}q_JF_J$ and $Y_a:=\sum_{J\in A_a}q_J/F_J$.
\end{definition}

\begin{lemma}[Support and nesting]\label{lem:short_group_projection_support_and_nesting}
The sets increase with $N$ and contain $A_a$. For $\rho=1$, the two restrictions hold at $i+l$ for $J\in S_{aN}$, $j=7,8$ and $K_j<l\le p_{Jj0}$.
\end{lemma}
\begin{proof}
The thresholds increase by \DLT{short_group_projection_endpoint_test}. For $J\in A_a$ we have $i\le b_{Jr}\le f_{Jr}$. If $p_{Jj0}>K_j$, \DHLdef{def:finite_score_exterior_intervals} gives $i+p_{Jj0}\le T_{rj0}$. In the two relevant columns of $T_{36}$ one has $T_{rj0}\le T_{0j0}\le D_j(N)$. This proves containment. For the last assertion both left sides increase with $t$, and $i+l\le D_j(N)$.
\end{proof}

\begin{definition}[Projection increments]\label{def:short_group_projection_increments}
Give $J$ mass $q_JF_J$. Define $t_a(J):=z_a{\bf1}_{A_a}(J)/((1-z_a)F_J)$ and $V_{aN}:=(z_a/(1-z_a))^2(Y_a-H_a^2/X_{aN})$. Write $\Delta_{aN}$ for the successive differences of $V_{aN}$ from zero along the chosen list.
\end{definition}

\begin{lemma}[Orthogonality within a row]\label{lem:short_group_projection_orthogonality_within_row}
For fixed $a$, the successive increments $v_{aN}$ of the mean-zero projections of $t_a$ on $S_{aN}$ are orthogonal and $\langle t_a,v_{aN}\rangle=\|v_{aN}\|^2=\Delta_{aN}$.
\end{lemma}
\begin{proof}
By \DLT{short_group_projection_support_and_nesting} the projection is $t_a-(z_a U_a/X_{aN}){\bf1}_{S_{aN}}$. Indeed its weighted sum vanishes and the subtracted term is constant there. Its squared norm is $V_{aN}$ by expansion. The spaces are nested, so subtracting consecutive projections gives the asserted identities by Pythagoras. This argument does not impose orthogonality between different rows.
\end{proof}

\begin{definition}[Row coefficients]\label{def:short_group_projection_row_coefficients}
For a listed test define $K_{aN}:=1/(\nu_n z_a^2)-1/z_a$. For an appended shift define $M:=\widetilde M_{N,9}(z_a)$ from \DHLdef{def:extended_band_masses} and $K_{aN}:=M/(1-z_aM)$.
\end{definition}

\begin{definition}[Rounded recovery]\label{def:short_group_projection_rounded_recovery}
Apply the two lower differences of \DLT{numerical_bounds_recovered_contributions} with $X_{aN},Y_a,H_a,z_a$ and $26$ places. Define $g_a$ as the sum of their positive parts times $K_{aN}$, rounded down at $27$ places per product. Define $E_a:=d_a U_ag_a/((1+U_a)(U_a(1+U_a)-g_a))$ when $g_a<U_a$.
\end{definition}

\begin{lemma}[Lower differences]\label{lem:short_group_projection_lower_differences}
For every active row, $0\le g_a\le\sum_N K_{aN}\Delta_{aN}$.
\end{lemma}
\begin{proof}
\DHLdef{def:finite_score_levels} gives $0<z_a\le.4149$ and $2.145786\cdot.4149<1$, so the listed coefficients are positive. For appended shifts use Lemma~\ref{lem:extended_bands_bounds_for_denominators}. Form $X^-_{aN},X^+_{aN}$ by rounding each $q_JF_J$ down and up, and $Y^-_a$ by rounding each $q_J/F_J$ down. Since $F_J\ge1$, the rounded lower mass of a nonempty set is positive by Lemma~\ref{lem:extended_shifts_short_and_exterior_sums}. For the first shift and for a shift with predecessor $N'$ the respective lower differences are
\[
 (z_a/(1-z_a))^2Y^-_a-(z_aU_a)^2/X^-_{aN},\qquad
 (z_aU_a)^2(1/X^+_{aN'}-1/X^-_{aN}).
\]
Each is at most $\Delta_{aN}$ by the signs of the reciprocal terms. Take positive parts by \DLT{short_group_projection_orthogonality_within_row}, multiply and round down.
\end{proof}

\subsection{The four finite comparisons}\label{subsec:finite_comparisons}

\begin{lemma}[Sums by group]\label{lem:finite_comparisons_sums_by_group}
On all $10976$ active rows we have $0\le g_a<.814U_a$.
\end{lemma}
\begin{proof}
For group $r$ enter $q_J$ and the rounded lower value of $q_J/F_J$ at $b_{Jr}$ and sum down to $5646$. The last degrees with $H_{ir}>0$ are $7168,7168,7168,6932,6932,6932,6918,6918$. Thus there are $3\cdot1523+3\cdot1287+2\cdot1273$ rows. For each shift enter the two rounded values of $q_JF_J$ at $\min(K_r,f_{Jr}+N)$, taking the further minimum with $D_j(N)-p_{Jj0}$ for each applicable restriction when $\rho=1$. Sum downwards to form $X_{aN}^-,X_{aN}^+$.

For group zero compute the appended masses as in Lemma~\ref{lem:extended_bands_bounds_for_denominators}, now starting the list at $261$. The maximum of $z_a\widetilde M_{261,9}(z_a)$ rounded up at eight places is $.03535288$. At $7168$ the floors of the eight contributions for $p=2,\ldots,9$ at scale $10^{13}$ are
\[
\begin{array}{rrrr}
340032730664&189239020401&66705739658&293114361503\\
59099035791&49721063972&31583418144&0.
\end{array}
\]
Use \DLT{short_group_projection_lower_differences} in list order. For each $\lambda$ the following are the ceilings of $10^8g_a/U_a$ maximized over the indicated groups and both choices of $\rho$.
\[
\begin{array}{c|rrr}
\lambda&r=0,1,2&r=3,4,5&r=6,7\\ \hline
0&77837864&80085052&80703355\\
1&78652773&80776618&81382351
\end{array}
\]
The bound on $g_a$ permits evaluation of $E_a$. The sums of $\lfloor10^{21}E_a\rfloor$ by group, with columns indexed by $(\lambda,\rho)$, are
\[
\begin{array}{r|rr}
 r&(0,0)&(0,1)\\ \hline
0&5674050012388475338&5506634332931969832\\
1&144997809034392786&143328659932445966\\
2&81821078752811842&80750257745374652\\
3&22402957533810123&22402957533810123\\
4&1004193884696466&1004193884696466\\
5&11004409684582&11004409684582\\
6&18843220934321915&18843220934321915\\
7&1706697592006994&1706697592006994\\ \hline
\text{sum}&5944836974530200046&5774681324964310530
\end{array}
\]
\[
\begin{array}{r|rr}
 r&(1,0)&(1,1)\\ \hline
0&5702603652072292041&5534151904800435492\\
1&145710560228983316&144034564342292176\\
2&82243479926745330&81167933139063360\\
3&23781185451769779&23781185451769779\\
4&1070006384979114&1070006384979114\\
5&11773801541752&11773801541752\\
6&19190181673306547&19190181673306547\\
7&1734051882346316&1734051882346316\\ \hline
\text{sum}&5976344891421964195&5805141601475734536
\end{array}
\]
\end{proof}

\begin{definition}[Eight-group scores]\label{def:finite_comparisons_eight_group_scores}
For $\lambda,\rho\in\{0,1\}$ define $P^{(8)}_{\lambda,\rho}:=m_*+R-C+\sum_a E_a$ with the choices of \DHLdef{def:short_group_projection_rounded_recovery}. Define $L^{(8)}_{\lambda,\rho}:=G-P^{(8)}_{\lambda,\rho}$ for $G\in[G_-,G_+]$.
\end{definition}

\begin{lemma}[Finite losses]\label{lem:finite_comparison_losses}
$P^{(8)}_{1,0}\ge.99649068085283207$ and $P^{(8)}_{1,1}\ge.99631947756288584$.
\end{lemma}
\begin{proof}
Take the sum $s$ in each column of \DLT{finite_comparisons_sums_by_group}. Lemma~\ref{lem:extended_shifts_short_and_exterior_sums} gives $10^{17}P^{(8)}_{\lambda,\rho}\ge p$ with $p:=99051433596141011+\lfloor s/10^4\rfloor$. By \DLT{numerical_bounds_row_optimization} each $E_a$ is an increment over the short contribution already in $R$. Thus the new sum replaces the entire earlier recovery. Subtract $p$ from $102654113160153628$ in \DLT{finite_score_mass_check} to bound $10^{17}L^{(8)}_{\lambda,\rho}$ above by $l$.
\[
\begin{array}{c|rr}
(\lambda,\rho)&p&l\\ \hline
(0,0)&99645917293594031&3008195866559597\\
(0,1)&99628901728637442&3025211431516186\\
(1,0)&99649068085283207&3005045074870421\\
(1,1)&99631947756288584&3022165403865044
\end{array}
\]
\end{proof}

\begin{lemma}[Eight-group ratios]\label{lem:finite_comparisons_eight_group_ratios}
For $\lambda=1$ the finite ratio is below $1.13222191125283$ with $\rho=0$ and below $1.13867240072391$ with $\rho=1$.
\end{lemma}
\begin{proof}
Let $b:=2654113160153627\le10^{17}B$ by \DLT{finite_score_mass_check}. With $l$ from \DLT{finite_comparison_losses}, the integer $D:=qb-10^{14}l$ for each numerator $q$ below is positive. Hence the corresponding ratio is strictly below $q/10^{14}$.
\[
\begin{array}{c|rr}
 (\lambda,\rho)&q&D\\ \hline
 (0,0)&113340904665327&2309564340191029\\
 (0,1)&113982006379151&732421169830677\\
 (1,0)&113222191125283&704580283851441\\
 (1,1)&113867240072391&988256161212157
\end{array}
\]
For group zero in the first column of \DLT{finite_comparisons_sums_by_group} we obtain $p=99618838597379858$, $l=3035274562773770$ and $D=213286764250205$ for $q=114361158685415$. This isolates the effect of the revised product masses at the original shifts.
\end{proof}

\begin{lemma}[Restriction to thirty tests]\label{lem:finite_comparisons_restriction_to_thirty_tests}
With group zero alone and the thirty tests of \DHLdef{def:extended_band_scores} at $d=9$, imposing $\rho=1$ gives a finite ratio below $1.15813758405803$.
\end{lemma}
\begin{proof}
Use $f_{J0}=b_{J0}$ with the thirty original shifts and append $156,\ldots,319$. Form the restricted sums as in \DLT{finite_comparisons_sums_by_group} with the prices of \DHLdef{def:extended_charge_prices}. The maximum of $g_a/U_a$ is below $.778305$. The six block floors at scale $10^{17}$ with endpoints of Lemma~\ref{lem:extended_bands_three_recovery_sums} are
\[
\begin{array}{rrr}
81189300436&1449017384678&7376219806145\\
151410023710673&300313143312854&65401601922333.
\end{array}
\]
At scale $10^{21}$ the ungrouped sum is $5260311954371212102$. Adding its floor at scale $10^{17}$ to the common bound of Lemma~\ref{lem:extended_band_finite_scores} gives $p=99580284957036701$. Hence $l=3073828203116927$. For $q=115813758405803$ the difference in \DLT{finite_comparisons_eight_group_ratios} is $1782930088297481$.
\end{proof}

\subsection{The signed terms between different rows}\label{subsec:signed_rows}

\begin{definition}[Quadratic expression]\label{def:signed_rows_quadratic_expression}
Define $\xi_a:=U_a\sqrt{d_a}/(U_a(1+U_a)-g_a)$. For vectors $W_J$ in a common real Hilbert space write $\langle W,Z\rangle:=\sum_J q_JF_J\langle W_J,Z_J\rangle$. Define $\mathcal Q(W):=m_*-C+\sum_a(d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2)+\|W\|^2$.
\end{definition}

\begin{definition}[Row vectors]\label{def:signed_rows_row_vectors}
For any vectors $w_{aN}$ in the same space define $Z_{aN}(J):=\xi_a v_{aN}(J)w_{aN}$, $Z_a:=\sum_N Z_{aN}$ and $Z:=\sum_a Z_a$. Order rows lexicographically.
\end{definition}

\begin{definition}[Signed sum]\label{def:signed_row_sum}
Define $D_{aN}:=2\langle W,Z_{aN}\rangle-\|Z_{aN}\|^2-\xi_a^2 K_{aN}\Delta_{aN}$ and $\mathcal E:=\sum_{a,N}D_{aN}-2\sum_{a<b}\langle Z_a,Z_b\rangle$.
\end{definition}

\begin{lemma}[Joint square]\label{lem:signed_rows_joint_square}
For arbitrary $W$ and $w_{aN}$ we have $\mathcal Q(W)\ge P^{(8)}_{\lambda,\rho}+\mathcal E+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The choice of $\xi_a$ maximizes the row quadratic by Lemmas~\ref{lem:numerical_bounds_row_optimization} and~\ref{lem:finite_comparisons_sums_by_group}. The rows with $H_{ir}=0$ contribute zero to $R$. Hence
\[
 \mathcal Q(W)-P^{(8)}_{\lambda,\rho}=\|W\|^2-\sum_a \xi_a^2g_a.
\]
For each fixed $a$ the vectors $Z_{aN}$ are mutually orthogonal by \DLT{short_group_projection_orthogonality_within_row}, since the inner product factors into the scalar inner product of the increments and that of the vectors $w_{aN}$. Thus
\[
 \|Z\|^2=\sum_{a,N}\|Z_{aN}\|^2+2\sum_{a<b}\langle Z_a,Z_b\rangle.
\]
Expand $\|W\|^2=\|W-Z\|^2+2\langle W,Z\rangle-\|Z\|^2$. Substitution gives the asserted right side plus $\sum_a\xi_a^2(\sum_N K_{aN}\Delta_{aN}-g_a)$, which is nonnegative by \DLT{short_group_projection_lower_differences}.
\end{proof}

\begin{definition}[Row identities]\label{def:signed_rows_row_identities}
Use Definitions~\ref{def:prime_score_conditions_test_vectors}--\ref{def:prime_score_mixed_conditions} separately on each row with $a,N,z_a,t_a,\xi_a,S_{aN}$ in place of $i,n,z_i,t_i,r_i,A_{l_{in},0}$. Use the retained $\nu_n$ and the appended mass of \DHLdef{def:short_group_projection_row_coefficients}. Omit orthogonality across rows.
\end{definition}

\begin{lemma}[Individual terms]\label{lem:signed_rows_individual_terms}
Under \DHLdef{def:signed_rows_row_identities}, the vectors below give $D_{aN}\ge0$ for every $a,N$.
\end{lemma}
\begin{proof}
Write $z:=z_a$ and $m:=\langle\sigma_a,\tau_{aN}\rangle$. Use $w_{aN}:=\tau_{aN}/(\nu_n z)-\sigma_a$ for listed tests and $w_{aN}:=(zM\sigma_a-\tau_{aN})/(1-zM)$ for appended shifts. Each increment has zero mean on its support and inner product $\Delta_{aN}$ with $t_a$. Hence the constant term in the mixed identity drops out. As in \DLT{prime_score_conditions_projection_bound}, the coefficient of $\xi_a^2\Delta_{aN}$ in $2\langle W,Z_{aN}\rangle-\|Z_{aN}\|^2$ is at least
\[
 2(1/z-m)/(\nu_n z)-1/(\nu_n z^2)+2m/(\nu_n z)-1/z=K_{aN}
\]
for listed tests. For appended shifts it is $(m-zM^2)/(1-zM)^2\ge M/(1-zM)$ since $m\ge M$. The cross terms between different rows remain in \DHLdef{def:signed_row_sum}.
\end{proof}

\begin{definition}[Two directions]\label{def:signed_rows_two_directions}
Define $Z_0^*:=\sum_{a=(i,0)}Z_a$ and $Z_+^*:=Z-Z_0^*$. Let $V$ be the component of $Z_+^*$ perpendicular to the span of $Z_0^*$. For a direction $Y$ define $J(Y):=\langle W,Y\rangle^2/\|Y\|^2$ if $Y\ne0$ and $J(0):=0$.
\end{definition}

\begin{lemma}[Choice of two coefficients]\label{lem:signed_rows_choice_of_two_coefficients}
For arbitrary row vectors, $\mathcal Q(W)\ge P^{(8)}_{\lambda,\rho}+J(Z_0^*)+J(V)-\sum_a\xi_a^2g_a$. This lower bound is at least $P^{(8)}_{\lambda,\rho}+\mathcal E$.
\end{lemma}
\begin{proof}
For $Y$ in the span of $Z_0^*,Z_+^*$ maximize $2\langle W,Y\rangle-\|Y\|^2$. The span is also generated by the orthogonal pair $Z_0^*,V$. On each nonzero direction $D$ the maximizing scalar is $\langle W,D\rangle/\|D\|^2$, giving $J(D)$. A zero direction contributes zero. Thus $\|W\|^2\ge J(Z_0^*)+J(V)$. Insert this in the first identity in the proof of Lemma~\ref{lem:signed_rows_joint_square}. Taking $Y=Z$ gives at least the second bound by \DLT{short_group_projection_lower_differences} and the expansion of $\|Z\|^2$ in Lemma~\ref{lem:signed_rows_joint_square}. In particular a direction parallel to $Z_0^*$ contributes no additional square.
\end{proof}

\begin{lemma}[A sufficient signed estimate]\label{lem:sufficient_signed_row_estimate}
For $G\in[G_-,G_+]$ and $P\ge\mathcal Q(W)$, either $\mathcal E$ or $J(Z_0^*)+J(V)-\sum_a\xi_a^2g_a$ is a lower bound on $P-P^{(8)}_{\lambda,\rho}$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:signed_rows_joint_square} and~\ref{lem:signed_rows_choice_of_two_coefficients}, using $\|W-Z\|^2\ge0$. The two estimates use the same square, so one can take their maximum.
\end{proof}

\begin{lemma}[Required signed contributions]\label{lem:required_signed_row_contributions}
Under the hypotheses of Lemma~\ref{lem:sufficient_signed_row_estimate}, write $e_*$ for the larger lower bound there. The thresholds below suffice for $L/B<r$.
\end{lemma}
\begin{proof}
For $r\ge1$ the required inequality is $P>1-(r-1)B$. Let $p$ be the score floor in \DLT{finite_comparison_losses}. By \DLT{finite_score_mass_check} it suffices that
\[
 10^{17}e_*>10^{17}-p-(r-1)2654113160153627.
\]
Dividing the right side by $10^{17}$ gives the following strict thresholds for $e_*$.
\[
\begin{array}{c|rr}
 r&(1,0)&(1,1)\\ \hline
1.14&-.0002064392770471478&-.0000352359871009178\\
1.13& .0000589720389682149& .0002301753289144449\\
1.10& .0008552059870143030& .0010264092769605330\\
1& .0035093191471679300& .0036805224371141600
\end{array}
\]
Thus the displayed test at $r=1$ still calls for a positive contribution even with exact mixed identities. For primes the geometric enclosure, the comparison $P\ge\mathcal Q(W)$ and a suitable signed bound still require arithmetic estimates.
\end{proof}

\subsection{Limits of changing the selection lengths and prices}\label{subsec:selection_limits}

\begin{definition}[Variable lengths and prices]\label{def:selection_limits_variable_lengths_and_prices}
Fix $D_{36},T_{36}$ and the $778$ cutoff vectors of $Q_{36\mathrm b}$. In Definitions~\ref{def:short_group_projection_active_rows} and~\ref{def:short_group_projection_increments} allow arbitrary $q_J>0$ and $F_J\ge1$. Define $x_J:=q_JF_J$ and $\eta:=459/2000$.
\end{definition}

\begin{definition}[Minimum charge]\label{def:selection_limits_minimum_charge}
For each $J$ sum over the exterior intervals in column zero of \DHLdef{def:finite_score_exterior_intervals}. With $b_{13,\eta}$ from \DHLdef{def:extended_shifts_scaled_denominator}, define $c_J:=\sum_j\sum_{p_{Jj0}<i\le8192}d_{ij}/b_{13,\eta}(z_{ij})$.
\end{definition}

\begin{lemma}[Price relaxation]\label{lem:selection_limits_price_relaxation}
At their respective prices, the charges in Definitions~\ref{def:extended_shift_finite_score} and~\ref{def:extended_shifts_eight_group_comparison} are each at least $\sum_J c_J x_J$.
\end{lemma}
\begin{proof}
For $y>\eta$ write $s:=y/\eta-1$. The difference $b_{13,\eta}-b_{*,\eta}$ has value and slope zero at $\eta$. Its second derivative in $y$ is $s^{12}/y$ by the finite geometric sum. Below $\eta$ the two coincide. Lemmas~\ref{lem:extended_shifts_exterior_denominator} and~\ref{lem:extended_shifts_integral_bound} therefore bound both positive denominators above by $b_{13,\eta}$. Keep only column zero in \DHLdef{def:finite_score_exterior_charge}. Its multiplier is $x_J$, and all other charges are nonnegative.
\end{proof}

\begin{definition}[Stages]\label{def:selection_limits_stages}
Use the $35$ distinct positions in \DLT{short_group_projection_range_of_listed_test}, with value $v_t:=1/\nu_n$ at position $N_t$ for the retained test. In list I keep all $35$ and append $(319,5/11)$. In list II keep the first $30$ through $175$ and append $(\infty,3/5)$. Index stages by $1\le t\le m$.
\end{definition}

\begin{definition}[Available selections]\label{def:selection_limits_available_selections}
Let $S_{a0}^*:=A_a$ and $S_{at}^*:=\{J:i\le f_{Jr}+N_t\}$ with $f_{Jr}$ from \DHLdef{def:short_group_projection_permitted_degrees} at $\lambda=1$. At infinity take every $J$. Define $X_{at}^*:=\sum_{J\in S_{at}^*}x_J$.
\end{definition}

\begin{definition}[Coefficient bounds]\label{def:selection_limits_coefficient_bounds}
For $0\le\delta\le.095$ define $k_{a0}:=1-z_a$, $k_{at}:=v_t+\delta-z_a$ for $1\le t\le m$, $k_{a,m+1}:=0$ and $h_{at}:=k_{at}-k_{a,t+1}$. Allow nested projection sets containing $A_a$, each within $S_{at}^*$ at its assigned stage $t$, in nondecreasing stage order.
\end{definition}

\begin{definition}[Comparison class]\label{def:selection_limits_comparison_class}
For each projection increment indexed by $j$ at stage $t$ allow $0\le z_a^2 K_{aj}\le k_{at}$. Use $0\le g_a<U_a$ with $g_a\le\sum_j K_{aj}\Delta_{aj}$, where $\Delta_{aj}$ is as in \DHLdef{def:short_group_projection_increments}. Define $P_{\rm c}:=m_*+R-C+\sum_a E_a$ with $C\ge\sum_J c_Jx_J$.
\end{definition}

\begin{lemma}[Inclusion of the finite scores]\label{lem:selection_limits_inclusion_of_finite_scores}
At $\delta=0$ list I covers \DHLdef{def:finite_comparisons_eight_group_scores} and list II covers \DHLdef{def:extended_shifts_eight_group_comparison}.
\end{lemma}
\begin{proof}
The eight cutoffs agree entry by entry in $Q_{36\mathrm b}$ and $Q_{36\mathrm c}$. For list I send each original test to its position in \DLT{short_group_projection_range_of_listed_test}. At the tie $102$ the first ceiling is smaller, so this only raises the allowed coefficient. Lemmas~\ref{lem:short_group_projection_degree_inequalities} and~\ref{lem:short_group_projection_support_and_nesting} give containment. For all appended tests \DLT{finite_comparisons_sums_by_group} gives $z_a M<.035353$, so $z_a^2 K_{aj}\le .4149\cdot.035353/(1-.035353)<5/11-.4149$.

For list II the first $30$ positions agree by Lemma~\ref{lem:extended_shifts_band_range}. All later listed reciprocals are below $3/5$. The proof of Lemma~\ref{lem:extended_shifts_finite_loss} gives $z_a M<.300$, hence $z_a^2D_a(N)<.4149\cdot.300/.700<3/5-.4149$. Thus the larger coefficient in \DHLdef{def:extended_shifts_choice_on_each_increment} also fits the final stage. Apply Lemmas~\ref{lem:short_group_projection_lower_differences}, \ref{lem:extended_shifts_projection_bounds} and~\ref{lem:selection_limits_price_relaxation}.
\end{proof}

\begin{lemma}[Row bound independent of the prices]\label{lem:selection_limits_row_bound_independent_of_prices}
The short term plus $E_a$ is at most $d_a/(1+\sum_{t=0}^m h_{at}/X_{at}^*)$.
\end{lemma}
\begin{proof}
The $h_{at}$ are positive. Indeed $v_1+.095<1$, the retained reciprocals strictly decrease and the last value exceeds $.4149$. For a fixed row suppress $a$. By \DLT{short_group_projection_orthogonality_within_row} the sum of increments through stage $t$, multiplied by $(1-z)^2/z^2$, is at most $Y-H^2/X_t^*$. This follows by enlarging the last projection set to $S_t^*$, and also holds for an empty initial sequence. Summing the coefficient differences gives
\[
 (1-z)^2 g\le\sum_{t=1}^m h_t(Y-H^2/X_t^*)
 = k_1Y-H^2\sum_{t=1}^m h_t/X_t^*.
\]
Since $F_J\ge1$, we have $Y\le H\le X_0^*$. Thus $H(1-z)-k_1Y\ge h_0 H\ge h_0H^2/X_0^*$. By the identity of \DLT{numerical_bounds_row_optimization} the row contributes
\[
 \frac{dH^2}{H^2+H(1-z)-(1-z)^2g}\le\frac{d}{1+\sum_{t=0}^m h_t/X_t^*}.
\]
\end{proof}

\begin{definition}[Dual coefficients]\label{def:selection_limits_dual_coefficients}
For real $w_{at}$ define $U(w):=m_*+\sum_a d_a(1-\sum_{t=0}^m w_{at})^2$ and $D_J(w):=\sum_{a,t:J\in S_{at}^*}d_a w_{at}^2/h_{at}$, including stage zero.
\end{definition}

\begin{lemma}[A simultaneous upper bound]\label{lem:selection_limits_simultaneous_upper_bound}
If $D_J(w)\le c_J$ for every $J$, then $P_{\rm c}\le U(w)$ for every choice in \DHLdef{def:selection_limits_comparison_class}.
\end{lemma}
\begin{proof}
Apply Cauchy--Schwarz to $1=(1-\sum_t w_{at})+\sum_t w_{at}$ to obtain
\[
 \frac{1}{1+\sum_t h_{at}/X_{at}^*}
 \le (1-\sum_t w_{at})^2+\sum_t X_{at}^*w_{at}^2/h_{at}.
\]
Multiply by $d_a$ and sum. On substituting \DHLdef{def:selection_limits_available_selections} the last terms add to $\sum_J x_JD_J(w)\le C$. \DLT{selection_limits_row_bound_independent_of_prices} gives the result after cancellation.
\end{proof}

\begin{definition}[Reference masses]\label{def:selection_limits_reference_masses}
For list I take $\bar x_J:=10^{-26}\lfloor10^{26}q_J F_J\rfloor$ with \DHLdef{def:extended_shift_selections}. For list II use $Q_{36\mathrm c}$ and replace $q_J F_J$ inside the floor by $m_Jq_J F_J/100$. Let $\bar X_{at}$ be the mass of $S_{at}^*$ for these fixed values.
\end{definition}

\begin{definition}[Factors for list II]\label{def:selection_limits_second_list_factors}
In order of increasing $b_{J0}$, define $m_J:=200,125,98,120,132$ on $b_{J0}=6171$, $6172\le b_{J0}<6650$, $6650\le b_{J0}<7000$, $7000\le b_{J0}<7150$ and $7150\le b_{J0}$, respectively.
\end{definition}

\begin{definition}[Rational weights]\label{def:selection_limits_rational_weights}
For list I use $\delta=0$ and $s=.980$. For list II take $(\delta,s)$ equal to $(0,1.071)$, $(.005,1.076)$ or $(.095,1.196)$. Define $T:=10^{30}$ and $u_{at}:=\lfloor T h_{at}/\bar X_{at}\rfloor$.
\end{definition}

\begin{definition}[Normalization]\label{def:selection_limits_normalization}
For each row define $B_a:=T+\sum_{j=0}^m u_{aj}$. The dual weights are $w_{at}:=T^{-1}\lfloor T s u_{at}/B_a\rfloor$.
\end{definition}

\begin{lemma}[All selection inequalities]\label{lem:combined_selection_inequalities}
The four arrays of \DHLdef{def:selection_limits_normalization} have $D_J(w)<c_J$ for all $778$ selections.
\end{lemma}
\begin{proof}
For each group $r$ and stage $t$ enter $\bar x_J$ at the largest active degree allowed by \DHLdef{def:selection_limits_available_selections}. This is the smaller of the last active degree in \DLT{finite_comparisons_sums_by_group} and $f_{Jr}+N_t$, using $b_{Jr}$ instead of the latter at stage zero. At infinity use the last active degree. Sum down to $5646$. Each sum is positive since the reference masses are positive and the sets contain $A_a$. Apply the two floors in Definitions~\ref{def:selection_limits_rational_weights} and~\ref{def:selection_limits_normalization}.

For each $r,t$ form prefix sums from $5646$ of $\lceil10^{60}d_a w_{at}^2/h_{at}\rceil$. Read each prefix at the same endpoint used for entering $\bar x_J$ and sum these readings over $r,t$ to obtain $D_J^+$. For $c_J^-$ sum $\lfloor10^{60}d_{ij}/b_{13,\eta}(z_{ij})\rfloor$ from $8192$ down to $p_{Jj0}+1$ in each column and add the columns. These integers give $10^{60}D_J(w)\le D_J^+$ and $0<c_J^-\le10^{60}c_J$. In table order the maxima of $\lceil10^{12}D_J^+/c_J^-\rceil$ on four consecutive blocks are
\[
\begin{array}{cr|rrrr}
\text{list}&1000\delta&1\text{--}200&201\text{--}400&401\text{--}600&601\text{--}778\\ \hline
\mathrm I&0&954936829153&959360644821&998962136203&968946818694\\
\mathrm{II}&0&554236052219&780391777501&989774970278&998565548283\\
\mathrm{II}&5&551985573306&777176529778&988157881664&999258301179\\
\mathrm{II}&95&516547569175&726053037712&967495200888&999499785438
\end{array}
\]
All entries are below $10^{12}$.
\end{proof}

\begin{lemma}[Upper bounds on the finite scores]\label{lem:selection_limits_upper_bounds_on_finite_scores}
For $\delta=0$ we have $P_{\rm c}\le.99697037453289333$ in list I and $P_{\rm c}\le.99718563034076235$ in list II.
\end{lemma}
\begin{proof}
For each row form $W_a:=\lceil10^{60}d_a(1-\sum_t w_{at})^2\rceil$. The following entries are $\lceil10^{-43}\sum_i W_{(i,r)}\rceil$, with columns in the order of \DLT{combined_selection_inequalities}.
\[
\begin{array}{r|rrrr}
r&\mathrm I,0&\mathrm{II},0&\mathrm{II},5&\mathrm{II},95\\ \hline
0&27371013133917262&27389837039216913&27400927252982159&27650752868039045\\
1&294158396194383&295752262528986&296046026418775&302613079709254\\
2&61842771747175&62600447712190&62754917780937&66348304186578\\
3&8296336432866&8473780683711&8516717559152&9579504284066\\
4&249676453667&258351714480&260198275027&307771100123\\
5&1918197145&2021395114&2040559647&2559935341\\
6&11846656340077&11997011503087&12029473110297&12795959733036\\
7&4724873356452&4738428671449&4741505382581&4810906407767
\end{array}
\]
Before rounding by group compute $p:=\lceil10^{17}m_*+10^{-43}\sum_a W_a\rceil$ using \DLT{finite_score_mass_check}. This gives
\[
\begin{array}{rrrr}
99697037453289333&99718563034076235&99730181822718880&99992114644045515.
\end{array}
\]
By Lemmas~\ref{lem:selection_limits_simultaneous_upper_bound} and~\ref{lem:combined_selection_inequalities}, $10^{17}P_{\rm c}\le10^{17}U(w)\le p$ in each column.
\end{proof}

\begin{lemma}[Lower bounds on the finite ratio]\label{lem:selection_limits_lower_bounds_on_finite_ratio}
At $\delta=0$, the finite ratio $(G-P_{\rm c})/B$ exceeds $1.11414831562537$ in list I and $1.10603804319612$ in list II.
\end{lemma}
\begin{proof}
Take $G\in[G_-,G_+]$ as in \DHLdef{def:finite_score_budget_and_loss}. From Lemmas~\ref{lem:finite_score_mass_check} and~\ref{lem:selection_limits_upper_bounds_on_finite_scores}, $0<10^{17}B\le b:=2654113160153628$ and $10^{17}P_{\rm c}\le p<10^{17}$. The positive numerator $1-P_{\rm c}$ gives
\[
 \frac{G-P_{\rm c}}B=1+\frac{1-P_{\rm c}}B\ge1+\frac{10^{17}-p}{b}.
\]
The table gives $q$ and the remainder $D:=10^{14}(10^{17}-p)-(q-10^{14})b$ in each case.
\[
\begin{array}{cr|rr}
\text{list}&1000\delta&q&D\\ \hline
\mathrm I&0&111414831562537&247569790565764\\
\mathrm{II}&0&110603804319612&403456066647664\\
\mathrm{II}&5&110166038936542&1684677536925624\\
\mathrm{II}&95&100297099463311&194930890457692
\end{array}
\]
Thus $D>0$ gives the strict lower bound $q/10^{14}$. The calculation uses only the lower bound on the charge, so it allows all three secondary charges to vanish.
\end{proof}

\begin{lemma}[Necessary coefficient gain]\label{lem:selection_limits_necessary_coefficient_gain}
In list II a ratio below $1.10$ or $1$ requires $z_a^2K_{aj}>v_t-z_a+\delta$ somewhere for $\delta=.005$ or $.095$, respectively, if only the coefficient caps are relaxed.
\end{lemma}
\begin{proof}
Retain the sets, nonnegativity, recovery rule and charge inequality of Definitions~\ref{def:selection_limits_coefficient_bounds} and~\ref{def:selection_limits_comparison_class}, allowing the upper bounds on coefficients to vary. If every excess is at most $.005$, the third row of \DLT{selection_limits_lower_bounds_on_finite_ratio} gives a ratio above $1.10166038936542$. If every excess is at most $.095$, the last row gives a ratio above $1.00297099463311$. Both arguments allow arbitrary positive lengths and all $F_J\ge1$.
\end{proof}

\begin{lemma}[Later product masses]\label{lem:selection_limits_later_product_masses}
If only later product coefficients increase in list II, ratios below $1.10$ and $1$ require $z_aM>.31421$ and $z_aM>.40302$ somewhere, respectively.
\end{lemma}
\begin{proof}
In the final stage $v_t=3/5$. With $\theta:=z_a M<1$, the product coefficient satisfies $z_a^2 K=z_a\theta/(1-\theta)$. Therefore
\[
 z_a^2 K>3/5+\delta-z_a\quad\Longleftrightarrow\quad
 \theta>1-\frac{z_a}{3/5+\delta}.
\]
Apply \DLT{selection_limits_necessary_coefficient_gain} and $z_a\le.4149$. The lower thresholds are at least $1901/6050$ and $2801/6950$, respectively. The argument allows all later projection sets to use every selection. It bounds the specified finite recovery formula only. An additional positive signed term in Lemma~\ref{lem:extended_shifts_signed_bound} lies outside that formula.
\end{proof}

\subsection{Product integrals for all eight groups}\label{subsec:group_integrals}

\begin{definition}[Long product sums]\label{def:group_integrals_long_product_sums}
Use the bands of \DHLdef{def:extended_shifts_band_assignment}. For $d=7,9$, $228\le n\le552$ and $.281<z\le.4149$ define $M^*_{n,d}(z)$ by the sum and rounding of \DHLdef{def:cell_integration_product_masses}, with the same signed bounds at these $z$.
\end{definition}

\begin{lemma}[Disjoint lower sums]\label{lem:group_integrals_disjoint_lower_sums}
The integral of $L_z^2$ over the assigned cells through order $d$ at shifts at least $n$ is at least $M^*_{n,d}(z)$.
\end{lemma}
\begin{proof}
For two factors use \DLT{cell_integration_two_factors}, since $.4149<.42$. For each higher order use \DHLdef{def:cell_integration_product_cells}. The lower and upper lines in \DLT{cell_integration_rational_bounds} apply at every argument. In particular the empty block still contributes $z$ and the full block contributes zero since $0<z<1$. Thus the affine bounds and the Cauchy--Schwarz argument of \DLT{integrated_cell_bound} apply throughout the enlarged range.

For an eligible block $A$ use the shift at $k=\lfloor2000c_A\rfloor$. This is the minimum over its bands by Lemma~\ref{lem:extended_shifts_band_range}. Take the maximum of these shifts once per cell, even when several blocks attain it. Cells in each ordered simplex have disjoint interiors and the different orders lie in separate simplexes. Rounding down therefore gives the claim.
\end{proof}

\begin{definition}[Modified coefficients]\label{def:group_integrals_modified_coefficients}
For case $3$ replace $M_n^-$ by $M^*_{n,d}$ in \DHLdef{def:extended_shifts_two_coefficients}. Apply \DHLdef{def:extended_shifts_choice_on_each_increment}, writing $K^*_{an,d}$ for the result. Keep the sets and increments of Definitions~\ref{def:extended_shifts_row_sets} and~\ref{def:extended_shifts_increments}.
\end{definition}

\begin{definition}[Modified scores]\label{def:group_integrals_modified_scores}
Use \DHLdef{def:extended_shifts_eight_group_comparison} with $K^*_{an,d}$, writing $g^*_{a,d}$ and $E^*_{a,d}$ for the row terms. Define $P^*_{552,d}:=m_*+R-C+\sum_a E^*_{a,d}$ and $L^*_{552,d}:=G-P^*_{552,d}$.
\end{definition}

\begin{lemma}[Product bounds]\label{lem:group_integrals_product_bounds}
On active rows, $z_a M^*_{n,7}(z_a)<.183$ and $z_a M^*_{n,9}(z_a)<.193$.
\end{lemma}
\begin{proof}
The sums are nonnegative and nonincreasing in $n$, so use $n=228$. Enumerate positive bins in increasing order as in \DLT{nine_factor_comparison_numerical_product_masses}. Of those cells the numbers with shift at least $228$, for $p=3,\ldots,9$, are
\[
 42581,\quad 5258376,\quad 25693127,\quad 16622319,\quad 29268605,\quad 46291513,\quad 23735440.
\]
For each order and exact shift sum the endpoint triples of that lemma. For row $a$, take the grid interval starting at $\lfloor pNz_a\rfloor/(pN)$ and evaluate with $v=pNz_a-\lfloor pNz_a\rfloor$. For two factors sum $\lfloor 10^{27}\cdot8000/((2k+1)(3999-2k))\rfloor$ over $906\le k<1000$ and divide by $10^{27}$. Indeed $n_{905}=227$ and $n_{906}=230$.

At $a=(7168,0)$ the separate floors in units of $10^{-13}$ for $p=2,\ldots,9$ are
\[
\begin{array}{rrrr}
1885566609917&1093542893402&382412152853&1044973212193\\
389344381103&272650336377&195675389685&94315587950.
\end{array}
\]
Use the sums at $27$ places for all $10976$ rows in Lemma~\ref{lem:extended_shifts_finite_loss}. Taking the largest product with $z_a$ and rounding up to ten places gives $.1824686749$ and $.1929476612$ in order.
\end{proof}

\begin{lemma}[Eight row sums]\label{lem:group_integrals_eight_row_sums}
For $d=7,9$ one has $0\le g^*_{a,d}<.815 U_a$ and $g^*_{a,d}\le\sum_n K^*_{an,d}\Delta_{an}$ on every active row.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:group_integrals_product_bounds} and~\ref{lem:extended_shifts_finite_loss} all coefficients are nonnegative. Now apply the lower differences in Lemma~\ref{lem:extended_shifts_projection_bounds}.

For each group $r$ enter the two rounded values of $q_JF_J$ at $\min(K_r,f_{Jr})$. Their descending sums starting at $\max(5646,i-n)$ give $X^-_{an}$ and $X^+_{an}$ because $i\le K_r$. Compute $H_a,Y_a^-$ as in Lemma~\ref{lem:extended_shifts_finite_loss}. At each $n$ multiply the positive part of the lower difference by the chosen coefficient and round down at $27$ places. At $n=228,260$ in group zero the product coefficient is strictly larger in $1000,1145$ rows for $d=7$ and $1031,1177$ rows for $d=9$, respectively.

For each $d$ the columns below give $\lceil10^8\max_i(g^*_{a,d}/U_a)\rceil$ and $\sum_i\lfloor10^{21}E^*_{a,d}\rfloor$ on the active rows of $r$. Compute the first column before dividing for the second.
\[
\begin{array}{r|rr|rr}
 &\multicolumn{2}{c|}{d=7}&\multicolumn{2}{c}{d=9}\\
 r&\text{ceiling}&\text{sum}&\text{ceiling}&\text{sum}\\ \hline
0&78728769&5764438797714075242&78728769&5768100391599424669\\
1&78728769&147795865569766426&78728769&147927228357540278\\
2&78728769&83174948926784216&78728769&83240358647703741\\
3&79585159&24047509320159557&79589146&24065958962761596\\
4&79585159&1082439069156551&79589146&1083353142388513\\
5&79585159&11926459799643&79589146&11937865638041\\
6&81460984&19360122231317441&81460984&19371780089916674\\
7&81460984&1752804589886175&81460984&1753899352679301
\end{array}
\]
All ceilings are below $81500000$.
\end{proof}

\begin{lemma}[Two finite losses]\label{lem:group_integrals_two_finite_losses}
One has $10^{17}L^*_{552,7}\le3001283667934325$ and $10^{17}L^*_{552,9}\le3000894618520614$.
\end{lemma}
\begin{proof}
The sums of the two recovery columns in Lemma~\ref{lem:group_integrals_eight_row_sums} are $6041664413880945251$ and $6045554908018052813$. For either total $s$ use
\[
 10^{17}P^*_{552,d}\ge99048663050831209+\lfloor s/10^4\rfloor
\]
by Lemma~\ref{lem:extended_shifts_finite_loss}. The lower bounds are $99652829492219303$ and $99653218541633014$. For the loss bounds $l$ subtract these from $102654113160153628$ by \DLT{finite_score_mass_check}. The respective pairs $(q,2654113160153627q-10^{14}l)$ are
\[
 (113080471209472,465402017554944),\quad(113065812851285,1203041504360695).
\]
Both differences are positive, so each loss divided by $B$ is below $q/10^{14}$.
\end{proof}

\begin{definition}[Signed form for the product sums]\label{def:group_integrals_signed_form_for_product_sums}
Use \DHLdef{def:extended_shifts_signed_comparison} with $g^*_{a,d}$ in place of $g_a$. Write $\xi^*_{a,d}$ for the resulting maximizer and $\mathcal Q^*_{552,d}$ for the form.
\end{definition}

\begin{lemma}[Signed remainder]\label{lem:group_integrals_signed_remainder}
If $P\ge\mathcal Q^*_{552,d}(W)$, then $P-P^*_{552,d}\ge 2\langle W,Z\rangle-\|Z\|^2-\sum_a(\xi^*_{a,d})^2g^*_{a,d}$ for all $Z$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:group_integrals_eight_row_sums} gives $g^*_{a,d}<U_a$. As in Lemma~\ref{lem:extended_shifts_signed_bound}, the row identity of \DLT{numerical_bounds_row_optimization} gives
\[
 \mathcal Q^*_{552,d}(W)-P^*_{552,d}=\|W\|^2-\sum_a(\xi^*_{a,d})^2g^*_{a,d}.
\]
Use $\|W-Z\|^2\ge0$. The squared norm includes all terms between rows.
\end{proof}

\subsection{Product cells meeting the boundary}\label{subsec:boundary_cells}

\begin{definition}[Additional cells]\label{def:additional_boundary_cells}
Use the meshes of \DHLdef{def:cell_integration_product_cells} through order nine and meshes $88,72$ at orders ten and eleven, respectively. Allow $0\le a_1\le\cdots\le a_p$ and $1\le l:=N-\sum_j a_j<p$. Keep only positive coordinates $\alpha_j$.
\end{definition}

\begin{lemma}[Integrability at a face]\label{lem:boundary_cells_integrability_at_face}
For $2\le p\le11$ and $z>0$, the integral of $L_z^2$ against $\mu_p$ is finite.
\end{lemma}
\begin{proof}
In \DHLdef{def:disjoint_shifts_lift} pair each subset missing the first coordinate with its union with that coordinate. The two signs are opposite and the positive part is $1$-Lipschitz. Consequently
\[
 |L_z|\le 2^{p-1}\alpha_1/z,\qquad
 \alpha_1^2\le\prod_{j<p}\alpha_j^{2/(p-1)}.
\]
On the ordered simplex $1/\alpha_p\le p$. The integral is at most
\[
 \frac{p4^{p-1}}{z^2}\prod_{j<p}\int_0^1 t^{-1+2/(p-1)}\mathrm d t<\infty.
\]
In particular the part with $\alpha_1<\epsilon$ tends to zero as $\epsilon$ decreases to zero.
\end{proof}

\begin{definition}[Three extensions]\label{def:boundary_cells_three_extensions}
Start with $M^*_{n,9}(z)$ of Definition~\ref{def:group_integrals_long_product_sums}. For $j=1$ add order ten. For $j=2$ add orders ten and eleven. For $j=3$ include both orders and also the cells with $a_1=0$ at orders three through nine.
\end{definition}

\begin{definition}[Mass of an extension]\label{def:boundary_cells_mass_of_extension}
For $230\le n\le552$ denote the three sums by $M_{n}^{[j]}(z)$. For each added order use \DLT{integrated_cell_bound} and the assignment of Lemma~\ref{lem:group_integrals_disjoint_lower_sums}. Round down at $27$ places for each added order and exact shift separately.
\end{definition}

\begin{lemma}[Lower masses]\label{lem:boundary_cells_lower_masses}
The extended sums are lower bounds for the integrals of $L_z^2$ on the respective unions at shifts at least $n$.
\end{lemma}
\begin{proof}
For the initial mass apply Lemma~\ref{lem:group_integrals_disjoint_lower_sums}. On a new cell the product $D_a=\prod_i(a_i+\xi_i)$ is positive almost everywhere, even for several zero bins. By \DLT{boundary_cells_integrability_at_face}, $L_z/\sqrt{D_a}$ is square integrable for the uniform slice measure. Cauchy--Schwarz with $\sqrt{D_a}$ gives the same lower bound as in \DLT{integrated_cell_bound}. In that proof the expansion of $D_a$ requires only nonnegative bin indices, and each $a_i+l/p$ is positive. The slice density in \DLT{cell_integration_partial_sums_on_slice} follows by conditioning on the sum of $p$ uniform variables, also at orders ten and eleven. Thus the same interpolation and tie divisor apply. The added cells at the old orders have a zero bin, whereas the original cells there have none. The remaining additions have distinct orders.
\end{proof}

\begin{lemma}[Product denominators]\label{lem:boundary_cells_product_denominators}
For every active row, $0\le z_a M_n^{[j]}(z_a)<.199$.
\end{lemma}
\begin{proof}
Take $n=230$ by monotonicity. For each $l$ enumerate the bins in \DHLdef{def:additional_boundary_cells}, taking the next bin from its predecessor through the floor of the remaining average. At orders three through nine fix the first bin at zero. For each eligible block take the shift at its first band and retain the maximum once per cell. The added counts at orders three through eleven are
\[
\begin{array}{rrrrr}
95&40548&876468&2153405&7569733\\
19875984&17945115&15106839&5444065&
\end{array}
\]
Sum the triples and interpolate as in Lemma~\ref{lem:group_integrals_product_bounds}. At $z=1717/5000$ the separate floors of the added masses in units of $10^{-13}$ are
\[
\begin{array}{rrrrr}
8060903&19711778&424486667&2823181730&7361635759\\
12778665895&18930477373&66826449604&33538268804&
\end{array}
\]
Use the sums at $27$ places and the levels of \DHLdef{def:finite_score_levels}. Over the $10976$ rows the ceilings of $10^{10}\max_a z_aM_{230}^{[j]}(z_a)$ are $1953900860,1966104379,1982194655$, respectively.
\end{proof}

\begin{definition}[Tests on the enlarged union]\label{def:boundary_cells_tests_on_enlarged_union}
Write $R:={\bf1}_{\Omega}L_z$ for an assigned union in \DLT{boundary_cells_lower_masses}. Define $R_\epsilon:=R{\bf1}_{\alpha_1\ge\epsilon}$ and use \DHLdef{def:ordered_slices_one_variable_averages} for their values at integers, with $0<\epsilon<1/4$.
\end{definition}

\begin{lemma}[Smallest factor]\label{lem:boundary_cells_smallest_factor}
For each fixed $z$ one has $\mathcal A_x((R[m]-R_\epsilon[m])^2)\ll_z\epsilon^{1/5}$ uniformly for large $x$.
\end{lemma}
\begin{proof}
Fix the order $p$, write $u_q:=\log_x q$ for a prime $q$ and set $\beta:=2/(p-1)$. The proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} gives $\sum_{q\le Y}(\log q)/q=\log Y+O(1)$ for $Y\ge2$. Thus $\sum_{u_q\le v}u_q/q\ll v$ for all $v>0$, since the sum is empty for $x^v<2$. On $v/2<u_q\le v$ the sum of $u_q^\beta/q$ is $O_p(v^\beta)$. Summing the geometric series gives the same bound on $0<u_q\le v$.

Order the prime factors as $q_1<\cdots<q_p$. For fixed first $p-1$ factors, $u_{q_p}\ge1/p$ lies in an interval of length $h_x$ by \DHLdef{def:ordered_slices_one_variable_averages}. The same prime estimate bounds the reciprocal sum there by $O_p(h_x+1/\log x)=O_p(h_x)$. On the discarded part $u_{q_1}<2\epsilon$ and all $u_{q_i}\le2$. By the proof of \DLT{boundary_cells_integrability_at_face},
\[
 |R[m]|^2\le 4^{p-1}z^{-2}\prod_{i<p}u_{q_i}^{\beta}.
\]
After summing the last factor drop the ordering and coprimality restrictions on the others. The first contributes $O_p(\epsilon^\beta)$ and each remaining factor contributes $O_p(1)$. Divide by $h_x$ and use $\beta\ge1/5$ for $p\le11$.
\end{proof}

\begin{lemma}[One-variable limits]\label{lem:boundary_cells_one_variable_limits}
Lemma~\ref{lem:ordered_slices_local_mixed_averages} also holds when the pairs $(R[m],R)$ are adjoined. In particular $\langle L_z,R\rangle_1=\|R\|_{[1]}^2\ge M_n^{[j]}(z)$ on the corresponding union.
\end{lemma}
\begin{proof}
First use $R_\epsilon$. The proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} applies since the orders are bounded, every factor has size at least $\epsilon$ on this support, and the extra cut is a linear inequality after clearing the total. Thus the truncated discrete squared norms converge and are bounded in the limit by $\|R\|_{[1]}^2$, finite by \DLT{boundary_cells_integrability_at_face}. \DLT{boundary_cells_smallest_factor} and the triangle inequality bound the untruncated discrete norms as well. Cauchy--Schwarz now bounds the limiting upper error of truncating either entry by $O_z(\epsilon^{1/10})$ for a fixed other entry. The continuous error tends to zero by \DLT{boundary_cells_integrability_at_face}. Let $\epsilon$ decrease to zero. Finally square the indicator and apply \DLT{boundary_cells_lower_masses}.
\end{proof}

\begin{definition}[Two selections]\label{def:boundary_cells_two_selections}
For $v=0$ use \DHLdef{def:large_prime_cutoff_selections}. For $v=1$ apply its transformation once more to those data with the multipliers below. Use $t:=\min(11,\lfloor(7168-b_{J0})/50\rfloor)$, starting at zero in each line.
\end{definition}

\begin{definition}[Multipliers]\label{def:boundary_cells_multipliers}
Use the two sequences
\[
\begin{aligned}
 l_t&:=(1017,1003,1003,999,1001,982,983,982,973,996,962,983)_t,\\
 k_t&:=(999,998,1000,1003,1005,1007,1006,1012,1015,998,1061,1054)_t.
\end{aligned}
\]
\end{definition}

\begin{definition}[Exterior contribution]\label{def:boundary_cells_exterior_contribution}
In \DHLdef{def:finite_score_exterior_charge} take $\delta=0,1$ and $c_{ij0}:=1/(p(z_{ij})-\delta A(z_{ij}))$ from Definitions~\ref{def:series_exterior_price_comparison}, \ref{def:extended_shifts_first_exterior_price} and~\ref{def:cutoff_for_two_large_prime_factors}. Write $C_{v,\delta}$ for the sum and $R_v$ for \DHLdef{def:finite_score_short_contribution}.
\end{definition}

\begin{lemma}[Exterior bound]\label{lem:boundary_cells_exterior_bound}
At each exterior level $y$, $p(y)-\delta A(y)>0$ and $B_x^*Q(D^{(\delta)},D^{(\delta)})\le1/(p(y)-\delta A(y))+o(1)$.
\end{lemma}
\begin{proof}
For $y\le\eta$ the denominator equals $y$. Otherwise let $s:=y/\eta-1$ and $u:=(y-\eta)/(y+\eta)$. Bounding the truncated logarithm in \DHLdef{def:series_exterior_price_comparison} by $2u/(1-u^2)$ gives
\[
 p(y)\ge 2y-\eta-\frac{2yu}{1-u^2}=y-\eta s^2/2.
\]
The proof of Lemma~\ref{lem:large_prime_cutoff_exterior_diagonal} gives $A(y)\le\eta s^3/8$ and $s<1/2$. This proves positivity. The same proof bounds $H_{D^{(\delta)}(y)}/B_x^*$ below by $b_{*,\eta}(y)-\delta A(y)+o(1)$. Use Lemma~\ref{lem:extended_shifts_integral_bound} and invert by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}.
\end{proof}

\begin{lemma}[Two ordinary contributions]\label{lem:boundary_cells_two_ordinary_contributions}
We have $m_*+R_1-C_{1,0}\ge.99049403468351447$.
\end{lemma}
\begin{proof}
At scale $10^{17}$ the lower bounds for $R_v$ and upper bounds for $C_{v,\delta}$ are
\[
\begin{array}{c|rrr}
v&R_v&C_{v,0}&C_{v,1}\\ \hline
0&27646237232434742&541584010475111&541595485573351\\
1&27646912717524813&542412939823675&542424562758773
\end{array}
\]
For $v=0$ use the selections of Lemma~\ref{lem:large_prime_cutoff_cost_at_prices}. For $v=1$ multiply the integer lengths by $l_t$, divide by $1000$ and take floors. The sum and minimum are $371084216489342416741$ and $5133$. Replace $s_{J0}$ by $\min(k_t s_{J0},4000000s_{J1})$ and scale the other prices by $1000$. Thus the three successive ratios are still bounded by $4000,2,100$.

For both selections use the downward sums of the lengths at $b_{Jr}$ and round each short term down to $54$ places. For the exterior sums round $c_{ijd}d_{ij}$ up at $54$ places. For each $J,d$ sum these terms by prefix differences over the prescribed intervals, multiply by $q_JS_J/s_{Jd}$ and round up at $54$ places. For $\delta=0$ the ceilings by column at scale $10^{17}$ are
\[
\begin{array}{c|rrrr}
0&532294554413715&3599129193672&5281107859597&409219008129\\
1&533102742988302&3609771088703&5290590007671&409835739000.
\end{array}
\]
Only column zero changes for $\delta=1$. Sum before rounding outwards. For the claim use
\[
 71944903690650309+27646912717524813-542412939823675=99049403468351447.
\]
\end{proof}

\begin{definition}[Projection positions]\label{def:boundary_cells_projection_positions}
Take the listed positions in \DHLdef{def:large_prime_cutoff_listed_positions} through $227$, followed by all distinct $n_k\ge230$ in increasing order. Use \DHLdef{def:short_group_projection_sets} with $\lambda=1$, $\rho=0,1$ and \DHLdef{def:short_group_projection_increments} on this list.
\end{definition}

\begin{definition}[Coefficients]\label{def:boundary_cells_coefficients}
For $n\le260$ use the listed option $C_a^\circ(n)$ of \DHLdef{def:large_prime_cutoff_available_coefficients}. For $n\ge230$ allow $M/(1-z_a M)$ with $M:=M_n^{[j]}(z_a)$. Let $K_{an}$ be the largest available value, using the listed test at equality.
\end{definition}

\begin{definition}[Finite scores]\label{def:boundary_cells_finite_scores}
Use \DHLdef{def:short_group_projection_rounded_recovery} with these coefficients and the chosen prices. Write $P_{j,v,\delta,\rho}:=m_*+R_v-C_{v,\delta}+\sum_a E_a$ and $L_{j,v,\delta,\rho}:=G-P_{j,v,\delta,\rho}$.
\end{definition}

\begin{lemma}[One test per increment]\label{lem:boundary_cells_one_test_per_increment}
For either $\rho$, $0\le g_a\le\sum_n K_{an}\Delta_{an}$ on each active row.
\end{lemma}
\begin{proof}
There are $37$ listed positions through $227$. At $906\le k\le999$ the only repeated value is $260$, occurring for $915\le k\le933$ by \DHLdef{def:extended_shifts_band_assignment}. This gives $37+94-18=113$ positions. The list is a subsequence of \DHLdef{def:large_prime_cutoff_projection_positions}. Recompute each difference from its predecessor on this subsequence. The projection sets are nested by Lemma~\ref{lem:large_prime_cutoff_choice_at_each_position}, and a listed test at the least $m\ge n$ is used only on $S_{an}\subseteq S_{am}$. Hence \DLT{short_group_projection_orthogonality_within_row} gives orthogonal increments within the row. The listed coefficients are positive and \DLT{boundary_cells_product_denominators} bounds the product denominators away from zero. The lower differences of \DLT{short_group_projection_lower_differences} therefore apply with the chosen coefficient once per increment.
\end{proof}

\begin{lemma}[Recovery sums]\label{lem:boundary_cells_recovery_sums}
In the five cases below $g_a<.814 U_a$ throughout. For $(j,v,\rho)=(3,1,0)$ the recovery is at least $.006052625375685964621$.
\end{lemma}
\begin{proof}
For each $r$ accumulate downward the integer lengths and $\lfloor10^{26}q_J/F_J\rfloor$ at $b_{Jr}$. At each position accumulate $q_JF_J$ rounded both ways at $26$ places at the endpoints in Lemma~\ref{lem:large_prime_cutoff_joint_sums}. Use the positive parts of the lower differences and round each product down at $27$ places. For $j=3$, $\rho=0$ the product coefficient is larger on $991$ and $1194$ rows of group zero at $230$ and $260$, respectively.

Write $c:=\lceil10^8\max_a g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{21}E_{(i,r)}\rfloor$. Evaluate $c$ first, then divide for the recovery. With $s:=\sum_r s_r$ the sums are
\[
\begin{array}{c|rrr}
(j,v,\rho)&c&s_0&s\\ \hline
(1,0,0)&81382429&5772031022276860023&6049773338492899270\\
(2,0,0)&81382429&5772344742547840606&6050104813822806203\\
(3,0,0)&81382429&5772851776014975570&6050643125165064611\\
(3,1,0)&81382886&5774880803211743143&6052625375685964621\\
(3,1,1)&81382886&5558720506558967794&5831845733418265750
\end{array}
\]
The recovery is at least $s/10^{21}$ in each case.
\end{proof}

\begin{lemma}[Finite losses]\label{lem:boundary_cells_finite_losses}
We have $10^{17}L_{3,1,0,0}\le2999447154233585$.
\end{lemma}
\begin{proof}
Let $r_v,c_{v,\delta}$ be the integers in the proof of \DLT{boundary_cells_two_ordinary_contributions}. For each row in \DLT{boundary_cells_recovery_sums} define
\[
 p:=71944903690650309+r_v-c_{v,\delta}+\lfloor s/10^4\rfloor,
 \qquad l:=102654113160153628-p.
\]
By \DLT{finite_score_mass_check} these bound $10^{17}P_{j,v,\delta,\rho}$ below and $10^{17}L_{j,v,\delta,\rho}$ above. Addition gives
\[
\begin{array}{c|rr}
(j,v,\delta,\rho)&p&l\\ \hline
(1,0,0,0)&99654534246459229&2999578913694399\\
(2,0,0,0)&99654567393992220&2999545766161408\\
(3,0,0,0)&99654621225126446&2999491935027182\\
(3,1,0,0)&99654666005920043&2999447154233585\\
(3,1,1,0)&99654654382984945&2999458777168683\\
(3,1,0,1)&99632588041693273&3021525118460355\\
(3,1,1,1)&99632576418758175&3021536741395453
\end{array}
\]
With $b:=2654113160153627$ the following integer differences are positive.
\[
\begin{array}{c|rr}
(j,v,\delta,\rho)&q&bq-10^{14}l\\ \hline
(1,0,0,0)&113016240555500&706367819798500\\
(2,0,0,0)&113014991643680&2472950043627360\\
(3,0,0,0)&113012963428190&1436512982545130\\
(3,1,0,0)&113011276205721&2056718016300067\\
(3,1,1,0)&113011714127331&473382199479537\\
(3,1,0,1)&113843115803151&914918650678677\\
(3,1,1,1)&113843553724762&1985695994011774
\end{array}
\]
Since $10^{17}B\ge b$, the corresponding loss divided by $B$ is less than $q/10^{14}$ in each case.
\end{proof}

\begin{definition}[Quadratic form]\label{def:boundary_cells_quadratic_form}
For each comparison in \DLT{boundary_cells_finite_losses} use \DHLdef{def:extended_shifts_signed_comparison} with the corresponding $q_J,F_J,U_a,g_a$ and charge $C_{v,\delta}$. Denote the resulting form by $\mathcal Q_{j,v,\delta,\rho}$.
\end{definition}

\begin{lemma}[Signed difference]\label{lem:boundary_cells_signed_difference}
For $P\ge\mathcal Q_{j,v,\delta,\rho}(W)$ we have $P-P_{j,v,\delta,\rho}\ge2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for every $Z$.
\end{lemma}
\begin{proof}
The inequality $g_a<U_a$ from \DLT{boundary_cells_recovery_sums} makes the maximizing coefficient $\xi_a$ well defined. By \DLT{numerical_bounds_row_optimization}, each active row satisfies
\[
 \frac{d_a U_a}{1+U_a}+E_a
 =d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2+g_a\xi_a^2.
\]
Sum and subtract from the quadratic form. The difference is $\|W\|^2-\sum_a\xi_a^2g_a$. Apply $\|W-Z\|^2\ge0$. In particular, taking $Z=\sum_a Z_a$ retains all terms $-2\langle Z_a,Z_b\rangle$ for $a<b$ in the lower bound. \DLT{boundary_cells_one_variable_limits} controls one-variable averages and leaves the shifted products to be estimated.
\end{proof}

\subsection{Restricting the early factor tests}\label{subsec:early_factor_tests}

\begin{definition}[Two lists of thresholds]\label{def:early_factor_tests_two_lists_of_thresholds}
Use $H:=2000$ and the bands of \DHLdef{def:extended_shifts_band_assignment}. In list I take $(n,a)=(n_k,k)$ for $840\le k\le885$. In list II use every $2\le n\le157$ with $a:=H\max(.42,.41968+4hn)$.
\end{definition}

\begin{definition}[Parent test]\label{def:early_factor_tests_parent_test}
Take the first row $m$ in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} with $n_{H u_m}\ge n$. Use its parameters $b_m,c_m,l_m,t_m$, its ceiling $\nu_m$ and its multiplier $\chi_m$ from \DHLdef{def:factorization_weights_multiplier} with $A_{36\mathrm b}$ of Definition~\ref{def:quadratic_exterior_price_comparison}.
\end{definition}

\begin{definition}[Restricted test]\label{def:early_factor_tests_restricted_test}
Keep the prime value one. On composites let $\chi_{m,a}$ equal $\chi_m$ unless a proper nonempty block has sum in $[a/H,1-a/H]$, in which case set it to zero. Write $U:=H u_m$ and $w_j:=\min(1,j+1-a)$ for $\lfloor a\rfloor\le j<U$.
\end{definition}

\begin{lemma}[Range of each restriction]\label{lem:early_factor_tests_range_of_each_restriction}
For both lists, $840\le a\le U$ and $n=\lfloor(a/H-.41968)/(4h)\rfloor$.
\end{lemma}
\begin{proof}
Through $k=885$ the first argument of the minimum in \DHLdef{def:extended_shifts_band_assignment} is at most $157$, so it determines $n_k$. These integers increase strictly and end at $157$. This gives the assertion for list I. For list II the choice of $m$ gives $U/H\ge.41968+4hn$, and $U\ge841$. At the lower endpoint $.42$ the floor is $2$, which covers the only application of the maximum with a strict increase. In particular, for every smaller block size $s\in[a/H,1/2]$, the same floor at $s$ is at least $n$. This uses the actual endpoint in list II, without rounding it down to a band edge.
\end{proof}

\begin{definition}[Integer bins]\label{def:early_factor_tests_integer_bins}
Write $F(r):=f_m(\lfloor r/20\rfloor)$ and $G(i,l):=g_m(\lfloor i/20\rfloor,\lfloor l/20\rfloor)$ in the notation of \DHLdef{def:factorization_weights}. Define $B_j:=H(1-F(j))^2/((j+1)(H-j-1))$.
\end{definition}

\begin{lemma}[Two factors]\label{lem:early_factor_tests_two_factors}
The removed squared mass at order two is at least $\sum_{j=\lfloor a\rfloor}^{U-1} w_j B_j$.
\end{lemma}
\begin{proof}
For $\max(a,j)<H\alpha_1<j+1$ the smaller factor is at least $.42>b_m$ and below $u_m$. The unique bipartition gives value $1-F(j)$ in the parent test. The new test vanishes there. The interval has length $w_j/H$ and $1/(t(1-t))$ decreases up to $1/2$. Its value at $(j+1)/H$ gives the bound.
\end{proof}

\begin{definition}[Rectangles for three factors]\label{def:early_factor_tests_rectangles_for_three_factors}
Use the coordinates $x:=H\alpha_1$, $s:=H\min(\alpha_3,1-\alpha_3)$ with $i<x<i+1$, $\max(j,a)<s<j+1$ for integers $i\ge Hb_m$. Use $q=j$ for $H\alpha_3=s$ and $q=H-j-1$ for $H\alpha_3=H-s$.
\end{definition}

\begin{definition}[Retained rectangles]\label{def:early_factor_tests_retained_rectangles}
Let $l:=H-q-i-2$ and $r:=l+2$. Require $i+1\le l$, $r\le q$ and $\lfloor l/20\rfloor=\lfloor(r-1)/20\rfloor$. For $q=H-j-1$ omit rectangles with $i<Ht_m$ and $l<2Hb_m<r$.
\end{definition}

\begin{definition}[Three-factor values]\label{def:early_three_factor_values}
Use $e=1$ if $q=j$, $i<Hl_m$ and $q<Hc_m$, or if $q=H-j-1$, $i<Ht_m$ and $r\le2Hb_m$. Otherwise use $e=0$. Define $V:=1-F(i)-F(l)-F(j)-eG(i,l)$.
\end{definition}

\begin{definition}[Mass for a unit interval]\label{def:early_factor_tests_mass_for_unit_interval}
For both choices of $q$ and the retained $i$ of \DHLdef{def:early_factor_tests_retained_rectangles} let $T_j$ be the sum of $10^{-18}\lfloor10^{18}HV^2/((i+1)r(q+1))\rfloor$.
\end{definition}

\begin{lemma}[Three factors]\label{lem:early_factor_tests_three_factors}
The removed squared mass at order three is at least $\sum_{j=\lfloor a\rfloor}^{U-1}w_j T_j$.
\end{lemma}
\begin{proof}
On each rectangle $l<H\alpha_2<r$ and $q<H\alpha_3<q+1$. Thus the coordinates are ordered, and the first exceeds $b_m$. For $q=j$ all three coordinates are below $u_m$. For $q=H-j-1$ the first two sum to $s/H<u_m$ and the last exceeds $1-u_m$. Hence the parent retains the rectangle, whereas the new test discards it by the partition separating the last factor.

The three bipartitions have smaller sides $\alpha_1,\alpha_2,s/H$. Their bins are fixed by \DHLdef{def:early_factor_tests_retained_rectangles}. The only three-block partition has the two smallest sizes $\alpha_1,\alpha_2$. All parameter boundaries are integral in the scaled variables. For $q=j$ only the first alternative in \DHLdef{def:factorization_weights_two_and_three_blocks} is possible, since $\alpha_3<u_m$. Otherwise only the second is possible since $c_m<1-u_m$. The omitted crossing intervals ensure that its truth value is constant. Thus the parent value is exactly $V$.

The absolute Jacobian from $(x,s)$ to $(\alpha_1,\alpha_2)$ is $H^{-2}$. The density is at least $H^3/((i+1)r(q+1))$. Multiply by the area $w_j$, the Jacobian and $V^2$. Rounding the coefficient down and summing over disjoint rectangles proves the result.
\end{proof}

\begin{definition}[Reduced ceilings]\label{def:early_factor_tests_reduced_ceilings}
For $d=2,3$ set $S_d:=\sum_{j=\lfloor a\rfloor}^{U-1}w_j(B_j+{\bf1}_{d=3}T_j)$ and $v_n:=10^9\nu_m-\lfloor10^9 S_d\rfloor$. Use the chosen list and $d$ throughout each comparison.
\end{definition}

\begin{lemma}[Norm and local products]\label{lem:early_factor_tests_norm_and_local_products}
The squared norm of $\chi_{m,a}$ is at most $10^{-9}v_n$. The test also satisfies the local limit of Lemma~\ref{lem:ordered_slices_local_mixed_averages}.
\end{lemma}
\begin{proof}
Start with Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Subtract the mass in Lemma~\ref{lem:early_factor_tests_two_factors} and, for $d=3$, that in Lemma~\ref{lem:early_factor_tests_three_factors}. The two orders are disjoint. All coordinates on the support remain bounded away from zero. The proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} applies since the extra cuts use finitely many linear inequalities on each simplex.
\end{proof}

\begin{definition}[First separating partition]\label{def:early_factor_tests_first_separating_partition}
On each composite simplex order the bipartitions by the binary mask of the side omitting the last index. Let $R_\pi$ equal $\chi_m$ where $\pi$ is the first partition whose smaller side has size at least $a/H$, and zero elsewhere. All $R_\pi$ vanish at the prime atom.
\end{definition}

\begin{lemma}[Removed part]\label{lem:early_factor_tests_removed_part}
One has $\chi_m-\chi_{m,a}=\sum_\pi R_\pi$. On the support of each summand the smaller side has size in $[a/H,u_m)$ up to null boundaries.
\end{lemma}
\begin{proof}
If $\chi_m$ is nonzero, each smaller side has size below $u_m$. On a composite point with at least one side meeting the new lower threshold, exactly one summand takes that value. All other points contribute zero to the difference. In particular the summands have disjoint supports. Only finitely many orders occur by Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}.
\end{proof}

\begin{lemma}[Numerical ceilings]\label{lem:early_factor_tests_numerical_ceilings}
All the $v_n$ are positive and at most $1538126000$.
\end{lemma}
\begin{proof}
For each $n$ use the first available row by \DLT{short_group_projection_range_of_listed_test}, in particular row $100$ at the tie at $102$. List the integers $j$ from $\lfloor a\rfloor$ through $U-1$. For each $q$ enumerate $i$ from $Hb_m$ through $\lfloor(H-q-3)/2\rfloor$ by $i+1\le l$, applying the remaining restrictions in \DHLdef{def:early_factor_tests_retained_rectangles}. For example at $n=2$ one has $m=1$, $a=840$ and $U=841$. The two choices of $q$ give $247$ and $95$ rectangles. The floors at scale $10^{18}$ for $B_{840}$ and the two parts of $T_{840}$ are
\[
 233458127111505,\qquad684340731851985,\qquad66248288697072.
\]
Keep $B_j$ exact, multiply by the indicated widths before the final floor in \DHLdef{def:early_factor_tests_reduced_ceilings}, and sum the resulting integers. In the table $v_2$ denotes the value at position two.
\[
\begin{array}{cc|rrr}
\text{list}&d&v_2&\sum_n v_n&\sum_n n v_n\\ \hline
\mathrm I&2&1132428542&59895866518&5017745389649\\
\mathrm I&3&1131677953&59876871939&5016722204056\\
\mathrm{II}&2&1132428542&203390773798&17001021815502\\
\mathrm{II}&3&1131677953&203262549637&16993216475891
\end{array}
\]
The smallest entry over all positions and choices is $1131677953$. The upper bound follows already from $S_d\ge0$ and Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}.
\end{proof}

\begin{definition}[New increments]\label{def:early_factor_tests_increments}
In \DHLdef{def:boundary_cells_projection_positions} replace the positions through $157$ by list $b\in\{\mathrm I,\mathrm{II}\}$. At each replacement use $K_{an}:=10^9/(v_n z_a^2)-1/z_a$. Keep all later coefficients of \DHLdef{def:boundary_cells_coefficients} with $j=3$.
\end{definition}

\begin{definition}[Scores for restricted tests]\label{def:restricted_early_factor_scores}
Use selection $v=1$ of \DHLdef{def:boundary_cells_two_selections} and recompute $g_a,E_a$ by \DHLdef{def:short_group_projection_rounded_recovery}. Define $P'_{b,d,\delta,\rho}:=m_*+R_1-C_{1,\delta}+\sum_a E_a$ and $L'_{b,d,\delta,\rho}:=G-P'_{b,d,\delta,\rho}$.
\end{definition}

\begin{lemma}[Disjoint projection increments]\label{lem:early_factor_tests_disjoint_projection_increments}
For both lists and either $\rho$ one has $0\le g_a\le\sum_n K_{an}\Delta_{an}$.
\end{lemma}
\begin{proof}
The sets for consecutive integer shifts are nested by Lemmas~\ref{lem:short_group_projection_endpoint_test} and~\ref{lem:short_group_projection_support_and_nesting}. Take successive differences from zero on the new list. \DLT{short_group_projection_orthogonality_within_row} gives squared norms of orthogonal increments. Inserting a position splits an increment into two perpendicular components, and the old increment is omitted. The early coefficients are positive since $1.538126\cdot.4149<1$ by Lemma~\ref{lem:early_factor_tests_numerical_ceilings}. The remaining coefficients satisfy \DLT{boundary_cells_one_test_per_increment}. Apply the rounded lower differences of \DLT{short_group_projection_lower_differences} once per component. This uses orthogonality in the selection variable even when two tests have overlapping support on factorizations.
\end{proof}

\begin{definition}[Mixed residual]\label{def:early_factor_tests_mixed_residual}
Fix a row $A=(i,r)$, its $\sigma_A$, and a real $\xi$. For any test $T$ in the common inner product space with prime value $T_*$ define
\[
 D_J(T):=\langle W_J,T\rangle-\xi t_A(J)(T_*/z_A-\langle\sigma_A,T\rangle).
\]
\end{definition}

\begin{lemma}[Reduction to the removed terms]\label{lem:early_factor_tests_reduction_to_removed_terms}
Whenever $D_J(\chi_m)$ is constant on $S_{A,n_{H u_m}}$, $D_J(\chi_{m,a})+\sum_\pi D_J(R_\pi)$ is constant on $S_{An}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:early_factor_tests_range_of_each_restriction}, $n\le n_{H u_m}$. The sets in \DHLdef{def:short_group_projection_sets} are nested for either choice of $\rho$. Restrict the given equality to the smaller set and use the linearity of $D_J$ in Lemma~\ref{lem:early_factor_tests_removed_part}. Each removed term has prime value zero, so its residual is $\langle W_J,R_\pi\rangle+\xi t_A(J)\langle\sigma_A,R_\pi\rangle$. Thus once the parent identity holds, constancy for the restricted test is equivalent to constancy for the sum of these residuals.
\end{proof}

\begin{lemma}[Recovered masses]\label{lem:early_factor_tests_recovered_masses}
For the five choices below $g_a<.815U_a$ on every active row.
\end{lemma}
\begin{proof}
List I contributes $46$ early positions and list II contributes $156$. There are $84$ further positions in each case by \DLT{boundary_cells_one_test_per_increment}. The lengths and cutoffs have not changed, so retain the downward sums for $H_a$ and $Y_a^-$ of \DLT{boundary_cells_recovery_sums}. For each new $n$ accumulate $q_JF_J$ rounded both ways to $26$ places at the smaller of $K_r$ and $f_{Jr}+n$. For $\rho=1$ take also the minimum with the applicable endpoints from \DHLdef{def:short_group_projection_sets}. Use the resulting downward sums for $X^-_{an},X^+_{an}$.

Multiply the positive part of each lower difference in \DLT{short_group_projection_lower_differences} by its coefficient and round down at $27$ places before adding. Compute $c:=\lceil10^8\max_a(g_a/U_a)\rceil$ first. For $s_r:=\sum_i\lfloor10^{21}E_{(i,r)}\rfloor$ the resulting integers are
\[
\begin{array}{c|rrr}
 (b,d,\rho)&c&s_0&\sum_r s_r\\ \hline
 (\mathrm I,2,0)&81390223&5778534184462301047&6056453410677562885\\
 (\mathrm I,3,0)&81413834&5784529888781599928&6062738484717020807\\
 (\mathrm{II},2,0)&81397125&5783388524683265113&6061536956640860763\\
 (\mathrm{II},3,0)&81442938&5794801219569390398&6073494164340496636\\
 (\mathrm{II},3,1)&81442938&5578011027106950008&5852070911577362255
\end{array}
\]
All five ceilings are below $81500000$.
\end{proof}

\begin{lemma}[Finite loss]\label{lem:early_factor_tests_finite_loss}
For list II, $10^{17}L'_{\mathrm{II},3,0,0}\le2997360275368132$.
\end{lemma}
\begin{proof}
Define $p_0:=99049403468351447$ and $p_1:=99049391845416349$ using \DLT{boundary_cells_two_ordinary_contributions}. With $s$ the last column in Lemma~\ref{lem:early_factor_tests_recovered_masses}, define $p:=p_\delta+\lfloor s/10^4\rfloor$ and $l:=102654113160153628-p$. These bound the score below and loss above at scale $10^{17}$ by \DLT{finite_score_mass_check}. In particular
\[
 99049403468351447+\lfloor6073494164340496636/10^4\rfloor=99656752884785496.
\]
For $D:=2654113160153627q-10^{14}l$ the integer comparisons give
\[
\begin{array}{c|rrr}
 (b,d,\delta,\rho)&l&q&D\\ \hline
(\mathrm I,2,0,0)&2999064350734425&112996853177159&2380875487405693\\
(\mathrm I,3,0,0)&2998435843330479&112973172671995&2122552280575865\\
(\mathrm{II},2,0,0)&2998555996138095&112977699713623&1960652584760621\\
(\mathrm{II},3,0,0)&2997360275368132&112932648101359&2239714307479093\\
(\mathrm{II},3,1,0)&2997371898303230&112933086022969&656378490658563\\
(\mathrm{II},3,0,1)&3019502600644445&113766912653780&1191235062260060\\
(\mathrm{II},3,1,1)&3019514223579543&113767350575391&2262012405593157
\end{array}
\]
Each difference is positive, so $L'_{b,d,\delta,\rho}/B<q/10^{14}$ in every row.
\end{proof}

\begin{definition}[Signed form]\label{def:early_factor_tests_signed_form}
For each row of Lemma~\ref{lem:early_factor_tests_finite_loss} let $\mathcal Q'$ and $\xi_a$ be given by \DHLdef{def:extended_shifts_signed_comparison} with the data of \DHLdef{def:restricted_early_factor_scores} and charge $C_{1,\delta}$.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:early_factor_tests_signed_comparison}
If $P\ge\mathcal Q'(W)$, then $P-P'_{b,d,\delta,\rho}\ge2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for all $Z$.
\end{lemma}
\begin{proof}
Use $g_a<U_a$ by Lemma~\ref{lem:early_factor_tests_recovered_masses} in the row identity of \DLT{boundary_cells_signed_difference}. Summing gives $\mathcal Q'(W)-P'_{b,d,\delta,\rho}=\|W\|^2-\sum_a\xi_a^2g_a$. Apply $\|W-Z\|^2\ge0$, retaining the terms between rows. The threshold calculation in Lemma~\ref{lem:early_factor_tests_range_of_each_restriction} alone gives no shifted mixed identity.
\end{proof}

\subsection{Restricted tests with the second mass table}\label{subsec:mass_table_tests}

\begin{definition}[Two choices of lengths and prices]\label{def:masses_two_choices_of_lengths_and_prices}
Use the masses $D_{36\mathrm d}$, budget $B'$ and cutoffs of \DHLdef{def:radial_masses_and_selections}. For $v=0$ take $Q_{36\mathrm d}$ unchanged. For $v=1$ let $t:=\min(5,\lfloor(7168-b_{J0})/150\rfloor)$ and use the multipliers below.
\end{definition}

\begin{definition}[Length multipliers]\label{def:masses_length_multipliers}
For $v=1$ replace $q_J$ by $10^{-14}\lfloor10^{14}q_J l_t/1000\rfloor$, where $(l_0,\ldots,l_5):=(1002,996,996,997,996,999)$.
\end{definition}

\begin{definition}[Price multipliers]\label{def:masses_price_multipliers}
Starting at $t=0$ define the rows $(u_{dt})_t$ for $d=1,2,3$ by $(930,914,938,1024,997,1000)$, $(1196,1139,1087,1053,837,956)$ and $(916,873,878,970,999,1025)$, respectively.
\end{definition}

\begin{definition}[Ordered prices]\label{def:masses_ordered_prices}
For $v=1$ let $(c_1,c_2,c_3):=(4000,2,100)$ and $s^*_{J0}:=1000s_{J0}$. For $d=1,2,3$ in turn define $s^*_{Jd}:=\max(u_{dt}s_{Jd},\lceil s^*_{J,d-1}/c_d\rceil)$. Replace $s$ by $s^*$ and recompute $S_J,F_J$.
\end{definition}

\begin{lemma}[Selection bounds]\label{lem:masses_selection_bounds}
Both choices have positive lengths, $s_{J,d-1}\le c_ds_{Jd}$ and $q_JS_J<10^{13}\min_d s_{Jd}$.
\end{lemma}
\begin{proof}
For $v=0$ compare adjacent entries in each of the $778$ rows and apply Lemma~\ref{lem:radial_masses_short_and_exterior_terms}. For $v=1$ the order follows from the ceiling. Applying Definitions~\ref{def:masses_length_multipliers} and~\ref{def:masses_ordered_prices} to those rows gives
\[
10^{14}\min_J q_J=5345,\qquad 10^{14}\sum_J q_J=295691076818073225900.
\]
The largest ratio $q_JS_J/\min_d s_{Jd}$ is
\[
 \frac{9157276784339611099743267501}{4100000000000000}<10^{13}.
\]
\end{proof}

\begin{definition}[Ordinary contribution]\label{def:masses_ordinary_contribution}
Use $R_v,C_{v,\delta}$ of \DHLdef{def:boundary_cells_exterior_contribution} at these masses and selections. Define $A_{v,\delta}:=m'_*+R_v-C_{v,\delta}$ for $\delta\in\{0,1\}$.
\end{definition}

\begin{lemma}[Bounds before projection]\label{lem:masses_bounds_before_projection}
For the integers $a_{v,\delta}$ below we have $a_{v,\delta}-1<10^{24}A_{v,\delta}<a_{v,\delta}+4$.
\end{lemma}
\begin{proof}
Accumulate $H_{ir}$ downwards as in \DLT{finite_score_contribution_before_projection}. Round each short term down at $54$ places. For each $J,d$ sum the upward rounded interval entries over $j$ before multiplying by $q_JS_J/s_{Jd}$ and rounding up again at $54$ places. Use $1/(p-\delta A)$ for $d=0$ by \DLT{boundary_cells_exterior_bound}. The floors at scale $10^{24}$ give
\[
\begin{array}{c|rrr}
 v & \widehat R_v & \widehat C_{v,0} & \widehat C_{v,1}\\ \hline
 0&272597981501531932237163&5445184326179892865785&5445292109173612181801\\
 1&272591910321903229135973&5438139284125231912881&5438247279793094953748
\end{array}
\]
Define $a_{v,\delta}:=723685744390118596671616+\widehat R_v-\widehat C_{v,\delta}$. By \DLT{masses_selection_bounds} the error bounds in Lemma~\ref{lem:radial_masses_short_and_exterior_terms} still apply, since the same intervals occur and there are fewer final roundings. The charge floor costs less than one unit on the lower side. The positive floors and both rounding errors cost less than four on the upper side.
\end{proof}

\begin{definition}[Projection at each degree]\label{def:masses_projection_at_each_degree}
Use list II with $d=3$ in \DHLdef{def:early_factor_tests_increments}. For $\rho=0,1$ use the sets of \DHLdef{def:short_group_projection_sets} and form $U_a,g_a,E_a$ as in \DHLdef{def:short_group_projection_rounded_recovery} for the choice $v$. Write $a=(i,r)$.
\end{definition}

\begin{definition}[Group totals]\label{def:masses_group_totals}
Over the active rows let $s_{v,\rho,r}:=\sum_i\lfloor10^{28}E_{(i,r)}\rfloor$, $s_{v,\rho}:=\sum_r s_{v,\rho,r}$ and $c_{v,\rho}:=\lceil10^8\max_a g_a/U_a\rceil$.
\end{definition}

\begin{lemma}[Projection bound]\label{lem:masses_projection_bound}
For each of the four lists of increments, $0\le g_a<.816U_a$ and $g_a\le\sum_n K_{an}\Delta_{an}$ on every active row.
\end{lemma}
\begin{proof}
By \DLT{masses_selection_bounds} the active rows are the same $10976$ as in Lemma~\ref{lem:radial_masses_finite_score}. With masses $q_JF_J$, the projection onto constants on a set is its weighted mean. Its support is unchanged, so Lemma~\ref{lem:early_factor_tests_disjoint_projection_increments} applies to all $240$ differences.

For $X^\pm_{an}$ sum $q_JF_J$ rounded both ways at $26$ places over the sets in \DHLdef{def:short_group_projection_sets}. Round $q_J/F_J$ down at the same precision to form $Y_a^-$ on $A_a$, keeping $H_a$ exact. Starting from $w:=Y_a^-/(1-z_a)^2$ and $g_a:=0$, add $10^{-27}\lfloor10^{27}z_a^2 K_{an}(w-U_a^2/X_{an}^-)_+\rfloor$ to $g_a$ and replace $w$ by $U_a^2/X_{an}^+$ at each successive $n$. These are the differences of \DLT{short_group_projection_lower_differences}. Thus
\[
 (c_{0,0},c_{0,1},c_{1,0},c_{1,1})=(81502549,81502549,81504637,81504637).
\]
Each is less than $81600000$.
\end{proof}

\begin{lemma}[Recovered mass]\label{lem:masses_recovered_mass}
The four integers $s_{v,\rho}$ are given by the column sums below.
\end{lemma}
\begin{proof}
With $g_a$ from \DLT{masses_projection_bound}, add $\lfloor10^{28}d'_{ir}U_ag_a/((1+U_a)(U_a(1+U_a)-g_a))\rfloor$ at each active degree. The denominator is positive. Summing by group gives
\[
\begin{array}{c|rr}
(v,r)&s_{v,0,r}&s_{v,1,r}\\ \hline
(0,0)&57494261601478712761392600&55156357171041566371153533\\
(0,1)&1478254499419967565422354&1449137438623095229463981\\
(0,2)&835528599910296588871543&816356416898464942188195\\
(0,3)&246350988655253306608599&246315798277794273266811\\
(0,4)&11174605460681559403997&11172477621654371369457\\
(0,5)&124075410174275206700&124043511486813780566\\
(0,6)&192490942097331536401781&192478595308815399413846\\
(0,7)&18786668517547153673615&18785879258591898397027\\ \hline
\text{total}&60276971980949964746981189&57890727820541469299033416\\ \hline
(1,0)&57498059138521259618258058&55153867523743485698484502\\
(1,1)&1478284346460648055722441&1449084611352393781711994\\
(1,2)&835303801160302258792281&816077383141970751483347\\
(1,3)&246231411560485579339198&246196030626849263266459\\
(1,4)&11168302216842294810688&11166162816774736636625\\
(1,5)&124005286190939419837&123973213448891379143\\
(1,6)&192434692468659416330921&192422280924530657336340\\
(1,7)&18788055297226374901796&18787261909822375753031\\ \hline
\text{total}&60280393752971614537575220&57887725227729276156051441
\end{array}
\]
\end{proof}

\begin{definition}[Finite scores]\label{def:masses_finite_scores}
Define $P^*_{v,\delta,\rho}:=A_{v,\delta}+\sum_a E_a$ and $L^*_{v,\delta,\rho}:=G'-P^*_{v,\delta,\rho}$ with $G'\in[G'_-,G'_+]$. Write $D_{v,\delta,\rho}:=10^{28}-10^4(a_{v,\delta}-1)-s_{v,\rho}$.
\end{definition}

\begin{lemma}[Score intervals]\label{lem:masses_score_intervals}
For $D:=D_{v,\delta,\rho}$ we have $D-60976<10^{28}(1-P^*_{v,\delta,\rho})<D$.
\end{lemma}
\begin{proof}
By \DLT{masses_recovered_mass}, the sum of the $10976$ floors differs from $10^{28}\sum_a E_a$ by less than $10976$. The interval in \DLT{masses_bounds_before_projection} contributes width $5\cdot10^4$ in these units. Adding the endpoints and subtracting from $10^{28}$ gives the stated interval. In particular
\[
\begin{aligned}
 10^{28}P^*_{1,0,0}&>10^4\cdot990839515427896593894707+60280393752971614537575220\\
 &=9968675548031937553484645220.
\end{aligned}
\]
\end{proof}

\begin{lemma}[Finite ratios]\label{lem:masses_finite_ratios}
For the integers $q$ below we have $q<10^{20}(L^*_{v,\delta,\rho}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:radial_masses_budget}, $b<10^{24}B'<b+1$ with $b:=25946497296160978149240$. Divide the positive deficit in \DLT{masses_score_intervals} by $B'$. It suffices to compare $10^{20}(D-60976)$ with $10^4q(b+1)$ and $10^{20}D$ with $10^4(q+1)b$. Substitution gives
\[
\begin{array}{c|rr}
(v,\delta,\rho)&D&q\\ \hline
(0,0,0)&31337612364343674823088811&12077781446430675446\\
(0,1,0)&31338690194280867983248811&12078196851224968291\\
(0,0,1)&33723856524752170271036584&12997460173455445036\\
(0,1,1)&33724934354689363431196584&12997875578249737881\\
(1,0,0)&31324451968062446515354780&12072709318146455938\\
(1,1,0)&31325531924741076924024780&12073125542604926561\\
(1,0,1)&33717120493304784896878559&12994864049835945139\\
(1,1,1)&33718200449983415305548559&12995280274294415762
\end{array}
\]
The two smallest differences over these rows are
\[
\begin{aligned}
 \min(10^{20}(D-60976)-10^4q(b+1))&=64824396447859092828690000,\\
 \min(10^4(q+1)b-10^{20}D)&=20465597683254263363600000.
\end{aligned}
\]
Both are positive. Use $L^*/B'-1=(1-P^*)/B'$.
\end{proof}

\begin{definition}[Signed quadratic form]\label{def:masses_signed_quadratic_form}
Use \DHLdef{def:extended_shifts_signed_comparison} with the masses, lengths and prices of Definitions~\ref{def:masses_two_choices_of_lengths_and_prices}--\ref{def:masses_ordered_prices}, the charge $C_{v,\delta}$ and the increments of \DHLdef{def:masses_projection_at_each_degree}. Denote the form by $\mathcal Q^*_{v,\delta,\rho}$.
\end{definition}

\begin{lemma}[Comparison with primes]\label{lem:masses_comparison_with_primes}
If $P\ge\mathcal Q^*_{v,\delta,\rho}(W)$, then $P-P^*_{v,\delta,\rho}\ge 2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for every $Z$.
\end{lemma}
\begin{proof}
\DLT{masses_projection_bound} gives $g_a<U_a$. Apply the row identity of \DLT{boundary_cells_signed_difference} with $d'_{ir}$ and sum over the active rows. Subtraction gives $\mathcal Q^*_{v,\delta,\rho}(W)-P^*_{v,\delta,\rho}=\|W\|^2-\sum_a\xi_a^2g_a$. The result follows from $\|W-Z\|^2\ge0$. No term between distinct rows of $Z$ is discarded.
\end{proof}

\subsection{Enlarging the short intervals at fixed exterior endpoints}\label{subsec:extended_short_intervals}

\begin{definition}[Largest compatible degree]\label{def:extended_short_intervals_largest_compatible_degree}
Use $\widetilde T,\widetilde p$ of \DHLdef{def:extra_degree_exterior_endpoints}. For $r<8$ define $b^\circ_{Jr}$ as the minimum of $K_r$ and all $\widetilde T_{rjd}-\widetilde p_{Jjd}$ for $0\le j\le8$, $0\le d\le3$ with $\widetilde p_{Jjd}>K_j$.
\end{definition}

\begin{lemma}[Endpoint preservation]\label{lem:extended_short_intervals_endpoint_preservation}
Replacing $b$ by $b^\circ$ enlarges the short sets and leaves every $\widetilde p$ and $\widetilde S_{an}$ unchanged. Each new short set lies in every corresponding projection set.
\end{lemma}
\begin{proof}
If $\widetilde p_{Jjd}>K_j$, \DHLdef{def:finite_score_exterior_intervals} gives $b_{Jr}\le\widetilde T_{rjd}-\widetilde p_{Jjd}$. Thus $b_{Jr}\le b^\circ_{Jr}$ and each endpoint weakly decreases. It cannot fall below $K_j$. For an endpoint above $K_j$ each entry of the new minimum is at least the old endpoint, including $8192$. This proves equality, and shows that no larger short degree in any coordinate can preserve all endpoints.

\DHLdef{def:extra_degree_projection_sets} uses only these endpoints and the original $T$ in $\widetilde f_{Jr}$. Since $\widetilde T_{rj0}\le T_{rj0}+1$, we have $b^\circ_{Jr}\le\widetilde f_{Jr}+1$. Hence $b^\circ_{Jr}\ge i$ implies $J\in\widetilde S_{an}$ for all $n\ge2$. This also proves nesting with the initial short set.

For the $778$ rows of $Q_{36\mathrm d}$ compute the $36$ endpoints by taking minima over the eight columns, clipping each to $[K_j,8192]$. Take the minima in \DHLdef{def:extended_short_intervals_largest_compatible_degree} and subtract $b_{Jr}$. For $e_{Jr}:=b^\circ_{Jr}-b_{Jr}$ the counts and sums in each indicated column are
\[
\begin{array}{c|rrrr}
 r&\#\{J:e_{Jr}>0\}&\max_J e_{Jr}&\sum_J e_{Jr}&\max_J b^\circ_{Jr}\\ \hline
 0,1,2&0&0&0&7168\\
 3,4,5&355&10&2890&6932\\
 6,7&256&2&512&6918
\end{array}
\]
In particular, the number of active rows is unchanged.
\end{proof}

\begin{definition}[Two choices of weights]\label{def:extended_short_intervals_two_choices_of_weights}
For $v=0$ take the lengths and prices of \DHLdef{def:five_factor_endpoint_data}. For $v=1$ start again from $Q_{36\mathrm d}$ and apply the $v=1$ rule of Definitions~\ref{def:masses_two_choices_of_lengths_and_prices}--\ref{def:masses_ordered_prices} with the multipliers below. In both cases use $b^\circ$.
\end{definition}

\begin{definition}[Revised multipliers]\label{def:extended_short_intervals_multipliers}
Define $(l_0,\ldots,l_5):=(1009,1005,1014,1003,987,1001)$. Define $(u_{dt})_t$ for $d=1,2,3$ by $(965,951,977,1051,1004,1000)$, $(1203,1149,1103,1062,834,966)$ and $(919,883,890,977,999,1019)$, respectively.
\end{definition}

\begin{definition}[Finite comparison on the enlarged sets]\label{def:extended_short_interval_comparison}
Use \DHLdef{def:five_factor_endpoint_data} with \DHLdef{def:extended_short_intervals_two_choices_of_weights}. Recompute $R,C$ by Definitions~\ref{def:finite_score_short_contribution} and~\ref{def:extra_degree_charge} and all row quantities at $b^\circ$. Define $A_v^\circ:=m'_*+R-C$, $P_v^\circ:=A_v^\circ+\sum_a E_a$ and $L_v^\circ:=G'-P_v^\circ$.
\end{definition}

\begin{lemma}[Ordinary contribution]\label{lem:extended_short_intervals_ordinary_contribution}
For the two integers $a_v$ below we have $a_v-1<10^{24}A_v^\circ<a_v+4$.
\end{lemma}
\begin{proof}
For $v=0$ use \DLT{masses_selection_bounds}. For $v=1$ the three price inequalities follow from the maxima in \DHLdef{def:masses_ordered_prices}. Applying the floors for the lengths and these maxima to the $778$ selections gives
\[
 10^{14}\min_J q_J=5442,\qquad 10^{14}\sum_J q_J=296282449791940755604,
 \quad \max_{J,d}q_JS_J/s_{Jd}<10^{13}.
\]
Sum $q_J$ downwards from $b^\circ_{Jr}$ to obtain $H_{ir}$. Round each short term down at $54$ places. By Lemma~\ref{lem:extended_short_intervals_endpoint_preservation} the exterior intervals are unchanged. Use the two upper roundings in Lemma~\ref{lem:extra_degree_contribution_before_projection} at the chosen prices. Taking floors at $24$ places gives
\[
\begin{array}{c|rrr}
 v&\widehat R&\widehat C&a_v\\ \hline
 0&272594901909321745752891&5377896227658937848515&990902750071781404575992\\
 1&272659056052946141611455&5424580318748778353464&990920220124315959929607
\end{array}
\]
Here $a_v:=723685744390118596671616+\widehat R-\widehat C$ by Lemma~\ref{lem:radial_masses_budget}. The errors at $54$ places are below $10^{-33}$ by the same counts as in Lemma~\ref{lem:extra_degree_contribution_before_projection}. The charge floor costs less than one on the lower side and the two positive floors and rounding errors cost less than four on the upper side.
\end{proof}

\begin{lemma}[Recovery on the enlarged sets]\label{lem:extended_short_intervals_recovery_on_enlarged_sets}
In both cases $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}\Delta_{an}$ for every active row.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:extended_short_intervals_endpoint_preservation} for the inclusions in \DLT{short_group_projection_orthogonality_within_row}. By the lower bounds in \DLT{numerical_bounds_recovered_contributions}, enter $q_J$ and $10^{-26}\lfloor10^{26}q_J/F_J\rfloor$ at $b^\circ_{Jr}$ and sum downwards for $H_a,Y_a^-$. For $X_{an}^\pm$ sum the two roundings of $q_JF_J$ at $26$ places over $\widetilde f_{Jr}\ge i-n$. Apply \DLT{five_factor_endpoint_recovery} at all $325$ positions. For $c_{rv}:=\lceil10^8\max_i g_a/U_a\rceil$ and $s_{rv}:=\sum_i\lfloor10^{28}E_a\rfloor$ this gives
\[
\begin{array}{c|rr|rr}
 r&c_{r0}&c_{r1}&s_{r0}&s_{r1}\\ \hline
0&78944260&78944108&57390099324399305658930260&57224821680675080519191812\\
1&78944260&78944108&1477064463515383255714208&1473014278791507601922605\\
2&78944260&78944108&834281493970973029904413&833090805976174233756185\\
3&79758383&79752902&233717201478916265118163&233651995078503722394544\\
4&79758383&79752902&10681085952467622802521&10687610785654539491200\\
5&79758383&79752902&119655993992886388615&119837819746661020784\\
6&81643933&81643775&190040392706018626678786&189802767434936315034668\\
7&81643933&81643775&18551513690365089885833&18499658234768897395327
\end{array}
\]
The largest of the ceilings is $81643933<81700000$.
\end{proof}

\begin{lemma}[Net gain after projection]\label{lem:extended_short_intervals_net_gain_after_projection}
We have $P_0^\circ-P_+>.00000134522240891548$ and $P_1^\circ-P_0^\circ>.00000038340284345035$.
\end{lemma}
\begin{proof}
Sum the two columns of Lemma~\ref{lem:extended_short_intervals_recovery_on_enlarged_sets} to obtain
\[
 s_0:=60154555131707422435422799,\qquad s_1:=59983688634796372490207125.
\]
Each of the $3\cdot1523+3\cdot1287+2\cdot1273=10976$ floors in a column loses less than one unit. Thus Lemma~\ref{lem:extended_short_intervals_ordinary_contribution} gives
\[
 10^4(a_v-1)+s_v<10^{28}P_v^\circ<10^4(a_v+4)+s_v+10976.
\]
Define $d_v:=10^{28}-10^4(a_v+4)-s_v-10976$. Then $d_v<10^{28}(1-P_v^\circ)<d_v+60976$, where
\[
 d_0=30817944150478531804606225,\qquad d_1=30814110122044028213671899.
\]
In particular $P_1^\circ>.9969185889877955971786267125$. Using $d_+$ of \DLT{five_factor_endpoints_combined_deficit}, the lower bounds for the two gains in units of $10^{-28}$ are
\[
 d_+-d_0-60976=13452224089154896976514,\qquad
 d_0-d_1-60976=3834028434503590873350.
\]
Both comparisons include the decrease in the recovered contribution.
\end{proof}

\begin{lemma}[Ratios]\label{lem:extended_short_intervals_ratios}
For $q_0:=11877496911707742849$, $q_1:=11876019244648971540$ we have $q_v<10^{20}(L_v^\circ/B'-1)<q_v+1$.
\end{lemma}
\begin{proof}
With $b:=25946497296160978149240$ we have $b<10^{24}B'<b+1$ by Lemma~\ref{lem:radial_masses_budget}. For the $d_v$ of Lemma~\ref{lem:extended_short_intervals_net_gain_after_projection} the endpoint differences are
\[
\begin{array}{c|rr}
 v&10^{20}d_v-10^4 q_v(b+1)&10^4(q_v+1)b-10^{20}(d_v+60976)\\ \hline
0&17580080674784274723910000&235668517317708429340000000\\
1&65739439287767183988600000&187509173481396107788400000
\end{array}
\]
Both columns are positive. Divide using $L_v^\circ-B'=1-P_v^\circ$ to conclude.
\end{proof}

\begin{definition}[Signed form for the enlarged sets]\label{def:extended_short_interval_signed_form}
In \DHLdef{def:five_factor_endpoint_signed_form} use the data of \DHLdef{def:extended_short_interval_comparison}, including the new short sets, prices and inner product weights. Write $\mathcal Q_v^\circ,\mathcal R_v^\circ,Z_v^\circ$ for the form, remainder and sum of row images.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:extended_short_intervals_signed_comparison}
For every $W$, $\mathcal Q_v^\circ(W)\ge P_v^\circ+\mathcal R_v^\circ(W)+\|W-Z_v^\circ\|^2$.
\end{lemma}
\begin{proof}
The local tests and $K_{an}$ are unchanged, so the direction estimates of \DLT{five_factor_signed_inequality} hold. By Lemmas~\ref{lem:extended_short_intervals_endpoint_preservation} and~\ref{lem:short_group_projection_orthogonality_within_row} the successive projection differences are orthogonal within each row for the new weights. Lemma~\ref{lem:extended_short_intervals_recovery_on_enlarged_sets} gives $\sum_n K_{an}\Delta_{an}\ge g_a$ and $U_a(1+U_a)-g_a>0$. Apply the row identity of Lemma~\ref{lem:restricted_multipliers_signed_square} with $A_v^\circ$ as the ordinary contribution. Summing and expanding $\|W-Z_v^\circ\|^2$ as in \DLT{five_factor_endpoint_signed_comparison} retains every term between different rows in the signed remainder.
\end{proof}

\subsection{Endpoint calculations for the other finite comparisons}\label{subsec:comparison_endpoints}

\begin{lemma}[Original radial prices]\label{lem:comparison_endpoints_original_radial_prices}
For $L^{\rm r}_0,L^{\rm r}_1,L'$ in order, the ratio to $B'$ minus one lies strictly between $q/10^{20}$ and $(q+1)/10^{20}$ for the integers $q$ below.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:radial_masses_budget}, $b<10^{24}B'<b+1$ with $b:=25946497296160978149240$. Use $d=d_0,d_1$ from Lemma~\ref{lem:restricted_multipliers_radial_deficit} or $d$ from Lemma~\ref{lem:radial_masses_finite_score}. In each case the finite ratio minus one lies strictly between $d/(10^4(b+1))$ and $(d+60976)/(10^4b)$. Choose $q$ in the same order from
\[
 12022835480310850798,\quad12949337574684401718,\quad12224950804102773562.
\]
Over these three pairs the minimum differences are
\[
\begin{aligned}
 \min(10^{20}d-10^4q(b+1))&=36230424104343348335580000,\\
 \min(10^4(q+1)b-10^{20}(d+60976))&=2470267255127952427600000.
\end{aligned}
\]
Since both differences are positive the excess lies strictly between $q/10^{20}$ and $(q+1)/10^{20}$.
\end{proof}

\begin{lemma}[Five bounds with the original masses]\label{lem:original_mass_endpoint_bounds}
With $D_{36}$ the five indicated losses divided by $B$ are strictly below the corresponding $q/10^{14}$.
\end{lemma}
\begin{proof}
\DLT{finite_score_mass_check} gives $10^{17}B\ge b_0:=2654113160153627$. The indicated lemmas give $10^{17}$ times the finite loss at most $l$. Since $D:=qb_0-10^{14}l>0$, the corresponding ratio is below $q/10^{14}$.
\[
\begin{array}{c|rrr}
\text{Lemma}&l&q&D\\ \hline
\ref{lem:extended_shifts_finite_loss}&3001357979559000&113083271075951&1552300745124277\\
\ref{lem:extended_shift_finite_comparison}&3035282643797073&114361463157110&2507068037337970\\
\ref{lem:extended_factor_weights_finite_loss_bound}&3065479788515340&115499212111134&1929382437183018\\
\ref{lem:joint_prices_score}&3177496733509607&119719715843830&1188588740071410\\
\ref{lem:numerical_loss_bounds}&3178821271811661&119769620961741&2392171049384607
\end{array}
\]
For the first two rows these are the comparisons at $552$ and $260$, respectively. The third uses case $2$ and the last two use case $1$.
\end{proof}

\begin{lemma}[Other projections with the original masses]\label{lem:original_mass_endpoint_projections}
The indicated comparisons for $D_{36}$ have the finite upper bounds below.
\end{lemma}
\begin{proof}
For $D_{36}$, Lemma~\ref{lem:restricted_multipliers_original_mass_comparison} gives $1.12879022405921$. Read the columns in the order of choices in each cited lemma. The first row uses list II, with $1.12973172671995$ for list I. The prime comparisons of Lemmas~\ref{lem:early_factor_tests_signed_comparison} and~\ref{lem:sufficient_signed_row_estimate} retain the terms between rows.
\[
\begin{array}{c|rrr}
\text{Lemma}&\multicolumn{3}{c}{\text{Finite upper bounds}}\\ \hline
\ref{lem:early_factor_tests_finite_loss}&1.12932648101359&1.12933086022969&1.13767350575391\\
\ref{lem:boundary_cells_finite_losses}&1.13011276205721&1.13011714127331&1.13843553724762\\
\ref{lem:large_prime_cutoff_finite_losses_at_positions}&1.13019454879599&1.13019887231106&\\
\ref{lem:finite_comparisons_eight_group_ratios}&1.13222191125283&1.13867240072391&
\end{array}
\]
Each entry follows by applying the ratio bound in its row with the specified selections, without any claim about the prime score.
\end{proof}

\subsection{Vertex averages and joint pair floors}\label{subsec:pair_floors}

\begin{definition}[Nine parent tests]\label{def:pair_floors_nine_parent_tests}
For $2\le n\le61$ use the nine parents $m(n)$ of \DHLdef{def:restricted_multipliers_integer_thresholds}. Include row $60$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} in Definitions~\ref{def:five_factor_slices_first_eight_parents}--\ref{def:five_factor_cell_sums} at $m=61$. Define $N:=2000$ for order five.
\end{definition}

\begin{definition}[Vertex sum]\label{def:pair_floors_vertex_sum}
At orders $p=2,3,4$ use meshes $D=40000,10000,2000$, respectively, and the simplex regions of Lemma~\ref{lem:restricted_multipliers_simplex_regions}. Define $I_r^\circ$ by summing $\lceil10^7 D V v^2/(p d_a\prod_i(a_i+\omega_i))\rceil$ over all regions and their vertices $\omega$, with volume $V$ and interior value $v:=10^5\Psi_m$.
\end{definition}

\begin{lemma}[Averaging the density]\label{lem:pair_floors_averaging_density}
Before the cut the squared mass at orders two through four is at most $10^{-17}I_r^\circ$.
\end{lemma}
\begin{proof}
Each mesh is a multiple of $2000$, so the argument of Lemma~\ref{lem:restricted_multipliers_simplex_regions} fixes $v$ on the interior. The logarithm of $f(\xi):=1/\prod_i(a_i+\xi_i)$ is convex as a sum of negative logarithms. Hence $f$ is convex. If $\lambda_\omega$ are barycentric coordinates, then $f(\xi)\le\sum_\omega\lambda_\omega f(\omega)$. Each coordinate integrates to $V/p$ by affine symmetry. Multiply by $10^{-10}D v^2$, sum on the full fractional slice and divide by $d_a$ by symmetry within ties. Use the interior constant at the vertices as well. Upward rounding term by term proves the bound.
\end{proof}

\begin{definition}[Pair graph]\label{def:pair_floor_graph}
On the five-coordinate slice of \DHLdef{def:five_coordinate_slice_fraction}, join $i,j$ when $\xi_i+\xi_j>1$. Write $w_k(G)$ for $288$ times the volume of the region with the specified labelled graph $G$.
\end{definition}

\begin{lemma}[Volumes of pair graphs]\label{lem:pair_floor_graph_volumes}
For $k=2$ the weights of the empty graph, one edge, stars of sizes $2,3,4$ and a triangle are $2,1,1,2,4,3$ per graph. All other weights vanish.
\end{lemma}
\begin{proof}
Two disjoint edges would force the sum above two. For a pair of incident edges every further edge either contains their common vertex or closes a triangle. In the latter case no fourth edge can meet all three.

First measure volumes in units of $1/24$. For $j$ prescribed edges at a vertex, write its coordinate as $1-z$ and subtract $z$ from the $j$ neighboring coordinates. The remaining four variables sum to $1-(j-1)z$. For $j\ge2$ their upper bounds are automatic, so the mass is $4\int_0^{1/(j-1)}(1-(j-1)z)^3\mathrm d z=1/(j-1)$. For $j=1$ subtract the part above $1-z$ in the shifted coordinate to get $4\int_0^1(1-z^3)\mathrm d z=3$.

For a triangle use $j=2$. The sum $w$ of the two nonneighbors must be below $z$ for the third edge. Thus the mass is $24\int_0^{1/2}\int_w^{1-w}w(1-z-w)\mathrm d z\mathrm d w=1/4$. Subtracting strict supersets gives exact star masses $1/3,1/6,1/12$ in decreasing size. For a fixed edge subtract $2/3+6/6+6/12+3/4$ from $3$, leaving $1/12$. There are $5,20,30,10,10$ labelled stars with four, three, two and one edges, and triangles, respectively. Subtracting their masses from $11$ leaves $1/6$ for the empty graph. Multiply by twelve.
\end{proof}

\begin{lemma}[The other three slices]\label{lem:pair_floors_other_three_slices}
At $k=3$ take complements of the graphs at $k=2$ with the same weights. At $k=1,4$ only the empty, respectively complete, graph occurs, with weight $12$.
\end{lemma}
\begin{proof}
The map $\xi_i\mapsto1-\xi_i$ takes $k$ to $5-k$ with absolute determinant one in the first four coordinates. It reverses every pair comparison away from the null boundaries. At $k=1$ every pair has sum less than one and the simplex has volume $1/24$.
\end{proof}

\begin{definition}[Joint pair floors]\label{def:joint_pair_floors}
Use the cells of Definitions~\ref{def:five_factor_cells} and~\ref{def:five_factor_slices_admissible_pair_floors}. Define $p_{ij}:=a_i+a_j+{\bf1}_{ij\in E(G)}$ and $h(G):=\max_{i<j}p_{ij}-s$. Write $v_G$ for $10^5\Psi_m$ using these floors, zero if $s+h(G)\ge Nu$.
\end{definition}

\begin{lemma}[Consistent multipliers]\label{lem:pair_floors_consistent_multipliers}
Almost everywhere $h(G)\in\{0,1\}$ and $v_G$ is obtained by using the single floor $p_{ij}$ for every occurrence of pair $i,j$ in \DLT{five_factor_slices_partition_bounds}.
\end{lemma}
\begin{proof}
The largest bin sum is $s$. The fractional correction to each pair floor is exactly its edge indicator. For the ninth parent $3Nb=858\ge857=Nu$ and $Nc=836$. Thus the proof of \DLT{five_factor_coordinates} applies also there. In particular the parent vanishes if a pair reaches $u$, since its complement has size at least $3b$. Otherwise every singleton is below $u-b\le2b$. A triple complementary to a pair then exceeds $1-u>c$.

Hence in a partition into two singletons and a triple only the second test of \DHLdef{def:factorization_weights_two_and_three_blocks} can hold. In a partition into a singleton and two pairs only the first test can hold. All thresholds have integral scaled values and sorting commutes with taking floors. Subtract the five singleton and ten pair weights, the ten weights for two singletons and a triple, and the fifteen weights for a singleton and two pairs from $10^5$, using the entries of $A_{36\mathrm b}$ in their integer units. This is the actual multiplier on the graph region.
\end{proof}

\begin{definition}[Sums by maximal pair floor]\label{def:maximal_pair_floor_sums}
Define $J^e_{rks}$ by summing at $r,k,s$ over cells, for $e=0,1$,
\[
 \lceil\frac{10^7 N\sum_{G:h(G)=e} w_k(G)v_G^2}{288d_a\prod_i(a_i+{\bf1}_{i>5-k})}\rceil.
\]
\end{definition}

\begin{lemma}[Two upper bounds on the same integral]\label{lem:pair_floors_two_upper_bounds_on_same_integral}
At $r,k,s$ the order-five squared mass after the cut, in units of $10^{-17}$, is at most both $J_{rks}F_k(Nt_n-s)$ and $\sum_{e:s+e<Nt_n}J^e_{rks}$.
\end{lemma}
\begin{proof}
For the first bound apply \DLT{five_factor_slices_partial_cells} before summation over $k,s$. Its proof applies to row $60$ by the inequalities in \DLT{pair_floors_consistent_multipliers}. For the second, on the support every pair sum is below $t_n$, so its largest floor is below $Nt_n$. Integrate over the full regions of the remaining graphs. Their volumes are $w_k(G)/288$, and \DLT{pair_floors_consistent_multipliers} gives a constant squared value on each before the cut. Use the density bound and tie divisor in \DLT{five_factor_slices_partial_cells}. The graph regions are disjoint off null sets. Rounding up after summing the graphs at each cell and $e$ proves the second bound.
\end{proof}

\begin{definition}[Order-five bound]\label{def:pair_floors_order_five_bound}
For $2\le n\le61$ define $Y_n^\circ$ as the sum over $k,s$ of the smaller of the two bounds in \DLT{pair_floors_two_upper_bounds_on_same_integral}. Write $Z_r^\circ:=\sum_{n:m(n)=m}\lceil Y_n^\circ\rceil$ and $J_r^\circ:=\sum_{k,s}(J^0_{rks}+J^1_{rks})$.
\end{definition}

\begin{definition}[Revised ceilings]\label{def:pair_floors_ceilings}
For $2\le n\le61$ define $v_n^\circ:=10^9+\lceil10^{-8}(I_r^\circ+Y_n^\circ-\sum_{p=2}^4 A_{pn})\rceil$, using \DHLdef{def:restricted_multiplier_deduction_by_order}. For $62\le n\le260$ use $v_n^\circ:=v_n^+$.
\end{definition}

\begin{lemma}[Norm with joint floors]\label{lem:joint_pair_floor_norm}
We have $10^9\|\Phi_n\|_{[1]}^2\le v_n^\circ$ for $2\le n\le260$.
\end{lemma}
\begin{proof}
For $n\le61$ subtract the lower bound for the removed mass in Lemma~\ref{lem:restricted_multipliers_norm_after_cut} from the upper bound of \DLT{pair_floors_averaging_density}. Both concern the first three composite orders. The two meshes bound the same integrals. For the fifth order take the minimum separately at each $k,s$ by \DLT{pair_floors_two_upper_bounds_on_same_integral}. At order six or higher a triple and its complement both have size at least $3b\ge u$ on the rough support. Thus these orders vanish. Add the prime atom and round up. At the remaining positions use \DLT{five_factor_slices_combined_norm}.
\end{proof}

\begin{lemma}[Sixty improved ceilings]\label{lem:pair_floors_sixty_improved_ceilings}
At $2\le n\le61$ we have $17594\le v_n^+-v_n^\circ\le746149$.
\end{lemma}
\begin{proof}
For the vertex sum enumerate nondecreasing $a_i\ge Db$ of sum $D-k$, $1\le k<p$, as in \DLT{five_factor_early_position_gains}. For each proper block take its floor in Lemma~\ref{lem:restricted_multipliers_simplex_regions}. Skip a region if a block and its complement both have floor at least $Du$. Otherwise evaluate \DHLdef{def:factorization_weights_multiplier} on the interior. Use each of the $p$ vertices from Lemma~\ref{lem:restricted_multipliers_simplex_regions} once. The sums over the nine parents for $p=2,3,4$ are
\[
 76383131629224806,\quad72670823590226014,\quad6504896007169959.
\]
For the fifth order use the $k,s,a_4,a_1,a_2$ ranges of \DLT{five_factor_early_position_gains}. Compute $J_{rks}$ as there. For $J^e_{rks}$ use the $76$ labelled graphs at $k=2$ in \DLT{pair_floor_graph_volumes} and the other slices in \DLT{pair_floors_other_three_slices}. Accumulate $w_k(G)v_G^2$ separately at the two maximal floors before taking the ceilings. Apply \DLT{five_factor_slices_pair_integral} at the rational argument $Nt_n-s$. This gives
\[
\begin{array}{rr|rrrr}
 r&m&I_r^\circ&J_r^\circ&Z_r^\circ&v_m^\circ\\ \hline
1&5&12939153588688373&261766469401340&981169097392390&1131595493\\
6&9&13792901088454801&263820097696420&1007289687393619&1140483870\\
12&12&14494177677964694&285873215683197&818533759338069&1147431299\\
19&19&15460488507692216&317632831920478&2018322302244475&1157452322\\
26&26&16351167669227536&338578769711502&2156097441778103&1166613617\\
36&36&18065644170395819&399390003801676&3476302934740430&1184083840\\
45&47&19575694451310004&401787459172737&3966825894081290&1199584118\\
54&54&21662857388646151&340620034316791&2256816886763023&1219945851\\
60&61&23216766684241185&276844040126093&1838773833796206&1234917202
\end{array}
\]
Use $Y_n^\circ$ without the rounding in $Z_r^\circ$. After subtracting the three deductions in Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds}, $v_2^\circ=1129923343$ and the sums of $v_n^\circ,nv_n^\circ$ through $61$ are $70870500608,2264268319758$. Subtract from \DLT{five_factor_early_position_gains} through $54$ and from Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} thereafter to obtain the extrema.
\end{proof}

\begin{definition}[Comparison with joint floors]\label{def:joint_pair_floor_comparison}
In \DHLdef{def:extended_short_interval_comparison} take $v=1$ and replace $v_n^+$ by $v_n^\circ$ in the listed coefficient of \DHLdef{def:restricted_multipliers_choice_at_refined_position}. Recompute $K_{an},g_a,E_a$. Define $P_{\rm g}:=A_1^\circ+\sum_a E_a$ and $L_{\rm g}:=G'-P_{\rm g}$.
\end{definition}

\begin{lemma}[Recovery with joint floors]\label{lem:joint_pair_floor_recovery}
We have $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}\Delta_{an}$ on all active rows.
\end{lemma}
\begin{proof}
The same projections as in Lemma~\ref{lem:extended_short_intervals_recovery_on_enlarged_sets} apply. Use its $H_a,Y_a^-,X_{an}^\pm$ and start at $w:=Y_a^-/(1-z_a)^2$. For $2\le n\le61$ use the summand in $10^{27}g_a$
\[
 \lfloor10^{27}(10^9/v_n^\circ-z_a)(w-U_a^2/X_{an}^-)_+\rfloor
\]
and replace $w$ by $U_a^2/X_{an}^+$ in every case. For $n>61$ keep the summands in Lemma~\ref{lem:extended_short_intervals_recovery_on_enlarged_sets}. The coefficients are nonnegative by Lemmas~\ref{lem:pair_floors_sixty_improved_ceilings} and~\ref{lem:restricted_multiplier_increment_contribution}, so the lower rounding remains valid. With $c_r:=\lceil10^8\max_i g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}E_a\rfloor$ this gives
\[
\begin{array}{r|rr}
 r&c_r&s_r\\ \hline
0&78946604&57230164970075325574916567\\
1&78946604&1473146515436371992935732\\
2&78946604&833169397898227618695054\\
3&79755339&233675568729116335408532\\
4&79755339&10688735756798247703001\\
5&79755339&119851087723682252805\\
6&81645925&189819048967179432046207\\
7&81645925&18501147559235612810477
\end{array}
\]
All ceilings are below $81700000$.
\end{proof}

\begin{lemma}[Finite score and ratio]\label{lem:pair_floors_finite_score_and_ratio}
For $q:=11873862267292943574$ we have $q<10^{20}(L_{\rm g}/B'-1)<q+1$ and $P_{\rm g}>.9969191486478669577792828375$.
\end{lemma}
\begin{proof}
\DLT{joint_pair_floor_recovery} gives $s:=\sum_r s_r=59989285235509978496768375$. Use $a_1$ from Lemma~\ref{lem:extended_short_intervals_ordinary_contribution} in
\[
 d:=10^{28}-10^4(a_1+4)-s-10976=30808513521330422207110649.
\]
The $10976$ floors and the width of the base interval give $d<10^{28}(1-P_{\rm g})<d+60976$. This yields the stated score and $10^{28}(P_{\rm g}-P_1^\circ)>5596600713606006500274$ by Lemma~\ref{lem:extended_short_intervals_net_gain_after_projection}. Use $b:=25946497296160978149240$ from Lemma~\ref{lem:radial_masses_budget}. The endpoint differences are
\[
\begin{aligned}
 10^{20}d-10^4q(b+1)&=163035519922784360726660000,\\
 10^4(q+1)b-10^{20}(d+60976)&=90213114416152491330000000.
\end{aligned}
\]
Both are positive, so the ratio follows from $L_{\rm g}-B'=1-P_{\rm g}$.
\end{proof}

\begin{definition}[Signed form with joint floors]\label{def:joint_pair_floor_signed_form}
Use \DHLdef{def:extended_short_interval_signed_form} with the data of \DHLdef{def:joint_pair_floor_comparison} and $\nu:=10^{-9}v_n^\circ$ for the listed tests in \DHLdef{def:restricted_multipliers_local_directions}. Denote the form, remainder and sum of images by $\mathcal Q_{\rm g},\mathcal R_{\rm g},Z_{\rm g}$.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:pair_floors_signed_comparison}
For every $W$, $\mathcal Q_{\rm g}(W)\ge P_{\rm g}+\mathcal R_{\rm g}(W)+\|W-Z_{\rm g}\|^2$.
\end{lemma}
\begin{proof}
\DLT{joint_pair_floor_norm} supplies the norm bound for Lemma~\ref{lem:restricted_multipliers_local_contribution}. The sets and inner products are unchanged. \DLT{joint_pair_floor_recovery} gives the credit inequality and positive denominators. The square expansion of Lemma~\ref{lem:extended_short_intervals_signed_comparison} now applies to the revised directions with every cross term retained.
\end{proof}

\subsection{Ordered prices at the separate degree limits}\label{subsec:ordered_prices}

\begin{definition}[Reference rows]\label{def:ordered_prices_reference_rows}
In \DHLdef{def:short_row_limits_finite_loss} use $v_n^\circ$ of \DHLdef{def:pair_floors_ceilings} in the listed option. Define $k_{an}:=z_a^2K_{an}$ and $\delta k_{an}:=k_{an}-k_{an'}$ for the next of the $325$ positions, taking the next value to be zero at the end.
\end{definition}

\begin{definition}[Price coefficients]\label{def:ordered_prices_price_coefficients}
Use $g_a$ from \DHLdef{def:ordered_prices_reference_rows}, $W_a:=d'_a/(1+(U_a-g_a)/U_a^2)^2$ and $X^-_{an}$ from \DLT{short_row_limits_recovery}. Define
\[
 B_J:=\sum_{a:J\in A_a}\lfloor10^{36}W_a k_{a2}/H_a^2\rfloor,\qquad
 D_J:=\sum_{a,n:J\in\widetilde S_{an}}\lfloor10^{36}W_a\delta k_{an}/(X^-_{an})^2\rfloor.
\]
\end{definition}

\begin{definition}[Exterior integers]\label{def:ordered_prices_exterior_integers}
Define $C_{Jd}$ as the sum of $\lceil10^{54}c_{ijd}d'_{ij}\rceil$ over the nine intervals of \DLT{short_row_limits_contribution_before_projection} before multiplication by the price ratio. Define $a_J:=\lfloor C_{J0}/10^{18}\rfloor+\lfloor B_J/F_J^2\rfloor-D_J$ at the original prices.
\end{definition}

\begin{lemma}[Positive coefficients]\label{lem:ordered_prices_positive_coefficients}
All $938$ integers $a_J$ are positive.
\end{lemma}
\begin{proof}
Use the recurrence of \DLT{short_row_limits_recovery} with the ceilings of \DLT{pair_floors_sixty_improved_ceilings}. The first column of recovery bounds in Lemma~\ref{lem:ordered_prices_recovery_by_group} gives $g_a<U_a$ independently of the new prices. In each group enter the summands of $B_J$ at $i$ and those of $D_J$ at $\max(e+1,i-n)$. Sum upwards through $b_{Jr}$ and $\widetilde f_{Jr}$ respectively. These are the two membership tests by \DHLdef{def:extra_degree_projection_sets} and \DLT{short_row_limits_projection_sets_and_coefficients}. Direct subtraction at the $938$ selections gives $\widetilde f_{Jr}\ge5646$, so the lower truncation changes no sum. Use the floor also for negative differences. The numbers of strictly negative differences by group are
\[
 (973,184,184,184,184,184,0,0).
\]
Sum over the groups before multiplying $B_J$ by $s_{J0}^2/S_J^2$ and taking the floor. Subtracting the cumulative sums of the exterior integers at the two ends of each interval gives $C_{J0}$. Substitution in \DHLdef{def:ordered_prices_exterior_integers} gives
\[
\begin{aligned}
 \min_J a_J&=9441182489182324907870,\\
 \max_J a_J&=67018828476550186346880217971498016,\\
 \sum_J a_J&=11160120111096969098855281095016507325.
\end{aligned}
\]
In particular the minimum is positive.
\end{proof}

\begin{definition}[Ordered prices]\label{def:ordered_prices}
For $w:=(4000,8000,800000)$ and $1\le i\le3$ define
\[
 R_{Ji}:=\max_{1\le l\le i}\min_{i\le h\le3}
 \frac{\sum_{j=l}^h w_j C_{Jj}}{a_J\sum_{j=l}^h 1/w_j},\qquad
 y_{Ji}:=\max(10^9,\lfloor\sqrt{R_{Ji}}\rfloor).
\]
\end{definition}

\begin{definition}[Two price vectors]\label{def:ordered_prices_two_price_vectors}
Use the original case $6$ prices at $v=0$. At $v=1$ use $s'_{J0}:=800000\cdot10^9$ and $s'_{Ji}:=(800000/w_i)y_{Ji}$ for $1\le i\le3$. Keep $q_J,b_{Jr}$ and the exterior endpoints fixed. Recompute $S_J,F_J$ and $A_{6,v}:=m'_*+R_6-C_{6,v}$ at each price vector.
\end{definition}

\begin{lemma}[Ordered minimization]\label{lem:ordered_price_minimization}
On $10^9\le u_1\le u_2\le u_3$, the sum $\sum_{i=1}^3(a_Ju_i/w_i+w_iC_{Ji}/u_i)$ is minimized at $u_i:=\max(10^9,\sqrt{R_{Ji}})$.
\end{lemma}
\begin{proof}
The $R_{Ji}$ increase weakly since the outer range expands and the inner range shrinks. For $t>10^9$ define $d_i(t):=a_J/w_i-w_iC_{Ji}/t^2$. The excess over the value at the constant lower limit is the integral of $\sum_{i:u_i>t}d_i(t)$. The indices form a suffix, possibly empty. Its sum is smallest just after a largest prefix sum, including the empty prefix. Except at finitely many ties this suffix contains $i$ precisely when some $l\le i$ has $\sum_{j=l}^h d_j(t)<0$ for every $h\ge i$. By Lemma~\ref{lem:ordered_prices_positive_coefficients} this says $t^2<R_{Ji}$. Thus the stated ordered choice minimizes the integrand at almost every $t$.
\end{proof}

\begin{lemma}[Ordinary contribution]\label{lem:ordered_prices_ordinary_contribution}
For $a_{6,0}:=990878336183319400761572$ and $a_{6,1}:=990879805047509473761659$ we have $a_{6,v}-1<10^{24}A_{6,v}<a_{6,v}+4$.
\end{lemma}
\begin{proof}
\DLT{short_row_limits_contribution_before_projection} gives $v=0$. Flooring preserves the order in Lemma~\ref{lem:ordered_price_minimization}, so the successive price constraints with factors $4000,2,100$ hold. Taking the largest integer with square at most each $R_{Ji}$ before imposing the lower limit gives column sums
\[
\begin{aligned}
 \sum_J s'_{J0}&=750400000000000000,&\sum_J s'_{J1}&=1982115988168800,\\
 \sum_J s'_{J2}&=4627064023728400,&\sum_J s'_{J3}&=595343020972947
\end{aligned}
\]
for the four new prices. The largest $q_JS'_J/s'_{Jd}$ has ceiling $2298206361192$. For the charge this gives
\[
 \lfloor10^{-30}\sum_{J,d}\lceil C_{Jd}q_JS'_J/s'_{Jd}\rceil\rfloor=6060560199541204092037.
\]
The short sum is unchanged. Applying the error bound of \DLT{short_row_limits_contribution_before_projection} proves the interval.
\end{proof}

\begin{definition}[Recoveries at the $325$ positions]\label{def:ordered_price_recoveries}
For each $v$ in \DHLdef{def:ordered_prices_two_price_vectors} use \DHLdef{def:ordered_prices_reference_rows} with all projection masses recomputed. Define $P_{6,v}:=A_{6,v}+\sum_a E_a(g_{av})$ and $L_{6,v}:=G'-P_{6,v}$, writing $E_a(g)$ for \DHLdef{def:short_group_projection_rounded_recovery} with $d'_a$ and argument $g$.
\end{definition}

\begin{lemma}[Recovery by group]\label{lem:ordered_prices_recovery_by_group}
We have $0\le g_{av}<.817U_a$. The sums $s_v:=\sum_a\lfloor10^{28}E_a(g_{av})\rfloor$ are $64197415116065751687321276$ and $64186080085265984026295610$, respectively.
\end{lemma}
\begin{proof}
For $v=0$ use the original prices alone. For $v=1$ use the integers of \DHLdef{def:ordered_prices_two_price_vectors}. In each column round $q_J/F_J$ down and $q_JF_J$ both ways at $26$ places. Sum over the sets of \DLT{short_row_limits_recovery} and apply its recurrence with $v_n^\circ$ replacing $v_n^+$. At $230\le n\le260$ take the larger of the two available coefficients before the floor. For $c_{rv}:=\lceil10^8\max_i g_{av}/U_a\rceil$ and the group sums $s_{rv}$ this gives
\[
\begin{array}{c|r|r|r|r}
r&c_{r0}&c_{r1}&s_{r0}&s_{r1}\\ \hline
0&78946782&78952535&61244124810523864064380103&61233298733507834190117256\\
1&78946782&78952535&1537189477610555128777350&1536867250186959643730660\\
2&78946782&78952535&899368674054946578636888&899233420904248923641515\\
3&78946782&78952535&294048242512555565146640&294045381535149115695534\\
4&78946782&78952535&15296829075614196430458&15298215409205813890009\\
5&78946782&78952535&213608226604876221799&213657721976883900814\\
6&81646135&81652084&188785186718966388536295&188740431390281018455478\\
7&81646135&81652084&18388287342644889191743&18382994610328436864344
\end{array}
\]
Each recovery is a sum of nonnegative terms by Lemmas~\ref{lem:short_row_limits_projection_sets_and_coefficients} and~\ref{lem:pair_floors_sixty_improved_ceilings}. Taking maxima in the first two columns and summing the last two proves the claims.
\end{proof}

\begin{lemma}[Two finite ratios]\label{lem:ordered_prices_two_finite_ratios}
We have $q_v<10^{20}(L_{6,v}/B'-1)<q_v+1$ for $v=0,1$, where $q_0:=10413437599046551129$ and $q_1:=10412145088900505891$.
\end{lemma}
\begin{proof}
Define $d_v:=10^{28}-10^4(a_{6,v}+4)-s_v-11484$. Lemmas~\ref{lem:ordered_prices_ordinary_contribution} and~\ref{lem:ordered_prices_recovery_by_group} give $d_v<10^{28}(1-P_{6,v})<d_v+61484$. With $b:=25946497296160978149240$, the two differences $10^{20}d_v-10^4q_v(b+1)$ and $10^4(q_v+1)b-10^{20}(d_v+61484)$ are
\[
\begin{array}{c|rr}
0&104169963890495009569110000&149042474695124306412000000\\
1&107255184140782023212690000&145957267369938753220800000
\end{array}
\]
They are positive, so $L_{6,v}-B'=1-P_{6,v}$ and Lemma~\ref{lem:radial_masses_budget} give both bounds.
\end{proof}

\begin{definition}[Signed forms at the ordered prices]\label{def:signed_forms_at_ordered_prices}
Use \DHLdef{def:short_row_limits_signed_comparison} with the charge, sets and row quantities of \DHLdef{def:ordered_price_recoveries}. Use $\nu:=10^{-9}v_n^\circ$ in the listed direction. Denote the results by $\mathcal Q_{6,v},\mathcal R_{6,v},Z_{6,v}$.
\end{definition}

\begin{lemma}[Comparison at $325$ positions]\label{lem:ordered_price_comparison}
For all $W$, $\mathcal Q_{6,v}(W)\ge P_{6,v}+\mathcal R_{6,v}(W)+\|W-Z_{6,v}\|^2$.
\end{lemma}
\begin{proof}
Only the masses on $J$ and the norm ceilings vary. \DLT{short_row_limits_projection_sets_and_coefficients} gives containment and nesting. For either positive price vector \DLT{short_group_projection_orthogonality_within_row} gives orthogonality within each row with the corresponding masses $q_JF_J$. \DLT{joint_pair_floor_norm} gives the listed norm bound and \DLT{boundary_cells_one_variable_limits} gives the product estimate. The two lower differences and flooring in Lemma~\ref{lem:ordered_prices_recovery_by_group} give $g_{av}\le\sum_n K_{an}\widetilde\Delta_{an}$ with the new increments. Since $g_{av}<U_a$, the expansion of Lemma~\ref{lem:restricted_multipliers_signed_square} gives the assertion, retaining the terms between distinct rows.
\end{proof}

\subsection{Changing prices in the joint comparison}\label{subsec:joint_comparison}

\begin{definition}[Common lower coefficients]\label{def:joint_comparison_common_lower_coefficients}
At the $551$ shifts use $k^*_{an}:=z_a^2K_{an}$ from \DHLdef{def:joint_floors_at_all_integer_shifts}. Define $\bar k_{an}$ as the largest available value below, where $z:=z_a$ and $m:=M_n^{[3]}(z)+.0007$ in the second choice.
\[
 10^9/v_n^\circ-z\quad(n\le260),\qquad z^2m/(1-zm)\quad(n\ge230).
\]
\end{definition}

\begin{lemma}[Lower envelope]\label{lem:joint_comparison_lower_envelope}
We have $0\le\bar k_{an}\le k^*_{an}$, with equality of the two coefficients through $61$.
\end{lemma}
\begin{proof}
Through $61$ this is the choice in \DHLdef{def:joint_floors_at_all_integer_shifts}. From $62$ through $260$ the squared norm bound $V$ in \DLT{integer_shifts_optimal_convex_combination} is at most $10^{-9}v_n^+$. Rounding $V$ up at $27$ places preserves this bound. For $n\ge230$ Lemmas~\ref{lem:integer_shifts_coefficients_at_separate_limits} and~\ref{lem:integer_shifts_comparison_of_product_masses} give $M_n^*\ge m+.000013$. Hence $\nu_{an}\le1/z-m$ even after rounding up. This is positive since $\nu_{an}\ge1$. Substitution into $k^*_{an}=1/\nu_{an}-z$ gives both comparisons. Nonnegativity follows from Lemmas~\ref{lem:short_row_limits_projection_sets_and_coefficients} and~\ref{lem:pair_floors_sixty_improved_ceilings}.
\end{proof}

\begin{definition}[Rounded differences]\label{def:joint_comparison_rounded_differences}
For price vector $v$ in \DHLdef{def:ordered_prices_two_price_vectors} form $Y^-_a,X^\pm_{an}$ as in Lemma~\ref{lem:recovery_at_all_integer_shifts}. Write $p_{an}^{(v)}:=(w-U_a^2/X^-_{an})_+$ with $w:=Y^-_a/(1-z_a)^2$ at $2$ and $w:=U_a^2/X^+_{a,n-1}$ thereafter.
\end{definition}

\begin{lemma}[Ratios of differences]\label{lem:joint_comparison_ratios_of_differences}
For $\alpha:=.9969$ and $62\le n\le552$ we have $p_{an}^{(1)}\ge\alpha p_{an}^{(0)}$.
\end{lemma}
\begin{proof}
Fix $r$ and set $j:=i-n$. At each $\widetilde f_{Jr}$ enter the lower and upper roundings of $q_JF_J$ at $26$ places, then sum downwards through $j$. Denote the resulting sums by $X_v^-(j),X_v^+(j)$ at the two prices. The factor $U_a^2$ is common. Dividing by it leaves
\[
 b_v(j):=\frac{(X_v^-(j)-X_v^+(j+1))_+}{X_v^-(j)X_v^+(j+1)}.
\]
Below $5646$ both sets contain every selection by Lemma~\ref{lem:ordered_prices_positive_coefficients}, so the numerator vanishes. Enumerate $5646\le j\le\max_J b_{Jr}-62$, keeping $X_0^-(j)>X_0^+(j+1)$. The counts by group are
\[
 (791,747,747,795,795,795,703,703).
\]
In each group the minimum of $\lfloor10^8 b_1(j)/b_0(j)\rfloor$ is $99694466$. This gives the assertion on the retained indices and the other indices have zero right side.
\end{proof}

\begin{definition}[Two auxiliary sums]\label{def:joint_comparison_two_auxiliary_sums}
Let $x_a$ sum $\bar k_{an}p_{an}^{(0)}$ rounded down at $27$ places through $61$ and up thereafter. Let $y_a$ sum $\bar k_{an}p_{an}^{(1)}$ rounded down at $27$ places throughout. Write $g_a^{\rm J}$ for the recovery of \DHLdef{def:joint_floors_at_all_integer_shifts} and $g'_a:=y_a+\alpha(g_a^{\rm J}-x_a)_+$.
\end{definition}

\begin{lemma}[Transport of the excess]\label{lem:joint_comparison_transport_of_excess}
At the new prices $0\le g'_a\le\sum_n K_{an}\widetilde\Delta_{an}$ for the joint coefficients of \DHLdef{def:joint_floors_at_all_integer_shifts}.
\end{lemma}
\begin{proof}
Through $61$ the terms in $g_a^{\rm J}$ and $x_a$ agree. By the opposite roundings thereafter and Lemmas~\ref{lem:joint_comparison_lower_envelope} and~\ref{lem:joint_comparison_ratios_of_differences},
\[
 \alpha(g_a^{\rm J}-x_a)_+
 \le\sum_{n\ge62}(k^*_{an}-\bar k_{an})p_{an}^{(1)}.
\]
Adding $y_a$ leaves at most $\sum_n k^*_{an}p_{an}^{(1)}$. The sets remain nested, so $z_a^2p_{an}^{(1)}\le\widetilde\Delta_{an}$ by \DLT{short_group_projection_orthogonality_within_row} and the rounding directions. This proves the bound.
\end{proof}

\begin{definition}[Payment ratios]\label{def:joint_comparison_payment_ratios}
In row $a$ define $D:=U_a(1+U_a)$, $O:=.817U_a$, $T:=y_a+\alpha(O-x_a)$ and $R:=(D-x_a)/(D-y_a)$. Define $\beta_a:=\alpha R\min(R,(D-O)/(D-T))$ and $\beta:=.99499961$.
\end{definition}

\begin{lemma}[Row estimates]\label{lem:joint_comparison_row_estimates}
We have $0\le x_a,y_a<O$, $T<.818U_a$ and $\beta_a\ge\beta$ throughout.
\end{lemma}
\begin{proof}
For each $z$ take $M_n^{[3]}$ by summing the contributions of \DHLdef{def:boundary_cells_mass_of_extension} downwards through $n$. Thus between consecutive positions of the shorter list above $260$ one uses the mass at the next position. Add $.0007$ before forming the second coefficient of \DHLdef{def:joint_comparison_common_lower_coefficients}. Use $v_n^\circ$ from \DHLdef{def:pair_floors_ceilings}. At each shift form the two differences of \DHLdef{def:joint_comparison_rounded_differences}. Multiply by the larger available coefficient and round each product as in \DHLdef{def:joint_comparison_two_auxiliary_sums}. Multiply by $10^8$ before taking the ceilings of the three group maxima divided by $U_a$ row by row. For the last column take the floor of $10^8\min_i\beta_a$. Substitution gives
\[
\begin{array}{c|rrr|r}
 r&x_a/U_a&y_a/U_a&T/U_a&\beta_a\\ \hline
0&78946782&78952535&81702727&99517374\\
1,2&78946782&78952535&81706315&99518167\\
3,4,5&78946782&78952535&81706315&99499961\\
6,7&81646135&81652084&81725451&99528757
\end{array}
\]
In particular all denominators in \DHLdef{def:joint_comparison_payment_ratios} are positive. Taking the least last entry gives the stated lower bound.
\end{proof}

\begin{lemma}[Change in payment]\label{lem:joint_comparison_change_in_payment}
For $g'_a$ of \DHLdef{def:joint_comparison_two_auxiliary_sums}, $g'_a<U_a$ and $E_a(g'_a)\ge E_a(y_a)+\beta(E_a(g_a^{\rm J})-E_a(x_a))$.
\end{lemma}
\begin{proof}
\DLT{integer_shifts_recovery_with_joint_floors} gives $g_a^{\rm J}<O$. Thus $g'_a\le T<U_a$ by \DLT{joint_comparison_row_estimates}. Since $E_a$ increases, the result holds for $g_a^{\rm J}\le x_a$. Otherwise define $t:=g_a^{\rm J}-x_a$. Subtracting the two fractions in \DHLdef{def:short_group_projection_rounded_recovery} gives
\[
 E_a(x+t)-E_a(x)=\frac{d'_a U_a^2t}{(D-x)(D-x-t)}.
\]
For $d'_a=0$ both payments vanish. Otherwise the ratio of the increment at $y_a$ of length $\alpha t$ to that at $x_a$ of length $t$ is $\alpha R(D-x_a-t)/(D-y_a-\alpha t)$. Its derivative has constant sign, so its minimum on $0\le t\le O-x_a$ is the smaller endpoint value $\beta_a$. Apply \DLT{joint_comparison_row_estimates}.
\end{proof}

\begin{definition}[Finite score at the new prices]\label{def:joint_comparison_finite_score_at_prices}
Define $P_{\rm o}:=A_{6,1}+\sum_a(E_a(y_a)+\beta(E_a(g_a^{\rm J})-E_a(x_a)))$ and $L_{\rm o}:=G'-P_{\rm o}$, using \DHLdef{def:ordered_price_recoveries} for the payments.
\end{definition}

\begin{lemma}[Score interval]\label{lem:joint_comparison_score_interval}
We have $P_{\rm o}>.9972993673960622259651621262$ and $P_{\rm o}-P_{\rm J}>.00000033124833508426$.
\end{lemma}
\begin{proof}
Use the same two sums as in \DLT{joint_comparison_row_estimates}. For $u=x,y$ sum $\lfloor10^{28}d'_a U_a u_a/((1+U_a)(U_a(1+U_a)-u_a))\rfloor$ over $i$ in each group. The resulting integers and their sums are
\[
\begin{array}{c|r|r}
 r&x&y\\ \hline
0&61245479991138531052639871&61234653550334806409646944\\
1&1537239642634654290371893&1536917376067838154841174\\
2&899393394153023268518765&899258129982710618859236\\
3&294057633822111263204513&294054770890905458805109\\
4&15297359932797979445209&15298746253215178713265\\
5&213616339562545584928&213665836148250949014\\
6&188788150317573735504963&188743392906728047643107\\
7&18388590777449643086725&18383297793366149849302\\ \hline
 \sum&64198858379115703778356867&64187522930065718269307151
\end{array}
\]
Denote the last two totals by $s_x,s_y$. With $s_{\rm J}$ from \DLT{integer_shifts_recovery_with_joint_floors} define $H:=s_{\rm J}-s_x$ and $N:=11484$. Each of the three sums loses less than $N$ units. The difference of the two sums in $H$ therefore has error of absolute value less than $N$. With $a:=a_{6,1}$ from Lemma~\ref{lem:ordered_prices_ordinary_contribution} define
\[
\begin{aligned}
 d_-&:=10^{28}-10^4(a+4)-s_y-N-\lceil\beta(H+N)\rceil,\\
 d_+&:=10^{28}-10^4(a-1)-s_y-\lfloor\beta(H-N)\rfloor.
\end{aligned}
\]
Subtracting the score from one gives $d_-<10^{28}(1-P_{\rm o})<d_+$, where
\[
 d_-=27006326039377740348294400,\qquad d_+=d_-+84338.
\]
The upper endpoint gives the first assertion. Subtracting $d_+$ from $d_{\rm J}$ in \DLT{integer_shifts_score_with_joint_floors} gives $3312483350842628537400$, proving the second.
\end{proof}

\begin{lemma}[Ratio after changing prices]\label{lem:joint_comparison_ratio_after_changing_prices}
For $q:=10408466981542658386$ we have $q<10^{20}(L_{\rm o}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Use $b:=25946497296160978149240$ and $d_-,d_+$ of \DLT{joint_comparison_score_interval}. We have
\[
\begin{aligned}
 10^{20}d_--10^4q(b+1)&=108184808899306118149740000,\\
 10^4(q+1)b-10^{20}d_+&=142742279392488236758800000.
\end{aligned}
\]
Both integers are positive. Now $L_{\rm o}-B'=1-P_{\rm o}$ and $b<10^{24}B'<b+1$ by Lemma~\ref{lem:radial_masses_budget}, giving the interval.
\end{proof}

\begin{definition}[Signed form after changing prices]\label{def:joint_comparison_signed_form_after_changing_prices}
Use \DHLdef{def:integer_shifts_signed_form_with_joint_floors} at $v=1$ of \DHLdef{def:ordered_prices_two_price_vectors}. Recompute all row images using $g'_a$ of \DHLdef{def:joint_comparison_two_auxiliary_sums} in the maximizing coefficient $\xi_a$. Denote the form, remainder and sum of row images by $\mathcal Q_{\rm o},\mathcal R_{\rm o},Z_{\rm o}$.
\end{definition}

\begin{lemma}[Signed comparison after changing prices]\label{lem:joint_repricing_signed_comparison}
For every $W$ we have $\mathcal Q_{\rm o}(W)\ge P_{\rm o}+\mathcal R_{\rm o}(W)+\|W-Z_{\rm o}\|^2$.
\end{lemma}
\begin{proof}
The profiles and squared norm bounds of \DLT{integer_shifts_signed_inequality_with_joint_floors} depend on the levels and shifts, which are unchanged. In each row the positive masses $q_JF_J$ at the new prices define the inner product. The sets still contain $A_a$ and increase with $n$. Thus \DLT{short_group_projection_orthogonality_within_row} gives orthogonal increments within that row. For the directions of \DHLdef{def:integer_shifts_signed_form_with_joint_floors} we obtain
\[
 \sum_n\widetilde\Delta_{an}(2h_{an}-\|w_{an}\|^2)
 \ge\sum_n\widetilde\Delta_{an}K_{an}\ge g'_a
\]
by Lemmas~\ref{lem:restricted_multipliers_local_contribution} and~\ref{lem:joint_comparison_transport_of_excess}. \DLT{joint_comparison_change_in_payment} gives $g'_a<U_a$. Apply \DLT{numerical_bounds_row_optimization} with this argument and expand the square as in Lemma~\ref{lem:restricted_multipliers_signed_square}. The lower bound is
\[
 A_{6,1}+\sum_a E_a(g'_a)+\mathcal R_{\rm o}(W)+\|W-Z_{\rm o}\|^2,
\]
with all terms between distinct rows in $\mathcal R_{\rm o}$. Sum \DLT{joint_comparison_change_in_payment} over $a$ to bound the first two terms below by $P_{\rm o}$.
\end{proof}

\begin{lemma}[Comparisons at the original exterior endpoints]\label{lem:joint_repricing_original_endpoints}
The ratios $L^{(5)}_{00}/B'$ and $L^\#_{00}/B'$ are less than $1.11993670291883680527$ and $1.12017739365872842411$, respectively.
\end{lemma}
\begin{proof}
Divide the integer endpoints by $10^{20}$ and add one. Lemmas~\ref{lem:five_factor_ratios} and~\ref{lem:joint_price_ratio_endpoints} give, respectively,
\[
\begin{aligned}
 1.11993670291883680526&<L^{(5)}_{00}/B'<1.11993670291883680527,\\
 1.12017739365872842410&<L^\#_{00}/B'<1.12017739365872842411.
\end{aligned}
\]
For the other charge the same two lemmas give
\[
\begin{aligned}
 L^{(5)}_{10}/B'&<1.11994086516342151150,&L^{(5)}_{11}/B'&<1.12923582924831951538,\\
 L^\#_{10}/B'&<1.12018155590331313034,&L^\#_{11}/B'&<1.12947149766702969488.
\end{aligned}
\]
The signed estimates are Lemmas~\ref{lem:five_factor_signed_inequality} and~\ref{lem:restricted_multipliers_signed_comparison_at_prices}. \DLT{comparison_endpoints_original_radial_prices} gives $1.12022835480310850798<L^{\rm r}_0/B'<1.12022835480310850799$ and $L'/B'<1.12224950804102773563$. The transfers use Lemmas~\ref{lem:restricted_multipliers_signed_square} and~\ref{lem:radial_masses_comparison_with_prime_score}.

For the same masses \DLT{masses_finite_ratios} gives the following finite upper bounds. Their prime versions require the comparison of \DLT{masses_comparison_with_primes}.
\[
\begin{aligned}
 L^*_{0,0,0}/B'&<1.12077781446430675447,& L^*_{1,0,0}/B'&<1.12072709318146455939,\\
 L^*_{1,1,0}/B'&<1.12073125542604926562,& L^*_{1,1,1}/B'&<1.12995280274294415763.
\end{aligned}
\]
\end{proof}

\subsection{Changing the short level with a fixed family of tests}\label{subsec:fixed_tests}

\begin{definition}[Short caps]\label{def:fixed_tests_short_caps}
Use case $6$ at $v=1$ in \DHLdef{def:ordered_prices_two_price_vectors}. Define $d_0(i):=.016$. For $d_1$ use the last threshold at most $i$ in the table.
\[
\begin{array}{c|rrrrrrr}
 i&5646&6668&6723&6748&6806&6907&7066\\ \hline
 1000d_1(i)&24&20&18&16&14&12&0
\end{array}
\]
\end{definition}

\begin{definition}[Two assignments of levels]\label{def:fixed_tests_two_assignments_of_levels}
For $l=0,1$ use \DHLdef{def:selection_short_levels} with $1.2499-d_l(i)$ replacing $1.23935$. In \DHLdef{def:selection_dependent_exterior_levels} use $\delta_J:=.016\mathbf1_{b_{J0}\le7068}$ at $l=0$ and $\delta_J:=d_1(b_{J0})$ at $l=1$. Write $z'$ for the resulting short level and $z$ for its value in \DHLdef{def:short_row_degree_limits}.
\end{definition}

\begin{lemma}[Pairs in a selection]\label{lem:fixed_tests_pairs_in_selection}
For pairs with a marked member in $J$ the conclusions of Lemmas~\ref{lem:selection_levels_level_alternatives} and~\ref{lem:selection_levels_strict_margins} hold with short members $i\le b_{Jr}$. For $l=0$ they hold for all short rows.
\end{lemma}
\begin{proof}
The eight columns of $Q_{36\mathrm e}$ give $\max_{J,r}(b_{Jr}-b_{J0})=0$. Hence $d_l(i)\ge\delta_J$ on every short member since $d_1$ decreases weakly. For $l=0$ this inequality holds independently of $i$. In the notation of \DLT{selection_levels_level_alternatives}, a marked short member has $a\le1.2499-\delta_J$ and $a+2\gamma_r(t)\le1.25004$. A marked exterior has $a\le1.2499+\delta_J$ and $\gamma_r(t)=.00007$. Thus a pair of these kinds satisfies
\[
 V+3.5T+2\gamma\le 2\cdot1.2499+.00014=2.49994.
\]
Without a marked exterior, use $a+2\gamma\le1.25004$ on a marked short member and $a\le1.2499$ on the other. Against an unmarked member the marked exterior still has either $a\le1.2499$ or level plus $2t$ at most $.83328$. For two marked exteriors the same odd nondecreasing truncation is used within $J$. Its Lipschitz constant is at most one, so the argument of \DLT{selection_levels_level_alternatives} gives the two alternatives. The degree and gap bounds in \DLT{selection_levels_strict_margins} are unchanged. This proves the exponent margins for the stated pairs.
\end{proof}

\begin{definition}[Ordinary term]\label{def:fixed_tests_ordinary_term}
At assignment $l$ use the short sum $R_l$ and charge $C_l$ of \DHLdef{def:selection_levels_charge_and_short_sum} with \DHLdef{def:fixed_tests_two_assignments_of_levels} and the ordered prices. Define $A_l:=m'_*+R_l-C_l$.
\end{definition}

\begin{lemma}[Ordinary intervals]\label{lem:fixed_tests_ordinary_intervals}
We have $.281<z'\le z\le.4149$ and $a_l-1<10^{24}A_l<a_l+4$ for the integers $a_l$ below.
\end{lemma}
\begin{proof}
Evaluate the minimum at each of the $11484$ active rows of \DLT{short_row_limits_contribution_before_projection}. The counts of changed levels by group are
\[
 (786,224,224,51,51,51,0,0),\qquad(653,20,20,0,0,0,0,0).
\]
The two lists have $3259,3525$ distinct levels respectively, each with extrema $.281219052734375$ and $.4149$. At $l=0$ the two counts for $1000\delta_J=16,0$ are $678,260$. At $l=1$ counting $b_{J0}$ in the seven intervals of \DHLdef{def:fixed_tests_short_caps} gives
\[
 (407,38,25,52,65,89,262).
\]
For each truncation the marked exterior level decreases with degree. At $7214\le i\le8192$ its endpoints are within $[.2139,.344]$, since the correction is nonpositive at $7214$ and nonnegative at $8192$. The unmarked levels are unchanged.

Sum $\lceil10^{54}d'_{ij}/p(z_{ij})\rceil$ at the selected exterior level from $\widetilde p_{Jj0}+1$ through $8192$ over $i,j$. Retain the other three exterior intervals of Lemma~\ref{lem:ordered_prices_ordinary_contribution}. Use the same multiplications and upper roundings there. For $R_l$ round $d'_aH_a/(1-z'+H_a)$ down at $54$ places before adding. The floors of $10^{24}$ times the resulting sums are
\[
\begin{array}{c|rr}
 l&\text{short sum}&\text{charge}\\ \hline
 0&273073967064130350974966&6009393451294754884950\\
 1&273128017570136713894391&6009174750117703969917
\end{array}
\]
Add the first column of totals to $723685744390118596671616$ from Lemma~\ref{lem:radial_masses_budget} in the same units and subtract the last column. This gives
\[
 a_0:=990750318002954192761632,\qquad a_1:=990804587210137606596090.
\]
The numbers of rounded terms and the maximum price ratio are the same as in Lemma~\ref{lem:ordered_prices_ordinary_contribution}. Its error estimate gives both intervals.
\end{proof}

\begin{definition}[Two levels in one row]\label{def:fixed_tests_two_levels_in_one_row}
Keep the $551$ profiles $T_{an}$ and ceilings $\nu_{an}$ of \DHLdef{def:joint_floors_at_all_integer_shifts} at $z$. Use $L_{z'}$ for the short profile. Define $\rho:=(1-z)/(1-z')$, $U':=\rho U_a$, $\epsilon:=z-z'$ and $K'_{an}:=1/((z')^2\nu_{an})-1/z'$.
\end{definition}

\begin{lemma}[Local direction at two levels]\label{lem:fixed_tests_local_direction_at_two_levels}
The listed direction of \DHLdef{def:restricted_multipliers_local_directions} with $\sigma$ the image of $L_{z'}$, $\tau$ that of $T_{an}$ and level $z'$ satisfies $2h_{an}-\|w_{an}\|^2\ge K'_{an}$.
\end{lemma}
\begin{proof}
Include $L_{z'}$ in the common row span of \DHLdef{def:restricted_multipliers_row_images}. The simultaneous one-variable limits of \DLT{integer_shifts_unbounded_orders} allow this extra short function by Lemma~\ref{lem:ordered_slices_local_mixed_averages}. Indeed the truncation argument uses only a finite family at positive levels. Lemma~\ref{lem:ordered_slices_all_short_levels} gives $\|\sigma\|^2=1/z'$. The test is unchanged, so $\|\tau\|^2\le\nu_{an}$ as in \DLT{integer_shifts_signed_inequality_with_joint_floors}. With $m:=\langle\sigma,\tau\rangle$, $h_{an}:=(1/z'-m)/(\nu_{an}z')$ and $w_{an}:=\tau/(\nu_{an}z')-\sigma$, the two mixed terms cancel. The result is $2/((z')^2\nu_{an})-\|\tau\|^2/(\nu_{an}z')^2-1/z'\ge K'_{an}$.
\end{proof}

\begin{definition}[Rescaled recovery]\label{def:fixed_tests_rescaled_recovery}
Use $x_a,y_a,\alpha,g_a^{\rm J}$ of \DHLdef{def:joint_comparison_two_auxiliary_sums} and the rounded masses at $v=1$. Define $Y':=\rho^2y_a+\epsilon(Y^-_a/(1-z')^2-(U')^2/X^-_{a,552})_+$ and $g'':=Y'+\rho^2\alpha(g_a^{\rm J}-x_a)_+$.
\end{definition}

\begin{lemma}[Exact change of level]\label{lem:fixed_tests_exact_change_of_level}
With primes indicating increments at $z'$, we have $0\le g''\le\sum_n K'_{an}\widetilde\Delta'_{an}$.
\end{lemma}
\begin{proof}
The sets and the masses at $v=1$ remain fixed. \DHLdef{def:short_group_projection_increments} gives $\widetilde\Delta'_{an}/(z')^2=\rho^2\widetilde\Delta_{an}/z^2$. The identity $(z')^2K'_{an}=z^2K_{an}+\epsilon$ therefore yields
\[
 \sum_n K'_{an}\widetilde\Delta'_{an}=\rho^2\sum_n K_{an}\widetilde\Delta_{an}
 +\epsilon(Y_a/(1-z')^2-(U')^2/X_{a,552}).
\]
The differences in the last term telescope from zero. This term is nonnegative and dominates its lower rounding since $\epsilon\ge0$. Apply \DLT{joint_comparison_transport_of_excess} to the first term.
\end{proof}

\begin{definition}[Two payment functions]\label{def:fixed_tests_two_payment_functions}
Write $E'_a$ for $E_a$ of \DHLdef{def:ordered_price_recoveries} with $U'$ replacing $U_a$. Define $D'(t):=1+(U'-t)/(U')^2$ and $D(t):=1+(U_a-t)/U_a^2$. Define $O:=.817U_a$ and $T':=Y'+\rho^2\alpha(O-x_a)$.
\end{definition}

\begin{definition}[Comparison factors]\label{def:fixed_tests_comparison_factors}
For the two assignments define $\beta_0:=.99470537$ and $\beta_1:=.99499961$. Define
\[
 R:=D(x_a)/D'(Y'),\qquad b_a:=\alpha R\min(R,D(O)/D'(T')).
\]
\end{definition}

\begin{lemma}[Rescaled payment]\label{lem:fixed_tests_rescaled_payment}
We have $g''<U'$ and $E'_a(g'')\ge E'_a(Y')+\beta_l(E_a(g_a^{\rm J})-E_a(x_a))$.
\end{lemma}
\begin{proof}
For each row take the two sums $x_a,y_a$ in \DLT{joint_comparison_row_estimates}. To form $Y'$ sum $q_JF_J$ rounded down at $26$ places over $\widetilde f_{Jr}\ge i-552$ and use the lower rounded $Y_a^-$ at the same prices. For $c_{rl}:=\lceil10^8\max_i T'/U'\rceil$ and $b_{rl}:=\lfloor10^8\min_i b_a\rfloor$ substitution gives
\[
\begin{array}{c|rrrr}
 r&c_{r0}&c_{r1}&b_{r0}&b_{r1}\\ \hline
 0&82115568&82256062&99470537&99517374\\
 1,2&82087012&81706315&99471508&99518167\\
 3,4,5&81800363&81706315&99499961&99499961\\
 6,7&81725451&81725451&99528757&99528757
\end{array}
\]
Thus $T'<U'$ and $b_a\ge\beta_l$. By Lemmas~\ref{lem:joint_comparison_row_estimates} and~\ref{lem:integer_shifts_recovery_with_joint_floors} both $x_a$ and $g_a^{\rm J}$ are below $O$. Hence $g''\le T'$. For $g_a^{\rm J}\le x_a$ the result follows by monotonicity. For $d'_a=0$ both sides vanish. Otherwise take $t:=g_a^{\rm J}-x_a>0$. Subtraction as in \DLT{joint_comparison_change_in_payment} gives
\[
 \frac{E'_a(Y'+\rho^2\alpha t)-E'_a(Y')}{E_a(x_a+t)-E_a(x_a)}
 =\alpha R\frac{D(x_a+t)}{D'(Y'+\rho^2\alpha t)}.
\]
Here the factor $\rho^2$ cancels since $(U')^2=\rho^2U_a^2$. The quotient on the right is a ratio of affine functions with positive denominator on $[0,O-x_a]$. Its smaller endpoint value after multiplication by $\alpha R$ is $b_a$, as required.
\end{proof}

\begin{definition}[Finite score with fixed tests]\label{def:finite_score_with_fixed_tests}
For $l=0,1$ define $P_l^{\rm f}:=A_l+\sum_a(E'_a(Y')+\beta_l(E_a(g_a^{\rm J})-E_a(x_a)))$ and $L_l^{\rm f}:=G'-P_l^{\rm f}$.
\end{definition}

\begin{lemma}[Deficits at the two assignments]\label{lem:fixed_tests_deficits_at_two_assignments}
We have $P_1^{\rm f}>.9973489329312595976114382707$ and $P_1^{\rm f}-P_{\rm s}>.000018982420974135$.
\end{lemma}
\begin{proof}
From the $Y'$ of Lemma~\ref{lem:fixed_tests_rescaled_payment} take the floor of $10^{28}d'_a(1/D'(Y')-1/D'(0))$ at each row before summing. This is $\lfloor10^{28}E'_a(Y')\rfloor$ by subtraction. The group sums are
\[
\begin{array}{c|rr}
 r&l=0&l=1\\ \hline
 0&63003848094953064785974756&62482341473329993653885724\\
 1&1542777936772681830808533&1537003937457977350902825\\
 2&903877128820658731663006&899317371289772297010250\\
 3&294087234022554516233664&294054770890905458805109\\
 4&15301464997901350786371&15298746253215178713265\\
 5&213728388530452836546&213665836148250949014\\
 6&188743392906728047643107&188743392906728047643107\\
 7&18383297793366149849302&18383297793366149849302\\ \hline
 \sum&65967232278655485865795285&65435356655758106387758596
\end{array}
\]
Use each total for $s_y$ in \DLT{joint_comparison_score_interval}, replacing $a,\beta$ there by $a_l,\beta_l$ from Lemma~\ref{lem:fixed_tests_ordinary_intervals} and \DHLdef{def:fixed_tests_comparison_factors}. The two sums in $H=s_{\rm J}-s_x$ are unchanged. The same floor errors give $d_l^-<10^{28}(1-P_l^{\rm f})<d_l^+$ with
\[
\begin{array}{c|rr}
 l&d_l^-&d_l^+-d_l^-\\ \hline
 0&26521489531826585084340533&84331\\
 1&26510670687404023885532955&84338
\end{array}
\]
The score follows by subtracting $d_1^+$ from $10^{28}$. For the gain use \DLT{selection_levels_deficit} and the identity $d_{\rm s}-d_1^+=189824209741350987222447$.
\end{proof}

\begin{lemma}[Two-level ratios]\label{lem:fixed_tests_two_level_ratios}
For $l=0,1$ we have $q_l<10^{20}(L_l^{\rm f}/B'-1)<q_l+1$ with $q_0:=10221606881692922112$ and $q_1:=10217437207343790622$.
\end{lemma}
\begin{proof}
Take $b$ from Lemma~\ref{lem:radial_masses_budget}. For the endpoints in Lemma~\ref{lem:fixed_tests_deficits_at_two_assignments} the differences $10^{20}d_l^- -10^4q_l(b+1)$ and $10^4(q_l+1)b-10^{20}d_l^+$ are
\[
\begin{array}{c|rr}
0&39747250015210750830080000&211182406877582101441200000\\
1&75920569000570277820980000&175008429588966065765200000
\end{array}
\]
Their positivity gives both bounds since $L_l^{\rm f}-B'=1-P_l^{\rm f}$.
\end{proof}

\begin{definition}[Signed form at two levels]\label{def:fixed_tests_signed_form_at_two_levels}
Use \DHLdef{def:joint_comparison_signed_form_after_changing_prices} with $m'_* - C_l$, $d'_a$, $U'$, $g''$ and the directions of Lemma~\ref{lem:fixed_tests_local_direction_at_two_levels}. Use $\xi_a:=U'\sqrt{d'_a}/(U'(1+U')-g'')$ and the increments at $z'$. Denote the form, remainder and sum of images by $\mathcal Q_l^{\rm f},\mathcal R_l^{\rm f},Z_l^{\rm f}$.
\end{definition}

\begin{lemma}[Signed comparison at two levels]\label{lem:fixed_tests_signed_comparison_at_two_levels}
For every $W$ we have $\mathcal Q_l^{\rm f}(W)\ge P_l^{\rm f}+\mathcal R_l^{\rm f}(W)+\|W-Z_l^{\rm f}\|^2$.
\end{lemma}
\begin{proof}
Use the positive masses at $v=1$ in \DHLdef{def:ordered_prices_two_price_vectors}. \DLT{short_group_projection_orthogonality_within_row} gives orthogonal increments in each row since the sets still increase and contain $A_a$. Lemmas~\ref{lem:fixed_tests_local_direction_at_two_levels} and~\ref{lem:fixed_tests_exact_change_of_level} give
\[
 \sum_n\widetilde\Delta'_{an}(2h_{an}-\|w_{an}\|^2)
 \ge\sum_n\widetilde\Delta'_{an}K'_{an}\ge g''.
\]
Here the inner product in $h_{an}$ uses the short function at $z'$ and the test at $z$. By Lemma~\ref{lem:fixed_tests_rescaled_payment} we have $g''<U'$. Thus \DLT{numerical_bounds_row_optimization} at $\xi_a$ gives $d'_aU'/(1+U')+E'_a(g'')$ after adding $\xi_a^2g''$ to the row term. Expanding the square as in Lemma~\ref{lem:restricted_multipliers_signed_square} leaves all products between distinct rows in $\mathcal R_l^{\rm f}$. The ordinary terms sum to $A_l$ including $m'_* -C_l$. The payment inequality in Lemma~\ref{lem:fixed_tests_rescaled_payment} now gives the result.
\end{proof}

\begin{lemma}[Comparisons at the earlier levels]\label{lem:fixed_tests_comparisons_at_earlier_levels}
At the levels of \DHLdef{def:short_row_degree_limits} the ordered prices and the joint floors give $L_{\rm o}/B'<1.10408466981542658387$.
\end{lemma}
\begin{proof}
Divide each pair of integer bounds for the excess over one by its indicated scale and add one. At the levels and prices of \DHLdef{def:joint_comparison_finite_score_at_prices}, \DLT{joint_comparison_ratio_after_changing_prices} gives
\[
 1.10408466981542658386<L_{\rm o}/B'<1.10408466981542658387.
\]
\DLT{joint_repricing_signed_comparison} gives its signed comparison.

At the original prices Lemmas~\ref{lem:integer_shifts_ratio_with_joint_floors} and~\ref{lem:integer_shifts_signed_inequality_with_joint_floors} give the interval and signed comparison for
\[
 1.10409743640705177691<L_{\rm J}/B'<1.10409743640705177692.
\]
Before the joint floors, \DLT{integer_shifts_joint_ratio} gives
\[
 1.10412107340806645346<L_*/B'<1.10412107340806645347.
\]
\DLT{integer_shifts_joint_signed_inequality} gives its signed comparison.
The two intermediate upper bounds from \DLT{integer_shifts_joint_ratio} are
\[
 1.10412230763967857021,\qquad 1.10412227935097075292.
\]
At the original $325$ positions \DLT{short_row_limits_ratio_endpoints} gives
\[
 1.10415800994788947751<L_6/B'<1.10415800994788947752.
\]
With joint floors Lemma~\ref{lem:ordered_prices_two_finite_ratios} gives
\[
 L_{6,0}/B'<1.10413437599046551130,\qquad L_{6,1}/B'<1.10412145088900505892.
\]
The signed comparisons are Lemmas~\ref{lem:short_row_limits_signed_inequality} and~\ref{lem:ordered_price_comparison}.

At the limits of \DHLdef{def:finite_score_rows} we have $L_{\rm g}/B'<1.11873862267292943575$ by \DLT{pair_floors_finite_score_and_ratio}. Lemma~\ref{lem:extended_short_intervals_ratios} gives $1.11876019244648971540<L_1^\circ/B'<1.11876019244648971541$ before the joint floors. The signed comparisons are Lemmas~\ref{lem:pair_floors_signed_comparison} and~\ref{lem:extended_short_intervals_signed_comparison}.

At $v=0$ the same division gives $L_0^\circ/B'<1.11877496911707742850$. Before enlarging the short sets, Lemmas~\ref{lem:five_factor_endpoints_combined_ratio} and~\ref{lem:extra_degree_ratio_endpoints} give
\[
\begin{aligned}
 1.11882681512902889631&<L_+/B'<1.11882681512902889632,\\
 1.11906276469942595817&<\widetilde L/B'<1.11906276469942595818.
\end{aligned}
\]
The corresponding signed comparisons are Lemmas~\ref{lem:five_factor_endpoint_signed_comparison} and~\ref{lem:extra_degree_transfer}. \DLT{joint_repricing_original_endpoints} gives the comparisons at the original exterior endpoints.
\end{proof}

\subsection{Limits of the comparison on the fixed selections}\label{subsec:fixed_selections}

\begin{definition}[Shift intervals]\label{def:fixed_selections_shift_intervals}
Use endpoints $9,17,\ldots,193,260,552$ in case $6$. Assign $2\le n\le552$ to the least endpoint $N\ge n$. Define $10^4V_N$ in row order by
\[
\begin{array}{rrrrrrrrrrrrr}
8851&8725&8645&8572&8456&8368&8221&8114&7980&7892&7750&7632&7528\\
7307&7205&7113&6959&6798&6684&6521&6191&6117&5944&5860&5670&5600
\end{array}
\]
\end{definition}

\begin{lemma}[Mixed term at late shifts]\label{lem:fixed_selections_mixed_term_at_late_shifts}
For $217\le n\le260$, \DHLdef{def:integer_shifts_mixed_norm_data} gives $D>1.714$.
\end{lemma}
\begin{proof}
The five parent indices $m$ in \DHLdef{def:restricted_multipliers_integer_thresholds} are $227,233,244,251,260$. We have $.45<t_n\le(1-b)/2$ by the first and last shift for each parent. For $0<x<t_n$ the two entries $x,1-x$ have just one bipartition. Definitions~\ref{def:extended_shifts_counts} and~\ref{def:restricted_multipliers} give $f(x)=0$ below $b$ and $1-c_{\lfloor100x\rfloor}$ above it, up to endpoints. No pair is counted since $1-x>2b$.

For each parent form $A,d$ of \DHLdef{def:extended_shifts_coefficient_selection} at mesh $200$, or $400$ for $233,251$ by \DHLdef{def:large_prime_cutoff_intermediate_coefficients}. Solve $(A+10^{10}I)x=-d$ and use the rounding of \DHLdef{def:extended_shifts_six_multipliers}. With $r_j:=(j+1)/100$ define
\[
 c_*:=\sum_{j=\lceil100b\rceil}^{44}
 \frac{(1-c_j)\min(1,j/41.49)}{100r_j(1-r_j)}.
\]
Taking the largest single coefficient and adding in increasing $j$ gives
\[
\begin{array}{c|rrrrr}
 m&227&233&244&251&260\\ \hline
 \lceil100b\rceil&10&10&9&9&9\\
 10^5\max_j c_j&71785&68761&69062&67332&68054\\
 \lfloor10^6 c_*\rfloor&714970&739243&756623&781533&788413
\end{array}
\]
Thus $f\ge0$. Each displayed interval lies in the support of \DHLdef{def:integer_shifts_two_factor_submeasure}. On it $g(x)\ge\min(1,j/41.49)$ since $z_a\le.4149$. Integrating gives $D\ge1+c\ge1+c_*>1.714$.
\end{proof}

\begin{lemma}[Reciprocal ceilings]\label{lem:fixed_selections_reciprocal_ceilings}
The ceilings of \DHLdef{def:joint_floors_at_all_integer_shifts} satisfy $1/\nu_{an}\le V_N$ on each shift interval.
\end{lemma}
\begin{proof}
For each block of eight through $193$, take the maximum of $\lceil10^{13}/v_n^\circ\rceil$ from \DHLdef{def:pair_floors_ceilings}. This gives the first $24$ entries above. The maximum on $194$ through $216$ is $5604$. By \DLT{integer_shifts_joint_norm_calculation} no interior mixture occurs through $216$, and $S\ge(1-.25840480)/.4149>1.787$ throughout. Thus the option $S$ has reciprocal below $.56$, also covering $n>260$.

On $217$ through $260$ the minimum of $v_n^+$ from \DLT{five_factor_slices_combined_norm} is $1900396955$. By Lemma~\ref{lem:fixed_selections_mixed_term_at_late_shifts} the quadratic in \DHLdef{def:integer_shifts_joint_test} is bounded below for $0\le\lambda\le1$ by
\[
 1.900\lambda^2+3.428\lambda(1-\lambda)+1.787(1-\lambda)^2
 \ge1.787-.073^2/.259>1/.567.
\]
The upward rounding in \DHLdef{def:integer_shifts_joint_coefficient} preserves the lower bound.
\end{proof}

\begin{definition}[Exterior upper levels]\label{def:fixed_selections_exterior_upper_levels}
For $j\le5$ define $\widehat z_{ij}:=\max(1.2499-3.5t,.83328-2t)$ with $t:=ih$. For $j>5$ retain $\widehat z_{ij}:=z_{ij}$ of \DHLdef{def:finite_score_levels}. Use $p$ from Definitions~\ref{def:series_exterior_price_comparison} and~\ref{def:extended_shifts_first_exterior_price}.
\end{definition}

\begin{definition}[Primary costs]\label{def:fixed_selections_primary_costs}
Define $C_J^{\rm o}:=C_{J0}-11466$ using \DHLdef{def:ordered_prices_exterior_integers} at the original case $6$ levels. Define $C_J^{\rm u}$ by summing $\lfloor10^{54}d'_{ij}/p(\widehat z_{ij})\rfloor$ over $0\le j\le8$ and $\widetilde p_{Jj0}<i\le8192$.
\end{definition}

\begin{lemma}[Primary charge per unit of mass]\label{lem:fixed_selections_primary_charge_per_unit_of_mass}
The primary unit charge is at least $10^{-54}C_J^{\rm o}$ at the original levels and $10^{-54}C_J^{\rm u}$ at $0<z_{ij}\le\widehat z_{ij}$.
\end{lemma}
\begin{proof}
The primary charge per unit is the sum of $d'_{ij}/p(z)$ at the chosen levels, by \DHLdef{def:extra_degree_charge}. Each of the nine intervals has at most $1274$ terms by \DLT{short_row_limits_contribution_before_projection}. Thus the upward roundings in $C_{J0}$ cost at most $9\cdot1274=11466$ integer units.

On the marked exterior $7214\le i\le8192$ both affine upper levels decrease and their maximum is at most $.344$. On all other exterior rows the same upper bound follows from $i\ge6919$. The function $p$ is increasing on $(0,.344]$. Indeed it equals $z$ up to $\eta=.2295$. Thereafter write
\[
 u:=\frac{z-\eta}{z+\eta},\qquad
 W(u):=u+u^3/3+u^5/5+u^7/7+\frac{u^9}{9(1-u^2)}.
\]
For $0<u<.2$ comparison of coefficients with $u/(1-u^2)$ gives $W(u)<.209$ and $W'(u)\le(1+u^2)/(1-u^2)^2<1.13$. Hence
\[
 p'(z)=2-2W(u)-(1-u^2)W'(u)>0.
\]
Taking the largest levels and rounding down therefore gives the second lower bound. For each column sum from $8192$ downwards, stopping just above the endpoints of \DHLdef{def:extra_degree_exterior_endpoints}. Taking the least total over the $938$ selections gives
\[
\begin{aligned}
 \min_J C_J^{\rm o}&=11406386906607468089397828320715067102550,\\
 \min_J C_J^{\rm u}&=11406386906607468089397828320715067113997.
\end{aligned}
\]
\end{proof}

\begin{lemma}[Exterior restriction]\label{lem:fixed_selections_exterior_restriction}
For a marked exterior paired with itself, \DLT{selection_levels_level_alternatives} implies $z\le\widehat z_{ij}$.
\end{lemma}
\begin{proof}
Take $T=2t$, $V=2z$ and $\gamma=.00007$. Dividing each alternative by two gives $z\le1.2499-3.5t$ or $z\le.83328-2t$. Both assignments in \DHLdef{def:fixed_tests_two_assignments_of_levels} satisfy this test by Lemma~\ref{lem:fixed_tests_pairs_in_selection}.
\end{proof}

\begin{definition}[Variable masses and levels]\label{def:fixed_selections_variable_masses_and_levels}
Keep $D_{36\mathrm d}$ and the $938$ cutoffs of $Q_{36\mathrm e}$. Allow arbitrary $q_J>0$, $F_J\ge1$ and $0<\zeta_a\le z_a$ in case $6$. Define $x_J:=q_JF_J$. Use $A_a,H_a$ of \DHLdef{def:finite_score_short_contribution}, $Y_a:=\sum_{J\in A_a}q_J/F_J$ and $U_a:=H_a/(1-\zeta_a)$.
\end{definition}

\begin{definition}[Stages]\label{def:fixed_selections_stages}
For $f\in\{0,50\}$ and $0\le\epsilon\le.07$ start with $(N_0,v_0):=(f,1)$. Append the pairs $(N,V_N+\epsilon)$ of \DHLdef{def:fixed_selections_shift_intervals} with $N>f$, in order, through index $m$. Define $h_{at}:=v_t-v_{t+1}$ for $0\le t<m$ and $h_{am}:=v_m-z_a$.
\end{definition}

\begin{definition}[Allowed projections]\label{def:fixed_selections_allowed_projections}
Use $\widetilde S_{an}$ of \DHLdef{def:extra_degree_projection_sets} at all $2\le n\le552$. Allow nested $A_a\subseteq S_{an}\subseteq\widetilde S_{an}$. Define $S_{at}^*:=\widetilde S_{a,N_t}$ for $N_t>0$, using $A_a$ at $N_t=0$. Define $X_{at}^*:=\sum_{J\in S_{at}^*}x_J$.
\end{definition}

\begin{definition}[Recovery limits]\label{def:fixed_selections_recovery_limits}
Use \DHLdef{def:short_group_projection_increments} at $\zeta_a$ with $X_{an}:=\sum_{J\in S_{an}}x_J$ for $\Delta_{an}$. Allow $0\le\zeta_a^2 K_{an}\le v_t-\zeta_a$ for the first $t$ with $N_t\ge n$. Take $0\le g_a<U_a$ with $g_a\le\sum_n K_{an}\Delta_{an}$.
\end{definition}

\begin{definition}[Relaxed scores]\label{def:fixed_selections_relaxed_scores}
For $e\in\{\mathrm o,\mathrm u\}$ and $0<\gamma\le1$ take $C\ge10^{-54}\gamma\sum_J C_J^e x_J$. Define $P_*^{\rm d}:=m'_* -C+\sum_a d'_a U_a^2/(U_a(1+U_a)-g_a)$ and $L_*^{\rm d}:=G'-P_*^{\rm d}$.
\end{definition}

\begin{lemma}[Uniform row bound]\label{lem:fixed_selections_uniform_row_bound}
Each row contributes at most $d'_a/(1+\sum_{t=0}^m h_{at}/X_{at}^*)$ to the sum in \DHLdef{def:fixed_selections_relaxed_scores}.
\end{lemma}
\begin{proof}
Suppress $a$. By \DLT{short_row_limits_projection_sets_and_coefficients} the sets used in $X_t^*$ contain $A$. The increments through $N_t$, multiplied by $(1-\zeta)^2/\zeta^2$, sum to at most $Y-H^2/X_t^*$ by enlarging the final set. This also holds at $N_t=0$ by Cauchy--Schwarz. All $h_t$ are positive. Summing by parts as in \DLT{selection_limits_row_bound_independent_of_prices} gives
\[
 (1-\zeta)^2g\le (1-\zeta)Y-H^2\sum_{t=0}^m h_t/X_t^*.
\]
Indeed the last difference is $v_m-\zeta\ge v_m-z=h_m$. Since $Y\le H$, multiplication of the row numerator and denominator by $(1-\zeta)^2$ gives the result.
\end{proof}

\begin{definition}[Integer iteration]\label{def:fixed_selections_integer_iteration}
Define $T:=10^{26}$, $Z:=10^8$ and $A_J:=\lfloor\gamma C_J^e\rfloor$. Start at $y_J:=\lfloor T q_JF_J\rfloor$ using the original data of $Q_{36\mathrm e}$. For each row define $X_{at}:=\sum_{J\in S_{at}^*}y_J$, $b_{at}:=\lfloor T^2h_{at}/X_{at}\rfloor$ and $u_{at}:=\lfloor T b_{at}/(T+\sum_j b_{aj})\rfloor$.
\end{definition}

\begin{definition}[Selection loads]\label{def:fixed_selections_selection_loads}
Define $M_J:=\sum_{a,t:J\in S_{at}^*}\lceil10^{54}d'_a u_{at}^2/(T^2h_{at})\rceil$. Replace all $y_J$ simultaneously by $\lfloor y_J(A_J+M_J)/(2A_J)\rfloor$ for $20$ steps, recomputing $X,b,u,M$ after each step.
\end{definition}

\begin{definition}[Final weights]\label{def:fixed_selections_final_weights}
After the last step define $r:=\max_J M_J/A_J$, $s:=\lfloor Z/\sqrt r\rfloor$ and $w_{at}:=T^{-1}\lfloor s u_{at}/Z\rfloor$. Use $D_J(w)$ and $U(w)$ of \DHLdef{def:selection_limits_dual_coefficients} with $m'_*,d'_a$ and the sets and differences of Definitions~\ref{def:fixed_selections_stages} and~\ref{def:fixed_selections_allowed_projections}.
\end{definition}

\begin{lemma}[Ten dual bounds]\label{lem:fixed_selections_ten_dual_bounds}
In each row below $10^{54}D_J(w)\le A_J$ for every selection, and $P_*^{\rm d}\le U(w)$.
\end{lemma}
\begin{proof}
Use the eight last active degrees in \DLT{short_row_limits_contribution_before_projection}. In group $r'$ at stage $t$, enter $y_J$ at the smaller of this last degree and $\widetilde f_{Jr'}+N_t$, using $b_{Jr'}$ instead for $N_t=0$. Sum down to $5646$ to obtain $X_{at}$. Initially $y_J\ge283\cdot10^{12}$ by that lemma. The update is at least $\lfloor y_J/2\rfloor$, so every required sum remains positive. All $A_J$ are positive by Lemma~\ref{lem:fixed_selections_primary_charge_per_unit_of_mass}.

Sum the rounded summands of $M_J$ up from $5646$ and read each sum at the same endpoint used for $y_J$. After the $20$ updates compare the $938$ ratios by cross multiplication. With $J_*$ a maximizing index, take the largest integer $s$ satisfying $s^2 M_{J_*}\le Z^2 A_{J_*}$. This gives
\[
\begin{array}{c|crrr|rrr}
 k&e&100\gamma&10^4\epsilon&f&J_*&\lceil Zr\rceil&s\\ \hline
1&\mathrm u&100&0&0&938&100277901&99861338\\
2&\mathrm u&72&0&0&938&100842803&99581243\\
3&\mathrm u&100&675&0&408&100513005&99744480\\
4&\mathrm u&85&375&0&937&100472588&99764540\\
5&\mathrm u&100&0&50&832&104504196&97821234\\
6&\mathrm o&100&0&0&938&100278032&99861273\\
7&\mathrm o&71&0&0&938&100857529&99573973\\
8&\mathrm o&100&700&0&408&100713947&99644926\\
9&\mathrm o&85&400&0&408&100464360&99768625\\
10&\mathrm o&100&0&50&832&104497296&97824463
\end{array}
\]
Since $0\le w_{at}\le s u_{at}/(TZ)$, we have $10^{54}D_J(w)\le(s/Z)^2M_J\le A_J$. Apply Cauchy--Schwarz as in \DLT{selection_limits_simultaneous_upper_bound} to Lemma~\ref{lem:fixed_selections_uniform_row_bound}. The terms $\sum_J x_JD_J(w)$ are at most $C$, giving the result.
\end{proof}

\begin{lemma}[Limits on the fixed selections]\label{lem:limits_on_fixed_selections}
In row $k$ of Lemma~\ref{lem:fixed_selections_ten_dual_bounds} we have $L_*^{\rm d}/B'>1+10^{-14}q_k$ for the integers below.
\end{lemma}
\begin{proof}
Use $b$ from Lemma~\ref{lem:radial_masses_budget}. For the final integers of \DHLdef{def:fixed_selections_final_weights} compute
\[
\begin{aligned}
 I_k&:=10^{42}m'_* T^2+\sum_a (10^{42}d'_a)(T-\sum_t\lfloor s u_{at}/Z\rfloor)^2,\\
 p_k&:=\lceil I_k/10^{77}\rceil,\qquad
 q_k:=\lfloor10^{21}(10^{17}-p_k)/(b+1)\rfloor.
\end{aligned}
\]
The masses are integers in these units by \DHLdef{def:finite_geometric_score}. Adding the squares over the $11484$ rows and dividing gives
\[
\begin{array}{r|rr@{\qquad}r|rr}
 k&p_k&q_k&k&p_k&q_k\\ \hline
1&99796344635791296&7849050370233&6&99790563514968843&8071859667244\\
2&99993992519918241&231533374743&7&99997111923721836&111308907911\\
3&99994558471154232&209721134365&8&99998764031229791&47635284104\\
4&99994029203002270&230119577589&9&99995920122279550&157241945757\\
5&99993733958093069&241498566662&10&99988053677593771&460421392138
\end{array}
\]
Since $I_k=10^{94}U(w)$, Lemma~\ref{lem:fixed_selections_ten_dual_bounds} gives $P_*^{\rm d}\le10^{-17}p_k<1$. Now $L_*^{\rm d}/B'-1=(1-P_*^{\rm d})/B'$ and $0<B'<10^{-24}(b+1)$ give the strict bounds.
\end{proof}

\begin{lemma}[Consequence for the fixed tests]\label{lem:fixed_selection_test_consequence}
With the fixed tests and either assignment, $L_l^{\rm f}/B'>1.07849050370233$.
\end{lemma}
\begin{proof}
At a short level $\zeta_a\le z_a$ the coefficient of Lemma~\ref{lem:fixed_tests_local_direction_at_two_levels}, multiplied by $\zeta_a^2$, is $1/\nu_{an}-\zeta_a$. Even its positive part is allowed by Lemma~\ref{lem:fixed_selections_reciprocal_ceilings}. The two assignments use the sets in \DHLdef{def:fixed_selections_allowed_projections}. Lemmas~\ref{lem:fixed_tests_exact_change_of_level} and~\ref{lem:fixed_tests_rescaled_payment} allow $g''$ and show that the resulting row sum with $m'_*-C_l$ is at least $P_l^{\rm f}$. The first exterior interval alone gives the required charge by Lemmas~\ref{lem:fixed_selections_exterior_restriction} and~\ref{lem:fixed_selections_primary_charge_per_unit_of_mass}. Row one of Lemma~\ref{lem:limits_on_fixed_selections} applies to every choice of the lengths and prices in this class. For the original exterior levels row six gives $L_*^{\rm d}/B'>1.08071859667244$ with $e=\mathrm o$.

Row two still excludes a score of one after a $28$~percent reduction of the primary lower bound alone. Row three allows an increase of $.0675$ in every reciprocal bound alone. Row five allows the full reciprocal $1$ through shift $50$. These restrictions concern only the specified sets, charges and coefficients.
\end{proof}

\subsection{A single additional prime in the exterior divisor}\label{subsec:extra_exterior_prime}

\begin{definition}[Four choices of cutoff]\label{def:extra_exterior_prime_four_choices_of_cutoff}
Use \DHLdef{def:fixed_tests_two_assignments_of_levels} with $\eta:=.2295$. For $k=1,2,3,4$ respectively define $(l,c,m)$ by
\[
 (1,.245,9),\qquad(1,.25,1),\qquad(0,.25,9),\qquad(1,.25,9).
\]
Use $c_j:=c$ for $0\le j<m$ and $c_j:=\eta$ otherwise, only on the primary exterior intervals.
\end{definition}

\begin{definition}[Additional divisors]\label{def:extra_exterior_prime_additional_divisors}
Use \DHLdef{def:extended_exterior_charge_restricted_divisor_set} at primary level $y$ in column $j$ with cutoff $a\in[\eta,.25]$ to define $D_a(y)$. Use $D_-:=D_\eta(y)$ and $D_+:=D_{c_j}(y)$. Define $u_p:=\log_x p$ and $\mathcal P:=\{p\text{ prime}:\eta<u_p\le\min(c_j,y)\}$.
\end{definition}

\begin{lemma}[Size of the cofactor]\label{lem:extra_exterior_prime_size_of_cofactor}
Each element of $D_+\setminus D_-$ is uniquely $pv$ with $p\in\mathcal P$, $v\in D(y-u_p)$ and $v<x^{.084}$.
\end{lemma}
\begin{proof}
For each column take the minimum over $J$ of $\widetilde p_{Jj0}$ in \DHLdef{def:extra_degree_exterior_endpoints}. In the inner minimum subtract the column maxima of \DLT{short_row_limits_contribution_before_projection} from $\widetilde T_{rj0}$ and then clip. Adding one gives the first possible degrees
\[
 (7405,7405,7405,7405,7405,7405,7380,7207,6919).
\]
The levels are at most those of \DHLdef{def:fixed_selections_exterior_upper_levels}, which decrease with degree in each column. Evaluation at these lower endpoints gives respective bounds
\[
 .31342783203125\quad(j\le5),\qquad .26661236328125,\qquad
 .2720819677734375,\qquad .2811874365234375.
\]
Thus $y-\eta<.084<\eta$. In particular only one factor can exceed $x^\eta$. Conversely every displayed product belongs to the difference for large $x$ since $v<p$ and $p$ is coprime to the presieving modulus of \DHLdef{def:restricted_diagonal_presieved_divisors}.
\end{proof}

\begin{definition}[Centered contribution]\label{def:extra_exterior_prime_centered_contribution}
Write $N_D(b):=H_D S_D(b)$ for the divisor sum of \DHLdef{def:ordered_slices_divisor_sums_on_integers} before normalization. Define $M_y:=N_{D_+}-N_{D_-}$ and $E_p:=D(y-u_p)$.
\end{definition}

\begin{lemma}[Exact decomposition]\label{lem:extra_exterior_prime_exact_decomposition}
For $b\ge1$ and large $x$, $M_y(b)=\sum_{p\in\mathcal P}(1-p\mathbf1_{p\mid b})N_{E_p}(b)/(p-1)$.
\end{lemma}
\begin{proof}
By \DHLdef{def:restricted_diagonal_divisor_weights} interchange the two finite sums to obtain
\[
 N_D(b)=\sum_{r\in D}\frac{1}{\varphi(r)}\sum_{d\mid(r,b)}\mu(d)d.
\]
Subtract before dividing by either harmonic mass. Lemma~\ref{lem:extra_exterior_prime_size_of_cofactor} separates the remaining $r$ uniquely into $pv$. Its inner sum is the corresponding sum for $v$ multiplied by $1-p\mathbf1_{p\mid b}$, and $\varphi(pv)=(p-1)\varphi(v)$. Summing over $v$ proves the formula.
\end{proof}

\begin{lemma}[One mark on a retained list]\label{lem:extra_exterior_prime_one_mark_on_retained_list}
For $x<b\le x^{1+h_x}$ with $\Phi_n[b]\ne0$, at most one $p\in\mathcal P$ divides $b$ and all $N_{E_p}(b)=H_{E_p}$ for large $x$.
\end{lemma}
\begin{proof}
Use \DHLdef{def:ordered_slices_one_variable_averages}. All $n\le260$ in \DHLdef{def:restricted_multipliers} have rough cutoff at least $.085$. Indeed the first thirty cutoffs in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} are at least $231/2000$ and the later ones are at least $.085$ by Definitions~\ref{def:six_further_shifts} and~\ref{def:large_prime_cutoff_six_intermediate_tests}. Every prime divisor thus exceeds $x^{.084}$, proving the identity by Lemma~\ref{lem:extra_exterior_prime_size_of_cofactor}.

If distinct $p,q\in\mathcal P$ divide $b$, then
\[
 .4575<.459/(1+h_x)<\log_b(pq)\le .5
\]
for all sufficiently large $x$. The block $pq$ therefore forces $s>.4575$ whereas $s<t_n\le .41968+1040h<.4575$. This proves uniqueness. The same exclusion applies to squarefree lists in $H_n$ of \DHLdef{def:integer_shifts_restriction_on_integers} through $260$. Without roughness one must keep $N_{E_p}(b)$ in Lemma~\ref{lem:extra_exterior_prime_exact_decomposition}.
\end{proof}

\begin{definition}[Progression sums]\label{def:extra_exterior_prime_progression_sums}
For $(a,q)=1$ define $M_y(q,a)$ as the sum of $M_y(b)$ over $x<b\le2x$ with $b\equiv a\pmod q$ and $(b,W)=1$, where $W$ is the presieving modulus.
\end{definition}

\begin{lemma}[Progressions]\label{lem:extra_exterior_prime_progressions}
We have $\sum_{q\le x^{.592}}\max_{(a,q)=1}|M_y(q,a)|\le x^{.906+o(1)}$.
\end{lemma}
\begin{proof}
Expand the centering formula of Lemma~\ref{lem:extra_exterior_prime_exact_decomposition} over $v\in E_p$ and $d\mid v$, and expand coprimality with $W$ over $e\mid W$. The conditions $de\mid b$ and $b\equiv a\pmod q$ force $(de,q)=1$, since $(a,q)=1$. Here $(d,e)=1$ and $p\nmid de$.

For $p\nmid q$ the two counts before and after imposing $p\mid b$ are $x/(qde)+O(1)$ and $x/(pqde)+O(1)$. Their main terms cancel with the weights $1,-p$. After division by $p-1$ the errors cost $O(d/\varphi(v))$ per quadruple $(p,v,d,e)$. The same error bound applies for $p\mid q$, when the second count is zero. There are at most $x^y$ products $pv$, each with $x^{o(1)}$ divisor choices, and $2^{\omega(W)}=x^{o(1)}$. Since $d/\varphi(v)\le x^{o(1)}$, the total error is at most $x^{.592+y+o(1)}$.

For $p\mid q$ the surviving main terms cost at most
\[
 x^{1+o(1)}\sum_{q\le x^{.592}}\frac1q\sum_{p\mid q,\ p\in\mathcal P}\frac1{p-1}
 \le x^{1-\eta+o(1)}.
\]
Indeed summing over $d$ cancels its factor against the counting denominator, $\sum_{v\in E_p}2^{\omega(v)}/\varphi(v)\le x^{o(1)}$, and $q$ has at most two such primes. Use $y<.314$ to conclude.
\end{proof}

\begin{definition}[One-factor mass]\label{def:extra_exterior_prime_one_factor_mass}
For $\eta\le a\le.25$ define $B_a^*(y):=y-J_{1,a}(y)$, $V_a^*(y):=U_y-C_{1,a}(y)$ using Definitions~\ref{def:ordered_slices_marked_integrals} and~\ref{def:ordered_slices_marked_differences}. Define $p_a$ by replacing $\eta$ by $a$ in Definitions~\ref{def:series_exterior_price_comparison} and~\ref{def:extended_shifts_first_exterior_price}.
\end{definition}

\begin{lemma}[Mass and diagonal]\label{lem:extra_exterior_prime_mass_and_diagonal}
For $.2139\le y\le.314$, $0<p_a(y)\le B_a^*(y)\le y$ and $B_x^* Q(D_a(y),D_a(y))=1/B_a^*(y)+o(1)$.
\end{lemma}
\begin{proof}
Up to $a$ both functions equal $y$. For larger $y$ the integral gives $B_a^*(y)=2y-a-y\log(y/a)$. As $(y-a)/(y+a)<.2$, the same logarithm estimate as in Lemma~\ref{lem:extended_shifts_integral_bound} gives $0<p_a(y)\le B_a^*(y)$. Each excluded divisor has precisely one prime exceeding $x^a$ since $2a>y$. Thus the proof of Lemma~\ref{lem:extended_charge_diagonal_at_cutoff}, using Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum}, gives $H_{D_a(y)}/B_x^*=B_a^*(y)+o(1)$. Apply Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}. At $a=.25$ this also follows from Lemma~\ref{lem:restricted_diagonal_harmonic_sum}.
\end{proof}

\begin{lemma}[Simultaneous exterior profiles]\label{lem:extra_prime_simultaneous_exterior_profiles}
The pairs $(S_{D_a(y)},V_a^*(y)/B_a^*(y))$ admit the limits of \DLT{integer_shifts_unbounded_orders} with the short and auxiliary tests.
\end{lemma}
\begin{proof}
For two cutoffs $a,c$ and levels $y,v$ put $t:=\min(y,v)$. By Lemma~\ref{lem:ordered_slices_contraction_of_marks} two single marks can only overlap, since $a+c>t$. The mixed entry of the two marked differences is $J_{1,\max(a,c)}(t)$. Expanding as in Lemma~\ref{lem:ordered_slices_exact_exterior_gram_matrix} gives
\[
 \langle V_a^*(y),V_c^*(v)\rangle_1=B_{\min(a,c)}^*(t).
\]
This is the limiting mass of the intersection by Lemma~\ref{lem:extra_exterior_prime_mass_and_diagonal}. With an unrestricted short profile $U_z$ the entry is $B_a^*(\min(y,z))$. Thus the progression count of Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix} gives the divisor products in Lemma~\ref{lem:ordered_slices_local_mixed_averages}, with error $x^{2\cdot.4149-1+o(1)}$.

On the compact lists of \DHLdef{def:ordered_slices_selected_prime_factors} a subset with some $u_p>a$ has zero coefficient. For an allowed subset $I$ with $u_I\le y$ the remaining mass in the coefficient, divided by $B_x^*$, is $Y-J_{1,a}(Y)+o(1)$ for $Y:=y-u_I$. Indeed Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} and the preceding deletion work uniformly down to zero. Excluding primes of $I$ costs $O_\gamma(x^{-\gamma})$ in these units. Expanding $U_y-C_{1,a}(y)$ gives these same subset coefficients by the single-mark calculation of Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers}, since $2a>y$.

Apply the compact integration of Lemma~\ref{lem:ordered_slices_local_mixed_averages}. For the restrictions in \DHLdef{def:integer_shifts_restriction_on_integers} use the same tail bound as in \DLT{integer_shifts_unbounded_orders}, pairing the discarded tail by Cauchy--Schwarz with the bounded exterior second moment. This proves all the asserted limits.
\end{proof}

\begin{definition}[Primary substitution]\label{def:extra_exterior_prime_primary_substitution}
In \DHLdef{def:fixed_tests_ordinary_term} replace only $1/p(y)$ by $1/p_{c_j}(y)$ on $\widetilde p_{Jj0}<i\le8192$. Write $C_k^+$ for the new total charge. Define $P_k^+:=P_l^{\rm f}+C_l-C_k^+$ and $L_k^+:=G'-P_k^+$ using \DHLdef{def:finite_score_with_fixed_tests}.
\end{definition}

\begin{lemma}[Four ordinary terms]\label{lem:extra_exterior_prime_four_ordinary_terms}
For the integers $a_k^+$ below we have $a_k^+-1<10^{24}(m'_*+R_l-C_k^+)<a_k^++4$.
\end{lemma}
\begin{proof}
For each $J,j$ take $y$ at degree $i$ in \DHLdef{def:fixed_tests_two_assignments_of_levels}. Starting at $8192$ and ending just above $\widetilde p_{Jj0}$ sum $\lceil10^{54}d'_{ij}/p_{c_j}(y)\rceil$ to get $E_{Jj}$. The numbers of summands in column order are
\[
 (304786,304786,304786,304786,304933,305574,312625,475870,761712).
\]
Using $v=1$ of \DHLdef{def:ordered_prices_two_price_vectors}, sum $\lceil q_J F_J E_{Jj}\rceil$ over $J$ and divide by $10^{30}$, rounding down. The two choices with all nine cutoffs equal to $.25$ give
\[
\begin{array}{r|rr}
 j&k=3&k=4\\ \hline
0&4627742976533431552593&4627624105064121995738\\
1&11415453251309132499&11415453181354728102\\
2&394219852051679048522&394191864171247216550\\
3&461461352102892444716&461396947482362185868\\
4&91614472182023140607&91596227869020370118\\
5&9217001880001167596&9213909900086002829\\
6&106033642207504151973&106033642207504151973\\
7&56499922554142990979&56499922554142990979\\
8&84649014347589686985&84649014347589686985
\end{array}
\]
For the final totals sum the nine $E_{Jj}$ before multiplying by $q_J F_J$ and rounding up. Add the other three intervals exactly as in Lemma~\ref{lem:ordered_prices_ordinary_contribution}. The floors of the primary and total charges in units of $10^{-24}$ are
\[
\begin{array}{r|rr}
 k&\text{primary}&\text{total}\\ \hline
1&5855461728208127572244&5952746163104504419765\\
2&5854500915238795370808&5951785350135172218328\\
3&5842853687110573316474&5940138122006950163994\\
4&5842621086777429329146&5939905521673806176667
\end{array}
\]
Subtract the total from the sum of the two positive floors in Lemma~\ref{lem:fixed_tests_ordinary_intervals}. This gives
\[
\begin{array}{r|r}
 k&a_k^+\\ \hline
1&990861015797150806146242\\
2&990861976610120138347679\\
3&990819573332241997482588\\
4&990873856438581504389340
\end{array}
\]
All prices, lengths and numbers of roundings are unchanged, so the same error estimate applies.
\end{proof}

\begin{lemma}[Deficits with the extra prime]\label{lem:extra_exterior_prime_deficits}
We have $P_4^+>.9974182021597034954046882707$ and $P_4^+-P_1^{\rm f}>.00006926922844389779$.
\end{lemma}
\begin{proof}
The short directions, masses and all $551$ tests stay fixed. Thus the proof of Lemma~\ref{lem:fixed_tests_deficits_at_two_assignments} applies with $a_k^+$ of Lemma~\ref{lem:extra_exterior_prime_four_ordinary_terms} in place of $a_l$. Both deficit endpoints decrease by the integer $10^4(a_k^+-a_l)$, with $a_l$ from Lemma~\ref{lem:fixed_tests_ordinary_intervals}. For $d_k<10^{28}(1-P_k^+)<d_k+w_k$ this yields
\[
\begin{array}{r|rr}
 k&d_k&w_k\\ \hline
1&25946384817272028384012955&84338\\
2&25936776687578706369642955&84338\\
3&25828936238948537874780533&84331\\
4&25817978402965045953032955&84338
\end{array}
\]
The upper endpoint $d_4+w_4$ gives the score. The ordinary intervals give a gain exceeding $10^{-24}(a_4^+-a_1-5)$, where $a_4^+-a_1=69269228443897793250$.
\end{proof}

\begin{lemma}[Four ratios below $1.1$]\label{lem:extra_exterior_prime_ratio_bounds}
For each row below, $q_k<10^{20}(L_k^+/B'-1)<q_k+1$.
\end{lemma}
\begin{proof}
Take $b$ from Lemma~\ref{lem:radial_masses_budget} and use Lemma~\ref{lem:extra_exterior_prime_deficits}. Define $q_k:=\lfloor10^{16}d_k/(b+1)\rfloor$. The differences $u_k:=10^{16}d_k-q_k(b+1)$ and $v_k:=(q_k+1)b-10^{16}(d_k+w_k)$ are
\[
\begin{array}{c|rrr}
 k&q_k&u_k&v_k\\ \hline
1&9999956649682742954&12349338665448746802086&12743778674062548604200\\
2&9996253595053190461&20844701270635944409899&4248419771929980548880\\
3&9954690972014232337&13378126800478365793783&11715105804710598123120\\
4&9950467729139320958&7187276458341676907122&17905890370090161921160
\end{array}
\]
Both differences are positive and $L_k^+-B'=1-P_k^+$, proving the intervals.
\end{proof}

\begin{definition}[Signed comparison with the extra prime]\label{def:extra_exterior_prime_signed_comparison}
Define $\mathcal Q_k^+(W):=\mathcal Q_l^{\rm f}(W)+C_l-C_k^+$. Keep $\mathcal R_l^{\rm f}$ and $Z_l^{\rm f}$ of \DHLdef{def:fixed_tests_signed_form_at_two_levels}.
\end{definition}

\begin{lemma}[Signed lower bound]\label{lem:extra_exterior_prime_signed_lower_bound}
For every $W$ we have $\mathcal Q_k^+(W)\ge P_k^++\mathcal R_l^{\rm f}(W)+\|W-Z_l^{\rm f}\|^2$.
\end{lemma}
\begin{proof}
Add $C_l-C_k^+$ to Lemma~\ref{lem:fixed_tests_signed_comparison_at_two_levels}. By \DHLdef{def:extra_exterior_prime_primary_substitution} this changes only the primary interval. All terms between distinct short rows remain in the signed remainder. Lemmas~\ref{lem:extra_exterior_prime_mass_and_diagonal} and~\ref{lem:extra_prime_simultaneous_exterior_profiles} evaluate the new diagonal and one-variable products. The shifted comparison with the prime score is a separate estimate.
\end{proof}

\begin{lemma}[Margin in the signed comparison]\label{lem:extra_exterior_prime_margin_in_signed_comparison}
For $k=4$, the difference $P_4^+-(1-B'/10)$ exceeds $.00001285188931959321961$.
\end{lemma}
\begin{proof}
Multiply by $10^{28}$. Lemmas~\ref{lem:radial_masses_budget} and~\ref{lem:extra_exterior_prime_deficits} give the lower bound
\[
 1000b-d_4-w_4=128518893195932196122707.
\]
Consequently, for any $W$, the loss in passing from $\mathcal Q_4^+(W)$ to $P$ together with the signed terms can be measured by
\[
 \mathcal Q_4^+(W)-P-\mathcal R_1^{\rm f}(W)-\|W-Z_1^{\rm f}\|^2.
\]
An upper bound of $.00001285188931959321961$ on this expression would give $P>1-B'/10$ by Lemma~\ref{lem:extra_exterior_prime_signed_lower_bound}. This deduction still requires the arithmetic bound.
\end{proof}

\begin{definition}[Unrestricted primary cost]\label{def:extra_exterior_prime_unrestricted_primary_cost}
Define $C_J^{\rm v}$ by \DHLdef{def:fixed_selections_primary_costs} for $C_J^{\rm u}$ with $\widehat z_{ij}$ in place of $p(\widehat z_{ij})$. Allow $e=\mathrm v$ in \DHLdef{def:fixed_selections_relaxed_scores}.
\end{definition}

\begin{lemma}[Limit of enlarging the divisor sets]\label{lem:extra_exterior_prime_limit_of_enlarging_divisor_sets}
At $(e,\gamma,\epsilon,f)=(\mathrm v,1,0,0)$ we have $L_*^{\rm d}/B'>1.07375011193598$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:fixed_selections_primary_charge_per_unit_of_mass} take the floors of $10^{54}d'_{ij}/\widehat z_{ij}$ on exactly the same intervals. Their least selection sum is $11406386906607468089397828320715067113997$. Use these integers in Definitions~\ref{def:fixed_selections_integer_iteration}--\ref{def:fixed_selections_final_weights}. With $f=0$, the endpoint sums of Lemma~\ref{lem:fixed_selections_ten_dual_bounds} after $20$ steps and the square sums of Lemma~\ref{lem:limits_on_fixed_selections} give
\[
\begin{array}{rr|rrr|r}
 100\gamma&10^4\epsilon&J_*&\lceil Zr\rceil&s&p_k\\ \hline
100&0&937&100397438&99801871&99808644292006136\\
75&0&938&100862325&99571606&99982040041314084\\
100&625&408&100474224&99763728&99988629072346310
\end{array}
\]
The same scaling gives $10^{54}D_J(w)\le A_J$ for every $J$. Subtract each $p_k$ from $10^{17}$, multiply by $10^{21}$ and divide by $b+1$. The floors are $7375011193598$, $692192031969$ and $438245190628$. The first proves the assertion. The other two still exclude a score of one under the respective relaxations.

Even the unrestricted set $D(y)$ has limiting unit charge $1/y$ by Lemmas~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} and~\ref{lem:restricted_diagonal_common_divisor_sum}. Any divisor-closed subset has no larger harmonic mass. Since $y\le\widehat z_{ij}$ on the primary intervals, the first bound thus applies also to the four choices above by Lemmas~\ref{lem:extra_exterior_prime_mass_and_diagonal} and~\ref{lem:fixed_selection_test_consequence}. It uses the fixed cutoffs and recovery limits of Definitions~\ref{def:fixed_selections_variable_masses_and_levels}--\ref{def:fixed_selections_recovery_limits}.
\end{proof}

\subsection{Primary divisors beyond the quarter power}\label{subsec:primary_divisors}

\begin{definition}[Three primary cutoffs]\label{def:three_primary_divisor_cutoffs}
Use the two choices $l=0,1$ of \DHLdef{def:common_tests_with_added_prime}, keeping its minimizers fixed. Define $c_0:=.25$, $c_1:=.255$, $c_2:=.2713709375$ and $c_3:=.314$. Use $D_c(y)$ of \DHLdef{def:extended_exterior_charge_restricted_divisor_set} with $c$ in place of $\eta$ for $c_0\le c\le c_3$.
\end{definition}

\begin{definition}[Difference before normalization]\label{def:primary_divisors_difference_before_normalization}
At a primary level $y$ define $M_{y,c}:=N_{D_c(y)}-N_{D_{c_0}(y)}$ as in \DHLdef{def:extra_exterior_prime_centered_contribution}. Define $\mathcal P_{y,c}:=\{p\text{ prime}:c_0< u_p\le\min(y,c)\}$ with $u_p:=\log_x p$.
\end{definition}

\begin{lemma}[Separation of the prime]\label{lem:primary_divisors_separation_of_prime}
Every new divisor has exactly one prime above $x^{1/4}$. Its cofactor is below $x^{.06343}$. At $c_3$ the set is $D(y)$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:common_level_quarter_cutoff_charges} and~\ref{lem:extra_exterior_prime_size_of_cofactor}, $y\le.31342783203125<c_3$. Thus $y-c_0<.06343<c_0$. The new divisors form the disjoint union of $pD(y-u_p)$ over $p\in\mathcal P_{y,c}$, since the cofactor is smaller than $p$ and $(p,W)=1$ for large $x$. By the expansion in Lemma~\ref{lem:extra_exterior_prime_exact_decomposition},
\[
 M_{y,c}(b)=\sum_{p\in\mathcal P_{y,c}}\frac{1-p\mathbf1_{p\mid b}}{p-1}N_{D(y-u_p)}(b).
\]
Disjointness here concerns divisors, even when several such primes divide $b$.
\end{proof}

\begin{definition}[Primary mass]\label{def:primary_divisor_mass}
Extend $B_c^*(y),V_c^*(y),p_c(y)$ of \DHLdef{def:extra_exterior_prime_one_factor_mass} through $c_3$ by the same formulas. For $y\le c$ they are $y,U_y,y$, respectively.
\end{definition}

\begin{lemma}[Local products]\label{lem:primary_divisors_local_products}
The limits of Lemma~\ref{lem:extra_prime_simultaneous_exterior_profiles} hold through $c_3$, and $0<p_{c_0}(y)\le p_c(y)\le B_c^*(y)\le y$.
\end{lemma}
\begin{proof}
For $y>c$ define $v:=(y-c)/(y+c)$. Expanding the logarithm in $B_c^*(y)=2y-c-y\log(y/c)$ gives
\[
 B_c^*(y)-p_c(y)=2y\sum_{j\ge5}(1/9-1/(2j+1))v^{2j+1}.
\]
This decreases to zero as $c$ increases to $y$, whereas $B_c^*(y)$ increases since its derivative is $y/c-1$. Apply Lemma~\ref{lem:extra_exterior_prime_mass_and_diagonal} at $c_0$ for positivity.

For two primary profiles the intersection uses the smaller level and smaller cutoff. As twice the least cutoff exceeds the largest level, only one prime can be excluded in each divisor. The harmonic mass calculation of Lemma~\ref{lem:extra_exterior_prime_mass_and_diagonal} therefore gives $B_c^*(y)$ at the new cutoff as well. In Lemma~\ref{lem:extra_prime_simultaneous_exterior_profiles} the two marks can still only coincide, and after fixing a subset of size $u_I\le y$ the residual mass is $B_c^*(y-u_I)$ for an allowed subset and zero otherwise. Thus the same compact integration and tail estimate apply. At $c_3$ the profile is simply $L_y$.
\end{proof}

\begin{lemma}[Number of added primes on a list]\label{lem:primary_divisors_number_of_added_primes_on_list}
For $x<b\le x^{1+h_x}$ and $\Phi_n[b]\ne0$ in \DHLdef{def:restricted_multipliers}, $n\le260$, at most one prime of $\mathcal P_{y,c_2}$ divides $b$ and at most three of $\mathcal P_{y,c_3}$ do.
\end{lemma}
\begin{proof}
The assertion is immediate for prime $b$. For a composite let $t:=t_{260}=.457258125$ by \DHLdef{def:all_integer_shifts}. Any two distinct added prime divisors $p,q$ satisfy $\log_b(pq)>.5/(1+h_x)>t$ for large $x$. Since the smaller sum of every bipartition is below $t_n\le t$, we have
\[
 \log_b(pq)>1-t=2c_2.
\]
This holds also when $pq=b$. At cutoff $c_2$ it contradicts $pq\le x^{2c_2}$. At cutoff $c_3$ two disjoint pairs would have combined size above one. With three such primes, adding the three inequalities bounds the remaining size by $1-3c_2<.186$. By the roughness in Lemma~\ref{lem:extra_exterior_prime_one_mark_on_retained_list} and the cofactor bound of \DLT{primary_divisors_separation_of_prime}, every residual sum $N_{D(y-u_p)}(b)$ equals its harmonic mass on these lists.

The endpoint $c_2$ is sharp for the constraint $s<t$ alone. For $c_2<\alpha<c_3$ consider the three sizes $\alpha,\alpha,1-2\alpha$. All are below $t$ and the largest smaller sum is $1-2\alpha<t$. Thus the restriction on $s$ alone permits two parts of size $\alpha$.
\end{proof}

\begin{lemma}[Three-block products]\label{lem:primary_divisors_three_block_products}
For the five tests of \DHLdef{def:block_factorization_product_weights}, the mixed product expansion and alternatives of Lemmas~\ref{lem:block_factorization_mixed_products} and~\ref{lem:block_factorization_mixed_refinements} hold with the mark bound $.255$.
\end{lemma}
\begin{proof}
Change the prime cutoff in \DHLdef{def:block_factorization_exterior_divisor_sum} and the individual mark bound in \DHLdef{def:block_factorization_mixed_refinements}, keeping the sum bound $.344$. Since $3b>.344$, at most two primes are marked. The ordered assignment with factor $1/v!$ in \DLT{block_factorization_mixed_products} uses the larger prime range with the same multiplicities. The expansion of each remaining rough factor is unchanged.

In the notation of Definitions~\ref{def:three_block_tests_five_ceilings} and~\ref{def:three_block_tests_support_parameters}, substitution at the five levels gives
\[
 \min c=.255,\qquad \min(2\lambda-c)=.01504109375,\qquad
 \min(1-3a/2)=.35126541015625.
\]
In the three-part case of \DLT{block_factorization_mixed_refinements} any marked large part is therefore still at most $c$, giving the same bound on the remainder. With four large parts the triangle vertices exceed $2\lambda$ and the star center exceeds $1-3a/2$, so they are unmarked. With five large parts the two endpoints forced above $2\lambda$ are again unmarked. All other comparisons in that proof use only the sum bound or the unchanged support rectangles. This establishes the alternatives for the enlarged range. The separate exponent inequalities of \DLT{block_factorization_exponent_margins} retain their original parameters.
\end{proof}

\begin{definition}[Allowed residues]\label{def:primary_divisors_allowed_residues}
For $0\le\beta\le1$ sum over $m\le x^\beta$. Call $r$ allowed at $m$ if no $p\in\mathcal P_{y,c}$ divides both $r$ and $m$. Define $D_m(r)$ as the sum of $M_{y,c}(b)$ on $x<b\le2x$, $(b,W)=1$, $b\equiv r\pmod m$.
\end{definition}

\begin{lemma}[Cancellation on progressions]\label{lem:primary_divisors_cancellation_on_progressions}
We have $\sum_{m\le x^\beta}\max_{r\ {\rm allowed}}|D_m(r)|\le x^{\beta+y+o(1)}+x^{3/4+o(1)}$.
\end{lemma}
\begin{proof}
Expand \DLT{primary_divisors_separation_of_prime} over $v\in D(y-u_p)$, $d\mid v$ and $e\mid W$ by inclusion and exclusion. For compatible congruences the count with $de\mid b$ is $x/[m,d,e]+O(1)$. When $p\nmid m$, adding $p\mid b$ divides the main term by $p$ since $p\nmid de$. Thus the two main terms cancel. Incompatibility makes both counts zero. When $p\mid m$, the second count vanishes by the residue condition.

After the division by $p-1$ each counting error costs $O(d/\varphi(v))=x^{o(1)}$. There are at most $x^y$ different products $pv$ and $x^{o(1)}$ choices of $d,e$ per product. This gives the first term after summation over $m$.

For $p\mid m$ bound $1/[m,d,e]$ by $(m,d)/(md)$. Uniformly in $m$,
\[
 \sum_{v\le x^y}\frac1{\varphi(v)}\sum_{d\mid v}(m,d)
 \le x^{o(1)}\sum_{v\le x^y}\frac{(m,v)}v
 \le x^{o(1)}\sum_{a\mid m}\sum_{j\le x^y/a}1/j=x^{o(1)}.
\]
The second inequality uses $(m,v)\le\sum_{a\mid m,\ a\mid v}a$. Each surviving prime costs at most $x^{1+o(1)}/(m(p-1))$. Since $p>x^{1/4}$ and $m\le x$, summing proves the second term.
\end{proof}

\begin{definition}[Shifted divisor weights]\label{def:primary_divisors_shifted_divisor_weights}
Fix integer shifts $h_1,\ldots,h_s$. For $0\le\sigma\le1$ define $V(b):=\sum_{[e_1,\ldots,e_s]\le x^\sigma} a_{\boldsymbol e}\prod_{j=1}^s\mathbf1_{e_j\mid b+h_j}$ with positive indices and uniform $|a_{\boldsymbol e}|\le x^{o(1)}$. If $h_j=0$, require $e_j$ to avoid $\mathcal P_{y,c}$ on the support. Write $D_q^V(r)$ for the sum in \DHLdef{def:primary_divisors_allowed_residues} weighted by $V$.
\end{definition}

\begin{lemma}[Shifted products]\label{lem:primary_divisors_shifted_products}
For $0\le\rho\le1-\sigma$ the sum of $\max_{(r,q)=1}|D_q^V(r)|$ over $q\le x^\rho$ is at most $x^{\rho+\sigma+y+o(1)}+x^{3/4+o(1)}$.
\end{lemma}
\begin{proof}
Expand the weight. Each compatible system gives one residue modulo $m:=[q,e_1,\ldots,e_s]$. If $p\in\mathcal P_{y,c}$ divides $q$, the residue is coprime to $p$. If it divides $e_j$, then $h_j\ne0$ by the support condition, so $p\nmid h_j$ for large $x$. The residue is allowed. For a given $m$ there are at most $\tau(m)^{s+1}=x^{o(1)}$ tuples, where $\tau$ counts divisors. Apply \DLT{primary_divisors_cancellation_on_progressions} at $\beta:=\rho+\sigma$.
\end{proof}

\begin{lemma}[Range of cancellation]\label{lem:primary_divisors_range_of_cancellation}
The bound in \DLT{primary_divisors_shifted_products} is at most $x^{.90543+o(1)}$ for $\rho+\sigma\le.592$ and at most $x^{.99993+o(1)}$ for $\rho+\sigma\le.6865$.
\end{lemma}
\begin{proof}
Add the bound $.31342783203125$ of Lemma~\ref{lem:extra_exterior_prime_size_of_cofactor} to each endpoint. In particular two shifted divisors of sizes at most $x^{.296}$ have least common multiple at most $x^{.592}$. Their coefficients from \DHLdef{def:restricted_diagonal_divisor_weights} are $x^{o(1)}$ by Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix}. The same estimate at $\rho=0$ applies to the unshifted factor $S_{D_{c_0}(z)}(b)$ for $0<z\le.4149$, since none of its divisors contains an added prime. In each case the assertion concerns the centered difference before division by the harmonic masses.
\end{proof}

\begin{lemma}[A nonzero diagonal]\label{lem:primary_divisors_nonzero_diagonal}
For fixed $c>c_0$ and $y>c_0$, the mean of $M_{y,c}(b)S_{D(y)}(b)$ on the presieved interval, with denominator $x$, is $(\varphi(W)/W)((B_c^*(y)-B_{c_0}^*(y))/y+o(1))$.
\end{lemma}
\begin{proof}
For $a=c_0,c$ the intersection of $D_a(y)$ with $D(y)$ is $D_a(y)$. Thus Lemmas~\ref{lem:ordered_slices_arithmetic_gram_matrix} and~\ref{lem:primary_divisors_local_products} give
\[
 \frac{1}{x}\sum_{x<b\le2x,\ (b,W)=1}S_{D_a(y)}(b)S_{D(y)}(b)
 =\frac{1/y+o(1)}{\log x}.
\]
Multiply by $H_{D_a(y)}=B_x^*(B_a^*(y)+o(1))$ and subtract. The mass difference is positive by the derivative calculation in \DLT{primary_divisors_local_products}. Since $W=x^{o(1)}$, there is no power saving for this unrestricted unshifted factor, even at $q=1$.
\end{proof}

\begin{definition}[Primary integers]\label{def:primary_divisor_integers}
For $k=0,1,2,3$ let $E_{Jlk}$ be the sum of $\lceil10^{54}d'_{ij}/p_{c_k}(y)\rceil$ over $0\le j\le8$, $\widetilde p_{Jj0}<i\le8192$, at the levels of \DHLdef{def:common_tests_with_added_prime}. Define $Q_J:=10^{14}q_J$ from \DHLdef{def:common_level_lengths}.
\end{definition}

\begin{definition}[Common lower bound for the saving]\label{def:primary_divisors_common_lower_bound_for_saving}
Use $f:=800301/800000$. Define $M_{lk}:=\lfloor10^{-34}\sum_J Q_J(E_{Jl0}-E_{Jlk})\rfloor$ and $H_{lk}:=\lfloor10^{-6}f(M_{lk}-1)\rfloor$ for $1\le k\le3$. Define $C_{lk}$ from $C_l^\circ$ by replacing $p_{c_0}$ by $p_{c_k}$ only on primary intervals.
\end{definition}

\begin{lemma}[Price comparison]\label{lem:primary_divisors_price_comparison}
For both short caps and the three primary cutoffs we have $C_l^\circ-C_{lk}\ge10^{-28}H_{lk}$.
\end{lemma}
\begin{proof}
In each selection define $D_J$ as the saving in its primary sum before multiplication by $q_J F_J$. \DLT{primary_divisors_local_products} gives $D_J\ge0$. There are at most $9(8192-6918)=11466$ summands. Subtracting the two sums of ceilings thus gives
\[
 10^{54}D_J\ge E_{Jl0}-E_{Jlk}-11466.
\]
By Definitions~\ref{def:ordered_prices} and~\ref{def:ordered_prices_two_price_vectors}, dividing the last three prices by the first gives lower bounds $1/4000$, $1/8000$ and $1/800000$, respectively. Thus $F_J\ge f$. First use $D_J\ge0$ to replace $F_J$ by $f$, then use the rounded difference. All other intervals cancel. Hence
\[
 10^{68}(C_l^\circ-C_{lk})\ge f(10^{34}M_{lk}-11466\sum_J Q_J).
\]
\DLT{common_level_base_intervals} gives $\sum_J Q_J=301095467159905171012$, so the subtracted term inside the parentheses is below $10^{34}$. Divide by $10^{40}$ and round down to conclude.
\end{proof}

\begin{lemma}[Six savings]\label{lem:primary_divisors_six_savings}
The largest of the three lower bounds for $l=1$ is $10^{-28}H_{13}$ with $H_{13}=386713541364867665693140$.
\end{lemma}
\begin{proof}
For each $J,l$ take the least minimizing index of \DHLdef{def:common_level_exterior_adjustment} at $.2295$ and keep it for every cutoff. The sums of these indices are $29512,247$ by \DLT{common_level_base_intervals}. For each column start with zero at $i=8192$. At degree $i$ let $A/B=p_{c_k}(y)$ with positive integers $A,B$ and let $m=10^{42}d'_{ij}$. Add
\[
 \lfloor(10^{12}m B+A-1)/A\rfloor
\]
then decrease $i$ by one, stopping at $\widetilde p_{Jj0}$. This gives the required column sum since $m$ is integral. In the last choice $A/B=y$ throughout. Add the columns, subtract from the corresponding sum for $k=0$ and multiply by $Q_J$ before summing over $J$. The numbers of zero differences are $373$ for $l=0$ and $340$ for $l=1$ at each cutoff. Division by $10^{34}$ and the two floors of \DHLdef{def:primary_divisors_common_lower_bound_for_saving} give
\[
\begin{array}{cc|rr}
 l&k&M_{lk}&H_{lk}\\ \hline
0&1&106724444697187255936731639903&106764599769504572641777\\
0&2&312150161652802211799785813054&312267608151124078631975\\
0&3&386640472050808460285751379346&386785945528417576968933\\
1&1&106630990118969811113918155084&106671110029002073505349\\
1&2&312003915590073448863573383376&312121307063314213998708\\
1&3&386568095119079112177184002145&386713541364867665693140
\end{array}
\]
For $l=1,k=3$, restricting the numerator of $M_{13}$ to column zero and dividing by $10^{40}$ gives floor $329723845764755729189585$. Thus this column accounts for more than $85$~percent of the weighted integer difference.
\end{proof}

\begin{definition}[Scores with the guaranteed savings]\label{def:primary_divisors_scores_with_guaranteed_savings}
Define $\widehat P_{lk}:=P_l^\circ+10^{-28}H_{lk}$, $\widehat L_{lk}:=G'-\widehat P_{lk}$ and $\widehat{\mathcal Q}_{lk}(W):=\mathcal Q_l^\circ(W)+C_l^\circ-C_{lk}$ for $l=0,1$ and $1\le k\le3$.
\end{definition}

\begin{lemma}[Full primary set]\label{lem:full_primary_divisor_set}
We have $\widehat P_{13}>.9975517556994196633956774055$ and $\widehat P_{12}>.9975442964759895080505079623$.
\end{lemma}
\begin{proof}
Use $d_l^\circ$ in \DLT{common_level_combined_score} and define $d_{lk}:=d_l^\circ-H_{lk}$. Since the lengths, short levels, prices and auxiliary tests are unchanged, every payment in \DLT{common_level_recovery} is retained exactly once. Subtraction gives
\[
 d_{lk}<10^{28}(1-\widehat P_{lk})<d_{lk}+61484.
\]
By \DLT{primary_divisors_six_savings} we obtain
\[
 d_{13}=24482443005803366043164461,\qquad d_{12}=24557035240104919494858893.
\]
Subtract each upper endpoint from $10^{28}$.
\end{proof}

\begin{lemma}[Six ratios]\label{lem:primary_divisors_six_ratios}
We have $q_{lk}<10^{20}(\widehat L_{lk}/B'-1)<q_{lk}+1$ for the six integers $q_{lk}$ below.
\end{lemma}
\begin{proof}
Take $b:=25946497296160978149240$ from Lemma~\ref{lem:radial_masses_budget}. Divide $10^{16}d_{lk}$ by $b+1$ to obtain quotient $q_{lk}$ and remainder $u_{lk}$. Define $v_{lk}:=(q_{lk}+1)b-10^{16}(d_{lk}+61484)$. The three columns are
\[
\begin{array}{cc|rrr}
 l&k&q_{lk}&u_{lk}&v_{lk}\\ \hline
0&1&9545818837741396912&855346292536247456208&24466765184786989296120\\
0&2&9466616236312792690&12323599294791686151710&12998591385132979204840\\
0&3&9437896237414012943&4458012528557040373737&20864206871366523762560\\
1&1&9543671792956449690&3983816349189671814710&21338297275178349884840\\
1&2&9464489545468766495&23075677131863709519705&2246515674751799863040\\
1&3&9435741066068970957&12808494480084759406363&12513727075010149771920
\end{array}
\]
Both remainders $u_{lk},v_{lk}$ are positive. Now use $b\le10^{24}B'\le b+1$, Lemma~\ref{lem:full_primary_divisor_set} and $\widehat L_{lk}-B'=1-\widehat P_{lk}$ to obtain the two strict inequalities.
\end{proof}

\begin{lemma}[Signed comparison]\label{lem:primary_divisors_signed_comparison}
For all $W$ we have $\widehat{\mathcal Q}_{lk}(W)\ge\widehat P_{lk}+\mathcal R_l^*(W)+\|W-Z_l^*\|^2$.
\end{lemma}
\begin{proof}
Add $C_l^\circ-C_{lk}$ to the inequality of \DLT{common_level_quarter_cutoff_comparison} and use \DLT{primary_divisors_price_comparison}. The same addition to the energy identity gives
\[
 \widehat{\mathcal Q}_{13}(W)-1\ge\|W\|^2-T_1^\circ+10^{-28}H_{13}.
\]
In units of $10^{-28}$ the upper threshold is less than $123064897390838224746543715+61484$. The pair bounds in \DLT{common_level_admissible_pairs} still concern the same levels. \DLT{primary_divisors_shifted_products} covers only the indicated divisor products. The general shifted comparison with primes and a sufficient lower bound for the signed terms remain open.
\end{proof}

\subsection{Auxiliary levels at the partition thresholds}\label{subsec:partition_thresholds}

\begin{definition}[Matched level]\label{def:partition_thresholds_matched_level}
For $210\le n\le552$ define $t:=t_n$ and $s$ as in \DHLdef{def:all_integer_shifts}. Use $y,B_t,I_t$ of \DHLdef{def:integer_shifts_central_factors}. Define $H(t):=L_t\mathbf1_{s<t}$. On squarefree $m$ use $S_{D(t)}(m)\mathbf1_{s<t}$ at sizes $\log_m p$, and use zero otherwise.
\end{definition}

\begin{lemma}[Local products at the matched levels]\label{lem:matched_level_local_products}
Lemma~\ref{lem:ordered_slices_local_mixed_averages} extends to \DHLdef{def:partition_thresholds_matched_level}, jointly with $\Phi_n$ and the unrestricted primary sums.
\end{lemma}
\begin{proof}
The maximum defining $t_n$ is increasing on this range, with endpoints $.4500315625$ and $.49946125$. The proof of Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} gives $H_{D(v)}=vB_x^*+o(B_x^*)$ uniformly up to $.49946125$, since its error bound is independent of the upper endpoint. In particular the unrestricted coefficient expansion of Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} holds up to this level. For the full square the count of pairs of divisors is at most $x^{2t}$. The coefficient and presieving bounds of Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix} thus give a total normalized counting error at most $x^{-.0010775+o(1)}$ in the reciprocal sum of Lemma~\ref{lem:ordered_slices_local_mixed_averages}. The main term is $B_x^*/H_{D(t)}$, tending to $1/t$.

Let $E_\epsilon$ select squarefree lists with least size at least $\epsilon>0$. On these lists there are at most $1/\epsilon$ factors. The partition tests are finite Boolean combinations of linear inequalities after clearing the total. On each fixed order the coefficient expansion has bounded variation in each variable on these pieces. The partial summations of Lemma~\ref{lem:ordered_slices_local_mixed_averages} therefore give the claimed compact limits, with error $o(1)$ for fixed $\epsilon$. The prime atom is retained for $\epsilon<1$. In particular, by subtraction,
\[
 \lim_{x\to\infty}\mathcal A_x(S_{D(t)}^2\mathbf1_{E_\epsilon^c})
 =1/t-\|L_t\mathbf1_{\alpha_1\ge\epsilon}\|_{[1]}^2\longrightarrow0
 \quad(\epsilon\downarrow0)
\]
by Lemma~\ref{lem:ordered_slices_all_short_levels} and monotone convergence. This dominates the discarded square for $H(t)$. Apply Cauchy--Schwarz as in \DLT{integer_shifts_unbounded_orders} to pass all mixed limits, using \DLT{primary_divisors_local_products} for the primary sums. These limits concern one integer variable.
\end{proof}

\begin{lemma}[Integration with distinguished entries]\label{lem:distinguished_entry_integration}
After marking $k$ distinct entries of sizes $u_i$ in order, with $r:=1-\sum_i u_i>0$, the remaining integral of $U_t^2$ is $\int_0^r g(v)^2\mathrm d v$ for $g$ below.
\end{lemma}
\begin{proof}
Use the ordered slices of \DHLdef{def:ordered_slices}. Before ordering $p$ factors the divisor $p!$ becomes $(p-k)!$ after selecting the marks. Thus the measure for the marks is $\prod_i\mathrm d u_i/u_i$ and the remaining slice has measure $\mu^{[r]}$, including mass $1/r$ for a single remaining factor. Grouping the subsets of \DHLdef{def:ordered_slices_subset_differences} by their marked entries gives the transform $Tg$ on this slice, where
\[
 g(v):=\sum_{I\subseteq\{1,\ldots,k\}}(-1)^{|I|}\mathbf1_{0\le v\le t-\sum_{i\in I}u_i}.
\]
Indeed trimming any upper endpoint above $r$ subtracts a constant from the positive part at every remaining subset sum. This constant cancels since the remaining list is nonempty. Now apply Lemma~\ref{lem:ordered_slices_isometry_on_slice}. The one-entry contribution alone is $(\int_0^r g(v)\mathrm d v)^2/r$.
\end{proof}

\begin{definition}[Central deduction]\label{def:partition_thresholds_central_deduction}
Define $C(t):=2(1/t-1)(y+y^3/3+y^5/5)-y^3/(12t^4)$ and $S_0(t):=1/t-C(t)$.
\end{definition}

\begin{lemma}[Central factors at equality]\label{lem:partition_thresholds_central_factors_at_equality}
We have $\int_{B_t}L_t^2\mathrm d\mu^{[1]}\ge C(t)$ and $\|H(t)\|_{[1]}^2\le S_0(t)$.
\end{lemma}
\begin{proof}
Mark $u\in[t,1-t]$. The remaining total is at least $t$ and the integrand before squaring is $\mathbf1_{[0,t]}$ almost everywhere in \DLT{distinguished_entry_integration}. Dividing by $t^2$ and integrating gives $t^{-1}\log((1-t)/t)$ with multiplicity. At most two entries qualify. At order two both qualify together, $L_t=1$ and the excess is $\int_t^{1/2}\mathrm d u/(u(1-u))=\log((1-t)/t)$. With two marked factors and a nonempty remainder, $r\le y<t$, so $g=1$ almost everywhere on $[0,r]$. Subtract $I_t/(2t^2)$ for the unordered pair. Bounding $1/(uv)$ by $1/t^2$ gives $I_t\le y^3/(6t^2)$ by integration over the triangle. Expand $\log((1+y)/(1-y))$ through degree five with positive tail. Finally $B_t\subseteq\{s\ge t\}$, so Lemma~\ref{lem:ordered_slices_all_short_levels} gives the second assertion.
\end{proof}

\begin{definition}[Balanced pairs]\label{def:partition_thresholds_balanced_pairs}
Off $B_t$ join two entries $u,v<t$ when $t\le u+v\le1-t$. Define $A$ as the sum of $uv$ over edges and $D$ as the sum over edges belonging to at least one triangle, once per edge. On $B_t$ define $A=D:=0$.
\end{definition}

\begin{lemma}[Overlapping pairs]\label{lem:partition_thresholds_overlapping_pairs}
Pointwise, $4A-4D/3\le\mathbf1_{\{s\ge t\}\setminus B_t}$.
\end{lemma}
\begin{proof}
Any edge supplies the required partition. Freeze the graph and maximize the quadratic on nonnegative vertex weights of sum one, including isolated vertices. Among maximizers choose one with fewest positive weights. For nonadjacent vertices with fixed combined weight the objective is affine in the first weight, so an endpoint also maximizes if both are positive. Thus the positive vertices form a clique. Five original entries in a clique would have sum at least $5t/2>1$ by adding their ten pair inequalities. A clique of size two contributes at most $4/4=1$, and a singleton contributes zero. For a clique of size $k=3,4$ all its edges have coefficient $8/3$. The sum of products is at most $(1-1/k)/2$ by Cauchy--Schwarz. This proves the bound, including when several triangles share an edge.
\end{proof}

\begin{lemma}[Weighted pair mass]\label{lem:partition_thresholds_weighted_pair_mass}
We have $\int A U_t^2\mathrm d\mu^{[1]}\ge I:=t^2y/4-y^3/3+7y^4/(48t)$.
\end{lemma}
\begin{proof}
Mark $u\le v<t$ and define $d:=u+v-t$, $z:=v-u$. The weight cancels both denominators, leaving $\mathrm d z\mathrm d d/2$ on $0\le d\le y$, $0\le z\le t-d$ up to null boundaries. Here $r=1-t-d\ge t$. In \DLT{distinguished_entry_integration},
\[
 g=\mathbf1_{[0,t]}-\mathbf1_{[0,t-u]}-\mathbf1_{[0,t-v]},\qquad
 \int_0^r g^2=t-z,\qquad \int_0^r g=d.
\]
Remove central entries in the remainder. A sole entry costs $d^2/r$. Otherwise a central mark $w\in[t,r)$ leaves the function $g(a)-g(a+w)=g(a)$ almost everywhere on $[0,r-w]$. Since $|g|\le1$, this costs at most $\int_t^r(r-w)\mathrm d w/w\le(y-d)^2/(2t)$. Thus a lower bound is
\[
 \frac12\int_0^y\int_0^{t-d}(t-z-(d^2+(y-d)^2/2)/t)\mathrm d z\mathrm d d
 =\frac{t^2y}4-\frac{y^3}{12}-\frac{ty^3/2-7y^4/24}{2t}=I.
\]
\end{proof}

\begin{lemma}[Triangle contribution]\label{lem:partition_thresholds_triangle_contribution}
We have $\int D U_t^2\mathrm d\mu^{[1]}\le J:=y^3(1-5y/2)/(2(t-y))$.
\end{lemma}
\begin{proof}
For each marked edge $u,v$ count every common neighbor $w$ and drop the exclusion of $B_t$. Divide by two for the order of the edge. Define
\[
 a:=u+v-t,\qquad b:=u+w-t,\qquad c:=v+w-t.
\]
The domain is the cube $[0,y]^3$. Indeed $w=(t+b+c-a)/2$ and its cyclic variants all lie between $(t-y)/2$ and $(t+2y)/2<t$. The remaining total $r=1-(3t+a+b+c)/2$ lies between $(3t-1)/2>0$ and $t$. Each of $t-u,t-v,t-w$ is at most $r$ by the opposite pair inequality. The absolute Jacobian is $1/2$, so after multiplication by $uv$ the density is $1/(4w)\le1/(2(t-y))$.

Only the empty set and singletons contribute to $g$ almost everywhere in \DLT{distinguished_entry_integration}. Write $(u_1,u_2,u_3):=(u,v,w)$ and $l_i:=t-u_i$. Integration of the square gives
\[
\begin{aligned}
 \int_0^r g^2&=r-\sum_i l_i+2\sum_{i<j}\min(l_i,l_j)\\
 &=1-a-b-c-2(\max(a,b,c)-\min(a,b,c)).
\end{aligned}
\]
Indeed the sum of minima equals $\sum_i l_i-(\max_i l_i-\min_i l_i)$, and the range of the $l_i$ equals that of $a,b,c$. On the cube the mean maximum is $\int_0^y(1-(v/y)^3)\mathrm d v=3y/4$, and reflection gives mean minimum $y/4$. Thus the integral of the nonnegative expression over the cube is $y^3(1-5y/2)$. The density bound gives the result.
\end{proof}

\begin{definition}[Pair deduction]\label{def:partition_thresholds_pair_deduction}
With $I,J$ from Lemmas~\ref{lem:partition_thresholds_weighted_pair_mass} and~\ref{lem:partition_thresholds_triangle_contribution}, define $S(t):=S_0(t)-(4I-4J/3)/t^2$.
\end{definition}

\begin{lemma}[Matched norm]\label{lem:partition_thresholds_matched_norm}
For $210\le n\le552$ we have $\|H(t_n)\|_{[1]}^2\le S(t_n)$.
\end{lemma}
\begin{proof}
The removed set contains $B_t$ and, disjointly, the lists supporting the edge weights. Integrate \DLT{partition_thresholds_overlapping_pairs} against $U_t^2/t^2=L_t^2$, use the two preceding mass estimates and subtract from the ceiling of \DLT{partition_thresholds_central_factors_at_equality}.
\end{proof}

\begin{definition}[Two lists of tests]\label{def:partition_thresholds_two_lists_of_tests}
Write $N_n:=10^{-9}v_n^\circ$ from \DHLdef{def:pair_floors_ceilings}. In list $0$ take $(T_n,V_n):=(\Phi_n,N_n)$ through $233$, then $(H(t_n),S_0(t_n))$. In list $1$ take $(\Phi_n,N_n)$ through $209$ and $(H(t_n),S(t_n))$ from $228$ onwards.
\end{definition}

\begin{definition}[Intermediate positions]\label{def:partition_thresholds_intermediate_positions}
At $210\le n\le227$ in list $1$ use Definitions~\ref{def:integer_shifts_mixed_norm_data} and~\ref{def:integer_shifts_joint_test} with $N:=N_n$, $S:=S(t_n)$, $z:=t_n$ and $H_n:=H(t_n)$. Take $(T_n,V_n):=(T_{an},V)$. In either list define $v_n:=\lceil10^9V_n\rceil$ and $\nu_n:=10^{-9}v_n$.
\end{definition}

\begin{lemma}[Norm ceilings at all positions]\label{lem:partition_thresholds_norm_ceilings_at_all_positions}
Each list has $\|T_n\|_{[1]}^2\le\nu_n<2$ for $2\le n\le552$, and all eighteen intermediate positions use both tests.
\end{lemma}
\begin{proof}
For pure tests use Lemmas~\ref{lem:joint_pair_floor_norm}, \ref{lem:partition_thresholds_central_factors_at_equality} and~\ref{lem:partition_thresholds_matched_norm}. For the mixture both prime values are one and $H(t)(x,1-x)=x/t$ for $0<x<t$. Remove the prime atom and the submeasure of \DHLdef{def:integer_shifts_two_factor_submeasure}. Cauchy--Schwarz on the remainder gives the same upper mixed entry $D$ as in \DLT{integer_shifts_mixed_entry}, with the new data. For $D<\min(N,S)$ minimizing $\lambda^2N+2\lambda(1-\lambda)D+(1-\lambda)^2S$ gives the stated blend and ceiling.

Use parent $216$ through $216$ and $227$ thereafter in the mixture. On each interval $(l,r)$ of the submeasure, use $a_0=l/t$, $a_1=r/t$ in the triple sum of \DLT{integer_shifts_joint_norm_calculation}, with the indicated midpoint value of $\Phi_n$. Taking the least integer $k\ge0$ with $k^2\ge10^{24}(N-1-a)(S-1-b')$ gives $D=1+c+10^{-12}k$. Direct substitution gives $D<\min(N,S)$ in all eighteen cases. Rounding $V_n$ upwards as specified gives the sums of $v_n$ below.
\[
\begin{array}{r|rr}
 n&0&1\\ \hline
 2\text{--}209&291925752421&291925752421\\
 210\text{--}227&34128611376&33909521332\\
 228\text{--}260&65402916602&62772733518\\
 261\text{--}396&271137199820&263940954541\\
 397\text{--}552&311776472838&308190534940
\end{array}
\]
The minimum successive increases are $1415,192145$ and the last entries are $1999997677,1998920190$, respectively.
\end{proof}

\subsection{The finite comparison with matched levels}\label{subsec:matched_levels}

\begin{definition}[Selections and prices]\label{def:matched_levels_selections_and_prices}
Use \DHLdef{def:short_row_and_exterior_sums} with $l=1$ in Definitions~\ref{def:common_level_two_choices_of_cap} and~\ref{def:common_level_exterior_adjustment}. Keep those minimizing indices. Take $D(y)$ at primary level $y$ with cost $1/y$, other costs unchanged. Use prices $v=1$ of \DHLdef{def:ordered_prices_two_price_vectors}.
\end{definition}

\begin{definition}[Lengths for three comparisons]\label{def:matched_levels_lengths_for_three_comparisons}
For $j=0,1$ take $q_J$ of \DHLdef{def:common_level_lengths}. For $j=2$ define $i:=1+\lfloor8(J-1)/938\rfloor$ in original order. Replace $q_J$ by $10^{-14}\lfloor10^{10}q_J m_i\rfloor$ with successive $m_i$ given by $9895$, $9785$, $9674$, $9761$, $9836$, $10010$, $10350$, $11077$.
\end{definition}

\begin{definition}[Ordinary contribution]\label{def:matched_levels_ordinary_contribution}
Define $A_j^\diamond:=m'_*+R_j^\diamond-C_j^\diamond$ as in \DHLdef{def:short_row_and_exterior_sums}, using the preceding data with $z'_a$ for short rows. Recompute $S_J,F_J$ at the indicated prices and all length sums with the indicated lengths.
\end{definition}

\begin{lemma}[Base calculation]\label{lem:matched_levels_base_calculation}
We have $a_j-1<10^{24}A_j^\diamond<a_j+4$ with $a_j$ below.
\end{lemma}
\begin{proof}
The primary profile is $L_y$ by Lemmas~\ref{lem:primary_divisors_separation_of_prime} and~\ref{lem:primary_divisors_local_products}. Keep the $938$ indices with sum $247$ of \DLT{common_level_base_intervals}. Use the prices of Lemma~\ref{lem:ordered_prices_ordinary_contribution} before changing any costs. For $j=0,2$ the minima of $10^{14}q_J$ are $293,303$, the sums are $301095467159905171012,297929637100561724034$ and the ceilings of $\max_{J,d}q_JS_J/s'_{Jd}$ are $2331070712157,2306594469679$.

Round each short summand down at $54$ places. For the charge take $E_{J13}$ in \DHLdef{def:primary_divisor_integers} and $C_{Jd}$ in \DHLdef{def:ordered_prices_exterior_integers} for $d=1,2,3$. Multiply each by $q_JS_J/s'_{Jd}$ and take the ceiling before summing. Flooring the two sums in units of $10^{30}$ gives
\[
\begin{array}{c|rr}
 j&\lfloor10^{24}\widehat R_j\rfloor&\lfloor10^{24}\widehat C_j\rfloor\\ \hline
0,1&273202075625416907528546&5977254655354541406457\\
2&273340134814302986153325&6116217711273531486716
\end{array}
\]
Add the first integer to $723685744390118596671616$ and subtract the second. This gives $a_0=a_1:=990910565360180962793705$ and $a_2:=990909661493148051338225$. All multipliers are below $10^{13}$, so the error bound of \DLT{short_row_limits_contribution_before_projection} applies unchanged.
\end{proof}

\begin{definition}[Finite scores]\label{def:matched_levels_finite_scores}
Use list $0$ for $j=0$ and list $1$ for $j=1,2$. Set $K_{an}:=(1/\nu_n-z'_a)/(z'_a)^2$ for $2\le n\le552$. Use $g_a,E_a$ of \DHLdef{def:short_group_projection_rounded_recovery} with these coefficients and the revised row data. Define $P_j^\diamond:=A_j^\diamond+\sum_a E_a$ and $L_j^\diamond:=G'-P_j^\diamond$.
\end{definition}

\begin{lemma}[Eight payment sums]\label{lem:matched_levels_eight_payment_sums}
For each active row, $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}\widetilde\Delta_{an}$ with the increments at the new lengths and prices.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:fixed_tests_ordinary_intervals} and~\ref{lem:partition_thresholds_norm_ceilings_at_all_positions}, $0<z'_a\le.4149$ and $\nu_n z'_a<1$. The sets of \DLT{short_row_limits_projection_sets_and_coefficients} increase and contain $A_a$ at all $551$ positions. Thus the increments of \DLT{short_group_projection_orthogonality_within_row} are nonnegative. For each group sum the lengths and the lower $26$-place roundings of $q_J/F_J$ downwards from $b_{Jr}$ to form $H_a,Y_a^-$. Write $z:=z'_a$ and $U_a:=H_a/(1-z)$. Enter the lower and upper $26$-place roundings of $q_JF_J$ at $\widetilde f_{Jr}$ and take suffix sums from $\max(5646,i-n)$ to form $X_{an}^-,X_{an}^+$. These are positive since $10^{14}q_J\ge293$, $F_J\ge1$ and $A_a$ is nonempty.

At $n=2$ use the first expression below and at $n>2$ the second,
\[
 (z/(1-z))^2Y_a^--(zU_a)^2/X_{a2}^-,\qquad
 (zU_a)^2(1/X_{a,n-1}^+-1/X_{an}^-).
\]
Take the positive part, multiply by $K_{an}$ and round down at $27$ places before adding. These are lower bounds term by term by \DLT{short_group_projection_lower_differences}. For $j=0,1$ the ceilings of $10^8\max_i g_a/U_a$ are $78951243$ in groups $0$ through $5$ and $81650757$ in groups $6,7$. For $j=2$ the corresponding integers are $78952762,81652319$. Thus the payment denominators are positive. Summing $\lfloor10^{28}E_a\rfloor$ by group gives
{\footnotesize
\[
\begin{array}{r|rrr}
 r&j=0&j=1&j=2\\ \hline
0&63677880123722507627746802&63990294751171841301632466&64034563101344328369223059\\
1&1581904693833365695717384&1591377845441550769978472&1589576422946437121096298\\
2&924434256346832881876604&929938730560441485680890&929405603883316705209137\\
3&303785116219575440108551&305844800251968198102042&308086868929276587875466\\
4&15907268178978694187414&16024830794522799202082&16236403511802068428437\\
5&224100747116499396171&225885536706076261540&230814332418625769271\\
6&195732223236235048007608&196740846067378605485524&196238388102172565706438\\
7&19084139840026958914680&19177405307565169861717&19148969865009138484535
\end{array}
\]
}
\end{proof}

\begin{lemma}[Finite deficits]\label{lem:matched_levels_finite_deficits}
For the integers $d_j$ below, $d_j<10^{28}(1-P_j^\diamond)<d_j+61484$. In particular $P_2^\diamond>.9976190101504395274564032641$.
\end{lemma}
\begin{proof}
Let $s_j$ be the column sums in \DLT{matched_levels_eight_payment_sums}. Define $d_j:=10^{28}-10^4(a_j+4)-s_j-11484$. This gives
\[
\begin{array}{r|rr}
 j&s_j&d_j\\ \hline
0&66718951922124638845955214&24175394476065733216943302\\
1&67049625095131974406204733&23844721303058397656693783\\
2&67093486572914761181792641&23809898495604725435905875
\end{array}
\]
The cutoffs are unchanged. Thus \DLT{short_row_limits_contribution_before_projection} counts $11484$ active rows and
\[
 s_j\le10^{28}\sum_a E_a<s_j+11484.
\]
Adding \DLT{matched_levels_base_calculation} gives the asserted interval of width $5\cdot10^4+11484$ after subtraction from $10^{28}$.
\end{proof}

\begin{lemma}[Division by the budget]\label{lem:matched_levels_division_by_budget}
We have $q_j<10^{20}(L_j^\diamond/B'-1)<q_j+1$ for the integers $q_j$ below.
\end{lemma}
\begin{proof}
Define $b:=25946497296160978149240$. Lemma~\ref{lem:radial_masses_budget} gives $b\le10^{24}B'\le b+1$. Divide $10^{16}d_j$ by $b+1$ to obtain quotient $q_j$ and remainder $u_j$. Define $v_j:=(q_j+1)b-10^{16}(d_j+61484)$. The results are
\[
\begin{array}{c|rrr}
 j&q_j&u_j&v_j\\ \hline
0&9317401959933414283&12281194165128544990797&13041145729072499744160\\
1&9189957716021438664&8703798805991080345976&16618668532453876364600\\
2&9176536710844441392&8746442218463346216528&16576038540986787491320
\end{array}
\]
Since $L_j^\diamond-B'=1-P_j^\diamond$, both bounds follow from \DLT{matched_levels_finite_deficits} and positivity of $u_j,v_j$. In particular the three upper bounds on the finite ratio are, respectively,
\[
 1.09317401959933414284,\quad 1.09189957716021438665,\quad 1.09176536710844441393.
\]
\end{proof}

\begin{definition}[Signed form at matched levels]\label{def:signed_form_at_matched_levels}
In \DHLdef{def:common_test_signed_form} use the base, tests and row data of Definitions~\ref{def:matched_levels_ordinary_contribution} and~\ref{def:matched_levels_finite_scores}. Write $\mathcal Q_j^\diamond,\mathcal R_j^\diamond,Z_j^\diamond$ for the resulting form, remainder and sum. Define $T_j^\diamond:=1-A_j^\diamond+\sum_a e_a$ using \DHLdef{def:integer_shifts_energy_at_joint_prices}.
\end{definition}

\begin{lemma}[Comparison retaining the signed terms]\label{lem:matched_levels_comparison_retaining_signed_terms}
For all $W$, $\mathcal Q_j^\diamond(W)\ge P_j^\diamond+\mathcal R_j^\diamond(W)+\|W-Z_j^\diamond\|^2$ and $\mathcal Q_j^\diamond(W)-1=\|W\|^2-T_j^\diamond$.
\end{lemma}
\begin{proof}
The local limits hold simultaneously by \DLT{matched_level_local_products}. Each test has prime value one and vanishes for $s\ge t_n$ by Definitions~\ref{def:restricted_multipliers} and~\ref{def:partition_thresholds_matched_level}. The partition inequalities on the deleted set in \DLT{integer_shifts_support} are therefore unchanged. In a row write $z:=z'_a$ and let $\sigma,\tau$ denote the images of $L_z,T_n$. Define $m:=\langle\sigma,\tau\rangle$. With $w_{an}:=\tau/(\nu_n z)-\sigma$ and $h_{an}:=(1/z-m)/(\nu_n z)$ we have
\[
 2h_{an}-\|w_{an}\|^2
 =\frac{2}{\nu_n z^2}-\frac{\|\tau\|^2}{\nu_n^2z^2}-\frac1z\ge K_{an}.
\]
Here the terms in $m$ cancel, $\|\sigma\|^2=1/z$ by Lemma~\ref{lem:ordered_slices_all_short_levels} and $\|\tau\|^2\le\nu_n$ by \DLT{partition_thresholds_norm_ceilings_at_all_positions}. Apply \DLT{short_group_projection_orthogonality_within_row} within each row and \DLT{matched_levels_eight_payment_sums} to the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_square}. This gives the inequality with every product between distinct rows retained in the remainder. The identity follows from the row calculation of \DLT{integer_shifts_exact_energy_difference}.

At $j=2$ the sums of $\lfloor10^{28}e_a\rfloor$ from the same rows as in \DLT{matched_levels_eight_payment_sums} are
\[
\begin{array}{r|r@{\qquad}r|r}
0&30789748614638373731280081&4&13919202559604932510671\\
1&715216512975531816563836&5&234027741338733126334\\
2&510194254298275128757305&6&110394893555648540570793\\
3&224176923609608936034277&7&8799673585011553346730
\end{array}
\]
The sum is $32372684102963393372190027$. Define $t_*$ by adding $10^{28}-10^4(a_2+4)$ to this sum. The floor count of \DLT{matched_levels_finite_deficits} gives
\[
 t_*<10^{28}T_2^\diamond<t_*+61484,\qquad t_*=123276069171482879989900027.
\]
The enlarged levels are used only for auxiliary tests. The local limits do not supply the shifted estimates at these levels or a sufficient lower bound for the signed remainder.
\end{proof}

\subsection{Reflection and the weights of neighboring entries}\label{subsec:neighbor_weights}

\begin{definition}[Reflected test]\label{def:neighbor_weights_reflected_test}
For $158\le n\le552$ use $t:=t_n$, $y:=1-2t$, $u:=t+y/4$ and $I_0:=\mathbf1_{s<t}$ as in \DHLdef{def:parity_tests_on_retained_lists}. Define $V_t:=I_0(4U_u-3U_t)/(1-t)$. Use $(4M_u-3M_t)/(1-t)$ on integers as in \DHLdef{def:parity_tests_integer_representatives}.
\end{definition}

\begin{lemma}[Reflection across the gap]\label{lem:neighbor_weights_reflection_across_gap}
The prime value is one and $\|V_t\|_{[1]}^2=1+t^2(\|I_0 L_t\|_{[1]}^2-1)/(1-t)^2$.
\end{lemma}
\begin{proof}
By \DLT{parity_tests_separation_by_order} the restricted subset difference $I_0U_v$ is affine on $[t,1-t]$. Its value at $1-t$ is therefore $I_0(4U_u-3U_t)$. At the prime atom this is $1-t$. On a list of order $p\ge2$, complementing subsets gives $U_{1-t}=(-1)^pU_t$ since the constant and linear terms cancel. Squaring and separating the atom proves the formula. The only divisor levels needed are $t$ and $u\le.499730625$, so \DLT{parity_tests_two_levels_below_one_half} supplies the joint local limits. The correction cut is still $s\ge t$.
\end{proof}

\begin{definition}[Neighbor masses]\label{def:neighbor_weight_masses}
Use the graph and $A$ of \DHLdef{def:partition_thresholds_balanced_pairs}, including isolated vertices. For each edge of sizes $u,v$ sum the sizes of vertices adjacent to neither endpoint or to both endpoints. Multiply the respective sums by $uv$ and add over edges to obtain $N$ and $J_0$. Set both to zero on $B_t$.
\end{definition}

\begin{lemma}[Degree inequality]\label{lem:neighbor_weights_degree_inequality}
For $k\ge0$ one has $(2k-k^2/4)A+(k^2/4)(N-J_0)\le\mathbf1_{\{s\ge t\}\setminus B_t}$.
\end{lemma}
\begin{proof}
For vertex $i$ let $d_i$ denote the total weight of its neighbors. Since the entries $x_i$ sum to one, Cauchy--Schwarz gives
\[
 4A^2=(\sum_i x_i d_i)^2\le\sum_i x_i d_i^2
 =\sum_{ij\text{ edge}}x_ix_j(d_i+d_j)=A-N+J_0.
\]
The last equality counts each vertex once except those adjacent to neither or to both. Substitute into $2kA-k^2A^2\le1$. On the complement of the indicated set all three edge sums vanish.
\end{proof}

\begin{definition}[Edge coordinates]\label{def:neighbor_weights_edge_coordinates}
Mark $u\le v<t$ with $t\le u+v\le1-t$. Define $d:=u+v-t$, $p:=y-d$, $c:=t-d$, $a:=t-v$ and $b:=t-u=c-a$. Write $\mathcal I(F):=\int F U_t^2\mathrm d\mu^{[1]}$.
\end{definition}

\begin{lemma}[Refined edge integral]\label{lem:neighbor_weights_refined_edge_integral}
We have $\mathcal I(A)\ge I_+:=I+y^4/(24t)+(5ty^4-3y^5)/(80t(1-t))$, with $I$ from \DLT{partition_thresholds_weighted_pair_mass}.
\end{lemma}
\begin{proof}
On this range $.4425159375\le t\le.49946125$, so $3y<t$. In particular the arguments of Lemmas~\ref{lem:distinguished_entry_integration}--\ref{lem:partition_thresholds_matched_norm} apply here. Indeed the central count needs $y<t$ and $3t>1$, the edge and triangle arguments need $5t>2$ and $2y<t$, and the slice identity holds at every level.

The weight $uv$ leaves $\mathrm d a\mathrm d p$ on $0<p<y$, $0<a<c/2$, ignoring null boundaries. The remaining total is $t+p$. In \DLT{distinguished_entry_integration} the function $g$ takes successive values $-1,0,1,0$ on intervals with endpoints $0,a,b,t,\infty$. Integrating $\int g^2=t-b+a$ in $a$ gives $(t^2-d^2)/4$. The cost for a single remaining entry, integrated in $a$, is $cd^2/(2(t+p))$.

A central mark $t+h$ with other entries leaves $0<h<p$ and residual total $p-h$. Since $p<b$, the squared integral on this residual slice is $\min(a,p-h)$ by the same lemma. Integration in $a$ gives $(c(p-h)-(p-h)^2)/2$. Subtract both costs and use $1/(t+h)\le1/t-h/(t(1-t))$ for $0\le h\le y$, including $h=p$ in the single-entry cost. This gives
\[
\begin{aligned}
 \mathcal I(A)\ge\int_0^y &(\frac{t^2-d^2}4-\frac{cd^2}{2t}-\frac{cp^2}{4t}+\frac{p^3}{6t}\\
 &+\frac{cd^2p/2+cp^3/12-p^4/24}{t(1-t)})\mathrm d p.
\end{aligned}
\]
Substituting $d=y-p$, $c=t-y+p$ and integrating powers of $p$ gives $I_+$.
\end{proof}

\begin{lemma}[Common neighbors]\label{lem:neighbor_weights_common_neighbors}
We have $\mathcal I(J_0)\le J_+:=y^3(1-5y/2)/4$.
\end{lemma}
\begin{proof}
In the cube integral of \DLT{partition_thresholds_triangle_contribution} the neighbor weight $w$ changes $1/(4w)$ to $1/4$. The same exclusion of $B_t$ may again be dropped for an upper bound.
\end{proof}

\begin{lemma}[Vertices adjacent to neither endpoint]\label{lem:vertices_adjacent_to_neither_endpoint}
For $m:=t-y$ we have $\mathcal I(N)\ge N_+:=5m^3y/36+m^2y^2/12+my^3/18-19y^4/144+(4y^5-5my^4)/(120t)$.
\end{lemma}
\begin{proof}
Use \DHLdef{def:neighbor_weights_edge_coordinates} and retain only $p<a<c/2$. Count a third entry $w$ in either $(0,a)$ or $(b+y,t)$. In the first interval $w+v<t$, and in the second $w+u>1-t$. The weight $uvw$ leaves $\mathrm d w\mathrm d a\mathrm d p$. By \DLT{distinguished_entry_integration} we integrate the square of $g(x)-g(x+w)$ on $0<x<t+p-w$ with $g$ from \DLT{neighbor_weights_refined_edge_integral}.

For $w<a$, on $0<x<t-w$ the two jumps at $a,b$ each contribute a unit difference on an interval of length $w$. Their signs agree and the overlap has length $(w-b+a)_+$. Beyond $t-w$ the square contributes $\min(w,p)$. For $w<p$ the sole remaining entry is central and contributes $w^2/(t+p-w)$ since the integral before squaring is $-w$. If a central entry occurs with further entries their total is at most $p-w<a-w$. On this interval the difference vanishes, as does its translate by the central entry. Thus the entire central deduction is bounded by $\mathbf1_{w<p}w^2/t$.

For $b+y<w<t$, the remaining total is below $a$. The difference is $-2$ up to $t-w$ and $-1$ thereafter, contributing $4(t-w)+p$ with no central entry. Define $M:=(m-p)/2$. Retain the overlap only when $w>p$. Integrating in $w$ then gives at least
\[
 3(a-p)^2+4p(a-p)+3p^2/2-p^3/(3t)+R(a).
\]
Here $R(a):=(3a-c)_+^2-(2a+p-c)_+^2$ integrates the doubled overlap. The first range gives $a^2+pa-p^2/2-p^3/(3t)+R(a)$ and the second gives $2(a-p)^2+p(a-p)$. Since $p<c/3$, the two squares in $R(a)$ integrate over $p<a<c/2$ to $c^3/72$ and $p^3/6$, respectively. Hence
\[
 \mathcal I(N)\ge\int_0^y (M^3+2pM^2+M(3p^2/2-p^3/(3t))+c^3/72-p^3/6)\mathrm d p.
\]
Finally $c=m+p$. Expansion and integration give $N_+$.
\end{proof}

\begin{definition}[Two reflected ceilings]\label{def:neighbor_weights_two_reflected_ceilings}
For $158\le n\le552$ define $D_0:=4I-4J/3$ from \DHLdef{def:partition_thresholds_pair_deduction}, $D_1:=4I_+^2/(I_+-N_++J_+)$ and $S_j^\flat:=1+(t^2(S_0(t)-1)-D_j)/(1-t)^2$ for $j=0,1$.
\end{definition}

\begin{lemma}[Reflected norm]\label{lem:neighbor_weights_reflected_norm}
Both $S_0^\flat$ and $S_1^\flat$ bound $\|V_t\|_{[1]}^2$ from above for every $158\le n\le552$.
\end{lemma}
\begin{proof}
At each integer $n$ take the maximum in \DHLdef{def:all_integer_shifts}, with $h=37/1024000$. Substitute $y=1-2t$ and $m=t-y$ in the three preceding bounds. Clearing denominators gives $I_+>0$ and
\[
 78I_+<1000(N_+-J_+)<277 I_+.
\]
In detail, multiply each expression by $720t(1-t)$ and the sixth power of the denominator of $t$ before comparing integers. Thus $k:=4I_+/(I_+-N_++J_+)$ lies in $(4,8)$. In \DLT{neighbor_weights_degree_inequality} the coefficient of $A$ is nonnegative. Integration gives the deduction
\[
 (2k-k^2/4)I_++(k^2/4)(N_+-J_+)=D_1
\]
from the squared mass of $U_t$ outside $B_t$. Alternatively \DLT{partition_thresholds_overlapping_pairs} gives $D_0$. For either choice the central deduction of \DLT{partition_thresholds_central_factors_at_equality} gives $\|I_0L_t\|_{[1]}^2\le S_0(t)-D_j/t^2$. Apply \DLT{neighbor_weights_reflection_across_gap}.
\end{proof}

\begin{definition}[Reflected lists]\label{def:neighbor_weights_reflected_lists}
In list $j=0,1$ take $\Phi_n$ with ceiling $10^{-9}v_n^\circ$ through $157$, then $V_t$ with ceiling $10^{-9}\lceil10^9 S_j^\flat\rceil$. Denote $10^9$ times these ceilings by $v_{jn}$.
\end{definition}

\begin{lemma}[Integer sums]\label{lem:neighbor_weights_integer_sums}
Both lists have strictly increasing ceilings below two.
\end{lemma}
\begin{proof}
Use \DHLdef{def:pair_floors_ceilings} and the substitutions above. Rounding each fraction upwards once gives
\[
\begin{array}{c|rrr}
 j&\sum_n v_{jn}&\sum_n n v_{jn}&v_{j,552}\\ \hline
0&901267405623&270361741921190&1994624107\\
1&897521970539&269167171699732&1994215025
\end{array}
\]
Subtracting consecutive entries gives minimum increase $463853$ in each list.
\end{proof}

\subsection{A further payment at the last 138 positions}\label{subsec:terminal_payments}

\begin{definition}[Final positions]\label{def:terminal_payments_final_positions}
Take $l=1$ in \DHLdef{def:finite_loss_for_parity_tests}. Retain $T_n^{\rm p},\nu_n^{\rm p}$ through $414$. For $415\le n\le552$ take $V_t$ with ceiling $\nu_n^+:=10^{-27}\lceil10^{27}S_1^\flat\rceil$. Define $k_n:=\lfloor10^{12}(1/\nu_n^+-1/\nu_n^{\rm p})\rfloor$ on these last positions.
\end{definition}

\begin{lemma}[Reciprocal differences]\label{lem:terminal_payments_reciprocal_differences}
On the last positions, $\min k_n=643329995$ and $\sum_n k_n=1774366422367$.
\end{lemma}
\begin{proof}
Here $t>.48$. In \DHLdef{def:parity_tests_composite_ceilings} we have $e=1-2yt/(1-t)$ and $o=1/y-1$. The parity candidate has ceiling $1+eo/(e+o)$ before rounding. To compare the other candidate, let $z:=.4149$. In \DHLdef{def:common_auxiliary_level} the profile above $260$ is $I_0 L_z$. On a two-entry list $(x,1-x)$ with $0<x<t$ its value is $\min(x/z,1)$. The composite norm squared is therefore at least
\[
 \int_0^z\frac{x\mathrm d x}{z^2(1-x)}+\int_z^t\frac{\mathrm d x}{x(1-x)}
 \ge\sum_{j=2}^7 z^{j-2}/j+4(t-z)>e+.01.
\]
The first bound expands $1/(1-x)$ and uses $x(1-x)\le1/4$. For the last inequality use $e\le1-24y/13$ and compare the two affine expressions at $t=.48$ and $t=.5$. Thus the parity candidate wins even after upward rounding by \DLT{common_level_ceilings} and \DHLdef{def:parity_tests_chosen_test}.

For each integer from $415$ through $552$ evaluate $t$ by \DHLdef{def:all_integer_shifts} and $S_1^\flat$ by \DHLdef{def:neighbor_weights_two_reflected_ceilings}. Define $a:=\lceil10^{27}(1+eo/(e+o))\rceil$ and $b:=\lceil10^{27}S_1^\flat\rceil$. Direct addition gives
\[
 \sum a=267949709884848390877385251056,\qquad
 \sum b=261581015639405934072185750441.
\]
Dividing $10^{39}(a-b)$ by $ab$ and dropping the remainder gives the asserted minimum and sum. By \DLT{neighbor_weights_reflected_norm} all the replacement ceilings are valid.
\end{proof}

\begin{definition}[Exact recoveries]\label{def:terminal_payments_exact_recoveries}
Write $g_a^0,g_a^+$ for $\sum_n(1/\nu-z)\widetilde\Delta_{an}/z^2$ at $z:=z'_a$ with the old and new ceilings of \DHLdef{def:terminal_payments_final_positions}. Define $D(g):=1+1/U_a-g/U_a^2$ and $E(g):=d_a U_a g/((1+U_a)(U_a(1+U_a)-g))$.
\end{definition}

\begin{definition}[Dependence on prices]\label{def:terminal_payments_dependence_on_prices}
Write $\sigma_J:=F_J-1$. For a vector $x\ge0$ define $Y(x):=\sum_{J\in A_a}q_J/(1+x_J)$, $Q_n:=\sum_{J\in\widetilde S_{an}}q_J$ and $B_n(x):=\sum_{J\in\widetilde S_{an}}q_J x_J$. Suppress the row index and write $X_n:=Q_n+B_n(\sigma)$, $H:=H_a$, $U:=U_a$.
\end{definition}

\begin{lemma}[Increment in a row]\label{lem:terminal_payments_increment_in_row}
We have $g_a\le g_a^0\le g_a^+<U$, where $g_a$ is the rounded recovery of \DLT{payments_for_parity_tests}.
\end{lemma}
\begin{proof}
The first inequality is \DLT{payments_for_parity_tests}, and the second follows from \DLT{terminal_payments_reciprocal_differences} and nonnegative increments. Every test has prime value one. Thus $1/\nu-z\le1-z$ in both lists. By \DHLdef{def:short_group_projection_increments} and $Y(\sigma)\le H$,
\[
 g_a^+\le(1-z)(Y(\sigma)/(1-z)^2-U^2/X_{552})<U.
\]
Hence $D(g)>1$ throughout the interval. Taking a common denominator gives
\[
 E(g_a^+)-E(g_a^0)=\frac{d_a(g_a^+-g_a^0)}{U^2D(g_a^+)D(g_a^0)}.
\]
The same identity shows $E(g_a^0)\ge E(g_a)$. The increments after $414$ are reciprocal differences, so
\[
 (g_a^+-g_a^0)/U^2\ge10^{-12}\sum_{n=415}^{552}k_n(1/X_{n-1}-1/X_n).
\]
This uses the same projection sets and positive prices at both ends of every difference.
\end{proof}

\begin{lemma}[Price sum]\label{lem:terminal_payments_price_sum}
We have $\sigma_j\ge0$ and $T:=\sum_j\sigma_j=9.0294494394591525$.
\end{lemma}
\begin{proof}
The first price is $800000\cdot10^9$ throughout. Add the last three column sums of \DLT{block_floors_adjusted_prices} and divide by this first price, using \DHLdef{def:finite_score_selections}.
\end{proof}

\begin{definition}[Four earlier positions]\label{def:terminal_payments_four_earlier_positions}
In increasing order $m=61,120,157,260$ take $b_m:=1.235,1.405,1.538,2$, respectively. Define $c_m:=1/b_m-z$ and $c'_m$ to be the next $c$ or zero at the end. Define
\[
 R_a(x):=1+1/U-\sum_m(c_m-c'_m)(Y(x)/H^2-1/Q_m).
\]
\end{definition}

\begin{lemma}[Upper bound for the denominator]\label{lem:terminal_payments_upper_bound_for_denominator}
We have $D(g_a^0)\le R_a(\sigma)$. The function $R_a$ is concave and greater than one on $x\ge0$.
\end{lemma}
\begin{proof}
The ceilings of \DLT{common_level_ceilings} are increasing and bound $\nu_n^{\rm p}$ by \DLT{parity_test_shift_improvements}. At $61,120,157$ the integers $v_m^\circ$ of \DHLdef{def:pair_floors_ceilings} are $1234917202$, $1403988511$, $1537095146$. Multiplication by $10^{-9}$ gives bounds for the common ceilings since \DHLdef{def:block_floors_listed_bounds} only subtracts and the pure listed test is an endpoint in \DHLdef{def:integer_shifts_joint_test}. At $260$ the common ceiling is below two by \DLT{parity_test_shift_improvements}. Thus the reciprocal coefficient $1/\nu_n^{\rm p}-z$ is at least $c_m$ up to each $m$.

Keep the first $260$ positions in $g_a^0$ and sum their increments by parts. The cumulative increment through $m$ divided by $z^2U^2$ is $Y(\sigma)/H^2-1/X_m$ by \DHLdef{def:short_group_projection_increments}. Since $X_m\ge Q_m$ and $c_m\ge c'_m$ this proves the first assertion. Concavity follows from convexity of $Y$. For $x\ge0$ use $Y(x)\le H$ and $c_{61}<1-z$.
\end{proof}

\begin{definition}[Terms in the gain]\label{def:terminal_payments_terms_in_gain}
Use $415\le n\le552$ only when $Q_n>Q_{n-1}$. Define $P(x):=Q_{n-1}+B_{n-1}(x)$, $Q(x):=Q_n+B_{n-1}(x)$ and $w_{an}:=10^{-12}d_a k_n(Q_n-Q_{n-1})$.
\end{definition}

\begin{lemma}[Positive lower sum]\label{lem:terminal_payments_positive_lower_sum}
We have $E(g_a^+)-E(g_a)\ge\sum_n w_{an}/(R_a(\sigma)^2P(\sigma)Q(\sigma))$.
\end{lemma}
\begin{proof}
Use $X_{n-1}=P(\sigma)$ and $X_n\ge Q(\sigma)$ in \DLT{terminal_payments_increment_in_row}. Bound both denominators $D$ by \DLT{terminal_payments_upper_bound_for_denominator} and take the reciprocal difference.
\end{proof}

\begin{definition}[Point of tangency]\label{def:terminal_payments_point_of_tangency}
At indices $407$, $862$, $887$, $937$, $938$ set $100\pi_J$ to $557$, $39$, $18$, $85$, $204$, respectively, and elsewhere to zero. Define $R:=10^{-24}\lceil10^{24}R_a(\pi)\rceil$, $P:=P(\pi)$ and $Q:=Q(\pi)$.
\end{definition}

\begin{definition}[Coefficients of a tangent plane]\label{def:terminal_payments_coefficients_of_tangent_plane}
Define $Z_{an}:=w_{an}/(R^2PQ)$. Write $I_{an}:=2c_{61}Z_{an}/(RH^2)$ and $J_{an}:=Z_{an}(1/P+1/Q)$. For selection $j$ define
\[
 G_j:=q_j\sum_{a,n}(I_{an}\mathbf1_{j\in A_a}/(1+\pi_j)^2+J_{an}\mathbf1_{j\in\widetilde S_{a,n-1}}).
\]
\end{definition}

\begin{lemma}[One bound for all prices]\label{lem:terminal_payments_one_bound_for_all_prices}
The sum of the row gains is at least $\sum_{a,n}Z_{an}+\sum_j\pi_jG_j-T\max_jG_j$.
\end{lemma}
\begin{proof}
For positive $r,p,q$ the function $w_{an}/(r^2pq)$ is convex. Indeed its logarithm is a constant minus $2\log r+\log p+\log q$, and exponentiation is increasing and convex. Its tangent at $(R,P,Q)$ has three negative coefficients, namely $-2Z_{an}/R$, $-Z_{an}/P$ and $-Z_{an}/Q$.

In the first coordinate, concavity in \DLT{terminal_payments_upper_bound_for_denominator} and upward rounding give
\[
 R_a(\sigma)-R\le\frac{c_{61}}{H^2}\sum_{j\in A_a}\frac{q_j(\sigma_j-\pi_j)}{(1+\pi_j)^2}.
\]
In both other coordinates the difference is exactly $\sum_{j\in\widetilde S_{a,n-1}}q_j(\sigma_j-\pi_j)$. Substitution into the tangent bounds the term in \DLT{terminal_payments_positive_lower_sum} from below. Summation gives $\sum_{a,n}Z_{an}+\sum_j(\pi_j-\sigma_j)G_j$. Apply \DLT{terminal_payments_price_sum} to the last subtraction. The vector $\pi$ is used only to evaluate the tangent. The actual prices are unchanged.
\end{proof}

\begin{lemma}[Evaluation of the lower sum]\label{lem:terminal_payments_evaluation_of_lower_sum}
The gain in \DLT{terminal_payments_one_bound_for_all_prices} is at least $10^{-28}\Gamma$ for $\Gamma:=15727181272683807385773$.
\end{lemma}
\begin{proof}
Use the original order in \DHLdef{def:integer_shifts_two_orders_of_selections} and the sixteen factors of \DHLdef{def:lengths_for_parity_tests}. For each group $r$ enter $q_j$ and $q_j/(1+\pi_j)$ at $b_{jr}$ and take suffix sums from $i$ for $H,Y(\pi)$. Enter $q_j,q_j\pi_j$ at $\widetilde f_{jr}$ and take suffix sums from $\max(5646,i-n)$ for $Q_n,B_n(\pi)$. Use the four specified earlier positions in $R$. At the retained positions use $B_{n-1}(\pi)$ in both factors $P,Q$. Summing $\lfloor10^{28}Z_{an}\rfloor$ gives
\[
\begin{array}{r|r|r@{\qquad}r|r|r}
 r&\#&\text{sum}&r&\#&\text{sum}\\ \hline
 0&68684&14166145790534346429162&4&70816&8134963288891992245\\
 1&64855&1046463587082591456746&5&70816&136438077241854523\\
 2&64855&426564043302546358688&6&58512&58935447156820415116\\
 3&70816&139206797331094705510&7&58512&7699399686094855181
\end{array}
\]
The total over $527866$ terms is $Z_*:=15853286466459628067171$.

For each retained term enter $\lfloor10^{40}I_{an}\rfloor$ at $i$ and $\lfloor10^{40}J_{an}\rfloor$ at $i-n+1$. Sum from smaller indices through $b_{jr}$ and $\widetilde f_{jr}$, respectively. Divide the first sum by $(1+\pi_j)^2$, add the second and multiply by $10^{-12}q_j$. Sum over groups and take the floor to obtain $g_j^-$. For $g_j^+$ add one to each entered integer and take a final ceiling. Thus $g_j^-\le10^{28}G_j\le g_j^+$. The lower integers at the five nonzero coordinates are
\[
\begin{array}{c|r@{\qquad}c|r}
407&393939635632586214956&862&336093979330979175824\\
887&386292651978060219581&937&349734633628484783701\\
938&362169259811141026651&&
\end{array}
\]
The maximum upper integer over $938$ selections is $393939635632586214957$ at $407$. Hence $\Gamma=Z_*+\lfloor\sum_j\pi_jg_j^--T\max_jg_j^+\rfloor$ is a valid lower integer by \DLT{terminal_payments_one_bound_for_all_prices}.
\end{proof}

\begin{definition}[Score after reflection]\label{def:terminal_payments_score_after_reflection}
Define $P^{\rm ref}:=P_1^{\rm p}+10^{-28}\Gamma$ and $L^{\rm ref}:=G'-P^{\rm ref}$. In \DHLdef{def:signed_form_for_parity_tests} take $l=1$, the new tests and ceilings of \DHLdef{def:terminal_payments_final_positions} and the exact $g_a^+$. Write $\mathcal Q^{\rm ref},\mathcal R^{\rm ref},Z^{\rm ref}$ for the form, remainder and sum.
\end{definition}

\begin{lemma}[Ratio at the parity lengths]\label{lem:terminal_payments_ratio_at_parity_lengths}
We have $P^{\rm ref}>.9985057722464192814332673189$ and $q<10^{20}(L^{\rm ref}/B'-1)<q+1$ for $q:=5758880424302216872$.
\end{lemma}
\begin{proof}
Define $d:=14942277535807185667265327$. This is the second deficit integer of \DLT{parity_test_score_gain} minus $\Gamma$. Hence
\[
 d<10^{28}(1-P^{\rm ref})<d+61484.
\]
The upper endpoint gives the stated score. With $b:=25946497296160978149240$, integer multiplication gives
\[
\begin{aligned}
 10^{16}d-q(b+1)&=4095296217092035805848,\\
 (q+1)b-10^{16}(d+61484)&=21230602198644640126520.
\end{aligned}
\]
Both are positive. Use $b<10^{24}B'<b+1$ from Lemma~\ref{lem:radial_masses_budget} and $L^{\rm ref}-B'=1-P^{\rm ref}$.
\end{proof}

\begin{lemma}[Signed bound after reflection]\label{lem:terminal_payments_signed_bound_after_reflection}
For every $W$, $\mathcal Q^{\rm ref}(W)\ge P^{\rm ref}+\mathcal R^{\rm ref}(W)+\|W-Z^{\rm ref}\|^2$.
\end{lemma}
\begin{proof}
The local representatives use only the two levels of \DLT{parity_tests_two_levels_below_one_half} at the revised positions. Lemmas~\ref{lem:neighbor_weights_reflected_norm} and~\ref{lem:terminal_payments_increment_in_row} give the norm bounds and positive denominators. In the proof of Lemma~\ref{lem:signed_comparison_for_parity_tests} the increment sum now equals $g_a^+$ before any rounding. Use $\xi_a=U_a\sqrt{d_a}/(U_a(1+U_a)-g_a^+)$ and expand the same square. The resulting score is $A_1^{\rm p}+\sum_a E(g_a^+)$, at least $P^{\rm ref}$ by Lemmas~\ref{lem:terminal_payments_positive_lower_sum}--\ref{lem:terminal_payments_evaluation_of_lower_sum}. No products between rows have been discarded. The geometric enclosure, comparison with the shifted prime sum and a sufficient estimate for the signed terms remain open.
\end{proof}

\subsection{Corrections from three blocks}\label{subsec:three_block_tests}

\begin{definition}[Block sums]\label{def:three_block_sums}
Use $b,u,N$ from \DHLdef{def:paired_test_levels}. Write $\mathcal P_m$ for the unordered partitions of the $p$ labelled indices into $m$ nonempty blocks. Let $s_\pi,t_\pi$ be the two smallest values of $\alpha_A$ for $A\in\pi$, counted with multiplicity.
\end{definition}

\begin{definition}[Three-block test]\label{def:three_block_test}
Set $D_3:=1-\sum_{\pi\in\mathcal P_2} f_3(s_\pi)+\sum_{\pi\in\mathcal P_3}H_3(s_\pi,t_\pi)$. Let $\psi_N$ equal $D_3$ on the retained region of \DHLdef{def:paired_tests_retained_region}, zero on the other composite points and one at the prime atom. Write $Q_N:=\|\psi_N\|_{L^2(\mu)}^2$.
\end{definition}

\begin{definition}[Five ceilings]\label{def:three_block_tests_five_ceilings}
Let $j$ be the position of $N$ in \DHLdef{def:paired_test_levels}, starting at zero. Set $c:=(560,546,534,522,510)_j/2000$ and $\rho_N:=(1168188,1195545,1226365,1260968,1311083)_j/10^6$. Write $Q_{N,p}$ for the contribution of order $p$ to $Q_N$.
\end{definition}

\begin{definition}[Support parameters]\label{def:three_block_tests_support_parameters}
Put $h:=.296/8192$, $a:=\max(.419664+4Nh,.413520+7Nh)$, $\lambda:=1-2a$, $I:=(.365,.360,.362,.365,.365)_j$, $L_0:=1-a-I$ and $R_0:=a-L_0$.
\end{definition}

\begin{definition}[Allowed rectangles]\label{def:three_block_tests_allowed_rectangles}
Require $b\le s\le t\le .44$ and $s\le c$ on the closed support of $H_3$. If $j\ge2$ and $L_0<s<R_0$, require $R_0\le t\le 2b$. If $j\ge3$ and $s<a-2\lambda$, require $t\le2b$.
\end{definition}

\begin{definition}[Divisor weight]\label{def:three_block_tests_divisor_weight}
Interpolate $f_3$ linearly at the knots $2000b$, $350$, $400$, $450$, $2000c-1$, $2000c$, $570$, $610$, $700$, $760$, $810$, $2000u$ in units of $1/2000$. Extend $f_3$ by zero. Write $f_{3,k}$ for the ordinate at knot $k$, starting at zero.
\end{definition}

\begin{definition}[Step weight]\label{def:three_block_tests_step_weight}
Use common breakpoints for both arguments of $H_3$ in units of $1/2000$. Number the left-closed, right-open intervals from zero. Set $H_3(s,t):=H_{rq}^{(3)}$ for $s\le t$ in intervals $r,q$, respectively. Blank and unlisted entries are zero. Extend by zero elsewhere.
\end{definition}

\begin{lemma}[Three-block cell estimate]\label{lem:three_block_cell_estimate}
The cell bound of Lemma~\ref{lem:ordered_simplices_cell_contribution} holds for $\psi_N$ with the following choice of $C$.
\end{lemma}
\begin{proof}
Use the meshes of Theorem~\ref{thm:paired_tests_squared_norm_bounds} and the intervals $J_A$ of \DHLdef{def:ordered_simplices_subset_intervals}. Take $C:=0$ if some $J_A$ lies in $[u,1-u]$. Otherwise each two-block partition has a fixed smaller side on the cell. Indeed an interval meeting $1/2$ has length at most $p/M<.02$, so it would be inside $[u,1-u]$. For the smaller block $A$ take the extreme values of $f_3$ over the closure of $J_A\cap(b,u)$, using the two endpoints and intervening knots. Round outwards at nine decimal places.

For each three-block partition sort the three lower endpoints of $J_A$ and separately sort the three upper endpoints. The first and second pairs of endpoints enclose $s_\pi$ and $t_\pi$ by monotonicity of order statistics. For each $r\le q$ whose two intervals meet the respective open ranges, include $H_{rq}^{(3)}$ in the list of possible values. Take the minimum and maximum of this list. The second sum is at most $(1-b)/2<.44$. The omitted interval boundaries have measure zero.

Combine the intervals with the signs of \DHLdef{def:three_block_test} and let $C$ be the larger absolute endpoint. This bounds $|\psi_N|$ also on discarded points. The proof of Lemma~\ref{lem:ordered_simplices_cell_contribution} applies since the density and cell volume are unchanged.
\end{proof}

\begin{definition}[Cell totals]\label{def:three_block_tests_cell_totals}
Use the ordered enumeration of Theorem~\ref{thm:paired_tests_squared_norm_bounds}. Let $E_{N,p}$ be $10^9$ times the sum of the bounds of Lemma~\ref{lem:three_block_cell_estimate}, rounding up each term at $24$ decimal places and the sum at nine.
\end{definition}

\begin{lemma}[Three-block norms at the first three levels]\label{lem:three_block_norms_initial_levels}
For $N\in\{19,36,54\}$ there are weights satisfying \DHLdef{def:three_block_tests_allowed_rectangles} with $Q_N<\rho_N$.
\end{lemma}
\begin{proof}
Use the following $1000f_{3,k}$ in knot order.
\[
\begin{array}{r|rrrrrrrrrrrr}
N&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
19&955&903&864&934&1015&657&631&619&701&708&656&650\\
36&943&899&855&919&1006&678&649&607&667&661&602&584\\
54&937&908&840&885&997&703&662&610&640&592&543&494
\end{array}
\]
Take the breakpoints of $H_3$ to be
\[
\begin{array}{r|l}
19&310,350,400,450,490,560,570,610,700,760,810,880\\
36&300,350,400,450,490,546,570,610,700,760,810,880\\
54&290,350,400,420,440,450,490,534,570,580,610,700,760,810,880
\end{array}
\]
For each $j,r$ use these values of $1000H_{rq}^{(3)}$ in order of $q$.
\[
\begin{array}{rr|rrrrrrrrrrrrrr}
j&r&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
0&0&1464&1426&1439&1445&1469&&&&&141&13&&&\\
&1&&1237&1164&1183&1118&&&&576&430&314&&&\\
&2&&&859&&&&&&948&787&&&&\\
&3&&&&&&&&1150&1226&1277&&&&\\
&4&&&&&&&1282&1313&1387&&&&&\\
1&0&1414&1371&1373&1374&1390&1200&&&&79&-23&&&\\
&1&&1180&1101&1098&1079&&&&431&359&275&&&\\
&2&&&817&&&&&&808&673&&&&\\
&3&&&&&&&&1025&1107&1123&&&&\\
&4&&&&&&&1179&1194&1290&&&&&\\
2&0&1404&1338&1315&1377&1291&1284&1287&1129&&&&&79&-1\\
&1&&1133&1033&1173&999&992&986&&&&&381&323&276\\
&2&&&831&995&741&598&&&&&&547&493&\\
&4&&&&&&&&&&&903&789&766&\\
&5&&&&&&&&&&&876&957&919&\\
&6&&&&&&&&&&&1050&1163&&
\end{array}
\]
The first argument is at most $c$ throughout the closed support. For $N=54$ one has $(L_0,R_0)\subset(.210,.220)$. A nonzero rectangle meeting this range in the first argument has second argument in $[.220,.290]$. Substitution in \DHLdef{def:three_block_tests_cell_totals} gives
\[
\begin{array}{r|rrrrrr}
N\backslash p&2&3&4&5&6&7\\ \hline
19&76598839&78961966&8112652&4514072&0&0\\
36&96485098&86142611&7826661&5090249&0&0\\
54&119568140&95305050&7700413&3790951&0&0
\end{array}
\]
Adding the prime atom gives $Q_N\le1+10^{-9}\sum_{p=2}^7 E_{N,p}<\rho_N$ in each case.
\end{proof}

\begin{lemma}[Three-block norms at the last two levels]\label{lem:three_block_norms_terminal_levels}
For $N\in\{64,75\}$ there are weights satisfying \DHLdef{def:three_block_tests_allowed_rectangles} with $Q_N<\rho_N$.
\end{lemma}
\begin{proof}
Use the following $1000f_{3,k}$ in knot order.
\[
\begin{array}{r|rrrrrrrrrrrr}
N&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
64&954&904&822&830&995&765&646&625&603&538&496&350\\
75&877&930&782&783&984&745&601&643&580&506&444&119
\end{array}
\]
Take the breakpoints of $H_3$ to be
\[
\begin{array}{r|l}
64&280,310,350,400,410,450,490,522,560,570,610,700,760,810,880\\
75&270,330,350,400,450,460,490,510,540,570,610,700,760,810,880
\end{array}
\]
For each $j,r$ use these values of $1000H_{rq}^{(3)}$ in order of $q$.
\[
\begin{array}{rr|rrrrrrrrrrrrrr}
j&r&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
3&0&1524&1451&1367&1330&1375&1298&1322&1070&&&&&&\\
&1&&1340&1257&1206&1295&1136&1098&1010&&&&&93&86\\
&2&&&1076&970&1105&857&846&&&&&290&281&269\\
&3&&&&800&922&528&&&&&&420&402&\\
&5&&&&&&&&&&&693&814&745&\\
&6&&&&&&&&&&&885&1043&&\\
4&0&1418&1384&1279&1264&1196&1161&1171&918&&&&&&\\
&1&&1317&1200&1223&1135&996&896&765&&&&&101&110\\
&2&&&1041&1042&899&700&718&746&&&&129&205&271\\
&3&&&&&&496&&&&&&&&\\
&5&&&&&&&&&&&520&748&672&\\
&6&&&&&&&&&&&696&957&&
\end{array}
\]
Again $s\le c$. For $N=64,75$ the intervals $(L_0,R_0)$ lie in $(.205,.225)$ and $(.200,.230)$, respectively. On these strips the nonzero rectangles have $t$ in $[.225,.280]$ and $[.230,.270]$, respectively. For $N=64$ one has $a-2\lambda<.155$ and for $N=75$ one has $a-2\lambda<.165$. Thus $t\le 2b$ whenever $s<a-2\lambda$. Substitution in \DHLdef{def:three_block_tests_cell_totals} gives
\[
\begin{array}{r|rrrrrr}
N\backslash p&2&3&4&5&6&7\\ \hline
64&148668086&100202721&9602944&2493955&12&1\\
75&195658744&99853737&14112596&1457565&204&7
\end{array}
\]
Adding the prime atom gives $Q_N\le1+10^{-9}\sum_{p=2}^7 E_{N,p}<\rho_N$ in each case.
\end{proof}

\begin{definition}[Three-block recovery]\label{def:three_block_recovery}
Set $g_3:=\sum_N K(\rho_N,z)\Delta_N$ with the projections of \DHLdef{def:five_tests_nested_projections}. In order of $N$ take $10^4\epsilon_N$ to be $1397$, $1156$, $867$, $574$ and $260$.
\end{definition}

\begin{lemma}[Gain at each level]\label{lem:three_block_tests_gain_at_each_level}
For the weights of Lemmas~\ref{lem:three_block_norms_initial_levels} and~\ref{lem:three_block_norms_terminal_levels}, $K(Q_N,z)>K(\rho_N,z)>(1+\epsilon_N)K(\nu_N,z)>0$.
\end{lemma}
\begin{proof}
The function $K(\cdot,z)$ decreases and $\nu_N z<1$. One has
\[
 \frac{K(\rho_N,z)}{K(\nu_N,z)}-1
 =\frac{\nu_N-\rho_N}{\rho_N(1-\nu_N z)}
 \ge\frac{\nu_N-\rho_N}{\rho_N(1-.335\nu_N)}>\epsilon_N,
\]
where the identity follows by multiplying by $z^2$, the first inequality follows from $z\ge.335$ and $\rho_N<\nu_N$, and the last follows by substituting the five pairs in $\nu_N-\rho_N>\epsilon_N\rho_N(1-.335\nu_N)$.
\end{proof}

\begin{lemma}[Row gain]\label{lem:three_block_tests_row_gain}
With the data of \DHLdef{def:five_tests_selected_intervals}, $0\le g_3<U$ and $R(g_3)-R(0)\ge 1.026(R(g)-R(0))$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:three_block_tests_gain_at_each_level} gives $g_3\ge1.026g$ since each $\Delta_N$ is nonnegative. The upper bound follows as in \DLT{five_tests_size_of_correction}, since $\rho_N>1$. In the expression for $R(s)-R(0)$ in the proof of \DLT{five_tests_increase_in_recovered_part}, replacing $g$ by $g_3$ increases the numerator by a factor of at least $1.026$ when $g>0$ and decreases the positive denominator weakly. For $g=0$ the conclusion follows from $g_3\ge0$.
\end{proof}

\subsection{Factorizations of the three-block weights}\label{subsec:block_factorization}

\begin{definition}[Mixed refinements]\label{def:block_factorization_mixed_refinements}
Split one, two or three blocks of total mass one into positive parts. Mark at most two parts, each at most $.25$, with sum at most $.344$. Each block has at most one unmarked part above $\lambda$. For three blocks the smaller two sums $(s,t)$ must be in the closed support of $H_3$.
\end{definition}

\begin{definition}[Alternatives]\label{def:block_factorization_alternatives}
A split is a subset of parts with sum in $[a,1-a]$. A large part exceeds $\lambda$. A triple consists of three large parts with each pair sum above $1-a$. Its remainder is one minus the sum of the three parts.
\end{definition}

\begin{lemma}[Mixed refinements]\label{lem:block_factorization_mixed_refinements}
Every mixed refinement has a split, a part at least $I$, or a triple with remainder below $c-\lambda$.
\end{lemma}
\begin{proof}
Exclude the first two alternatives. A subtotal below $a$ stays below $a$ on adjoining all unused small parts one at a time, since $a+\lambda=1-a$. There are at least three large parts. Otherwise set aside at most one large part and adjoin the small parts to the remaining large part or to zero. The total would be below $2a$. There are at most five large parts by \DHLdef{def:block_factorization_mixed_refinements}. Let $w$ denote the sum of the small parts. Direct substitution gives
\[
 b<\lambda,\qquad 2\lambda>c\ge .25,\qquad 2L_0>.344,\qquad 3a/2+.344<1.
\]

With three large parts, each part plus $w$ is below $a$, so each opposite pair exceeds $1-a$. Adding the two bounds for the other parts shows that each part exceeds $\lambda+w$. A marked large part is at most $.25\le c$. If all three are unmarked, they occupy distinct blocks and the smallest block has sum at most $c$. Thus $w<c-\lambda$.

With four large parts exactly one of each two complementary pairs has sum above $1-a$. Indeed a pair below $a$ stays below $a$ after adding $w$, and two disjoint pairs cannot both exceed $1-a$. The three larger pairs form a triangle or a star. In a triangle each vertex is below $a-\lambda$ by pairing with the fourth part. Thus each vertex exceeds $1-a-(a-\lambda)=2\lambda$ by a triangle edge. All three vertices are unmarked, forcing three distinct blocks each exceeding $c$.

In a star the center exceeds $1-3a/2$ by adding the three edge inequalities. This exceeds $I$ for $j=0,1$. For $j\ge2$ every leaf exceeds $L_0$, and every leaf plus $w$ is below $R_0$ by pairing with a second leaf. The center exceeds $.25$ and is unmarked. Two marked leaves are impossible by $2L_0>.344$. Hence exactly one large leaf is marked and the three unmarked large parts occupy distinct blocks. At least one unmarked leaf has no other large part in its block. Thus $L_0<s<R_0$. \DHLdef{def:three_block_tests_allowed_rectangles} gives $R_0\le t\le2b$. Neither smaller block contains the center or two large parts since $1-3a/2>2b$ and $2\lambda>2b$. Each contains one large leaf and has sum below $R_0$, a contradiction.

With five large parts there are three unmarked parts in distinct blocks and two marked parts. If every pair of unmarked parts has sum below $a$, add $w$ to each such pair and sum to obtain total mass below $3a/2+.344$. A pair above $1-a$ is impossible for $j\le2$ since its complement exceeds $3\lambda>a$. For $j=3,4$ there is at most one such pair. Two disjoint pairs are impossible and two with a common endpoint would give total above $2(1-a)-I+2\lambda>1$. Thus each endpoint is below $a-\lambda$ by another pairing, hence above $2\lambda$ by the large pair. These endpoints are unmarked. The smallest block has mass at most $c<2\lambda$, so it contains the third unmarked large part and neither marked part. Its sum $s$ is below $a-2\lambda$ since the complement of the large pair includes this block and both marked parts. Now $t>2\lambda$ contradicts \DHLdef{def:three_block_tests_allowed_rectangles}.
\end{proof}

\begin{lemma}[Short refinements]\label{lem:block_factorization_short_refinements}
With $a:=.4$ and $\lambda:=.2$, every partition of one into positive parts has a split, a part at least $.35$, or a triple with remainder below $.1$.
\end{lemma}
\begin{proof}
Exclude the first two alternatives. As in \DLT{block_factorization_mixed_refinements} there are at least three large parts. There are at most four since $5\lambda=1$. With four the triangle requires a part above $.4$ and the star requires a center above $.4$. With three, adding the three pair bounds gives large mass above $.9$.
\end{proof}

\begin{definition}[Factor weights]\label{def:block_factorization_factor_weights}
For a squarefree integer $n>1$ measure sizes by $\ell(d):=\log d/\log n$. On divisors of $n$ let $R_b(d)$ indicate that every prime factor has size above $b$. Set $C(p):=-1$ for primes of size at most $b$ and $C(d):=0$ otherwise.
\end{definition}

\begin{definition}[Product weights]\label{def:block_factorization_product_weights}
For block sizes with smallest values $s,t$ set $F_1:=1$, $F_2:=-f_3(s)$ and $F_3:=H_3(s,t)$. Put $\Phi_N(n):=D_3$ on $R_b(n)=1$, using the sizes of the prime factors and setting $D_3:=1$ at a prime. Put $\Phi_N(n):=0$ otherwise.
\end{definition}

\begin{definition}[Ordered products]\label{def:block_factorization_ordered_products}
For $1\le m\le3$ sum over ordered factorizations $d_1\cdots d_m=n$ with $d_i>1$. Let $B_m(n)$ denote the sum of $F_m(\ell(d_1),\ldots,\ell(d_m))\prod_i R_b(d_i)$.
\end{definition}

\begin{lemma}[Labelled factors]\label{lem:block_factorization_labelled_factors}
One has $\Phi_N(n)=\sum_{m=1}^3 B_m(n)/m!$.
\end{lemma}
\begin{proof}
The product of the roughness indicators equals $R_b(n)$. If it is one, label the prime factors by their indices. Each ordered factorization assigns the labels to nonempty blocks, and exactly $m!$ orderings give each unordered partition. A prime has just the one-block term.
\end{proof}

\begin{definition}[Exterior divisor sum]\label{def:block_factorization_exterior_divisor_sum}
For a bounded function $w$ on $[0,.344]$ put $T(n):=\sum_e(-1)^{\omega(e)}w(\ell(e))$, summing over $e\mid n$ with $\ell(e)\le .344$ and $\ell(p)\le .25$ for each prime $p\mid e$. Here $\omega(e)$ counts distinct prime factors.
\end{definition}

\begin{lemma}[Mixed products]\label{lem:block_factorization_mixed_products}
The product $\Phi_N(n)T(n)$ expands into mixed refinements of \DHLdef{def:block_factorization_mixed_refinements} by marking at most two primes and expanding the remaining rough factors.
\end{lemma}
\begin{proof}
Initially $R_b(n)=1$ on the nonzero terms. Every prime in $e$ has size above $b$, hence there are at most two by $3b>.344$. In each summand of \DLT{block_factorization_labelled_factors} choose $v=0,1,2$ ordered distinct prime divisors of sizes in $(b,.25]$ with product $e$ of size at most $.344$. Assign each to one of the $m$ blocks. Use multiplier $(-1)^v w(\ell(e))/v!$ and factor $n/e$ into $m$ ordered factors $u_i$, allowing units. The original $d_i$ is $u_i$ times the labels assigned to that block. Keep $d_i>1$, use $\prod_i R_b(u_i)$ and retain $F_m$ on the original block sizes. This counts each term exactly. If $R_b(n)=0$, a prime of size at most $b$ remains unmarked and makes the product zero.

On squarefree divisors one has the finite identity
\[
 R_b(u)=\sum_{r\ge0}\frac{1}{r!}(\mathbf1*C^{*r})(u),
\]
where $\mathbf1$ is constant one, $*$ is Dirichlet convolution, and the zeroth power is the convolution unit. Indeed any subset of $r$ small prime divisors occurs $r!$ times with sign $(-1)^r$, giving inclusion and exclusion. Expand each $R_b(u_i)$ this way. Its labelled factors have sizes at most $b<\lambda$ and the factor from $\mathbf1$ is the only possible unmarked part above $\lambda$ in that block. Ignore units. The marked factors and the support of $F_3$ give the required restrictions.
\end{proof}

\begin{lemma}[Intersections]\label{lem:block_factorization_intersections}
A product $\Phi_N(n)\Phi_{N'}(n)$ expands into terms with at most seven nonunit rough factors at the larger of the two thresholds.
\end{lemma}
\begin{proof}
For the two ordered factorizations put $e_{iq}:=\gcd(d_i,d'_q)$. Squarefreeness makes the product of all entries equal to $n$. The row and column products recover the two factorizations, so imposing their nonunit conditions gives a bijection. Keep both original multipliers on those products. The roughness indicators reduce to one indicator at the larger threshold on each entry. At most seven entries exceed one in a nonzero term since $8b>1$ for either threshold.
\end{proof}

\begin{definition}[Divisor targets]\label{def:block_factorization_divisor_targets}
Set $\theta:=(26726,26809,26897,26946,27000)_j/10^5$. Choose $(Q_0,d,S)$ among $(.529906,.000011,\theta)$, $(.523250,.000191,.265)$ and $(.518300,.000061,.265)$. Write $T_0:=Q_0+Nh$.
\end{definition}

\begin{definition}[Exponent ranges]\label{def:block_factorization_exponent_ranges}
Take $|q-T_0|\le2\cdot10^{-9}$, $S-d\le y\le S$ and $0\le w\le c-\lambda+10^{-5}$. Put $u':=q-y$, $l':=u'-y$, $k':=1+u'-2q-w$ and $\omega_0:=(T_0-.5)/2+5\cdot10^{-8}$.
\end{definition}

\begin{definition}[Fourth moment powers]\label{def:block_factorization_fourth_moment_powers}
Let $\mathcal D$ consist of $2w-k'-2l'$, $2w-y-2l'$, $2w-k'-l'$ and the two expressions $v+y/2-k'$ and $v+(k'+u'-y)/2$ for both $v\in\{w,2w-u'/2\}$. Put $\mathcal Z:=\{0,2w-y\}$.
\end{definition}

\begin{definition}[Largest exponent]\label{def:block_factorization_largest_exponent}
Let $B_0$ be the maximum of $(w+3q+S)/2-1$, $w+3q/2-1$ and $q-1/2-y/4+(2w+z'+r)/12$ over $z'\in\mathcal Z$, $r\in\mathcal D$.
\end{definition}

\begin{lemma}[Exponent margins]\label{lem:block_factorization_exponent_margins}
Throughout \DHLdef{def:block_factorization_exponent_ranges}, $.25+7\omega_0+2d<I-.0004$ and $B_0<-.00008$.
\end{lemma}
\begin{proof}
The quantity $.25+7\omega_0+2d-I$ is largest for the first choice of $Q_0$ at each level and is at most $-.0004775$. The upper endpoint for $w$ exceeds the bound on the remainder in \DLT{block_factorization_mixed_refinements} by $10^{-5}$. Each power is affine in $(q,y,w)$ after choosing its indices, so its maximum is attained at one of the eight corners.

For a direct integer calculation put $D_0:=10^{13}$. At each corner multiply $q,y,w,S,u',k',l'$ by $D_0$, using the same letters for the resulting integers. With $z'$ and $r$ computed in these units take the maximum of
\[
 12(w+3q+S)-24D_0,\quad 24w+36q-24D_0,\quad
 24q-12D_0-6y+4w+2z'+2r .
\]
Here $2r$ is integral. The maximum over the corners equals $24D_0$ times the largest value of $B_0$. Divide by $24\cdot10^7$ and round up. In the order of \DHLdef{def:block_factorization_divisor_targets} the ceilings in millionths are
\[
\begin{array}{r|rrr}
N&1&2&3\\ \hline
19&-320&-6878&-11416\\
36&-454&-7185&-11722\\
54&-125&-6817&-11458\\
64&-302&-6933&-11761\\
75&-84&-6648&-11578
\end{array}
\]
Every entry is below $-80$.
\end{proof}

\subsection{Centering and the interval comparison}\label{subsec:centering_and_interval_comparison}

\begin{definition}[Centered three-block vectors]\label{def:centering_centered_three_block_vectors}
Take $\sigma$ from \DHLdef{def:five_tests_short_vectors} and $\psi_N$ from Lemmas~\ref{lem:three_block_norms_initial_levels} and~\ref{lem:three_block_norms_terminal_levels}. Set $m_N':=\langle\sigma,\psi_N\rangle$, $e_N:=\psi_N-zm_N'\sigma$, $d_N:=\rho_N-z(m_N')^2$ and $b_N':=1/z-m_N'$.
\end{definition}

\begin{lemma}[Centered coefficient]\label{lem:centering_centered_coefficient}
One has $\|e_N\|^2<d_N$ and $(b_N')^2/d_N=K(\rho_N,z)+(\rho_N-m_N')^2/(z\rho_N d_N)$.
\end{lemma}
\begin{proof}
Since $\|\sigma\|^2=1/z$, the vector $e_N$ is orthogonal to $\sigma$ and has squared norm $Q_N-z(m_N')^2$. Lemmas~\ref{lem:three_block_norms_initial_levels} and~\ref{lem:three_block_norms_terminal_levels} give the strict bound and in particular $d_N>0$. Multiplying the coefficient identity by $z^2\rho_N d_N$ reduces it to
\[
 \rho_N(1-zm_N')^2=(1-z\rho_N)(\rho_N-z(m_N')^2)+z(\rho_N-m_N')^2,
\]
which follows by expansion.
\end{proof}

\begin{definition}[Mixed error]\label{def:centering_mixed_error}
In the interval space of \DHLdef{def:five_tests_interval_space} let $W$ take values in $L^2(\mu)$ and let $r$ be real. Put $D_N:=[W,v_N e_N]-r\Delta_N b_N'$ and $\mathcal I_+:=\{N:\Delta_N>0\}$.
\end{definition}

\begin{lemma}[Mixed error]\label{lem:centering_mixed_error}
For every $W,r$ one has $[W,W]\ge\sum_{N\in\mathcal I_+}(r\Delta_N b_N'+D_N)^2/(\Delta_N d_N)$.
\end{lemma}
\begin{proof}
The projection differences $v_N$ are mutually orthogonal by \DHLdef{def:five_tests_nested_projections}. Thus $Z_N:=v_N e_N$ are mutually orthogonal even if the supports of the three-block weights overlap. For $N\in\mathcal I_+$ define $a_N:=[W,Z_N]/(\Delta_N d_N)$. Then
\[
\begin{aligned}
 \relax[W,W]&\ge\sum_{N\in\mathcal I_+}(2a_N[W,Z_N]-a_N^2[Z_N,Z_N])\\
 &\ge\sum_{N\in\mathcal I_+}(2a_N[W,Z_N]-a_N^2\Delta_N d_N)\\
 &=\sum_{N\in\mathcal I_+}\frac{(r\Delta_N b_N'+D_N)^2}{\Delta_N d_N},
\end{aligned}
\]
where the first step follows by expanding the squared norm of $W-\sum_{N\in\mathcal I_+}a_NZ_N$ with orthogonal $Z_N$, the second follows from \DLT{centering_centered_coefficient}, and the third follows by substitution. This argument also covers a zero vector $e_N$.
\end{proof}

\begin{lemma}[Exact correction to the row term]\label{lem:centering_exact_correction_to_row_term}
For $S_{\mathrm{mix}}:=\sum_{N\in\mathcal I_+} b_N'D_N/d_N$ one has $[W,W]\ge r^2 g_3+2rS_{\mathrm{mix}}$.
\end{lemma}
\begin{proof}
Expand the squares of \DLT{centering_mixed_error}. The linear contribution is $2rS_{\mathrm{mix}}$. By \DLT{centering_centered_coefficient} the quadratic contribution is $r^2 g_3$ plus the nonnegative sum $r^2\sum_{N\in\mathcal I_+}\Delta_N(\rho_N-m_N')^2/(z\rho_N d_N)$. The remaining sum $\sum_{N\in\mathcal I_+}D_N^2/(\Delta_N d_N)$ is nonnegative as well.
\end{proof}

\begin{lemma}[Failure of the central identity]\label{lem:centering_failure_of_central_identity}
Each weight $\psi_N$ violates the identity of \DHLdef{def:paired_factor_restriction_central_identity} on a set of positive measure.
\end{lemma}
\begin{proof}
Take $.230<s<.245$, $.350<t<.370$ and $v:=1-s-t$. Then $.385<v<.420$, so $s<t<v$. All three singletons lie in $(.20,.423)$. The triple and the two-prime points with smaller coordinate $s$, $t$ or $v$ are retained at every level. Write $g_N(x):=\psi_N(x,1-x)$. On this rectangle
\[
 \psi_N(s,t,v)-g_N(s)-g_N(t)-g_N(v)+2=H_3(s,t),
\]
where the two-block terms cancel because $g_N(x)=1-f_3(x)$ and the triple has exactly one three-block partition. The interval indices are $(3,8)$ for $N=19,36$ and $(5,11)$ for $N=54,64,75$. By Lemmas~\ref{lem:three_block_norms_initial_levels} and~\ref{lem:three_block_norms_terminal_levels} the respective values of $1000H_3(s,t)$ are $1226,1107,957,814,748$. All are positive and the rectangle has positive measure under \DHLdef{def:paired_tests_ordered_measure}.
\end{proof}

\begin{definition}[Initial and later projections]\label{def:centering_initial_and_later_projections}
Use \DHLdef{def:comparison_upper_bound_projection_sums} and choose any nonempty initial segment of the chain. Write $E_*$ for its last set, $X_*:=[{\bf1}_{E_*}]$ and $d_*:=1-z$. Take $0\le z^2 k_n\le d_*$ throughout. Define $\kappa$ as the maximum of $z^2 k_n$ on the later indices, or zero if none remain.
\end{definition}

\begin{lemma}[Bound at an intermediate projection]\label{lem:centering_bound_at_intermediate_projection}
For $s$ of \DHLdef{def:centering_initial_and_later_projections}, $0\le s<U$ and $R(s)\le X_* /(X_*+d_*-\kappa)$.
\end{lemma}
\begin{proof}
Let $X_f$ be the weight of the final set. The projection identity of \DLT{five_tests_size_of_correction} uses only nesting and $A\subseteq E_n$, hence applies at every index. In particular $s\le (Y-H^2/X_f)/d_*<U$. Separating the two segments gives
\[
\begin{aligned}
 d_*^2s
 &\le d_*(Y-H^2/X_*)+\kappa(H^2/X_*-H^2/X_f)\\
 &\le d_*H-(d_*-\kappa)H^2/X_*,
\end{aligned}
\]
where the first step bounds the coefficients on each segment in the two projection sums and the second uses $Y\le H$ after dropping $-\kappa H^2/X_f$. Substitute in $R(s)=H^2/(H^2+d_*H-d_*^2s)$ from \DLT{five_tests_increase_in_recovered_part}. The coefficient bound covers every $K(\nu,z)$ with $1\le\nu\le1/z$ since $z^2K(\nu,z)=1/\nu-z$. For $k_n=M/(1-zM)$ the corresponding condition is $0\le zM\le1-z$.
\end{proof}

\begin{lemma}[Price bound for a row]\label{lem:centering_price_bound_for_row}
For $m,C\ge0$, $mR(s)-CX_*\le(\sqrt m-\sqrt{C(d_*-\kappa)})_+^2$.
\end{lemma}
\begin{proof}
Write $a_*:=d_*-\kappa$. \DLT{centering_bound_at_intermediate_projection} bounds the expression by $mX_* /(X_*+a_*)-CX_*$. For $a_*C=0$ the result follows from $R(s)\le1$. If $m\le Ca_*$ the upper bound is nonpositive. Otherwise subtract it from the claimed bound to obtain the square
\[
 \frac{(\sqrt C(X_*+a_*)-\sqrt{ma_*})^2}{X_*+a_*}.
\]
\end{proof}

\begin{definition}[Shift of the residual]\label{def:centering_shift_of_residual}
In \DHLdef{def:centering_mixed_error} put $w:=\sum_N v_N$, $T:=[w^2]$ and $W^\circ(J):=W(J)-z\langle W(J),\sigma\rangle\sigma$. Define $Z:=W^\circ+rw\sigma$.
\end{definition}

\begin{lemma}[Centering cancellation]\label{lem:centering_cancellation}
One has $[Z,Z]\le[W,W]+r^2T/z$ and $[Z,v_N\psi_N]=D_N+r\Delta_N/z$ for every $N$.
\end{lemma}
\begin{proof}
At each interval $W^\circ$ is orthogonal to $\sigma$ since $\|\sigma\|^2=1/z$. Thus
\[
 [Z,Z]=[W^\circ,W^\circ]+r^2T/z\le[W,W]+r^2T/z,
\]
where the equality follows by orthogonality and the inequality follows by discarding the squared norm of the component of $W$ along $\sigma$. Also
\[
\begin{aligned}
 \relax[Z,v_N\psi_N]&=[W^\circ,v_N\psi_N]+r[w v_N]m_N'\\
 &=[W,v_N e_N]+r\Delta_N m_N'\\
 &=D_N+r\Delta_N/z,
\end{aligned}
\]
where the first step expands $Z$, the second moves the orthogonal projection to $\psi_N$ and uses $[w v_N]=\Delta_N$ by orthogonality, and the third substitutes Definitions~\ref{def:centering_centered_three_block_vectors} and~\ref{def:centering_mixed_error}.
\end{proof}

\begin{definition}[Sums over the rows]\label{def:centering_sums_over_rows}
Take finitely many rows of \DHLdef{def:centering_shift_of_residual} indexed by $i$, with $p_i\ge0$ and $.335\le z_i\le.4149$. Put $\mathcal W:=\sum_i p_i[W_i,W_i]_i$, $\mathcal T:=\sum_i p_i r_i^2 T_i/z_i$, $\mathcal G:=\sum_i p_i r_i^2 g^{(i)}$ and $\mathcal G_3:=\sum_i p_i r_i^2 g_3^{(i)}$. Use the measure of row $i$ in $[\cdot,\cdot]_i$.
\end{definition}

\begin{definition}[Signed contribution at a level]\label{def:centering_signed_contribution_at_level}
Put $A_N:=\sum_i p_i r_i^2\Delta_{i,N}/(z_i^2\rho_N)$ and $E_N':=\sum_i p_i r_i D_{i,N}/(z_i\rho_N)$. For $0\le\theta\le1$ put $c_N:=\sqrt{\theta+(1-\theta)\rho_N/\nu_N}$.
\end{definition}

\begin{definition}[One signed sum]\label{def:centering_one_signed_sum}
Set $\mathcal S_\theta:=\sum_N c_N E_N'$, $\mathcal A_\theta:=\sum_N c_N A_N$, $\mathcal D_\theta:=\sum_N c_N^2 A_N$ and $F_\theta:=\mathcal S_\theta+\mathcal A_\theta-\mathcal D_\theta$. Interpret $0/0$ in the next bound as zero.
\end{definition}

\begin{lemma}[Joint bound for all rows]\label{lem:centering_joint_bound_for_all_rows}
For every $\theta\in[0,1]$, $\mathcal W\ge(1-\theta)\mathcal G+\theta\mathcal G_3+2F_\theta+F_\theta^2/\mathcal D_\theta$.
\end{lemma}
\begin{proof}
In row $i$ put $V_i:=\sum_N c_N r_i v_{i,N}\psi_N/(z_i\rho_N)$. Then
\[
\begin{aligned}
 \sum_i p_i[V_i,V_i]_i
 &=\sum_{i,N}\frac{p_i c_N^2 r_i^2\Delta_{i,N}Q_N}{z_i^2\rho_N^2}\\
 &\le\mathcal D_\theta,
\end{aligned}
\]
where the equality follows from orthogonality of the interval differences within each row and the inequality follows from Lemmas~\ref{lem:three_block_norms_initial_levels} and~\ref{lem:three_block_norms_terminal_levels}. No orthogonality of the rough tests is needed. Moreover
\[
 \sum_i p_i[Z_i,V_i]_i=\mathcal S_\theta+\mathcal A_\theta=\mathcal D_\theta+F_\theta,
\]
where the first step follows from \DLT{centering_cancellation} and the second from \DHLdef{def:centering_one_signed_sum}. For every real $a$,
\[
\begin{aligned}
 \mathcal W+\mathcal T&\ge \sum_i p_i[Z_i,Z_i]_i\\
 &\ge 2a(\mathcal D_\theta+F_\theta)-a^2\mathcal D_\theta,
\end{aligned}
\]
where the first step follows from \DLT{centering_cancellation} and the second follows by expanding the nonnegative sum of the squared norms of $Z_i-aV_i$ with weights $p_i$ and applying the bound for $V_i$. Take $a:=1+F_\theta/\mathcal D_\theta$ for positive $\mathcal D_\theta$. At zero the bound for all $a$ forces $F_\theta=0$. Finally
\[
 \mathcal D_\theta-\mathcal T=(1-\theta)\mathcal G+\theta\mathcal G_3,
\]
where the identity follows from $c_N^2/\rho_N=(1-\theta)/\nu_N+\theta/\rho_N$ and $T_i=\sum_N\Delta_{i,N}$. This gives the assertion in both cases.
\end{proof}

\begin{lemma}[Allowances for the signed sum]\label{lem:centering_allowances_for_signed_sum}
One has $\mathcal W\ge\mathcal G+2\mathcal S_0+.01430\mathcal A_0$ and $\mathcal W\ge1.013\mathcal G+2\mathcal S_{1/2}+.007136\mathcal A_{1/2}$.
\end{lemma}
\begin{proof}
For $\theta=0,1/2$, respectively, the following integers $n_N$ satisfy $1-c_N\ge n_N/10^6$ in the order of \DHLdef{def:paired_test_levels}.
\[
\begin{array}{c|rrrrr}
 \theta&19&36&54&64&75\\ \hline
 0&38046&31579&23795&15808&7150\\
 1/2&18838&15663&11825&7872&3568
\end{array}
\]
Indeed, put $k:=2\theta$, $u':=10^6\nu_N$ and $v':=10^6\rho_N$. Direct substitution gives
\[
 2u'(10^6-n_N)^2-10^{12}(ku'+(2-k)v')\ge 123771459950,
\]
where the minimum occurs at $N=54$ and $k=0$. Both sides of $c_N\le1-n_N/10^6$ are nonnegative, so squaring proves the bounds. Thus
\[
 F_\theta=\mathcal S_\theta+\sum_N c_N(1-c_N)A_N
 \ge\mathcal S_\theta+10^{-6}(\min_N n_N)\mathcal A_\theta,
\]
where the first step is \DHLdef{def:centering_one_signed_sum} and the second uses $c_N A_N\ge0$. Summing Lemma~\ref{lem:three_block_tests_gain_at_each_level} with nonnegative weights gives $\mathcal G_3\ge1.026\mathcal G$. Apply both bounds in \DLT{centering_joint_bound_for_all_rows} and omit the nonnegative square.
\end{proof}

\begin{definition}[Six further shifts]\label{def:six_further_shifts}
In case $2$ take $n$ successively from $175,192,209,227,244,260$. For its position $r$ starting at zero set $b:=.110-.005r$, $u:=(1-b)/2$ and $t:=(17,17,16,16,16,15)_r$.
\end{definition}

\begin{definition}[Retained factorizations]\label{def:extended_shifts_retained_factorizations}
Use the ordered density of \DHLdef{def:factorization_weights_ordered_density}. Retain $\alpha$ if $\alpha_1>b$ and every unordered bipartition $\pi$ has smaller sum $s_\pi<u$. Set $\iota(x):=\lfloor100x\rfloor$ and $j_0:=\iota(b)$.
\end{definition}

\begin{definition}[Counts]\label{def:extended_shifts_counts}
For $j_0\le j<100u$ let $v_j$ be minus the number of $\pi$ with $\iota(s_\pi)=j$. For $j_0\le j<t$ and $j\le k<200b$ let $v_{jk}$ count pairs $r<s$ with $(\iota(\alpha_r),\iota(\alpha_s))=(j,k)$. Collect these entries in $v$.
\end{definition}

\begin{lemma}[Support of the pair correction]\label{lem:extended_shifts_support_of_pair_correction}
Each counted pair gives a distinct three-block partition with two singleton blocks. In all six rows $n_k\ge n$ for $2000u\le k<1000$.
\end{lemma}
\begin{proof}
Both coordinates are below $2b$. Their sum is below $4b\le u$, so all remaining coordinates form a block of size greater than $1-u$. This block is distinguished by size, even when it is a singleton. Conversely any block of size below $2b$ is a singleton on the retained set. Thus using the two smaller blocks in these bins counts exactly the indicated pairs. For the band assertion the first argument of the maximum in \DHLdef{def:extended_factor_weight_bands} is nondecreasing and at $k=2000u$ takes the values $175,192,209,227,244,260$, respectively.
\end{proof}

\begin{definition}[Cell mass bound]\label{def:extended_shifts_cell_mass_bound}
Use the cells of \DLT{factorization_weights_squared_norms} for $2\le p<1/b$, $1\le l<p$, $a_1\ge Nb$ and $\sum_i a_i=N-l$. Put $\bar\alpha_i:=(a_i+l/p)/N$ and $w_a:=NV_{pl}/(d_a\prod_i(a_i+{\bf1}_{i>p-l}))$.
\end{definition}

\begin{definition}[Coefficient selection]\label{def:extended_shifts_coefficient_selection}
At $N:=200$ sum over cells with retained $\bar\alpha$. Put $v_a:=v(\bar\alpha)$, $m_a:=\lfloor10^{16}w_a\rfloor$, $A:=\sum_a m_av_av_a^{\mathsf T}$ and $d:=\sum_a m_av_a$. Set $x:=-(A+10^{10}I)^{-1}d$.
\end{definition}

\begin{definition}[Six multipliers]\label{def:extended_shifts_six_multipliers}
Round each entry of $x$ to $c_j:=10^{-5}\lfloor10^5x_j+1/2\rfloor$, likewise for pairs. Set $\psi_n:=1+c^{\mathsf T}v$ on the retained set, zero on other composites and one at the prime atom.
\end{definition}

\begin{lemma}[Coefficients]\label{lem:extended_shifts_coefficients}
The unique minimizer of $10^{10}\|y\|^2+\sum_a m_a(1+v_a^{\mathsf T}y)^2$ is $x$, and $10^5\|c\|_\infty\le146507$.
\end{lemma}
\begin{proof}
The quadratic matrix $A+10^{10}I$ is positive definite since $m_a\ge0$. Subtracting the value at $x$ gives $(y-x)^{\mathsf T}(A+10^{10}I)(y-x)$ by the equation for $x$.

For the integer calculation take single indices first and pairs second, in lexicographic order within each group. For each $p,l$ start at $a_1=200b$ and enumerate nondecreasing tuples of sum $200-l$ by bounding each next entry by the remaining average. Test bipartitions by all nonempty subsets omitting the last coordinate. Evaluate the bins of $\bar\alpha$ with denominator $200p$. Discard any tuple failing the retention test before adding its outer product. Starting with the augmented matrix $(A+10^{10}I\mid-d)$, eliminate in increasing column order. For a pivot $D$ in position $(r,r)$ replace each trailing entry $a_{ij}$ by $(Da_{ij}-a_{ir}a_{rj})/D_{\rm prev}$, starting with $D_{\rm prev}:=1$ and then using the previous pivot. Each step is a nonzero scaling of ordinary elimination. Back substitution and the indicated rounding give
\[
\begin{array}{r|r|r|r|r}
n&\dim x&\sum_a m_a&10^5\max_j|c_j|&10^5\sum_j jc_j\\ \hline
175&85&29183420799064602&146507&349766224\\
192&91&31066251735184285&130835&382833295\\
209&80&33401188824522876&108813&258336848\\
227&86&35729714476259180&97225&282970025\\
244&79&38602289073348317&96922&223100726\\
260&80&41542012827132414&96219&226321701
\end{array}
\]
where $j$ in the last two columns denotes position starting at one, including the pair entries.
\end{proof}

\begin{definition}[Squared norm ceilings]\label{def:extended_shifts_squared_norm_ceilings}
In the order of \DHLdef{def:six_further_shifts} set
\[
 10^6(\nu_n)_n:=(1642863,1716923,1824632,1918913,2019963,2145786).
\]
\end{definition}

\begin{lemma}[Six norm bounds]\label{lem:extended_shifts_six_norm_bounds}
For each shift, $1+\sum_{p\ge2}\|\psi_n\|_{L^2(\mu_p)}^2\le\nu_n$.
\end{lemma}
\begin{proof}
If $pb\ge1$, the retention test fails. Otherwise $p\le11$. For successive $p$ starting at two, use
\[
 N:=4000,4000,1600,800,400,400,200,200,200,200.
\]
In particular $Nb$ is integral and every coordinate bin is constant on the interior of a cell. Use the coefficients of \DHLdef{def:extended_shifts_six_multipliers} unchanged. The point $\bar\alpha$ used to select them plays no role in the upper bound.

For a nonempty subset omitting the last index, let $r$ be its cardinality and $s$ the sum of its integer entries. Put
\[
 x:=s+\max(0,l+r-p),\quad y:=s+\min(l,r),\quad
 m:=\min(x,N-y),\quad M:=\min(y,N-x).
\]
The smaller block size multiplied by $N$ lies strictly between $m$ and $M$ off the cell boundaries, by the bounds on the sum of the $r$ fractional coordinates and its complement. Discard the cell when $m\ge Nu$ for any subset. For every other cell, start both endpoints at
\[
 1+\sum_{r<s}c_{\iota(a_r/N),\iota(a_s/N)},
\]
where omitted pair coefficients are zero. For each subset subtract from the lower endpoint the largest $c_j$ and from the upper endpoint the smallest $c_j$ for
\[
 \lfloor100m/N\rfloor\le j<\lceil100\min(M/N,u)\rceil.
\]
These are outward bounds on the retained part. Write $A_a$ for the larger absolute endpoint. The same absolute bound holds on the deleted part since the multiplier vanishes there. The density bound of \DLT{factorization_weights_squared_norms} gives the upper contribution $w_a A_a^2$. The bounds are invariant under permutations within equal integer entries, so the divisor $d_a$ applies before ordering the fractional coordinates.

For each $p,l$ enumerate the tuples as in Lemma~\ref{lem:extended_shifts_coefficients} with $N$ in place of $200$. Sum $\lceil10^{17}w_a A_a^2\rceil$ once per surviving cell, using all subsets just specified even if two have the same integer sum. Denote the totals for $2\le p\le4$, $5\le p\le7$ and $8\le p\le11$ by $C_1,C_2,C_3$, respectively. This gives
\[
\begin{array}{r|rrr}
n&C_1&C_2&C_3\\ \hline
175&63867886049966028&418405600963253&4594403\\
192&71161360168765013&530933966899932&1967246144\\
209&81678365962546208&784784710856881&1585647553\\
227&90889601919942796&1001671098087857&5910054006\\
244&100615533204847693&1380723754825712&2861776339\\
260&112599508696351189&1978962611712035&45353251919
\end{array}
\]
The prime atom contributes one. In each row $10^6+\lceil(C_1+C_2+C_3)/10^{11}\rceil=10^6\nu_n$.
\end{proof}

\begin{definition}[Longer list]\label{def:extended_shifts_longer_list}
Keep the thirty pairs of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, follow them by the six pairs of \DHLdef{def:extended_shifts_squared_norm_ceilings}, then append the integers from $261$ through $319$. Keep the bands of \DHLdef{def:extended_factor_weight_bands}.
\end{definition}

\begin{lemma}[Separation at the final shifts]\label{lem:final_shift_separation}
On every cell or two-factor band assigned a shift of at least $261$, all $36$ listed multipliers vanish almost everywhere.
\end{lemma}
\begin{proof}
The first branch in \DHLdef{def:extended_factor_weight_bands} is at most $260$. The second is at least $261$ precisely when
\[
 k/2000\ge (12(.529852+263h)-5+.0008)/3=.49101971875.
\]
Hence $k\ge983$. For a cell, take an eligible block achieving the maximum in \DHLdef{def:disjoint_shifts_assignment}. The left endpoint index $\lfloor2000c_A\rfloor$ must also be at least $983$. Its smaller block size is therefore at least $983/2000$. The same lower bound holds on each two-factor band in question. The largest retention threshold in the list is $915/2000$, proving the assertion even for factorizations with more than seven primes.
\end{proof}

\begin{definition}[Marked divisors]\label{def:extended_shifts_marked_divisors}
For a squarefree $m>1$ use $\ell(d):=\log d/\log m$. On the retained set of \DHLdef{def:extended_shifts_retained_factorizations}, take $e\mid m$ with $\ell(e)\le.344$ as in \DHLdef{def:block_factorization_exterior_divisor_sum}. Write $v:=\omega(e)$ and $a_1\le\cdots\le a_v$ for its prime sizes.
\end{definition}

\begin{lemma}[Four marked primes]\label{lem:extended_shifts_four_marked_primes}
One has $v\le4$. If $v=4$, then $n=260$ and $\{\ell(d):d\mid m/e\}\cap[u-\ell(e),1-u]$ lies in four intervals of total length $\le.004$.
\end{lemma}
\begin{proof}
Each marked prime has size above $b$. We have $5b\ge.425$ throughout and $4b\ge.36$ in the first five rows. This proves the claims about $v$. In the last row $b=.085=1-2u$ and $a_j<.344-3b=.089$. Put $s_0:=0$ and $s_j:=\sum_{r\le j}a_r$. For $d\mid m/e$ write $q:=\ell(d)$. Each $q+s_j$ is a divisor size and hence avoids $[u,1-u]$. For $u-\ell(e)\le q\le1-u$ the chain starts below $u$ and ends above $1-u$. At its crossing one has
\[
 1-u-s_{j+1}<q<u-s_j,\qquad 0\le j<4.
\]
The lengths sum to $\sum_{j=1}^4(a_j-b)=\ell(e)-4b\le.004$. In fact for fixed $j$ all sums of $j$ marked sizes added to $q$ are on the same side of the forbidden interval. One can pass between the subsets by single exchanges of size less than $.004$, whereas the forbidden interval has length $.085$. Thus the upper endpoint can be reduced to $u$ minus the sum of the $j$ largest marked sizes.
\end{proof}

\begin{lemma}[Intermediate shifts]\label{lem:intermediate_shifts}
With the case $2$ prices, lengths and charge, the longer list gives a finite score at least $.99615475685559994$.
\end{lemma}
\begin{proof}
Let $V_{in}$ be as in \DHLdef{def:numerical_bounds_successive_increments}. For consecutive listed shifts $m<n$ after $155$ (allowing $m=155$), the new contribution before rounding is
\[
 (1/(\nu_nz_i^2)-1/z_i)(V_{in}-V_{im}).
\]
This uses the full increment from $m$ to $n$. No term of the old list with $m<j\le n$ is added. By \DLT{numerical_bounds_nested_projections}, the increment is nonnegative. At $261$ the predecessor is $260$ as before.

Form $X^-,X^+,Y^-$ and the lower differences exactly as in \DLT{numerical_bounds_recovered_contributions}. For the first $36$ shifts use the listed coefficients of \DHLdef{def:numerical_bounds_recovery} with the ceilings from Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds}. For the other $59$ use $M_n^-$ from \DHLdef{def:numerical_bounds_lower_masses}. For each $p=3,\ldots,7$ the counts with shift at least $261$ are $7871,1120284,7686875,4280395,12036788$. These counts use the maximum over eligible blocks once per cell. For each $z_i$, sum from shift $319$ down to $261$, including the two-factor summands. This gives $z_iM_{261}^-(z_i)<.034$.

For $5646\le i\le7168$ round the product at each shift down to $27$ places and sum to obtain $0\le g_i<.779U_i$. Round $E_i$ down at $21$ places. In the six consecutive degree ranges of \DLT{numerical_bounds_recovered_contributions}, the integer sums in these units are
\[
\begin{array}{rrr}
811731306366086&15477601377788030&84718524706726321\\
1601724289719316795&3209985831326086510&701373872920715883.
\end{array}
\]
The sum is $5614091851356999625$. With the original charge the lower bound in units of $10^{-17}$ is
\[
 99054066500424295+\lfloor5614091851356999625/10^4\rfloor
 =99615475685559994,
\]
where the first summand is the bound before projection in Lemma~\ref{lem:extended_factor_weights_finite_loss_bound}.
\end{proof}

\begin{definition}[Scaled denominator]\label{def:extended_shifts_scaled_denominator}
For $\eta:=.2295$, $y>0$, put $s:=(y/\eta-1)_+$ and $b_{r,\eta}(y):=y-\eta\sum_{k=2}^r(-s)^k/(k(k-1))$. Put $b_{*,\eta}(y):=y-\eta((1+s)\log(1+s)-s)$.
\end{definition}

\begin{lemma}[Exterior denominator]\label{lem:extended_shifts_exterior_denominator}
For every exterior level $y:=z_{ij}$ one has $0<b_{2,\eta}(y)\le b_{12,\eta}(y)\le b_{*,\eta}(y)$.
\end{lemma}
\begin{proof}
The endpoint calculation of Lemma~\ref{lem:exterior_charge_harmonic_denominator} gives $.2139\le y\le.344$, hence $0\le s<1/2$. Below $\eta$ all denominators equal $y$. Above $\eta$ the first is $\eta(1+s-s^2/2)>0$. The increase from degree two to degree twelve is
\[
 \eta\sum_{j=1}^5 \frac{s^{2j+1}}{2j+1}
 (1/(2j)-s/(2j+2))\ge0.
\]
The difference $b_{*,\eta}-b_{12,\eta}$ and its first derivative in $s$ vanish at zero. Its second derivative is $\eta s^{11}/(1+s)$ by summing the finite geometric progression. Two integrations prove the upper bound.
\end{proof}

\begin{definition}[Length factors]\label{def:extended_shifts_length_factors}
Take $\ell_J$ at the first endpoint $\ge b_{J0}$ in case $2$.
\[
\begin{array}{rrrrr}
(6570,1009)&(6667,1008)&(6749,992)&(6819,982)&(6879,970)\\
(6939,970)&(6999,945)&(7039,891)&(7069,1053)&(7089,998)\\
(7109,1027)&(7129,1024)&(7149,1038)&(7167,1042)&(7168,1085).
\end{array}
\]
\end{definition}

\begin{definition}[Price factors]\label{def:extended_shifts_price_factors}
Take $k_J$ at the first endpoint $\ge b_{J0}$ as above.
\[
\begin{array}{rrrrr}
(6469,480)&(6549,342)&(6609,265)&(6659,203)&(6699,159)\\
(6719,133)&(6789,124)&(6839,130)&(6900,138)&(6959,147)\\
(7019,157)&(7069,168)&(7119,180)&(7168,192).
\end{array}
\]
\end{definition}

\begin{definition}[Revised selections]\label{def:extended_shift_selections}
Keep the case $2$ cutoffs. Use $q'_J:=10^{-14}\lfloor10^{14}q_J\ell_J/1000\rfloor$ and $s'_{J0}:=\min(k_Js_{J0},400000s_{J1})$. Set $s'_{Jd}:=100s_{Jd}$ for $d=1,2,3$. Suppress primes after substitution.
\end{definition}

\begin{definition}[Finite score through shift $260$]\label{def:extended_shift_finite_score}
Use Definitions~\ref{def:extended_shifts_longer_list} and~\ref{def:extended_shift_selections}. In \DHLdef{def:finite_score_exterior_charge} set $c_{ij0}:=1/b_{12,\eta}(z_{ij})$. Write $P_{260}:=m_*+R-C+\sum_i E_i$ with the rounding of \DLT{intermediate_shifts}, and $L_{260}:=G-P_{260}$.
\end{definition}

\begin{lemma}[Revised short and exterior sums]\label{lem:extended_shifts_short_and_exterior_sums}
For \DHLdef{def:extended_shift_finite_score}, $10^{17}(m_*+R-C)\ge99051433596141011$.
\end{lemma}
\begin{proof}
In each pair the endpoint precedes its factor. The $778$ revised lengths have minimum $5324$ and sum $381700757648555906189$ in units of $10^{-14}$. The price rule gives $s_{J0}\le4000s_{J1}$ and preserves $s_{J1}\le2s_{J2}$ and $s_{J2}\le100s_{J3}$. For each $r<8$ add the length at $b_{Jr}$ and sum downwards to form $H_{ir}$. Rounding each summand of \DHLdef{def:finite_score_short_contribution} down at $54$ places gives the following floors by $r$, in units of $10^{-17}$,
\[
\begin{array}{rrrr}
27274221386078592&293367169308420&61343411227537&8122402324715\\
246814144655&1952920108&11505727571538&4686732927303.
\end{array}
\]
Form $S_J$ afresh. For each $j,d$ form prefix sums of $c_{ijd}d_{ij}$ rounded up at $54$ places per term. Subtract at the endpoints in \DHLdef{def:finite_score_exterior_intervals}, multiply by $q_JS_J/s_{Jd}$ and round each product up at $54$ places as in \DLT{finite_score_contribution_before_projection}. The ceilings for $d=0,1,2,3$ in units of $10^{-17}$ are
\[
 537769788332922,\quad3561575683382,\quad5228924070504,\quad405402925362.
\]
With $b_{2,\eta}$ the first ceiling is $538391883671363$. The other three are unchanged. Summing before the final rounding by column gives
\[
 10^{17}R\ge27653495596502871,\qquad 10^{17}C\le546965691012169.
\]
Adding the floor $71944903690650309$ for $10^{17}m_*$ to the first integer and subtracting the second proves the claim.
\end{proof}

\begin{lemma}[Finite comparison through shift $260$]\label{lem:extended_shift_finite_comparison}
One has $P_{260}\ge.99618830516356555$ and $L_{260}\le.03035282643797073$.
\end{lemma}
\begin{proof}
Recompute $F_J$, $H_i$ and $U_i$ with \DHLdef{def:extended_shift_selections}. For $X_i^-,X_i^+$ round each new $q_JF_J$ down and up, respectively, at $26$ places. For $Y_i^-$ round each $q_J/F_J$ down at $26$ places. Use the two lower differences in \DLT{numerical_bounds_recovered_contributions} with the predecessors in \DHLdef{def:extended_shifts_longer_list}. The appended masses are unchanged, since the shifts and $z_i$ are unchanged from \DLT{intermediate_shifts}. All $1523$ rows have $H_i>0$ and $0\le g_i<.779U_i$ after rounding each product down at $27$ places. Summing $\lfloor10^{21}E_i\rfloor$ over consecutive ranges starting at $5646$ gives
\[
\begin{array}{r|r@{\qquad}r|r}
\text{last degree}&\text{sum}&\text{last degree}&\text{sum}\\ \hline
6299&805072125130251&6899&1648032729693118745\\
6499&15576937950901201&7099&3213393118749407009\\
6699&86542365962612184&7168&709618977674279259
\end{array}
\]
Thus
\[
\begin{aligned}
 10^{17}P_{260}&\ge99051433596141011+\lfloor5673969202155448649/10^4\rfloor\\
 &=99618830516356555,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:extended_shifts_short_and_exterior_sums} and the sum of the six integer contributions, and the second evaluates the floor. Subtraction from $10^{17}G\le102654113160153628$ in \DLT{finite_score_mass_check} gives the loss bound.
\end{proof}

\begin{definition}[At most two large prime factors]\label{def:cutoff_for_two_large_prime_factors}
Set $\theta:=.0849$ and $h_y:=(y-3\theta)_+$. In $D_\eta(y)$ of \DHLdef{def:extended_exterior_charge_restricted_divisor_set} retain the $d$ with at most two prime factors above $x^\theta$. Denote this set by $D^\circ(y)$ and put $A(y):=h_y^4(5\theta+2h_y)/(720\theta^3(\theta+h_y))$.
\end{definition}

\begin{lemma}[Cost of the restriction]\label{lem:large_prime_cutoff_cost_of_restriction}
For $0\le y\le.344$ we have $H_{D_\eta(y)}-H_{D^\circ(y)}\le B_x^*(A(y)+o(1))$ uniformly.
\end{lemma}
\begin{proof}
Write $u_p:=\log p/\log x$. For each excluded divisor mark three distinct prime factors above $x^\theta$. Each unordered triple has six orderings. For $v:=u_p+u_q+u_r$ the remaining cofactor belongs to $D(y-v)$. Multiplicativity of $\varphi$ on coprime factors gives the upper bound
\[
 \frac16\sum_{p,q,r>x^\theta,\ v\le y}
 \frac{H_{D(y-v)}}{B_x^*(p-1)(q-1)(r-1)}
\]
for the normalized difference, since dropping distinctness, coprimality and the upper prime cutoff only adds nonnegative terms.

On $[\theta,.344]$ the sum of $1/(p-1)$ over $\theta<u_p\le a$ is $\log(a/\theta)+O(1/\log x)$ uniformly in $a$. Indeed, subtract the endpoint estimates in the proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} at $x^\theta,x^a$, then sum by parts with $1/u$. The total mass is bounded. Thus Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} replaces the normalized numerator by $y-v$ with total error $o(1)$. Apply the reciprocal estimate successively to the three variables with the function $(y-v)_+$. Its variation in each variable is bounded uniformly. Up to $o(1)$ the resulting bound is one sixth of the integral of
\[
 \frac{h_y-S}{(\theta+s_1)(\theta+s_2)(\theta+s_3)},\qquad S:=s_1+s_2+s_3,
\]
over $s_i\ge0$, $S\le h_y$, after subtracting $\theta$ from each prime size.

On this simplex,
\[
 \frac{1}{\prod_i(\theta+s_i)}\le \frac{1}{\theta^2(\theta+S)}
 \le \frac{1}{\theta^3}(1-S/(\theta+h_y)),
\]
where the first step drops the higher products in the denominator and the second uses $S\le h_y$ in $\theta/(\theta+S)=1-S/(\theta+S)$. The volume below $S=w$ is $w^3/6$. Integrating with density $w^2/2$ gives $h_y^4/24$ for $h_y-S$ and $h_y^5/40$ for $S(h_y-S)$. The bound is therefore
\[
 \frac{1}{6\theta^3}(h_y^4/24-h_y^5/(40(\theta+h_y)))=A(y).
\]
\end{proof}

\begin{definition}[Two exterior prices]\label{def:large_prime_cutoff_two_exterior_prices}
For $\delta\in\{0,1\}$ define $b^{(\delta)}(y):=b_{12,\eta}(y)-\delta A(y)$. Write $D^{(0)}(y):=D_\eta(y)$ and $D^{(1)}(y):=D^\circ(y)$.
\end{definition}

\begin{lemma}[Exterior diagonal]\label{lem:large_prime_cutoff_exterior_diagonal}
At each exterior level $y$ and for $D:=D^{(\delta)}(y)$ we have $b^{(\delta)}(y)\ge b_{2,\eta}(y)>0$ and $B_x^*Q(D,D)\le1/b^{(\delta)}(y)+o(1)$.
\end{lemma}
\begin{proof}
Write $s:=(y/\eta-1)_+$. The first pair of terms in the proof of Lemma~\ref{lem:extended_shifts_exterior_denominator} gives $b_{12,\eta}(y)-b_{2,\eta}(y)\ge\eta s^3(1/6-s/12)\ge\eta s^3/8$ since $s<1/2$. As $3\theta>\eta$,
\[
 A(y)\le h_y^4/(144\theta^3)\le .0893(\eta s)^3/(144\theta^3)\le\eta s^3/8,
\]
where the first step drops the subtracted term of Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction}, the second uses $h_y\le\min(.0893,\eta s)$, and the third uses $.0893\eta^2<18\theta^3$. Positivity follows from Lemma~\ref{lem:extended_shifts_exterior_denominator}. The sets are nonempty and divisor-closed. Lemmas~\ref{lem:extended_charge_diagonal_at_cutoff} and~\ref{lem:restricted_diagonal_common_divisor_sum} give $H_{D_\eta(y)}/B_x^*=b_{*,\eta}(y)+o(1)$. Subtract the loss of Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction} for $\delta=1$ and use $b_{*,\eta}\ge b_{12,\eta}$. Invert the lower bound on $H_D/B_x^*$ by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}.
\end{proof}

\begin{definition}[Six intermediate tests]\label{def:large_prime_cutoff_six_intermediate_tests}
Before each row of \DHLdef{def:six_further_shifts} insert a row with $b$ increased by $.0025$, $u:=(1-b)/2$ and $t$ unchanged. Give the inserted rows, in order, indices $164,182,199,216,233,251$.
\end{definition}

\begin{definition}[Intermediate coefficients]\label{def:large_prime_cutoff_intermediate_coefficients}
Use Definitions~\ref{def:extended_shifts_retained_factorizations}--\ref{def:extended_shifts_counts} with $k<\lfloor200b\rfloor$ for the pairs. Use Definitions~\ref{def:extended_shifts_cell_mass_bound}--\ref{def:extended_shifts_six_multipliers} with $N:=400$ to select the new coefficients. Keep the original six multipliers unchanged.
\end{definition}

\begin{lemma}[Support and coefficients]\label{lem:large_prime_cutoff_support_and_coefficients}
Each counted pair determines a distinct partition with two singleton blocks. For the new tests $10^5\|c\|_\infty\le149133$.
\end{lemma}
\begin{proof}
A counted pair has both coordinates below $2b$. Their sum is less than $(t+\lfloor200b\rfloor)/100\le.39<u$. Hence the complementary block has size above $1-u$. It determines the two singletons uniquely, and each block of size below $2b$ must be a singleton by retention.

The quadratic of Lemma~\ref{lem:extended_shifts_coefficients} is strictly convex also at the finer mesh. For each $p,l$ enumerate the nondecreasing tuples with $a_1\ge400b$ and sum $400-l$. Test the subsets omitting the last coordinate at $(pa_i+l)/(400p)$. On retention accumulate $m_a$, $m_av_a$ and $m_av_av_a^{\mathsf T}$ as in \DHLdef{def:extended_shifts_coefficient_selection}. Eliminate in the order and with the pivots of Lemma~\ref{lem:extended_shifts_coefficients}. Back substitution and rounding give the integers below, where $j$ indexes all entries starting at one.
\[
\begin{array}{r|r|r|r|r}
n&\dim x&\sum_a m_a&10^5\|c\|_\infty&10^5\sum_j jc_j\\ \hline
164&85&28083222076175110&149133&353631635\\
182&91&29978424915604402&134630&387716111\\
199&80&32066726696007283&111417&262091993\\
216&86&34377951375228424&97478&286369703\\
233&79&36948638229452199&97112&226099360\\
251&80&39823619676258444&97172&229444094
\end{array}
\]
\end{proof}

\begin{lemma}[Averaged density]\label{lem:large_prime_cutoff_averaged_density}
The ordered mass of a cell in \DHLdef{def:extended_shifts_cell_mass_bound} is at most $w'_a:=(NV_{pl}/d_a)\prod_i (p(a_i+1)-l)/(pa_i(a_i+1))$.
\end{lemma}
\begin{proof}
On the unordered slice write $\xi_i:=N\alpha_i-a_i$ with $\sum_i\xi_i=l$. The chord bound is
\[
 \frac{1}{a_i+\xi_i}\le\frac{1+(1-\xi_i)/a_i}{a_i+1}.
\]
For $r$ distinct indices the mean of the product of $1-\xi_i$ is at most $(1-l/p)^r$. Indeed these variables are exchangeable with sum $p-l$, so the pair averaging argument of \DLT{integrated_cell_bound} applies. Expand the product of the chords. All coefficients in the variables $1-\xi_i$ are nonnegative, so replacing each by $1-l/p$ bounds the mean above. Multiply by $NV_{pl}$ and divide by $d_a$ since the density is symmetric within ties.
\end{proof}

\begin{definition}[Norm ceilings]\label{def:large_prime_cutoff_norm_ceilings}
In increasing order of the twelve indices above $155$, use the following values of $10^6\nu_n^\circ$.
\[
\begin{array}{rrrrrr}
1621126&1641653&1690379&1715791&1795191&1823012\\
1885075&1917704&1984013&2018004&2105020&2145009
\end{array}
\]
\end{definition}

\begin{lemma}[Twelve norm bounds]\label{lem:large_prime_cutoff_twelve_norm_bounds}
For each of these tests $1+\sum_{p\ge2}\|\psi_n\|_{L^2(\mu_p)}^2\le\nu_n^\circ$.
\end{lemma}
\begin{proof}
Use the enumeration and the two endpoints of Lemma~\ref{lem:extended_shifts_six_norm_bounds} with the indicated pair ranges. For the original six rows take the meshes for $p=2,\ldots,11$ to be
\[
 4000,4000,2000,1000,400,400,200,200,200,200.
\]
For the inserted rows take $4000,4000,2400,800$ and then $400$ throughout. Every mesh is a multiple of $100$ with $Nb$ integral. Omit $pb\ge1$. For $p=2,3$ use $w'_a$ from Lemma~\ref{lem:large_prime_cutoff_averaged_density}, and otherwise use $w_a$ from \DHLdef{def:extended_shifts_cell_mass_bound}. Multiply the mass bound by the square of the larger absolute endpoint, with the following refinement.

For $p=4,l=2$, use the eight equal regions of \DLT{factorization_weights_squared_norms}. For each pair containing the first index, the sign of $\xi_1+\xi_j-1$ selects the lower or upper unit interval of the pair sum in mesh units. The complementary sum uses the opposite sign. Singletons already have unit intervals. Since $Nu$ and $N/100$ are integers, all bins and all retention tests are constant off the boundaries of each region. Take the mean of the eight squared values, counting a discarded region as zero, before multiplying by $w_a$. This is valid on the unordered slice by the pointwise density bound in \DLT{factorization_weights_squared_norms}. The sum over all regions is invariant under permutations within ties, which justifies the division by $d_a$ for the full cell.

Round the resulting contribution up once per cell in units of $10^{-17}$. Write $T_4$ for the sum at $p=4$ and $T$ for the sum over all composite orders. The enumeration gives
\[
\begin{array}{r|rr|r}
n&T_4&T&10^6\nu_n^\circ\\ \hline
164&5724971152531120&62112587285520253&1621126\\
175&6480056054274872&64165241948164141&1641653\\
182&7102071815450940&69037862127129919&1690379\\
192&7731175787540588&71579000684163724&1715791\\
199&9640626560602949&79519043329087893&1795191\\
209&10604401362912424&82301140827313857&1823012\\
216&11627059157802349&88507412834691471&1885075\\
227&12358890451440628&91770335910196362&1917704\\
233&13766238524136836&98401217326003021&1984013\\
244&14669050621462820&101800385034845879&2018004\\
251&16146199792578639&110501930432076022&2105020\\
260&16870985524372904&114500840516626130&2145009
\end{array}
\]
Adding the prime atom gives the upper bound $1+10^{-17}T$. Rounding up to six places gives $10^6\nu_n^\circ=10^6+\lceil T/10^{11}\rceil$.
\end{proof}

\begin{lemma}[Degrees of the charged divisors]\label{lem:large_prime_cutoff_degrees_of_charged_divisors}
For the cutoffs of \DHLdef{def:extended_shift_selections}, $p_{Jj0}<i\le8192$ implies $z_{ij}\le3090361/10240000<.3018$.
\end{lemma}
\begin{proof}
Taking the maximum of $b_{Jr}$ in each column of case $2$ gives
\[
 (7168,7168,7168,6932,6932,6932,6918,6918).
\]
In \DHLdef{def:finite_score_exterior_intervals} the minimum over $J$ commutes with both clippings and the minimum over $r$. Subtract the displayed maxima from $T_{rj0}$ before taking the minimum in $r$. Clipping gives the minima of $p_{Jj0}$ in order of $j$,
\[
 (7497,7497,7497,7497,7497,7496,7487,7251,6918).
\]
The exterior branches of \DHLdef{def:finite_score_levels} decrease in $i$. Evaluate each at one above the corresponding minimum. The maximum occurs at $j=5$, $i=7497$ and equals $.30179306640625$.
\end{proof}

\begin{lemma}[Two marked primes]\label{lem:large_prime_cutoff_two_marked_primes}
On the listed rough supports at scale $x$, the $D^\circ(y)$ divisor sum involves only $1$, primes and products of two distinct primes.
\end{lemma}
\begin{proof}
Let $\lambda:=\lambda_{D^\circ(y)}$ as in \DHLdef{def:restricted_diagonal_divisor_weights}. A nonzero coefficient requires the divisor to divide an element of $D^\circ(y)$ and hence to belong to it. Let $\Psi$ be one of the thirty tests of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} or the twelve tests of Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds}, evaluated on the ordered logarithmic prime sizes of $m$. On its nonzero support each prime factor of $m$ is at least $m^{.085}$ by the respective cutoffs. In particular for $m\ge x/2$ and sufficiently large $x$ this exceeds $x^\theta$. For $y:=z_{ij}$ with $p_{Jj0}<i$ one therefore has
\[
 \Psi(m)\sum_{d\mid m}\lambda(d)
 =\Psi(m)(1+\sum_{p\mid m}\lambda(p)+\sum_{p<q,\ pq\mid m}\lambda(pq)),
\]
where $p,q$ are primes. Indeed $\lambda(1)=1$ by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}, and the supported divisors are squarefree. For $D_\eta(y)$ alone the same reasoning with Lemma~\ref{lem:large_prime_cutoff_degrees_of_charged_divisors} excludes four factors since $4\theta>.3018$. The restriction excludes the three-factor term as well. This calculation concerns the listed tests and the ordinary exterior divisors only.
\end{proof}

\begin{definition}[Length and price multipliers]\label{def:large_prime_cutoff_length_and_price_multipliers}
Take $(l_J,k_J)$ from the first triple $(d,l_J,k_J)$ with $d\ge b_{J0}$ in the following order, continuing in \DHLdef{def:large_prime_cutoff_remaining_multipliers}.
\[
\begin{array}{rrrr}
(6359,989,1000)&(6469,984,1000)&(6549,1013,1086)&(6609,1017,1024)\\
(6659,976,992)&(6699,1016,970)&(6719,1032,997)&(6789,991,1016)
\end{array}
\]
\end{definition}

\begin{definition}[Remaining multipliers]\label{def:large_prime_cutoff_remaining_multipliers}
Continue the triples in the order
\[
\begin{array}{rrrr}
(6839,996,1016)&(6900,991,1019)&(6959,994,1024)&(7019,979,1026)\\
(7069,995,1019)&(7119,977,1009)&(7167,1006,1010)&(7168,984,1048).
\end{array}
\]
\end{definition}

\begin{definition}[Revised selections]\label{def:large_prime_cutoff_selections}
After \DHLdef{def:extended_shift_selections} put $q'_J:=10^{-14}\lfloor10^{14}q_Jl_J/1000\rfloor$. Take $s'_{J0}:=\min(k_Js_{J0},4000000s_{J1})$ and $s'_{Jd}:=1000s_{Jd}$ for $1\le d\le3$. Suppress primes.
\end{definition}

\begin{definition}[Two charges]\label{def:large_prime_cutoff_two_charges}
For $\delta\in\{0,1\}$ use \DHLdef{def:finite_score_exterior_charge} with $c_{ij0}:=1/b^{(\delta)}(z_{ij})$ and the revised selections. Denote the charge by $C_\delta$ and set $P_{\delta,*}:=m_*+R-C_\delta$.
\end{definition}

\begin{lemma}[Cost at the revised prices]\label{lem:large_prime_cutoff_cost_at_prices}
We have $10^{17}P_{0,*}\ge99049556912569569$ and $10^{17}P_{1,*}\ge99049545437471322$.
\end{lemma}
\begin{proof}
In units of $10^{-14}$ the $778$ lengths sum to $377501907034591274435$ and their minimum is $5276$. Each price is positive. The three successive price ratios are at most $4000,2,100$ by the minimum in \DHLdef{def:large_prime_cutoff_selections} and the common scaling in the last three columns. Recompute $S_J,F_J$ with these prices. In each group add the lengths at the old cutoffs and sum down from the largest degree. Rounding the terms of \DHLdef{def:finite_score_short_contribution} down at $54$ places gives group floors at scale $10^{17}$ of
\[
\begin{array}{rrrr}
27267273501251245&293201826820111&61246398237885&8097004122959\\
245745193043&1942253543&11485792770018&4685021785934.
\end{array}
\]
Compute the exterior prefixes and products with upward rounding at $54$ places as in Lemma~\ref{lem:extended_shifts_short_and_exterior_sums}. At scale $10^{17}$ the column zero ceilings for $\delta=0,1$ are $532294554454086$ and $532306029552333$. The other three column ceilings are $3599129193672,5281107859597,409219008129$ for both choices. Summing before rounding by group or column gives
\[
 10^{17}R\ge27646237232434742,\qquad
 10^{17}(C_0,C_1)\le(541584010515482,541595485613729)
\]
componentwise. Add $71944903690650309$ for the floor of $10^{17}m_*$ and subtract the respective ceilings.
\end{proof}

\begin{definition}[Listed positions]\label{def:large_prime_cutoff_listed_positions}
Use the first $29$ distinct positions through $157$ of \DLT{short_group_projection_range_of_listed_test} with their retained norm ceilings. Follow them by the twelve indices of Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds} with their new ceilings. Write $\nu(m)$ for the ceiling at position $m$.
\end{definition}

\begin{lemma}[Range of the new tests]\label{lem:large_prime_cutoff_range_of_tests}
Each listed position $m$ satisfies $n_k\ge m$ for $\lfloor2000u\rfloor\le k<1000$ with the bands of \DHLdef{def:extended_shifts_band_assignment}.
\end{lemma}
\begin{proof}
For the original rows apply Lemma~\ref{lem:extended_shifts_band_range}. For the six inserted rows the lower indices are $887,892,897,902,907,912$. At these indices the minimum in \DHLdef{def:extended_shifts_band_assignment} equals $a_k$ and gives $164,182,199,216,233,251$, respectively. The claim follows by monotonicity.
\end{proof}

\begin{definition}[Product masses on all eight groups]\label{def:large_prime_cutoff_group_masses}
For $.281<z\le.4149$ use Definitions~\ref{def:cell_integration_signed_bounds} and~\ref{def:integration_cell_weight} with the same formulas. Assign each eligible cell of \DHLdef{def:cell_integration_product_cells} to the largest $k:=\lfloor2000c_A\rfloor$ over its eligible blocks.
\end{definition}

\begin{definition}[Rounding by band]\label{def:large_prime_cutoff_rounding_by_band}
Use the bands of \DHLdef{def:extended_shifts_band_assignment}. Define $M_N^\circ(z)$ by adding the bounds of Lemmas~\ref{lem:cell_integration_two_factors} and~\ref{lem:integrated_cell_bound} for $n_k\ge N$, rounding down at $27$ places for each pair $(p,k)$ before summing.
\end{definition}

\begin{lemma}[Mass bound]\label{lem:large_prime_cutoff_mass_bound}
At every active level and $N\ge161$, $0\le z_a M_N^\circ(z_a)<.221$. The mass is a lower bound on the integral of $L_{z_a}^2$ on the assigned union.
\end{lemma}
\begin{proof}
\DHLdef{def:finite_score_levels} gives $.281<z_a\le.4149$. For $p=2$ both coordinates exceed this upper endpoint and \DLT{cell_integration_two_factors} applies. For $p\ge3$ the bounds of \DLT{cell_integration_rational_bounds} hold for all arguments. In the proof of \DLT{integrated_cell_bound} the empty and full blocks still give $z_a$ and zero, respectively. The same argument therefore applies down to $.281$. Monotonicity in Lemma~\ref{lem:extended_shifts_band_range} makes the least shift of a block the shift at its first band. Maximizing the index gives this maximum shift even at ties and assigns the cell once.

The bands with shift at least $161$ are exactly $886\le k\le999$. Enumerate the cells as in \DLT{nine_factor_comparison_numerical_product_masses}. For $p=3,\ldots,9$ the respective counts with assigned index at least $886$ are
\[
 50501,\ 5939038,\ 27297454,\ 17037778,\ 29679592,\ 46498980,\ 23809428.
\]
For each $p,k$ sum the triples of squared endpoints and their product with weights $A_a$ as in \DLT{nine_factor_comparison_numerical_product_masses}. Use the interval starting at $\lfloor pNz_a\rfloor/(pN)$, here writing $N$ for the cell mesh only. Evaluate the squared affine function by the three weights in that lemma, divide by $z_a^2$ and round down. Add the separately rounded two-factor terms and sum in decreasing $k$. At degree $7168$ of group zero the floors of $10^{13}M_N^\circ(z_a)$ at shifts $161,260,264,552$ are
\[
 6105939338474,\qquad5010697436569,\qquad4222276827372,\qquad20000005000.
\]
At shift $161$ take the ceiling of $10^8\max_i z_a M_{161}^\circ(z_a)$ for each $r$. The values for $r=0$ through $7$ are
\[
\begin{array}{rrrr}
20967796&21004671&21004671&20866229\\
20866229&20866229&22022933&22022933.
\end{array}
\]
Larger shifts only remove nonnegative terms.
\end{proof}

\begin{definition}[Projection positions]\label{def:large_prime_cutoff_projection_positions}
Use $\lambda=1$ in \DHLdef{def:short_group_projection_permitted_degrees} and either $\rho$ in \DHLdef{def:short_group_projection_sets}. In every group take the first $29$ positions of \DHLdef{def:large_prime_cutoff_listed_positions}, then all distinct $n_k$ for $886\le k\le999$ in increasing order.
\end{definition}

\begin{definition}[Available coefficients]\label{def:large_prime_cutoff_available_coefficients}
For $N\le260$ take the least listed $m\ge N$ and set $C_a^\circ(N):=1/(\nu(m)z_a^2)-1/z_a$. For $N\ge161$ write $M:=M_N^\circ(z_a)$ and $D_a^\circ(N):=M/(1-z_a M)$.
\end{definition}

\begin{definition}[Joint recovery]\label{def:large_prime_cutoff_joint_recovery}
Take $K_{aN}$ to be the largest available coefficient in \DHLdef{def:large_prime_cutoff_available_coefficients}, preferring the listed test at equality. Form $g_a,E_a$ by \DHLdef{def:short_group_projection_rounded_recovery}. Set $P^\circ_{\delta,\rho}:=P_{\delta,*}+\sum_a E_a$ and $L^\circ_{\delta,\rho}:=G-P^\circ_{\delta,\rho}$.
\end{definition}

\begin{lemma}[Choice at each position]\label{lem:large_prime_cutoff_choice_at_each_position}
For every row $0\le g_a\le\sum_N K_{aN}\Delta_{aN}$. Where both tests are available, the product test wins exactly when $z_a(M+\nu(m))>1$.
\end{lemma}
\begin{proof}
Every listed position above $157$ occurs among the $96$ distinct later shifts by Lemmas~\ref{lem:extended_shifts_band_range} and~\ref{lem:large_prime_cutoff_range_of_tests}. The sets are nested and contain $A_a$ by Lemmas~\ref{lem:short_group_projection_degree_inequalities}--\ref{lem:short_group_projection_support_and_nesting}. The endpoint inequalities remain monotone through $552$ since $\sigma_N$ decreases. Thus $S_{aN}\subseteq S_{a,m}$ for the listed choice. Each projection increment is counted once. Even for overlapping test supports, its coefficient is the larger of the two available values and never their sum.

The listed coefficients are positive by $2.145009\cdot.4149<1$. For the other coefficients apply Lemma~\ref{lem:large_prime_cutoff_mass_bound}. On the common range,
\[
 D_a^\circ(N)-C_a^\circ(N)=\frac{z_a(M+\nu(m))-1}{\nu(m)z_a^2(1-z_a M)}.
\]
This proves the selection rule. The increments in \DHLdef{def:short_group_projection_increments} are nonnegative by \DLT{short_group_projection_orthogonality_within_row}. Apply the lower differences of \DLT{short_group_projection_lower_differences} with these predecessors. All rounded lower masses on nonempty sets are positive by Lemma~\ref{lem:large_prime_cutoff_cost_at_prices}. Multiplication by the chosen coefficient and rounding down prove the bounds.
\end{proof}

\begin{lemma}[Joint sums]\label{lem:large_prime_cutoff_joint_sums}
Every active row has $g_a<.814U_a$. At $\rho=0,1$ the sums of $\lfloor10^{21}E_a\rfloor$ are $6048920220907374168$ and $5833546399589553147$, respectively.
\end{lemma}
\begin{proof}
Use the $10976$ rows and last degrees of \DLT{finite_comparisons_sums_by_group}. Form the two downward sums at $b_{Jr}$ for $q_J$ and $10^{-26}\lfloor10^{26}q_J/F_J\rfloor$. At each of the $125$ positions enter $q_JF_J$ rounded down and up at $26$ places at the smaller of the last active degree and $f_{Jr}+N$. For $\rho=1$ take also the minimum with $D_j(N)-p_{Jj0}$ for each applicable $j$ of \DHLdef{def:short_group_projection_sets}. Sum downwards to obtain $X^-_{aN},X^+_{aN}$.

In group zero the numbers of rows selecting the product test at the ten positions from $230$ through $260$ are, in order,
\[
 973,969,1018,1013,1010,1135,1132,1184,1181,1176.
\]
For each row take the positive part of each lower difference of \DLT{short_group_projection_lower_differences}, multiplying by $K_{aN}$ and rounding down at $27$ places before adding. For $r=0,1,2$ the ceiling of $10^8\max_i g_a/U_a$ is $78652849$ for either restriction. For $r=3,4,5$ the ceilings are $80788483,80788016$ in order of $\rho$, and for $r=6,7$ both equal $81382429$. Hence the denominators in $E_a$ are positive. Evaluating the rational expression in \DHLdef{def:short_group_projection_rounded_recovery} gives
\[
\begin{array}{r|rr}
 &\multicolumn{2}{c}{\sum_i\lfloor10^{21}E_{(i,r)}\rfloor}\\
 r&\rho=0&\rho=1\\ \hline
0&5771224896885969842&5560342508222263425\\
1&148027830656862806&145309943463742388\\
2&83356536483050145&81586860315647745\\
3&24067982068935125&24065315082545654\\
4&1082672092622805&1082512924373479\\
5&11913435369833&11911074810832\\
6&19394037572514375&19393054288743791\\
7&1754351712049237&1754294217425833
\end{array}
\]
Summing in $r$ proves the claim. Each $E_a$ measures the increase over the short contribution by \DLT{numerical_bounds_row_optimization}, so this sum replaces the entire earlier recovery.
\end{proof}

\begin{lemma}[Finite losses at the new positions]\label{lem:large_prime_cutoff_finite_losses_at_positions}
We have $P^\circ_{0,0}\ge.99654448934660306$ and $P^\circ_{1,0}\ge.99654437459562059$.
\end{lemma}
\begin{proof}
Let $p_{\delta,*}$ be the integer in Lemma~\ref{lem:large_prime_cutoff_cost_at_prices} and $s_\rho$ the sum in Lemma~\ref{lem:large_prime_cutoff_joint_sums}. Thus $p:=p_{\delta,*}+\lfloor s_\rho/10^4\rfloor\le10^{17}P^\circ_{\delta,\rho}$. By \DLT{finite_score_mass_check}, $l:=102654113160153628-p$ bounds $10^{17}L^\circ_{\delta,\rho}$ above. For the finite ratios use $D:=2654113160153627q-10^{14}l$.
\[
\begin{array}{c|rr}
 (\delta,\rho)&p&l\\ \hline
 (0,0)&99654448934660306&2999664225493322\\
 (1,0)&99654437459562059&2999675700591569\\
 (0,1)&99632911552528524&3021201607625104\\
 (1,1)&99632900077430277&3021213082723351
\end{array}
\]
\[
\begin{array}{c|rr}
 (\delta,\rho)&q&D\\ \hline
(0,0)&113019454879599&561217628155573\\
(1,0)&113019887231106&402170613121462\\
(0,1)&113830926766146&1444867662711542\\
(1,1)&113831359117653&1285820647677431
\end{array}
\]
All four differences are positive. Thus $L^\circ_{\delta,\rho}/B<q/10^{14}$ in each case. At fixed $\rho$ the cost in the score floor for removing the third marked prime is $11475098247/10^{17}$.
\end{proof}

\begin{definition}[Five coefficient bounds]\label{def:large_prime_cutoff_five_coefficient_bounds}
Use the following pairs $(1000V,1000\epsilon)$ in order, indexed by $j=1,\ldots,5$,
\[
 (507,0),\quad(507,21),\quad(507,110),\quad(660,0),\quad(860,0).
\]
\end{definition}

\begin{definition}[Stages for the new positions]\label{def:large_prime_cutoff_stages_for_positions}
Keep the listed positions $m\le227$ of \DHLdef{def:large_prime_cutoff_listed_positions} with $1/\nu(m)>V$, giving each value $1/\nu(m)$. Append $(\infty,V)$. Write $(N_t,v_t)$ for these stages and $T_*$ for their number. Assign a position $N$ to the first $t$ with $N\le N_t$.
\end{definition}

\begin{definition}[Relaxed finite comparison]\label{def:large_prime_cutoff_relaxed_finite_comparison}
Use Definitions~\ref{def:selection_limits_variable_lengths_and_prices}--\ref{def:selection_limits_minimum_charge} and~\ref{def:selection_limits_available_selections}--\ref{def:selection_limits_comparison_class} with the stages of \DHLdef{def:large_prime_cutoff_stages_for_positions} and $k_{at}:=v_t+\epsilon-z_a$ for $1\le t\le T_*$. Keep $k_{a0}:=1-z_a$ and $k_{a,T_*+1}:=0$.
\end{definition}

\begin{lemma}[Inclusion of the new scores]\label{lem:large_prime_cutoff_inclusion_of_scores}
All four scores of \DHLdef{def:large_prime_cutoff_joint_recovery} belong to the first comparison of \DHLdef{def:large_prime_cutoff_relaxed_finite_comparison}.
\end{lemma}
\begin{proof}
The $37$ retained positions through $227$ use their own ceilings. The stage after $227$ allows every selection. The two choices of projection sets are nested and contained in the corresponding sets of \DHLdef{def:selection_limits_available_selections} by \DLT{short_group_projection_support_and_nesting}. The charge satisfies $C_\delta\ge\sum_J c_J x_J$ by \DLT{selection_limits_price_relaxation}, since $b^{(\delta)}\le b_{12,\eta}$. The recovery satisfies the required inequalities by Lemmas~\ref{lem:large_prime_cutoff_choice_at_each_position} and~\ref{lem:large_prime_cutoff_joint_sums}.

Through position $227$ the listed coefficient is the larger one wherever both are available. Indeed, for each position from $161$ through $227$ evaluate $z_a(M_N^\circ(z_a)+\nu(m))$ as in Lemma~\ref{lem:large_prime_cutoff_mass_bound}, with $m$ the next listed position including equality. The maximum over all these positions and rows, rounded up at eight places, is $.98030243$. Apply Lemma~\ref{lem:large_prime_cutoff_choice_at_each_position}. The scaled coefficient $z_a^2K_{aN}$ is then $v_t-z_a$.

After $227$ the listed reciprocals are at most $10^6/1984013<.507$. For the product coefficient,
\[
 z_a+z_a^2D_a^\circ(N)=\frac{z_a}{1-z_a M_N^\circ(z_a)}
 \le\frac{z_a}{1-z_a M_{230}^\circ(z_a)}\le.506517340,
\]
where the first step substitutes the coefficient, the second uses monotonicity and the next position $230$, and the third maximizes the rational expression over the levels in Lemma~\ref{lem:large_prime_cutoff_mass_bound}, rounding up at nine places. Both choices therefore fit the final stage.
\end{proof}

\begin{definition}[Reference integers]\label{def:large_prime_cutoff_reference_integers}
Start with $y_J:=\lfloor10^{26}q_JF_J\rfloor$ from \DHLdef{def:large_prime_cutoff_selections}. For a positive integer vector $y$ use $\bar x_J:=y_J/10^{26}$ in \DHLdef{def:selection_limits_rational_weights}, with the new stages. Denote the resulting weights at scale $s$ by $w(y,s)$.
\end{definition}

\begin{definition}[Integer charges]\label{def:large_prime_cutoff_integer_charges}
For an array $w$ put $A_J(w):=\sum_{a,t:J\in S_{at}^*}\lceil10^{60}d_aw_{at}^2/h_{at}\rceil$ with $0\le t\le T_*$. Put $B_J:=\sum_{i,j:p_{Jj0}<i\le8192}\lfloor10^{60}d_{ij}/b_{13,\eta}(z_{ij})\rfloor$.
\end{definition}

\begin{definition}[Simultaneous update]\label{def:large_prime_cutoff_simultaneous_update}
For each of $24$ rounds put $a_J:=A_J(w(y,1))$ and update all entries by $y'_J:=\lfloor y_J(B_J+a_J)/(2B_J)\rfloor$. Finally take $w:=w(y,s)$ with $10^6s$ in order
\[
 999141,\quad998870,\quad991679,\quad998916,\quad996654.
\]
\end{definition}

\begin{lemma}[Five feasible dual arrays]\label{lem:large_prime_cutoff_five_feasible_dual_arrays}
In each comparison $D_J(w)<c_J$ for all $778$ selections and $P_{\rm c}\le U(w)$ for every allowed choice of lengths and prices.
\end{lemma}
\begin{proof}
The last finite positions for $1000V=507,660,860$ are $227,147,19$, respectively. There are $38,28,5$ stages including infinity. Each $h_{at}:=k_{at}-k_{a,t+1}$ is positive since the retained values strictly decrease, $10^6/1132662+.110<1$ and $V>.4149$. The proofs of Lemmas~\ref{lem:selection_limits_row_bound_independent_of_prices} and~\ref{lem:selection_limits_simultaneous_upper_bound} use only these positive differences, nested containment and the charge bound. They therefore apply to the new stages, including $\epsilon=.110$.

Compute $B_J$ by the downward sums of \DLT{combined_selection_inequalities}. They are positive. Each update retains at least $\lfloor y_J/2\rfloor$ and the initial minimum is $5467991557380630$, so every vector is positive. The update increases a reference entry before rounding when its dual charge exceeds the available charge. Feasibility is checked on the final array directly.

For each $r,t$ enter $y_J$ at the largest active $i$ with $J\in S_{at}^*$ as in \DLT{combined_selection_inequalities}. Sum downwards to get $Y_{at}:=\sum_{J\in S_{at}^*}y_J$. With $T:=10^{30}$ use
\[
 u_{at}:=\lfloor10^{56}h_{at}/Y_{at}\rfloor,\qquad
 W_{at}:=\lfloor T s u_{at}/(T+\sum_b u_{ab})\rfloor.
\]
Thus $w_{at}=W_{at}/T$. Sum $\lceil d_a W_{at}^2/h_{at}\rceil$ upwards in degree and read the prefixes at the same endpoints. Add over $r,t$ to obtain $A_J$. For every update use $s=1$ and then use the prescribed final scale without another update. In the order of the selections the maxima of $\lceil10^{12}A_J/B_J\rceil$ on consecutive blocks are
\[
\begin{array}{c|rrrr}
 j&1\text{--}200&201\text{--}400&401\text{--}600&601\text{--}778\\ \hline
1&998502289419&999560211027&999165872685&999998160940\\
2&997982097847&999045285688&998961942701&999998227480\\
3&983910870355&984839909916&986223421330&999999872739\\
4&998374177294&998979680178&999441729584&999998920213\\
5&994706637278&994583129908&996049463176&999999976157
\end{array}
\]
Hence $10^{60}D_J(w)\le A_J<B_J\le10^{60}c_J$, where the first step rounds up, the second follows from the five block computations and the third rounds down. \DLT{selection_limits_simultaneous_upper_bound} now gives the score bound.
\end{proof}

\begin{lemma}[Limit of reweighting]\label{lem:large_prime_cutoff_limit_of_reweighting}
In the first comparison, $(G-P_{\rm c})/B>1.11864885959813$ throughout $G\in[G_-,G_+]$.
\end{lemma}
\begin{proof}
Write $d_a^*:=10^{42}d_a$, $m^*:=10^{42}m_*$ and $b:=2654113160153628$. With the final integers of Lemma~\ref{lem:large_prime_cutoff_five_feasible_dual_arrays} put
\[
 p:=\lceil10^{-85}(10^{60}m^*+\sum_a d_a^*(10^{30}-\sum_t W_{at})^2)\rceil.
\]
This is $\lceil10^{17}U(w)\rceil$ by \DHLdef{def:selection_limits_dual_coefficients}. Sum over the $10976$ active rows before rounding. For each integer $q$ below put $D:=10^{14}(10^{17}-p)-(q-10^{14})b$. The five evaluations give
\[
\begin{array}{c|rrr}
 j&p&q&D\\ \hline
1&99685092500303371&111864885959813&1206860685848436\\
2&99734277539347232&110011723111210&114478271030120\\
3&99999747313602579&100009520558550&2531857631080600\\
4&99733479259420690&110041800198296&275143776182112\\
5&99999169396832463&100031294941753&821451208370116
\end{array}
\]
In each comparison,
\[
 \frac{G-P_{\rm c}}{B}=1+\frac{1-P_{\rm c}}{B}
 \ge1+\frac{10^{17}-p}{10^{17}B}
 \ge1+\frac{10^{17}-p}{b}>\frac{q}{10^{14}},
\]
where the first step uses $B=G-1$, the second uses Lemma~\ref{lem:large_prime_cutoff_five_feasible_dual_arrays}, the third uses $p<10^{17}$ and \DLT{finite_score_mass_check}, and the fourth uses $D>0$. The first bound applies in particular to \DHLdef{def:large_prime_cutoff_joint_recovery} by Lemma~\ref{lem:large_prime_cutoff_inclusion_of_scores}.
\end{proof}

\begin{lemma}[Necessary coefficient increases]\label{lem:large_prime_cutoff_necessary_coefficient_increases}
Relaxing only the first comparison's coefficient caps requires an excess above $.021$ for a ratio below $1.10$ and above $.110$ for a ratio below $1$.
\end{lemma}
\begin{proof}
The excess at stage $t$ is $z_a^2K_{aN}-(v_t-z_a)$. The second and third comparisons use the same sets and charges as the first and allow the indicated increases at every stage simultaneously. Their ratio lower bounds in the proof of Lemma~\ref{lem:large_prime_cutoff_limit_of_reweighting} exceed $1.10$ and $1$, respectively. At least one coefficient must therefore exceed the corresponding increased cap.
\end{proof}

\begin{lemma}[Necessary product mass]\label{lem:large_prime_cutoff_necessary_product_mass}
For product changes alone, ratios below $1.10$ and $1$ require $z_aM>817/2200$ and $z_aM>4451/8600$ somewhere, respectively.
\end{lemma}
\begin{proof}
In \DHLdef{def:large_prime_cutoff_joint_recovery} retain the listed coefficients, the projection sets and the recovery rule. Allow also the lengths and prices of \DHLdef{def:large_prime_cutoff_relaxed_finite_comparison}. Each product option has $0\le z_aM<1$ and starts after $157$. In comparisons four and five these positions all belong to the final stage. Earlier retained listed coefficients are unchanged. The omitted listed positions through $227$ have reciprocals at most $V$ by construction. The remaining listed reciprocals are below $.507$ by Lemma~\ref{lem:large_prime_cutoff_inclusion_of_scores}. All omitted positions use subsets of the final set. Thus the listed choices fit both comparisons.

For the product option write $D:=M/(1-z_aM)$. If $z_aM\le1-.4149/V$, then
\[
 z_a+z_a^2D=\frac{z_a}{1-z_aM}\le\frac{z_a V}{.4149}\le V,
\]
where the first step substitutes $D$, the second uses the proposed bound on $z_aM$, and the third uses $z_a\le.4149$. Hence this option also fits the final stage. The fourth and fifth lower bounds of Lemma~\ref{lem:large_prime_cutoff_limit_of_reweighting} exclude the respective targets. For $V=.660$ and $.860$, the quantity $1-.4149/V$ equals $817/2200$ and $4451/8600$, respectively.
\end{proof}

\begin{definition}[Ordered slices]\label{def:ordered_slices}
For $s>0$ let $\mu^{[s]}$ be the sum of the measures of \DHLdef{def:factorization_weights_ordered_density} at total $s$ over all orders $p\ge2$, with mass $1/s$ at $(s)$. Write $\langle F,G\rangle_s:=\int FG\,\mathrm d\mu^{[s]}$.
\end{definition}

\begin{definition}[Subset differences]\label{def:ordered_slices_subset_differences}
For real $f\in L^2[0,s]$ put $Tf(\alpha):=\sum_A(-1)^{|A|}\int_{\alpha_A}^s f(t)\,\mathrm d t$, summing over all subsets. On any list set $U_y(\alpha):=\sum_A(-1)^{|A|}(y-\alpha_A)_+$.
\end{definition}

\begin{lemma}[Exponential products]\label{lem:ordered_slices_exponential_products}
For $a,b>0$ put $F_a(\alpha):=\prod_i(1-e^{-a\alpha_i})$. Then $\langle F_a,F_b\rangle_s=\int_0^s ab e^{-(a+b)t}\,\mathrm d t$.
\end{lemma}
\begin{proof}
Write $q(t):=(1-e^{-at})(1-e^{-bt})/t$ for $t>0$ and $q(0):=0$. The contribution of order $p$ is $q^{*p}(s)/p!$, where $*$ denotes convolution on the positive half-line. Indeed the integrand is symmetric, and the ordering selects one of $p!$ chambers. This also holds at order one. On $[0,S]$ the convolution is bounded by $\max_{[0,S]}q^p\, S^{p-1}/(p-1)!$ by the simplex volume. Thus the sum $H(s)$ is continuous.

For $c>0$ we have
\[
\begin{aligned}
 \int_0^\infty e^{-ct}q(t)\,\mathrm d t
 &=\int_0^a (1/(c+u)-1/(c+b+u))\,\mathrm d u\\
 &=\log\frac{(c+a)(c+b)}{c(c+a+b)},
\end{aligned}
\]
where the first step writes $(1-e^{-at})/t$ as the integral of $e^{-ut}$ and integrates in $t$, and the second evaluates the two logarithms. The Laplace transform of $H$ is the exponential of this transform minus one by nonnegative integration of the convolution series. Its value $ab/(c(c+a+b))$ is also the transform of the asserted integral.

For completeness, multiply the difference of the two functions of $s$ by $e^{-s}$ and push the resulting finite signed measure forward by $s\mapsto e^{-s}$. Its moments of orders $j\ge0$ vanish by the transforms at $c=j+1$. Polynomials approximate continuous functions uniformly on $[0,1]$. Indeed the Bernstein averages at mesh $1/n$ have mean argument $t$ and variance $t(1-t)/n$ by the binomial formula, so uniform continuity gives the approximation. The pushed measure thus vanishes. Continuity gives the identity at every $s>0$.
\end{proof}

\begin{lemma}[Isometry on a slice]\label{lem:ordered_slices_isometry_on_slice}
For $f,g\in L^2[0,s]$ one has $\langle Tf,Tg\rangle_s=\int_0^s f(t)g(t)\,\mathrm d t$.
\end{lemma}
\begin{proof}
For $f(t):=ae^{-at}$ the constant endpoint term cancels in the nonempty list and $Tf=F_a$ by expansion. Lemma~\ref{lem:ordered_slices_exponential_products} and bilinearity give the identity on the span for positive integer $a$. The span is dense. Indeed a continuous function divided by $e^{-t}$ is a continuous function of $e^{-t}$ on $[e^{-s},1]$ and admits uniform polynomial approximation there. Continuous functions are dense in $L^2$ on this interval of integration.

For a sequence in the span converging to $f$, the images are Cauchy in the slice norm. At each fixed list of length $p$ the formula in \DHLdef{def:ordered_slices_subset_differences} changes by at most $2^p\sqrt{s}$ times the input error in $L^2$ by Cauchy--Schwarz. Thus the pointwise limit identifies the norm limit, by taking an almost everywhere convergent subsequence. Pass to the limit in both arguments.
\end{proof}

\begin{lemma}[All short levels]\label{lem:ordered_slices_all_short_levels}
For $0<z,w\le1$ the lifts of \DHLdef{def:disjoint_shifts_lift} satisfy $\langle L_z,L_w\rangle_1=1/\max(z,w)$.
\end{lemma}
\begin{proof}
For $0\le y\le s$ we have $U_y=T{\bf1}_{[0,y]}$. Hence $\langle U_y,U_v\rangle_s=\min(y,v)$ for both levels in $[0,s]$ by Lemma~\ref{lem:ordered_slices_isometry_on_slice}. At $s=1$ divide by $zw$ since $U_z=zL_z$ and $U_w=wL_w$. In particular the squared norm is exactly $1/z$, including the prime atom and all composite orders.
\end{proof}

\begin{definition}[Marked integrals]\label{def:ordered_slices_marked_integrals}
Write $|u|:=\sum_i u_i$. For $0<c<1$ use the product measure $\mathrm d\pi_c^j(u):=\prod_{i=1}^j\mathrm d u_i/u_i$ on $(c,1]^j$. Set $J_{j,c}(y):=\int(y-|u|)_+\,\mathrm d\pi_c^j(u)/j!$. Empty lists have mass one.
\end{definition}

\begin{definition}[Marked differences]\label{def:ordered_slices_marked_differences}
For $k\ge0$ define $C_{k,c}(y)$ by summing over subsets $I$ of at most $k$ entries above $c$. With $r:=k-|I|$ each summand is $(-1)^{|I|}\int U_{y-\alpha_I-|u|}(\alpha\setminus I)\,\mathrm d\pi_c^r(u)/r!$.
\end{definition}

\begin{definition}[Common marks]\label{def:ordered_slices_common_marks}
For $0\le h\le\min(k,l)$ set $m:=k-h$, $n:=l-h$, $e:=\max(c,d)$. Define
\[
 I_h(t):=\frac{1}{h!m!n!}\int (t-|u|-|a|-|b|)_+
 \mathrm d\pi_e^h(u)\,\mathrm d\pi_c^m(a)\,\mathrm d\pi_d^n(b).
\]
\end{definition}

\begin{lemma}[Contraction of marks]\label{lem:ordered_slices_contraction_of_marks}
For $0<y,v<1/2$ and $t:=\min(y,v)$ the inner product of $C_{k,c}(y)$ and $C_{l,d}(v)$ on the unit slice is $\sum_{h=0}^{\min(k,l)} I_h(t)$.
\end{lemma}
\begin{proof}
Here $h$ counts common selected entries. To see the formula, use unordered lists with density divided by the factorial of their length. Designate the common entries by $u$, and place the remaining marks of the first and second factors in lists $a,b$, respectively. Let $A,B$ be the subsets of these lists selected from the original entries. Unselected slots are the integration variables of \DHLdef{def:ordered_slices_marked_differences}. After removal of the selected entries the residual list $\beta$ has measure $\mu^{[s]}$ with $s:=1-|u|-a_A-b_B$. Indeed each selected size $t$ contributes $\mathrm d t/t$, and the remaining coordinates sum to $s$. A residual entry always exists on nonzero terms since $y+v<1$. For residual length $p$ the multinomial count cancels the original factorial, leaving $1/(p!h!|A|!|B|!)$. Including the two integration factorials and summing over subsets of the labelled slots gives precisely the factor $1/(h!m!n!)$ in addition to $1/p!$.

Set $Y:=y-|u|-|a|$ and $V:=v-|u|-|b|$. Keep only $Y,V>0$, so $s\ge1-y-v>0$ and $s\ge\max(Y,V)$. The first lift on $\beta$ with the entries from $B$ adjoined is
\[
 \sum_{D\subseteq B}(-1)^{|D|}U_{Y-b_D}(\beta)
\]
by splitting its subsets. The second lift similarly uses $E\subseteq A$ and $V-a_E$. Their termwise inner product on $\beta$ is $(\min(Y-b_D,V-a_E))_+$ before signs, by Lemma~\ref{lem:ordered_slices_isometry_on_slice}. These expansions are absolutely integrable termwise by Cauchy--Schwarz and the same norm formula, since all mark measures are finite. Thus no interchange uses cancellation for convergence.

The value just obtained is independent of $A,B$ once $D,E$ are fixed. Summing the outer sign $(-1)^{|A|+|B|}$ over supersets cancels every term except $D$ and $E$ equal to their full lists. The two remaining signs cancel the outer sign. This gives the asserted integral, including when one list is empty.
\end{proof}

\begin{definition}[Exterior lifts]\label{def:ordered_slices_exterior_lifts}
For $.2139\le y\le.3018$ and $\delta\in\{0,1\}$ put $B_\delta(y):=b_{*,\eta}(y)-\delta J_{3,\theta}(y)$ and $V_\delta(y):=U_y-C_{1,\eta}(y)-\delta C_{3,\theta}(y)$. Set $T_\delta(y):=V_\delta(y)/B_\delta(y)$.
\end{definition}

\begin{lemma}[Exact exterior Gram matrix]\label{lem:ordered_slices_exact_exterior_gram_matrix}
For $t:=\min(y,v)$ one has $\langle V_\delta(y),V_\epsilon(v)\rangle_1=B_{\max(\delta,\epsilon)}(t)$ and $B_\delta(t)\ge b^{(\delta)}(t)>0$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:ordered_slices_contraction_of_marks} take the unmarked case $k=0$ for $U_y$. Its pairing with $C_{j,c}(v)$ gives $J_{j,c}(t)$. For two marks of type $(1,\eta)$ only full overlap contributes since $2\eta>.3018$. For two of type $(3,\theta)$ full overlap is again necessary since $4\theta>.3018$. Each such pairing therefore gives the same $J_{j,c}(t)$ as pairing with the unmarked lift. The two different types have zero inner product since $\eta+2\theta>.3018$ even at maximum overlap. Expand the two differences, using $t-J_{1,\eta}(t)=b_{*,\eta}(t)$ by integration and $\delta+\epsilon-\delta\epsilon=\max(\delta,\epsilon)$. The integral bound $J_{3,\theta}(t)\le A(t)$ is proved in Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction}. Apply Lemmas~\ref{lem:extended_shifts_exterior_denominator} and~\ref{lem:large_prime_cutoff_exterior_diagonal}, whose denominator inequalities hold on the stated interval.
\end{proof}

\begin{lemma}[Change of mixed entries]\label{lem:ordered_slices_change_of_mixed_entries}
For a listed test $\Psi$ of ceiling $\nu$, $|\langle\Psi,T_1(y)-T_0(y)\rangle_1|^2\le (\nu-1)J_{3,\theta}(y)/(B_0(y)B_1(y))$.
\end{lemma}
\begin{proof}
The squared norm of the difference is $1/B_1(y)-1/B_0(y)$ by Lemma~\ref{lem:ordered_slices_exact_exterior_gram_matrix}. At $(1)$ the only nonzero term in each marked difference has empty selected subset, giving $J_{j,c}(y)$. Hence both normalized lifts equal one there. Remove the prime atom from $\Psi$ before applying Cauchy--Schwarz. Its remaining squared norm is at most $\nu-1$ by Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:large_prime_cutoff_twelve_norm_bounds}.
\end{proof}

\begin{definition}[Divisor sums on integers]\label{def:ordered_slices_divisor_sums_on_integers}
Write $S_D(m):=\sum_{d\mid m}\lambda_D(d)$ using \DHLdef{def:restricted_diagonal_divisor_weights}. For $D=D(z)$, $0<z\le.4149$, use profile $L_z$ and mass $z$. For $D=D^{(\delta)}(y)$ use profile $T_\delta(y)$ and mass $B_\delta(y)$ as in \DHLdef{def:ordered_slices_exterior_lifts}.
\end{definition}

\begin{lemma}[Exact deleted mass]\label{lem:ordered_slices_exact_deleted_mass}
For both exterior sets $H_{D^{(\delta)}(y)}/B_x^*=B_\delta(y)+o(1)$ uniformly on the indicated interval.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:extended_charge_diagonal_at_cutoff} gives the unrestricted value. Each deleted integer contains exactly three primes above $x^\theta$, as $4\theta>.3018$. Each of these has exponent at most $.3018-2\theta<\eta$. The remaining cofactor has exponent below $\theta$, hence is automatically coprime to the three primes. Thus the ordered triple sum in Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction}, with distinct primes, now gives equality. Repeated entries have normalized contribution $o(1)$ since $\sum_{p>x^\theta}1/(p-1)^2\ll x^{-\theta}$ and the other reciprocal sum is bounded. The same uniform partial summation gives exactly $J_{3,\theta}(y)+o(1)$ for the deduction.
\end{proof}

\begin{definition}[Selected prime factors]\label{def:ordered_slices_selected_prime_factors}
Fix $0<\gamma<\theta$. On squarefree $x\le m\le x^2$ with all primes above $x^\gamma$ put $u_p:=\log_x p$ for $p\mid m$. For a subset $I$ write $d_I:=\prod_{p\in I}p$, $u_I:=\sum_{p\in I}u_p$ and $r_I:=\#\{p\in I:u_p>\theta\}$.
\end{definition}

\begin{lemma}[Coefficients on rough integers]\label{lem:ordered_slices_coefficients_on_rough_integers}
On \DHLdef{def:ordered_slices_selected_prime_factors}, $S_D(m)=F((u_p)_{p\mid m})+o(1)$ uniformly for each fixed level and profile $F$ of \DHLdef{def:ordered_slices_divisor_sums_on_integers}.
\end{lemma}
\begin{proof}
Evaluate the subset formulas at $u_p$ without rescaling. There are at most $2/\gamma$ entries. For the unrestricted sum multiply by $z$. Its term for $I$ is $(-1)^{|I|}(z-u_I)_++o(1)$ by Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum}, whose proof is uniform up to $.4149$. Indeed $d_I/\varphi(d_I)=1+O_\gamma(x^{-\gamma})$. The normalized cofactor mass lost by excluding a prime dividing $d_I$ is $O(1/(p-1))$ for each such prime by removing it. This proves the assertion for $L_z$.

For the exterior sum multiply by $B_\delta(y)$ and suppose $u_I\le y$. Write $Y:=y-u_I$ and $r:=r_I\le3$. When every $u_p$ in $I$ is at most $\eta$ the term for $I$ is
\[
 (-1)^{|I|}\{Y-J_{1,\eta}(Y)-\delta J_{3-r,\theta}(Y)\}+o(1).
\]
Indeed before either exclusion the normalized cofactor mass is $Y+o(1)$ as above. A cofactor with a prime above $x^\eta$ has just one such prime, giving the first deduction by the reciprocal sum in Lemma~\ref{lem:extended_charge_diagonal_at_cutoff}. The other deletion requires exactly $3-r$ primes above $x^\theta$ in the cofactor when $r<3$. Use the calculation of Lemma~\ref{lem:ordered_slices_exact_deleted_mass} with $3-r$ variables. If $r=3$, the whole cofactor mass is removed for $\delta=1$, as $J_{0,\theta}(Y)=Y$. The two deletions are disjoint since $\eta+2\theta>.3018$. The normalization follows from Lemma~\ref{lem:ordered_slices_exact_deleted_mass}.

In the expansion of $C_{k,c}(y)$, group by the union $I$ of the selected entries and the subset in $U$. If $j$ of its entries exceed $c$, the coefficient after the sign $(-1)^{|I|}$ is
\[
 \sum_{i=0}^{\min(j,k)}\binom ji J_{k-i,c}(Y),
\]
by choosing the $i$ selected entries. For $(k,c)=(1,\eta)$ this gives $J_{1,\eta}(Y)$ if $j=0$, and $Y$ if $j=1$ since then $Y<\eta$. In the latter case the triple correction vanishes and the term cancels, as required for an excluded prime. For $(3,\theta)$ only $i=r$ can contribute since any smaller $i$ would need at least four sizes above $\theta$. Subtracting the marked differences from $U_y$ therefore gives precisely the stated coefficients. Terms with $u_I>y$ vanish on both sides.
\end{proof}

\begin{lemma}[Arithmetic Gram matrix]\label{lem:ordered_slices_arithmetic_gram_matrix}
For the two divisor sums with fixed levels and profiles $F,G$, the mean $x^{-1}\sum_{x<m\le2x,\ (m,W)=1} S_D(m)S_E(m)$ equals $(\langle F,G\rangle_1+o(1))/\log x$.
\end{lemma}
\begin{proof}
For $d\in D$, $|\lambda_D(d)|\le d/\varphi(d)$ since removing $d$ sends its multiples in $D$ to distinct members of $D$ coprime to $d$. This is $x^{o(1)}$ uniformly, since $2^{\omega(d)}\le C_\epsilon d^\epsilon$ by separating primes below $2^{1/\epsilon}$. For any pair $d,e$ the count is $x\varphi(W)/(W[d,e])+O(2^{\omega(W)})$ by inclusion and exclusion, as $([d,e],W)=1$. After normalization the error is $O(x^{2\cdot.4149-1+o(1)})$.

The main term is $B_x^* H_{D\cap E}/(H_DH_E)$ by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}. The intersection uses the smaller level and all restrictions present. For unrestricted sets the proof of Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} applies unchanged through $.4149$ since its error bound is independent of the upper endpoint. For exterior sets use Lemma~\ref{lem:ordered_slices_exact_deleted_mass}. Their limiting intersection mass gives the numerator of the normalized inner product by Lemmas~\ref{lem:ordered_slices_all_short_levels} and~\ref{lem:ordered_slices_exact_exterior_gram_matrix}. For one unrestricted level $z$ and one exterior level $y$, Lemma~\ref{lem:ordered_slices_contraction_of_marks} with $k=0$ gives $\langle U_z,V_\delta(y)\rangle_1=B_\delta(\min(z,y))$, extending $B_\delta(t):=t$ below $.2139$. This agrees with the intersection since then $t<\eta$ and $t<3\theta$. Division by the two masses proves the formula.
\end{proof}

\begin{definition}[Product tests]\label{def:ordered_slices_product_tests}
Let $\Omega_N$ be the union of the assigned cells and two-factor bands used in \DHLdef{def:large_prime_cutoff_rounding_by_band} for $n_k\ge N$. The product test at $z$ is $\mathbf1_{\Omega_N}L_z$. Use $\Psi$ from \DHLdef{def:large_prime_cutoff_listed_positions} for a listed test.
\end{definition}

\begin{definition}[One-variable averages]\label{def:ordered_slices_one_variable_averages}
Put $h_x:=(\log x)^{-1/2}$. Over $x<m\le x^{1+h_x}$ coprime to $W$ set $\mathcal A_x(f):=h_x^{-1}\sum_m f(m)/m$. For a listed or product test $R$ set $R[m]:=R((\log_m p)_{p\mid m})$ on squarefree integers, zero otherwise.
\end{definition}

\begin{definition}[Profile pairs]\label{def:ordered_slices_profile_pairs}
Pair $S_D$ with its profile $F$ in \DHLdef{def:ordered_slices_divisor_sums_on_integers} and $m\mapsto R[m]$ with $R$ for each listed or product test. Write $\|F\|_{[1]}^2:=\langle F,F\rangle_1$.
\end{definition}

\begin{lemma}[Local mixed averages]\label{lem:ordered_slices_local_mixed_averages}
For any two pairs $(f,F),(g,G)$ of \DHLdef{def:ordered_slices_profile_pairs} one has $\mathcal A_x(fg)\to\langle F,G\rangle_1$.
\end{lemma}
\begin{proof}
For two divisor sums replace the counting interval in Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix} by the logarithmically weighted interval here. Over multiples of $q$ the sum of reciprocal integers in this interval is $h_x(\log x)/q+O(1/x)$ by integral comparison. Thus the same main term holds with error $O(x^{2\cdot.4149-1+o(1)})$ after the two divisor sums and inclusion and exclusion for $W$.

All other products are supported on finitely many orders with all sizes bounded away from zero by the listed cutoffs and the positive bins of the product cells. Choose $\gamma$ smaller than these lower bounds and than $\theta$. On $[\gamma,2]$ the measure putting weight $1/p$ at $u_p:=\log_x p$ differs from $\mathrm d u/u$ on every interval by $O_\gamma(1/\log x)$ by partial summation in the proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average}. At order $j$ use $j$ copies and divide by $j!$ before ordering. Repeated primes have mass $O_\gamma(x^{-\gamma})$ for $j\ge2$ by the sum of reciprocal squares. Coprimality to $W$ is automatic on these lists for large $x$.

The cut $1<\sum_i u_i\le1+h_x$ gives total mass $O_\gamma(h_x)$ by fixing all but one coordinate. Thus Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} permits replacing $S_D$ by its profile at $u$. The other factors are evaluated at $u/\sum_i u_i$. In each coordinate separately the resulting integrand including the cut is uniformly bounded and has bounded variation. Indeed finitely many linear inequalities determine the ordering, bins, subset tests, and signs of positive parts after clearing the positive total. The marked integrals $J_{j,c}$ are Lipschitz since the mark measures are finite. The grouped expansion in Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} therefore has bounded variation on each piece. Successive one-dimensional partial summations cost $O(1/(h_x\log x))=o(1)$ after normalization.

For the continuous product measure set $s:=\sum_i u_i$ and $\alpha_i:=u_i/s$. The Jacobian $s^{j-1}$ leaves $\mathrm d s/s$ times the ordered density at total one after symmetry. At order one this gives just $\mathrm d s/s$ and the prime atom. As $s$ decreases to one the profile at $s\alpha$ tends to its value at $\alpha$ off finitely many null boundaries, and the prime value is constant near one. Bounded convergence on the retained compact sizes and $\log(1+h_x)/h_x\to1$ give the assertion.
\end{proof}

\begin{lemma}[Simultaneous local norms]\label{lem:ordered_slices_simultaneous_local_norms}
At every active $z$ the listed tests satisfy $\|\Psi\|_{[1]}^2\le\nu(m)$ and each product test $R$ satisfies $\langle L_z,R\rangle_1=\|R\|_{[1]}^2\ge M_N^\circ(z)$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:large_prime_cutoff_twelve_norm_bounds} for the first assertion. The indicator in \DHLdef{def:ordered_slices_product_tests} is idempotent. Apply Lemma~\ref{lem:large_prime_cutoff_mass_bound} for the lower bound on the assigned union. Lemmas~\ref{lem:ordered_slices_all_short_levels} and~\ref{lem:ordered_slices_local_mixed_averages} realize all these entries in the same one-variable limit. This calculation does not evaluate the mixed products with the other shifted coordinates in \DHLdef{def:signed_rows_row_identities}.
\end{proof}

\begin{definition}[Integer thresholds through $260$]\label{def:restricted_multipliers_integer_thresholds}
For $2\le n\le260$ put $t_n:=\max(.42,.41968+4hn)$ and let $m:=m(n)$ be the first position at least $n$ in \DHLdef{def:large_prime_cutoff_listed_positions}. Write $\Psi_m$ for its listed test and $b,u$ for the rough and bipartition cutoffs of that test.
\end{definition}

\begin{definition}[Restricted multipliers]\label{def:restricted_multipliers}
Keep the prime value one. On composites let $s$ be the largest smaller sum over all bipartitions and put $\Phi_n:=\Psi_m\mathbf1_{s<t_n}$. Write $\nu(m)$ for the original ceiling. The multiplier at the tie at $102$ uses row $100$.
\end{definition}

\begin{lemma}[Support of the deduction]\label{lem:restricted_multipliers_support_of_deduction}
We have $t_n\le u$. The removed squared mass is supported on $t_n\le s<u$ and Lemma~\ref{lem:ordered_slices_local_mixed_averages} includes the pairs $(\Phi_n[\cdot],\Phi_n)$.
\end{lemma}
\begin{proof}
For $n\le157$ use Lemma~\ref{lem:early_factor_tests_range_of_each_restriction}. At the twelve subsequent listed positions, $m=n_{\lfloor2000u\rfloor}$ by \DHLdef{def:extended_shifts_band_assignment} and Lemma~\ref{lem:large_prime_cutoff_range_of_tests}. In particular $n\le m\le (u-.41968)/(4h)$ and $u\ge.42$. The restriction splits $\Psi_m$ into two parts with disjoint supports. The parent is zero for $s\ge u$. On the removed part $\lfloor(s-.41968)/(4h)\rfloor\ge n$ by the actual value of $s$. No rounding of $s$ to the preceding band edge is needed. The extra cuts are finitely many linear tests on the same compact sizes, so the proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} applies.
\end{proof}

\begin{definition}[Meshes for the deduction]\label{def:restricted_multipliers_meshes_for_deduction}
Use the cells of \DLT{factorization_weights_squared_norms} for $p=2,3,4$. Set $D:=4000$, except that $D:=2000$ for $p=4$ and $m\le157$. Write $D\alpha_i=a_i+\xi_i$, $l:=\sum_i\xi_i$ and let $d_a$ be the tie factorial. Work before ordering within ties.
\end{definition}

\begin{definition}[Regions on a slice]\label{def:restricted_multipliers_regions_on_slice}
For $(p,l)=(4,2)$ take the eight regions given by the signs of $\xi_1+\xi_j-1$ for $2\le j\le4$. Otherwise take the full slice. Write $V$ for the volume of one region in the first $p-1$ fractional coordinates.
\end{definition}

\begin{lemma}[Simplex regions]\label{lem:restricted_multipliers_simplex_regions}
Every region is a simplex. On its interior $v:=10^5\Psi_m$ and all proper block floors $\lfloor D\alpha_A\rfloor$ are constant.
\end{lemma}
\begin{proof}
For $l=1$ the vertices are the coordinate vectors, and for $l=p-1$ their complements. The volume in each case is $1/(p-1)!$. At $p=4,l=2$ set $y_j:=\xi_1+\xi_j-1$ for $j=2,3,4$. Then $2\xi_1=1+\sum_j y_j$ and $2\xi_j=1+2y_j-\sum_i y_i$, summing only over the three $y$ coordinates. The bounds $0\le\xi_i\le1$ give the eight signed sums of $y$ at most one, equivalently $\sum_j|y_j|\le1$. In one octant the four vertices in $y$ are zero and the three signed coordinate vectors. Each region has volume $(2/3)/8=1/12$ by \DLT{factorization_weights_squared_norms}.

The singleton floors are $a_i$ and the complementary floors are $D-1-a_i$. At order four the pair floors are $a_i+a_j$ plus zero for $l=1$, one for $l=3$ and $\mathbf1_{\xi_i+\xi_j>1}$ for $l=2$. Complementary pairs have opposite signs. All cutoffs in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} are integral in either mesh. The twelve later tests have integral cutoffs in mesh $4000$. Sorting block sizes commutes with taking floors. Since $100$ divides $D$, all bins and all decisions for the parent multiplier are fixed.
\end{proof}

\begin{definition}[Choice of a block]\label{def:restricted_multipliers_choice_of_block}
Among nonempty proper subsets $A$ with $\lfloor D\alpha_A\rfloor<D/2$ maximize $j:=\lfloor D\alpha_A\rfloor$. Break ties by the least $\sum_{i\in A}2^{i-1}$. Write $\lambda$ for the fraction of the region where $D\alpha_A\ge Dt_n$ for this chosen $A$.
\end{definition}

\begin{lemma}[Fraction above a cut]\label{lem:restricted_multipliers_fraction_above_cut}
The chosen fraction $\lambda$ is rational and gives a lower bound for the fraction removed, wherever the parent is nonzero.
\end{lemma}
\begin{proof}
The chosen block has size below $1/2$ in the interior, so $s\ge\alpha_A$. It suffices that this one block reach $t_n$, even if another has the same floor. Evaluate $D\alpha_A$ at the vertices in Lemma~\ref{lem:restricted_multipliers_simplex_regions}, writing $c:=Dt_n$. Return one if every value is at least $c$, and zero if all values are at most $c$ with some strict inequality. Otherwise choose a smallest and a largest value $a<c<b$ and set $r:=(c-a)/(b-a)$. Split their edge at the point with value $c$.

The simplex with the maximum vertex replaced by the cut point has relative volume $r$. The one with the minimum replaced has relative volume $1-r$. Indeed they share the face joining the cut point to the other vertices, and their determinants scale by the two edge fractions. Take the weighted mean of the two recursive answers. Each child has one fewer vertex off the cutting plane. All vertices and cuts are rational, which proves the claim including cases of repeated values.
\end{proof}

\begin{definition}[Order by order deduction]\label{def:restricted_multiplier_deduction_by_order}
Let $A_{pn}$ be the sum over the regions of order $p$ with $a_1\ge Db$ of $\lambda\lfloor 10^7 D V v^2/(d_a\prod_i(a_i+1))\rfloor$. For $j=2,3,4$ put $v_{nj}:=10^9\nu(m)-\lfloor10^{-8}\sum_{p=2}^j A_{pn}\rfloor$.
\end{definition}

\begin{lemma}[Norm after the cut]\label{lem:restricted_multipliers_norm_after_cut}
For all $2\le n\le260$ and $2\le j\le4$, $\|\Phi_n\|_{[1]}^2\le 10^{-9}v_{nj}$.
\end{lemma}
\begin{proof}
The unordered density on the fractional slice is $D/\prod_i(a_i+\xi_i)$. Use $a_i+\xi_i\le a_i+1$ and the constant squared value $10^{-10}v^2$ on each region. Lemma~\ref{lem:restricted_multipliers_fraction_above_cut} gives the removed fraction from below. The actual removed integrand is symmetric within ties. Thus its ordered integral equals the full integral divided by $d_a$, even if the single block used for the lower bound depends on the ordering. Sum the bounds on the full regions and divide by $d_a$. Taking floors with this divisor included before multiplying by $\lambda$ only decreases the lower bound.

Consequently the removed integral at order $p$ is at least $10^{-17}A_{pn}$. Subtract the disjoint orders from the parent norm ceiling of Lemma~\ref{lem:ordered_slices_simultaneous_local_norms} and round the total deduction down at nine places. No estimate for the removed part of higher orders is required.
\end{proof}

\begin{lemma}[Integer norm bounds]\label{lem:restricted_multipliers_integer_norm_bounds}
All $259$ ceilings decrease for $j=4$, with $1130847700\le v_{n4}\le2142271670$.
\end{lemma}
\begin{proof}
Run through the integers $2\le n\le260$, using the first position at least $n$ in the list of \DLT{short_group_projection_range_of_listed_test} through $157$, and then the twelve positions of Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds}. For $1\le l<p$ enumerate nondecreasing bins $a_i\ge Db$ of sum $D-l$, taking each next entry through the floor of the remaining average. For the first $29$ parents use Definitions~\ref{def:factorization_weights_two_and_three_blocks} and~\ref{def:factorization_weights_multiplier} with $A_{36\mathrm b}$ and the parameters of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. For the other parents use the multipliers in Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds}.

Form each block floor as in Lemma~\ref{lem:restricted_multipliers_simplex_regions} and take the block in \DHLdef{def:restricted_multipliers_choice_of_block}. Skip zero values and floors below $\lfloor Dt_n\rfloor$. Above this floor use $\lambda=1$. At equality use Lemma~\ref{lem:restricted_multipliers_fraction_above_cut}. For example, at order three with $l=1$ a singleton in the crossing bin has fraction $(1-Dt_n+\lfloor Dt_n\rfloor)^2$ by similarity of triangles. It suffices to accumulate the integer floors by parent, mesh, block floor and sorted vertex values of $D\alpha_A-\lfloor D\alpha_A\rfloor$ before applying the common fraction.

The results at $n=2$ and the sums of the individual integer parts are
\[
\begin{array}{c|rr}
 p&A_{p,2}&\sum_{n=2}^{260}\lfloor A_{pn}\rfloor\\ \hline
 2&23337654305005&55748932658360739\\
 3&85512541370695&21005331833938433\\
 4&72579864157183&45320603088710562
\end{array}
\]
Keep the fractions through the sum in \DHLdef{def:restricted_multiplier_deduction_by_order}. The integer outputs give
\[
\begin{array}{c|rrr}
 j&v_{2j}&\sum_n v_{nj}&\sum_n n v_{nj}\\ \hline
 2&1132428624&394627686804&57482260414241\\
 3&1131573499&394417633493&57457989631147\\
 4&1130847700&393964427456&57374201072745
\end{array}
\]
For $j=4$ the minimum and maximum occur at $2$ and $260$. The deduction is positive in all $259$ cases.
\end{proof}

\begin{definition}[Refined positions]\label{def:restricted_multipliers_refined_positions}
Use every integer from $2$ to $260$ and then the distinct $n_k>260$ of \DHLdef{def:extended_shifts_band_assignment}. For each selection use only the cutoff $f_{Jr}$ for $\lambda=1$ in \DHLdef{def:short_group_projection_permitted_degrees} and either $\rho$ in \DHLdef{def:short_group_projection_sets}. Use only this list for $\Delta_{an}$.
\end{definition}

\begin{definition}[Choice at a refined position]\label{def:restricted_multipliers_choice_at_refined_position}
At $z:=z_a$ use $10^9/(v_{n4}z^2)-1/z$ for $n\le260$. For $n\ge230$ allow $M/(1-zM)$ with $M:=M_n^{[3]}(z)$ from \DHLdef{def:boundary_cells_mass_of_extension}. Let $K_{an}$ be the larger available coefficient, taking $\Phi_n$ at equality.
\end{definition}

\begin{definition}[Refined score]\label{def:restricted_multipliers_refined_score}
Use $g_a,E_a$ of \DHLdef{def:short_group_projection_rounded_recovery} with the refined positions and coefficients. For case $4$ of \DHLdef{def:radial_masses_and_selections} set $P^{\rm r}_\rho:=m'_*+R'-C'+\sum_a E_a$ and $L^{\rm r}_\rho:=G'-P^{\rm r}_\rho$.
\end{definition}

\begin{lemma}[One contribution per increment]\label{lem:restricted_multiplier_increment_contribution}
With either choice of endpoints the $325$ positions give $0\le g_a\le\sum_n K_{an}\Delta_{an}$ on each active row.
\end{lemma}
\begin{proof}
The $66$ distinct positions above $260$ come from $934\le k\le999$ by \DHLdef{def:extended_shifts_band_assignment}. There are $259$ earlier integers. The sets are nested and contain $A_a$ by Lemmas~\ref{lem:short_group_projection_endpoint_test} and~\ref{lem:short_group_projection_support_and_nesting}, which use only the cutoffs. These agree in cases $2$ and $4$ by direct comparison of the eight cutoff entries in each of the $778$ selections. The first coefficients are positive since $2.142271670\cdot.4149<1$. The others are nonnegative with $zM<.199$ by \DLT{boundary_cells_product_denominators}.

\DLT{short_group_projection_orthogonality_within_row} applies on the refined list. Inserting an intermediate set splits the old projection difference into orthogonal differences, and the old difference is discarded. Each new difference uses just one coefficient, even at positions where the two tests have overlapping support. Apply the lower differences of \DLT{short_group_projection_lower_differences}, taking positive parts and rounding each product down. No monotonicity of the chosen coefficients is needed.
\end{proof}

\begin{lemma}[Refined radial recovery]\label{lem:restricted_multipliers_refined_radial_recovery}
In case $4$, $g_a<.816U_a$ for both endpoint choices. At $\rho=0$ the sum of recoveries exceeds $.00604195375170862630$.
\end{lemma}
\begin{proof}
Use $D_{36\mathrm d}$ and $Q_{36\mathrm d}$ of \DHLdef{def:radial_masses_and_selections}. Keep the $10976$ active rows of Lemma~\ref{lem:radial_masses_finite_score}. Accumulate the integer lengths and $\lfloor10^{26}q_J/F_J\rfloor$ downwards from $b_{Jr}$ for $H_a$ and $Y_a^-$. At each position enter $q_J F_J$ rounded down and up at $26$ places at the smaller of the last active degree and $f_{Jr}+n$. For $\rho=1$ take also the minimum with each applicable $D_j(n)-p_{Jj0}$ of \DHLdef{def:short_group_projection_sets}. Summing downwards gives the two bounds for $X_{an}$.

Use the integers of Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} for the listed choices. For $n\ge230$ accumulate the masses by exact shift as in Lemmas~\ref{lem:group_integrals_product_bounds} and~\ref{lem:boundary_cells_product_denominators}, including the cells meeting zero. At the first position take the positive part of $(z_a/(1-z_a))^2Y_a^--(z_aU_a)^2/X^-_{an}$. Thereafter replace the positive term inside this difference by $(z_aU_a)^2/X^+_{an'}$ for the immediate predecessor $n'$. Multiply by $K_{an}$, round down at $27$ places and sum for $g_a$.

Compute $c_r:=\lceil10^8\max_{a=(i,r)} g_a/U_a\rceil$ before forming $E_a$. With $s_r:=\sum_i\lfloor10^{28}E_{(i,r)}\rfloor$, the results for $\rho=0$ are
\[
\begin{array}{c|rr}
 r&c_r&s_r\\ \hline
 0&78840061&57630104130742480114541046\\
 1&78840061&1481737247924590061543464\\
 2&78840061&837593692088852970530119\\
 3&79678044&247017164382261534477809\\
 4&79678044&11206466603097545214961\\
 5&79678044&124449199220492972113\\
 6&81553833&192928032617395722568510\\
 7&81553833&18826333528364598251642
\end{array}
\]
For $\rho=1$ only $c_3,c_4,c_5$ change among the ceilings, each to $79676558$. The first group gives $s_0=55275058170472137574761663$. In order of $\rho=0,1$ the sums $s^{(\rho)}:=\sum_r s_r$ are
\[
 60419537517086263040099664,\qquad 58015589108431180805843370.
\]
Each recovery sum is at least $10^{-28}s^{(\rho)}$.
\end{proof}

\begin{lemma}[Radial deficit]\label{lem:restricted_multipliers_radial_deficit}
For the integers $d_\rho$ below, $d_\rho<10^{28}(1-P^{\rm r}_\rho)<d_\rho+60976$.
\end{lemma}
\begin{proof}
Put $d_0:=31195046828207376529909360$ and $d_1:=33598995236862458764165654$. With $a_0$ of Lemma~\ref{lem:radial_masses_short_and_exterior_terms} and $s^{(\rho)}$ of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery},
\[
 10^4(a_0-1)+s^{(\rho)}<10^{28}P^{\rm r}_\rho<10^4(a_0+4)+s^{(\rho)}+10976,
\]
where the first inequality uses the lower endpoint and the rounded recoveries, and the second uses the upper endpoint and an error below one per active row. Subtract the upper endpoint from $10^{28}$ to obtain $d_\rho$. The interval width is $5\cdot10^4+10976=60976$.
\end{proof}

\begin{definition}[Original masses at the refined positions]\label{def:refined_positions_original_masses}
With $D_{36}$ and selection $v=1$ of \DHLdef{def:boundary_cells_two_selections} put $P^{\rm o}_{\delta,\rho}:=m_*+R_1-C_{1,\delta}+\sum_a E_a$ and $L^{\rm o}_{\delta,\rho}:=G-P^{\rm o}_{\delta,\rho}$. Use \DHLdef{def:restricted_multipliers_choice_at_refined_position} on this selection.
\end{definition}

\begin{lemma}[Original mass comparison]\label{lem:restricted_multipliers_original_mass_comparison}
At the original masses $P^{\rm o}_{0,0}\ge.99658176171425342$ and $L^{\rm o}_{0,0}/B<1.12879022405921$.
\end{lemma}
\begin{proof}
Repeat the downward sums of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} with these lengths and prices. For the separate order contributions replace $v_{n4}$ by $v_{nj}$ throughout, keeping all $325$ positions. Write $c:=\lceil10^8\max_a g_a/U_a\rceil$, $s_r:=\sum_i\lfloor10^{21}E_{(i,r)}\rfloor$ and $s:=\sum_r s_r$. The factor $10^{21}$ applies here only to the final recoveries. The results are
\[
\begin{array}{cc|rrr}
 j&\rho&c&s_0&s\\ \hline
 2&0&81397120&5786405157748217157&6064704268091084159\\
 3&0&81450099&5799162593912854269&6078072202632540832\\
 4&0&81494654&5808367940721222174&6087727030738952026\\
 4&1&81494654&5589932657460706531&5864604333382985851
\end{array}
\]
For $j=4$ take $p_0:=99049403468351447$ and $p_1:=99049391845416349$ from \DLT{boundary_cells_two_ordinary_contributions}. The score in units of $10^{-17}$ is at least $p:=p_\delta+\lfloor s/10^4\rfloor$. For $\delta=\rho=0$ this gives $99658176171425342$. \DLT{finite_score_mass_check} bounds $10^{17}L^{\rm o}_{0,0}$ above by $2995936988728286$ and $10^{17}B$ below by $2654113160153627$. The integer difference for the ratio is
\[
\begin{aligned}
 &112879022405921\cdot2654113160153627-10^{14}\cdot2995936988728286\\
 &\qquad=2453595514425467>0.
\end{aligned}
\]
\end{proof}

\begin{definition}[Row images]\label{def:restricted_multipliers_row_images}
In case $4$ write $\mathcal Q^{\rm r}_\rho,\xi_a$ for \DHLdef{def:extended_shifts_signed_comparison} with \DHLdef{def:restricted_multipliers_refined_score}. Map the span of the profiles of each row isometrically and linearly into one real Hilbert space. Allow the row images to overlap.
\end{definition}

\begin{definition}[Local directions]\label{def:restricted_multipliers_local_directions}
In row $a$ let $\sigma$ be the image of $L_z$, $z:=z_a$, and $\tau$ the image of the chosen $\Phi_n$ or $R$ of \DHLdef{def:boundary_cells_tests_on_enlarged_union}. Put $m:=\langle\sigma,\tau\rangle$. For $\Phi_n$ set $\nu:=10^{-9}v_{n4}$, $w_{an}:=\tau/(\nu z)-\sigma$ and $h_{an}:=(1/z-m)/(\nu z)$.
\end{definition}

\begin{definition}[Product directions]\label{def:restricted_multipliers_product_directions}
For $R$ take $M$ of \DHLdef{def:restricted_multipliers_choice_at_refined_position} and put $w_{an}:=(zM\sigma-\tau)/(1-zM)$ and $h_{an}:=m/(1-zM)$. Use \DHLdef{def:signed_rows_row_vectors} for $Z_{an},Z_a,Z$ in both cases.
\end{definition}

\begin{lemma}[Local contribution]\label{lem:restricted_multipliers_local_contribution}
For every chosen direction, $2h_{an}-\|w_{an}\|^2\ge K_{an}$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:ordered_slices_all_short_levels} gives $\|\sigma\|^2=1/z$. For a listed choice,
\[
 2h_{an}-\|w_{an}\|^2=2/(\nu z^2)-\|\tau\|^2/(\nu z)^2-1/z\ge 1/(\nu z^2)-1/z,
\]
where the equality follows by cancellation of the two mixed terms and the inequality follows from Lemma~\ref{lem:restricted_multipliers_norm_after_cut}. For a product choice $\|\tau\|^2=m$ by \DLT{boundary_cells_one_variable_limits}. Now
\[
 2h_{an}-\|w_{an}\|^2=(m-zM^2)/(1-zM)^2\ge M/(1-zM),
\]
where the equality follows by expansion and the inequality follows from $m\ge M$ in the same lemma. In each case the right side is the selected coefficient.
\end{proof}

\begin{definition}[Signed remainder]\label{def:restricted_multipliers_signed_remainder}
Use the inner product of \DHLdef{def:signed_rows_quadratic_expression} and put $e_{an}:=\langle W,Z_{an}\rangle-\xi_a^2\Delta_{an}h_{an}$. Define $\mathcal R_\rho(W):=2\sum_{a,n}e_{an}-2\sum_{a<b}\langle Z_a,Z_b\rangle$.
\end{definition}

\begin{lemma}[Signed square]\label{lem:restricted_multipliers_signed_square}
For all $W$, $\mathcal Q^{\rm r}_\rho(W)\ge P^{\rm r}_\rho+\mathcal R_\rho(W)+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The denominators defining $\xi_a$ are positive by Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery}. In the notation of \DHLdef{def:restricted_multipliers_refined_score},
\[
 \mathcal Q^{\rm r}_\rho(W)-P^{\rm r}_\rho=\|W\|^2-\sum_a\xi_a^2g_a
\]
by the maximizing value in \DLT{numerical_bounds_row_optimization}. In a single row the increments are orthogonal in the variable $J$ by \DLT{short_group_projection_orthogonality_within_row}. Thus
\[
\begin{aligned}
 2\langle W,Z_a\rangle-\|Z_a\|^2
 &=2\sum_n e_{an}+\xi_a^2\sum_n\Delta_{an}(2h_{an}-\|w_{an}\|^2)\\
 &\ge 2\sum_n e_{an}+\xi_a^2\sum_n\Delta_{an}K_{an}\\
 &\ge 2\sum_n e_{an}+\xi_a^2g_a,
\end{aligned}
\]
where the first step uses the orthogonal increments of \DLT{short_group_projection_orthogonality_within_row}, the second uses Lemma~\ref{lem:restricted_multipliers_local_contribution} and the third uses Lemma~\ref{lem:restricted_multiplier_increment_contribution}. Sum over $a$ and expand $\|W-Z\|^2$. All terms between distinct rows remain in $\mathcal R_\rho(W)$.
\end{proof}

\begin{definition}[Refined tests at the revised prices]\label{def:restricted_multipliers_refined_tests_at_prices}
Take $v=1$ of \DHLdef{def:masses_two_choices_of_lengths_and_prices} and the $325$ positions of \DHLdef{def:restricted_multipliers_refined_positions}. Recompute the increments and recoveries at these lengths and prices. Put $P^\#_{\delta\rho}:=A_{1,\delta}+\sum_a E_a$ and $L^\#_{\delta\rho}:=G'-P^\#_{\delta\rho}$ for $\delta,\rho\in\{0,1\}$.
\end{definition}

\begin{lemma}[Recovery at the revised prices]\label{lem:restricted_multipliers_recovery_at_prices}
We have $g_a<.816U_a$ in every active row and $\sum_a E_a>.00604230215247753556$ at $\rho=0$.
\end{lemma}
\begin{proof}
Use the lengths of \DHLdef{def:masses_length_multipliers} and update the three secondary prices in order as in \DHLdef{def:masses_ordered_prices}. The sum of the new integer lengths is $295691076818073225900$ and the minimum is $5345$. All sets of indices are unchanged since the cutoffs are fixed and the lengths are positive. \DLT{masses_selection_bounds} supplies the bounds on the prices. In particular the positions, the ceilings of Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} and the masses $M_n^{[3]}(z_a)$ are the same for both price choices.

For each $J$ form the new $F_J$ before rounding $q_J F_J$ and $q_J/F_J$. Repeat the downward sums of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} with the new $U_a:=H_a/(1-z_a)$ throughout. With $c_r$ and $s_r$ as in that lemma the entries for the two endpoints are
\[
\begin{array}{c|rr|rr}
 r&c_r(0)&c_r(1)&s_r(0)&s_r(1)\\ \hline
0&78842083&78842083&57633962284185562041828772&55272588749979974934659951\\
1&78842083&78842083&1481768560573191900621112&1452227935869371380087925\\
2&78842083&78842083&837369170448018674480309&817919776484311550178653\\
3&79661840&79660346&246897462231725094224396&246861955931316939669701\\
4&79661840&79660346&11200152946018291159696&11198005951630805099819\\
5&79661840&79660346&124378906035230648566&124346719181144013577\\
6&81555924&81555924&192871782101300194695774&192859328018374831030232\\
7&81555924&81555924&18827733383504252736128&18826937283546191935210
\end{array}
\]
The largest ceiling is $81555924<81600000$. Put $s^\#_\rho:=\sum_r s_r(\rho)$. Direct addition gives
\[
 s^\#_0=60423021524775355680394753,\qquad s^\#_1=58012607036237707776675068.
\]
The true sum in units of $10^{-28}$ is at least $s^\#_\rho$ and less than $s^\#_\rho+10976$ by the rounding on each active row.
\end{proof}

\begin{definition}[Joint deficit]\label{def:restricted_multipliers_joint_deficit}
For $a_{1,\delta}$ of \DLT{masses_bounds_before_projection} and $s^\#_\rho$ of Lemma~\ref{lem:restricted_multipliers_recovery_at_prices} define $d^\#_{\delta\rho}:=10^{28}-10^4(a_{1,\delta}+4)-s^\#_\rho-10976$.
\end{definition}

\begin{lemma}[Score gain]\label{lem:joint_price_score_gain}
We have $d^\#_{\delta\rho}<10^{28}(1-P^\#_{\delta\rho})<d^\#_{\delta\rho}+60976$ and $P^\#_{00}-P^*_{1,0,0}>.00001426277718037411$.
\end{lemma}
\begin{proof}
The two base integers in \DLT{masses_bounds_before_projection} are
\[
 a_{1,0}=990839515427896593894708,\qquad a_{1,1}=990839407432228730853841.
\]
The base interval has width $5$ in units of $10^{-24}$. Add the recoveries in Lemma~\ref{lem:restricted_multipliers_recovery_at_prices} as in Lemma~\ref{lem:restricted_multipliers_radial_deficit}. In particular
\[
\begin{aligned}
 10^{28}(P^\#_{00}-P^*_{1,0,0})
 &> D_{1,0,0}-60976-(d^\#_{00}+60976)\\
 &=142627771803741142758557,
\end{aligned}
\]
where the inequality uses the two deficit intervals and the equality uses $D_{1,0,0}$ from \DLT{masses_finite_ratios} and $d^\#_{00}$ from \DHLdef{def:restricted_multipliers_joint_deficit}. Division by $10^{28}$ gives the gain.
\end{proof}

\begin{lemma}[Endpoints for the joint comparison]\label{lem:joint_price_ratio_endpoints}
For the $q$ below, $q<10^{20}(L^\#_{\delta\rho}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Let $b:=25946497296160978149240$. Since $L^\#_{\delta\rho}-B'=1-P^\#_{\delta\rho}$, Lemmas~\ref{lem:joint_price_score_gain} and~\ref{lem:radial_masses_budget} give, for $d:=d^\#_{\delta\rho}$,
\[
 \frac{d}{10^4(b+1)}<\frac{L^\#_{\delta\rho}}{B'}-1<\frac{d+60976}{10^4 b}.
\]
Take $q:=\lfloor10^{16}d/(b+1)\rfloor$. Substitution gives
\[
\begin{array}{cc|rr}
 \delta&\rho&d&q\\ \hline
 0&0&31181824196258705372474271&12017739365872842410\\
 1&0&31182904152937335781144271&12018155590331313033\\
 0&1&33592238684796353276193956&12946733542244498864\\
 1&1&33593318641474983684863956&12947149766702969487
\end{array}
\]
For comparison, the same operation on $d_0,d_1$ of Lemma~\ref{lem:restricted_multipliers_radial_deficit} gives $12022835480310850798$ and $12949337574684401718$. Over all six choices the two minima are
\[
\begin{aligned}
 \min(10^{20}d-10^4q(b+1))&=116336638934038447906330000,\\
 \min(10^4(q+1)b-10^{20}(d+60976))&=2470267255127952427600000.
\end{aligned}
\]
Both are positive, proving strict separation at both endpoints.
\end{proof}

\begin{definition}[Quadratic form at the revised prices]\label{def:restricted_multipliers_quadratic_form_at_prices}
Write $\mathcal Q^\#_{\delta\rho}$ for the form in \DHLdef{def:extended_shifts_signed_comparison} with $m'_*,C_{1,\delta}$ and the data of \DHLdef{def:restricted_multipliers_refined_tests_at_prices}. Use these same data and inner product weights in Definitions~\ref{def:restricted_multipliers_row_images}--\ref{def:restricted_multipliers_signed_remainder}. Denote the remainder by $\mathcal R^\#_\rho(W)$.
\end{definition}

\begin{lemma}[Signed comparison at the revised prices]\label{lem:restricted_multipliers_signed_comparison_at_prices}
For every $W$, $\mathcal Q^\#_{\delta\rho}(W)\ge P^\#_{\delta\rho}+\mathcal R^\#_\rho(W)+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The short and exterior terms in the row identity of Lemma~\ref{lem:restricted_multipliers_signed_square} now sum to $A_{1,\delta}$ before recovery. Lemma~\ref{lem:restricted_multipliers_recovery_at_prices} gives positivity of each denominator. The sets are unchanged and the inner product uses the new positive masses $q_J F_J$. Hence the differences are again orthogonal within each row by \DLT{short_group_projection_orthogonality_within_row}. The coefficients in Lemma~\ref{lem:restricted_multipliers_local_contribution} depend only on the tests and $z_a$. The rounding in Lemma~\ref{lem:restricted_multiplier_increment_contribution} applies to the recomputed increments. Consequently the expansion in Lemma~\ref{lem:restricted_multipliers_signed_square} gives the result with the new weights, retaining every cross term.
\end{proof}

\begin{definition}[First eight parents]\label{def:five_factor_slices_first_eight_parents}
For $2\le n\le54$ write $r$ for the original row of the parent in \DHLdef{def:restricted_multipliers_integer_thresholds}. Use $b,u,c,l,T$ for its five cutoffs $b_r,u_r,c_r,l_r,t_r$ in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Reserve $t_n$ for the cut on $\Phi_n$.
\end{definition}

\begin{lemma}[Five coordinates]\label{lem:five_factor_coordinates}
There are no contributions to $\|\Phi_n\|_{[1]}^2$ above order five. At order five every pair on its support has sum below $t_n$.
\end{lemma}
\begin{proof}
In these eight rows $3b\ge u\ge t_n$ by substitution and Lemma~\ref{lem:restricted_multipliers_support_of_deduction}. Every coordinate on the composite support is at least $b$. With six or more coordinates a triple and its complement both have size at least $3b$. With five coordinates the complement of every pair has size at least $3b$. In each case no partition into two blocks of sizes at least $t_n$ survives. In particular at order five the singleton sizes are below $t_n$ as well.
\end{proof}

\begin{definition}[Fraction on a five-coordinate slice]\label{def:five_coordinate_slice_fraction}
For $k=1,2,3,4$ take $0<\xi_i<1$ with $\sum_{i=1}^5\xi_i=k$. Write $F_k(y)$ for the fraction in the first four coordinates satisfying $\xi_4+\xi_5<y$. Put $(V_1,V_2,V_3,V_4):=(1,11,11,1)$.
\end{definition}

\begin{lemma}[Pair integral]\label{lem:five_factor_slices_pair_integral}
The fraction $F_k(y)$ is piecewise polynomial of degree at most four, with rational coefficients and integral breakpoints.
\end{lemma}
\begin{proof}
For $0\le i\le2$, $0\le j\le3$ put $h:=k-i-j$ locally. For $h>0$ set $w:=\min(h,\max(0,y-i))$. Then
\[
 V_k F_k(y)=\sum_{i,j:\,h>0}(-1)^{i+j}\binom2i\binom3j(6h^2w^2-8hw^3+3w^4).
\]
Indeed, first remove the five upper bounds by inclusion and exclusion. Translate $i$ of the last two coordinates and $j$ of the first three down by one. This leaves a positive simplex of sum $h$ with the last two coordinates of sum less than $y-i$. Terms with $h\le0$ have zero volume. For a fixed sum $v$ of the last pair its first entry has an interval of length $v$. The first three entries have slice area $(h-v)^2/2$. The change from the two pair entries to their sum and first entry has determinant of absolute value one. Integrating this cubic gives the translated volume
\[
 [h^2v^2/4-hv^3/3+v^4/8]_{v=0}^{v=w}=(6h^2w^2-8hw^3+3w^4)/24.
\]
The full cube slice has volume $V_k/24$ by \DLT{factorization_weights_squared_norms}. Dividing gives the formula. Boundaries have zero measure.
\end{proof}

\begin{definition}[Five-factor cells]\label{def:five_factor_cells}
Put $N:=2000$ and $N\alpha_i=a_i+\xi_i$ with $Nb\le a_1\le\cdots\le a_5$, $\sum_i a_i=N-k$. Let $s:=a_4+a_5$ and $d_a$ be the product of the tie factorials. Use the whole fractional slice before ordering within ties.
\end{definition}

\begin{definition}[Admissible pair floors]\label{def:five_factor_slices_admissible_pair_floors}
Give each singleton its floor $a_i$. For pair $i,j$ allow integer floors from $a_i+a_j+\max(0,k-3)$ to $\min(Nu-1,a_i+a_j+\min(2,k)-1)$. Discard the cell if any such range is empty.
\end{definition}

\begin{definition}[Magnitude on a cell]\label{def:five_factor_slices_magnitude_on_cell}
For each partition take the smallest and largest possible weight in units of $10^{-5}$ by the rule below. Subtract all these intervals from $10^5$ by interval arithmetic. Write $C(a)$ for the larger absolute endpoint.
\end{definition}

\begin{lemma}[Partition bounds]\label{lem:five_factor_slices_partition_bounds}
The rule below gives $10^5|\Phi_n|\le C(a)$ almost everywhere on every retained cell.
\end{lemma}
\begin{proof}
Use the coefficients of $A_{36\mathrm b}$ from Definition~\ref{def:quadratic_exterior_price_comparison}. Take floors in units of $1/N$. Each actual pair floor belongs to its prescribed range on the support. Indeed the two fractions sum to more than $\max(0,k-3)$ and less than $\min(2,k)$. \DLT{five_factor_coordinates} gives the upper cutoff. The smaller side of a bipartition is a singleton or a pair. For each of these five singletons and ten pairs take the extreme values of $f_r$ over its allowed floors, converting a floor $j$ to bin $\lfloor j/20\rfloor$.

For each of the ten partitions into two singletons and a triple, the triple has size greater than $1-u$ and hence greater than $c$. On sorted singleton floors $x\le y$ use $g_r$ at their bins exactly when $x<NT$ and $y<2Nb$, and use zero otherwise. For the fifteen partitions into a singleton and two pairs, the singleton is smallest. In fact it is below $u-b\le 2b$, whereas the pairs have sizes at least $2b$. Sort the pair floors as $y\le z$ and write $x$ for the singleton floor. Use $g_r$ at the bins of $x,y$ when $x<Nl$ and $z<Nc$, and zero otherwise. Here the second test of \DHLdef{def:factorization_weights_two_and_three_blocks} cannot hold.

Take the extrema for each partition separately, allowing the two pair floors to range independently. The cutoffs have integral scaled values, and sorting commutes with taking floors. This includes every actual value of the multiplier on the support. Off the support the value is zero.
\end{proof}

\begin{definition}[Cell sums at order five]\label{def:five_factor_cell_sums}
Let $J_{rks}$ be the sum over the retained cells of row $r$ at $k,s$ of $\lceil 10^7NV_k C(a)^2/(24d_a\prod_i(a_i+{\bf1}_{i>5-k}))\rceil$. Set $Y_n:=\sum_{k,s} J_{rks}F_k(Nt_n-s)$.
\end{definition}

\begin{lemma}[Partial cells]\label{lem:five_factor_slices_partial_cells}
The order-five contribution to $\|\Phi_n\|_{[1]}^2$ is at most $10^{-17}Y_n$.
\end{lemma}
\begin{proof}
On the unordered slice the product density is $N/\prod_i(a_i+\xi_i)$. Its denominator is at least $\prod_i(a_i+{\bf1}_{i>5-k})$ by the vertex argument of \DLT{factorization_weights_squared_norms}. The actual integrand is invariant under permutations within ties. Thus its ordered integral is the unordered integral divided by $d_a$. Before this division we may bound the support by the single condition $\xi_4+\xi_5<Nt_n-s$ from \DLT{five_factor_coordinates}. It holds for the two fixed indices even inside a tie, since every pair must pass the cut.

Multiply the volume $V_k/24$ by the fraction of \DLT{five_factor_slices_pair_integral} and the density bound. By \DLT{five_factor_slices_partition_bounds} the square of the multiplier is at most $10^{-10}C(a)^2$. Rounding the coefficient up before multiplying by the nonnegative fraction proves the result.
\end{proof}

\begin{definition}[Orders two through four]\label{def:five_factor_slices_orders_two_through_four}
For $p=2,3,4$ use meshes $40000,10000,2000$, respectively. Let $I_r$ be the sum of the upper bounds in \DLT{factorization_weights_squared_norms} on these orders for the uncut parent, rounding up per region at scale $10^{17}$.
\end{definition}

\begin{definition}[Combined ceiling]\label{def:five_factor_slices_combined_ceiling}
For $2\le n\le54$ put $v_n^+:=10^9+\lceil10^{-8}(I_r+Y_n-\sum_{p=2}^4 A_{pn})\rceil$, with $A_{pn}$ of \DHLdef{def:restricted_multiplier_deduction_by_order}. For $55\le n\le260$ keep $v_n^+:=v_{n4}$.
\end{definition}

\begin{lemma}[Combined norm]\label{lem:five_factor_slices_combined_norm}
We have $10^9\|\Phi_n\|_{[1]}^2\le v_n^+$ throughout $2\le n\le260$.
\end{lemma}
\begin{proof}
For $n\le54$ the uncut integral on orders two through four is at most $10^{-17}I_r$. The integral removed on these same orders is at least $10^{-17}\sum_{p=2}^4 A_{pn}$ by the proof of Lemma~\ref{lem:restricted_multipliers_norm_after_cut}. These two bounds concern integrals on the same domains, so the two meshes need not coincide. Add the fifth order only once, with the cut already imposed in \DLT{five_factor_slices_partial_cells}. Higher orders vanish by \DLT{five_factor_coordinates}. The prime atom contributes one. Taking the ceiling proves the bound. For larger $n$ apply Lemma~\ref{lem:restricted_multipliers_norm_after_cut} directly.
\end{proof}

\begin{lemma}[Strict improvements at all early positions]\label{lem:five_factor_early_position_gains}
For $2\le n\le54$ we have $279184\le v_{n4}-v_n^+\le1463466$.
\end{lemma}
\begin{proof}
For $I_r$ enumerate the cells in \DLT{factorization_weights_squared_norms}. At orders two and three all proper block floors are singleton or complementary floors. At order four use Lemma~\ref{lem:restricted_multipliers_simplex_regions}. On a surviving region of volume $V$ in the fractional coordinates the summand is
\[
 \lceil 10^7 D V (10^5\Psi_m)^2/(d_a\prod_i(a_i+{\bf1}_{i>p-k}))\rceil,
\]
where $D$ is the mesh of \DHLdef{def:five_factor_slices_orders_two_through_four} and $k$ is the sum of the fractions. At each step start a bin at the preceding bin or $Db$ for the first one. End at the integer part of the remaining average and fix the final bin by the sum.

For $J_{rks}$ run $k$ from one to four and $s$ from $\lceil2(N-k)/5\rceil$ to $Nu-1-\max(0,k-3)$. The first endpoint follows from the mean of the two largest bins and the last from \DHLdef{def:five_factor_slices_admissible_pair_floors}. Put $q:=N-k-s$. Run $a_4$ from $\lceil q/3\rceil$ to $\lfloor s/2\rfloor$ and put $a_5:=s-a_4$. Use
\[
 \max(Nb,q-2a_4)\le a_1\le\lfloor q/3\rfloor,\qquad
 \max(a_1,q-a_1-a_4)\le a_2\le\lfloor(q-a_1)/2\rfloor.
\]
Then $a_3:=q-a_1-a_2$. These are exactly the ordering constraints with fixed $s$. Accumulate \DHLdef{def:five_factor_cell_sums} after applying \DLT{five_factor_slices_partition_bounds}. For $r=1$ the four sums over $s$ in order of $k$ are
\[
 10837745450416,\quad124574210704420,\quad129905172237984,\quad10975438474150.
\]
For each parent position $m$ write $J_r:=\sum_{k,s}J_{rks}$ and $Z_r:=\sum_{n:m(n)=m}\lceil Y_n\rceil$. The latter ceiling is only for checking the sum. Retain the rational $Y_n$ from \DLT{five_factor_slices_pair_integral} through the final rounding. Substitution gives
\[
\begin{array}{rr|rrrr}
 r&m&I_r&J_r&Z_r&v_m^+\\ \hline
1&5&12940444892814047&276292566866970&983492769571718&1131613919\\
6&9&13794145620219682&277381081132266&1010310528185367&1140504866\\
12&12&14495513325225406&300607635641596&820449343860989&1147451336\\
19&19&15461850163846560&332885759329044&2023241074367185&1157473840\\
26&26&16352711827993111&354985364664834&2161669507391650&1166637723\\
36&36&18067314054406687&417741620431164&3485799222451677&1184111258\\
45&47&19577357212995813&418967312438050&3984559258953340&1199649682\\
54&54&21664348231528025&356556157911980&2294122697991779&1220017809
\end{array}
\]
The sums of $v_n^+$ and $nv_n^+$ through $54$ are $62244596604$ and $1763905042843$. The first value is $v_2^+=1129944618$. Subtraction from the corresponding outputs in Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} gives the stated extrema.
\end{proof}

\begin{definition}[Five-factor comparison]\label{def:five_factor_comparison}
In \DHLdef{def:restricted_multipliers_refined_tests_at_prices} use $v_n^+$ instead of $v_{n4}$ in \DHLdef{def:restricted_multipliers_choice_at_refined_position}. Recompute $K_{an},g_a,E_a$ and put $P^{(5)}_{\delta\rho}:=A_{1,\delta}+\sum_a E_a$, $L^{(5)}_{\delta\rho}:=G'-P^{(5)}_{\delta\rho}$.
\end{definition}

\begin{lemma}[Group recoveries]\label{lem:five_factor_slices_group_recoveries}
For either endpoint choice $g_a<.817U_a$ on all active rows. At $\rho=0$ we have $\sum_a E_a>.00604854723410934441$.
\end{lemma}
\begin{proof}
Use the same $10976$ rows and the same projections as in Lemma~\ref{lem:restricted_multipliers_recovery_at_prices}. For each row use the new ceiling of \DLT{five_factor_early_position_gains} at the first $53$ positions. These all precede the first product option. Each coefficient there increases by
\[
 \frac{10^9(v_{n4}-v_n^+)}{z_a^2 v_n^+v_{n4}}.
\]
Multiply the updated coefficient by the positive part of the lower difference in Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} before rounding down at $27$ places. Retain the other $272$ products. Sum and recompute the recovery on the whole row. The ceilings $c_r(\rho)$ and sums $s_r(\rho)$ of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} now have values
\[
\begin{array}{c|rr|rr}
 r&c_r(0)&c_r(1)&s_r(0)&s_r(1)\\ \hline
0&78944260&78944260&57693509055164453670160227&55330876674794065382075198\\
1&78944260&78944260&1483239807848016646489214&1453673415815083931109856\\
2&78944260&78944260&838251825732493862663216&818784023189808084814166\\
3&79758383&79756889&247219844969700035493212&247184272184215893015364\\
4&79758383&79756889&11215598746431769068935&11213447727617073306919\\
5&79758383&79756889&124562008685615099574&124529761427238998849\\
6&81643933&81643933&193066316451948709934663&193053840004556876184640\\
7&81643933&81643933&18845330171714106346069&18844532649475353264293
\end{array}
\]
The largest ceiling is $81643933$. The sums $s^{(5)}_\rho:=\sum_r s_r(\rho)$ for $\rho=0,1$ are
\[
 60485472341093444415255110,\qquad 58073754736126249832769285.
\]
Rounding down once per recovery gives $s^{(5)}_\rho\le10^{28}\sum_a E_a<s^{(5)}_\rho+10976$.
\end{proof}

\begin{definition}[Five-factor deficit]\label{def:five_factor_deficit}
For $a_{1,\delta}$ in \DLT{masses_bounds_before_projection} set $d^{(5)}_{\delta\rho}:=10^{28}-10^4(a_{1,\delta}+4)-s^{(5)}_\rho-10976$.
\end{definition}

\begin{lemma}[Five-factor gain]\label{lem:five_factor_gain}
We have $P^{(5)}_{00}>.9968880626620059383362325110$ and $P^{(5)}_{00}-P^\#_{00}>.00000624508163180887$.
\end{lemma}
\begin{proof}
For $d:=d^{(5)}_{\delta\rho}$ we have
\[
 d<10^{28}(1-P^{(5)}_{\delta\rho})<d+60976.
\]
Indeed, add the interval of \DLT{five_factor_slices_group_recoveries} to the base interval of \DLT{masses_bounds_before_projection}. The total width is $10976+5\cdot10^4$. Substitution gives $d^{(5)}_{00}=31119373379940616637613914$, yielding the first assertion. For the second,
\[
\begin{aligned}
 10^{28}(P^{(5)}_{00}-P^\#_{00})
 &> d^\#_{00}-(d^{(5)}_{00}+60976)\\
 &=62450816318088734799381,
\end{aligned}
\]
where the inequality compares the deficit above with \DLT{joint_price_score_gain} and the equality uses the two integer deficits. Divide by $10^{28}$.
\end{proof}

\begin{lemma}[Five-factor ratios]\label{lem:five_factor_ratios}
For the integers $q$ below, $q<10^{20}(L^{(5)}_{\delta\rho}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Take $b:=25946497296160978149240$ and $d:=d^{(5)}_{\delta\rho}$. The excess over one is $(1-P^{(5)}_{\delta\rho})/B'$. The interval in the proof of \DLT{five_factor_gain} and Lemma~\ref{lem:radial_masses_budget} give strict endpoints $d/(10^4(b+1))$ and $(d+60976)/(10^4b)$. For $q:=\lfloor10^{16}d/(b+1)\rfloor$ the values are
\[
\begin{array}{cc|rr}
 \delta&\rho&d&q\\ \hline
 0&0&31119373379940616637613914&11993670291883680526\\
 1&0&31120453336619247046283914&11994086516342151149\\
 0&1&33531090984907811220099739&12923166700373480914\\
 1&1&33532170941586441628769739&12923582924831951537
\end{array}
\]
Cross multiplication gives the positive minima
\[
\begin{aligned}
 \min(10^{20}d-10^4q(b+1))&=152501543029172983720910000,\\
 \min(10^4(q+1)b-10^{20}(d+60976))&=72940764144731617546000000.
\end{aligned}
\]
This proves both strict inequalities.
\end{proof}

\begin{definition}[Five-factor signed form]\label{def:five_factor_signed_form}
Use \DHLdef{def:restricted_multipliers_quadratic_form_at_prices} with the data of \DHLdef{def:five_factor_comparison}. On the listed choices put $\nu:=10^{-9}v_n^+$ in \DHLdef{def:restricted_multipliers_local_directions}. Write $\mathcal Q^{(5)}_{\delta\rho}$ and $\mathcal R^{(5)}_\rho$ for the resulting form and remainder.
\end{definition}

\begin{lemma}[Five-factor signed inequality]\label{lem:five_factor_signed_inequality}
For every $W$, $\mathcal Q^{(5)}_{\delta\rho}(W)\ge P^{(5)}_{\delta\rho}+\mathcal R^{(5)}_\rho(W)+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The tests are unchanged. \DLT{five_factor_slices_combined_norm} supplies $\|\tau\|^2\le\nu$ in the listed calculation of Lemma~\ref{lem:restricted_multipliers_local_contribution}. Thus the same local inequality holds with the increased coefficient. Orthogonality within rows is unchanged because all degree sets and prices are fixed. The lower rounding in Lemma~\ref{lem:restricted_multiplier_increment_contribution} still applies and \DLT{five_factor_slices_group_recoveries} gives $g_a<U_a$. Repeat the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_comparison_at_prices} with the new $\xi_a,w_{an},h_{an}$ and $Z$. No terms between distinct rows are dropped.
\end{proof}

\begin{definition}[Five factors at the new endpoints]\label{def:five_factor_endpoint_data}
Use \DHLdef{def:extra_degree_finite_score} with $K_{an}$ from \DHLdef{def:five_factor_comparison}. Write $g_a^+,E_a^+$ for the resulting row quantities. Set $P_+:=\widetilde A+\sum_a E_a^+$ and $L_+:=G'-P_+$.
\end{definition}

\begin{lemma}[Recovery at the new endpoints]\label{lem:five_factor_endpoint_recovery}
We have $0\le g_a^+<.817U_a$ and $g_a^+\le\sum_n K_{an}\widetilde\Delta_{an}$ on every active row.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:extra_degree_bound} gives nesting and containment. \DLT{five_factor_slices_combined_norm} supplies the norm ceilings $10^{-9}v_n^+$ for the first $259$ tests. Thus Lemma~\ref{lem:restricted_multiplier_increment_contribution} applies with the new sets and coefficients.

For the numerical bound, sum the two rounded weights of Lemma~\ref{lem:extra_degree_recovery} over $J$ with $\widetilde f_{Jr}\ge i-n$, using the original $T_{rj0}$ in the subtraction defining $\widetilde f_{Jr}$. Retain its initial $w$ and update $w$ after every position, even when the contribution vanishes. In its summand use $10^9/(v_n^+z_a^2)-1/z_a$ through $260$, taking the maximum with the product coefficient from $230$ to $260$. Above $260$ use only the product coefficient. For $c_r:=\lceil10^8\max_i g_a^+/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}E_a^+\rfloor$ this gives
\[
\begin{array}{c|r|r|r}
 r&\text{rows}&c_r&s_r\\ \hline
0&1523&78944260&57390099324399305658930260\\
1&1523&78944260&1477064463515383255714208\\
2&1523&78944260&834281493970973029904413\\
3&1287&79758383&247219844969700035493212\\
4&1287&79758383&11215598746431769068935\\
5&1287&79758383&124562008685615099574\\
6&1273&81643933&192236640939817213024914\\
7&1273&81643933&18776853253137130329793
\end{array}
\]
Thus $\max_r c_r=81643933$. We obtain $s_+:=\sum_r s_r=60171018781803433707565309$.
\end{proof}

\begin{lemma}[Combined deficit]\label{lem:five_factor_endpoints_combined_deficit}
For $d_+:=30831396374567686701643715$, $d_+<10^{28}(1-P_+)<d_++60976$.
\end{lemma}
\begin{proof}
There are $10976$ floors in $s_+$, each losing less than one. Adding the interval in Lemma~\ref{lem:extra_degree_contribution_before_projection} gives
\[
 10^4(a_*-1)+s_+<10^{28}P_+<10^4(a_*+4)+s_++10976.
\]
Subtracting the upper endpoint from $10^{28}$ gives $d_+$. The width is $60976$. In particular, $P_+>.9969168603625432313298295309$. Comparing with Lemma~\ref{lem:extra_degree_deficit} gives
\[
 10^{28}(P_+-\widetilde P)>d_*-d_+-60976=61220648903377098249990.
\]
\end{proof}

\begin{lemma}[Combined ratio]\label{lem:five_factor_endpoints_combined_ratio}
For $q_+:=11882681512902889631$ we have $q_+<10^{20}(L_+/B'-1)<q_++1$.
\end{lemma}
\begin{proof}
Write $b:=25946497296160978149240$. Lemma~\ref{lem:radial_masses_budget} bounds $10^{24}B'$ strictly between $b$ and $b+1$. Since $L_+-B'=1-P_+$, the two endpoint checks for \DLT{five_factor_endpoints_combined_deficit} are
\[
\begin{aligned}
10^{20}d_+-10^4q_+(b+1)&=171418591898407305799290000,\\
10^4(q_++1)b-10^{20}(d_++60976)&=81829954248073446796800000.
\end{aligned}
\]
Both are positive, proving the bounds.
\end{proof}

\begin{definition}[Signed form at the new endpoints]\label{def:five_factor_endpoint_signed_form}
Use \DHLdef{def:extra_degree_signed_comparison} with the row data of \DHLdef{def:five_factor_endpoint_data} and the local directions of \DHLdef{def:five_factor_signed_form}. Write $\mathcal Q_+,\mathcal R_+,Z_+$ for the form, remainder and sum of row images.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:five_factor_endpoint_signed_comparison}
For every $W$, $\mathcal Q_+(W)\ge P_++\mathcal R_+(W)+\|W-Z_+\|^2$.
\end{lemma}
\begin{proof}
The local estimate in \DLT{five_factor_signed_inequality} depends only on the chosen test and its norm bound. The new sets give orthogonal differences within each row by \DLT{short_group_projection_orthogonality_within_row}. \DLT{five_factor_endpoint_recovery} gives the lower rounding and positivity of the denominators in Lemma~\ref{lem:restricted_multipliers_signed_square}. Expanding the square as in Lemma~\ref{lem:restricted_multipliers_signed_comparison_at_prices} with base $\widetilde A$ now gives the assertion, including every term between distinct rows.
\end{proof}

\begin{definition}[All integer shifts]\label{def:all_integer_shifts}
Use $v=1$ in \DHLdef{def:extended_short_interval_comparison}. For $2\le n\le552$ put $t_n:=\max(.42,.41968+4hn)$, including $(2.22011+12hn)/5$ in the maximum for $n>260$. Let $s$ be the largest smaller block sum, with $s:=0$ at the prime atom.
\end{definition}

\begin{definition}[Complementary profiles]\label{def:integer_shifts_complementary_profiles}
At $z:=z_a$ put $R_n:=L_z\mathbf1_{s\ge t_n}$, $H_n:=L_z-R_n$ and $m_n:=\|R_n\|_{[1]}^2$. Use $\widetilde S_{an}$ of \DHLdef{def:extra_degree_projection_sets} at every integer shift in \DHLdef{def:all_integer_shifts}.
\end{definition}

\begin{lemma}[Support]\label{lem:integer_shifts_support}
The sets increase and contain $A_a$. On the support of $R_n$ we have $s\ge .41968+4hn$ and, for $n>260$, $5s\ge2.22011+12hn$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:extended_short_intervals_endpoint_preservation} gives $b^\circ_{Jr}\le\widetilde f_{Jr}+1$. Membership is determined by $i\le\widetilde f_{Jr}+n$, so it persists and holds on the initial set. The argument of Lemma~\ref{lem:extra_degree_bound} gives $i+l\le T_{rj0}+n$ for every exterior degree in that lemma, also at the inserted positions. The block inequalities follow from $s\ge t_n$ before rounding to a band.
\end{proof}

\begin{definition}[Central factors]\label{def:integer_shifts_central_factors}
For $.42\le t<1/2$ put $y:=1-2t$, $B_t:=\{\alpha:\alpha_i\in[t,1-t]\text{ for some }i\}$ and $I_t:=\int_{u,v\ge t,\ u+v\le1}(1-u-v)\,\mathrm d u\,\mathrm d v/(uv)$.
\end{definition}

\begin{lemma}[Mass at all orders]\label{lem:integer_shifts_mass_at_all_orders}
We have $\|\mathbf1_{B_t}L_z\|_{[1]}^2=(1/z-1)\log((1-t)/t)-I_t/(2z^2)$.
\end{lemma}
\begin{proof}
Every active $z$ satisfies $.28<z\le.4149$. Count one distinguished entry $u\in[t,1-t]$. Before ordering a list of length $p$, the density has divisor $p!$. The $p$ choices leave divisor $(p-1)!$ on the remaining slice at total $1-u$, with factor $\mathrm d u/u$. For a single remaining entry the density is $1/(1-u)$ as in \DHLdef{def:ordered_slices}. The integrands are nonnegative, so we may sum over orders first.

No subset containing $u$ contributes to the lift since $u>z$. On the remaining slice $1-u\ge t>z$, the lift is the image of $\mathbf1_{[0,z]}/z$ under \DHLdef{def:ordered_slices_subset_differences}. Its squared integral is $1/z$ by Lemma~\ref{lem:ordered_slices_isometry_on_slice}. The mass with multiplicity is therefore $z^{-1}\log((1-t)/t)$.

At most two entries can be distinguished. For order two both qualify together and $L_z=1$. Subtract one copy of $\int_t^{1/2}\mathrm d u/(u(1-u))=\log((1-t)/t)$. With two distinguished entries $u,v$ and a nonempty remainder, its total $c:=1-u-v$ satisfies $0<c\le y<z$. On this remainder the positive part in the lift is affine on all subset sums. Its alternating sum vanishes for at least two remaining entries by cancellation of the constant and linear terms. For one entry the lift is $c/z$. The density contributes $1/c$ and the unordered pair contributes a divisor $2$. This subtracts exactly $I_t/(2z^2)$.
\end{proof}

\begin{definition}[Rational endpoints]\label{def:integer_shifts_rational_endpoints}
Write $[u]_d^-:=10^{-d}\lfloor10^d u\rfloor$ and $[u]_d^+:=-[-u]_d^-$. Set $J_t:=[2\sum_{j=0}^{12}y^{2j+1}/(2j+1)]_{32}^-$ and $D_t:=[\sum_{j=0}^{20}(-1)^j y^{j+3}\sum_{i=0}^j i!(j-i)!/(t^{j+2}(j+3)!)]_{32}^+$.
\end{definition}

\begin{lemma}[Rational mass]\label{lem:integer_shifts_rational_mass}
The number $C_t(z):=[(1/z-1)J_t-D_t/(2z^2)]_{27}^-$ is at most $\|\mathbf1_{B_t}L_z\|_{[1]}^2$.
\end{lemma}
\begin{proof}
Integrating the first thirteen terms of $2/(1-x^2)$ on $[0,y]$ bounds $\log((1+y)/(1-y))$ below by $J_t$. In $I_t$ write $u:=t+a$, $v:=t+b$. For $a,b\ge0$ the function $1/((t+ra)(t+rb))$ has a nonpositive derivative of order $21$ on $0\le r\le1$ by the product rule. Its Taylor polynomial at zero of degree $20$ thus bounds its value at one from above. The coefficient of $r^j$ is $(-1)^j\sum_{i=0}^j a^i b^{j-i}/t^{j+2}$. Two integrations give
\[
 \int_{a,b\ge0,\ a+b\le y} a^i b^{j-i}(y-a-b)\,\mathrm d a\,\mathrm d b
 =\frac{i!(j-i)!}{(j+3)!}y^{j+3}.
\]
Thus $I_t\le D_t$. The signs in \DLT{integer_shifts_mass_at_all_orders} justify both roundings.
\end{proof}

\begin{definition}[Cells outside the central factors]\label{def:integer_shifts_cells_outside_central_factors}
For $230\le n\le552$ and $4\le p\le11$ use \DHLdef{def:additional_boundary_cells}. Require $a_p+1\le Nt_n$. For a block $A$ write $j:=|A|$, $x:=\sum_{i\in A}a_i$, $l_A:=x+\max(0,l+j-p)$ and $u_A:=x+\min(l,j)$.
\end{definition}

\begin{definition}[Direct lower sum]\label{def:integer_shifts_direct_lower_sum}
Keep a cell once if some nonempty proper block satisfies $Nt_n\le l_A$ and $u_A\le N(1-t_n)$. Let $F_{pn}$ be the sum of the bounds in \DLT{integrated_cell_bound} on these cells. Set $B_n^*:=C_{t_n}(z)+\sum_{p=4}^{11}[F_{pn}]_{27}^-$ for $n\ge230$ and $B_n^*:=0$ otherwise.
\end{definition}

\begin{lemma}[Disjoint contributions]\label{lem:integer_shifts_disjoint_contributions}
We have $B_n^*\le m_n$ for every shift.
\end{lemma}
\begin{proof}
A central factor gives a partition by itself. In a retained cell every entry is strictly below $t_n$ off the boundary. The sum of the fractional parts on $A$ is between $\max(0,l+j-p)$ and $\min(l,j)$ since their total is $l$. Thus its block sum lies in $[t_n,1-t_n]$. These cells are disjoint from $B_{t_n}$ and from one another up to null sets. Lemmas~\ref{lem:integer_shifts_rational_mass} and~\ref{lem:integrated_cell_bound} now give the bound. The same signed bounds hold at every active level by the argument of Lemma~\ref{lem:group_integrals_disjoint_lower_sums}. Bins starting at zero cause no extra restriction in the latter proof since the fractional coordinates are positive almost everywhere and the full squared norm is finite by Lemma~\ref{lem:ordered_slices_all_short_levels}.
\end{proof}

\begin{lemma}[Comparison of product masses]\label{lem:integer_shifts_comparison_of_product_masses}
For $230\le n\le552$ on the active levels, $B_n^*-M_n^{[3]}(z)\ge .000713760233481047560355517$.
\end{lemma}
\begin{proof}
The following integer calculation gives the minimum. For each $p$ and $1\le l<p$ enumerate nondecreasing nonnegative bins of sum $N-l$. With $q$ bins left and residual sum $r$, take the next bin from the preceding value (initially zero) through $\lfloor r/q\rfloor$, fixing the last bin by the sum. For each list compute
\[
 b:=\max_{\varnothing\ne A\subseteq\{1,\ldots,p-1\}}\min(l_A,N-u_A).
\]
Complementation gives the same minimum. Take all $n$ from $230$ through $552$ with $a_p+1\le Nt_n\le b$. At shifts $230,261,510$ the numbers of cells before testing the sign are
\[
\begin{array}{c|rrr}
p&230&261&510\\ \hline
4&2326896&2013378&536408\\
5&17885105&16948390&4317258\\
6&14636888&14509346&4242321\\
7&31246050&31650429&13655630\\
8&58985635&59918165&0\\
9&37961630&38649672&0\\
10&13912786&14103381&0\\
11&5072445&5098087&0
\end{array}
\]
For each grid interval meeting the active levels take $w_0,w_1$ to be the two endpoint values of $W$ on that interval in \DHLdef{def:integration_cell_weight}, using its sign choice throughout. Form three sums of $A_a$ times $w_0^2,w_0w_1,w_1^2$, respectively. One may enter each triple at the largest retained shift, subtract it immediately below the smallest retained shift and sum downwards, since $t_n$ is nondecreasing. For $x:=pNz-\lfloor pNz\rfloor$ these sums give
\[
 F_{pn}=((1-x)^2 S_0+2x(1-x)S_1+x^2 S_2)/z^2
\]
by affine interpolation before squaring. Round only after this addition. At $z=.3434$, $10^{27}B_{230}^*=554039936482115529391078272$.

Take each distinct $z_a$ once over $5646\le i\le\max_J b^\circ_{Jr}$ in each group, removing repetitions also across groups. This gives $3218$ levels. Summing $10^{27}B_n^*$ over these levels and the $323$ shifts gives $306135376658711435928840518170142$. Subtract $10^{27}M_n^{[3]}(z)$ of \DHLdef{def:boundary_cells_mass_of_extension} before minimizing over the same pairs. The least difference is $713760233481047560355517$, attained at $z=.4149$, $n=357$.
\end{proof}

\begin{definition}[Successive lower sums]\label{def:integer_shifts_successive_lower_sums}
Set $M_{552}^*:=B_{552}^*$. For $n$ decreasing from $551$ to $2$, let $u_n:=(t_{n+1}-t_n)/(2-t_n-t_{n+1})$ and $M_n^*:=\max(B_n^*,M_{n+1}^*+[2u_n/z]_{27}^-)$.
\end{definition}

\begin{lemma}[An additional disjoint interval]\label{lem:integer_shifts_additional_disjoint_interval}
We have $M_n^*\le m_n$ for all $551$ shifts.
\end{lemma}
\begin{proof}
For an entry $u\in(1-t_{n+1},1-t_n]$ the other entries total $1-u\in[t_n,t_{n+1})$. Such an entry is unique and $s=1-u$ since the smaller block of any partition omits $u$. This part of $R_n$ is disjoint from $R_{n+1}$. Its squared mass is
\[
 \frac1z\log\frac{1-t_n}{1-t_{n+1}}
 =\frac1z\log\frac{1+u_n}{1-u_n}\ge\frac{2u_n}{z},
\]
where the mass follows from the single distinguished entry calculation of \DLT{integer_shifts_mass_at_all_orders}, the equality follows from the definition of $u_n$ and the inequality follows by integrating $2/(1-x^2)\ge2$. Downward induction from \DLT{integer_shifts_disjoint_contributions} proves the claim.
\end{proof}

\begin{definition}[Restriction on integers]\label{def:integer_shifts_restriction_on_integers}
For $R_n$ use the integer function $S_{D(z)}(m)\mathbf1_{s\ge t_n}$ on squarefree $m$, evaluating $s$ at the sizes $\log_m p$. Use zero otherwise. For $H_n$ subtract this function from $S_{D(z)}$.
\end{definition}

\begin{lemma}[Unbounded orders]\label{lem:integer_shifts_unbounded_orders}
The pairs of \DHLdef{def:integer_shifts_restriction_on_integers} can be adjoined simultaneously in Lemma~\ref{lem:ordered_slices_local_mixed_averages}, also with the tests $\Phi_n$.
\end{lemma}
\begin{proof}
Write $D:=D(z)$ and let $E_\epsilon$ select squarefree lists with smallest size at least $\epsilon>0$. This includes the prime atom for $\epsilon<1$. On these lists the order is at most $1/\epsilon$. At each order the extra cuts are finite unions of regions given by linear inequalities in the prime sizes after clearing the total. In the proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} choose $\gamma<\min(\epsilon,\theta)$. Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} and the same integration over the thin interval give convergence for the truncated products, including $S_D^2\mathbf1_{E_\epsilon}$. The boundaries are null on each slice of order at least two. At order one the cuts are constant.

In particular,
\[
 \lim_{x\to\infty}\mathcal A_x(S_D^2\mathbf1_{E_\epsilon^c})
 =1/z-\|L_z\mathbf1_{\alpha_1\ge\epsilon}\|_{[1]}^2
 \longrightarrow0\quad(\epsilon\downarrow0),
\]
where the equality follows by subtracting the truncated limit from the full limit of Lemmas~\ref{lem:ordered_slices_local_mixed_averages} and~\ref{lem:ordered_slices_all_short_levels}, and convergence follows by monotone convergence. This controls the squared tail of every new restriction at this level. The second moments of the other entries are bounded by the original limits, Lemma~\ref{lem:restricted_multipliers_support_of_deduction} or the same domination by $S_D^2$. Cauchy--Schwarz on each discarded term passes all mixed products to the limit. Subtraction gives the result for the complementary profiles as well.
\end{proof}

\begin{definition}[Two-factor submeasure]\label{def:integer_shifts_two_factor_submeasure}
For $n\le260$ split $[0,t_n]$ at $b$ of \DHLdef{def:restricted_multipliers_integer_thresholds} and every interior multiple of $.01$. On each interval $(l,r)$ give the list $(x,1-x)$ density $1/(r(1-r))$ in $x$. Denote this measure by $\eta_n$.
\end{definition}

\begin{definition}[Mixed norm data]\label{def:integer_shifts_mixed_norm_data}
Put $S:=1/z-M_n^*$ and, for $n\le260$, $N:=10^{-9}v_n^+$, $f(x):=\Phi_n(x,1-x)$ and $g(x):=\min(x/z,1)$. Let $(a,b',c):=\int(f^2,g^2,fg)\,\mathrm d\eta_n$ and $D:=1+c+[\sqrt{(N-1-a)(S-1-b')}]_{12}^+$.
\end{definition}

\begin{lemma}[Mixed entry]\label{lem:integer_shifts_mixed_entry}
We have $\|H_n\|_{[1]}^2\le S$. Through shift $260$, $\langle\Phi_n,H_n\rangle_1\le D$.
\end{lemma}
\begin{proof}
The two complementary pieces of $L_z$ are disjoint. Thus Lemmas~\ref{lem:ordered_slices_all_short_levels} and~\ref{lem:integer_shifts_additional_disjoint_interval} give $\|H_n\|_{[1]}^2=1/z-m_n\le S$. \DLT{five_factor_slices_combined_norm} gives $\|\Phi_n\|_{[1]}^2\le N$. Both profiles are one at the prime atom. For $x<t_n$ the larger entry $1-x$ exceeds $z$, so $H_n(x,1-x)=g(x)$ by \DHLdef{def:disjoint_shifts_lift}.

The density $1/(x(1-x))$ decreases up to $1/2$. Removing both the prime atom and $\eta_n$ leaves a positive measure. The squared norms there are at most $N-1-a$ and $S-1-b'$. Cauchy--Schwarz on this measure bounds the remaining mixed entry by the square root in \DHLdef{def:integer_shifts_mixed_norm_data}. Restoring the two removed contributions and rounding upwards gives $D$.
\end{proof}

\begin{definition}[Joint test]\label{def:integer_shifts_joint_test}
For $n\le260$ and $D<\min(N,S)$ use $\lambda:=(S-D)/(N+S-2D)$ and $V:=(NS-D^2)/(N+S-2D)$. Otherwise through $260$ put $\lambda:=\mathbf1_{N\le S}$ and $V:=\min(N,S)$. Use $T_{an}:=\lambda\Phi_n+(1-\lambda)H_n$.
\end{definition}

\begin{definition}[Joint coefficient]\label{def:integer_shifts_joint_coefficient}
Above $260$ put $T_{an}:=H_n$ and $V:=S$. For every position take $\nu_{an}:=[V]_{27}^+$ and $K_{an}:=1/(z^2\nu_{an})-1/z$.
\end{definition}

\begin{lemma}[Optimal convex combination]\label{lem:integer_shifts_optimal_convex_combination}
We have $1\le\|T_{an}\|_{[1]}^2\le V$. Through $260$, $V$ minimizes $u^2N+2u(1-u)D+(1-u)^2S$ on $[0,1]$.
\end{lemma}
\begin{proof}
For $0\le u\le1$ all coefficients in the squared norm expansion are nonnegative. \DLT{integer_shifts_mixed_entry} bounds that expansion by the given quadratic. If $D\ge\min(N,S)$, replacing the three entries by their minimum gives a lower bound attained at the selected endpoint. Otherwise $N+S-2D>0$. Completing the square gives $V+(N+S-2D)(u-\lambda)^2$ with $0<\lambda<1$. The saving over the smaller endpoint is then $(\min(N,S)-D)^2/(N+S-2D)$. Above $260$ use the first bound of \DLT{integer_shifts_mixed_entry}. In all cases the prime atom gives the lower bound.
\end{proof}

\begin{definition}[Comparison at the separate degree limits]\label{def:integer_shifts_comparison_at_separate_degree_limits}
Apply Definitions~\ref{def:all_integer_shifts}--\ref{def:integer_shifts_joint_coefficient} to case $6$ of \DHLdef{def:short_row_degree_limits}, keeping its lengths, prices, endpoints and $A_6$. Use \DLT{short_row_limits_recovery} with all $551$ positions and the joint coefficients. Write $g_a^*,E_a^*$ for the resulting quantities.
\end{definition}

\begin{definition}[Score at all integer shifts]\label{def:score_at_all_integer_shifts}
Set $P_*:=A_6+\sum_a E_a^*$ and $L_*:=G'-P_*$. In this comparison $z:=z_a$ refers to the levels with the separate degree limits.
\end{definition}

\begin{lemma}[Coefficients at the separate limits]\label{lem:integer_shifts_coefficients_at_separate_limits}
We have $K_{an}\ge0$ and $0\le g_a^*\le\sum_n K_{an}\widetilde\Delta_{an}$ for every active row.
\end{lemma}
\begin{proof}
\DLT{short_row_limits_projection_sets_and_coefficients} gives $.281<z\le.4149$. The proof of \DLT{integer_shifts_support} now uses $b_{Jr}\le\widetilde f_{Jr}+1$ from that same lemma. Lemmas~\ref{lem:integer_shifts_mass_at_all_orders}--\ref{lem:integer_shifts_disjoint_contributions} depend only on the level range and the thresholds. Repeat the enumeration of \DLT{integer_shifts_comparison_of_product_masses} on the $3355$ distinct levels in this case. The sum of $10^{27}B_n^*$ for $230\le n\le552$ is $319312239100116072232791969091906$. The minimum difference from $10^{27}M_n^{[3]}(z)$ is again $713760233481047560355517$. In particular $M_n^*\ge .0007$ for these positions. For the earlier shifts use $V\le N\le2.142271670$ by \DLT{short_row_limits_projection_sets_and_coefficients}. Hence $\nu_{an}<1/z$ throughout. \DLT{integer_shifts_optimal_convex_combination} gives $\nu_{an}\ge1$. This proves the sign of $K_{an}$. Nesting and the lower roundings of \DHLdef{def:short_group_projection_rounded_recovery} give the bounds for $g_a^*$.
\end{proof}

\begin{lemma}[Joint norm calculation]\label{lem:integer_shifts_joint_norm_calculation}
Over distinct levels and shifts, $19516$ pairs use $0<\lambda<1$. All these shifts lie between $217$ and $260$.
\end{lemma}
\begin{proof}
For each level start at $552$ and descend by one using \DHLdef{def:integer_shifts_successive_lower_sums}. The ceiling of $10^8\max_{z,n} zM_n^*$ is $25840480$. Through $260$ take $v_n^+$ from \DLT{five_factor_slices_combined_norm}. On each interval of \DHLdef{def:integer_shifts_two_factor_submeasure}, $f$ is constant. Use zero below the rough cutoff and otherwise one minus the two-block coefficient at the midpoint, with the parent of \DHLdef{def:restricted_multipliers_integer_thresholds}. No three-block term occurs on two entries.

Split the interval $(l,r)$ also at $z$ if interior, keeping the original density. On each resulting $(u,v)$ put $d:=(v-u)/(r(1-r))$, $F:=f((u+v)/2)$, $a_0:=g(u)$ and $a_1:=g(v)$. Add to $(a,b',c)$ the triple
\[
 d\,(F^2,(a_0^2+a_0a_1+a_1^2)/3,F(a_0+a_1)/2).
\]
These are the exact integrals since $g$ is affine on this piece. For $X:=(N-1-a)(S-1-b')$ take the least integer $k\ge0$ with $k^2\ge10^{24}X$, giving the square root bound $10^{-12}k$. Count the strict tests $D<\min(N,S)$ in \DHLdef{def:integer_shifts_joint_test} once per distinct level and shift. This gives the stated count and endpoints. Applying the last upward rounding gives the checks
\[
\begin{aligned}
 \sum_{z,n}10^{27}\nu_{an}&=3918672654133058872298652874898357,\\
 \sum_{z,n}10^{27}n\nu_{an}&=1259271946350187785475506529455551650,
\end{aligned}
\]
where one representative row is used for each $z$.
\end{proof}

\begin{lemma}[Recovery at all shifts]\label{lem:recovery_at_all_integer_shifts}
We have $g_a^*<.817U_a$ on every active row. The sum $s_*:=\sum_a\lfloor10^{28}E_a^*\rfloor$ equals $64200866670248242814255232$.
\end{lemma}
\begin{proof}
Retain $H_a,Y_a^-$ from \DLT{short_row_limits_recovery}. At each position sum the lower and upper roundings of $q_JF_J$ at $26$ places over $\widetilde f_{Jr}\ge i-n$. Write the results as $X^-,X^+$. Start at $w:=Y_a^-/(1-z)^2$. Add
\[
 [z^2 K_{an}(w-U_a^2/X^-)_+]_{27}^-
\]
to the recovery and set $w:=U_a^2/X^+$ even when the addition vanishes. This uses the joint test once per difference. For $c_r:=\lceil10^8\max_i g_a^*/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}E_a^*\rfloor$, \DHLdef{def:short_group_projection_rounded_recovery} gives
\[
\begin{array}{c|r|r|r}
r&\text{rows}&c_r&s_r\\ \hline
0&1617&78944285&61247252285276100281904912\\
1&1568&78944285&1537384341973804628730642\\
2&1568&78944285&899451449727917312114450\\
3&1395&78944285&294076889586528125781015\\
4&1395&78944285&15298496281363189247121\\
5&1395&78944285&213634265646283630359\\
6&1273&81643984&188799695070123531226282\\
7&1273&81643984&18389878066759461620451
\end{array}
\]
The maximum ceiling is $81643984$. Adding the eight integers $s_r$ gives $s_*$.
\end{proof}

\begin{lemma}[Gain at fixed prices]\label{lem:integer_shifts_gain_at_fixed_prices}
We have $P_*>.9972984228503442250429965232$ and $P_*-P_6>.00000095837383064763$.
\end{lemma}
\begin{proof}
Put $d_*':=10^{28}-10^4(a_6+4)-s_*-11484$. \DLT{short_row_limits_contribution_before_projection} and the $11484$ floors of Lemma~\ref{lem:recovery_at_all_integer_shifts} give
\[
 d_*'<10^{28}(1-P_*)<d_*'+61484,\qquad d_*'=27015771496557749569973284.
\]
The width is $5\cdot10^4+11484$. Subtracting the upper endpoint from $10^{28}$ gives the score bound. Comparing with \DLT{short_row_limits_deficit} gives
\[
 10^{28}(P_*-P_6)>d_6-d_*'-61484=9583738306476360020704.
\]
\end{proof}

\begin{lemma}[Joint ratio]\label{lem:integer_shifts_joint_ratio}
For $q_*:=10412107340806645346$ we have $q_*<10^{20}(L_*/B'-1)<q_*+1$.
\end{lemma}
\begin{proof}
Set $b:=25946497296160978149240$ and $d:=d_*'$ from \DLT{integer_shifts_gain_at_fixed_prices}. Since $L_*-B'=1-P_*$ and $b<10^{24}B'<b+1$ by Lemma~\ref{lem:radial_masses_budget}, the endpoint checks are
\[
\begin{aligned}
10^{20}d-10^4q_*(b+1)&=14911717801670539176140000,\\
10^4(q_*+1)b-10^{20}(d+61484)&=238300734086531175862800000.
\end{aligned}
\]
Both are positive.

To separate the two savings, first take $M_n^*:=B_n^*$ and $V:=\min(N,S)$ through $260$, retaining $V:=S$ above $260$. Next use \DHLdef{def:integer_shifts_successive_lower_sums} but still take only the better endpoint. In these two calculations the recurrence in Lemma~\ref{lem:recovery_at_all_integer_shifts} gives respective sums
\[
 64200546430376376580329027,\qquad64200553770305185512224553.
\]
Use each sum for $s_*$ in \DLT{integer_shifts_gain_at_fixed_prices}. The corresponding integers $\lfloor10^{16}d/(b+1)\rfloor$ are
\[
10412230763967857020,\qquad10412227935097075291.
\]
The respective endpoint differences are
\[
\begin{array}{rr}
 7965229473074904781800000&245247221180895198140400000\\
 21323506159827884958690000&231888944522430925780800000
\end{array}
\]
so both intermediate ratios have the same one-unit enclosure at scale $10^{20}$.
\end{proof}

\begin{definition}[Joint signed form]\label{def:integer_shifts_joint_signed_form}
Use \DHLdef{def:short_row_limits_signed_comparison} with the row quantities in \DHLdef{def:integer_shifts_comparison_at_separate_degree_limits}. In the listed direction of \DHLdef{def:restricted_multipliers_local_directions} take the image of $T_{an}$ for $\tau$ and put $\nu:=\nu_{an}$ at every shift. Denote the form, remainder and sum by $\mathcal Q_*,\mathcal R_*,Z_*$.
\end{definition}

\begin{lemma}[Joint signed inequality]\label{lem:integer_shifts_joint_signed_inequality}
For all $W$, $\mathcal Q_*(W)\ge P_*+\mathcal R_*(W)+\|W-Z_*\|^2$.
\end{lemma}
\begin{proof}
The profiles have simultaneous one-variable limits by \DLT{integer_shifts_unbounded_orders} and linearity. In each row use a linear isometry as in \DHLdef{def:restricted_multipliers_row_images}. By \DLT{integer_shifts_optimal_convex_combination} the joint norm satisfies $\|\tau\|^2\le\nu$. The listed calculation in Lemma~\ref{lem:restricted_multipliers_local_contribution} therefore gives $2h_{an}-\|w_{an}\|^2\ge K_{an}$, with the mixed entry canceling exactly. \DLT{integer_shifts_coefficients_at_separate_limits} gives the lower rounding, and Lemma~\ref{lem:recovery_at_all_integer_shifts} gives positive denominators. Since the increments within each row are orthogonal by \DLT{short_group_projection_orthogonality_within_row}, the expansion of Lemma~\ref{lem:restricted_multipliers_signed_square} applies with base $A_6$. It retains all inner products between different rows.
\end{proof}

\begin{definition}[Joint floors at all shifts]\label{def:joint_floors_at_all_integer_shifts}
In \DHLdef{def:integer_shifts_comparison_at_separate_degree_limits} use $T_{an}:=\Phi_n$ and $\nu_{an}:=10^{-9}v_n^\circ$ for $2\le n\le61$ from \DHLdef{def:pair_floors_ceilings}. Keep $T_{an},\nu_{an}$ unchanged above $61$. Recompute $K_{an},g_a,E_a$ and put $P_{\rm J}:=A_6+\sum_a E_a$, $L_{\rm J}:=G'-P_{\rm J}$.
\end{definition}

\begin{lemma}[Recovery with joint floors]\label{lem:integer_shifts_recovery_with_joint_floors}
We have $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}\widetilde\Delta_{an}$ on every active row.
\end{lemma}
\begin{proof}
\DLT{joint_pair_floor_norm} bounds the squared norms through $61$. \DLT{pair_floors_sixty_improved_ceilings} gives $v_n^\circ\le v_n^+$ there, so the positivity and lower rounding argument of \DLT{integer_shifts_coefficients_at_separate_limits} still applies. The positions and the rounded projection masses are unchanged.

For each of the nine parents in \DLT{pair_floors_sixty_improved_ceilings}, take the smaller of the two bounds of \DLT{pair_floors_two_upper_bounds_on_same_integral} separately at each $(k,s)$. Sum before the final ceiling of \DHLdef{def:pair_floors_ceilings}. The sixty values sum to $70870500608$. At each of the $3355$ levels replace the first sixty ceilings of \DLT{integer_shifts_joint_norm_calculation} by these values in units of $10^{-9}$. Summing the resulting $10^{27}\nu_{an}$ once per level and shift gives
\[
 3918652968257893872298652874898357.
\]
Use $K_{an}:=1/(z_a^2\nu_{an})-1/z_a$ in the recurrence of Lemma~\ref{lem:recovery_at_all_integer_shifts}. With $c_r:=\lceil10^8\max_i g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}E_a\rfloor$ we obtain
\[
\begin{array}{c|r|r}
r&c_r&s_r\\ \hline
0&78946782&61253108832168878643681626\\
1&78946782&1537523315452387135592610\\
2&78946782&899537565500647747139829\\
3&78946782&294109202567847078769812\\
4&78946782&15300306844455268439912\\
5&78946782&213661893096573440546\\
6&81646135&188815434097945198164909\\
7&81646135&18391325552151762083134
\end{array}
\]
Thus $\max_r c_r=81646135$ and $s_{\rm J}:=\sum_r s_r=64206999644077409407312378$.
\end{proof}

\begin{lemma}[Score with joint floors]\label{lem:integer_shifts_score_with_joint_floors}
We have $P_{\rm J}>.9972990361477271417023022378$ and $P_{\rm J}-P_*>.00000061329738291665$.
\end{lemma}
\begin{proof}
With $a_6$ from \DLT{short_row_limits_contribution_before_projection} set
\[
 d_{\rm J}:=10^{28}-10^4(a_6+4)-s_{\rm J}-11484=27009638522728582976916138.
\]
The $11484$ floors of \DLT{integer_shifts_recovery_with_joint_floors} lose less than $11484$ units. Adding the interval for $A_6$ and subtracting from one gives
\[
 d_{\rm J}<10^{28}(1-P_{\rm J})<d_{\rm J}+61484.
\]
This proves the first bound. The ordinary contribution is identical for the two scores. Comparing the recoveries directly gives $10^{28}(P_{\rm J}-P_*)>s_{\rm J}-s_*-11484$, which gives the second bound.
\end{proof}

\begin{lemma}[Ratio with joint floors]\label{lem:integer_shifts_ratio_with_joint_floors}
For $q:=10409743640705177691$ we have $q<10^{20}(L_{\rm J}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Take $b:=25946497296160978149240$ and $d:=d_{\rm J}$. Since $L_{\rm J}-B'=1-P_{\rm J}$, Lemmas~\ref{lem:radial_masses_budget} and~\ref{lem:integer_shifts_score_with_joint_floors} reduce the two bounds to the signs of
\[
\begin{aligned}
10^{20}d-10^4q(b+1)&=110763676871767782174690000,\\
10^4(q+1)b-10^{20}(d+61484)&=142448798653434947540800000.
\end{aligned}
\]
Both integers are positive.
\end{proof}

\begin{definition}[Signed form with joint floors]\label{def:integer_shifts_signed_form_with_joint_floors}
Use \DHLdef{def:integer_shifts_joint_signed_form} with the profiles, norm ceilings and row quantities of \DHLdef{def:joint_floors_at_all_integer_shifts}. Denote the form, remainder and sum of images by $\mathcal Q_{\rm J},\mathcal R_{\rm J},Z_{\rm J}$.
\end{definition}

\begin{lemma}[Signed inequality with joint floors]\label{lem:integer_shifts_signed_inequality_with_joint_floors}
For every $W$, $\mathcal Q_{\rm J}(W)\ge P_{\rm J}+\mathcal R_{\rm J}(W)+\|W-Z_{\rm J}\|^2$.
\end{lemma}
\begin{proof}
\DLT{joint_pair_floor_norm} supplies the squared norm bound of Lemma~\ref{lem:restricted_multipliers_local_contribution} on every replaced test. The remaining tests still satisfy \DLT{integer_shifts_optimal_convex_combination}. \DLT{integer_shifts_recovery_with_joint_floors} gives the two recovery bounds, so the same row expansion as in \DLT{integer_shifts_joint_signed_inequality} gives the inequality with the recomputed images. No orthogonality between different rows is used.
\end{proof}

\begin{definition}[Energy at the joint prices]\label{def:integer_shifts_energy_at_joint_prices}
Use \DHLdef{def:integer_shifts_signed_form_with_joint_floors}. Put $D_a:=U_a(1+U_a)-g_a$, $c_a:=\xi_a^2g_a$, $e_a:=d_aU_ag_a^2/((1+U_a)D_a^2)$, $C_{\rm J}:=\sum_a c_a$ and $T_{\rm J}:=1-A_6+\sum_a e_a$.
\end{definition}

\begin{lemma}[Exact energy difference]\label{lem:integer_shifts_exact_energy_difference}
For every $W$ we have $\mathcal Q_{\rm J}(W)-1=\|W\|^2-T_{\rm J}$ and $\mathcal Q_{\rm J}(W)-P_{\rm J}=\|W\|^2-C_{\rm J}$.
\end{lemma}
\begin{proof}
\DLT{integer_shifts_recovery_with_joint_floors} gives $D_a>0$. Write $U:=U_a$, $d:=d_a$, $g:=g_a$, $D:=D_a$ and $\xi:=\xi_a$. The row term satisfies
\[
\begin{aligned}
 d-(\sqrt d-U\xi)^2-U\xi^2
 &=2U\sqrt d\,\xi-D\xi^2-g\xi^2\\
 &=dU^2/D-c_a\\
 &=dU/(1+U)+E_a-c_a,
\end{aligned}
\]
where the first step expands the square, the second substitutes $\xi=U\sqrt d/D$ and the third uses \DHLdef{def:short_group_projection_rounded_recovery}. In particular
\[
 c_a-E_a=\frac{dUg}{(1+U)D^2}(U(1+U)-D)=e_a,
\]
where the first step takes a common denominator and the second uses $U(1+U)-D=g$. By \DHLdef{def:finite_score_short_contribution}, $\sum_a d_a U_a/(1+U_a)=R_6$. Adding $m'_* - C_6$ and the squared norm of $W$ gives $\mathcal Q_{\rm J}(W)=A_6-\sum_a e_a+\|W\|^2$. The identity $P_{\rm J}=A_6+\sum_a E_a$ gives the other difference.
\end{proof}

\begin{definition}[Integer endpoints]\label{def:integer_shift_endpoints}
Let $c:=94584897155032728174233922$. For the second threshold put $t:=121594535677761311151156173$.
\end{definition}

\begin{lemma}[Energy thresholds]\label{lem:integer_shifts_energy_thresholds}
We have $c\le 10^{28}C_{\rm J}<c+11484$ and $t<10^{28}T_{\rm J}<t+61484$.
\end{lemma}
\begin{proof}
For each $r$ run the recurrence of \DLT{integer_shifts_recovery_with_joint_floors} for $5646\le i\le\max_J b_{Jr}$. Retain the rounded $g_a$ and use the exact $U_a,d_a$. Form $c_a=d_a U_a^2 g_a/D_a^2$ and $e_a$ separately. Taking integer quotients after multiplication by $10^{28}$ gives
\[
\begin{array}{c|r|r}
 r & \sum_i\lfloor10^{28}c_a\rfloor & \sum_i\lfloor10^{28}e_a\rfloor \\ \hline
 0&90107533558313833137927353&28854424726144954494245198\\
 1&2231145905777006198535005&693622590324619062941639\\
 2&1391160654939047911698772&491623089438400164558175\\
 3&505928977607183634485779&211819775039336555715286\\
 4&28293547521660194475689&12993240677204926035082\\
 5&428918215246290246214&215256322149716804969\\
 6&293612567967675467507474&104797133869730269341953\\
 7&26793024691075339357636&8401699138923577273871
\end{array}
\]
The totals are $c$ and $s:=30377897510955318766916173$. Each sum loses less than $11484$ units. With $a_6$ from \DLT{short_row_limits_contribution_before_projection}, the lower endpoint for $10^{28}T_{\rm J}$ is $10^{28}-10^4(a_6+4)+s=t$. The interval for the base has width $5\cdot10^4$ in these units, giving width $61484$ in all.
\end{proof}

\begin{definition}[Two orders of the selections]\label{def:integer_shifts_two_orders_of_selections}
Number the $938$ selections in their order in $Q_{36\mathrm e}$, starting at $1$. Let $\pi$ list them in increasing lexicographic order of $(\widetilde f_{J3},J)$. Write $I$ for the original order. Put $\pi_r:=\pi$ for $3\le r\le5$ and $\pi_r:=I$ otherwise.
\end{definition}

\begin{lemma}[Common final intervals]\label{lem:integer_shifts_common_final_intervals}
Each $\widetilde S_{an}$ is a final interval in order $\pi_r$. The permutation $\pi$ acts only within $[749,760]$ and $[773,938]$.
\end{lemma}
\begin{proof}
For each $J$ compute $\widetilde p_{Jj0}$ as in \DHLdef{def:short_row_and_exterior_sums}. Initialize each $f_{Jr}$ at $8192$. For $0\le j\le8$ with $\widetilde p_{Jj0}>K_j$, replace $f_{Jr}$ by $\min(f_{Jr},T_{rj0}-\widetilde p_{Jj0})$. The result is $\widetilde f_{Jr}$ by \DHLdef{def:extra_degree_projection_sets}. For each $r$ the number of distinct integers obtained is respectively
\[
 (851,804,804,852,852,852,851,851).
\]
For $r=3$ list $J$ in increasing order within each integer, reading the integers from smallest to largest. This gives $\sum_{j=1}^{938}j\pi(j)=275301292$. On $749\le j\le760$ the entries are
\[
 (755,749,756,750,757,751,758,752,759,753,760,754).
\]
Summing $|\pi(j)-j|$ for $1\le j\le748$ and $761\le j\le772$ gives zero. For the eight orders specified in \DHLdef{def:integer_shifts_two_orders_of_selections} the integer check is
\[
 \sum_{r=0}^7\sum_{j=1}^{937}
 \max(0,\widetilde f_{\pi_r(j),r}-\widetilde f_{\pi_r(j+1),r})=0.
\]
Every term is nonnegative. Thus $i\le\widetilde f_{Jr}+n$ selects a final interval, including every tie at its lower endpoint.
\end{proof}

\begin{definition}[Tail averages]\label{def:integer_shifts_tail_averages}
For $\sigma\in\{I,\pi\}$ let $\mu_J:=q_J F_J$, $M_j^\sigma:=\sum_{k=j}^{938}\mu_{\sigma(k)}$ and $\overline V_j^\sigma:=\sum_{k=j}^{938}\mu_{\sigma(k)}V_{\sigma(k)}/M_j^\sigma$. Write $M:=M_1^I$ and $\overline V:=\overline V_1^I$.
\end{definition}

\begin{definition}[Weighted differences]\label{def:integer_shifts_weighted_differences}
For $1\le j\le937$ put $D_j^\sigma V:=(\mu_{\sigma(j)}M_{j+1}^\sigma/M_j^\sigma)^{1/2}(V_{\sigma(j)}-\overline V_{j+1}^\sigma)$. Let $D^\sigma V$ collect these differences. Use the masses $\mu_J$ on selections and unit masses on differences.
\end{definition}

\begin{lemma}[Change of order]\label{lem:integer_shifts_change_of_order}
We have $\|V\|^2=M\|\overline V\|^2+\|D^\sigma V\|^2$. The map $O:=D^I(D^\pi)^*$ is orthogonal and $D^I=OD^\pi$.
\end{lemma}
\begin{proof}
For $u:=\mu_{\sigma(j)}$, $v:=M_{j+1}^\sigma$, $x:=V_{\sigma(j)}$ and $y:=\overline V_{j+1}^\sigma$, expansion gives
\[
 u\|x\|^2+v\|y\|^2-(u+v)\|(ux+vy)/(u+v)\|^2
 =uv\|x-y\|^2/(u+v).
\]
The third norm is that of $\overline V_j^\sigma$. Summing over $j$ cancels the intermediate averages and proves the identity. For real scalars $D^\sigma$ kills the constants and maps their orthogonal complement isometrically onto the $937$ difference coordinates by equality of dimensions. Hence $(D^\pi)^*D^\pi$ is the projection off the constants and $D^I(D^\pi)^*$ changes orthonormal coordinates. Apply the scalar identities to each component in an orthonormal basis of the span of the $938$ entries.
\end{proof}

\begin{lemma}[Two small blocks]\label{lem:integer_shifts_two_small_blocks}
The matrix $O$ is the identity except for two orthogonal diagonal blocks of sizes $12$ and $165$.
\end{lemma}
\begin{proof}
For $j\le748$ and $761\le j\le772$, the selected index and the set of later indices agree in both orders by \DLT{integer_shifts_common_final_intervals}. Thus $D_j^I=D_j^\pi$, so $O$ fixes these coordinates. In either order the coefficient vector representing a difference for $749\le j\le760$ is constant on $[773,938]$ in the weighted inner product. Every difference for $773\le k\le937$ in either order is represented by a mean-zero vector supported on $[773,938]$. Their inner products vanish. This separates the two remaining blocks, which are orthogonal by \DLT{integer_shifts_change_of_order}.
\end{proof}

\begin{definition}[First admitted shift]\label{def:integer_shifts_first_admitted_shift}
For $a=(i,r)$ set $N_{aj}:=\max(2,i-\widetilde f_{\pi_r(j),r})$. Use the increments $v_{an}$ of \DLT{short_group_projection_orthogonality_within_row} on the sets $\widetilde S_{an}$, with initial projection zero before shift $2$. Put $b_{aj}:=\xi_a D_j^{\pi_r}t_a$.
\end{definition}

\begin{lemma}[One shift per difference]\label{lem:integer_shifts_one_shift_per_difference}
For $2\le n\le552$ we have $D_j^{\pi_r}v_{an}=\mathbf1_{n=N_{aj}}D_j^{\pi_r}t_a$.
\end{lemma}
\begin{proof}
Write $V_n$ for the mean-zero projection of $t_a$ on $\widetilde S_{an}$ and $V_1:=0$. The support of $t_a$ lies in every such set by \DLT{short_row_limits_projection_sets_and_coefficients}. By \DLT{short_group_projection_orthogonality_within_row}, $V_n$ is obtained by subtracting a constant on the set and is zero off it.

For $n<N_{aj}$ the first $j$ entries of $V_n$ vanish in order $\pi_r$ by \DLT{integer_shifts_common_final_intervals}. Its later entries have weighted sum zero, so $D_j^{\pi_r}V_n=0$. For $n\ge N_{aj}$ the entire tail from $j$ belongs to the set. The subtracted constant cancels in $D_j^{\pi_r}V_n$, giving $D_j^{\pi_r}t_a$. Subtract the values at $n$ and $n-1$. This also covers $N_{aj}>552$, when all differences in question vanish.
\end{proof}

\begin{definition}[Two families of directions]\label{def:integer_shifts_two_families_of_directions}
Let $A_j$ be the sum of $b_{aj}w_{a,N_{aj}}$ over active rows with $\pi_r=I$ and $N_{aj}\le552$. Let $B_j$ be the corresponding sum for $\pi_r=\pi$. Write $Y_j:=A_j+(OB)_j$ and $X_j:=D_j^I W$.
\end{definition}

\begin{lemma}[Joint differences]\label{lem:integer_shifts_joint_differences}
We have $\overline Z_{\rm J}=0$, $D^I Z_{\rm J}=Y$ and $\langle W,Z_{\rm J}\rangle=\sum_j\langle X_j,Y_j\rangle$.
\end{lemma}
\begin{proof}
The increments all have mean zero. Separate the two orders in \DHLdef{def:signed_rows_row_vectors}. By \DLT{integer_shifts_one_shift_per_difference} the differences in the respective orders are $A$ and $B$. \DLT{integer_shifts_change_of_order} changes the second order to the first by $O$. Polarizing its norm identity gives the stated inner product since the mean of $Z_{\rm J}$ vanishes.
\end{proof}

\begin{definition}[Separate projections]\label{def:integer_shifts_separate_projections}
Project $X_j$ orthogonally onto the span of $A_j$ and $(OB)_j$, and denote the projection by $p_j$. Put $H:=M\|\overline W\|^2+\sum_j\|p_j\|^2$. For the fixed direction put $H_0:=2\langle W,Z_{\rm J}\rangle-\|Z_{\rm J}\|^2$.
\end{definition}

\begin{lemma}[Gain over the fixed linear estimate]\label{lem:integer_shifts_gain_over_fixed_linear_estimate}
We have $\mathcal Q_{\rm J}(W)-1\ge H-T_{\rm J}$ and $H-H_0=M\|\overline W\|^2+\sum_j\|p_j-Y_j\|^2$.
\end{lemma}
\begin{proof}
We have
\[
\begin{aligned}
 \mathcal Q_{\rm J}(W)-1
 &=\|W\|^2-T_{\rm J}\\
 &=M\|\overline W\|^2+\sum_j\|X_j\|^2-T_{\rm J}\\
 &=H-T_{\rm J}+\sum_j\|X_j-p_j\|^2,
\end{aligned}
\]
where the first step follows from \DLT{integer_shifts_exact_energy_difference}, the second from \DLT{integer_shifts_change_of_order} and the third from orthogonal projection. By \DLT{integer_shifts_joint_differences}, the fixed linear estimate is a sum of $2\langle X_j,Y_j\rangle-\|Y_j\|^2$. Since $X_j-p_j$ is orthogonal to $Y_j$, this summand equals $\|p_j\|^2-\|p_j-Y_j\|^2$. Subtracting gives the claimed gain. All products between the two families enter through the actual sum $Y_j$.
\end{proof}

\begin{lemma}[Two scalar measurements]\label{lem:integer_shifts_two_scalar_measurements}
Each $\|p_j\|^2$ is determined by the Gram matrix of $A_j,(OB)_j$ and their two inner products with $X_j$.
\end{lemma}
\begin{proof}
Write $u:=A_j$, $v:=(OB)_j$, $x:=X_j$. Interchange $u,v$ when $u=0$. If both are zero the projection vanishes. Otherwise set $v_0:=v-u\langle u,v\rangle/\|u\|^2$. Orthogonality gives
\[
 \|p_j\|^2=\frac{\langle x,u\rangle^2}{\|u\|^2}+
 \frac{(\langle x,v\rangle-\langle x,u\rangle\langle u,v\rangle/\|u\|^2)^2}
 {\|v\|^2-\langle u,v\rangle^2/\|u\|^2},
\]
omitting the second term for $v_0=0$. The formula is an identity for the given vectors. It supplies no lower bound on the arithmetic inner products themselves.
\end{proof}

\begin{definition}[Five entries beyond shift $61$]\label{def:block_floor_tail_entries}
For $62\le n\le260$ take $m,b,u$ from \DHLdef{def:restricted_multipliers_integer_thresholds}. Use order-five cells with $a_1\ge Db$. Set $D:=800$ at positions $164,182,199,216,233,251$ and $D:=1000$ elsewhere.
\end{definition}

\begin{definition}[Block floors]\label{def:block_floors}
Write $D\alpha_i=a_i+\xi_i$, $k:=\sum_i\xi_i$. Use graphs $G$ of positive weight $w_k(G)$ in \DHLdef{def:pair_floor_graph}. Assign a singleton floor $a_i$, a pair floor $a_i+a_j+\mathbf1_{ij\in G}$ and the complementary floor $D-1-x$ for a floor $x$.
\end{definition}

\begin{lemma}[All partitions at order five]\label{lem:block_floors_all_partitions_at_order_five}
The assigned floors are exact almost everywhere. The largest smaller-side floor is $\lfloor Ds\rfloor$.
\end{lemma}
\begin{proof}
Each proper block or its complement has at most two entries. For a pair the carry in addition is the edge indicator by \DHLdef{def:pair_floor_graph}. Since the total is $D$, the complementary floor formula holds except at integer block sums, a null set. Taking a minimum or maximum of finitely many real numbers commutes with taking floors. In particular a pair with sum above $1-u$ must be tested by its complement.
\end{proof}

\begin{definition}[Decided graphs]\label{def:block_floors_decided_graphs}
Put $s_G:=\lfloor Ds\rfloor$. If $s_G\ge Du$, record $v_G:=0$. If $s_G<Du<s_G+1$, leave the graph undecided. Otherwise evaluate $v_G:=10^5\Psi_m$ by the block floors, leaving the graph undecided if a nonzero term has undecided support.
\end{definition}

\begin{definition}[Support decisions]\label{def:block_floors_support_decisions}
For a floor $x$ test a block on $(x/D,(x+1)/D)$. A strict comparison is true or false if constant there, and undecided otherwise. A conjunction is false with any false test and true with all true tests. A disjunction is true with any true test and false with all false tests. Leave all other outcomes undecided.
\end{definition}

\begin{lemma}[Values on decided graphs]\label{lem:block_floors_values_on_decided_graphs}
On a decided graph the recorded value equals $10^5\Psi_m$ almost everywhere.
\end{lemma}
\begin{proof}
The smallest entry exceeds $b$ off the boundary. \DLT{block_floors_all_partitions_at_order_five} settles rejection for $s_G\ge Du$ and retention for $s_G+1\le Du$. Since $100$ divides $D$, a floor $x$ gives bin $\lfloor100x/D\rfloor$. Sorting the floors gives the floors in increasing order of the block sizes.

Through $m=157$ subtract from $10^5$ the integer weights of \DHLdef{def:factorization_weights_two_and_three_blocks} for all $15$ bipartitions and all $25$ partitions into three blocks. Use the parent of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, with row $100$ at the tie. In the three-block test compare the three sorted sizes using \DHLdef{def:block_floors_support_decisions}. Each recorded decision is valid throughout its region. A zero weight requires no decision. At the later parents subtract the bipartition weights and add the ten singleton pair coefficients as in Definitions~\ref{def:extended_shifts_counts} and~\ref{def:large_prime_cutoff_intermediate_coefficients}, using zero for missing entries. These coefficients depend only on the bins. This accounts for every term in the multiplier.
\end{proof}

\begin{definition}[Deductions in a cell]\label{def:block_floors_deductions_in_cell}
Let $Q$ be the maximum of zero and the decided $v_G^2$ on a cell. Put $q_G:=v_G^2$ on decided graphs and $q_G:=Q$ otherwise. With $d_a$ the tie divisor let $A:=10^7D/(288d_a\prod_{i=1}^5(a_i+\mathbf1_{i>5-k}))$.
\end{definition}

\begin{definition}[Deductions by floor]\label{def:block_floors_deductions_by_floor}
For each parent $m$ sum $\lfloor A\sum_G w_k(G)(Q-q_G)\rfloor$ over its cells to obtain $U_m$. For each integer $j$ sum $\lfloor A\sum_{G:s_G=j}w_k(G)q_G\rfloor$ over the same cells to obtain $V_{mj}$. Set $r_n:=\lfloor10^{-8}(U_m+\sum_{j\ge Dt_n} V_{mj})\rfloor$.
\end{definition}

\begin{lemma}[Fifth-order saving]\label{lem:block_floors_fifth_order_saving}
The order-five part of the parent upper sum exceeds the order-five mass of $\Phi_n$ by at least $10^{-9}r_n$.
\end{lemma}
\begin{proof}
Work on the full fractional slice before ordering within ties. The bounds in Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:large_prime_cutoff_twelve_norm_bounds} use a constant upper bound $P$ for the squared multiplier in units of $10^{-10}$ throughout a cell. For a discarded cell take $P:=0$. Every positive-weight graph has positive volume by Lemmas~\ref{lem:pair_floor_graph_volumes} and~\ref{lem:pair_floors_other_three_slices}. Thus $P\ge Q$ by \DLT{block_floors_values_on_decided_graphs}, even when some graph values remain undecided.

For graph $G$ put $b_G:=\mathbf1_{s_G\ge Dt_n}$. The parent bound for the squared multiplier can be reduced by
\[
 Q-q_G+b_G q_G.
\]
Indeed for $b_G=1$ the cut in \DHLdef{def:restricted_multipliers} makes the value zero and the deduction is $Q$. Otherwise the deduction is zero on undecided graphs and $Q-v_G^2$ on decided ones. Thus the same part of the parent bound is never deducted twice.

Use the constant density majorant of \DLT{factorization_weights_squared_norms} before and after the reduction. Multiply by the graph volume $w_k(G)/288$. The integral is symmetric within tied bins, so summing over all labelled graphs permits division by $d_a$. In units of $10^{-17}$ the resulting factor apart from the graph weight is precisely $A$. Upward rounding in the parent can only increase the available bound. Downward rounding of the two nonnegative deductions separately and conversion from $10^{-17}$ to $10^{-9}$ prove the claim.
\end{proof}

\begin{definition}[Revised listed bounds]\label{def:block_floors_listed_bounds}
Define $v_n^{\rm f}:=v_n^\circ$ through $61$ and $v_n^{\rm f}:=v_n^\circ-r_n$ from $62$ through $260$, with $v_n^\circ$ as in \DHLdef{def:pair_floors_ceilings}.
\end{definition}

\begin{lemma}[The remaining $199$ shifts]\label{lem:block_floors_remaining_shifts}
For $2\le n\le260$ we have $10^9\|\Phi_n\|_{[1]}^2\le v_n^{\rm f}$. On $62\le n\le260$ we have $14330\le r_n\le2609822$.
\end{lemma}
\begin{proof}
Through $61$ apply \DLT{joint_pair_floor_norm}. After $61$ the only subtractions from the parent ceiling in Lemma~\ref{lem:restricted_multipliers_norm_after_cut} are in orders two through four. Hence the order-five deduction of \DLT{block_floors_fifth_order_saving} is disjoint from them.

For each parent take $k=1,2,3,4$ and list nondecreasing $a_i\ge\lceil Db\rceil$ of sum $D-k$ by taking each next entry through the floor of the remaining average. At $k=2$ enumerate the empty graph, the ten single edges, the stars with two to four edges and the ten triangles. At $k=3$ take their complements. At $k=1,4$ use only the empty and complete graphs respectively. Use the weights in Lemmas~\ref{lem:pair_floor_graph_volumes} and~\ref{lem:pair_floors_other_three_slices}.

For each graph take the largest of $\min(x,D-1-x)$ over the five singleton and ten pair floors $x$. This gives $s_G$. Evaluate the ten partitions of type $(1,1,3)$ and the fifteen of type $(1,2,2)$ when three-block terms are present. Take $Q$ before imposing the cut at $t_n$. Accumulate the integer sums of \DHLdef{def:block_floors_deductions_by_floor}, then sum $V_{mj}$ downwards through $\lceil Dt_n\rceil$. Grouping by the indicated ranges, with each parent counted once in the middle columns, gives
\[
\begin{array}{c|r|r|r}
 n&\sum_m U_m&\sum_{m,j}V_{mj}&\sum_n r_n\\ \hline
 62\text{--}102&120322497754821&1356457421101568&5913629\\
 103\text{--}157&45607345128439&826708083722050&2634550\\
 158\text{--}209&187302077273306&3015170924149763&20855957\\
 210\text{--}260&484936983464345&7350934862190878&54375751
\end{array}
\]
The minimum and maximum of the $199$ integer quotients are $14330$ and $2609822$. The maximum occurs at $237$. The sums of $v_n^{\rm f}$ and $n v_n^{\rm f}$ through $260$ are $393828675829$ and $57354929515390$.
\end{proof}

\begin{definition}[Choice of exterior level]\label{def:block_floors_choice_of_exterior_level}
Keep the short levels of \DHLdef{def:selection_short_levels}. For each integer $0\le l\le274$ define $f_l(u):=\operatorname{sgn}(u)\min(.01055,(|u|-l/10^4)_+)$. On marked exterior rows take $z_l(t):=1.2499-3.5t+f_l(1.5t-.41662)$.
\end{definition}

\begin{lemma}[Pair inequalities for the new levels]\label{lem:block_floors_pair_inequalities_for_levels}
For any choice of one $l$ per selection, Lemmas~\ref{lem:selection_levels_level_alternatives} and~\ref{lem:selection_levels_strict_margins} hold. The marked exterior levels lie in $[.2139,.344]$.
\end{lemma}
\begin{proof}
On the positive half-line $f_l$ has successive slopes zero, one and zero, allowing an empty initial interval. It is continuous and odd, hence nondecreasing and $1$-Lipschitz on the whole line. Its magnitude is at most $.01055$. For $f_l(u)>0$ we have $f_l(u)\le u$. In particular $z_l(t)+2t\le.83328$ in this case. If both rows are marked exteriors the same $l$ applies to both. Then
\[
 f_l(u)+f_l(v)=f_l(u)-f_l(-v)\le\max(0,u+v),
\]
where the equality uses oddness and the inequality uses monotonicity for $u\le-v$ and the Lipschitz bound otherwise. These are all the bounds on the exterior correction used in \DLT{selection_levels_level_alternatives}. The short cap and the gaps are unchanged, so the exponent inequalities of \DLT{selection_levels_strict_margins} follow with the same margins.

The slope of $z_l$ is at most $-2$ on each linear piece. At $t=.296$ its correction is nonnegative, giving the lower bound $.2139$. At $t=7214h$ the correction is nonpositive and $1.2499-3.5\cdot7214h<.344$. All marked exterior degrees are between these endpoints.
\end{proof}

\begin{definition}[Least charge for each selection]\label{def:block_floors_least_charge_for_each_selection}
Use $C_{Jd}$ from \DHLdef{def:ordered_prices_exterior_integers} with the levels of \DHLdef{def:block_floors_choice_of_exterior_level}. Let $l_J$ be the least minimizer of $C_{J0}$ over the $275$ choices. Fix this $l_J$ throughout selection $J$. Let $A_0$ be the resulting base at the original prices of case $6$.
\end{definition}

\begin{lemma}[Exterior saving]\label{lem:block_floors_exterior_saving}
For $a_0:=990807626653353887575942$ we have $a_0-1<10^{24}A_0<a_0+4$ and $A_0-A_{\rm s}>.00000062051386459635$.
\end{lemma}
\begin{proof}
The original levels are available at $l=0$ or $274$, since $|1.5t-.41662|\le.02738$ on the marked exterior interval. The factor multiplying $C_{J0}$ is positive and independent of $l$. The other three charges do not change. Minimizing separately for each selection thus preserves the old upper bound for the rounded charge at any fixed prices.

For $j=0,\ldots,5$ initialize $R_{jl}(8192):=0$. For $i=8192,\ldots,K_j+1$ use
\[
 R_{jl}(i-1):=R_{jl}(i)+\lceil10^{54}d'_{ij}/p(z_l(ih))\rceil.
\]
Minimize $\sum_{j=0}^5 R_{jl}(\widetilde p_{Jj0})$ in increasing order of $l$, retaining the first minimum. The unmarked terms are constant in this calculation. This gives $122$ distinct choices with minimum zero and maximum $153$, $\sum_J l_J=29525$ and $\sum_J Jl_J=24403438$ in the order of \DHLdef{def:integer_shifts_two_orders_of_selections}.

Restore the unmarked terms and use the three other intervals of \DLT{selection_levels_contribution_before_projection}. Summing $\lceil C_{Jd}q_JS_J/s_{Jd}\rceil$ over $J,d$ and taking the floor after division by $10^{30}$ gives $6013714738810362053751$. Subtract this integer from $723685744390118596671616+273135597002045652958077$ to obtain $a_0$. The number of terms and price ratios are unchanged, so the rounding bound in \DLT{selection_levels_contribution_before_projection} applies. Subtract its upper endpoint from the new lower endpoint to obtain the gain.
\end{proof}

\begin{definition}[Joint tests at the new levels]\label{def:block_floors_joint_tests_at_levels}
Use Definitions~\ref{def:all_integer_shifts}--\ref{def:integer_shifts_joint_coefficient} at the short levels of \DHLdef{def:block_floors_choice_of_exterior_level}, with $N:=10^{-9}v_n^{\rm f}$ in \DHLdef{def:integer_shifts_mixed_norm_data}. Use all $551$ positions and the sets of \DHLdef{def:short_row_and_exterior_sums}. Denote the resulting bounds and coefficients by $\nu_{an}$ and $K_{an}$.
\end{definition}

\begin{lemma}[Joint coefficients]\label{lem:block_floors_joint_coefficients}
Each test has squared norm at most $\nu_{an}$ and $K_{an}\ge0$. The strict mixtures occur at $19296$ distinct pairs of level and shift.
\end{lemma}
\begin{proof}
\DLT{selection_levels_recovery} gives $3292$ distinct active levels in $(.281,.4149]$. All lie in the range of Lemmas~\ref{lem:integer_shifts_mass_at_all_orders}--\ref{lem:integer_shifts_disjoint_contributions}. Repeating the cell sums of \DLT{integer_shifts_comparison_of_product_masses} at these levels gives
\[
 \sum_z\sum_{n=230}^{552}10^{27}B_n^*(z)=313807842313693777398472328949543.
\]
The least excess over $10^{27}M_n^{[3]}(z)$ in the same units is $713760233481047560355517$. Thus $M_n^*\ge.0007$ for $n\ge230$. At smaller shifts $N\le2.142271670$ by Lemmas~\ref{lem:restricted_multipliers_integer_norm_bounds}, \ref{lem:five_factor_early_position_gains}, \ref{lem:pair_floors_sixty_improved_ceilings} and~\ref{lem:block_floors_remaining_shifts}. These bounds give $\nu_{an}<1/z_a$ even after upward rounding.

\DLT{block_floors_remaining_shifts} supplies the listed norm in \DLT{integer_shifts_mixed_entry}. The submeasure is unchanged. Lemmas~\ref{lem:integer_shifts_mixed_entry} and~\ref{lem:integer_shifts_optimal_convex_combination} therefore give the squared norm bound for the recalculated mixture. Descend from $552$ using \DHLdef{def:integer_shifts_successive_lower_sums}. Apply the rational interval formula and the least integer square root majorant in \DLT{integer_shifts_joint_norm_calculation} at each level. The ceiling of $10^8\max_{z,n}z M_n^*$ is $25840480$. Counting $D<\min(N,S)$ through $260$ gives $19296$, all at shifts $217$ through $260$. Over the $1813892$ pairs taken once each the two integer sums are
\[
\begin{aligned}
 \sum_{z,n}10^{27}\nu_{an}&=3847795557397573485353834813157836,\\
 \sum_{z,n}10^{27}n\nu_{an}&=1236803317580883638084172003538802931.
\end{aligned}
\]
\end{proof}

\begin{definition}[First recovery]\label{def:block_floors_first_recovery}
At the original case $6$ prices use the recurrence of \DLT{selection_levels_recovery} over all positions of \DHLdef{def:block_floors_joint_tests_at_levels}. Use its $K_{an}$ in place of the maximum there. Denote the results by $g_{a0},E_{a0}$. Set $P_0:=A_0+\sum_a E_{a0}$.
\end{definition}

\begin{lemma}[Initial recovery]\label{lem:block_floors_initial_recovery}
We have $0\le g_{a0}<.817U_a$. The sum of the payment floors $\lfloor10^{28}E_{a0}\rfloor$ is $65255490321653891475225852$.
\end{lemma}
\begin{proof}
Use $Y^-_a$ from \DLT{short_row_limits_recovery}. For each $n$ sum the two roundings of $q_J F_J$ over $\widetilde f_{Jr}\ge i-n$. In the recurrence of \DLT{selection_levels_recovery} start with $Y^-_a/(1-z_a)^2$. Replace the running value at every position, also when its summand vanishes. Nesting follows as in \DLT{short_row_limits_projection_sets_and_coefficients} for every integer $n\ge2$. \DLT{block_floors_joint_coefficients} and lower rounding give $g_{a0}\le\sum_n K_{an}\widetilde\Delta_{an}$.

For $r=0,\ldots,7$ the ceilings of $10^8\max_i g_{a0}/U_a$ are $78946782$ in the first six groups and $81646135$ in the last two. Evaluate $E_{a0}$ by \DHLdef{def:short_group_projection_rounded_recovery}. For comparison let $s_r^\circ$ be the sum of the same payment floors with $v_n^\circ$ replacing $v_n^{\rm f}$, recomputing the joint coefficients. The active ranges of \DLT{short_row_limits_contribution_before_projection} give
\[
\begin{array}{c|r|r}
 r&s_r^\circ &\sum_i\lfloor10^{28}E_{a0}\rfloor \\ \hline
 0&62288765841535460140050285&62298785346061485286210820\\
 1&1538772130084421810103587&1539024123591524270885401\\
 2&900603808861937057391660&900759286854723066636469\\
 3&294109202567847078769812&294165951288269476519945\\
 4&15300306844455268439912&15303426734079079896860\\
 5&213661893096573440546&213707702131436586946\\
 6&188815434097945198164909&188844522442805250439312\\
 7&18391325552151762083134&18393956978873608050099
\end{array}
\]
The first sum is $65244971711437314888443845$. The gain from the $199$ new ceilings alone exceeds $.00000105186102165765$ after subtracting $11484$ units for the earlier floors.
\end{proof}

\begin{definition}[Prices at the revised levels]\label{def:block_floors_prices_at_levels}
In Definitions~\ref{def:ordered_prices_reference_rows}--\ref{def:ordered_prices_exterior_integers} use all $551$ positions, $g_{a0}$, $k_{an}:=z_a^2K_{an}$ of \DHLdef{def:block_floors_joint_tests_at_levels} and $C_{Jd}$ of \DHLdef{def:block_floors_least_charge_for_each_selection}. Use the resulting $a_J$ in Definitions~\ref{def:ordered_prices} and~\ref{def:ordered_prices_two_price_vectors} at $v=1$.
\end{definition}

\begin{lemma}[The second price vector]\label{lem:block_floors_adjusted_prices}
All $a_J$ are positive. The new prices satisfy the successive constraints with factors $4000,2,100$.
\end{lemma}
\begin{proof}
For each active row put $W_a:=d'_a/(1+(U_a-g_{a0})/U_a^2)^2$. At the original prices compute $X^-_{an}$ as in \DLT{block_floors_initial_recovery}. Use the following entries in the two cumulative sums of Lemma~\ref{lem:ordered_prices_positive_coefficients}, respectively,
\[
 \lfloor10^{36} W_a k_{a2}/H_a^2\rfloor\quad\text{at }i,\qquad
 \lfloor10^{36} W_a(k_{an}-k_{a,n+1})/(X^-_{an})^2\rfloor\quad\text{at }\max(5646,i-n),
\]
with $k_{a,553}:=0$. Sum through $b_{Jr}$ and $\widetilde f_{Jr}$ and then over the eight groups. These membership tests are unchanged. Applying \DHLdef{def:ordered_prices_exterior_integers} at the original $F_J$ gives
\[
\begin{aligned}
 \min_J a_J&=9437632791795648862018,\\
 \max_J a_J&=67879912707937792565027165550816131,\\
 \sum_J a_J&=11306113550597117098687281528321917144.
\end{aligned}
\]
Use the greatest integer whose square does not exceed $R_{Ji}$ and then impose the lower limit $10^9$. The order proved in Lemma~\ref{lem:ordered_price_minimization} is preserved by both operations. Substituting the three factors $800000/w_i$ gives the price constraints. For the four columns the sums are
\[
 (750400000000000000,1984809352206200,4641092278696100,597657920665022).
\]
\end{proof}

\begin{definition}[Second comparison]\label{def:block_floors_repriced_comparison}
At the prices of \DHLdef{def:block_floors_prices_at_levels} recompute $F_J$, the base $A_{\rm f}$ of \DHLdef{def:block_floors_least_charge_for_each_selection} and all quantities in \DHLdef{def:block_floors_first_recovery}. Write $g_{a1},E_{a1}$ for the results. Put $P_{\rm f}:=A_{\rm f}+\sum_a E_{a1}$ and $L_{\rm f}:=G'-P_{\rm f}$.
\end{definition}

\begin{lemma}[Recomputed base]\label{lem:block_floors_recomputed_base}
For $a_{\rm f}:=990808877765893110976155$ we have $a_{\rm f}-1<10^{24}A_{\rm f}<a_{\rm f}+4$.
\end{lemma}
\begin{proof}
The maximizing price ratio has $\lceil\max_{J,d} q_JS'_J/s'_{Jd}\rceil=2298206361192$. Keep every $l_J$ fixed and replace the four prices in the last sum of \DLT{block_floors_exterior_saving}. This gives
\[
 \lfloor10^{-30}\sum_{J,d}\lceil C_{Jd}q_JS'_J/s'_{Jd}\rceil\rfloor=6012463626271138653538.
\]
The short sum depends on $H_a$ and the levels, which have not changed. The same rounding error estimate as in \DLT{short_row_limits_contribution_before_projection} therefore gives the asserted endpoints.
\end{proof}

\begin{lemma}[Recomputed payments]\label{lem:block_floors_recomputed_payments}
We have $0\le g_{a1}<.817U_a$ and $g_{a1}\le\sum_n K_{an}\widetilde\Delta_{an}$ at the new prices.
\end{lemma}
\begin{proof}
Repeat \DLT{block_floors_initial_recovery} with $F_J:=S'_J/s'_{J0}$. Use this value in both $q_J/F_J$ and $q_J F_J$ before rounding at $26$ places. The membership tests and the signs of the coefficients are unchanged. Thus the same lower rounding proves the comparison to the increments. For $c_r:=\lceil10^8\max_i g_{a1}/U_a\rceil$ the integer results are
\[
\begin{array}{c|r|r}
 r&c_r&\sum_i\lfloor10^{28}E_{a1}\rfloor\\ \hline
 0&78952411&62289878518522907670143479\\
 1&78952411&1538758873252744694137895\\
 2&78952411&900664577256826616297884\\
 3&78952411&294177055163380721778036\\
 4&78952411&15305558268528159188736\\
 5&78952411&213767725424660411066\\
 6&81651956&188808398815781477432325\\
 7&81651956&18389291272410027437912
\end{array}
\]
The largest ceiling is $81651956$ and the payment floors sum to $s_{\rm f}:=65246196040278004026827333$.
\end{proof}

\begin{lemma}[Score]\label{lem:block_floors_score}
The score satisfies $P_{\rm f}>.9973334973699209113788367333$. Its gain over $P_{\rm s}$ exceeds $.00000354685963544886$.
\end{lemma}
\begin{proof}
For the base integer $a$ and the sum $s$ of payment floors set $d:=10^{28}-10^4(a+4)-s-11484$. For each score $P$ we have
\[
 d<10^{28}(1-P)<d+61484.
\]
Indeed the interval for the base has width $50000$ in these units and the payment floors lose less than $11484$. First retain $A_{\rm s}$ with each of the two sums in \DLT{block_floors_initial_recovery}. Next use $A_0$ with the second sum. Finally use Lemmas~\ref{lem:block_floors_recomputed_base} and~\ref{lem:block_floors_recomputed_payments}. This gives the four integers
\[
\begin{aligned}
 d_1&:=26684966893669772948534671, &d_2&:=26674448283453196361752664,\\
 d_3&:=26668243144807232765302664, &d_{\rm f}&:=26665026300790886211571183.
\end{aligned}
\]
The lower score endpoint is $1-10^{-28}(d_{\rm f}+61484)$. Subtracting successive integers starting with $d_{\rm s}$ of \DLT{selection_levels_deficit} and allowing $61484$ units per difference gives gains greater than
\[
 .00000155280034756,\quad .00000105186102165,\quad
 .00000062051386459,\quad .00000032168440163.
\]
For the total gain use $10^{-28}(d_{\rm s}-d_{\rm f}-61484)$. In particular the decrease in payments at the last step is included in the comparison.
\end{proof}

\begin{lemma}[Ratio]\label{lem:block_floors_ratio}
Put $q:=10276927169177560243$. Then $q<10^{20}(L_{\rm f}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Put $b:=25946497296160978149240$ and $d:=d_{\rm f}$. Then $L_{\rm f}-B'=1-P_{\rm f}$. By Lemma~\ref{lem:radial_masses_budget}, $b<10^{24}B'<b+1$. For the two endpoints in the proof of \DLT{block_floors_score} the integer differences are
\[
\begin{aligned}
 10^{20}d-10^4 q(b+1)&=112564741239740777744370000,\\
 10^4(q+1)b-10^{20}(d+61484)&=140649062450177228145600000.
\end{aligned}
\]
Both are positive. Division by the positive denominators proves the result.
\end{proof}

\begin{definition}[Signed form at the chosen levels]\label{def:block_floors_signed_form_at_chosen_levels}
Use \DHLdef{def:integer_shifts_joint_signed_form} with the tests of \DHLdef{def:block_floors_joint_tests_at_levels} and the quantities of \DHLdef{def:block_floors_repriced_comparison}. Write $\mathcal Q_{\rm f},\mathcal R_{\rm f},Z_{\rm f}$ for the resulting form, remainder and sum of images. Use $T_{\rm f}$ for the threshold of \DHLdef{def:integer_shifts_energy_at_joint_prices} with base $A_{\rm f}$.
\end{definition}

\begin{lemma}[Signed bound]\label{lem:block_floors_signed_bound}
For all $W$ we have $\mathcal Q_{\rm f}(W)\ge P_{\rm f}+\mathcal R_{\rm f}(W)+\|W-Z_{\rm f}\|^2$ and $\mathcal Q_{\rm f}(W)-1=\|W\|^2-T_{\rm f}$.
\end{lemma}
\begin{proof}
The short level is independent of $J$ in every row. \DLT{integer_shifts_unbounded_orders} gives the simultaneous one-variable limits and \DLT{block_floors_joint_coefficients} supplies the squared norm bounds for Lemma~\ref{lem:restricted_multipliers_local_contribution}. At the new prices \DLT{short_group_projection_orthogonality_within_row} gives orthogonality within each row. \DLT{block_floors_recomputed_payments} gives the lower payment comparison and positivity of the denominators. The expansion in Lemma~\ref{lem:restricted_multipliers_signed_square} therefore applies with the same exterior charge on both sides. This retains the products between different rows in $\mathcal R_{\rm f}$. \DLT{integer_shifts_exact_energy_difference} gives the equality by the same row expansion with $g_{a1}$.
\end{proof}

\begin{lemma}[New threshold]\label{lem:block_floors_threshold}
For $t:=123363133192507450671528024$ we have $t<10^{28}T_{\rm f}<t+61484$.
\end{lemma}
\begin{proof}
Evaluate $e_a$ of \DHLdef{def:integer_shifts_energy_at_joint_prices} with $d'_a,g_{a1}$ before rounding the payments. Taking floors at $28$ places and summing by group as in \DLT{integer_shifts_energy_thresholds} gives
\[
\begin{array}{c|r@{\qquad}c|r}
 0&29918468671191070457099232&4&13007526959810807822517\\
 1&698796063232758658827401&5&215545736925538274250\\
 2&496208272238028531137348&6&104803644012331264043041\\
 3&212009227656458675242258&7&8401900411176500671977
\end{array}
\]
Add the sum $31451910851438560433118024$ to $10^{28}-10^4(a_{\rm f}+4)$ to get $t$. \DLT{block_floors_recomputed_base} and the $11484$ floors give the width. The order of the selection sets in \DLT{integer_shifts_common_final_intervals} is unchanged. Thus Lemmas~\ref{lem:integer_shifts_change_of_order}--\ref{lem:integer_shifts_two_scalar_measurements} apply with the recomputed masses and directions. The arithmetic inner products required there remain to be bounded.
\end{proof}

\begin{definition}[A common auxiliary level]\label{def:common_auxiliary_level}
Set $z_*:=.4149$. At $z_*$ use Definitions~\ref{def:all_integer_shifts}--\ref{def:integer_shifts_joint_coefficient} with $N:=10^{-9}v_n^{\rm f}$ from \DLT{block_floors_remaining_shifts} through $260$. Write $T_n$ and $\nu_n$ for the test and its rounded squared norm bound, and put $v_n:=10^{27}\nu_n$.
\end{definition}

\begin{lemma}[Common ceilings]\label{lem:common_level_ceilings}
For $2\le n\le552$ we have $1\le\|T_n\|_{[1]}^2\le\nu_n<1/z_*$. The $\nu_n$ increase strictly.
\end{lemma}
\begin{proof}
The level $z_*$ occurs in case $6$ by the formula in \DHLdef{def:finite_score_levels} for group zero at $i=5646$. The block cut $t_n$ is independent of the row. Apply Lemmas~\ref{lem:integer_shifts_disjoint_contributions} and~\ref{lem:integer_shifts_additional_disjoint_interval} at $z_*$. For $n\le260$, \DLT{block_floors_remaining_shifts} bounds the first squared norm in \DLT{integer_shifts_mixed_entry}. The removed submeasure and the remaining Cauchy--Schwarz estimate are unchanged. \DLT{integer_shifts_optimal_convex_combination} gives the norm comparison, including the prime atom of mass one.

For the integer calculation take $B_n^*$ at $z_*$ as in \DLT{integer_shifts_coefficients_at_separate_limits}. Descend from $552$ by \DHLdef{def:integer_shifts_successive_lower_sums}. At $n\le260$ evaluate the three integrals on the intervals of \DLT{integer_shifts_joint_norm_calculation} and use the least integer with square at least $10^{24}(N-1-a)(S-1-b')$ for the upward square root in units of $10^{-12}$. Rounding the minimum quadratic value up at $27$ places, or rounding $S$ alone above $260$, gives
\[
\begin{array}{c|r}
 n&\sum v_n\\ \hline
 2\text{--}61&70870500608000000000000000000\\
 62\text{--}216&234150551324000000000000000000\\
 217\text{--}260&86014333870529343562688886867\\
 261\text{--}552&641018691174941241443188754673
\end{array}
\]
The extreme values satisfy
\[
\begin{gathered}
 \min_n(v_{n+1}-v_n)=440882839897535552964662,\\ v_{552}=2407180308551856621430382581.
\end{gathered}
\]
In particular $4149v_{552}<10^{31}$.
\end{proof}

\begin{lemma}[Comparison of ceilings]\label{lem:common_level_comparison_of_ceilings}
At each shift the common ceiling is minimal for the two lists of short levels in the proof.
\end{lemma}
\begin{proof}
Take the distinct short levels in Definitions~\ref{def:short_row_degree_limits} and~\ref{def:selection_short_levels} separately. For each level $z$ perform the calculation in \DLT{common_level_ceilings} at $z$ to obtain $v_n(z)$. Subtract $v_n$ before counting strict inequalities. For the $3355$ and $3292$ levels respectively, the minimum difference is zero in each list. The counts of positive differences are $1126944$ and $1105776$. The sums of $v_n(z)$ over the levels and positions are respectively
\[
3918391559557418942236074518166648,\qquad
3847795557397573485353834813157836.
\]
Since both lists contain $z_*$, the minimum at each shift is attained there.
\end{proof}

\begin{definition}[Lengths]\label{def:common_level_lengths}
In the order of \DHLdef{def:integer_shifts_two_orders_of_selections} put $j(J):=1+\lfloor16(J-1)/938\rfloor$. Write $q_J^0$ for the length in case $6$. Set $q_J:=10^{-14}\lfloor10^{10}q_J^0 l_{j(J)}\rfloor$, using \DHLdef{def:common_level_length_multipliers}.
\end{definition}

\begin{definition}[Length multipliers]\label{def:common_level_length_multipliers}
Read $l_1,\ldots,l_{16}$ in row order.
\[
\begin{array}{rrrrrrrr}
10143&10202&10237&10231&10022&10051&9897&9974\\
9981&9943&9945&9952&10191&10364&10455&10725
\end{array}
\]
\end{definition}

\begin{definition}[Two choices of cap]\label{def:common_level_two_choices_of_cap}
Keep the cutoffs of case $6$ and the prices of \DHLdef{def:block_floors_prices_at_levels}. For $l=0,1$ use the short levels $z'_a$ of \DHLdef{def:fixed_tests_two_assignments_of_levels}. Set $\delta_{J0}:=.016$ and $\delta_{J1}:=d_1(b_{J0})$ with $d_1$ from \DHLdef{def:fixed_tests_short_caps}.
\end{definition}

\begin{definition}[Exterior adjustment]\label{def:common_level_exterior_adjustment}
For $k=0,\ldots,274$ put $f(u):=\operatorname{sgn}(u)\min(\delta_{Jl},(|u|-k/10^4)_+)$. On marked exterior rows use $1.2499-3.5t+f(1.5t-.41662)$. Take the least $k$ minimizing $C_{J0}$ of \DHLdef{def:ordered_prices_exterior_integers} for this $J,l$. Retain all other charges.
\end{definition}

\begin{lemma}[Admissible pairs]\label{lem:common_level_admissible_pairs}
The pair and exponent bounds of Lemma~\ref{lem:fixed_tests_pairs_in_selection} hold on its full stated ranges for both choices of cap.
\end{lemma}
\begin{proof}
On marked short members $i\le b_{Jr}$ the cap is at least $\delta_{Jl}$, since $b_{Jr}\le b_{J0}$ and $d_1$ is nonincreasing. For $l=0$ this holds for every short row. The exterior correction has magnitude at most $\delta_{Jl}$. Thus the sum of the two levels plus $3.5T+2\gamma$ is at most $2.49994$ for a marked short member and a marked exterior. For two marked exteriors in $J$ the same odd nondecreasing $1$-Lipschitz function is used. \DLT{block_floors_pair_inequalities_for_levels} gives the required inequality for their sum, since its argument uses only these properties. A positive correction is at most its argument, so the bound against an unmarked row is unchanged. The endpoint signs and monotonicity give the same exterior range $[.2139,.344]$. Apply \DLT{selection_levels_strict_margins} with the unchanged degree and gap bounds.
\end{proof}

\begin{definition}[Revised base]\label{def:common_level_base}
For each $l$ let $A_l^*:=m'_*+R_l^*-C_l^*$ use the short sum and exterior charge of \DHLdef{def:fixed_tests_ordinary_term} with Definitions~\ref{def:common_level_lengths}--\ref{def:common_level_exterior_adjustment}. Recompute $H_a,U_a,Y_a,X_{an}$ with $q_J$, $z'_a$ and the sets $\widetilde S_{an}$.
\end{definition}

\begin{lemma}[Base intervals]\label{lem:common_level_base_intervals}
We have $a_l-1<10^{24}A_l^*<a_l+4$ for the integers $a_l$ computed below.
\end{lemma}
\begin{proof}
The integers $10^{14}q_J$ have minimum $293$ and sum $301095467159905171012$. The ceiling of the largest $q_JS_J/s_{Jd}$ is $2331070712157$. With each cap value in turn replace $.01055$ in the recurrence of \DLT{block_floors_exterior_saving} by that cap. Minimize the sum over the six marked groups for each selection. The numbers of distinct minimizers are $120,13$, the maxima are $153,32$ and the minima are zero. The sums of $k$ are $29512,247$ and the sums of $Jk$ are $24394771,165970$, respectively.

Sum $q_J$ from larger to smaller cutoffs in each group to form $H_a$. Use the downward rounding of the short sum and both upward roundings of the charge in \DLT{short_row_limits_contribution_before_projection}. The floors at $24$ places, in integer units, are
\[
\begin{array}{c|rr}
 l&\lfloor10^{24}\widehat R_l^*\rfloor&\lfloor10^{24}\widehat C_l^*\rfloor\\ \hline
 0&273147212027172178923532&6086585738074302217879\\
 1&273202075625416907528546&6086876210750985324836
\end{array}
\]
Add the short integer to $723685744390118596671616$ and subtract the charge integer. This gives
\[
 a_0:=990746370679216473377269,\qquad a_1:=990800943804784518875326.
\]
The maximum multiplier is below $10^{13}$, so the error estimate of \DLT{short_row_limits_contribution_before_projection} still applies. Including the three final floors gives the intervals.
\end{proof}

\begin{definition}[Payments for the common tests]\label{def:common_test_payments}
Set $K_{an}^*:=(1/\nu_n-z'_a)/(z'_a)^2$. Use \DHLdef{def:short_group_projection_rounded_recovery} at $z'_a$ with these coefficients and every $2\le n\le552$. Write $g_a,E_a$ for the results at cap choice $l$. Put $P_l^*:=A_l^*+\sum_a E_a$ and $L_l^*:=G'-P_l^*$.
\end{definition}

\begin{lemma}[Recovery]\label{lem:common_level_recovery}
We have $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}^*\widetilde\Delta_{an}$ at the revised short level.
\end{lemma}
\begin{proof}
The short levels satisfy $0<z'_a\le z_*$ by Lemma~\ref{lem:fixed_tests_ordinary_intervals}. Thus $K_{an}^*>0$ by \DLT{common_level_ceilings}. The selection sets have not changed. Their nesting and containment of $A_a$ follow from \DLT{short_row_limits_projection_sets_and_coefficients}. \DLT{short_group_projection_orthogonality_within_row} gives nonnegative increments for the new positive masses. The downward and upward roundings of \DLT{short_group_projection_lower_differences} therefore give the lower comparison for $g_a$.

For each group enter $q_J/F_J$ rounded down at $26$ places at $b_{Jr}$. Enter $q_JF_J$ rounded down and up separately at $\widetilde f_{Jr}$. Take suffix sums, starting at $i$ for the first array and at $\max(5646,i-n)$ for the other two. Every reciprocal uses a positive mass since $10^{14}q_J\ge293$, $F_J\ge1$ and $A_a$ is nonempty. For each $n$ take the positive part of the lower difference, multiply by $K_{an}^*$ and round down at $27$ places. For both choices the ceilings of $10^8\max_i g_a/U_a$ are $78951120$ in groups $0$ through $5$ and $81650629$ in groups $6,7$.

Using the resulting $g_a$ in the payment formula gives the sums of $\lfloor10^{28}E_a\rfloor$ by group
\[
\begin{array}{c|rr}
 r&l=0&l=1\\ \hline
0&63928089885881319636209688&63398892665000793937390849\\
1&1573818778806270691988574&1567927525239978453406420\\
2&922750986523374747306618&918089792364011360009393\\
3&301575246919499215504266&301541017859830043063411\\
4&15782492115487181119744&15779625553418688432080\\
5&222153402677427027153&222087451918677499624\\
6&194635404941424699773357&194635404941424699773357\\
7&18964563836040295365781&18964563836040295365781
\end{array}
\]
The totals are $s_0:=66955839512426093894295181$ and $s_1:=66416052682247416154940915$.
\end{proof}

\begin{lemma}[Score at the common level]\label{lem:score_at_common_level}
We have $P_1^*>.9974425490730092604908190915$ and $P_1^*-P_1^{\rm f}>.00009361614174966$.
\end{lemma}
\begin{proof}
Define $d_l:=10^{28}-10^4(a_l+4)-s_l-11484$ with $a_l,s_l$ from Lemmas~\ref{lem:common_level_base_intervals} and~\ref{lem:common_level_recovery}. Then $d_l<10^{28}(1-P_l^*)<d_l+61484$. The base interval contributes $50000$ units of width and the payment floors contribute at most $11484$. The two values are
\[
 d_0=25580453695409172332963335,\qquad d_1=25574509269907395091747601.
\]
Subtract $d_1+61484$ from $10^{28}$ for the score and from $26510670687404023885532955$ in Lemma~\ref{lem:fixed_tests_deficits_at_two_assignments} for the gain.

To isolate the change of auxiliary level, keep $l=1$, the new lengths, prices and all short and exterior levels. Repeat \DLT{common_level_recovery} with $v_n(z)$ in place of $v_n$, where $z$ is the original short level in case $6$. The sum of payment floors is $65477618438928887850583083$. Subtracting this sum and $11484$ from $s_1$ gives a gain exceeding $.00009384342433185$ in score from the common tests alone.
\end{proof}

\begin{lemma}[Ratio endpoints]\label{lem:common_level_ratio_endpoints}
For $l=0,1$ we have $q_l<10^{20}(L_l^*/B'-1)<q_l+1$, where $q_0:=9858923693408911376$ and $q_1:=9856632661431097255$.
\end{lemma}
\begin{proof}
Take $b$ from Lemma~\ref{lem:radial_masses_budget} and $d_l$ from the proof of Lemma~\ref{lem:score_at_common_level}. The two differences $10^{20}d_l-10^4q_l(b+1)$ and $10^4(q_l+1)b-10^{20}(d_l+61484)$ are
\[
\begin{array}{c|rr}
0&2725000404749293343840000&250492983319926399034800000\\
1&167199173214462245665450000&86018833420533224854400000
\end{array}
\]
They are positive. The result follows by division since $B'>0$ and $L_l^*-B'=1-P_l^*$.
\end{proof}

\begin{definition}[Signed form for the common tests]\label{def:common_test_signed_form}
In \DHLdef{def:integer_shifts_joint_signed_form} use $A_l^*,g_a,U_a$, the direction of \DHLdef{def:restricted_multipliers_local_directions} at $z'_a$ and the image of $T_n$ with ceiling $\nu_n$. Denote the form, remainder and sum of images by $\mathcal Q_l^*,\mathcal R_l^*,Z_l^*$. Write $T_l^*$ for the threshold of \DHLdef{def:integer_shifts_energy_at_joint_prices} with this base.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:common_level_signed_comparison}
For every $W$, $\mathcal Q_l^*(W)\ge P_l^*+\mathcal R_l^*(W)+\|W-Z_l^*\|^2$ and $\mathcal Q_l^*(W)-1=\|W\|^2-T_l^*$.
\end{lemma}
\begin{proof}
Adjoin $L_{z'_a}$ and the profiles at $z_*$ simultaneously by Lemmas~\ref{lem:ordered_slices_local_mixed_averages} and~\ref{lem:integer_shifts_unbounded_orders}. The product cut in \DLT{integer_shifts_support} is unchanged. Write $\sigma$ and $\tau$ for their row images, with $\tau$ corresponding to $T_n$. The local calculation is
\[
 2h_{an}-\|w_{an}\|^2
 =\frac{2}{\nu_n(z'_a)^2}-\frac{\|\tau\|^2}{\nu_n^2(z'_a)^2}-\frac1{z'_a}
 \ge K_{an}^*,
\]
where the first step expands the square as in Lemma~\ref{lem:fixed_tests_local_direction_at_two_levels}, cancelling both mixed terms, and the second uses \DLT{common_level_ceilings}. This needs no equality between the two levels. Apply \DLT{short_group_projection_orthogonality_within_row} within each row and \DLT{common_level_recovery} in the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_square}. The products between distinct rows remain in $\mathcal R_l^*$. The row identity in \DLT{integer_shifts_exact_energy_difference} gives the equality.

For $l=1$, evaluating $\lfloor10^{28}e_a\rfloor$ from \DHLdef{def:integer_shifts_energy_at_joint_prices} in the order of \DLT{common_level_recovery} gives the eight sums
\[
\begin{array}{r|r@{\qquad}r|r}
0&30586568316788772722085618&4&13616751582034764030908\\
1&716093257194351235533629&5&226764191182494963147\\
2&509552810932131353775203&6&111041826382935766271293\\
3&220464438960745860668992&7&8854814934844282040676
\end{array}
\]
Their sum is $32166401702787442548426855$. Set $t:=124156963654942253795126855$. This equals the sum plus $10^{28}-10^4(a_1+4)$. The same rounding count gives $t<10^{28}T_1^*<t+61484$. The one-variable limits do not establish the shifted prime comparison or the required signed estimate.
\end{proof}

\begin{definition}[Common tests with the added prime]\label{def:common_tests_with_added_prime}
Keep both choices of \DHLdef{def:common_test_payments}, including the selected $k$ in every column of a selection. On the first exterior intervals replace $p(y)$ by $p_{.25}(y)$ of \DHLdef{def:extra_exterior_prime_one_factor_mass}. Write $C_l^\circ$ for the charge and $A_l^\circ:=A_l^*+C_l^*-C_l^\circ$.
\end{definition}

\begin{definition}[Combined score]\label{def:common_level_combined_score}
Put $P_l^\circ:=A_l^\circ+\sum_a E_a$, $L_l^\circ:=G'-P_l^\circ$ and $\mathcal Q_l^\circ(W):=\mathcal Q_l^*(W)+C_l^*-C_l^\circ$.
\end{definition}

\begin{lemma}[Charges at cutoff $.25$]\label{lem:common_level_quarter_cutoff_charges}
We have $a_l^\circ-1<10^{24}A_l^\circ<a_l^\circ+4$ for the integers below and $C_1^*-C_1^\circ>.00007053527227391$.
\end{lemma}
\begin{proof}
Each adjustment in \DHLdef{def:common_level_exterior_adjustment} is bounded above by $(1.5t-.41662)_+$. Hence the marked exterior levels are at most $\widehat z_{ij}$ of \DHLdef{def:fixed_selections_exterior_upper_levels}. The first degrees are unchanged. By Lemma~\ref{lem:extra_exterior_prime_size_of_cofactor} their levels are at most $.31342783203125$ and the additional cofactor is below $x^{.084}$. The least level is $.2139$. Lemmas~\ref{lem:extra_exterior_prime_mass_and_diagonal} and~\ref{lem:extra_prime_simultaneous_exterior_profiles} apply at every chosen level, including those of the unmarked columns.

For each $J$ add $\lceil10^{54}d'_{ij}/p_{.25}(y)\rceil$ over $\widetilde p_{Jj0}<i\le8192$ and all nine columns. The unweighted sums of these integers over the $938$ selections for $l=0,1$, in order, are
\[
\begin{gathered}
3344664326238175276733708914980435964778564769434614345,\\
3344853193035514869359352314026912523061137590214551303.
\end{gathered}
\]
Multiply each selection sum by its $q_JF_J$, round up and add the three remaining intervals as in \DLT{common_level_base_intervals}. For each choice take the floor after division by $10^{30}$. The new integer and the saving over the earlier charge integer are
\[
\begin{array}{c|rr}
0&6016022455141332301595&70563282932969916284\\
1&6016340938477069186547&70535272273916138289
\end{array}
\]
Adding these savings to the respective base integers gives
\[
 a_0^\circ:=990816933962149443293553,\qquad a_1^\circ:=990871479077058435013615.
\]
The bound on the number of roundings in \DLT{common_level_base_intervals} is unchanged. Subtracting the upper endpoint of the earlier base from the lower endpoint of the new one proves the saving.
\end{proof}

\begin{lemma}[Combined score]\label{lem:common_level_combined_score}
We have $P_1^\circ>.9975130843452831766291080915$ and $P_1^\circ-P_4^+>.00009488218557968$.
\end{lemma}
\begin{proof}
The sets, levels, lengths and prices used in \DLT{common_level_recovery} are unchanged. In particular the payment totals do not change. Put $d_l^\circ:=10^{28}-10^4(a_l^\circ+4)-s_l-11484$ with $s_l$ as in that lemma. Then $d_l^\circ<10^{28}(1-P_l^\circ)<d_l^\circ+61484$ as in Lemma~\ref{lem:score_at_common_level}, with
\[
 d_0^\circ=24874820866079473170123335,\qquad d_1^\circ=24869156547168233708857601.
\]
For the two conclusions subtract $d_1^\circ+61484$ from $10^{28}$ and from $25817978402965045953032955$ in Lemma~\ref{lem:extra_exterior_prime_deficits}, respectively. The charge difference enters only once.
\end{proof}

\begin{lemma}[Combined ratios]\label{lem:common_level_combined_ratios}
For $l=0,1$ we have $q_l<10^{20}(L_l^\circ/B'-1)<q_l+1$, where $q_0:=9586966819509749657$ and $q_1:=9584783742986323295$.
\end{lemma}
\begin{proof}
Use $b$ of Lemma~\ref{lem:radial_masses_budget}. The differences $10^{20}d_l^\circ-10^4q_l(b+1)$ and $10^4(q_l+1)b-10^{20}(d_l^\circ+61484)$ are
\[
\begin{array}{c|rr}
0&48063669372609054396630000&205157033920805629599200000\\
1&20555367415956151309050000&232665357708223766950400000
\end{array}
\]
Both are positive in each row. Divide by the positive denominators and use $L_l^\circ-B'=1-P_l^\circ$.
\end{proof}

\begin{lemma}[Signed comparison at cutoff $.25$]\label{lem:common_level_quarter_cutoff_comparison}
For all $W$ we have $\mathcal Q_l^\circ(W)\ge P_l^\circ+\mathcal R_l^*(W)+\|W-Z_l^*\|^2$.
\end{lemma}
\begin{proof}
Add $C_l^*-C_l^\circ$ to both sides of \DLT{common_level_signed_comparison}. This leaves every cross term in its remainder. For $l=1$ set $T_1^\circ:=1-A_1^\circ+\sum_a e_a$. Then $\mathcal Q_1^\circ(W)-1=\|W\|^2-T_1^\circ$. Put $t:=123451610932203092412236855$. The sum in that lemma plus $10^{28}-10^4(a_1^\circ+4)$ equals $t$. Hence $t<10^{28}T_1^\circ<t+61484$. The unweighted estimate of Lemma~\ref{lem:extra_exterior_prime_progressions} leaves the weighted mixed terms to be estimated.
\end{proof}

\begin{definition}[Variable comparison]\label{def:common_level_variable_comparison}
Use \DHLdef{def:fixed_selections_variable_masses_and_levels} with all $q_J>0$, $F_J\ge1$ and $0<\zeta_a\le z_a$. Put $m_J:=q_JF_J$, $c_J:=10^{-54}C_J^{\rm v}$ from \DHLdef{def:extra_exterior_prime_unrestricted_primary_cost}. For $0<\gamma\le1$ allow any exterior cost $C\ge\gamma\sum_J m_Jc_J$.
\end{definition}

\begin{definition}[Available masses]\label{def:common_level_available_masses}
Put $I_{a1}:=A_a$ and $I_{an}:=\widetilde S_{an}$ for $2\le n\le552$. Set $x_{an}:=\sum_{J\in I_{an}}m_J$. Take any nested sets $A_a\subseteq S_{an}\subseteq I_{an}$ for $n\ge2$ and let $X_{an}:=\sum_{J\in S_{an}}m_J$.
\end{definition}

\begin{definition}[Allowed improvement]\label{def:common_level_allowed_improvement}
Set $b_{a2}:=Y_a/H_a^2-1/X_{a2}$ and $b_{an}:=1/X_{a,n-1}-1/X_{an}$ for $3\le n\le552$. For $0\le\epsilon<1$ put $k_{an}(\epsilon):=1/\nu_n-\zeta_a+\epsilon(1-1/\nu_n)$ with $\nu_n$ from \DHLdef{def:common_auxiliary_level}.
\end{definition}

\begin{definition}[Relaxed score]\label{def:common_level_relaxed_score}
Let $0\le g_a\le U_a^2\sum_{n=2}^{552} k_{an}(\epsilon)b_{an}$. Put $P(g):=m'_* -C+\sum_a d'_a/(1+(U_a-g_a)/U_a^2)$ and $L(g):=G'-P(g)$.
\end{definition}

\begin{lemma}[Included scores]\label{lem:common_level_included_scores}
All four scores $P_l^*,P_l^\circ$ are included at $\epsilon=0$, $\gamma=1$. The allowed increase of $1/\nu_n$ is $\epsilon(1-1/\nu_n)$.
\end{lemma}
\begin{proof}
Since $A_a\subseteq S_{a2}$, Cauchy--Schwarz gives $H_a^2\le Y_aX_{a2}$. Nesting gives the other nonnegative differences. At level $\zeta_a$, \DHLdef{def:short_group_projection_increments} gives $\Delta_{an}=\zeta_a^2U_a^2 b_{an}$. The exact contribution at shift $n$ with the common ceiling is therefore $U_a^2 k_{an}(0)b_{an}$. Increasing its reciprocal by the stated amount replaces $k_{an}(0)$ by $k_{an}(\epsilon)$.

For the four scores use $S_{an}=I_{an}$ and $\zeta_a=z'_a$. \DLT{common_level_recovery} bounds the rounded recovery by the sum of the exact contributions. The short term plus its payment equals the row fraction by \DLT{integer_shifts_exact_energy_difference}. By \DLT{common_level_quarter_cutoff_charges} the first exterior levels are at most $\widehat z_{ij}$. Lemma~\ref{lem:extra_exterior_prime_mass_and_diagonal} gives $p_a(y)\le y$ at both primary cutoffs. Thus even the first interval alone contributes at least $m_J c_J$ for selection $J$ by the downward roundings of \DHLdef{def:extra_exterior_prime_unrestricted_primary_cost}.
\end{proof}

\begin{definition}[Reciprocal weights]\label{def:common_level_reciprocal_weights}
Set $w_{a1}:=1-1/\nu_2$, $w_{an}:=1/\nu_n-1/\nu_{n+1}$ for $2\le n<552$ and $w_{a,552}:=1/\nu_{552}-z_a$. Put $R_a(x):=\sum_{n=1}^{552}w_{an}/x_{an}$.
\end{definition}

\begin{lemma}[All $551$ shifts]\label{lem:common_level_all_shifts}
Every active row satisfies $(U_a-g_a)/U_a^2\ge(1-\epsilon)R_a(x)>0$.
\end{lemma}
\begin{proof}
Suppress $a$. \DLT{common_level_ceilings} gives $w_n\ge0$ and $w_{552}>0$. The unmodified sum satisfies
\[
\begin{aligned}
 1/U-\sum_{n=2}^{552}k_n(0)b_n
 &=\frac{1-\zeta}{H}-\frac{k_2(0)Y}{H^2}+\sum_{n=2}^{551}\frac{w_n}{X_n}+\frac{k_{552}(0)}{X_{552}}\\
 &\ge\frac{1-1/\nu_2}{H}+\sum_{n=2}^{551}\frac{w_n}{X_n}+\frac{k_{552}(0)}{X_{552}}\\
 &\ge R(x),
\end{aligned}
\]
where the first step collects the reciprocal differences, the second uses $Y\le H$ and the third uses $H\le x_1$, $X_n\le x_n$ and $\zeta\le z$. Also $\sum b_n=Y/H^2-1/X_{552}\le1/H$. Hence $1/U-(1-\zeta)\sum b_n\ge0$. Now $k_n(\epsilon)=(1-\epsilon)k_n(0)+\epsilon(1-\zeta)$. Interpolation and the upper bound for $g$ prove the result.
\end{proof}

\begin{definition}[Reference multipliers]\label{def:common_level_reference_multipliers}
Read $r_1,\ldots,r_{16}$ in row order.
\[
\begin{array}{rrrrrrrr}
10140&10169&10205&10195&10166&9773&10323&10518\\
10306&10176&10091&10219&10523&10806&10993&11852
\end{array}
\]
\end{definition}

\begin{definition}[Reference sums]\label{def:common_level_reference_sums}
Use $\bar m_J:=q_J^0r_{j(J)}/10^4$ from Definitions~\ref{def:common_level_lengths} and~\ref{def:common_level_reference_multipliers}. Put $\bar x_{an}:=\sum_{J\in I_{an}}\bar m_J$, $u_{an}:=10^{-24}\lfloor10^{24}w_{an}/\bar x_{an}\rfloor$, $r_a:=\sum_n u_{an}$ and $p_a:=1/(1+r_a)$.
\end{definition}

\begin{definition}[Linear upper bound]\label{def:common_level_linear_upper_bound}
Set $D_J:=\sum_{a,n:J\in I_{an}}\lceil10^{36}d'_ap_a^2 u_{an}/\bar x_{an}\rceil$. For $0\le t\le1$ define $U(t):=m'_*+\sum_a d'_a(1-tp_ar_a)^2$.
\end{definition}

\begin{lemma}[Dual inequality]\label{lem:common_level_dual_inequality}
For $t^2\le\gamma(1-\epsilon)$ we have $P(g)\le U(t)+\gamma\sum_Jm_J(10^{-36}D_J-c_J)$.
\end{lemma}
\begin{proof}
Write $c:=1-\epsilon$ and suppress the row index. Use Cauchy--Schwarz on the sum $1=(1-tpr)+\sum_n tp u_n$ with weights $1,cw_n/x_n$, omitting zero weights since then $u_n=0$. This gives
\[
\begin{aligned}
 \frac{1}{1+cR(x)}
 &\le (1-tpr)^2+\frac{t^2}{c}p^2\sum_{w_n>0}\frac{u_n^2x_n}{w_n}\\
 &\le (1-tpr)^2+\gamma p^2\sum_n\frac{u_n x_n}{\bar x_n},
\end{aligned}
\]
where the first step is the weighted inequality and the second uses $t^2\le\gamma c$ and $u_n\bar x_n\le w_n$. Apply \DLT{common_level_all_shifts} to each row, multiply by $d'_a$ and expand $x_{an}$. The coefficient of $m_J$ is at most $\gamma10^{-36}D_J$ before subtracting the charge of \DHLdef{def:common_level_variable_comparison}.
\end{proof}
\begin{lemma}[The $938$ charge comparisons]\label{lem:common_level_charge_comparisons}
Every selection satisfies $10^{-36}D_J<c_J$.
\end{lemma}
\begin{proof}
Use \DHLdef{def:extra_exterior_prime_unrestricted_primary_cost}. For each exterior column sum $\lfloor 10^{54}d'_{ij}/\widehat z_{ij}\rfloor$ downwards from $8192$ to just above $\widetilde p_{Jj0}$. Add all nine sums for each $J$. This gives
\[
 \min_J C_J^{\rm v}=11406386906607468089397828320715067113997
\]
as in Lemma~\ref{lem:extra_exterior_prime_limit_of_enlarging_divisor_sets}.

For each group $r$ add $10^{18}\bar m_J$ at $b_{Jr}$ and $\widetilde f_{Jr}$ in two separate arrays. Take suffix sums. For row $a=(i,r)$ read $10^{18}\bar x_{a1}$ at $i$ in the first and $10^{18}\bar x_{an}$ at $\max(5646,i-n)$ in the second for $n\ge2$. Write $B_{an}$ for these integers. For each $n$ compute $h_{an}:=\lfloor10^{42}w_{an}/B_{an}\rfloor$ and $h_a:=\sum_n h_{an}$. The largest $h_a$ is $28107681421206011159587093$.

In two zero arrays add the integers
\[
 \lceil \frac{10^{36}(10^{42}d'_a)h_{an}}{B_{an}(10^{24}+h_a)^2}\rceil
\]
at the same respective indices, where $10^{42}d'_a$ is read from $D_{36\mathrm d}$. Indeed $u_{an}=10^{-24}h_{an}$ and $p_a=10^{24}/(10^{24}+h_a)$. Take prefix sums. For each $J$ add the entries at $b_{Jr}$ and $\widetilde f_{Jr}$ respectively and sum over $r$. Each prefix includes precisely the corresponding memberships in $I_{an}$, so this gives $D_J$.

As a check on the addition we obtain
\[
 \sum_{J=1}^{938}D_J=3297579409416654875880847368845384710.
\]
Compute $\lceil10^{26}D_J/C_J^{\rm v}\rceil$ by division with remainder. The maxima on seven consecutive blocks of $117$ selections followed by the last $119$ are
\[
\begin{array}{rrrr}
99748984&99784560&99755924&99913471\\
99940214&99980584&99958449&99955193
\end{array}
\]
They are all below $10^8$, proving the strict inequalities.
\end{proof}

\begin{lemma}[Limit of the fixed comparison]\label{lem:common_level_limit_of_fixed_comparison}
We have $P(g)<.99776906$ at $(\gamma,\epsilon)=(1,0)$ and $P(g)<.99998831$ whenever $\gamma(1-\epsilon)\ge.6889$.
\end{lemma}
\begin{proof}
In \DLT{common_level_dual_inequality} use $t=1$ at $(1,0)$ and $t=.83$ throughout the second range, since $.83^2=.6889$. \DLT{common_level_charge_comparisons} makes every linear coefficient negative. To bound $U(t)$ from above, sum
\[
 \lceil 10^{24}d'_a(1-t+t\,10^{24}/(10^{24}+h_a))^2\rceil
\]
using $h_a$ from \DLT{common_level_charge_comparisons}. In the two cases the group sums are
\[
\begin{array}{c|rr}
 r&t=1&t=.83\\ \hline
0&270280368809346053079260&272386672325596607740468\\
1&2920203129664803820615&2977661070236512584948\\
2&623566310705459383236&658300206284708093593\\
3&88998137280258774729&102273752610838876065\\
4&2867610970667158737&3634599763362330662\\
5&25201730631596168&37269673593195617\\
6&117970916615229389424&124115374716076601718\\
7&49313191483582108695&49870002043774267178
\end{array}
\]
Add $\lceil10^{24}m'_*\rceil=723685744390118596671617$ in both cases. This gives the integer upper bounds
\[
\begin{aligned}
 10^{24}U(1)&\le997769057697915281982481,\\
 10^{24}U(.83)&\le999988308991044070361866.
\end{aligned}
\]
Divide by $10^{24}$.
\end{proof}

\begin{lemma}[Obstruction for the finite ratio]\label{lem:common_level_obstruction_for_finite_ratio}
We have $L(g)/B'>1.0859824$ at $(\gamma,\epsilon)=(1,0)$ and $L(g)/B'>1.0004505$ for $\gamma(1-\epsilon)\ge.6889$.
\end{lemma}
\begin{proof}
The ratio is $1+(1-P(g))/B'$. Subtract each integer at the end of the proof of \DLT{common_level_limit_of_fixed_comparison} from $10^{24}$ and divide the difference by $25946497296160978149241$, the upper endpoint for $10^{24}B'$ in Lemma~\ref{lem:radial_masses_budget}. The quotients exceed $.0859824$ and $.0004505$, respectively.

In particular the obstruction persists at $\gamma=.6889$ with the current ceilings, or at $\gamma=1$ with each reciprocal increased by $.3111$ of its distance to one. The argument fixes the geometric masses, the cutoffs and the available projection sets. It does not bound additional signed contributions in \DLT{common_level_quarter_cutoff_comparison}.
\end{proof}

\begin{definition}[Two tests on the retained lists]\label{def:parity_tests_on_retained_lists}
For $2\le n\le552$ use $t:=t_n$ and $s$ of \DHLdef{def:all_integer_shifts}. Set $d:=1-2t$, $u:=t+d/4$, $I:=\mathbf1_{s<t}$, $J_{\rm e}:=2IU_{1/2}$ and $J_{\rm o}:=I\sum_{\alpha_A<t}(-1)^{|A|}$, including the empty set.
\end{definition}

\begin{lemma}[Separation by order]\label{lem:parity_tests_separation_by_order}
Both tests equal one at the prime atom. On composites $J_{\rm e}$ vanishes at odd orders and $J_{\rm o}$ at even orders.
\end{lemma}
\begin{proof}
At the atom only the empty set enters. On $I=1$, each subset sum is either below $t$ or above $1-t$, by taking its complement. Thus $IU_y$ is affine in $y$ on $[t,1-t]$ with slope $J_{\rm o}$. The largest $t$ is $399569/800000$, so $d>0$. For $p\ge2$,
\[
 U_{1-y}=(-1)^p\sum_A(-1)^{|A|}(\alpha_A-y)_+=(-1)^p U_y,
\]
where the first step complements every subset and the second uses $(-v)_+=v_+-v$. Indeed the alternating sum of $y-\alpha_A$ vanishes since each constant and each coordinate has a free index. Evaluate the affine function at its midpoint for odd $p$ and compare its two endpoint values for even $p$.
\end{proof}

\begin{definition}[Integer representatives]\label{def:parity_tests_integer_representatives}
Write $M_y$ for $y$ times the integer representative of $H_n$ in \DHLdef{def:integer_shifts_restriction_on_integers} at $z:=y$, for $y=t,u$. Pair $2(2M_u-M_t)$ with $J_{\rm e}$ and $4(M_u-M_t)/d$ with $J_{\rm o}$.
\end{definition}

\begin{lemma}[Two levels below one half]\label{lem:parity_tests_two_levels_below_one_half}
All the pairs in \DHLdef{def:parity_tests_integer_representatives} can be adjoined simultaneously to the one-variable limits of \DLT{integer_shifts_unbounded_orders}.
\end{lemma}
\begin{proof}
For the two profiles we have
\[
 J_{\rm e}=2I(2U_u-U_t),\qquad J_{\rm o}=4I(U_u-U_t)/d,
\]
since $u$ bisects $[t,1/2]$ and the slope is constant by the proof of \DLT{parity_tests_separation_by_order}. Both levels are strictly below $1/2$. We check the enlarged range of the unrestricted divisor sums explicitly.

Let $\rho$ be the maximum of all the new $u$ and $.4149$. In fact $2\rho-1=-.00053875$. For each pair of unrestricted divisor sums or a new sum paired with a previous divisor sum, the error after division by $x$ is $O(x^{2\rho-1+o(1)})$ by the counting argument of Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix}. Indeed there are at most $x^{2\rho}$ divisor pairs, each coefficient is bounded by $d'/\varphi(d')$ at divisor $d'$, and the error per pair before weighting is $O(2^{\omega(W)})$. The normalized error tends to zero even after multiplication by $\log x$. The estimate of Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} is uniform up to $\rho$ since its error is independent of the upper endpoint. Two unrestricted sets intersect at their smaller level. Each new set contains every previous set in \DHLdef{def:ordered_slices_divisor_sums_on_integers} since $t\ge.42$. The intersection masses therefore give the required inner products by Lemmas~\ref{lem:ordered_slices_all_short_levels} and~\ref{lem:ordered_slices_contraction_of_marks}.

On sizes at least $\gamma>0$, the unrestricted part of Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} applies through $\rho$. There are at most $2/\gamma$ prime factors and exclusion of each such prime from the cofactor costs $O(x^{-\gamma})$ in normalized mass. Hence the compact calculation in \DLT{integer_shifts_unbounded_orders} applies to the new cuts. With its set $E_\epsilon$ the limiting squared mass omitted for $S_{D(y)}$ is
\[
 1/y-\|L_y\mathbf1_{\alpha_1\ge\epsilon}\|_{[1]}^2\longrightarrow0
 \qquad(\epsilon\downarrow0)
\]
by Lemma~\ref{lem:ordered_slices_all_short_levels} and monotone convergence. This also controls the restricted sums by domination, and all mixed tails by Cauchy--Schwarz. Multiply by $y$ and take the stated linear combinations. This argument concerns a single integer variable.
\end{proof}

\begin{lemma}[Small factors]\label{lem:parity_tests_small_factors}
At order $p\ge2$, $|J_{\rm e}|\le2^p\alpha_1$ and $|J_{\rm o}|\le2^{p-1}$. The former is zero for $\alpha_2\le d$ and the latter for $\alpha_1\le d$.
\end{lemma}
\begin{proof}
On $I=1$ exactly one side of every complementary pair is small, giving the bound for $J_{\rm o}$. In $U_{1/2}$ pair each subset omitting index one with the subset obtained by adjoining it. The hinge changes by at most $\alpha_1$ in each of $2^{p-1}$ pairs. Adjoining a coordinate of size at most $d$ cannot change sides across the gap $(t,1-t)$, so the corresponding signs cancel in $J_{\rm o}$. For $\alpha_1\le d$ the difference of the hinges is $\alpha_1$ on small pairs and zero otherwise. If also $\alpha_2\le d$, toggling index two cancels these differences in pairs.
\end{proof}

\begin{definition}[Bounds beyond order sixteen]\label{def:parity_tests_bounds_beyond_order_sixteen}
For $k=17,19,21,23$ put $r_k:=(1-kd)_+$, $A_k:=4^{k-1}r_k^{k-1}/(k!(k-1)!d^k)$ and $B_k:=16r_k^2 A_k/(k(k+1))$. Write $[v]_j^+:=10^{-j}\lceil10^jv\rceil$ and $[v]_j^-:=10^{-j}\lfloor10^jv\rfloor$.
\end{definition}

\begin{lemma}[Tail integrals]\label{lem:parity_tests_tail_integrals}
For $t\le.48$, the squared masses at orders $k,k+1$ are at most $A_k,B_k$, respectively, and both tests vanish above order $24$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:parity_tests_separation_by_order} and~\ref{lem:parity_tests_small_factors}, at odd order $k$ all $k$ coordinates must exceed $d$ for a nonzero value. At even order $k+1$ the largest $k$ must exceed $d$. Since $d\ge1/25$, both are impossible for odd $k\ge25$. At order $k$ translate each coordinate by $-d$. The remaining simplex has volume $r_k^{k-1}/(k-1)!$ before ordering. The density is at most $d^{-k}$, symmetry divides the volume by $k!$ and the squared test is at most $4^{k-1}$. At order $k+1$ fix the least coordinate $x$ and drop the condition that the remaining coordinates exceed $x$, retaining the lower bound $d$. The density is at most $1/(xd^k)$ and the squared test at most $4^{k+1}x^2$. Integrating the translated volume gives the upper bound
\[
 \frac{4^{k+1}}{k!(k-1)!d^k}\int_0^{r_k}x(r_k-x)^{k-1}\,\mathrm d x
 =\frac{4^{k+1}r_k^{k+1}}{k!(k+1)!d^k}=B_k,
\]
where the first step integrates the two powers after substituting $r_k-x$ and the second uses \DHLdef{def:parity_tests_bounds_beyond_order_sixteen}.
\end{proof}

\begin{definition}[Cells for the two tests]\label{def:two_parity_test_cells}
For $t\le.48$ and $3\le p\le16$ take $D$ successively from $(4000,1000,600,250,200,160,160,150,150,150,150,175,175,200)$. Put $a_i:=\lfloor D\alpha_i\rfloor$, $\xi_i:=D\alpha_i-a_i$, $j:=D-\sum_i a_i$. Let $m$ be the product of the tie factorials.
\end{definition}

\begin{definition}[Admitted cells]\label{def:parity_tests_admitted_cells}
Set $l_A:=\sum_{i\in A}a_i+(j-p+|A|)_+$, $L:=\max_A\min(l_A,l_{A^c})$ and $h_0:=\max(2L,D-1-a_v)$, with $v:=1$ for odd $p$ and $v:=2$ otherwise. Admit $0\le a_1\le\cdots\le a_p$ with $1\le j<p$ and $h_0<2Dt$. Put $\mathcal A:=\{A:l_A<Dt\}$.
\end{definition}

\begin{lemma}[Choice of a side]\label{lem:parity_tests_choice_of_side}
Up to null sets every nonzero contribution lies in an admitted cell. There, on $I=1$, the small subsets are exactly $\mathcal A$.
\end{lemma}
\begin{proof}
The fractional coordinates sum to $j$, so $D\alpha_A\ge l_A$. On a retained list, each complementary pair has at least one lower bound below $Dt$. \DLT{parity_tests_small_factors} also requires $a_v+1>Dd$ for a nonzero contribution. These two tests give $h_0<2Dt$. For each pair,
\[
 l_A+l_{A^c}=D-j+(j-p+|A|)_++(j-|A|)_+
 \ge D-\lfloor p/2\rfloor\ge 2Dt,
\]
where the equality adds the lower bounds, the first inequality uses $j-(j-p+|A|)_+-(j-|A|)_+\le\min(|A|,p-|A|)$, and the second uses $D/25\ge\lfloor p/2\rfloor$. Thus only one side can be small and it is determined by the cell.
\end{proof}

\begin{definition}[Numerators]\label{def:parity_tests_numerators}
For $A\in\mathcal A$ put $\epsilon_A:=(-1)^{|A|}$. Set $c_i:=-\sum_{A\in\mathcal A,\ i\in A}\epsilon_A$. At odd orders use $V:=(\sum_{A\in\mathcal A}\epsilon_A)^2$.
\end{definition}

\begin{definition}[Even numerator]\label{def:parity_tests_even_numerator}
For even $p$ put $V:=4jc_1^2/(pD^2)$ if $a_1=0$. Otherwise set
\[
 V:=4D^{-2}\max_{|H|=j}(\sum_i c_i a_i+\sum_{i\in H}c_i)^2.
\]
\end{definition}

\begin{definition}[Cell denominator]\label{def:parity_tests_cell_denominator}
Put $b_*:=j-\mathbf1_{a_1=0}$, $M:=\prod_i\max(1,a_i+\mathbf1_{i>p-b_*})$ and $N_{pj}:=\sum_{b=0}^j(-1)^b\binom pb(j-b)^{p-1}$. For $p\le12$ put $w:=15$, otherwise $w:=10$.
\end{definition}

\begin{definition}[Sum at order $p$]\label{def:parity_test_sum_by_order}
Define $S_p$ as the sum of $[D N_{pj}V/((p-1)!mM)]_w^+$ over the admitted cells.
\end{definition}

\begin{lemma}[Cell integral]\label{lem:parity_tests_cell_integral}
For $3\le p\le16$ and $t\le.48$, the order $p$ squared mass of the test of matching parity is at most $S_p$.
\end{lemma}
\begin{proof}
For odd $p$ the squared value on the retained part is $V$ by \DLT{parity_tests_choice_of_side}. For even $p$ the slope vanishes, so the constant terms of $2U_{1/2}$ cancel there, leaving $2\sum_i c_i\alpha_i$. In the closed cube with $\sum_i\xi_i=j$ every vertex has $j$ ones and $p-j$ zeros. Indeed two fractional coordinates can be perturbed in opposite directions, and one fractional coordinate alone is impossible. Maximizing the square of the linear function over these vertices gives $V$ when $a_1>0$.

For positive $a_i$ the product $\prod_i(a_i+\xi_i)$ is bounded below by $M$. Minimize its concave logarithm at a vertex. A one placed on a larger $a_i$ has smaller multiplicative cost $1+1/a_i$, so choose the last $j$ indices. When $a_1=0$ the order is even and $\alpha_1<1/D\le d$. Toggling index one on any retained list shows $c_i=0$ for $i>1$. Here the last $p-1$ fractional coordinates have sum at least $j-1$. Reducing this sum to $j-1$ and applying the same product minimum to those coordinates gives the modified $M$. Hence on the entire cell
\[
 \frac{J_{\rm e}^2}{\prod_i\alpha_i}\le\frac{4c_1^2D^{p-2}}{M}\xi_1,
\]
since one power of $\alpha_1$ remains after cancellation. The mean of $\xi_1$ on the full slice is $j/p$ by symmetry. Index one is untied since $a_2+1>Dd\ge1$. Thus ordering within ties leaves that mean unchanged, and the integrated bound uses exactly the modified $V$.

The slice in the first $p-1$ fractional coordinates has volume $N_{pj}/(p-1)!$ by inclusion and exclusion on the upper bounds $\xi_i\le1$. The scale factor is $D^{1-p}$ and symmetry divides by $m$. Multiplication by the density bound and upward rounding give the result.
\end{proof}

\begin{definition}[Order two]\label{def:parity_tests_order_two}
For $t\le.48$ put $q:=t/(2-t)$ and
\[
 S_2:=[8\sum_{b=0}^{15}q^{2b+1}/(2b+1)+8q^{33}/(33(1-q^2))-4t]_{15}^+.
\]
\end{definition}

\begin{definition}[Composite ceilings]\label{def:parity_tests_composite_ceilings}
For $t\le.48$ sum $S_2,\ldots,S_{16}$ separately over even and odd orders. Add $\sum_k[B_k]_{15}^+$ to the even sum and $\sum_k[A_k]_{15}^+$ to the odd sum. Denote the results by $e,o$, respectively. For $t>.48$ put $e:=1-2dt/(1-t)$ and $o:=1/d-1$.
\end{definition}

\begin{lemma}[Composite squared norms]\label{lem:parity_tests_composite_squared_norms}
For all $n$ we have $\|J_{\rm e}\|_{[1]}^2\le1+e$, $\|J_{\rm o}\|_{[1]}^2\le1+o$ and $\langle J_{\rm e},J_{\rm o}\rangle_1=1$.
\end{lemma}
\begin{proof}
The mixed product is supported on the atom by \DLT{parity_tests_separation_by_order}. At order two put $x:=\alpha_1$. The unrestricted value $2U_{1/2}$ is $2x$, so its squared mass on $x<t$ is $4(-\log(1-t)-t)$ by integration against the density $1/(x(1-x))$. For $t\le.48$ the logarithm $-\log(1-t)$ equals $\log((1+q)/(1-q))$. Bound the denominators of the odd series from degree $33$ on by $33$ from below. This gives $S_2$, and Lemmas~\ref{lem:parity_tests_cell_integral} and~\ref{lem:parity_tests_tail_integrals} cover all remaining orders.

For $t>.48$, Lemma~\ref{lem:ordered_slices_isometry_on_slice} gives squared norm $2$ for $2U_{1/2}$. Removing $x\in[t,1/2]$ at order two deletes at least $4(1/2-t)t/(1-t)$. For the odd test write $J_{\rm o}=I(U_{1-t}-U_t)/d$ by affinity. The unrestricted difference has squared norm $d$ by the same isometry applied to the indicator of $(t,1-t]$. Removing the atom from both upper bounds gives the asserted composite ceilings. The level $1-t$ is used here only to compute a norm on the simplex.
\end{proof}

\begin{lemma}[Strict gain over a single matched level]\label{lem:parity_tests_strict_gain_over_single_matched_level}
For $t\le y<1/2$, $\|IL_y\|_{[1]}^2-\|J_{\rm e}\|_{[1]}^2\ge(1/(4y^2)-1)2t^2>0$.
\end{lemma}
\begin{proof}
Put $a:=1/(2y)$. The affine identity in \DLT{parity_tests_separation_by_order} gives $IL_y=aJ_{\rm e}+(1-a)J_{\rm o}$. Write $e_0,o_0$ for the exact composite squared masses. Then
\[
 \|IL_y\|_{[1]}^2-\|J_{\rm e}\|_{[1]}^2
 =(a^2-1)e_0+(1-a)^2o_0\ge(a^2-1)e_0\ge(a^2-1)2t^2,
\]
where the equality uses disjoint composite supports, the first inequality drops a nonnegative term and the second integrates $4x/(1-x)\ge4x$ on $0<x<t$ at order two. Here $a>1$. In particular the comparison at $y=t$ applies to $H(t)$ in \DHLdef{def:partition_thresholds_matched_level}. The improvement uses two distinct levels below one half.
\end{proof}

\begin{definition}[A common submeasure]\label{def:parity_tests_common_submeasure}
For $n\le260$ use $D:=4000$ at orders two and three in \DHLdef{def:restricted_multipliers_meshes_for_deduction}. Put uniform mass $[D/((p-1)!m\prod_i(a_i+1))]_{15}^-$ on each selected ordered cell, with tie factorial $m$. Denote the sum by $\eta_n$.
\end{definition}

\begin{definition}[Selected cells]\label{def:parity_tests_selected_cells}
At order two take $a_1+1\le Dt$. At order three take $a_1\ge Db$ with $b$ from \DHLdef{def:restricted_multipliers_integer_thresholds} and $1+\max(a_2,\min(a_3,D-1-a_3))\le Dt$. Use $1\le j<p$ at both orders.
\end{definition}

\begin{definition}[Five products]\label{def:parity_tests_five_products}
For $n\le260$ let $A,B,U,C,Y$ be the integrals against $\eta_n$ of $\Phi_n^2,J_{\rm e}^2,J_{\rm o}^2,\Phi_n J_{\rm e},\Phi_n J_{\rm o}$, respectively. Set $N:=10^{-9}v_n^{\rm f}-1$ as in \DLT{block_floors_remaining_shifts}.
\end{definition}

\begin{lemma}[Selected moments]\label{lem:parity_tests_selected_moments}
The measure $\eta_n$ is dominated by the composite measure. Its five products satisfy $A\le N$, $B\le e$ and $U\le o$.
\end{lemma}
\begin{proof}
At these orders $N_{pj}=1$ for every allowed $j$. The slice volume in \DLT{parity_tests_cell_integral} times the minimum density bound $D^p/\prod_i(a_i+1)$ gives the mass before downward rounding. This proves domination. Apply Lemmas~\ref{lem:block_floors_remaining_shifts} and~\ref{lem:parity_tests_composite_squared_norms}, subtracting the atom of mass one.

For the exact evaluation at order two, sum over $a:=a_1$ from $0$ to $\lfloor Dt\rfloor-1$ with $a_2:=D-1-a$. The mean and second moment of $J_{\rm e}$ are $(2a+1)/D$ and $4(3a^2+3a+1)/(3D^2)$, by integrating $2x$ and $4x^2$ on the interval with uniform probability. Here $J_{\rm o}=0$ and $\Phi_n=0$ below $b$.

At order three use $a_3:=D-j-a_1-a_2$ for $j=1,2$ and keep $a_1\le a_2\le a_3$. Each smaller block is a singleton or its complement. The greatest floor on the smaller sides is $\max(a_2,\min(a_3,D-1-a_3))$. Hence all selected cells have $s<t$ up to boundaries. Here $J_{\rm e}=0$. The odd test is $-2$ for $a_3<D/2$ since the small subsets are the empty set and three singletons. Otherwise the small subsets are all subsets of the first two indices, giving zero.

At both orders use $\Phi_n$ of \DHLdef{def:restricted_multipliers} at $\alpha_i=(a_i+j/p)/D$. Indeed the block floors are constant off cell boundaries, the parent cutoffs lie on this mesh, and $t\le u$ for the parent cutoff $u$ by Lemma~\ref{lem:restricted_multipliers_support_of_deduction}. In a tie the value is unchanged by permuting indices. Multiply the five resulting means by the rounded cell mass before summing.
\end{proof}

\begin{definition}[Parity mixture]\label{def:parity_test_mixture}
Set $F_r:=rJ_{\rm e}+(1-r)J_{\rm o}$ and $H_r:=r^2 e+(1-r)^2o$ for $0\le r\le1$. For $n\le260$ put
\[
 D_r:=rC+(1-r)Y+[\sqrt{(N-A)(H_r-r^2B-(1-r)^2U)}]_{12}^+.
\]
\end{definition}

\begin{definition}[Joint choice]\label{def:parity_tests_joint_choice}
For $n\le260$ put $f_r(\lambda):=\lambda^2N+2\lambda(1-\lambda)D_r+(1-\lambda)^2 H_r$. Let $\lambda_r$ be its least minimizer on $[0,1]$. Set $G_r:=\lambda_r\Phi_n+(1-\lambda_r)F_r$.
\end{definition}

\begin{lemma}[Joint squared norm]\label{lem:parity_tests_joint_squared_norm}
We have $\|F_r\|_{[1]}^2\le1+H_r$ and, through shift $260$, $\|G_r\|_{[1]}^2\le1+f_r(\lambda_r)$.
\end{lemma}
\begin{proof}
All profiles are one at the atom. \DLT{parity_tests_separation_by_order} removes the cross term on composites in the first assertion. For the second, write $\mu$ for the composite measure. Then
\[
\begin{aligned}
 \int \Phi_n F_r\,\mathrm d\mu
 &=rC+(1-r)Y+\int\Phi_n F_r\,\mathrm d(\mu-\eta_n)\\
 &\le rC+(1-r)Y+\sqrt{(N-A)(H_r-r^2 B-(1-r)^2U)}\\
 &\le D_r,
\end{aligned}
\]
where the first step separates the five products, the second applies Cauchy--Schwarz to the positive remainder of \DLT{parity_tests_selected_moments} with the two composite ceilings, and the third rounds upwards. Expansion of the square gives the assertion since the two coefficients are nonnegative. If $D_r<\min(N,H_r)$ then $\lambda_r=(H_r-D_r)/(N+H_r-2D_r)$ by completing the square. Otherwise use the endpoint of smaller value, preferring zero in a tie, since all three coefficients of the quadratic in Bernstein form are at least $\min(N,H_r)$.
\end{proof}

\begin{definition}[Candidates]\label{def:parity_tests_candidates}
First take $T_n$ with $\nu_n$ from \DHLdef{def:common_auxiliary_level}, then $F_{o/(e+o)}$ with $1+eo/(e+o)$. Through shift $260$ also take $G_r$ with $1+f_r(\lambda_r)$ in order $r=0,.01,\ldots,1$.
\end{definition}

\begin{definition}[Chosen test]\label{def:parity_tests_chosen_test}
Minimize the new ceilings before rounding, taking the first minimum. Round it upwards at $27$ places. Keep $T_n$ if $\nu_n$ is no larger. Write $T_n^{\rm p}$ for the choice, $\nu_n^{\rm p}$ for its rounded ceiling and $v_n^{\rm p}:=10^{27}\nu_n^{\rm p}$.
\end{definition}

\begin{lemma}[Improvement at 489 shifts]\label{lem:parity_test_shift_improvements}
We have $1\le\|T_n^{\rm p}\|_{[1]}^2\le\nu_n^{\rm p}\le\nu_n$ for all $551$ shifts, with $489$ strict decreases in the ceilings.
\end{lemma}
\begin{proof}
The bound follows from Lemmas~\ref{lem:common_level_ceilings} and~\ref{lem:parity_tests_joint_squared_norm}. The minimum of $H_r$ is $eo/(e+o)$ at $r=o/(e+o)$ by completing the square. Here are details to reproduce the comparisons by integers.

For each $p=3,\ldots,16$ generate the prefixes of the nondecreasing $a_i$ in \DHLdef{def:parity_tests_admitted_cells}. At index $i<p$ require $(p-i+1)a_i<D-\sum_{b<i}a_b$. Set $a_p:=D-j-\sum_{b<p}a_b$ for $1\le j<p$ and discard $a_p<a_{p-1}$. It suffices to use $a_v\ge\lfloor D/25\rfloor$. Test one representative of each complementary pair, for instance all subsets omitting index $p$. For $h_0<.96D$ select the side of smaller lower bound. Its choice is independent of $t$ whenever the cell is admitted. Use the $j$ least and $j$ greatest $c_i$ for the two extrema in \DHLdef{def:parity_tests_even_numerator}. Accumulate the rounded summands at $h_0$ and sum the bins with $h_0<2Dt$.

At $n=414$ we have $t=7678777/16000000$. The counts of nonzero summands and the resulting integers $10^w S_p$ are
\[
\begin{array}{c|rr|c|rr}
 p&\#&10^w S_p&p&\#&10^w S_p\\ \hline
3&517147&2168638877715614&10&144693&735480839\\
4&6304680&75605605652989&11&24906&9008952462\\
5&14224757&1342140374374914&12&56202&4633711\\
6&4495025&5736766340630&13&11980&12067\\
7&647239&86262419547317&14&41544&41544\\
8&873941&162714178394&15&10329&10329\\
9&143841&1935549566789&16&34709&34709
\end{array}
\]
From $n=415$ on, use the second rule of \DHLdef{def:parity_tests_composite_ceilings}. Through $260$ evaluate the five moments as in \DLT{parity_tests_selected_moments}. For a radicand $a/b$ with $b>0$ take the least nonnegative integer $m$ with $bm^2\ge10^{24}a$ and use $m/10^{12}$. Compute the remaining candidates as rationals. For instance at $n=260$ we have
\[
 10^{15}(e,o)=(649586305709262,1566273722616703),
\]
so the second candidate is selected. The old and new integers are
\[
\begin{aligned}
 v_{260}&=1987893354392054185462079702,\\
 v_{260}^{\rm p}&=1459158046175292085543886132.
\end{aligned}
\]

The sums of $v_n^{\rm p}$ on consecutive ranges are
\[
\begin{array}{c|r}
 n&\sum v_n^{\rm p}\\ \hline
2\text{--}61&70870500608000000000000000000\\
62\text{--}120&76681295543907294350618465261\\
121\text{--}200&110361725108746281612070975493\\
201\text{--}260&86046288798871297297704139534\\
261\text{--}414&243290633766313115030420235419\\
415\text{--}552&267949709884848390877385251056
\end{array}
\]
There are $62$ original choices, $360$ pure parity mixtures and $129$ joint choices. The indices $100r$ of the joint choices sum to $7108$. In the last two classes the rounded bound is strictly smaller by the tie rule.
\end{proof}

\begin{definition}[Lengths for the parity tests]\label{def:lengths_for_parity_tests}
For $l=0,1$ use \DHLdef{def:common_level_lengths} with the sixteen factors in row order
\[
\begin{array}{rrrrrrrr}
9994&9715&9697&9602&9391&9145&8856&9007\\
8685&8605&8648&9080&10757&12572&13476&16448
\end{array}
\]
\end{definition}

\begin{definition}[Three comparisons]\label{def:parity_tests_three_comparisons}
For $l=0,1$ retain Definitions~\ref{def:common_level_two_choices_of_cap} and~\ref{def:common_level_exterior_adjustment}, including the minimizers at $.2295$. For $l=2$ use $l=1$ with the original lengths of \DHLdef{def:common_level_lengths}. In all three cases use $c_3$ of \DHLdef{def:three_primary_divisor_cutoffs} on the primary intervals.
\end{definition}

\begin{definition}[Base and increments]\label{def:parity_tests_base_and_increments}
Let $A_l^{\rm p}:=m'_*+R_l^{\rm p}-C_l^{\rm p}$ be the base of \DHLdef{def:common_level_base} with these lengths and charges. Recompute $H_a,U_a,Y_a,X_{an}$ on the same sets $\widetilde S_{an}$ for $2\le n\le552$. Write $K_{an}^{\rm p}:=(1/\nu_n^{\rm p}-z'_a)/(z'_a)^2$.
\end{definition}

\begin{definition}[Finite loss for the parity tests]\label{def:finite_loss_for_parity_tests}
Use $g_a,E_a$ of \DHLdef{def:short_group_projection_rounded_recovery} with $K_{an}^{\rm p}$ and the new row quantities at $z'_a$. Set $P_l^{\rm p}:=A_l^{\rm p}+\sum_a E_a$ and $L_l^{\rm p}:=G'-P_l^{\rm p}$ for $l=0,1,2$.
\end{definition}

\begin{lemma}[Recomputed charges]\label{lem:parity_tests_recomputed_charges}
For the integers $a_l$ below we have $a_l-1<10^{24}A_l^{\rm p}<a_l+4$.
\end{lemma}
\begin{proof}
For the new lengths the sum and minimum of $10^{14}q_J$ are $296642279108124456255$ and $355$, and the ceiling of the largest $q_JS_J/s_{Jd}$ is $2296827437375$. For $l=2$ these three integers are $301095467159905171012$, $293$ and $2331070712157$. The short cutoffs and the $11484$ rows of \DLT{short_row_limits_contribution_before_projection} are unchanged.

Keep the minimizing indices of \DLT{common_level_base_intervals}, whose sums for $l=0,1,2$ are $29512,247,247$. On the nine primary intervals direct substitution gives $.2139\le y\le3209501/10240000<.314$. Hence $p_{c_3}(y)=y$ by \DHLdef{def:primary_divisor_mass}. For each $J$ sum $\lceil10^{54}d'_{ij}/y\rceil$ on those intervals as in \DLT{primary_divisors_six_savings}. Retain the other three interval sums. For each of the four sums multiply by $q_JS_J/s_{Jd}$ and take the ceiling in the same units. This evaluates the entire charge once.

For the short sum start at the largest cutoff in each group and accumulate the lengths downwards. Round $d_a U_a/(1+U_a)$ down at $54$ places on each row. Denote the rounded totals by $\widehat R_l,\widehat C_l$. The two floors are
\[
\begin{array}{c|rr}
 l&\lfloor10^{24}\widehat R_l\rfloor&\lfloor10^{24}\widehat C_l\rfloor\\ \hline
0&273142237925011625241505&6167728041146955257468\\
1&273202082959874976678263&6168046141957479053236\\
2&273202075625416907528546&5977496716450915617758
\end{array}
\]
Add the short floor to $723685744390118596671616$ and subtract the charge floor to define $a_l$. This gives
\[
\begin{array}{c|r}
 l&a_l\\ \hline
0&990660254273983266655653\\
1&990719781208036094296643\\
2&990910323299084588582404
\end{array}
\]
The multiplier stays below $10^{13}$. Thus the error before the three final floors is less than $10^{-33}$ by \DLT{short_row_limits_contribution_before_projection}. The two positive floors and the one subtracted floor give the stated bounds.
\end{proof}

\begin{lemma}[Payments for the parity tests]\label{lem:payments_for_parity_tests}
Every active row has $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}^{\rm p}\widetilde\Delta_{an}$.
\end{lemma}
\begin{proof}
\DLT{parity_test_shift_improvements} and $z'_a\le z_*$ give positive $K_{an}^{\rm p}$ by \DLT{common_level_ceilings}. The set inclusions of \DLT{integer_shifts_support} are unchanged. Use the orthogonal increments of \DLT{short_group_projection_orthogonality_within_row} with the new positive masses. For each $a=(i,r)$ put $z:=z'_a$. Sum $[q_J/F_J]_{26}^-$ over $b_{Jr}\ge i$ to obtain $Y^-$. Sum $[q_JF_J]_{26}^\pm$ separately over $\widetilde f_{Jr}\ge i-n$ to obtain $X_n^\pm$. All $X_n^-$ are positive since $A_a$ is nonempty, $F_J\ge1$ and $10^{14}q_J\ge293$.

Start with $w:=Y^-/(1-z)^2$. For each successive $n$ from $2$ to $552$ add
\[
 [(1/\nu_n^{\rm p}-z)(w-U_a^2/X_n^-)_+]_{27}^-
\]
to the initially zero $g_a$ and then set $w:=U_a^2/X_n^+$. This is exactly the lower difference of \DLT{short_group_projection_lower_differences} with the factor $z^2$ cancelled. Equal consecutive projection sets give zero. For the three ranges $r=0,1,2$, $r=3,4,5$ and $r=6,7$ the ceilings of $10^8\max_i g_a/U_a$ in each group are
\[
\begin{array}{c|rrr}
 l&0\text{--}2&3\text{--}5&6\text{--}7\\ \hline
0&78961163&79766404&81660956\\
1&78961163&79656549&81660956\\
2&78951120&79514058&81650629
\end{array}
\]
This proves the strict upper bound and makes every payment denominator positive. Summing $\lfloor10^{28}E_a\rfloor$ in the same pass gives, for $l=1$,
\[
\begin{array}{c|r|c|r}
 r&\sum_i\lfloor10^{28}E_a\rfloor&r&\sum_i\lfloor10^{28}E_a\rfloor\\ \hline
0&74283096520860556331725010&4&19773595064147291544440\\
1&1847770161743991394257834&5&288202838381515826498\\
2&1079776547112822390685963&6&223394066678672403773711\\
3&368241726669360641554296&7&21842381591255589499664
\end{array}
\]
The totals $s_l:=\sum_a\lfloor10^{28}E_a\rfloor$ are
\[
\begin{array}{c|r}
 l&s_l\\ \hline
0&78431526243890686552139880\\
1&77844183202559187558867416\\
2&75255104436375231526600318
\end{array}
\]
\end{proof}

\begin{lemma}[Score gain]\label{lem:parity_test_score_gain}
We have $P_1^{\rm p}>.9985041995282920130525287416$ and $P_1^{\rm p}-\widehat P_{13}>.00095244382887234$.
\end{lemma}
\begin{proof}
Put $d_l:=10^{28}-10^4(a_l+4)-s_l-11484$. Then
\[
 d_l<10^{28}(1-P_l^{\rm p})<d_l+61484,
\]
where the lower bound uses the upper base endpoint of \DLT{parity_tests_recomputed_charges} and one unit per payment floor of \DLT{payments_for_parity_tests}. The upper bound uses the lower base endpoint and the payment floors themselves. The width is $5\cdot10^4+11484$. Substitution gives
\[
\begin{array}{c|r}
 l&d_l\\ \hline
0&14965931016276646891278636\\
1&14958004717079869474651100\\
2&15641662572778882649308198
\end{array}
\]
Subtract $d_1+61484$ from $10^{28}$ for the score. Denote the lower deficit endpoint of Lemma~\ref{lem:full_primary_divisor_set} by $d_{13}:=24482443005803366043164461$. At fixed lengths and then on changing the lengths, the lower bounds for the gains in units of $10^{-28}$ are
\[
\begin{aligned}
 d_{13}-d_2-61484&=8840780433024483393794779,\\
 d_2-d_1-61484&=683657855699013174595614,
\end{aligned}
\]
where each line subtracts the upper endpoint of the new deficit from the lower endpoint of the previous one. Subtracting $d_1+61484$ from $d_{13}$ gives the claimed total gain. The recomputed base already includes the full primary saving.

For the matched levels, \DLT{matched_levels_finite_deficits} gives $23809898495604725435905875$ as the lower endpoint for $10^{28}(1-P_2^\diamond)$. Subtracting $d_1+61484$ gives $P_1^{\rm p}-P_2^\diamond>.00088518937785248$. This compares complete scores with their own prices and lengths.
\end{proof}

\begin{lemma}[Ratio endpoints for the parity tests]\label{lem:ratio_endpoints_for_parity_tests}
For $l=0,1,2$ we have $q_l<10^{20}(L_l^{\rm p}/B'-1)<q_l+1$ for the integers below.
\end{lemma}
\begin{proof}
Put $b:=25946497296160978149240$. Lemma~\ref{lem:radial_masses_budget} gives $b<10^{24}B'<b+1$. Use the integers $d_l$ in \DLT{parity_test_score_gain}. For $q_l:=\lfloor10^{16}d_l/(b+1)\rfloor$ the divisions give
\[
\begin{array}{c|r}
 l&q_l\\ \hline
0&5767996676179868570\\
1&5764941813280146770\\
2&6028429346065609344
\end{array}
\]
The differences $10^{20}d_l-10^4q_l(b+1)$ and $10^4(q_l+1)b-10^{20}(d_l+61484)$ are respectively
\[
\begin{array}{c|rr}
0&218862984475787747446300000&34395908519060235360400000\\
1&246389734575165558984300000&6869188968311421040400000\\
2&114338724788439638920960000&138917563879709486478000000
\end{array}
\]
Both are positive in each row. Divide by the positive budget bounds and use $L_l^{\rm p}-B'=1-P_l^{\rm p}$.
\end{proof}

\begin{definition}[Signed form for the parity tests]\label{def:signed_form_for_parity_tests}
In \DHLdef{def:common_test_signed_form} use $A_l^{\rm p}$, the revised rows and the image of $T_n^{\rm p}$ with ceiling $\nu_n^{\rm p}$. Denote the form, remainder and sum by $\mathcal Q_l^{\rm p},\mathcal R_l^{\rm p},Z_l^{\rm p}$. Set $T_l^{\rm en}:=1-A_l^{\rm p}+\sum_a e_a$ with $e_a$ of \DHLdef{def:integer_shifts_energy_at_joint_prices}.
\end{definition}

\begin{lemma}[Signed comparison for the parity tests]\label{lem:signed_comparison_for_parity_tests}
For all $W$, $\mathcal Q_l^{\rm p}(W)\ge P_l^{\rm p}+\mathcal R_l^{\rm p}(W)+\|W-Z_l^{\rm p}\|^2$ and $\mathcal Q_l^{\rm p}(W)-1=\|W\|^2-T_l^{\rm en}$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:parity_tests_two_levels_below_one_half}, \ref{lem:restricted_multipliers_support_of_deduction} and~\ref{lem:integer_shifts_unbounded_orders} give simultaneous one-variable products. Each correction subtracted from an unrestricted lift in \DHLdef{def:parity_tests_integer_representatives} is supported on $s\ge t_n$, so the block inequalities of \DLT{integer_shifts_support} still hold for that correction. For the image $\tau$ of the chosen test in a row put $\nu:=\nu_n^{\rm p}$ and $z:=z'_a$. We have
\[
 2h_{an}-\|w_{an}\|^2
 =\frac{2}{\nu z^2}-\frac{\|\tau\|^2}{\nu^2z^2}-\frac1z
 \ge K_{an}^{\rm p},
\]
where the first step expands the direction of \DHLdef{def:restricted_multipliers_local_directions}, cancelling the mixed scalar product, and the second uses \DLT{parity_test_shift_improvements}. \DLT{short_group_projection_orthogonality_within_row} gives orthogonality of successive increments within the row. Use \DLT{payments_for_parity_tests} in the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_square}, keeping every product between different rows in $\mathcal R_l^{\rm p}$. The identity follows from the row calculation of \DLT{integer_shifts_exact_energy_difference}.

For $l=1$ summing $\lfloor10^{28}e_a\rfloor$ over the same rows gives $42460963633857912265516519$. Adding $10^{28}-10^4(a_1+4)$ gives $t_*:=135263151553496969299046519$. Hence $t_*<10^{28}T_1^{\rm en}<t_*+61484$ by the base interval and the $11484$ floors. The one-variable limits do not evaluate the shifted products of the enlarged levels.
\end{proof}

\begin{definition}[Earlier access to projections]\label{def:parity_tests_earlier_access_to_projections}
In Definitions~\ref{def:common_level_variable_comparison}--\ref{def:common_level_relaxed_score} replace $\nu_n$ by $\nu_n^{\rm p}$. For an integer $0\le f\le550$ allow the nested sets $S_{an}$ to range between $A_a$ and $I_{a,\min(n+f,552)}$. Write $P_f(g),L_f(g)$ for the resulting relaxed score and loss.
\end{definition}

\begin{definition}[Displaced reciprocals]\label{def:parity_tests_displaced_reciprocals}
Put $r_n(f):=1/\nu_{\max(2,n-f)}^{\rm p}$. In Definitions~\ref{def:common_level_reciprocal_weights}, \ref{def:common_level_reference_sums} and~\ref{def:common_level_linear_upper_bound} use $r_n(f)$ for $1/\nu_n$, keeping $I_{an}$ and $x_{an}$ at their original indices. Denote the resulting reciprocal sum by $R_{af}(x)$.
\end{definition}

\begin{lemma}[Cost of the earliest allowed projections]\label{lem:parity_tests_cost_of_earliest_allowed_projections}
On every active row $(U_a-g_a)/U_a^2\ge(1-\epsilon)R_{af}(x)>0$.
\end{lemma}
\begin{proof}
Write $r_n:=r_n(0)$ and omit the row index. In the integer calculation of \DLT{parity_test_shift_improvements}, subtract $v_n^{\rm p}$ from $v_{n+1}^{\rm p}$ before passing to the next shift. This gives
\[
 \min_{2\le n<552}(v_{n+1}^{\rm p}-v_n^{\rm p})=172384939301050489710425.
\]
Thus $r_n$ decreases and $r_{552}>z$ by Lemmas~\ref{lem:parity_test_shift_improvements} and~\ref{lem:common_level_ceilings}.

First take $\epsilon=0$. The exact telescoping calculation of \DLT{common_level_all_shifts} gives
\[
\begin{aligned}
 \frac1U-\sum_{n=2}^{552}(r_n-\zeta)b_n
 &\ge \frac{1-r_2}{x_1}+\sum_{n=2}^{551}\frac{r_n-r_{n+1}}{X_n}
       +\frac{r_{552}-z}{X_{552}}\\
 &\ge \frac{1-r_2}{x_1}+\sum_{n=2}^{551}\frac{r_n-r_{n+1}}{x_{\min(n+f,552)}}
       +\frac{r_{552}-z}{x_{552}}\\
 &=R_{af}(x),
\end{aligned}
\]
where the first step uses the unshifted telescoping lower bound before replacing the available masses, the second uses the inclusions of \DHLdef{def:parity_tests_earlier_access_to_projections}, and the third collects all terms at the final index. In detail, the differences at indices $2$ through $f+1$ are zero after displacement, and the coefficient at $552$ becomes $r_{552-f}-z$.

The differences still sum to $Y/H^2-1/X_{552}\le1/H$, since $F_J\ge1$. Interpolating with $1/U-(1-\zeta)\sum_n b_n\ge0$ gives the assertion as in \DLT{common_level_all_shifts}. The final coefficient is positive. At $\epsilon=0$ equality in the lower bound is attained for $F_J=1$, $\zeta_a=z_a$, the largest allowed sets and the exact maximal $g_a$ of \DHLdef{def:common_level_relaxed_score}.
\end{proof}

\begin{definition}[Reference masses]\label{def:parity_tests_reference_masses}
For $f=0,53,54$ write $l_j$ for multiplier $j$ in the proof of \DLT{parity_tests_all_selections_at_both_advances} and set $\bar m_J:=10^{-4}q_J^0 l_{1+\lfloor32(J-1)/938\rfloor}$. Use these masses in \DHLdef{def:parity_tests_displaced_reciprocals}. Denote the resulting linear coefficients and constant by $D_J(f)$ and $U_f(t)$.
\end{definition}

\begin{lemma}[All selections at both advances]\label{lem:parity_tests_all_selections_at_both_advances}
For $f=0,53$ we have $10^{-36}D_J(f)<c_J$ for every $J$.
\end{lemma}
\begin{proof}
Read the multipliers in row order. For $f=0$ use
\[
\begin{array}{rrrrrrrr}
10697&9587&9784&9754&9667&9625&9581&9608\\
9376&9380&9232&8981&8502&9361&9974&8937\\
9015&8881&8824&8685&8705&8758&9043&9625\\
10301&11328&12460&13031&13444&14014&14777&17248
\end{array}
\]
For $f=53,54$ use
\[
\begin{array}{rrrrrrrr}
10964&9414&9656&9600&9492&9437&9388&9403\\
9184&9159&9003&8795&8086&9081&9939&8451\\
8556&8423&8286&8216&8253&8213&8519&9015\\
9736&10450&10727&10588&10164&10216&10980&21116
\end{array}
\]
Form $B_{an}:=10^{18}\bar x_{an}$ by the two suffix sums of \DLT{common_level_charge_comparisons}, with the masses in \DHLdef{def:parity_tests_reference_masses}. The suffix in the second array still starts at $\max(5646,i-n)$ because the displacement has already been applied to the reciprocals. Use $w_{an}$ from \DHLdef{def:parity_tests_displaced_reciprocals} and put
\[
 h_{an}:=\lfloor10^{42}w_{an}/B_{an}\rfloor,\qquad h_a:=\sum_n h_{an}.
\]
Compute the maximum of $h_a$ in each of the two cases. Apply the two prefix sums of \DLT{common_level_charge_comparisons} with these new row integers. The results are
\[
\begin{array}{c|rr}
 f&\max_a h_a&\sum_J D_J(f)\\ \hline
 0&21313605478273179419307528&3299221422912589537105209990741838950\\
 53&26927036846346528016662454&3291440344525195256027859393968763586
\end{array}
\]
Divide $10^{26}D_J(f)$ by $C_J^{\rm v}$ and round upwards. The maxima on seven successive blocks of $117$ and the last block of $119$ are, in order,
\[
\begin{array}{c|rrrr}
 f&1&2&3&4\\ \hline
 0&99827176&99852237&99576897&99998774\\
 53&99776028&99803451&99349898&99994693\\ \hline
 f&5&6&7&8\\ \hline
 0&99968401&99984994&99993359&99998469\\
 53&99939920&99957649&99940458&99999609
\end{array}
\]
Each maximum is below $10^8$, as required.
\end{proof}

\begin{lemma}[Limits of the projection comparison]\label{lem:parity_tests_limits_of_projection_comparison}
At $(\gamma,\epsilon)=(1,0)$, $L_0(g)/B'>1.04899387$ and $L_{53}(g)/B'>1.00002156$.
\end{lemma}
\begin{proof}
Use \DLT{parity_tests_cost_of_earliest_allowed_projections} in the weighted Cauchy--Schwarz argument of \DLT{common_level_dual_inequality}. For $t^2\le\gamma(1-\epsilon)$ it gives
\[
 P_f(g)\le U_f(t)+\gamma\sum_J m_J(10^{-36}D_J(f)-c_J)<U_f(t),
\]
where the first step bounds the row fractions by the same linear functions of the original $x_{an}$, and the second uses \DLT{parity_tests_all_selections_at_both_advances} and $m_J>0$. For $f=0,53$ use $t=1$. We also evaluate $t=.9$ for $f=0$. For each group sum
\[
 \lceil10^{24}d'_a(1-t+t\,10^{24}/(10^{24}+h_a))^2\rceil
\]
with $h_a$ from \DLT{parity_tests_all_selections_at_both_advances}. For $t=1$ the group sums are
\[
\begin{array}{c|rr}
 r&f=0&f=53\\ \hline
0&271189913768795905746934&272406323874794452582142\\
1&2943763257018572631118&2972326708413429484912\\
2&639657382667982358261&656042161328933370916\\
3&95854447224327484776&101372730453004753423\\
4&3274293626870116082&3560651627815407899\\
5&31530847865156034&35535490497586131\\
6&120982981713767311681&124161860840956130878\\
7&49558600102167730851&49872451130166988374
\end{array}
\]
For $f=0$ and $t=.9$ their sum is $276310528849927136277402$. Add $723685744390118596671617$ from Lemma~\ref{lem:radial_masses_short_and_exterior_terms} to obtain the respective upper bounds
\[
\begin{aligned}
 10^{24}U_0(1)&\le998728780652116055207354,\\
 10^{24}U_{53}(1)&\le999999440364197852976292,\\
 10^{24}U_0(.9)&\le999996273240045732949019.
\end{aligned}
\]
Use the upper budget endpoint of Lemma~\ref{lem:radial_masses_budget}. Subtract each of the first two integers from $10^{24}$ and divide by $b+1$ with $b$ from that lemma. The quotients exceed $.04899387$ and $.00002156$. Apply $L_f(g)/B'=1+(1-P_f(g))/B'$.
\end{proof}

\begin{lemma}[Room for changing the prices]\label{lem:parity_tests_room_for_changing_prices}
At $(\gamma,\epsilon)=(1,0)$, $P_0(g)-P_1^{\rm p}<.000224581123825$. For $\gamma(1-\epsilon)\ge.81$ we have $P_0(g)<1$.
\end{lemma}
\begin{proof}
The comparisons of \DHLdef{def:finite_loss_for_parity_tests} are included at zero advance. For the recovery use \DLT{payments_for_parity_tests} and $\widetilde\Delta_{an}=(z'_a)^2U_a^2 b_{an}$ as in \DLT{common_level_included_scores}. For the charge use $y\le\widehat z_{ij}$ by \DLT{common_level_quarter_cutoff_charges}. The primary cost $1/y$ alone covers the downward rounded price in \DHLdef{def:extra_exterior_prime_unrestricted_primary_cost}. The row identity of \DLT{integer_shifts_exact_energy_difference} gives the required fraction. Subtract the score floor in \DLT{parity_test_score_gain} from the bound for $U_0(1)$ in \DLT{parity_tests_limits_of_projection_comparison}. For the second assertion take $t=.9$ there since $.9^2=.81$.
\end{proof}

\begin{lemma}[Sharp integer threshold in the relaxation]\label{lem:parity_tests_sharp_integer_threshold_in_relaxation}
At $(\gamma,\epsilon)=(1,0)$, the least $f$ allowing $P_f(g)>1$ in \DHLdef{def:parity_tests_earlier_access_to_projections} is $54$.
\end{lemma}
\begin{proof}
The allowed sets increase with $f$. \DLT{parity_tests_limits_of_projection_comparison} excludes all $f\le53$. For the reverse inequality use the masses of \DHLdef{def:parity_tests_reference_masses} for $f=54$. Take $q_J:=\bar m_J$, $F_J:=1$, $\zeta_a:=z_a$ and $C:=\sum_J\bar m_J c_J$. Choose the largest sets and the exact maximal $g_a$. The equality case of \DLT{parity_tests_cost_of_earliest_allowed_projections} makes the row fraction $d'_a/(1+R_{a,54}(\bar x))$.

Recompute $h_a$ as in \DLT{parity_tests_all_selections_at_both_advances} at $f=54$. Each of the $552$ floors costs less than one, so $10^{24}R_{a,54}(\bar x)<h_a+552$. Summing downwards for the reward and upwards for the single charge gives
\[
\begin{aligned}
 \sum_a\lfloor(10^{42}d'_a)10^6/(10^{24}+h_a+552)\rfloor
 &=282117421387055806749724,\\
 \lceil10^{-48}\sum_J(10^{18}\bar m_J)C_J^{\rm v}\rceil
 &=5795035286308563257359.
\end{aligned}
\]
Add the first integer to the lower endpoint for $10^{24}m'_*$ in Lemma~\ref{lem:radial_masses_short_and_exterior_terms} and subtract the second. The resulting integer is
\[
 1000008130490865840163981>10^{24}.
\]
This establishes sharpness for the relaxed optimization. It uses the lower charge alone and grants access to larger sets. No arithmetic comparison for these choices is asserted.
\end{proof}

\begin{definition}[Weights on individual factors]\label{def:additive_test_weights_on_individual_factors}
For $2\le n\le414$ take $t,d,I$ from \DHLdef{def:parity_tests_on_retained_lists}. Put $\theta:=3i/100$, $r:=k/100$ for integers $0\le i\le12$, $80\le k\le150$. Set $f(y):=(2y-\theta)\mathbf1_{y>d}$.
\end{definition}

\begin{definition}[Additive divisor test]\label{def:additive_divisor_test}
For a list of length $p$ put $\alpha_A:=\sum_{j\in A}\alpha_j$ and define
\[
 V_{r,\theta}:=I\sum_{\alpha_A<t}(-1)^{|A|}(1-r\sum_{j\in A}f(\alpha_j)).
\]
\end{definition}

\begin{lemma}[Removal of small factors]\label{lem:additive_test_removal_of_small_factors}
The test $V_{r,\theta}$ is one at the prime atom and vanishes for $\alpha_1\le d$.
\end{lemma}
\begin{proof}
At the atom only the empty set contributes. Suppose $I=1$ and $\alpha_1\le d$. If $1\notin A$ and $\alpha_A<t$, then $\alpha_A+\alpha_1<t+d=1-t$. Every subset has sum below $t$ or above $1-t$, so $\alpha_{A\cup\{1\}}<t$. Conversely deletion preserves the strict inequality. The two coefficients inside the parentheses agree since $f(\alpha_1)=0$, and their signs are opposite. This pairs all terms. On $I=0$ the test is zero by definition.
\end{proof}

\begin{definition}[Divisor coefficients]\label{def:additive_test_divisor_coefficients}
On $x<m\le x^{1+h_x}$ compute $I$ with all sizes $\log_m q$, including multiplicities. Put $Y_x:=x^{t(1+h_x)}$. For the M\"obius function $\mu$ set $b_x(l):=\mu(l)(1-r\sum_{q\mid l} f(\log_x q))$, summing over distinct primes.
\end{definition}

\begin{lemma}[One-variable products]\label{lem:additive_test_one_variable_products}
The pairs $(I\sum_{l\mid m,\ l\le Y_x} b_x(l),V_{r,\theta})$ may be adjoined simultaneously in \DLT{parity_tests_two_levels_below_one_half}.
\end{lemma}
\begin{proof}
For large $x$, $t(1+h_x)<1-t$. On $I=1$ the divisors below or at $Y_x$ correspond exactly to the small side of the cut. Indeed $m^t\le Y_x<m^{1-t}$. Only squarefree divisors enter the sum. Represent each prime dividing $m$ by one fixed occurrence. If $q\mid m$ and $q\le x^d$, the pairing in \DLT{additive_test_removal_of_small_factors} applies to that occurrence since $\log_m q\le d$ and $f(\log_x q)=0$. Thus every nonzero integer value has all prime factors above $x^d$.

Here $d>1/25$, since $t\le t_{414}=7678777/16000000$. The number of factors is bounded by $(1+h_x)/d$, so both the values and the number of terms are bounded uniformly. For the contribution with a repeated prime to the normalized second moment we obtain
\[
 O(h_x^{-1}\sum_{q>x^d}q^{-2}\sum_{j\le x^{1+h_x}}j^{-1})=o(1),
\]
by summing over multiples of $q^2$ and using $h_x=(\log x)^{-1/2}$. Cauchy--Schwarz and the bounded second moments in \DLT{parity_tests_two_levels_below_one_half} dispose of every mixed term on this set.

On the remaining lists take a fixed lower cut $\gamma<d/2$ small enough for the other factors in the product. All new nonzero values lie above this cut. In the compact calculation of Lemma~\ref{lem:ordered_slices_local_mixed_averages}, the two sizes $\log_m q$ and $\log_x q$ differ by at most $h_x$. Outside a strip of width $2h_x$ about $d$ the corresponding weights differ by at most $2h_x$. For $p\ge2$, a specified coordinate in that strip has normalized mass $O_\gamma(h_x)$, by restricting that coordinate and then a different one to intervals of length $O(h_x)$ in the reciprocal prime sums of that lemma. At order one the new value is exactly one. The remaining cuts are fixed linear inequalities on each normalized slice, with null boundaries. This gives the asserted limits by the same compact integration, including mixed products with the restricted sums of \DLT{parity_tests_two_levels_below_one_half}.
\end{proof}

\begin{definition}[Order coefficients]\label{def:additive_test_order_coefficients}
Write $g_p:=1-r+pr\theta/2$ and $c_j:=-\sum_{A\ni j,\ \alpha_A<t}(-1)^{|A|}$ on $I=1$.
\end{definition}

\begin{lemma}[Alternating sums]\label{lem:additive_test_alternating_sums}
On $I=1$ and $\alpha_1>d$ at composite orders, $V_{r,\theta}$ equals $g_pJ_{\rm o}$ for odd $p$ and $r\sum_j c_j(2\alpha_j-\theta)$ for even $p$.
\end{lemma}
\begin{proof}
At even orders the constant term is zero by \DLT{parity_tests_separation_by_order}. At odd orders fix an index $j$. The sum of signs over all subsets containing $j$ is zero since a second index is free. Complementing the large subsets containing $j$ changes the signs and gives precisely the small subsets omitting $j$. Thus the two small sums, with and without $j$, are equal. Consequently $c_j=-J_{\rm o}/2$. Summing the weights gives $\sum_j(2\alpha_j-\theta)=2-p\theta$, as required.
\end{proof}

\begin{definition}[Logarithm bound]\label{def:additive_test_logarithm_bound}
For $v\ge1$ put $q:=(v-1)/(v+1)$. Define
\[
 \ell(v):=[2\sum_{j=0}^{95}q^{2j+1}/(2j+1)+2q^{193}/(193(1-q^2))]_{15}^+.
\]
\end{definition}

\begin{definition}[Two factors]\label{def:additive_test_two_factors}
Put $E_2(\theta):=\theta^2\ell(t/d)+(2-\theta)^2\ell((1-d)/(1-t))-4(t-d)$.
\end{definition}

\begin{lemma}[Two-factor integral]\label{lem:additive_test_two_factor_integral}
At order two the squared mass of $V_{r,\theta}$ is at most $r^2 E_2(\theta)$.
\end{lemma}
\begin{proof}
Write $y$ for the smaller entry. The only nonzero range is $d<y<t$ by \DLT{additive_test_removal_of_small_factors} and the cut. There the value is $r(2y-\theta)$. We have
\[
\begin{aligned}
 \int_d^t\frac{(2y-\theta)^2}{y(1-y)}\,\mathrm d y
 &=\int_d^t(\frac{\theta^2}{y}+\frac{(2-\theta)^2}{1-y}-4)\,\mathrm d y\\
 &=\theta^2\log(t/d)+(2-\theta)^2\log((1-d)/(1-t))-4(t-d)\\
 &\le E_2(\theta),
\end{aligned}
\]
where the first step expands the numerator, the second integrates the three terms, and the third uses $\log v\le\ell(v)$. Indeed integration of $2/(1-q^2)$ from zero to $(v-1)/(v+1)$ gives the odd series. Replacing all denominators from $193$ onward by $193$ gives the stated upper bound before rounding.
\end{proof}

\begin{definition}[Even cells]\label{def:additive_test_even_cells}
At even $4\le p\le16$ use Definitions~\ref{def:two_parity_test_cells}--\ref{def:parity_test_sum_by_order} with $v:=1$ in the admission rule. For $c_i$ from the admitted side put $M_c:=\sum_i c_i$ and $B_H:=\sum_i c_i a_i+\sum_{i\in H}c_i$.
\end{definition}

\begin{definition}[Adjusted numerator]\label{def:additive_test_adjusted_numerator}
Use $V:=\max_{|H|=j}(2B_H/D-\theta M_c)^2$ in \DHLdef{def:parity_test_sum_by_order}, with $j:=D-\sum_i a_i$. Write $E_p(\theta)$ for the resulting sum.
\end{definition}

\begin{lemma}[Cell bounds]\label{lem:additive_test_cell_bounds}
For $3\le p\le16$ the squared mass is zero if $pd\ge1$. Otherwise it is at most $g_p^2 S_p$ for odd $p$ and $r^2 E_p(\theta)$ for even $p$.
\end{lemma}
\begin{proof}
By \DLT{additive_test_removal_of_small_factors} the smallest entry must exceed $d$. This gives both the vanishing and $a_1+1>Dd$ on every contributing cell. Hence $a_1\ge\lfloor D/25\rfloor>0$. The admission argument of \DLT{parity_tests_choice_of_side} gives the small subsets, with the new choice $v=1$ also at even orders. At odd orders apply Lemmas~\ref{lem:additive_test_alternating_sums} and~\ref{lem:parity_tests_cell_integral}. At even orders the affine function $\sum_i c_i(2\alpha_i-\theta)$ has value $2B_H/D-\theta M_c$ at the vertex with fractional coordinates $\mathbf1_H$. Its square is convex, so the vertex bound and the density bound of \DLT{parity_tests_cell_integral} give the result. The extreme sums use the $j$ largest and the $j$ smallest coefficients. No condition on the sign of a coefficient is needed.
\end{proof}

\begin{definition}[Orders above sixteen]\label{def:additive_test_orders_above_sixteen}
For $17\le p\le24$ set $A_p:=4^{p-1}(1-pd)_+^{p-1}/(p!(p-1)!d^p)$. For odd $p$ take $S_p:=[A_p]_{15}^+$ and for even $p$ take $E_p(\theta):=[(2/p+p\theta)^2 A_p]_{15}^+$.
\end{definition}

\begin{lemma}[Higher orders]\label{lem:additive_test_higher_orders}
The bounds of \DLT{additive_test_cell_bounds} hold through order $24$. All higher orders vanish.
\end{lemma}
\begin{proof}
There are fewer than $25$ entries above $d>1/25$. On $\alpha_1>d$ the ordered mass at order $p$ is at most $(1-pd)_+^{p-1}/(p!(p-1)!d^p)$ by translating the positive simplex by $d$ in each coordinate and bounding the density by $d^{-p}$ before ordering. At odd orders use $|J_{\rm o}|\le2^{p-1}$. At even orders,
\[
 |\sum_i c_i(2\alpha_i-\theta)|
 \le |J_{\rm e}|+\theta\sum_i|c_i|
 \le 2^p\alpha_1+\theta p2^{p-1}
 \le 2^{p-1}(2/p+p\theta),
\]
where the first step uses $J_{\rm e}=2\sum_i c_i\alpha_i$ on the retained set, the second uses \DLT{parity_tests_small_factors} and counts subsets containing a given index, and the third uses $p\alpha_1\le1$. Squaring and using \DLT{additive_test_alternating_sums} proves the bounds.
\end{proof}

\begin{definition}[Composite bound]\label{def:additive_test_composite_bound}
Sum $r^2 E_p(\theta)$ over even $p$ and $g_p^2 S_p$ over odd $p$, in each case for $2\le p\le24$ with $pd<1$. Denote the combined sum by $H$.
\end{definition}

\begin{definition}[Common mass away from the cut]\label{def:additive_test_common_mass_away_from_cut}
Through shift $260$ take $\eta_n$ from \DHLdef{def:parity_tests_common_submeasure}, omitting any order-two cell with $a_1<Dd<a_1+1$. Write $A,B,C$ for the resulting integrals of $\Phi_n^2,V_{r,\theta}^2,\Phi_n V_{r,\theta}$, respectively.
\end{definition}

\begin{definition}[Mixed upper bound]\label{def:additive_test_mixed_upper_bound}
For $n\le260$ take $N$ from \DHLdef{def:parity_tests_five_products} and put $D_*:=C+[\sqrt{(N-A)(H-B)}]_{12}^+$. Let $\lambda$ be the least minimizer of $q(u):=u^2N+2u(1-u)D_*+(1-u)^2H$ on $[0,1]$.
\end{definition}

\begin{definition}[Candidate and ceiling]\label{def:additive_test_candidate_and_ceiling}
For $n\le260$ use $T:=\lambda\Phi_n+(1-\lambda)V_{r,\theta}$ with $h_*:=q(\lambda)$. For $261\le n\le414$ use $T:=V_{r,\theta}$ with $h_*:=H$.
\end{definition}

\begin{lemma}[Joint norm]\label{lem:additive_test_joint_norm}
Every candidate has prime value one and $1\le\|T\|_{[1]}^2\le1+h_*$.
\end{lemma}
\begin{proof}
The value follows from \DLT{additive_test_removal_of_small_factors} and \DHLdef{def:restricted_multipliers}. The prime atom has mass one. Lemmas~\ref{lem:additive_test_two_factor_integral}, \ref{lem:additive_test_cell_bounds} and~\ref{lem:additive_test_higher_orders} bound the composite square of $V_{r,\theta}$ by $H$. The submeasure in \DHLdef{def:additive_test_common_mass_away_from_cut} is dominated by the composite measure by \DLT{parity_tests_selected_moments}. Write $\rho$ for the positive difference and $\mu_*$ for the full composite measure. Then
\[
\begin{aligned}
 \int\Phi_n V_{r,\theta}\,\mathrm d\mu_*
 &=C+\int\Phi_n V_{r,\theta}\,\mathrm d\rho\\
 &\le C+\sqrt{\int\Phi_n^2\,\mathrm d\rho\int V_{r,\theta}^2\,\mathrm d\rho}\\
 &\le C+\sqrt{(N-A)(H-B)}\le D_*,
\end{aligned}
\]
where the first step separates the submeasure, the second uses Cauchy--Schwarz, the third uses \DLT{block_floors_remaining_shifts} and the bound for $V_{r,\theta}$, and the fourth rounds upwards. Expansion gives the assertion since $\lambda(1-\lambda)\ge0$. The sign of $1-r$ is immaterial.

For the evaluation of $A,B,C$ keep the cell masses and the values of $\Phi_n$ in \DLT{parity_tests_selected_moments}. At order two use zero for $V_{r,\theta}$ below $d$. For $a_1\ge Dd$ put $m_0:=(2a_1+1)/D-\theta$. The mean and second moment on this cell are $r m_0$ and $r^2(m_0^2+1/(3D^2))$, by integration of the affine function of slope $2r$. At order three use $-2g_3$ when $a_3<D/2$ and zero otherwise. Indeed in the former cells all three entries are below $t$, so each exceeds $1-2t$. In the latter cells the odd sum is zero by \DLT{parity_tests_selected_moments}. Apply Lemmas~\ref{lem:additive_test_removal_of_small_factors} and~\ref{lem:additive_test_alternating_sums}.
\end{proof}

\begin{definition}[Selection of the test]\label{def:additive_test_selection}
Start with $(T_n^{\rm p},\nu_n^{\rm p})$ of \DHLdef{def:parity_tests_chosen_test}. Through $414$ compare the pairs $(T,[1+h_*]_{27}^+)$ in increasing lexicographic order of $(i,k)$. Retain the first minimum in the second entry. Denote the result by $(T_n^{\rm a},\nu_n^{\rm a})$ and put $v_n^{\rm a}:=10^{27}\nu_n^{\rm a}$.
\end{definition}

\begin{lemma}[Even sums at the largest cut]\label{lem:additive_test_even_sums_at_largest_cut}
For $n=414$ we have $10^{15}E_4(.18)=21152526030560$ and $10^{15}E_6(.18)=12565095004633$.
\end{lemma}
\begin{proof}
For each even order from $4$ to $16$ generate nondecreasing prefixes as in \DLT{parity_test_shift_improvements}, now starting every coordinate at $\lfloor D/25\rfloor$. For each $j=1,\ldots,p-1$ complete the sum to $D-j$. For each complementary pair choose the side with smaller lower bound $l_A$. Discard the cell if either $2L$ or $D-1-a_1$ is at least $2Dt_{414}$. Otherwise the side is unique by \DLT{parity_tests_choice_of_side}. For each chosen $A$ add $-(-1)^{|A|}$ at every index in $A$ to form $c$. With $h_0:=\max(2L,D-1-a_1)$, accumulate at $h_0$ the integer
\[
 \lceil\frac{10^w N_{pj}}{10^4D(p-1)!mM}
 \max_{|H|=j}(200 B_H-3iD M_c)^2\rceil .
\]
This is the cell summand multiplied by $10^w$ by \DHLdef{def:additive_test_adjusted_numerator}. For a smaller cut keep the bins $h_0<2Dt$ since the selected side on an admitted cell does not change. Write $Z_i:=10^w E_p(3i/100)$ at $n=414$. Counting cells where some numerator is nonzero and summing gives
\[
\begin{array}{c|r|r|r|r}
 p&\#&Z_0&Z_6&Z_{12}\\ \hline
4&4683320&69607151629883&21152526030560&170102460554280\\
6&1837586&3553698147814&12565095004633&67697354997662\\
8&249371&67298004318&898443716558&4045825281956\\
10&40961&255773196&4011645530&17575576353\\
12&16174&1447399&28065894&119800708\\
14&12538&12538&12538&12538\\
16&9983&9983&9983&9983
\end{array}
\]
For a check, the seven values of $\sum_{i=0}^{12}(i+1)Z_i$ in order are
\[
\begin{gathered}
6944712879813273,\quad2932924350548297,\quad183066771444916,\\
801136098753,\quad5499983894,\quad1140958,\quad908453.
\end{gathered}
\]
\end{proof}

\begin{lemma}[Improved norm bounds]\label{lem:additive_test_improved_norm_bounds}
For all $551$ shifts we have $1\le\|T_n^{\rm a}\|_{[1]}^2\le\nu_n^{\rm a}\le\nu_n^{\rm p}$, with $357$ strict ceiling decreases.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:parity_test_shift_improvements} and~\ref{lem:additive_test_joint_norm}. To count the decreases take each $n=2,\ldots,414$. Form the even sums as in \DLT{additive_test_even_sums_at_largest_cut}, and the odd sums through $16$ by \DLT{parity_test_shift_improvements}. Skip orders with $pd\ge1$. Include the remaining terms of \DHLdef{def:additive_test_composite_bound}. At each of the $13$ choices of $i$, $H$ is a quadratic in $r$. Evaluate at $k=80,\ldots,150$.

Through shift $260$ compute the three integrals by the last paragraph of the proof of \DLT{additive_test_joint_norm}. For a rational radicand $a/b$ with $b>0$, take the least integer $m\ge0$ with $bm^2\ge10^{24}a$ and use $m/10^{12}$. By completing the square the candidate value of $h_*$ is
\[
 \begin{cases}
 (NH-D_*^2)/(N+H-2D_*)&D_*<\min(N,H),\\
 \min(N,H)&D_*\ge\min(N,H).
 \end{cases}
\]
In the first case the minimizer is $(H-D_*)/(N+H-2D_*)$. In the second the smaller endpoint minimizes since the mixed coefficient is at least its value. Beyond $260$ use $h_*=H$. Compare the integers $\lceil10^{27}(1+h_*)\rceil$ with $v_n^{\rm p}$. For example at $n=260$ the winning indices are $(5,95)$ and
\[
 v_{260}^{\rm a}=1427825619901569468779687500<1459158046175292085543886132=v_{260}^{\rm p}.
\]
Counting changes and summing the selected integers gives
\[
\begin{array}{c|r|r}
 n&\#&\sum v_n^{\rm a}\\ \hline
2\text{--}61&4&70870498510210938518024389735\\
62\text{--}120&59&75960737489376379564363814583\\
121\text{--}200&80&107575082657056656500120487500\\
201\text{--}260&60&84018372372556175021725295000\\
261\text{--}414&154&240447907987999155291430595000\\
415\text{--}552&0&267949709884848390877385251056
\end{array}
\]
The winning indices sum to $1851$ for $i$ and $34927$ for $k$ over the strict decreases. The minimum successive difference $v_{n+1}^{\rm a}-v_n^{\rm a}$ is $205051256699333346000000$.
\end{proof}

\begin{definition}[Joined list]\label{def:additive_test_joined_list}
Use $(T_n^{\rm a},\nu_n^{\rm a})$ for $2\le n\le414$ and $(V_t,\nu_n^+)$ of \DHLdef{def:terminal_payments_final_positions} thereafter. Write $(T_n^*,\nu_n^*)$ for this list and $v_n^*:=10^{27}\nu_n^*$.
\end{definition}

\begin{lemma}[All positions]\label{lem:additive_test_all_positions}
We have $1\le\|T_n^*\|_{[1]}^2\le\nu_n^*\le\nu_n^{\rm p}$ with $495$ strict ceiling decreases.
\end{lemma}
\begin{proof}
The two ranges are disjoint. \DLT{additive_test_improved_norm_bounds} gives $357$ decreases through $414$. Lemmas~\ref{lem:neighbor_weights_reflected_norm} and~\ref{lem:terminal_payments_reciprocal_differences} give $138$ more. The sum of $v_n^*$ on the second range is $261581015639405934072185750441$. Adding the first five sums in \DLT{additive_test_improved_norm_bounds} gives $840453614656605238967850332259$. All selected tests retain the prime value one.
\end{proof}

\begin{definition}[Exterior indices at the full cutoff]\label{def:additive_test_exterior_indices_at_full_cutoff}
Take $l=1$ in \DHLdef{def:parity_tests_three_comparisons}. Change only the thirteen exterior indices specified in \DHLdef{def:full_cutoff_thirteen_adjustments}. Denote the resulting base by $A^{\rm a}$.
\end{definition}

\begin{lemma}[Base for the joined list]\label{lem:additive_test_base_for_joined_list}
For $a_*:=990719782753095310298419$ we have $a_*-1<10^{24}A^{\rm a}<a_*+4$.
\end{lemma}
\begin{proof}
The short levels, all lengths and the ordered prices are unchanged. Each replacement belongs to $[0,274]$ and uses the same cap $.012$. The pair bounds of \DLT{common_level_admissible_pairs} hold on their stated ranges since its proof uses only the cap and the odd nondecreasing $1$-Lipschitz correction.

Recompute the primary charges in the proof of \DLT{parity_tests_recomputed_charges}. For the thirteen selections the first five endpoints are respectively
\[
 7620,7619,7617,7615,7614,7612,7610,7609,7607,7606,7604,7602,7601
\]
by taking the endpoint minima. The sixth endpoint is two less in each case. Above each of these endpoints through $8192$, use the level $y$ of \DHLdef{def:common_level_exterior_adjustment} at the indicated index. The new levels lie in $[.2139,.314)$ by substitution on the linear pieces. Sum $\lceil10^{54}d'_{ij}/y\rceil$ and retain the other three primary intervals. Multiply each resulting primary sum by $q_JS_J/s_{J0}$ and round upwards. Keep all other charges. With the rounding of \DLT{parity_tests_recomputed_charges} the floors for the short sum and full charge at $24$ places are respectively
\[
 273202082959874976678263,\qquad 6168044596898263051460.
\]
Adding the former to $723685744390118596671616$ and subtracting the latter gives $a_*$. The number of terms and the multiplier bound in \DLT{parity_tests_recomputed_charges} are unchanged, giving the same error interval. This evaluates the entire charge once.
\end{proof}

\begin{definition}[Finite score with additive weights]\label{def:additive_weight_finite_score}
Use the rows of \DHLdef{def:parity_tests_base_and_increments} at $l=1$ and $K_{an}^{\rm a}:=(1/\nu_n^*-z'_a)/(z'_a)^2$ in \DHLdef{def:short_group_projection_rounded_recovery} with $d'_a$. Put $P^{\rm a}:=A^{\rm a}+\sum_a E_a$ and $L^{\rm a}:=G'-P^{\rm a}$.
\end{definition}

\begin{lemma}[Payments for the additive weights]\label{lem:additive_weight_payments}
On every active row $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}^{\rm a}\widetilde\Delta_{an}$.
\end{lemma}
\begin{proof}
By \DLT{additive_test_all_positions} the coefficients are at least $K_{an}^{\rm p}>0$. The sets and increments are unchanged. Apply the lower differences of \DLT{payments_for_parity_tests} with $1/\nu_n^*$ in place of $1/\nu_n^{\rm p}$. Explicitly, for $z:=z'_a$ start with $w:=Y^-/(1-z)^2$. At $n=2,\ldots,552$ add
\[
 [(10^{27}/v_n^*-z)(w-U_a^2/X_n^-)_+]_{27}^-
\]
to the running sum, initially zero, and then put $w:=U_a^2/X_n^+$. Each product is a lower bound since the exact differences are nonnegative and the factor $z^2$ cancels. On the successive ranges of groups $0$ through $2$, $3$ through $5$ and $6$ through $7$, the ceilings of $10^8\max_a g_a/U_a$ are respectively $78961163$, $79774743$ and $81660956$. This proves the strict bound.

Evaluate $E_a$ by \DHLdef{def:short_group_projection_rounded_recovery} with the radial masses $d'_a$. All denominators are positive. For $s_r:=\sum_i\lfloor10^{28}E_{(i,r)}\rfloor$ the sums are
\[
\begin{array}{c|r|c|r}
 r&s_r&r&s_r\\ \hline
0&76054541643194769133064893&4&20389541190640084264809\\
1&1893182074532613037634080&5&297611703462830779415\\
2&1107995017176104381972223&6&228582279331589914003606\\
3&379079508550369169110821&7&22305156040693937260848
\end{array}
\]
Their sum is $79706372831720242488090695$.
\end{proof}

\begin{lemma}[Finite score gain]\label{lem:additive_test_finite_score_gain}
We have $P^{\rm a}>.9986904200362673345472270695$ and $P^{\rm a}-P_1^{\rm p}>.00018622050797532149$.
\end{lemma}
\begin{proof}
Take $a_*$ from \DLT{additive_test_base_for_joined_list}. With $s_r$ from the proof of \DLT{additive_weight_payments} put
\[
 D_0:=10^{28}-10^4(a_*+4)-\sum_{r=0}^7 s_r-11484.
\]
Direct subtraction gives $D_0=13095799637326654527667821$. Then
\[
 D_0<10^{28}(1-P^{\rm a})<D_0+61484,
\]
where the lower bound uses the upper base endpoint and one unit for each of the $11484$ payment floors. The upper bound uses the lower base endpoint and the payment floors themselves. Subtract $D_0+61484$ from $10^{28}$ for the score. Subtracting it from the lower deficit endpoint $14958004717079869474651100$ of \DLT{parity_test_score_gain} gives $1862205079753214946921795$ for the gain in units of $10^{-28}$.
\end{proof}

\begin{lemma}[Finite ratio with additive weights]\label{lem:additive_weight_finite_ratio}
For $q:=5047232190089988753$ we have $q<10^{20}(L^{\rm a}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Take $b:=25946497296160978149240$ and $D_0$ from the proof of \DLT{additive_test_finite_score_gain}. The two integer differences are
\[
\begin{aligned}
 10^{20}D_0-10^4q(b+1)&=35430126212995545135270000,\\
 10^4(q+1)b-10^{20}(D_0+61484)&=217835974426713336469600000.
\end{aligned}
\]
Both are positive. Divide using $b<10^{24}B'<b+1$ from Lemma~\ref{lem:radial_masses_budget} and the deficit bounds of \DLT{additive_test_finite_score_gain}. The claim follows since $L^{\rm a}/B'-1=(1-P^{\rm a})/B'$.
\end{proof}

\begin{definition}[Signed form for additive weights]\label{def:additive_weight_signed_form}
Use \DHLdef{def:signed_form_for_parity_tests} at $l=1$ with base $A^{\rm a}$, the new payments and the images of $T_n^*$ at ceilings $\nu_n^*$. Write $\mathcal Q^{\rm a},\mathcal R^{\rm a},Z^{\rm a},T^{\rm en}$ for the form, remainder, sum of images and threshold.
\end{definition}

\begin{lemma}[Signed square for additive weights]\label{lem:additive_weight_signed_square}
For all $W$, $\mathcal Q^{\rm a}(W)\ge P^{\rm a}+\mathcal R^{\rm a}(W)+\|W-Z^{\rm a}\|^2$ and $\mathcal Q^{\rm a}(W)-1=\|W\|^2-T^{\rm en}$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:additive_test_one_variable_products} and~\ref{lem:neighbor_weights_reflection_across_gap} give simultaneous one-variable products with \DLT{parity_tests_two_levels_below_one_half}. In the new divisor representation the part discarded by $I$ is supported on $s\ge t_n$ and so obeys the block inequalities of \DLT{integer_shifts_support}. For the image $\tau$ in each row put $z:=z'_a$ and $\nu:=\nu_n^*$. Then
\[
 2h_{an}-\|w_{an}\|^2
 =\frac{2}{\nu z^2}-\frac{\|\tau\|^2}{\nu^2 z^2}-\frac1z
 \ge K_{an}^{\rm a},
\]
where the first step expands \DHLdef{def:restricted_multipliers_local_directions} and cancels the two mixed products, and the second uses \DLT{additive_test_all_positions}. Within each row \DLT{short_group_projection_orthogonality_within_row} gives orthogonality. Insert \DLT{additive_weight_payments} in the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_square}. This retains all terms between distinct rows in $\mathcal R^{\rm a}(W)$. The identity follows from \DLT{integer_shifts_exact_energy_difference}.

For $e_a$ of \DHLdef{def:integer_shifts_energy_at_joint_prices} the same row sums give
\[
\begin{aligned}
 \sum_a\lfloor10^{28}e_a\rfloor&=44982658634490746017938152,\\
 t_*:=10^{28}-10^4(a_*+4)+\sum_a\lfloor10^{28}e_a\rfloor
 &=137784831103537643033708152.
\end{aligned}
\]
The base interval of \DLT{additive_test_base_for_joined_list} and the $11484$ floors give $t_*<10^{28}T^{\rm en}<t_*+61484$. The one-variable limits leave the shifted products and the signed remainder unevaluated.
\end{proof}

\begin{definition}[Central intervals by shift]\label{def:central_intervals_by_shift}
For $2\le n\le552$ put $D:=10^5$ and $T:=\min(.48,\lfloor Dt_n\rfloor/D)$ as in \DHLdef{def:all_integer_shifts}. Through $157$ use $b:=b_m$ of \DHLdef{def:early_factor_tests_parent_test}. Take $b:=.113$ from $158$ to $260$ and $b:=0$ later. Put $A:=\max(b,1-2T)$.
\end{definition}

\begin{definition}[Region for three factors]\label{def:central_intervals_region_for_three_factors}
Take $e\in\{0,600\}$. Write $v:=1-x-y$ and take $x,y,v\in(A,T)$. Through shift $157$ delete $\min(x,y,v)<l$ with $\max(x,y,v)<c$, where $l:=l_m+e/D$ and $c:=\min(T,c_m+e/D)$. Denote the remaining region by $\Omega_{ne}$.
\end{definition}

\begin{definition}[Central averages]\label{def:central_interval_averages}
Use $\rho$ on $(A,T)$ and $\lambda$ on $\Omega_{ne}$ with the densities of \DHLdef{def:paired_factor_restriction_central_interval}. Put $J:=\lambda[1]$. For a symmetric real profile $\chi$ of finite norm with prime value one write $h(x):=\chi(x,1-x)$ and $E(\chi):=\lambda[\chi(x,y,v)-h(x)-h(y)-h(v)+2]/J$.
\end{definition}

\begin{lemma}[The two central restrictions]\label{lem:two_central_interval_restrictions}
We have $J>0$ and $E(T_n^*)=0$ for both regions at every shift of \DHLdef{def:additive_test_joined_list}.
\end{lemma}
\begin{proof}
The equal triple has a neighborhood in the region, since $A\le.16$, $T\ge.42$ and $l\le.295$ whenever there is a deletion. For a triple in the region each singleton is below $t_n$ and its complement exceeds $1-t_n$. The corresponding two-factor lists $(x,1-x)$, $(y,1-y)$ and $(v,1-v)$ also satisfy the restriction $s<t_n$.

Consider any sum over the sublists of total size below $t_n$, with coefficient one at the empty list and coefficients depending only on the chosen sublist. If $w(x)$ is the singleton coefficient, the two-factor value is $1+w(x)$ and the three-factor value is $1+w(x)+w(y)+w(v)$. Substitution gives zero in the integrand. This covers \DHLdef{def:additive_divisor_test} and the odd test of \DHLdef{def:parity_tests_on_retained_lists}. For the even and reflected tests the levels lie in $[t_n,1-t_n]$, so the same sublists occur. The empty coefficients are $2(1/2)$ and $(4u-3t_n)/(1-t_n)$, both one. The lift in \DHLdef{def:integer_shifts_complementary_profiles} at $.4149$ also has this form by \DHLdef{def:disjoint_shifts_lift}, with zero coefficients above its level.

For $\Phi_n$ in \DHLdef{def:restricted_multipliers}, Lemma~\ref{lem:restricted_multipliers_support_of_deduction} gives $t_n\le u$. The lower threshold is at most $A$, by Definitions~\ref{def:six_further_shifts} and~\ref{def:large_prime_cutoff_six_intermediate_tests} for the twelve positions after $157$. Each two-block weight on the triple therefore occurs once on its corresponding two-factor list. Through $157$ the deletion includes the first three-block case of \DHLdef{def:factorization_weights_two_and_three_blocks}. Its other case requires a block above $1-u$, which is impossible. At later positions through $260$, a counted pair has sum below $u$ by Lemmas~\ref{lem:extended_shifts_support_of_pair_correction} and~\ref{lem:large_prime_cutoff_support_and_coefficients}, whereas every pair here has sum above $1/2$. There is no pair correction on a two-factor list either. Thus the identity holds for $\Phi_n$. It persists under all linear combinations with coefficients summing to one, including the successive choices in Definitions~\ref{def:integer_shifts_joint_test}, \ref{def:parity_tests_joint_choice} and~\ref{def:additive_test_candidate_and_ceiling}.
\end{proof}

\begin{definition}[Marginal on an interval]\label{def:central_intervals_marginal_on_interval}
For $B<F$ put $L(x):=\max(B,1-x-F)$ and $R(x):=\min(F,1-x-B)$. Define $c_{BF}(x):=\log(R(x)/L(x))$ for $B<x<F$ and $L(x)<R(x)$, and zero otherwise. Use $c_{BF}:=0$ for $B\ge F$.
\end{definition}

\begin{definition}[Marginal on the remaining region]\label{def:central_intervals_marginal_on_remaining_region}
Put $C:=c_{AT}-c_{Ac}+c_{lc}$ for $n\le157$ and $C:=c_{AT}$ otherwise. Set $K:=\rho[C^2]$.
\end{definition}

\begin{lemma}[Norm from a single average]\label{lem:central_intervals_norm_from_single_average}
Every profile of \DHLdef{def:central_interval_averages} satisfies $\|\chi\|_{[1]}^2\ge1+(2-E(\chi))^2J^2/(J+K)$.
\end{lemma}
\begin{proof}
For a fixed $x$ in $(B,F)$, the section in $y$ of the triple region for that interval is $(L(x),R(x))$ when nonempty. Its endpoints sum to $1-x$. Integrating $1/(yv)$ gives $2c_{BF}(x)/(1-x)$ as in \DLT{paired_factor_restriction_marginal_integral}. The factor $3/6$ accounts for the three coordinates and the six orderings. Through $157$ we have $A<l<c$ by the parameter ranges in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Remove the region with all entries in $(A,c)$ and restore the region with all entries in $(l,c)$. Hence $C\ge0$, $3J=\rho[C]$ and $\lambda[h(x)+h(y)+h(v)]=\rho[Ch]$. The densities are bounded on these regions, so the formulas apply to square integrable profiles.
\[
\begin{aligned}
 (2-E(\chi))^2J^2&=(\rho[Ch]-\lambda[\chi])^2\\
 &\le(K+J)(\rho[h^2]+\lambda[\chi^2])\\
 &\le(K+J)(\|\chi\|_{[1]}^2-1),
\end{aligned}
\]
where the first step follows from the marginal identity, the second from Cauchy--Schwarz on the direct sum with vector $(C,-1)$, and the third from the ordered densities of \DHLdef{def:factorization_weights_ordered_density} after removing the prime atom. The two-factor integral counts only the smaller entry since $T<1/2$.
\end{proof}

\begin{definition}[Logarithm bounds]\label{def:central_intervals_logarithm_bounds}
Put $S:=10^{14}$ and $p_j:=\sum_{i=4000}^{j-1}\lfloor 2S/(2i+1)\rfloor$ for $4000\le j\le48000$. For $r>s$ set $q^-(r,s):=p_r-p_s$, $q^+(r,s):=p_r-p_s+10^6$. For $r\le s$ set both to zero. Put $L_i:=DL(i/D)$ and $R_i:=DR(i/D)$.
\end{definition}

\begin{lemma}[Marginal bounds]\label{lem:central_intervals_marginal_bounds}
On $j<Dx<j+1$ with $DB\le j<DF$ we have $q^-(R_{j+1},L_j)\le S c_{BF}(x)\le q^+(R_j,L_{j+1})$.
\end{lemma}
\begin{proof}
Every endpoint is an integer multiple of $1/D$. For $r>s$ in a nonempty logarithm the arguments are integers between $4000$ and $48000$. In fact $s\ge DB\ge4000$ and $r\le DF\le48000$. For $u:=1/(2i+1)$, expansion of $\log((1+u)/(1-u))$ shows that the error after $2u$ is positive and at most $2u^3/(3(1-u^2))<1/(11i^3)$. The total error in units of $S$ is below $48000+S/(22\cdot3999^2)<10^6$, by summing the floor errors and integrating the decreasing cubic tail. Both $R$ and $L$ are nonincreasing, so their opposite endpoints give the asserted bounds including empty sections.
\end{proof}

\begin{definition}[Integer marginal sums]\label{def:central_intervals_integer_marginal_sums}
For $DA\le j<DT$ form $C_j^-,C_j^+$ by interval addition and subtraction in \DHLdef{def:central_intervals_marginal_on_remaining_region} using \DLT{central_intervals_marginal_bounds}. Use zero off each interval and replace a negative lower endpoint by zero. These integers enclose $SC$.
\end{definition}

\begin{definition}[Norm floors]\label{def:central_intervals_norm_floors}
For each $e$ use $j_n:=\sum_j\lfloor\frac{DC_j^-}{3(j+1)(D-j-1)}\rfloor$ and $k_n:=\sum_j\lceil\frac{D(C_j^+)^2}{Sj(D-j)}\rceil$. Put $W_n:=S+\lfloor\frac{4j_n^2}{j_n+k_n}\rfloor$, $V_n:=\min_{n\le m\le552}W_m$ and $\beta_n:=V_n/S$.
\end{definition}

\begin{lemma}[Floors at all shifts]\label{lem:central_intervals_floors_at_all_shifts}
We have $1<\beta_n<1.49$. For $0\le\eta\le1$ and $E(\chi)\le2\eta$ we have $\|\chi\|_{[1]}^2\ge1+(1-\eta)^2(\beta_n-1)$.
\end{lemma}
\begin{proof}
Here $x(1-x)$ increases on $(A,T)$. On each interval of length $1/D$ use the right endpoint in its denominator for the lower integral and the left endpoint for the upper integral. The identities $3J=\rho[C]$ and $K=\rho[C^2]$ give $j_n\le SJ$ and $k_n\ge SK$. The function $s^2/(s+t)$ is increasing in positive $s$ and decreasing in positive $t$. \DLT{central_intervals_norm_from_single_average} therefore gives the asserted inequality with $W_n/S$, hence also with $\beta_n$.

For the integer evaluation take $n$ from $2$ through $552$. Through $157$ use the first admissible parent of \DLT{short_group_projection_range_of_listed_test}, choosing the original row $100$ at the tie. In each cell use the lower, upper, lower endpoints in order for the three terms of $C_j^-$ and the opposite choices for $C_j^+$. After the two sums for each $n$, form $W_n$ by integer division. Accumulating over the indicated ranges gives
\[
\begin{array}{r|r|rrr}
 e& n&\sum j_n&\sum k_n&\sum W_n\\ \hline
 0&2\text{--}61&417775959725587&451310553470883&6809894062368186\\
 0&62\text{--}157&2058216787977368&4091942889556862&12370400155977843\\
 600&2\text{--}61&324808663401183&306802309602239&6671542751369267\\
 600&62\text{--}157&1962678859758294&3838536280976410&12278634746150741\\ \hline
 *&158\text{--}260&3161672010589914&7606737242308071&14015920887602283\\
 *&261\text{--}414&7398694437113349&23562068561065020&22480996418779570\\
 *&415\text{--}552&7477964053418112&25741530767290140&20533389136231326
\end{array}
\]
where $*$ applies to both choices. Start with $V_{552}:=W_{552}$ and descend by $V_n:=\min(W_n,V_{n+1})$. This gives
\[
\begin{array}{r|rrr}
 e&V_2&V_{552}&\sum V_n\\ \hline
 0&108991087275435&148792674900227&76210600660959208\\
 600&107128929245366&148792674900227&75980483904023889
\end{array}
\]
Monotonicity now gives the strict endpoint comparisons.
\end{proof}

\begin{definition}[Comparison with free profiles]\label{def:central_intervals_comparison_with_free_profiles}
Use Definitions~\ref{def:common_level_variable_comparison}--\ref{def:common_level_relaxed_score} with $\gamma=1$, $\epsilon=0$. At each $(a,n)$ independently replace $\nu_n$ in $k_{an}(0)$ by any $N_{an}\ge\|\chi_{an}\|_{[1]}^2$ for a profile of \DHLdef{def:central_interval_averages}. Write $E_e:=\max_{a,n}E(\chi_{an})$.
\end{definition}

\begin{definition}[Dual coefficients]\label{def:central_intervals_dual_coefficients}
Use Definitions~\ref{def:common_level_reciprocal_weights}--\ref{def:common_level_linear_upper_bound} with $\beta_n$ in place of $\nu_n$ and the masses of \DHLdef{def:parity_tests_reference_masses} with the multipliers for $e$ in \DLT{central_region_charges}. Denote the results by $D_J(e),U_e(t)$.
\end{definition}

\begin{lemma}[Cost of a changed average]\label{lem:central_intervals_cost_of_changed_average}
For $0\le\eta<1$ and $E_e\le2\eta$ we have $P(g)\le U_e(1-\eta)+\sum_J m_J(10^{-36}D_J(e)-c_J)$.
\end{lemma}
\begin{proof}
Put $s:=(1-\eta)^2$. At each position
\[
 \frac{1}{N_{an}}\le\frac1{1+s(\beta_n-1)}\le 1-s+s/\beta_n,
\]
where the first step follows from \DLT{central_intervals_floors_at_all_shifts} and the second from convexity of the reciprocal. All $b_{an}$ are nonnegative by the nesting and Cauchy--Schwarz calculation of \DLT{common_level_included_scores}. Thus the score is allowed with the floors $\beta_n$ and $\epsilon:=1-s$ in \DHLdef{def:common_level_allowed_improvement}. The $\beta_n$ are nondecreasing and $1/\beta_{552}>.4149\ge z_a$. Consequently the weights in \DHLdef{def:common_level_reciprocal_weights} are nonnegative with positive final weight. The telescoping proof of \DLT{common_level_all_shifts} applies unchanged, including the first weight $1-1/\beta_2$. Apply the weighted Cauchy--Schwarz proof of \DLT{common_level_dual_inequality} with $t:=1-\eta$, for which $t^2=1-\epsilon$.
\end{proof}

\begin{lemma}[Charges for the central regions]\label{lem:central_region_charges}
For both $e$ and every $J$ we have $10^{-36}D_J(e)<c_J$.
\end{lemma}
\begin{proof}
In row order, the multipliers for $e=0$ are
\[
\begin{array}{rrrrrrrr}
11137&9276&9502&9405&9225&9132&9061&9069\\
8792&8746&8613&8337&7765&8766&9603&8138\\
8329&8240&8214&8184&8228&8297&8588&9184\\
9968&11258&12745&13655&14081&14205&14722&16719
\end{array}
\]
and those for $e=600$ are
\[
\begin{array}{rrrrrrrr}
11163&9262&9499&9403&9225&9134&9057&9083\\
8779&8740&8616&8343&7741&8758&9630&8107\\
8300&8208&8183&8154&8194&8260&8560&9179\\
9983&11262&12639&13226&12994&13225&13943&15367
\end{array}
\]
Use the two suffix sums of \DLT{common_level_charge_comparisons} without advancing any position. Read $B_{an}:=10^{18}\bar x_{an}$ at $i$ for $n=1$ and at $\max(5646,i-n)$ in the second array otherwise. Use $S/V_n$ for each reciprocal. Form $h_{an}:=\lfloor10^{42}w_{an}/B_{an}\rfloor$, $h_a:=\sum_n h_{an}$ and add the rounded contributions of \DLT{common_level_charge_comparisons} at the same indices. The two prefix sums give
\[
\begin{array}{r|rr}
 e&\max_a h_a&\sum_J D_J(e)\\ \hline
 0&15727736847898397433383047&3297509037682002286048084505324050806\\
 600&14284537163447402018008511&3297688113020585281394468756025614444
\end{array}
\]
For each selection form $\lceil10^{26}D_J(e)/C_J^{\rm v}\rceil$. Taking maxima on seven consecutive blocks of $117$ and the last block of $119$ gives
\[
\begin{array}{r|rrrr}
 e&1&2&3&4\\ \hline
 0&99757610&99806960&99376932&99998260\\
 600&99758249&99808736&99393264&99996743\\ \hline
 e&5&6&7&8\\ \hline
 0&99948499&99972636&99976867&99998933\\
 600&99946676&99968792&99999714&99991626
\end{array}
\]
All eight maxima in each case are below $10^8$, as required by $c_J=10^{-54}C_J^{\rm v}$.
\end{proof}

\begin{lemma}[Two bounds for the dual constant]\label{lem:central_intervals_two_bounds_for_dual_constant}
We have $U_0(1)<.999641708$ and $U_{600}(1)<.999976457$.
\end{lemma}
\begin{proof}
For each $e$ use the row integers $h_a$ of \DLT{central_region_charges}. Since $p_ar_a=1-10^{24}/(10^{24}+h_a)$, sum
\[
 \lceil10^{24}d'_a(1-t+t\,10^{24}/(10^{24}+h_a))^2\rceil
\]
within each group. For $t=1$ this gives
\[
\begin{array}{r|rr}
 r&e=0&e=600\\ \hline
 0&272059792159027072346774&272380934802169342653935\\
 1&2966103433321858460717&2973627983985795860984\\
 2&652695727659342369586&656725259848759669374\\
 3&100517248311489006045&101599388651347094004\\
 4&3525813906191551187&3572030695267180141\\
 5&35175887330449664&35655630791796631\\
 6&123495840848703641219&124332497212944174342\\
 7&49797522161463943693&49884925597914569986
\end{array}
\]
At $t=.9$ the sums for the two choices of $e$ are respectively
\[
 277180299260053237896453,\qquad 277489502306464713396029.
\]
Add $723685744390118596671617$ from Lemma~\ref{lem:radial_masses_short_and_exterior_terms} in all four cases. The upper endpoints for $10^{24}U_e(t)$ are
\[
\begin{array}{r|rr}
 e&t=1&t=.9\\ \hline
 0&999641707311242048440502&1000866043650171834568070\\
 600&999976456933910759671014&1001175246696583310067646
\end{array}
\]
Rounding outwards proves the bounds.
\end{proof}

\begin{lemma}[Limits of the identity]\label{lem:central_intervals_limits_of_identity}
For $e=0$ and $600$ in \DHLdef{def:central_intervals_comparison_with_free_profiles}, $E_e\le0$ forces $L(g)/B'$ above $1.01380890394$ and $1.00090736972$, respectively.
\end{lemma}
\begin{proof}
Use $\eta=0$ in \DLT{central_intervals_cost_of_changed_average}. The charges of \DLT{central_region_charges} and $m_J>0$ give $P(g)<U_e(1)$. Subtract the integer upper endpoints at $t=1$ in \DLT{central_intervals_two_bounds_for_dual_constant} from $10^{24}$. The respective differences are $358292688757951559498$ and $23543066089240328986$. Divide by $25946497296160978149241$, the upper endpoint for $10^{24}B'$ in Lemma~\ref{lem:radial_masses_budget}, and add one since $L(g)/B'=1+(1-P(g))/B'$. Lemma~\ref{lem:two_central_interval_restrictions} shows why changing coefficients while preserving the identity cannot remove this obstruction.
\end{proof}

\begin{lemma}[Necessary average change]\label{lem:central_intervals_necessary_average_change}
In \DHLdef{def:central_intervals_comparison_with_free_profiles}, $P(g)\ge1$ requires $E_0>.058$ and $E_{600}>.0038$.
\end{lemma}
\begin{proof}
Use $(e,\eta)=(0,.029)$ and $(600,.0019)$ in turn. If $E_e\le2\eta$, then
\[
\begin{aligned}
 P(g)&<U_e(1-\eta)\\
 &\le(1-10\eta)U_e(1)+10\eta U_e(.9),
\end{aligned}
\]
where the first step follows from Lemmas~\ref{lem:central_intervals_cost_of_changed_average} and~\ref{lem:central_region_charges}, and the second from convexity of each squared affine summand. Multiplying by $10^{27}$, the integer endpoints of \DLT{central_intervals_two_bounds_for_dual_constant} give at most $999996764849531686417496720$ and $999999233939401538128550008$, respectively. Each is below $10^{27}$. The required shifts may differ. This restriction concerns the finite projection comparison with its stated costs and available sets.
\end{proof}

\subsection{Divisor weights depending on the number of large factors}\label{subsec:factor_count_weights}

\begin{definition}[Marked entries]\label{def:factor_count_weights_marked_entries}
For $121\le n\le260$ use $t,d,I$ from \DHLdef{def:parity_tests_on_retained_lists}. In a subset $A$ mark the entries $y>d$. Write $k$ for their number and $j_1\le\cdots\le j_k$ for their bin indices $\lfloor100y\rfloor$.
\end{definition}

\begin{definition}[Coefficients of a subset]\label{def:factor_count_weights_coefficients_of_subset}
Let $v$ list $x_{kj},b_j$ for $1\le k\le5$, $0\le j<100$. For $1\le k\le5$ define $w_v(A):=1-\sum_{l=1}^k x_{k j_l}+\mathbf1_{k=2}b_{j_1}$. Otherwise set $w_v(A):=1$.
\end{definition}

\begin{definition}[Test on a list]\label{def:factor_count_weights_test_on_list}
At entry sizes $y_i=\alpha_i$ define
\[
 T_v(\alpha):=I\sum_{\alpha_A<t}(-1)^{|A|}w_v(A).
\]
\end{definition}

\begin{lemma}[Cancellation of an unmarked entry]\label{lem:factor_count_weights_cancellation_of_unmarked_entry}
The prime value is one. On composites the test vanishes unless $\alpha_1>d$ and the order is at most eleven.
\end{lemma}
\begin{proof}
Only the empty set contributes at the atom. On $I=1$ every subset has sum below $t$ or above $1-t$. Adding an omitted entry of size at most $d$ to a subset of sum below $t$ leaves its sum below $t+d=1-t$, hence below $t$. Removing the entry also preserves the small side. The two subsets have identical marked lists and opposite signs. This cancels the entire sum. Now $d\ge68387/800000>1/12$, so twelve entries above $d$ cannot fit. A small subset has at most five such entries since $6d>t$.
\end{proof}

\begin{definition}[Integer test]\label{def:factor_count_weights_integer_test}
In \DHLdef{def:additive_test_divisor_coefficients} use the coefficient $\mu(l)w_v(A)$, where $A$ lists the distinct prime divisors $q$ of $l$ at sizes $\log_x q$. Keep $I$ and $Y_x$ unchanged.
\end{definition}

\begin{lemma}[Products in one variable]\label{lem:factor_count_weights_products_in_one_variable}
For any fixed choice of the vectors, the new integer tests paired with $T_v$ can be included in \DLT{additive_test_one_variable_products}.
\end{lemma}
\begin{proof}
On $I=1$ the inequality $m^t\le Y_x<m^{1-t}$ holds for large $x$. Thus the squarefree divisors in the sum correspond exactly to the small subsets of one chosen occurrence per distinct prime. If $q\mid m$ and $q\le x^d$, its size in base $m$ is at most $d$ and its size in base $x$ is unmarked. The same pairing as in \DLT{factor_count_weights_cancellation_of_unmarked_entry} gives zero. Otherwise the number of prime factors is bounded by $(1+h_x)/d$ and the test is uniformly bounded. A prime in a contributing divisor has size at most $t(1+h_x)<1$ in base $x$.

\DLT{additive_test_one_variable_products} bounds the contribution from repeated primes by $o(1)$. On the other lists the change of base moves sizes by at most $h_x$. The only new boundaries are $d$ and the finitely many bin endpoints. At orders at least two, strips of width $2h_x$ about them have normalized mass $O_d(h_x)$ by fixing the affected coordinate and restricting a second by the total, as in that lemma. The prime value is unchanged. The compact integration of Lemma~\ref{lem:ordered_slices_local_mixed_averages} now gives every stated product. The part excluded by $I$ satisfies the support inequalities of \DLT{integer_shifts_support}.
\end{proof}

\begin{definition}[Mesh and mass]\label{def:factor_count_weights_mesh_and_mass}
For $3\le p\le11$ use Definitions~\ref{def:two_parity_test_cells}--\ref{def:parity_test_sum_by_order} with $D=4000,1000,600,300$ at orders three through six and $D=200$ thereafter. Use $a_1$ in the admission rule. Define $m_a:=[D N_{pj}/((p-1)!mM)]_{15}^+$.
\end{definition}

\begin{definition}[Cell value]\label{def:factor_count_weights_cell_value}
On each admitted cell define $L_a(v):=\sum_{A\in\mathcal A}(-1)^{|A|}w_v(A)$, marking every entry and taking bin index $\lfloor100a_i/D\rfloor$ for entry $i$.
\end{definition}

\begin{definition}[Two entries]\label{def:factor_count_weights_two_entries}
For $0\le j<100$ put $u:=\max(d,j/100)$, $s:=\min(t,(j+1)/100)$. Define $m_j^{(2)}:=\ell(s(1-u)/(u(1-s)))$ if $s>u$ and zero otherwise, with $\ell$ from \DHLdef{def:additive_test_logarithm_bound}.
\end{definition}

\begin{definition}[Quadratic bound]\label{def:factor_count_weights_quadratic_bound}
Sum over the cells of \DHLdef{def:factor_count_weights_mesh_and_mass} and the bins of \DHLdef{def:factor_count_weights_two_entries} to define
\[
 F_n(v):=\sum_a m_a L_a(v)^2+\sum_j m_j^{(2)}x_{1j}^2+10^{-8}\|v\|^2.
\]
\end{definition}

\begin{lemma}[Bound on the composite mass]\label{lem:factor_count_weights_bound_on_composite_mass}
For every $v$ we have $1\le\|T_v\|_{[1]}^2\le1+F_n(v)$.
\end{lemma}
\begin{proof}
At order two with smaller entry $y$ we need only $d<y<t$. There the empty set and the singleton give $1-(1-x_{1j})=x_{1j}$. Integrating $1/(y(1-y))$ from $u$ to $s$ gives the logarithm bounded by $m_j^{(2)}$ by \DLT{additive_test_two_factor_integral}.

At higher orders use \DLT{factor_count_weights_cancellation_of_unmarked_entry}. A contributing list has $a_1+1>Dd$ and $2L<2Dt$. The lower bounds of opposite sides sum to at least $D-\lfloor p/2\rfloor>2Dt$, so exactly one side belongs to $\mathcal A$ by the argument of \DLT{parity_tests_choice_of_side}. All entries are marked and every $D$ is a multiple of $100$. Hence the test equals $L_a(v)$ on the contributing part, even for an entry whose cell meets the cut at $d$. On the rest its square is zero. Every $a_i$ is positive, so the slice volume and the product minimum in \DLT{parity_tests_cell_integral} bound the full cell mass by $m_a$. Apply that bound before summing the squares, then add the nonnegative last term and the atom of mass one.
\end{proof}

\begin{definition}[Minimizing vector]\label{def:factor_count_weights_minimizing_vector}
Write $10^{15}F_n(v)=a+2b^\top v+v^\top Mv$. Define $v_n:=-M^{-1}b$, $u_n:=\lceil(a+b^\top v_n)/10^3\rceil$ and $\nu_n^{\rm c}:=1+10^{-12}u_n$.
\end{definition}

\begin{lemma}[Minimization]\label{lem:factor_count_weights_minimization}
The unique minimizer is $v_n$, and $\|T_{v_n}\|_{[1]}^2\le\nu_n^{\rm c}$.
\end{lemma}
\begin{proof}
Each squared affine term adds a positive semidefinite matrix. The last term gives $M\ge10^7\mathrm{Id}$. Completing the square gives $10^{15}F_n(v)=a+b^\top v_n+(v-v_n)^\top M(v-v_n)$. Apply \DLT{factor_count_weights_bound_on_composite_mass} and round upwards.
\end{proof}

\begin{lemma}[Evaluation at the middle positions]\label{lem:factor_count_weights_evaluation_at_middle_positions}
The sums of $u_n$ on $121$ through $200$ and $201$ through $260$ are $27300710202062$ and $23686938762003$, respectively.
\end{lemma}
\begin{proof}
For each $p$ form all nondecreasing prefixes $a_i\ge\lfloor68387D/800000\rfloor$ with $(p-i+1)a_i<D-\sum_{l<i}a_l$. Complete the last coordinate by $a_p=D-j-\sum_{l<p}a_l$ for $1\le j<p$, omitting $a_p<a_{p-1}$. Test each complementary pair as in \DLT{parity_test_shift_improvements}. Keep $h_0:=\max(2L,D-1-a_1)<2Dt_{260}$. The small sides are fixed by the two lower bounds for every position for which $h_0<2Dt_n$.

For each chosen side add $(-1)^{|A|}$ to the constant, its negative to the coordinate $x_{k j_l}$ for each entry and, for $k=2$, the same sign as the constant to $b_{j_1}$. This gives a column $c$ with $L_a(v)=c^\top(1,v)$. Accumulate $10^{15}m_a cc^\top$ at the first $n\ge121$ with $h_0<2Dt_n$, then take cumulative sums. The numbers of admitted cells at $260$ in increasing order are
\[
1030287,\quad2113905,\quad1584731,\quad65920,\quad3655,\quad767,\quad318,\quad38,\quad12.
\]
Add $10^{15}m_j^{(2)}$ to the corresponding diagonal and $10^7$ to all nonconstant diagonals. The first diagonal entry is $a$ and the rest of the first column is $b$. Eliminate the nonconstant coordinates by subtracting $M_{ij}M_{jl}/M_{jj}$ from each remaining entry $(i,l)$ at pivot $j$, using the full current matrix including the constant. All these pivots are positive by \DLT{factor_count_weights_minimization}. The last entry is $a+b^\top v_n$. For instance,
\[
\begin{array}{r|r|r}
 n&a&u_n\\ \hline
 121&966121289158668&314285878217\\
 200&1257168210616772&370431625995\\
 260&1566272857871260&421232332072
\end{array}
\]
Divide the last entry by $1000$ and round up separately at every position before summing. Equivalently, at a rational vector $y$, the minimum lies between $F_n(y)-10^{-22}\|My+b\|^2$ and $F_n(y)$ by $M\ge10^7\mathrm{Id}$.
\end{proof}

\begin{definition}[Reciprocal gains]\label{def:factor_count_weights_reciprocal_gains}
For $121\le n\le260$ put $k_n:=\lfloor10^{12}(1/\nu_n^{\rm c}-1/\nu_n^*)\rfloor$ with the list of \DHLdef{def:additive_test_joined_list}. Elsewhere keep that list and put $k_n:=0$.
\end{definition}

\begin{lemma}[Strict gains]\label{lem:factor_count_weights_strict_gains}
On $121\le n\le260$ the minimum $k_n$ is $1537576636$ and the sum is $320956375326$.
\end{lemma}
\begin{proof}
Minimize $[1+H]_{27}^+$ over the pairs of \DHLdef{def:additive_test_weights_on_individual_factors} at each position. In units of $10^{-27}$ the sums over the two consecutive ranges of \DLT{factor_count_weights_evaluation_at_middle_positions} are
\[
107575082657056656500120487500,\qquad84018372372556175021725295000.
\]
These are the sums in \DLT{additive_test_improved_norm_bounds}. Since the pure test is available at the endpoint $\lambda=0$, each pure minimum is at least the corresponding chosen ceiling. Equality of sums gives equality term by term. For each integer $v=10^{27}\nu_n^*$ take the floor of $10^{24}/(10^{12}+u_n)-10^{39}/v$. The two sums are $151634106641$ and $169322268685$, with the stated minimum over both ranges.
\end{proof}

\subsection{The gain at the fixed exterior charge}\label{subsec:fixed_exterior_charge}

\begin{definition}[Two exact recoveries]\label{def:fixed_exterior_charge_two_exact_recoveries}
Use \DHLdef{def:terminal_payments_exact_recoveries} with $g_a^*$ for the exact sum at $\nu_n^*$ and $g_a^{\rm c}$ for the sum using $\nu_n^{\rm c}$ on $121\le n\le260$. Keep $A^{\rm a}$ and all row data of \DHLdef{def:additive_weight_finite_score}.
\end{definition}

\begin{definition}[Denominator bounds]\label{def:fixed_exterior_charge_denominator_bounds}
In \DHLdef{def:terminal_payments_four_earlier_positions} use the fourteen pairs $(m,b_m)$ in the proof of Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison}. Denote the resulting function by $R_a(x)$.
\end{definition}

\begin{lemma}[Bounds along the comparison]\label{lem:fixed_exterior_charge_bounds_along_comparison}
Writing $g_a$ for the rounded sum of \DLT{additive_weight_payments}, we have $g_a\le g_a^*\le g_a^{\rm c}<U$ and $1<D(g_a^{\rm c})\le D(g_a^*)\le R_a(\sigma)$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:additive_weight_payments} and~\ref{lem:factor_count_weights_strict_gains}. The prime value one implies $g_a^{\rm c}<U$ by the last negative endpoint in the telescoping sum of \DLT{terminal_payments_increment_in_row}. The formula for $D$ gives all but the last inequality.

Use the positions and caps
\[
\begin{array}{c|rrrrrrr}
 m&12&26&47&61&80&100&120\\
 1000b_m&1148&1167&1200&1235&1281&1304&1317\\ \hline
 m&157&200&260&310&360&414&552\\
 1000b_m&1342&1376&1428&1560&1600&1640&2000
\end{array}
\]
To check $\nu_n^*\le b_m$ through each $m$, use the increase of $\nu_n^{\rm a}$ in \DLT{additive_test_improved_norm_bounds} through $414$. For $m=12,26,47,61,80$ the integers $v_m^\circ$ from \DHLdef{def:pair_floors_ceilings} are
\[
 1147431299,\quad1166613617,\quad1199584118,\quad1234917202,\quad1280760868.
\]
After division by $10^9$ these integers bound the listed endpoint as in \DLT{terminal_payments_upper_bound_for_denominator}. For the next five columns minimize the pure additive bound as in \DLT{factor_count_weights_strict_gains}. For the following three use the pure parity candidate of \DHLdef{def:parity_tests_candidates}. Rounding each up at three places gives
\[
\begin{array}{c|rrrrrrrr}
 m&100&120&157&200&260&310&360&414\\ \hline
 &1.304&1.317&1.342&1.376&1.428&1.557&1.600&1.640
\end{array}
\]
Above $414$ use \DLT{additive_test_all_positions} and $e<1$ in \DHLdef{def:parity_tests_composite_ceilings} to obtain the bound two.

Apply the summation by parts in \DLT{terminal_payments_upper_bound_for_denominator} with this increasing sequence of caps. The coefficients $c_m-c'_m$ are nonnegative and sum to $c_{12}=1/b_{12}-z$. Thus $R_a(x)$ is concave and greater than one for $x\ge0$, and bounds $D(g_a^*)$ at $x=\sigma$.
\end{proof}

\begin{definition}[Terms at zero excess price]\label{def:fixed_exterior_charge_terms_at_zero_excess_price}
Use Definitions~\ref{def:terminal_payments_terms_in_gain}--\ref{def:terminal_payments_coefficients_of_tangent_plane} for $121\le n\le260$ with $Q_n>Q_{n-1}$. Use the new $k_n,R_a$, take $\pi=0$ and replace $c_{61}$ by $c_{12}$. Write $Z_{an},I_{an},J_{an},G_j$ for these values.
\end{definition}

\begin{lemma}[Lower bound at the original prices]\label{lem:fixed_exterior_charge_lower_bound_at_original_prices}
We have $\sum_a(E(g_a^{\rm c})-E(g_a))\ge\sum_{a,n}Z_{an}-\sum_j\sigma_jG_j$.
\end{lemma}
\begin{proof}
For each row apply the difference identity of \DLT{terminal_payments_increment_in_row} to $g_a^*,g_a^{\rm c}$, using $E(g_a^*)\ge E(g_a)$. By Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison} both denominator factors are bounded above by $R_a(\sigma)$. The added reciprocal coefficients are at least $10^{-12}k_n$. All positions here exceed two, so the increments divided by $z^2U^2$ are $1/X_{n-1}-1/X_n$ with no initial term. In the second reciprocal replace $X_n$ by $Q_n+B_{n-1}(\sigma)\le X_n$. This gives the lower sum of \DLT{terminal_payments_positive_lower_sum} on the indicated range.

For each summand apply the tangent inequality in the proof of \DLT{terminal_payments_one_bound_for_all_prices} at $(R,Q_{n-1},Q_n)$ with $R:=10^{-24}\lceil10^{24}R_a(0)\rceil$. The derivative of $R_a$ at zero in coordinate $j$ is $c_{12}q_j\mathbf1_{j\in A_a}/H^2$. The other two derivatives both use $q_j\mathbf1_{j\in\widetilde S_{a,n-1}}$. Keeping the linear terms before bounding their sum gives the assertion.
\end{proof}

\begin{definition}[Rounded sums]\label{def:fixed_exterior_charge_rounded_sums}
Define $Z_*:=\sum_{a,n}\lfloor10^{28}Z_{an}\rfloor$. In $G_j$ replace each $I_{an},J_{an}$ by $10^{-40}(1+\lfloor10^{40}u\rfloor)$ for the respective $u$. Round the resulting sum upwards at $28$ places to obtain $h_j$.
\end{definition}

\begin{lemma}[The linear terms]\label{lem:fixed_exterior_charge_linear_terms}
We have $Z_*=144872041219247218383797$ and $10^{28}\sum_j h_j=521649517857919081750643$.
\end{lemma}
\begin{proof}
Use the two suffix sums of \DLT{terminal_payments_evaluation_of_lower_sum}. Here $Y(0)=H$ and $B_n(0)=0$. Start each suffix for $Q_n$ at $\max(5646,i-n)$, including at the fourteen positions of Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison}. For $Q_n>Q_{n-1}$ take the floor of
\[
 10^{16}d'_a k_n(Q_n-Q_{n-1})/(R^2Q_{n-1}Q_n).
\]
The counts and sums on $121$ through $200$ and $201$ through $260$ are respectively
\[
 (437767,92260525847644859172674),\qquad(307087,52611515371602359211123).
\]
For the slopes use $Z_{an}$ before the floor. At $i$ enter $1+\lfloor10^{40}I_{an}\rfloor$ and at $i-n+1$ enter $1+\lfloor10^{40}J_{an}\rfloor$ in a second array. Sum from smaller indices through $b_{jr}$ and $\widetilde f_{jr}$, respectively. Add the two sums over all groups, multiply by $10^{-12}q_j$ and take the ceiling. This gives $10^{28}h_j$, with maximum $32603299822604253484971$ at $938$ and the stated total.
\end{proof}

\begin{definition}[Four charge coefficients]\label{def:four_fixed_exterior_charge_coefficients}
Use the four integer sums $C_{jd}$ in the calculation of $\widehat C_1^{\rm p}$ in \DLT{parity_tests_recomputed_charges}, before the thirteen changes and before multiplying by the prices. Define $a_{jd}:=10^{-54}q_j C_{jd}$ and $t_{jd}:=s_{jd}/s_{j0}$ for $0\le d\le3$.
\end{definition}

\begin{definition}[Allocation to the slopes]\label{def:fixed_exterior_charge_allocation_to_slopes}
Define $\lambda:=7/500$, $\xi:=39/10^9$ and $u_j:=[(h_j-\xi)_+/\lambda]_{68}^+$. Put $a'_{j0}:=a_{j0}-u_j$ and $a'_{jd}:=a_{jd}$ for $d>0$.
\end{definition}

\begin{lemma}[Controlling all excess prices]\label{lem:fixed_exterior_charge_controlling_all_excess_prices}
If all $a'_{j0}\ge0$, then $\sum_j\sigma_jG_j\le\xi T+\lambda(\widehat C_1^{\rm p}-\sum_j(u_j+(\sum_d\sqrt{a'_{jd}})^2))$.
\end{lemma}
\begin{proof}
Here $T$ is the price sum of \DLT{terminal_payments_price_sum}. We have $t_{j0}=1$ and $\sum_d t_{jd}=F_j=1+\sigma_j$. The price vector and the lengths are identical before and after the thirteen changes by \DHLdef{def:additive_test_exterior_indices_at_full_cutoff}. Hence we may bound a function of the prices by their charge before the changes. By upward rounding in \DLT{parity_tests_recomputed_charges} and Cauchy--Schwarz,
\[
\begin{aligned}
 \widehat C_1^{\rm p}&\ge\sum_j F_j\sum_d a_{jd}/t_{jd}\\
 &=\sum_j (F_j u_j+F_j\sum_d a'_{jd}/t_{jd})\\
 &\ge\sum_j ((1+\sigma_j)u_j+(\sum_d\sqrt{a'_{jd}})^2).
\end{aligned}
\]
The equality separates the primary term. The last inequality pairs $\sqrt{t_{jd}}$ with $\sqrt{a'_{jd}/t_{jd}}$ for each $j$. Since $G_j\le h_j\le\xi+\lambda u_j$, multiply the resulting bound on $\sum_j\sigma_j u_j$ by $\lambda$ and add $\xi T$.
\end{proof}

\begin{lemma}[Size of the price deduction]\label{lem:fixed_exterior_charge_size_of_price_deduction}
We have $a'_{j0}\ge0$ for all $j$ and $10^{28}\sum_j\sigma_jG_j\le9565105874141329512771$.
\end{lemma}
\begin{proof}
Take $E_{j13}$ from \DHLdef{def:primary_divisor_integers} and the other sums from \DLT{parity_tests_recomputed_charges}. Multiply each by the integer $10^{14}q_j$ of \DHLdef{def:lengths_for_parity_tests} to obtain $10^{68}a_{jd}$. Subtract $10^{68}u_j$ in the primary column only. Of the $938$ deductions, $394$ are positive. The maximum of $\lceil10^{28}(h_j-\lambda a_{j0})\rceil$ is $386796279451096677975$ at $450$, below $10^{28}\xi=390000000000000000000$. The available amounts are multiples of $10^{-68}$, so rounding $u_j$ up preserves nonnegativity of $a'_{j0}$.

For each resulting integer take the largest integer $r_{jd}$ with $r_{jd}^2\le10^{68}a'_{jd}$. Sum before dividing to obtain
\[
 H_*:=\lfloor10^{-34}\sum_j(10^{68}u_j+(\sum_d r_{jd})^2)\rfloor
 =61248774234378200529672087108074.
\]
Thus the subtracted sum in Lemma~\ref{lem:fixed_exterior_charge_controlling_all_excess_prices} is at least $10^{-34}H_*$. Use $T=9.0294494394591525$ and $10^{24}\widehat C_1^{\rm p}<6168046141957479053237$ by \DLT{parity_tests_recomputed_charges}. Taking the ceiling of $10^{28}$ times the resulting bound gives the claimed integer.
\end{proof}

\begin{definition}[Finite score]\label{def:fixed_exterior_charge_finite_score}
Define $\Gamma_{\rm c}:=135306935345105888871026$, $P^{\rm c}:=P^{\rm a}+10^{-28}\Gamma_{\rm c}$ and $L^{\rm c}:=G'-P^{\rm c}$.
\end{definition}

\begin{lemma}[Score and ratio]\label{lem:fixed_exterior_charge_score_and_ratio}
For $q:=4995083750244458702$, $q<10^{20}(L^{\rm c}/B'-1)<q+1$ and $P^{\rm c}>.9987039507298018451361141721$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:fixed_exterior_charge_lower_bound_at_original_prices}, \ref{lem:fixed_exterior_charge_linear_terms} and~\ref{lem:fixed_exterior_charge_size_of_price_deduction},
\[
 \begin{aligned}
 10^{28}\sum_a(E(g_a^{\rm c})-E(g_a))&\ge144872041219247218383797-9565105874141329512771\\
 &=\Gamma_{\rm c}.
\end{aligned}
\]
In particular the new score is at most $A^{\rm a}+\sum_a E(g_a^{\rm c})$. The exterior adjustment enters only through $A^{\rm a}$. Subtract $\Gamma_{\rm c}$ from the lower deficit integer of \DLT{additive_test_finite_score_gain} to obtain
\[
 D_0:=12960492701981548638796795<10^{28}(1-P^{\rm c})<D_0+61484.
\]
This proves the score bound. For $b:=25946497296160978149240$ the two differences are
\[
\begin{aligned}
 10^{16}D_0-q(b+1)&=123133764836182854818,\\
 (q+1)b-10^{16}(D_0+61484)&=25203528447574550835720.
\end{aligned}
\]
Both are positive. Apply $b<10^{24}B'<b+1$ from Lemma~\ref{lem:radial_masses_budget} to $L^{\rm c}-B'=1-P^{\rm c}$.
\end{proof}

\begin{definition}[Signed comparison]\label{def:fixed_exterior_charge_signed_comparison}
In \DHLdef{def:additive_weight_signed_form} use $g_a^{\rm c}$ and the tests $T_{v_n}$ with ceilings $\nu_n^{\rm c}$ at $121\le n\le260$, leaving the other tests unchanged. Write $\mathcal Q^{\rm c},\mathcal R^{\rm c},Z^{\rm c}$ for the form, remainder and sum of images.
\end{definition}

\begin{lemma}[Signed square with the revised weights]\label{lem:fixed_exterior_charge_signed_square_with_weights}
For all $W$ we have $\mathcal Q^{\rm c}(W)\ge P^{\rm c}+\mathcal R^{\rm c}(W)+\|W-Z^{\rm c}\|^2$.
\end{lemma}
\begin{proof}
Use \DLT{factor_count_weights_products_in_one_variable} at the changed positions and the representatives of \DLT{additive_weight_signed_square} elsewhere. Each new image $\tau$ has $\|\tau\|^2\le\nu_n^{\rm c}$ by \DLT{factor_count_weights_minimization}. Thus at $z=z'_a$ the expansion of \DHLdef{def:restricted_multipliers_local_directions} gives
\[
 2h_{an}-\|w_{an}\|^2=2/(z^2\nu_n^{\rm c})-\|\tau\|^2/(z^2(\nu_n^{\rm c})^2)-1/z
 \ge (1/\nu_n^{\rm c}-z)/z^2.
\]
The increment spaces in \DLT{short_group_projection_orthogonality_within_row} are unchanged. Use their orthogonality within each row and take $\xi_a:=U\sqrt{d'_a}/(U(1+U)-g_a^{\rm c})$, whose denominator is positive by Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison}. The square expansion in Lemma~\ref{lem:restricted_multipliers_signed_square} gives the constant $A^{\rm a}+\sum_a E(g_a^{\rm c})$ with every cross product between rows retained in $\mathcal R^{\rm c}(W)$. Apply Lemma~\ref{lem:fixed_exterior_charge_score_and_ratio}. The one-variable products do not evaluate the corresponding shifted products.
\end{proof}

\begin{definition}[Ranges and bins]\label{def:independent_pair_ranges_and_bins}
Keep $t,d,I$ of \DHLdef{def:parity_tests_on_retained_lists}. Put $[y]_b:=\lfloor by\rfloor$. In the ranges $2$ to $102$, $103$ to $260$ and $261$ to $366$ take $(R,B,K,P_0)$ in order as $(400,100,3,7)$, $(200,100,5,11)$ and $(50,50,9,15)$.
\end{definition}

\begin{definition}[Independent pair coefficients]\label{def:independent_pair_coefficients}
For $\sigma\in\mathbb R$ and a sublist $A$ mark the entries above $d$, writing them as $y_1\le\cdots\le y_k$. Set $w(A):=\sigma$ for $k=0$, $w(A):=\sigma-X_{[y_1]_R}$ for $k=1$ and $w(A):=\sigma+Y_{[y_1]_B,[y_2]_B}$ for $k=2$. Use a separate real coefficient for each ordered bin pair with first index at most the second.
\end{definition}

\begin{definition}[Larger sublists]\label{def:independent_pair_larger_sublists}
For $3\le k\le K$ set $w(A):=\sigma-\sum_{i=1}^k Z_{k,[y_i]_B}$ and for $k>K$ set $w(A):=\sigma$. Write $v:=(X,Y,Z)$, $z:=(\sigma,v)$, with bin indices from zero up to one less than the bin count. Define $T_z:=I\sum_{\alpha_A<t}(-1)^{|A|}w(A)$.
\end{definition}

\begin{lemma}[Support of the new tests]\label{lem:independent_pair_support_of_tests}
The prime value is $\sigma$. On composites $T_z$ vanishes unless $\alpha_1>d$ and $p\le7,11,20$ in the three respective ranges.
\end{lemma}
\begin{proof}
The empty set alone contributes at the atom. On $I=1$, toggling a coordinate of size at most $d$ preserves the collection of small subsets by \DLT{additive_test_removal_of_small_factors}. It preserves the marked sublist, so opposite signs cancel. The minima of $d$ in the three ranges are attained at $102,260,366$. They exceed $.131,.085,.048$ respectively by \DHLdef{def:all_integer_shifts}. Their products with $8,12,21$ respectively exceed one. Also $(K+1)d>t$ in each range. Thus no small subset can contain more than $K$ marked entries.
\end{proof}

\begin{definition}[Integer pair weights]\label{def:independent_integer_pair_weights}
Let $T_z[m]$ be the test of \DHLdef{def:factor_count_weights_integer_test} with $w$ in place of $w_v$. Through $102$ pair $(1-\sigma)\Phi_n[m]+T_z[m]$ with $(1-\sigma)\Phi_n+T_z$. At later shifts take $\sigma:=1$ and pair $T_z[m]$ with $T_z$.
\end{definition}

\begin{lemma}[Products in one variable]\label{lem:independent_pair_products_in_one_variable}
The pairs of \DHLdef{def:independent_integer_pair_weights} for fixed coefficients can be adjoined simultaneously in \DLT{additive_test_one_variable_products}.
\end{lemma}
\begin{proof}
At every new position $t<.48$, so $m^t\le Y_x<m^{1-t}$ for large $x$ in \DHLdef{def:additive_test_divisor_coefficients}. On $I=1$ this selects exactly the small subsets from one occurrence of each distinct prime. A prime $q\le x^d$ dividing $m$ has $\log_m q\le d$ and is unmarked in base $x$. Toggling it cancels the divisor sum even for a repeated prime. Otherwise the number of factors is at most $(1+h_x)/d$ and the sum is bounded in terms of the fixed coefficients. The reciprocal square bound of \DLT{additive_test_one_variable_products} removes repetitions at cost $o(1)$.

The new cuts for a marked factor are $d$ and the multiples of $1/R$ and $1/B$. Away from strips of width $2h_x$ about these cuts, changing the base preserves all indices. The strip estimate in \DLT{factor_count_weights_products_in_one_variable} applies to each of these finitely many cuts, since $d>.048$. At the atom both values equal $\sigma$. The compact integration of Lemma~\ref{lem:ordered_slices_local_mixed_averages} therefore gives all products, including the cross products with $\Phi_n$ from Lemma~\ref{lem:restricted_multipliers_support_of_deduction}. Linearity gives the claimed pairs.
\end{proof}

\begin{definition}[Cell sizes for the pair weights]\label{def:independent_pair_weight_cell_sizes}
Use \DHLdef{def:factor_count_weights_mesh_and_mass} through order $P_0$. In the first range use $D:=4000,1200,800,400,400$ in order. In the second use $4000,1000,600,400$ then $200$. In the third use $4000,1000,600,300$, then $200$ through order eleven and $150$ thereafter.
\end{definition}

\begin{definition}[Quadratic for the divisor sum]\label{def:independent_pair_divisor_quadratic}
Define $F(z)$ by \DHLdef{def:factor_count_weights_quadratic_bound} with the new mesh, $w$ evaluated with every entry marked at $a_i/D$, and $X_j$ replacing $x_{1j}$. Replace $100$ by $R$ in \DHLdef{def:factor_count_weights_two_entries}. The penalty is $10^{-8}\|v\|^2$, excluding $\sigma$.
\end{definition}

\begin{lemma}[Mass through the last mesh]\label{lem:independent_pair_final_mesh_mass}
For all $z$ we have $\sum_{p=2}^{P_0}\int T_z^2\,\mathrm d\mu_p\le F(z)-10^{-8}\|v\|^2$.
\end{lemma}
\begin{proof}
On a two-factor list with smaller entry $y$ the value on $d<y<t$ is $\sigma-(\sigma-X_{[y]_R})=X_{[y]_R}$ and it vanishes elsewhere. Integrate on the intersected bins as in \DLT{factor_count_weights_bound_on_composite_mass}. For $p\ge3$ the mesh satisfies $Dd>\lfloor p/2\rfloor$ even for $p=15$, since $150\cdot.048>7$. Thus the lower bounds of opposite sides sum to more than $2Dt$ by \DLT{parity_tests_choice_of_side}. Use $a_1+1>Dd$ for both parities. On the contributing part all entries are marked by Lemma~\ref{lem:independent_pair_support_of_tests}. Both $B$ and $R$ divide $D$, so the cell indices are constant even if the cell meets the cut at $d$. Hence $L_a(z)$ computed as in \DHLdef{def:factor_count_weights_cell_value} gives the value throughout this part. Bound its mass by the full cell bound $m_a$ of \DHLdef{def:factor_count_weights_mesh_and_mass} using \DLT{parity_tests_cell_integral}. This proves the claim before adding the penalty.
\end{proof}

\begin{definition}[Common intervals through shift $102$]\label{def:independent_pair_common_intervals}
For $2\le n\le102$ put $D_*:=4000$, $u:=\lfloor D_*t\rfloor$, $b:=\lceil D_*d\rceil$ and $N:=10^{-9}v_n^{\rm f}-1$ from \DLT{block_floors_remaining_shifts}. For two factors retain smaller index $b\le i<u$ with mass $[D_*/((i+1)(D_*-i))]_{15}^-$.
\end{definition}

\begin{definition}[Common triangles]\label{def:independent_pair_common_triangles}
For $b\le i\le j\le k$ with $D_*-i-j-k\in\{1,2\}$ put $r:=\min(k,D_*-1-k)$. Retain $\max(j,r)<u$ with mass $[D_*/(2m(i+1)(j+1)(k+1))]_{15}^-$, where $m$ is the product of the tie factorials.
\end{definition}

\begin{definition}[Common quadratic sums]\label{def:independent_pair_common_quadratic_sums}
Use the masses in Definitions~\ref{def:independent_pair_common_intervals} and~\ref{def:independent_pair_common_triangles} on the corresponding floor cells of mesh $D_*$. Denote the sums of $\Phi_n^2$, $\Phi_n T_z$ and $T_z^2$ against these masses by $H$, $C(z)$ and $J(z)$ respectively.
\end{definition}

\begin{lemma}[Common submeasure]\label{lem:independent_pair_common_submeasure}
These masses give a submeasure for all three products. In particular $H\le N$ and $J(z)\le F(z)-10^{-8}\|v\|^2$.
\end{lemma}
\begin{proof}
On a retained interval the smaller size lies above $d$ and below $t$ up to null boundaries. On a triangle the three smaller bipartition sums have floor indices $i,j,r$. Hence the same support condition holds. The test $\Phi_n$ of \DHLdef{def:restricted_multipliers} is constant there. Indeed the rough and partition cutoffs of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} are multiples of $1/D_*$ and the bipartition cut is at least $t$ by Lemma~\ref{lem:restricted_multipliers_support_of_deduction}. The three-block test uses only the three singleton sizes. The indices of $T_z$ are also constant. When $k<D_*/2$ the small sides besides the empty set are the three singletons. Otherwise they are the first two singletons and their union.

Bounding each factor in the density denominator by its upper endpoint gives the stated interval mass before rounding. For the triangles the coordinate area before ordering is $1/(2D_*^2)$ for either possible sum of fractional parts. Permutations within equal floor indices divide this area by $m$. Bounding the three factors by their upper endpoints gives the stated lower mass. In each cell scale the restricted measure by the ratio of this rounded mass to its true mass. This supplies a common positive submeasure even for a signed mixed product. Apply Lemmas~\ref{lem:block_floors_remaining_shifts} and~\ref{lem:independent_pair_final_mesh_mass} to the two squares, omitting the atom.
\end{proof}

\begin{definition}[Joint quadratic]\label{def:independent_pair_joint_quadratic}
For $2\le n\le102$ and $a:=2^i$, $-10\le i\le6$ integral, put
\[
 Q_i(z):=(1-\sigma)^2(N+a(N-H))+2(1-\sigma)C(z)+F(z)+(F(z)-J(z))/a+10^{-8}\sigma^2.
\]
\end{definition}

\begin{lemma}[Joint bound for signed coefficients]\label{lem:independent_pair_joint_bound_for_signed_coefficients}
The squared norm of $(1-\sigma)\Phi_n+T_z$ is at most $1+Q_i(z)$ for every real $z$. Its quadratic bound has matrix at least $10^{-8}\mathrm{Id}$.
\end{lemma}
\begin{proof}
The atom contributes exactly one. On the common submeasure keep the exact square. On the complementary composite measure use $2xy\le ax^2+y^2/a$ with $x:=(1-\sigma)\Phi_n$ and $y:=T_z$. The resulting upper bound on the composite integral is
\[
\begin{aligned}
 &(1-\sigma)^2H+2(1-\sigma)C(z)+J(z)\\
 &\quad +(1+a)(1-\sigma)^2(N-H)+(1+1/a)(F(z)-J(z))\\
 &=Q_i(z)-10^{-8}\sigma^2,
\end{aligned}
\]
where the complementary bounds follow from Lemma~\ref{lem:independent_pair_common_submeasure} and the equality collects the three common terms. No order above seven occurs for $T_z$ by Lemma~\ref{lem:independent_pair_support_of_tests}. The first line is a sum of squares of affine functions with nonnegative weights. In the second line $N-H\ge0$ and $F-J$ dominates $10^{-8}\|v\|^2$ as a quadratic form. Adding the penalty on $\sigma$ proves the matrix bound.
\end{proof}

\begin{definition}[Choice at each position]\label{def:independent_pair_choice_at_each_position}
Through $102$ minimize each $Q_i$ over $z$, selecting the least $i$ giving the smallest upward rounding of the minimum at twelve places. For $103\le n\le366$ minimize $F(1,v)$ over $v$. Write $u_n$ for the ceiling of $10^{12}$ times the selected minimum.
\end{definition}

\begin{definition}[Higher orders]\label{def:independent_pair_higher_orders}
Through $260$ set $r_n:=0$. At $261\le n\le366$ put
\[
 r_n:=\lceil 25\cdot10^{12}\sum_{p=16}^{20}\frac{4^{p-1}(1-pd)_+^{p-1}}{p!(p-1)!d^p}\rceil.
\]
\end{definition}

\begin{lemma}[Rational evaluation]\label{lem:independent_pair_rational_evaluation}
Each minimizer exists, is unique for its quadratic and has rational entries. At $261\le n\le366$ its sublist coefficients satisfy $|w(A)|\le5$.
\end{lemma}
\begin{proof}
Write the polynomial as $q(y):=a_0+2b_0^\top y+y^\top My$. Lemma~\ref{lem:independent_pair_joint_bound_for_signed_coefficients} gives $M\ge10^{-8}\mathrm{Id}$ in the first range. The penalty in $F$ gives the same estimate in the other ranges. Thus $y_*:=-M^{-1}b_0$ is rational and is the unique minimizer by completing the square.

Here and below form the matrices as follows. Enumerate the nondecreasing floor indices of \DHLdef{def:two_parity_test_cells} with $a_1\ge\lfloor Dd\rfloor$. At step $i<p$ take $(p-i+1)a_i<D-\sum_{j<i}a_j$. Take $a_p:=D-j-\sum_{i<p}a_i$ for $1\le j<p$ and require $a_p\ge a_{p-1}$. Keep $\max(2L,D-1-a_1)<2Dt$ with $L$ from \DHLdef{def:parity_tests_admitted_cells}. For each small side add its sign to the coordinate for $\sigma$, add the opposite sign for a singleton or for each entry at $3\le k\le K$, and add the sign itself for a pair. If the resulting column is $c$, add $m_a cc^\top$ to the matrix of $F$. Add the two-factor masses on the singleton diagonal, then the penalty. The counts by order from three onwards at the three right endpoints are
\[
\begin{array}{r|rrrrr}
 n&3&4&5&6&7\\ \hline
 102&484635&415363&122569&200&85\\
 260&1030287&2113905&1584731&130713&3655\\
 366&1642267&6965995&20385379&3246732&773376\\ \hline
 n&8&9&10&11&12\\ \hline
 260&767&318&38&12&-\\
 366&440860&199041&85105&42985&9842
\end{array}
\]
At $366$ the last three counts are $6789,6808,14338$. To evaluate $M^{-1}b_0$ solve by rational elimination. At pivot $j$ subtract the pivot row times $M_{ij}/M_{jj}$ from each subsequent row, including the right side, and back substitute. All pivots are positive. At the last $106$ positions compare absolute entries with the following upper bounds in units of $10^{-2}$, taking the maximum within each class over all positions and bins. The bounds are
\[
\begin{array}{c|rrrrrrrrr}
 &X&Y&Z_3&Z_4&Z_5&Z_6&Z_7&Z_8&Z_9\\ \hline
 &85&111&74&57&52&53&31&22&19
\end{array}
\]
Equivalently, for any rational approximation $y$ put $r:=My+b_0$. The matrix bound gives $\|y-y_*\|\le10^8\|r\|$ and $0\le q(y)-q(y_*)\le10^8\|r\|^2$ by applying $M^{-1}$ to $r$. These inequalities allow the same comparisons by enclosing the solution. Since $\sigma=1$, each coefficient is bounded by one plus the entry bound times its multiplicity, which is one for $X$ and $Y$ and $k$ for $Z_k$. Each result is below five.
\end{proof}

\begin{definition}[New list of tests]\label{def:independent_pair_list_of_tests}
For $2\le n\le366$ take $T_n^{\rm j}$ from \DHLdef{def:independent_integer_pair_weights} at the minimizer of \DHLdef{def:independent_pair_choice_at_each_position}, with $\nu_n^{\rm j}:=1+10^{-12}(u_n+r_n)$. For $367\le n\le552$ take $(T_n^{\rm j},\nu_n^{\rm j}):=(T_n^*,\nu_n^*)$ of \DHLdef{def:additive_test_joined_list}.
\end{definition}

\begin{lemma}[Norm including the tail]\label{lem:independent_pair_norm_including_tail}
Every $T_n^{\rm j}$ has prime value one and $1\le\|T_n^{\rm j}\|_{[1]}^2\le\nu_n^{\rm j}$.
\end{lemma}
\begin{proof}
At the atom we have $1-\sigma+\sigma=1$ through $102$ and $\sigma=1$ thereafter by Lemma~\ref{lem:independent_pair_support_of_tests} for the new tests. Lemma~\ref{lem:independent_pair_joint_bound_for_signed_coefficients} applies through $102$. For $103$ to $260$ apply Lemmas~\ref{lem:independent_pair_support_of_tests} and~\ref{lem:independent_pair_final_mesh_mass}.
 At $261\le n\le366$ use Lemma~\ref{lem:independent_pair_final_mesh_mass} through order fifteen. For $16\le p\le20$ there are exactly $2^{p-1}$ small subsets on $I=1$, one from each complementary pair. By Lemma~\ref{lem:independent_pair_rational_evaluation} the square is at most $25\cdot4^{p-1}$. On its support the density is at most $d^{-p}$. Subtracting $d$ from every entry leaves an unordered simplex. Its coordinate volume is $(1-pd)_+^{p-1}/(p-1)!$. Sorting divides this by $p!$. Adding the resulting bounds costs at most $10^{-12}r_n$. Higher orders vanish. \DLT{additive_test_all_positions} applies at all unchanged shifts.
\end{proof}

\begin{lemma}[Joint evaluation through $102$]\label{lem:independent_pair_joint_evaluation}
The sum of $u_n$ through $102$ is $22132508920642$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:independent_pair_rational_evaluation} for $F$. Obtain $N$ from \DLT{block_floors_remaining_shifts}. In each retained cell of Definitions~\ref{def:independent_pair_common_intervals} and~\ref{def:independent_pair_common_triangles} compute $f:=\Phi_n$ by \DHLdef{def:restricted_multipliers}, using the first listed parent and the original row $100$ at the tie. An entry below its rough threshold gives zero. In the other cells evaluate the two-block weights at indices $i$ for two entries and $i,j,r$ for three, each divided by $40$ and floored. For the three-block weight test the cutoffs of \DHLdef{def:factorization_weights_two_and_three_blocks} at the interior point with equal fractional parts $(D_*-i-j-k)/3$. If the cut passes, use bins $\lfloor i/40\rfloor,\lfloor j/40\rfloor$. Subtract all applicable weights from one.

Write $X(i):=X_{\lfloor i/10\rfloor}$ and $Y(i,j):=Y_{\lfloor i/40\rfloor,\lfloor j/40\rfloor}$. On a two-factor cell set $l:=X(i)$. On a triangle the two alternatives of Lemma~\ref{lem:independent_pair_common_submeasure} give
\[
 l:=\begin{cases}
 -2\sigma+X(i)+X(j)+X(k)& k<2000,\\
 X(i)+X(j)+Y(i,j)& k\ge2000.
 \end{cases}
\]
Add the lower cell mass times $(f^2,fl,l^2)$ to $(H,C,J)$. For $z_0:=(1,0)$ the sums over the indicated shifts are
\[
\begin{array}{r|r|r}
 n&10^9\sum N&10^{25}\sum H\\ \hline
 2\text{--}61&10870500608&102474172925828520454520544\\
 62\text{--}102&11843011597&114770402904735123619778793\\ \hline
 n&10^{20}\sum C(z_0)&10^{15}\sum J(z_0)\\ \hline
 2\text{--}61&1062685273531917703526&42716727639515452\\
 62\text{--}102&1005551875267236592556&34475607891461672
\end{array}
\]
For each $i=-10,\ldots,6$ expand $Q_i$ and compute $\lceil10^{12}(a_0+b_0^\top y_*)\rceil$ in the notation of Lemma~\ref{lem:independent_pair_rational_evaluation}. Take the first minimum. The counts at $i=-8,\ldots,3$ in order are $5,2,16,30,10,7,7,9,5,7,0,3$, all others zero. The two sums are $10829828533006$ and $11302680387636$. Their sum gives the assertion.
\end{proof}

\begin{lemma}[Strict improvements at $365$ positions]\label{lem:independent_pair_strict_improvements}
Relative to \DHLdef{def:fixed_exterior_charge_two_exact_recoveries}, every squared norm ceiling from $2$ through $366$ decreases by at least $.000013769574$.
\end{lemma}
\begin{proof}
For $103\le n\le366$ set $\sigma:=1$ in the matrix for $F$ in Lemma~\ref{lem:independent_pair_rational_evaluation}. The first diagonal gives $a_0$ and the remaining first column gives $b_0$. Compute $u_n$ by the same upward rounding as in Lemma~\ref{lem:independent_pair_joint_evaluation}. For $r_n$ sum the five rational terms of \DHLdef{def:independent_pair_higher_orders} before rounding. This gives
\[
\begin{array}{r|rrr}
 n&\sum u_n&\sum r_n&\sum n(u_n+r_n)\\ \hline
103\text{--}120&5544494889142&0&618524588998547\\
121\text{--}200&27291382977594&0&4410189465103046\\
201\text{--}260&23672899932566&0&5471826963158521\\
261\text{--}300&20182592632140&15&5664975317746478\\
301\text{--}340&21467549767714&479141&6884335665985391\\
341\text{--}366&14696699696543&870469456&5197065456647822
\end{array}
\]
For example at $366$ the two integers are $577537105640$ and $193924045$. With Lemma~\ref{lem:independent_pair_joint_evaluation} this gives $\sum_{n=2}^{366}(u_n+r_n)=134988999764953$. For each $n$ subtract $10^{27}+10^{15}(u_n+r_n)$ from the previous ceiling in units of $10^{-27}$, using \DLT{factor_count_weights_evaluation_at_middle_positions} on $121$ through $260$ and \DLT{additive_test_all_positions} elsewhere. The minimum occurs at $26$ and is $13769574000000000000000$. Including the unchanged positions gives $\sum_{n=2}^{552}10^{27}\nu_n^{\rm j}=838776347691940971385390195441$.
\end{proof}

\begin{definition}[Score at the joint fit]\label{def:independent_pair_score_at_joint_fit}
Keep $A^{\rm a}$ and all the rows of \DHLdef{def:additive_weight_finite_score}. Put $K_{an}^{\rm j}:=(1/\nu_n^{\rm j}-z'_a)/(z'_a)^2$ in \DHLdef{def:short_group_projection_rounded_recovery} with $d'_a$. Denote the rounded recovery by $g_a^{\rm j}$ and the payment by $E_a^{\rm j}$. Put $P^{\rm j}:=A^{\rm a}+\sum_a E_a^{\rm j}$ and $L^{\rm j}:=G'-P^{\rm j}$.
\end{definition}

\begin{lemma}[Direct payments]\label{lem:independent_pair_direct_payments}
We have $0\le g_a^{\rm j}<.817U_a$ and $g_a^{\rm j}\le\sum_{n=2}^{552}K_{an}^{\rm j}\widetilde\Delta_{an}$ for every active row.
\end{lemma}
\begin{proof}
All coefficients are positive by Lemmas~\ref{lem:independent_pair_strict_improvements}, \ref{lem:factor_count_weights_strict_gains} and~\ref{lem:additive_weight_payments}. For $z:=z'_a$ take the same two suffix sums and outward roundings as in \DLT{payments_for_parity_tests}. Start with $w:=Y^-/(1-z)^2$. For each successive $n=2,\ldots,552$ add
\[
 [(1/\nu_n^{\rm j}-z)(w-U_a^2/X_n^-)_+]_{27}^-
\]
to the recovery and set $w:=U_a^2/X_n^+$. The exact differences are nonnegative by \DLT{short_group_projection_orthogonality_within_row}, so taking the positive part preserves a lower bound. Summing proves the comparison with the increments. In groups $0$ through $2$, $3$ through $5$ and $6$ through $7$, the respective ceilings of $10^8\max_a g_a^{\rm j}/U_a$ are $78996086,79862873,81691037$. This gives the strict bound and positive payment denominators.

For each group $r$ sum $s_r:=\sum_i\lfloor10^{28}E_{(i,r)}^{\rm j}\rfloor$ using the full recovery at each row. The results are
\[
\begin{array}{c|r|c|r}
 r&s_r&r&s_r\\ \hline
0&76385359848667247838334281&4&20505944024948248651028\\
1&1901404904389953011099819&5&299414364682834175059\\
2&1113178250467211924012987&6&229528525798939863681467\\
3&381104036248252005549829&7&22389227796550410015591
\end{array}
\]
Their sum is $80053770151757786135520061$. This computation uses the fixed prices directly. No earlier payment gain is added separately.
\end{proof}

\begin{lemma}[Score with independent pairs]\label{lem:score_with_independent_pairs}
We have $P^{\rm j}>.9987251597682710889119700061$ and $P^{\rm j}-P^{\rm c}>.00002120903846924377$.
\end{lemma}
\begin{proof}
Let $a_*:=990719782753095310298419$ as in \DLT{additive_test_base_for_joined_list}. Put
\[
 D_0:=10^{28}-10^4(a_*+4)-\sum_{r=0}^7s_r-11484
 =12748402317289110880238455,
\]
where the evaluation uses Lemma~\ref{lem:independent_pair_direct_payments}. The base interval and the $11484$ payment floors give $D_0<10^{28}(1-P^{\rm j})<D_0+61484$. Subtract the upper endpoint from $10^{28}$ for the score. Subtract it from the lower deficit endpoint of Lemma~\ref{lem:fixed_exterior_charge_score_and_ratio} to obtain $212090384692437758496856$ in units of $10^{-28}$ for the gain.
\end{proof}

\begin{lemma}[Ratio at the joint fit]\label{lem:independent_pair_ratio_at_joint_fit}
For $q:=4913342318146100488$ we have $q<10^{20}(L^{\rm j}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
For $b:=25946497296160978149240$ and $D_0$ from Lemma~\ref{lem:score_with_independent_pairs}, direct multiplication gives
\[
\begin{aligned}
 10^{20}D_0-10^4q(b+1)&=45856256852005530703920000,\\
 10^4(q+1)b-10^{20}(D_0+61484)&=207411182686422789783600000.
\end{aligned}
\]
Both are positive. Divide the deficit bounds by the budget using $b<10^{24}B'<b+1$ from Lemma~\ref{lem:radial_masses_budget}. The identity $L^{\rm j}-B'=1-P^{\rm j}$ gives the claim.
\end{proof}

\begin{definition}[Signed form at the joint fit]\label{def:independent_pair_signed_form_at_joint_fit}
In \DHLdef{def:additive_weight_signed_form} use $T_n^{\rm j}$, $\nu_n^{\rm j}$ and $g_a^{\rm j}$ at the same base $A^{\rm a}$. Write $\mathcal Q^{\rm j},\mathcal R^{\rm j},Z^{\rm j},T^{\rm j}$ for the form, remainder, sum of images and energy threshold.
\end{definition}

\begin{lemma}[Signed square at the joint fit]\label{lem:independent_pair_signed_square_at_joint_fit}
For all $W$, $\mathcal Q^{\rm j}(W)\ge P^{\rm j}+\mathcal R^{\rm j}(W)+\|W-Z^{\rm j}\|^2$ and $\mathcal Q^{\rm j}(W)-1=\|W\|^2-T^{\rm j}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:independent_pair_products_in_one_variable} at the changed positions and the representatives of \DLT{additive_weight_signed_square} elsewhere. At $z:=z'_a$, $\nu:=\nu_n^{\rm j}$ the new image $\tau$ satisfies
\[
 2h_{an}-\|w_{an}\|^2
 =2/(z^2\nu)-\|\tau\|^2/(z^2\nu^2)-1/z
 \ge K_{an}^{\rm j},
\]
where the first step expands \DHLdef{def:restricted_multipliers_local_directions} and the second follows from Lemma~\ref{lem:independent_pair_norm_including_tail}. Apply the orthogonality within rows of \DLT{short_group_projection_orthogonality_within_row} and the recovery bound of Lemma~\ref{lem:independent_pair_direct_payments} in the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_square}. This keeps every cross product between distinct rows in $\mathcal R^{\rm j}(W)$. \DLT{integer_shifts_exact_energy_difference} gives the identity.

At the new recoveries use $e_a$ of \DHLdef{def:integer_shifts_energy_at_joint_prices}. The $11484$ terms give
\[
 \sum_a\lfloor10^{28}e_a\rfloor=45469442991298737432050910.
\]
Add $10^{28}-10^4(a_*+4)$ to obtain $t_*:=138271615460345634447820910$. The same endpoint errors give $t_*<10^{28}T^{\rm j}<t_*+61484$. The shifted products and the signed remainder remain to be bounded for the prime comparison.
\end{proof}

\begin{definition}[Three blocks and independent pairs]\label{def:joint_tests_three_blocks_and_independent_pairs}
Put $(T_n^\diamond,\nu_n^\diamond):=(T_n^\triangle,\nu_n^\triangle)$ of \DHLdef{def:finite_score_bound_tests_and_ceilings}. For $2\le n\le120$ keep this pair as $(T_n^+,\nu_n^+)$. For $121\le n\le552$ put $(T_n^+,\nu_n^+):=(T_n^{\rm j},\nu_n^{\rm j})$ of \DHLdef{def:independent_pair_list_of_tests}.
\end{definition}

\begin{definition}[Common price columns]\label{def:joint_tests_common_price_columns}
Use \DHLdef{def:additive_weight_finite_score} for all rows and \DHLdef{def:additive_test_exterior_indices_at_full_cutoff} for the base. In both take the four columns $s'_{Jd}$ of \DHLdef{def:block_floors_prices_at_levels}. Put $S'_J:=\sum_{d=0}^3 s'_{Jd}$ and $F_J:=S'_J/s'_{J0}$.
\end{definition}

\begin{definition}[Payments at both lists]\label{def:joint_tests_payments_at_both_lists}
Use the formulas of Definitions~\ref{def:finite_score_bound_row_differences} and~\ref{def:finite_score_bound_recovery} with the rows and prices of \DHLdef{def:joint_tests_common_price_columns}. For $\eta\in\{\diamond,+\}$ use $\nu_n^\eta$ to define $g_a^\eta,E_a^\eta$. Put $P^\eta:=A^{\rm a}+\sum_a E_a^\eta$ and $L^\eta:=G'-P^\eta$.
\end{definition}

\begin{lemma}[The four charges at the common prices]\label{lem:joint_tests_four_charges_at_common_prices}
The sum of the four rounded charges has floor $6168044596898263051460$ in units of $10^{-24}$.
\end{lemma}
\begin{proof}
For each $J$ take the four integer interval sums in units of $10^{-54}$ of Lemmas~\ref{lem:parity_tests_recomputed_charges} and~\ref{lem:additive_test_base_for_joined_list}, including the thirteen changes on the first interval. Multiply each by $q_JS'_J/s'_{Jd}$ in its own column, round up and sum over $J$. Dividing each total by $10^{30}$ gives the four integer parts
\[
\begin{array}{rr}
6069899701609336867115&39630686204680708294\\
54346884563011715705&4167324521233760345.
\end{array}
\]
The sum of the four remainders is $1400336552650477132905698855492$. Thus one more unit enters the floor of the sum. For the same $938$ price vectors the two row inputs satisfy
\[
 \begin{aligned}
 \sum_J\lfloor10^{14}q_J F_J\rfloor&=296756052649125477822,\\
 \sum_J\lfloor10^{14}q_J/F_J\rfloor&=296528564263939374971,
 \end{aligned}
\]
by integer division before summation. These checks use the lengths of \DHLdef{def:lengths_for_parity_tests}. In particular $P^\diamond$ uses the tests of $P^\triangle$ with the common prices throughout.
\end{proof}

\begin{lemma}[Comparison on each row]\label{lem:joint_tests_comparison_on_each_row}
At every active row, $0\le g_a^\diamond\le g_a^+<U_a$ and $E_a^\diamond\le E_a^+$.
\end{lemma}
\begin{proof}
The two lists agree through $120$ and above $366$. On $121$ through $260$ compare first with the count weights by Lemma~\ref{lem:independent_pair_strict_improvements} and then with the additive weights by \DLT{factor_count_weights_strict_gains}. On $261$ through $366$ the first comparison suffices. Thus $1\le\nu_n^+\le\nu_n^\diamond$ by Lemmas~\ref{lem:finite_score_bound_mean_bounds} and~\ref{lem:independent_pair_norm_including_tail}. The increments $\delta_n$ are nonnegative by \DLT{short_group_projection_orthogonality_within_row}. Hence
\[
 g_a^+-g_a^\diamond=U_a^2\sum_{n=121}^{366}(1/\nu_n^+-1/\nu_n^\diamond)\delta_n\ge0,
\]
where the equality subtracts the recoveries at the same row and the inequality follows termwise. The upper bound in the proof of \DLT{finite_score_bound_payment} uses only $\nu_n\ge1$ and therefore applies to $g_a^+$. The expression $d'_a U_a g/((1+U_a)(U_a(1+U_a)-g))$ is increasing on $[0,U_a]$.
\end{proof}

\begin{definition}[Two directed sums]\label{def:joint_tests_two_directed_sums}
Write $[\cdot]_{50}^-$ and $[\cdot]_{50}^+$ for rounding down and up at $50$ decimal places. Form $Y^\pm,X_n^\pm$ at this precision by \DHLdef{def:finite_score_bound_directed_rounding} with $F_J$ of \DHLdef{def:joint_tests_common_price_columns}. Keep $U:=U_a$ and $z:=z'_a$ exact. Put $v_1^\pm:=Y^\pm/(1-z)^2$ and $v_n^\pm:=U^2/X_n^\mp$ for $n\ge2$.
\end{definition}

\begin{definition}[Change of set]\label{def:joint_tests_change_of_set}
Take $J_a$ to consist of $2$ and the $3\le n\le552$ for which $\widetilde S_{an}\ne\widetilde S_{a,n-1}$. At either list $\eta\in\{\diamond,+\}$ put
\[
 G_{a,\eta}^\pm:=\sum_{n\in J_a}[(1/\nu_n^\eta-z)(v_{n-1}^\pm-v_n^\mp)_+]_{50}^\pm.
\]
\end{definition}

\begin{lemma}[Enclosure of each recovery]\label{lem:joint_tests_enclosure_of_each_recovery}
For either list $G_{a,\eta}^-\le g_a^\eta\le G_{a,\eta}^+$.
\end{lemma}
\begin{proof}
The nonempty short set gives $X_n^->0$ as in \DLT{finite_score_tangent_bound}. The first endpoints encloses $U^2 I_1$ since $U=H/(1-z)$. For $n\ge2$ inversion reverses the order and gives $v_n^-\le U^2 I_n\le v_n^+$. Equal consecutive sets give zero difference for $n\ge3$. At the other indices opposite endpoints enclose $U^2\delta_n$. Taking the positive part is valid by nonnegativity. The multipliers are positive by the comparison of ceilings in \DLT{joint_tests_comparison_on_each_row} and the strict bound of \DLT{finite_score_bound_mean_bounds}. Round outwards and sum.
\end{proof}

\begin{lemma}[Payments for the two lists]\label{lem:joint_tests_payments_for_two_lists}
The sums of the payment floors at $28$ places for $\diamond$ and $+$ are $99634171708904386752980354$ and $99890032629570791530120988$, respectively.
\end{lemma}
\begin{proof}
For $n=2,\ldots,120$ compute $k$ by \DHLdef{def:initial_block_cuts}. In order from $420$ to $438$ the multiplicities are
\[
 1,7,7,6,7,7,7,7,7,7,7,7,7,7,7,6,7,7,1.
\]
Take these entries from \DHLdef{def:initial_block_tests_norm_bounds}. Their sum multiplied by $10^6$ is $131340087$. Adding the later ceilings from Definitions~\ref{def:additive_test_joined_list} and~\ref{def:independent_pair_list_of_tests} respectively gives
\[
\begin{aligned}
 10^{27}\sum_n\nu_n^\diamond&=824962465657017920885462127941,\\
 10^{27}\sum_n\nu_n^+&=823439430882156971385390195441.
\end{aligned}
\]
In each group $r=0,\ldots,7$ run $i$ from $5646$ through $\max_J b_{Jr}$. Sum $q_J$ and the rounded quotients $q_J/F_J$ over $b_{Jr}\ge i$. Sum the rounded products $q_JF_J$ over $\widetilde f_{Jr}\ge i-n$ by \DLT{integer_shifts_support}. For $n>2$ include an increment exactly when a value $\widetilde f_{Jr}=i-n$ occurs. For both signs form $g:=G_{a,\eta}^\pm$. The ceilings of $10^8\max g/U$ at the upper endpoints for either list are $90752235$ on groups zero through five and $91883310$ on the last two. Compute
\[
 \lfloor 10^{28}d'_a U g/((1+U)(U(1+U)-g))\rfloor.
\]
The two signs give equal integers on all $11484$ rows of each list. Lemmas~\ref{lem:joint_tests_comparison_on_each_row} and~\ref{lem:joint_tests_enclosure_of_each_recovery} therefore give the exact floors. For the three consecutive groups of indices $0$ to $2$, $3$ to $5$ and $6$ to $7$, summing at either endpoint gives
\[
\begin{array}{c|rr}
 r&\diamond&+\\ \hline
 0\text{--}2&98807994639219030118468834&99061295156659189875849998\\
 3\text{--}5&521216599355180828449150&523003984089178166850407\\
 6\text{--}7&304960470330175806062370&305733488822423487420583
\end{array}
\]
Summing the columns proves the claim.
\end{proof}

\begin{lemma}[Gain at unchanged prices]\label{lem:joint_tests_gain_at_unchanged_prices}
We have $P^+>1.0007087860160523894514300988$ and $P^+-P^\diamond>.0000255860920666404777129150$.
\end{lemma}
\begin{proof}
Put $a_*:=990719782753095310298419$ and $S_\eta:=\sum_a\lfloor10^{28}E_a^\eta\rfloor$. For $D_\eta:=10^4(a_*-1)+S_\eta-10^{28}$ we obtain
\[
 D_\eta<10^{28}(P^\eta-1)<D_\eta+61484,
\]
where the lower bound uses \DLT{additive_test_base_for_joined_list} at the charges of \DLT{joint_tests_four_charges_at_common_prices} and the payment floors, and the upper bound allows $50000$ for the base interval and $11484$ for the floors. \DLT{joint_tests_payments_for_two_lists} gives
\[
 \begin{aligned}
 D_\diamond&=6831999239857489737160354,\\
 D_+&=7087860160523894514300988.
 \end{aligned}
\]
The common base cancels in the gain. In units of $10^{-28}$ its lower endpoint is $S_+-S_\diamond-11484=255860920666404777129150$.
\end{proof}

\begin{lemma}[Direct ratios]\label{lem:joint_tests_direct_ratios}
For $q_\diamond:=2633110420213963362$ and $q_+:=2731721387908728753$ we have $q_\eta<10^{20}(1-L^\eta/B')<q_\eta+1$ for both lists.
\end{lemma}
\begin{proof}
Let $b:=25946497296160978149240$. Define $x_\eta:=10^{16}D_\eta-q_\eta(b+1)$ and $y_\eta:=(q_\eta+1)b-10^{16}(D_\eta+61484)$. Direct multiplication with the integers in \DLT{joint_tests_gain_at_unchanged_prices} gives
\[
\begin{array}{c|rr}
 \eta&x_\eta&y_\eta\\ \hline
 \diamond&15834235230759857891758&9494788954980906294120\\
 +&5230325121912978173527&20098600452860091246960
\end{array}
\]
All four integers are positive. The bounds on $P^\eta-1$ and $b<10^{24}B'<b+1$ from Lemma~\ref{lem:radial_masses_budget} give the claim since $1-L^\eta/B'=(P^\eta-1)/B'$.
\end{proof}

\begin{definition}[Signed form for the combined list]\label{def:joint_tests_signed_form_for_combined_list}
In \DHLdef{def:additive_weight_signed_form} use $T_n^+,\nu_n^+,g_a^+$. Denote the form, remainder and sum of images by $\mathcal Q^+,\mathcal R^+,Z^+$. Define $e_a^+$ as in \DHLdef{def:integer_shifts_energy_at_joint_prices} at $d'_a,g_a^+$ and put $T^+:=1-A^{\rm a}+\sum_a e_a^+$.
\end{definition}

\begin{lemma}[Combined square]\label{lem:joint_tests_combined_square}
For every $W$ we have $\mathcal Q^+(W)\ge P^++\mathcal R^+(W)+\|W-Z^+\|^2$ and $\mathcal Q^+(W)-1=\|W\|^2-T^+$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:initial_block_tests_local_products} supplies the new early representatives. On their support every size is at least $.124$. The additional cuts for the later representatives of Lemma~\ref{lem:independent_pair_products_in_one_variable} are finite in number on this compact set. Removing their boundary strips and applying Lemma~\ref{lem:ordered_slices_local_mixed_averages} on each remaining piece gives all mixed products in one variable, including the common prime atom.

At each position the norm bound of \DLT{finite_score_bound_mean_bounds} or~\ref{lem:independent_pair_norm_including_tail} gives $2h_{an}-\|w_{an}\|^2\ge(1/\nu_n^+-z)/z^2$ by the expansion in \DLT{finite_score_bound_signed_square}. Multiply by $z^2 U^2\delta_n$ and sum within the row. This gives $g_a^+$ exactly on the right. \DLT{joint_tests_comparison_on_each_row} permits the choice $\xi_a:=U\sqrt{d'_a}/(U(1+U)-g_a^+)$. Apply Lemma~\ref{lem:restricted_multipliers_signed_square} with the orthogonal increments of \DLT{short_group_projection_orthogonality_within_row}. The products between distinct rows remain in $\mathcal R^+$. The identity follows from the row calculation of \DLT{integer_shifts_exact_energy_difference}.

For the energy calculation evaluate
\[
 \lfloor10^{28}d'_a U g^2/((1+U)(U(1+U)-g)^2)\rfloor
\]
at the two endpoints in \DLT{joint_tests_enclosure_of_each_recovery} for $\eta=+$. The fraction increases with $g$ since $g/(U(1+U)-g)$ does. The floors agree in each row and sum to $77760139680418059045599535$. With $t_*:=170562312149464956061369535$, \DLT{additive_test_base_for_joined_list} gives $t_*<10^{28}T^+<t_*+61484$ after adding $1-A^{\rm a}$ at the same scale.
\end{proof}

\begin{definition}[Central block sizes]\label{def:joint_tests_central_block_sizes}
In \DHLdef{def:initial_block_tests_test} write $b_k:=1-2k/1000$ and $x_1\le x_2\le x_3$ for the sizes of the three blocks. The central bin has index $(33,33)$. For $a\in[.419,.444]$ call a subset with sum in $[a,1-a]$ a split.
\end{definition}

\begin{lemma}[Splitting the actual prime factors]\label{lem:joint_tests_splitting_actual_prime_factors}
On every retained three-block term, either $x_1<a-b_k$, the prime factors have a split, or the three blocks are primes with pair sums above $1-a$.
\end{lemma}
\begin{proof}
Suppose $x_1\ge a-b_k$ and there is no split. Every prime has size at least $b_k$. If one block is prime and a second is composite, select the prime block and one prime in the second. Each side then contains a whole block and at least one further prime. Both sides have mass at least $x_1+b_k\ge a$, a contradiction.

If all three blocks are composite, divide each into two nonempty pieces. The absolute difference within block $i$ is bounded by
\[
 x_i-2b_k\le1-2x_1-2b_k\le1-2a,
\]
where the first inequality uses the other two block sizes and the second uses $x_1\ge a-b_k$. Assign one piece to each side in turn, putting the heavier piece on the lighter side. The absolute difference changes from $D$ to $|D-d|$ at a pair of difference $d$, so it never exceeds $1-2a$. This gives a split.

Thus all blocks are prime. Each size is at most $1-2(a-b_k)<1-a$ since $2b_k<a$. Absence of a split puts each below $a$. The complementary pairs therefore have the required sums. All three sizes exceed $1-2a$ since $a-b_k\ge.259$.
\end{proof}

\begin{lemma}[Exact central decomposition]\label{lem:joint_tests_exact_central_decomposition}
For $420\le k\le438$ the central bin times the weight of \DHLdef{def:block_factorization_exterior_divisor_sum} uses three to six primes. Above three there is a split.
\end{lemma}
\begin{proof}
Here $.33\le x_1\le x_2\le x_3\le.34$ and $.33>.444-.124$. Each block contains at most two primes since $3b_k\ge.372$. Apply \DLT{joint_tests_splitting_actual_prime_factors}.

More explicitly, sum over ordered lists of $p$ distinct primes of product $m$ with $3\le p\le6$, dividing by $p!$. Impose the retained cuts on the list of normalized logarithms. Partition its indices into three unordered blocks of sizes one or two, retaining the central bin. Give each partition weight $10^{-5}c_{33,33}$. For the exterior factor sum over all subsets of the same indices of total size at most $.344$ with each size at most $.25$, multiplying by the sign and weight in \DHLdef{def:block_factorization_exterior_divisor_sum}. Such a subset has at most two indices since $3b_k>.344$. Each squarefree product occurs in $p!$ orders with the same partition and subset sums. The test vanishes on other products. This proves the formula. To make the split disjoint select the first qualifying subset in increasing binary order on the indices. The three-prime case has remainder zero. This is an identity of weights and leaves the shifted sums of the resulting terms to be estimated.
\end{proof}

\begin{definition}[Remainder of a central refinement]\label{def:joint_tests_remainder_of_central_refinement}
Use \DHLdef{def:finite_score_bound_refinement_of_support} in the central bin. Let $w$ be the sum of the parts of size at most $\lambda$. Put $w_*:=(3a-1)/2$.
\end{definition}

\begin{lemma}[Sharp remainder for three large parts]\label{lem:joint_tests_sharp_remainder_for_three_large_parts}
Among these refinements with three large parts, no split and all parts below $I$, the supremum of $w$ is $w_*$ at each of the five levels.
\end{lemma}
\begin{proof}
Each large part is below $I<a$. Adding small parts successively to it keeps the subtotal below $a$ since $a+\lambda=1-a$ and there is no split. Summing the three strict bounds gives $1+2w<3a$.

Conversely take $(x_1,x_2,x_3):=(.332,.333,.335)$. These block sizes have a nonzero coefficient at every listed level by \DLT{finite_score_bound_refinement_outside_old_ranges}. For $.13<w<w_*$ set $v:=(1-w)/3$. Split each block into $v$ and $x_i-v$ without marks. Then $.283<v<.291$ and $0<x_i-v<.052<\min(b_k,\lambda)$. Thus there is precisely one large part per block and $v<I$. Every subset containing at most one large part has sum at most $v+w<a$. Every other subset has complement of this type. This attains remainders arbitrarily close to $w_*$. The small pieces in this refinement are excluded from the prime lists of \DLT{joint_tests_splitting_actual_prime_factors}.
\end{proof}

\begin{definition}[Free choice of the exponent]\label{def:joint_tests_free_choice_of_exponent}
At the first target of \DHLdef{def:block_factorization_divisor_targets} keep $q$ in the interval of \DHLdef{def:block_factorization_exponent_ranges}. Evaluate \DHLdef{def:block_factorization_largest_exponent} at the remainder $w$ for any real $y$. Put $B_{\min}(q,w):=\inf_{y\in\mathbb R} B_0$.
\end{definition}

\begin{lemma}[Optimal exponent near the supremum]\label{lem:joint_tests_optimal_exponent_near_supremum}
At all five levels and $.1335\le w\le w_*$ we have $24B_{\min}(q,w)=23q+14w-14$, attained at $y=q/2$.
\end{lemma}
\begin{proof}
Throughout this range $.5305<q<.533$, $w<.149$ and $4w>q$. For arbitrary $y$ we have
\[
\begin{aligned}
 12B_0&\ge 12q-6-3y+2w+(2w-y)_++2w-k'-l'+(-l')_+\\
 &=12q-7+5w+(2w-y)_++(2y-q)_+\\
 &\ge12q-7+5w+2w-q/2,
\end{aligned}
\]
where the first step takes the larger of $2w-k'-l'$ and $2w-k'-2l'$ and maximizes over $\mathcal Z$, the second uses $k'+l'=1-3y-w$ and $l'=q-2y$, and the third uses $(2y-q)_+\ge y-q/2$ and $(2w-y)_+\ge2w-y$.

At $y=q/2$ we have $u'=q/2$, $l'=0$ and $k'=1-3q/2-w$. The larger choice of $v$ in \DHLdef{def:block_factorization_fourth_moment_powers} is $2w-q/4$. The maximum of $\mathcal D$ is $2w-k'$ since $k'\le q/6$ by $10q+6w\ge6$. Indeed $2w-y\le2w-k'$, the term $v+y/2-k'$ gives equality and $v+k'/2\le2w-k'$. This realizes the lower bound in the fourth moment term. Its excesses over the other two terms of \DHLdef{def:block_factorization_largest_exponent}, multiplied by $24$, are $10-13q+2w-12S$ and $10-13q-10w$. Both are positive since $S\le.27$. This proves equality.
\end{proof}

\begin{lemma}[Uniform obstruction on refined lists]\label{lem:joint_tests_uniform_obstruction_on_refined_lists}
Over the refinements of \DLT{joint_tests_sharp_remainder_for_three_large_parts} we have $\sup_w B_{\min}(q,w)>.00309333$ at every level.
\end{lemma}
\begin{proof}
Write $q_0:=.529906+Nh-2\cdot10^{-9}$. Substitution in $32\cdot10^{12}(23q_0+14w_*-14)$ gives in order
\[
 \begin{array}{rrr}
 2375678778000&4478897528000&6705835028000\\
 8476254528000&10638442028000.
 \end{array}
\]
Here $.1335<w_*$ at every level. By \DLT{joint_tests_sharp_remainder_for_three_large_parts} take $w$ tending to $w_*$ from below. Apply \DLT{joint_tests_optimal_exponent_near_supremum} and divide the smallest integer by $24\cdot32\cdot10^{12}$. The result exceeds $.00309333$. Thus varying $y$ alone cannot give a negative exponent on the enlarged range. The separate decomposition of \DLT{joint_tests_exact_central_decomposition} avoids these small pieces in the central bin.
\end{proof}

\subsection{Two selected primes and a sieve on the remaining factor}\label{subsec:selected_primes}

\begin{definition}[Pair region]\label{def:selected_primes_pair_region}
For $121\le n\le260$ take $t:=t_n$, $d:=1-2t$ and $I$ as in \DHLdef{def:parity_tests_on_retained_lists}. Take $c:=.38$ through $190$ and $.39$ thereafter. Define $b(x,y):=(98-100c-\lfloor100x\rfloor-\lfloor100y\rfloor)_+/100$.
\end{definition}

\begin{definition}[Pair correction]\label{def:selected_primes_pair_correction}
Let $D$ consist of $0<x,y<t$ with $1-x-y<t$ and $b(x,y)>0$. For each unordered pair of entries $(x,y)\in D$ sum $U_{b(x,y)}$ of \DHLdef{def:ordered_slices_subset_differences} on the remaining list. Write $X$ for the sum, without a cut by $I$.
\end{definition}

\begin{lemma}[Lengths of the factors]\label{lem:selected_primes_lengths_of_factors}
On $D$ we have $x,y>d$ and $0<b(x,y)\le1-x-y-c<d$. No two contributing pairs are disjoint.
\end{lemma}
\begin{proof}
The sum $x+y$ exceeds $1-t$ and each summand is below $t$. This gives the first assertion and precludes two disjoint pairs since $2(1-t)>1$. Rounding each size up to the next hundredth in the definition of $b$ gives the upper bound. Finally $t-c<d$ since $3t\le3t_{260}<1.38$. In particular a remaining entry always exists.
\end{proof}

\begin{definition}[Overlaps]\label{def:selected_primes_overlaps}
Write $b_{xy}:=b(x,y)$ and $D_2:=\{(x,y,z):(x,y),(x,z)\in D\}$. Define $D_3:=\{(x,y):(x,y,1-x-y)\in D_2\}$ and $D_4:=D_2\cap\{x+y+z<1\}$.
\end{definition}

\begin{lemma}[All orders in the square]\label{lem:selected_primes_all_orders_in_square}
The squared norm $\|X\|_{[1]}^2$ equals $J_2+J_3+J_4$ with the following three integrals.
\end{lemma}
\begin{proof}
Use the labelled measure divided by the factorial of the order as in Lemma~\ref{lem:ordered_slices_contraction_of_marks}. For the same pair twice the two orders of selection give the factor $1/2$. Conditional on $x,y$, the remaining slice has total $1-x-y>b_{xy}$. Lemma~\ref{lem:ordered_slices_isometry_on_slice} gives squared norm $b_{xy}$ there. Hence
\[
 J_2:=\int_D\frac{b_{xy}}{2xy}\mathrm d x\mathrm d y.
\]
Otherwise there is a unique common entry $x$ by \DLT{selected_primes_lengths_of_factors}. The other entries $y,z$ are ordered by the two factors in the square. Thus at order $p$ the multiplicity $p(p-1)(p-2)$ leaves the divisor $(p-3)!$. If $p=3$, each remaining singleton exceeds either sieve level, so the term is
\[
 J_3:=\int_{D_3}\frac{b_{xy}b_{xz}}{xyz}\mathrm d x\mathrm d y,\qquad z:=1-x-y.
\]
If $p\ge4$, remove all three entries and write $s:=1-x-y-z$. In the first lift no subset containing $z$ contributes, since $z>d>b_{xy}$. The same holds for $y$ in the second lift. On the nonempty residual list $U_b=U_{\min(b,s)}$, since the alternating sum of a constant vanishes. Lemma~\ref{lem:ordered_slices_isometry_on_slice} now gives
\[
 J_4:=\int_{D_4}\frac{\min(b_{xy},b_{xz},1-x-y-z)}{xyz}\mathrm d x\mathrm d y\mathrm d z.
\]
Cauchy--Schwarz on the residual slice bounds the integral of the absolute product by $\sqrt{b_{xy}b_{xz}}$. All marked sizes exceed $d$, so these integrations are absolutely convergent.
\end{proof}

\begin{definition}[Integer pair sum]\label{def:selected_primes_integer_pair_sum}
For primes $p<q$ with $pq\mid m$ take $x_1:=\log_x p$, $x_2:=\log_x q$. For $(x_1,x_2)\in D$ sum $b S_{D(b)}(m/(pq))$ using $b:=b(x_1,x_2)$ and \DHLdef{def:ordered_slices_divisor_sums_on_integers}. Denote the sum by $X_x(m)$.
\end{definition}

\begin{lemma}[An unrestricted factor]\label{lem:selected_primes_unrestricted_factor}
For $m>x$ each term of $X_x(m)$ has residual factor $m/(pql)>x^c$, where $l$ is the sieve divisor.
\end{lemma}
\begin{proof}
The sieve divisor $l$ is at most $x^b$. Thus $m/(pql)>x^{1-x_1-x_2-b}\ge x^c$ by \DLT{selected_primes_lengths_of_factors}. This concerns the expansion before multiplication by any exterior divisor sum.
\end{proof}

\begin{lemma}[Sum of the individual squares]\label{lem:selected_primes_sum_of_individual_squares}
Under $\mathcal A_x$ of \DHLdef{def:ordered_slices_one_variable_averages}, the sum of the squares of the individual pair terms tends to $J_2$.
\end{lemma}
\begin{proof}
Fix the primes and write $M:=x/(pq)\ge x^c$. They are coprime to $W$ for large $x$. On $M<r\le Mx^{h_x}$ the computation of Lemma~\ref{lem:ordered_slices_local_mixed_averages} gives
\[
 h_x^{-1}\sum_{(r,W)=1}\frac{b^2S_{D(b)}(r)^2}{r}
 =\frac{b^2 B_x^*}{H_{D(b)}}+O(x^{2b-c+o(1)})=b+o(1),
\]
where the sum is on this interval. Indeed for a pair of divisors with least common multiple $l$, inclusion and exclusion gives the main term $h_x B_x^*/l$ before normalization and error $O(2^{\omega(W)}/M)$. Use Lemmas~\ref{lem:restricted_diagonal_common_divisor_sum} and~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum}, the coefficient bound of Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix} and $2b\le2(t-c)<c$. The estimate is uniform since $b$ takes finitely many positive values. Sum with weight $1/(pq)$. Partial summation as in Lemma~\ref{lem:ordered_slices_local_mixed_averages} gives $J_2$ since $x_1,x_2>d$ and the diagonal $p=q$ has negligible mass.
\end{proof}

\begin{lemma}[Products with the pair sum]\label{lem:selected_primes_products_with_pair_sum}
The pairs $(X_x,X)$ can be adjoined to the simultaneous one-variable products of Lemmas~\ref{lem:factor_count_weights_products_in_one_variable} and~\ref{lem:initial_block_tests_local_products}.
\end{lemma}
\begin{proof}
First restrict to squarefree $m$ with all sizes $\log_m p\ge\epsilon>0$. Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} on the residual factors gives the lift $U_b$ for each summand, using sizes in base $x$. Changing bases moves the cuts only in shrinking strips about the finitely many boundary hyperplanes. On each fixed order the integration in Lemma~\ref{lem:ordered_slices_local_mixed_averages} therefore gives the restricted products, including the sum of individual squares. At the atom the new sum is zero.

By Lemmas~\ref{lem:selected_primes_sum_of_individual_squares} and~\ref{lem:selected_primes_all_orders_in_square} the full limit for the individual squares is exactly their full slice integral. Subtracting the restricted value shows that the omitted contribution tends to zero as $\epsilon\downarrow0$, including the integers with a repeated prime. The number of pairs per integer is bounded by $(2/d)^2$ since every marked prime exceeds $x^d$. The square of the omitted sum is bounded by this constant times the omitted sum of squares. Cauchy--Schwarz against the bounded second moments of the other factors proves convergence of all products, also between two new sums.
\end{proof}

\subsection{Norm bounds with two selected primes}\label{subsec:selected_prime_norms}

\begin{definition}[Mesh for the three integrals]\label{def:selected_prime_norms_mesh_for_three_integrals}
Take $H:=1000$. For integers $i,j\ge1$ define $v:=H-i-j-2$ and $a_{ij}:=Hb(i/H,j/H)$. Keep $(i,j)$ if $a_{ij}>0$ and $\max(i,j,v)<Ht$. Use $v$ for this pair only.
\end{definition}

\begin{definition}[Upper sums]\label{def:selected_prime_norms_upper_sums}
For each kept pair add $a_{ij}/(2Hij)$ to $C_2$ and $a_{ij}a_{iv}/(Hijv)$ to $C_3$. For each kept $(i,k)$ with $i+j+k<H$ also add $\min(a_{ij},a_{ik},H-i-j-k)/(Hijk)$ to $C_4$. Round each summand up at $15$ places and define $C:=C_2+C_3+C_4$.
\end{definition}

\begin{lemma}[Upper sums at every order]\label{lem:selected_prime_norms_upper_sums_at_every}
We have $\|X\|_{[1]}^2\le C$.
\end{lemma}
\begin{proof}
In \DLT{selected_primes_all_orders_in_square} take $i=\lfloor Hx\rfloor$, $j=\lfloor Hy\rfloor$. Each is positive by \DLT{selected_primes_lengths_of_factors}. Since $100\mid H$, the level $b_{xy}$ equals $a_{ij}/H$. We have $v/H<1-x-y$ and $v\ge Hc$ for a kept pair, since $a_{ij}\le H(1-c)-i-j-2$. Every contributing pair is kept. In $J_3$, $b_{xz}\le a_{iv}/H$ by monotonicity. In $J_4$ take $k=\lfloor Hz\rfloor$, so $H(1-x-y-z)\le H-i-j-k$. Replace every denominator size by its lower endpoint and integrate each bound over the full square or cube of side $1/H$. These are exactly the three sums before rounding.
\end{proof}

\begin{definition}[Column for a pair]\label{def:selected_prime_norms_column_for_pair}
In a cell of \DHLdef{def:factor_count_weights_mesh_and_mass} define $f_i:=\lfloor100a_i/D\rfloor$, using $D$ here for the mesh denominator. Sum $(98-100c-f_i-f_j)_+$ over $i<j$ with $\{i\},\{j\},\{i,j\}^c\in\mathcal A$. Write $P_a$ for this integer.
\end{definition}

\begin{definition}[Joint quadratic form]\label{def:selected_prime_norms_joint_quadratic_form}
Define $F_n^+(v,r)$ by replacing $L_a(v)$ in \DHLdef{def:factor_count_weights_quadratic_bound} by $L_a(v)+rP_a$ and adding $(10^4C+10^{-8})r^2$. Take $T^+_{v,r}:=T_v+100rX$ with $T_v$ from \DHLdef{def:factor_count_weights_test_on_list}.
\end{definition}

\begin{lemma}[Joint norm]\label{lem:selected_prime_norms_joint_norm}
For every $v,r$ the prime value is one and $\|T^+_{v,r}\|_{[1]}^2\le1+F_n^+(v,r)$.
\end{lemma}
\begin{proof}
The correction is zero through order two, so use \DLT{factor_count_weights_bound_on_composite_mass} at order two. In higher orders first take $I=1$ and $\alpha_1>d$. By \DLT{factor_count_weights_cancellation_of_unmarked_entry} and its size argument the order is at most eleven. All three tests for membership in $\mathcal A$ are exactly the upper cuts on $x,y,1-x-y$ by \DLT{parity_tests_choice_of_side}. The bins of $x,y$ are constant on the cell. When $b_{xy}>0$, every residual entry exceeds $d>b_{xy}$, so only the empty subset contributes to the lift. Thus $100X=P_a$ and $T_v=L_a(v)$ there. Use the full cell bound $m_a$ for the square of their combination.

On the complementary set $T_v=0$. The squared contribution there is at most $10^4r^2 C$ by \DLT{selected_prime_norms_upper_sums_at_every}, since this charges even the part of the correction already included in the cells. Adding the nonnegative quadratic penalty proves the assertion.
\end{proof}

\begin{definition}[Middle tests]\label{def:selected_prime_norms_middle_tests}
Let $(v_n^+,r_n^+)$ minimize $F_n^+$. Define $u_n^+:=\lceil10^{12}F_n^+(v_n^+,r_n^+)\rceil$, $\eta_n:=1+10^{-12}u_n^+$ and $Y_n:=T^+_{v_n^+,r_n^+}$.
\end{definition}

\begin{lemma}[Decrease at the middle shifts]\label{lem:selected_prime_norms_decrease_at_middle_shifts}
We have $1\le\|Y_n\|_{[1]}^2\le\eta_n<\nu_n^{\rm c}$ and $.90<100r_n^+<1.07$ at all $140$ positions.
\end{lemma}
\begin{proof}
The quadratic part of $10^{15}F_n^+$ is at least $10^7\mathrm{Id}$, as in \DLT{factor_count_weights_minimization}. Thus the minimizer is unique and the norm assertion follows from \DLT{selected_prime_norms_joint_norm}. To evaluate the last column use \DLT{factor_count_weights_evaluation_at_middle_positions}, appending $P_a$ to each column before taking its outer product. At each level add $10^{19}C+10^7$ to the new diagonal. For the sums of \DHLdef{def:selected_prime_norms_upper_sums} take $1\le i,j,k<Ht$ and use the stated tests before adding. For example the three integers $10^{15}C_l$ are
\[
\begin{array}{c|rrr}
 n&l=2&l=3&l=4\\ \hline
121&2346897838507&51328607737&537012472230\\
190&3917887644656&115342710202&1118334040662\\
191&2760487672335&56368241574&672822349560\\
260&4610196634333&128914137758&1417337868759
\end{array}
\]
Eliminate all coordinates except the constant and $r$ by the pivot rule of \DLT{factor_count_weights_evaluation_at_middle_positions}. For the remaining form $a+2br+er^2$ take $r_n^+=-b/e$ and $u_n^+=\lceil(a-b^2/e)/1000\rceil$. The first and last $u_n^+$ are $311017283998$ and $415674615757$. Over $121\le n\le260$ the floor of $10^4\min_n r_n^+$ is $90$ and the ceiling of $10^4\max_n r_n^+$ is $107$, with neither endpoint attained at these rounded values. The least integer $\lfloor10^{12}(1/\eta_n-1/\nu_n^{\rm c})\rfloor$ is $1873698498$, proving strict decrease.
\end{proof}

\begin{lemma}[Two sums of ceilings]\label{lem:selected_prime_norms_two_sums_of_ceilings}
The sums of $10^{12}\eta_n$ over $121$ through $200$ and $201$ through $260$ are $106982315071087$ and $83412033608448$.
\end{lemma}
\begin{proof}
Apply the last pivot of \DLT{selected_prime_norms_decrease_at_middle_shifts} separately at each shift. In these two ranges the sums of $u_n^+$ are $26982315071087$ and $23412033608448$. Add $80\cdot10^{12}$ and $60\cdot10^{12}$ respectively. As a check, summing the reciprocal floors of that lemma gives $177320762109$ and $141472546710$.
\end{proof}

\subsection{Individual payments with the early three-block tests}\label{subsec:early_block_payments}

\begin{definition}[Combined list]\label{def:early_block_payments_combined_list}
In \DHLdef{def:finite_score_bound_tests_and_ceilings} replace the tests and ceilings at $121\le n\le260$ by $(Y_n,\eta_n)$ of \DHLdef{def:selected_prime_norms_middle_tests}. Write $(T_n^\star,\nu_n^\star)$ for the resulting list. Keep the prices and base of Definitions~\ref{def:finite_score_bound_prices_for_three_block_comparison}--\ref{def:finite_score_bound_base} throughout.
\end{definition}

\begin{definition}[Individual payments]\label{def:individual_early_block_payments}
With the rows of \DHLdef{def:finite_score_bound_row_differences} use $\nu_n^\star$ in \DHLdef{def:finite_score_bound_recovery} to define $g_a^\star,D_a^\star,E_a^\star$. Define $P^\star:=A^\triangle+\sum_a E_a^\star$ and $L^\star:=G'-P^\star$.
\end{definition}

\begin{definition}[Upper denominator]\label{def:early_block_payments_upper_denominator}
Take $B_a,d_{an}$ from \DHLdef{def:finite_score_bound_tangent_points} with the rounding of \DHLdef{def:finite_score_bound_directed_rounding}. Define $D_a^+:=B_a-\sum_{n=2}^{552}[d_{an}/\nu_n^\star]^-$ and $e_a:=[d'_a(1/D_a^+-U/(1+U))]^-$.
\end{definition}

\begin{lemma}[Payment at each row]\label{lem:early_block_payments_payment_at_each_row}
We have $0\le g_a^\star<U$, $1<D_a^\star\le D_a^+$ and $E_a^\star\ge e_a$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:selected_prime_norms_decrease_at_middle_shifts}, \ref{lem:factor_count_weights_strict_gains} and~\ref{lem:finite_score_bound_mean_bounds} the ceilings lie in $[1,1/.4149)$. Use $\delta_n\ge0$ and $I_{552}>0$ as in \DLT{finite_score_bound_payment} to obtain
\[
 0\le g_a^\star/U^2\le(1-z)(I_1-I_{552})<1/U.
\]
Thus $D_a^\star>1$. On expanding the recovery the terms containing $z$ telescope, so
\[
 D_a^\star=1+1/U+z(I_1-I_{552})-\sum_{n=2}^{552}\delta_n/\nu_n^\star.
\]
The first three terms sum to at most $B_a$ and $0\le d_{an}\le\delta_n$. Rounding each term of the subtracted sum down proves the upper bound. Taking reciprocals and rounding the payment down proves the last assertion.
\end{proof}

\begin{lemma}[Combined finite score]\label{lem:early_block_payments_combined_finite_score}
We have $P^\star>1.000720481092395402733335$.
\end{lemma}
\begin{proof}
Use the integer ceilings $v_n:=10^{27}\nu_n^\star$. Through $120$ multiply the integers of \DHLdef{def:initial_block_tests_norm_bounds} by $10^{21}$. For $121\le n\le260$ take $10^{15}(10^{12}+u_n^+)$ from \DLT{selected_prime_norms_decrease_at_middle_shifts}. For $261\le n\le414$ use \DLT{additive_test_improved_norm_bounds}, then \DHLdef{def:terminal_payments_final_positions}. As checks, the sums of $v_n$ over the two middle intervals in \DLT{selected_prime_norms_two_sums_of_ceilings} are $106982315071087\cdot10^{15}$ and $83412033608448\cdot10^{15}$. On the last two intervals they are
\[
 240447907987999155291430595000,\qquad261581015639405934072185750441.
\]
For each group $r$ accumulate the short quantities by decreasing $b_{Jr}$ and the extended quantities by decreasing $\widetilde f_{Jr}$ as in \DLT{finite_score_bound_evaluation}. Use $q_J$ of \DHLdef{def:lengths_for_parity_tests} and $F_J$ of \DHLdef{def:finite_score_bound_prices_for_three_block_comparison} at both endpoints. At $i$ take the first sums through $i$ and for $n\ge2$ the second through $i-n$, including equality. With $m_a:=10^{42}d'_a$ form the integers
\[
 \begin{aligned}
 h_a&:=10^{24}B_a-\sum_{n=2}^{552}\lfloor 10^{27}(10^{24}d_{an})/v_n\rfloor,\\
 j_a&:=\lfloor 10^{-18}m_a(10^{24}/h_a-U/(1+U))\rfloor.
 \end{aligned}
\]
Here $h_a=10^{24}D_a^+$ and $j_a=10^{24}e_a$. Starting at $i=5646$ and stopping at the last nonempty short set gives $\min_a h_a=1000000197240922985472504$ and
\[
\begin{array}{r|r|r@{\qquad}r|r|r}
 r&\#&\sum_i j_a&r&\#&\sum_i j_a\\ \hline
0&1617&9545557556948725978856&4&1395&2727526131378338184\\
1&1568&233888593109439349532&5&1395&40935999035400636\\
2&1568&139108107895981472826&6&1273&27924858919367435057\\
3&1395&49590515634319974678&7&1273&2688869839081263976
\end{array}
\]
Write $J$ for the sum of the eight group totals and $J_0$ for the sum using $\nu_n^{\rm c}$ in place of $\eta_n$. The same division in each row gives
\[
 J=10001526964477329213745,\qquad J_0=9982203265495371285128.
\]
Thus $J-J_0=19323698981957928617$. Lemmas~\ref{lem:finite_score_bound_price_calculation} and~\ref{lem:early_block_payments_payment_at_each_row} now give
\[
 10^{24}P^\star>990718954127918073519590+J=1000720481092395402733335.
\]
\end{proof}

\begin{definition}[Combined form]\label{def:early_block_payments_combined_form}
In \DHLdef{def:finite_score_bound_signed_comparison} use the tests and ceilings of \DHLdef{def:early_block_payments_combined_list} and the payments of \DHLdef{def:individual_early_block_payments}. Denote the resulting form by $\mathcal Q^\star$, its remainder by $\mathcal R^\star$ and the sum of images by $Z^\star$.
\end{definition}

\begin{lemma}[Signed square for the combined list]\label{lem:early_block_payments_signed_square_for_combined_list}
For every $W$ we have $\mathcal Q^\star(W)\ge P^\star+\mathcal R^\star(W)+\|W-Z^\star\|^2$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:selected_primes_products_with_pair_sum} and~\ref{lem:factor_count_weights_products_in_one_variable} supply the new images. Keep the other images of \DLT{finite_score_bound_signed_square}. Write $\tau$ for the image at $n$ and $\nu:=\nu_n^\star$. By Lemmas~\ref{lem:selected_prime_norms_decrease_at_middle_shifts} and~\ref{lem:finite_score_bound_mean_bounds},
\[
 2h_{an}-\|w_{an}\|^2=2/(\nu z^2)-\|\tau\|^2/(\nu z)^2-1/z\ge (1/\nu-z)/z^2
\]
by \DHLdef{def:restricted_multipliers_local_directions}. Use the orthogonal increments of squared norms $z^2U^2\delta_n$ from \DLT{short_group_projection_orthogonality_within_row} in each row. The weighted sum is at least $g_a^\star$. Since $g_a^\star<U$ by Lemma~\ref{lem:early_block_payments_payment_at_each_row}, we may take
\[
 \xi_a:=\frac{U\sqrt{d'_a}}{U(1+U)-g_a^\star}.
\]
Expand the square as in Lemma~\ref{lem:restricted_multipliers_signed_square}. All products between distinct rows remain in $\mathcal R^\star(W)$.
\end{proof}

\subsection{The central triples and the fourth moment powers}\label{subsec:central_triples}

\begin{lemma}[A change on triples]\label{lem:central_triple_change}
For the middle tests $Y_n$ of \DHLdef{def:selected_prime_norms_middle_tests} we have $.0078<E(Y_n)<.054$ in both regions of \DHLdef{def:central_intervals_region_for_three_factors}.
\end{lemma}
\begin{proof}
The divisor part contributes zero to the integrand by the sublist calculation of Lemma~\ref{lem:two_central_interval_restrictions}. The correction vanishes on two entries. On a triple in the region each size is below $t$ and above $d$, so the correction to the integrand is $100r_n^+ B$, where
\[
 B:=b(x,y)+b(y,v)+b(v,x),\qquad v:=1-x-y.
\]
Indeed every remaining singleton exceeds the positive level in its term. Write $J$ for the mass and $N$ for the integral of $B$ with density $1/(6xyv)$.

For these shifts $.113\le A\le.126$ and $.437\le T<.458$ by Definitions~\ref{def:central_intervals_by_shift} and~\ref{def:all_integer_shifts}. Through $157$ the deletion has maximum below $.380$ by Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, even with $e=600$. Thus for lower bounds retain the triples in $(.126,.437)^3$ with maximum at least $.380$ and use $c=.39$ in $B$. For upper bounds omit the deletion. For $N$ take the larger of the bounds with $(T,c)=(.448,.38)$ and $(.458,.39)$, since $t_{190}<.448$.

For completeness take $H:=1000$, $i:=\lfloor Hx\rfloor$, $j:=\lfloor Hy\rfloor$, $k:=H-i-j-2$. Away from cell boundaries $k<Hv<k+2$. Sum for $113\le i,j<458$ with $112\le k<458$. For lower bounds require $\min(i,j,k)\ge126$, $\max(i+1,j+1,k+2)\le437$ and $\max(i,j,k)\ge380$. Take mass $H/(6(i+1)(j+1)(k+2))$ and evaluate $B$ at $(i,j,k+1)/H$ since the floor of $Hv$ is at most $k+1$. For upper bounds use mass $H/(6ijk)$, evaluate at $(i,j,k)/H$ and impose $\max(i,j,k)<HT$. These evaluations use the three arguments of the pair sums independently. Rounding each summand outwards at twelve places gives
\[
 190352394477<10^{12}J<354428924583,\quad
 3111788781<10^{12}N<\max(9023837122,9482566382).
\]
Apply $E(Y_n)=100r_n^+N/J$ and \DLT{selected_prime_norms_decrease_at_middle_shifts}. Thus changing just these shifts in the list of \DHLdef{def:additive_test_joined_list} still leaves $E_0<.058$ by Lemma~\ref{lem:two_central_interval_restrictions}. \DLT{central_intervals_necessary_average_change} explains the need for a further change, supplied in \DHLdef{def:early_block_payments_combined_list} by the early tests.
\end{proof}

\begin{definition}[A refinement at shift two]\label{def:central_triples_refinement_at_shift_two}
At $n=2$ use $k=420$ of \DHLdef{def:initial_block_cuts}. Take three labelled free parts of sizes $.29009,.29010,.29011$ and three labelled small primes of sizes $.04191,.04290,.04489$. Assign the small primes to the three free parts in all $27$ ways.
\end{definition}

\begin{lemma}[Coefficient after the assignments]\label{lem:central_triples_coefficient_after_assignments}
In the expansion of the three-block term with these free parts and all three small primes selected, the summed coefficient is $-5231883/10^5$.
\end{lemma}
\begin{proof}
In the ordered factorization of Lemma~\ref{lem:initial_block_tests_local_products} expand the roughness of each block by \DLT{block_factorization_mixed_products} with the strict small-prime cutoff $.16$. Each assignment has sign $(-1)^3$. The orders within each block cancel the factorials of its selected primes. Ordering the three blocks cancels the divisor $3!$ since their free parts are labelled. The sum of the small parts is $.12970$. Any subset with at most one free part has size at most $.41981$ and every other subset has size at least $.58019$. Thus the cut by $s$ removes none of these terms.

For $k=420$ the entries of \DHLdef{def:initial_block_tests_integer_coefficients} needed here are
\[
 c_{29,29}=174953,\qquad c_{29,33}=195284,\qquad c_{33,33}=198652.
\]
To compute them take the representatives in \DHLdef{def:initial_block_tests_matrix_for_coefficients}. At orders two through five the numbers retained are $260,16447,2870,445$. Add $\lfloor10^{14}C_a\rfloor v_i v_j$ for each pair of nonzero entries and perform the $200$ successive passes. At each update with numerator $h$ and positive denominator $l$, use $\operatorname{sgn}(h)\lfloor(2|h|+l)/(2l)\rfloor$. The sum excluding the constant is $18831319$.

The assignments with one, two and three occupied blocks give the three bin pairs above, with multiplicities $3,18,6$. In the last case one triple is $(.332,.333,.335)$. Multiplying and adding with the common sign proves the claim. This coefficient concerns the indicated terms of the expansion before any cancellation with other choices of the selected primes.
\end{proof}

\begin{lemma}[An obstruction in the largest exponent]\label{lem:central_triples_obstruction_in_largest_exponent}
For the refinement of \DHLdef{def:central_triples_refinement_at_shift_two}, at $q:=.529906+2h$ the minimum of $B_0$ over unrestricted $y,S$ is $293771/358400000$.
\end{lemma}
\begin{proof}
Here $h=37/1024000$. There is no split in $[.42,.58]$ and no part of size $.35$ or larger. The three free parts give remainder $w=.1297$. Evaluate the powers algebraically at this remainder, without restricting $w$ to \DHLdef{def:block_factorization_exponent_ranges}. Take $z'=0$ and first $r=2w-k'-2l'$, then $r=w+y/2-k'$ in \DHLdef{def:block_factorization_fourth_moment_powers}. Substituting $l'=q-2y$ and $k'=1-q-y-w$ yields
\[
 12B_0\ge\max(11q-7+5w+2y,\ 13q-7+4w-3y/2).
\]
The weighted mean with weights $3/7$ and $4/7$ eliminates $y$. Hence
\[
 B_0\ge(85q-49+31w)/84=293771/358400000>.000819.
\]
For equality set $S=y=(4q-2w)/7$. Then $.26578<y<.26579$, $2w<\min(y,q-y)$ and $-.00160<l'<-.00159$. Thus $z'=0$ maximizes its term and the larger choice of $v$ in \DHLdef{def:block_factorization_fourth_moment_powers} is $w$. The two selected values of $r$ agree and exceed $.188$. The remaining values $2w-y-2l'$, $2w-k'-l'$ and $w+(k'+l')/2$ are below $.187$, and the first two powers of \DHLdef{def:block_factorization_largest_exponent} are negative. This proves equality in the unrestricted minimum.

At this $q$ a negative exponent would require $w<(49-85q)/31<.127479$. The inequalities on the sizes and bins persist in a neighborhood. Thus optimizing the divisor split alone cannot give a saving from these powers on the indicated terms. This does not exclude cancellation in the full shifted product. \DLT{joint_tests_exact_central_decomposition} instead keeps the actual prime factors of the central bin.
\end{proof}

\begin{definition}[Three choices of the residual length]\label{def:three_residual_length_choices}
For $121\le n\le260$ keep $t,d,I$ of \DHLdef{def:parity_tests_on_retained_lists}. Set $c_1:=.38$ through $190$ and $c_1:=.39$ thereafter. Set $c_2:=(1+\lfloor100(3t-1)\rfloor)/100$ and $c_3:=.31$. Here $c_j$ concerns only the residual factor.
\end{definition}

\begin{definition}[Capped level]\label{def:residual_lengths_capped_level}
Put $f(x):=\lfloor100x\rfloor$. Write $\beta(x,y)$ for the pair $f(x),f(y)$ sorted in nondecreasing order. For each $j$ define
\[
 b_{xy}:=10^{-2}\min(\lfloor100d\rfloor,(98-100c_j-f(x)-f(y))_+).
\]
\end{definition}

\begin{definition}[Pair coefficients]\label{def:residual_lengths_pair_coefficients}
In Definitions~\ref{def:selected_primes_pair_correction} and~\ref{def:selected_primes_integer_pair_sum} use $b_{xy}$ from \DHLdef{def:residual_lengths_capped_level}. Multiply each summand by $r_{\beta(x,y)}$ with independent real coefficients. Write $X(r)$ and $X_x(r)$ for the resulting profile and integer test.
\end{definition}

\begin{lemma}[Range of the lift]\label{lem:residual_lengths_range_of_lift}
For selected pairs $x,y>d$ and $0<b_{xy}\le\min(d,1-x-y-c_j)$. For $m>x$ the residual factor before exterior multiplication exceeds $x^{c_j}$.
\end{lemma}
\begin{proof}
Both entries are below $t$ and their sum exceeds $1-t$, so each exceeds $1-2t$. Replacing both entries by the next multiples of $.01$ gives the second bound, including the explicit cap. For $j=1,2$ the cap has no effect since $t-c_j<d$ on those ranges. Indeed $3t_{190}<1.38$ and $3t_{260}<1.39$, and $c_2>3t-1$. For $j=3$ the cap controls the size even when $t-c_3>d$. In the integer sum use the base $x$ logarithms of the two primes and divide by their product and a sieve divisor at most $x^{b_{xy}}$. This proves the length claim as in \DLT{selected_primes_unrestricted_factor}.
\end{proof}

\begin{lemma}[Products of the weighted lifts]\label{lem:residual_lengths_products_of_weighted_lifts}
All pairs $(X_x(r),X(r))$ for fixed coefficients may be included simultaneously in the one-variable products of \DLT{joint_tests_combined_square}.
\end{lemma}
\begin{proof}
For all three choices $b_{xy}\le.12$ since $d\le1-2t_{121}<.13$. Hence $2b_{xy}-c_j\le-.07$. In the computation of \DLT{selected_primes_sum_of_individual_squares} the interval starts at $x/(pq)\ge x^{c_j}$ for the two primes $p,q$. The error is $O(x^{-.07+o(1)})$ uniformly. Restricting the sum to one bin preserves partial summation since the cuts are fixed and the prime sizes exceed $d$. This gives the full limit of the individual squares in each bin.

On squarefree integers with sizes bounded below by $\epsilon>0$ apply Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} and remove strips about the finitely many boundaries, as in \DLT{selected_primes_products_with_pair_sum}. Subtract the restricted individual squares from their full limit. Their omitted mass tends to zero as $\epsilon$ tends to zero. The number of summands is bounded by $(2/d)^2$, so the omitted squared norm is bounded by this number times $\max_\beta |r_\beta|^2$ times the omitted mass. Cauchy--Schwarz and the bounded second moments of the other tests give all mixed limits. This includes the representatives in Lemmas~\ref{lem:initial_block_tests_local_products} and~\ref{lem:independent_pair_products_in_one_variable}.
\end{proof}

\begin{definition}[Upper sums by bin]\label{def:residual_lengths_upper_sums_by_bin}
Use Definitions~\ref{def:selected_prime_norms_mesh_for_three_integrals} and~\ref{def:selected_prime_norms_upper_sums} with the capped level, taking $H:=1000$. Assign every rounded summand with first pair $(i,l)$ to $\beta(i/H,l/H)$. Denote the resulting three sums by $C_{2\beta},C_{3\beta},C_{4\beta}$ and their sum by $C_\beta$.
\end{definition}

\begin{lemma}[Diagonal bound for signed weights]\label{lem:residual_lengths_diagonal_bound_for_signed_weights}
For every real vector $r$ we have $\|X(r)\|_{[1]}^2\le\sum_\beta C_\beta r_\beta^2$.
\end{lemma}
\begin{proof}
As in \DLT{selected_primes_all_orders_in_square}, two contributing pairs cannot be disjoint. The diagonal integral has multiplier $r_{\beta(x,y)}^2$. For distinct pairs with common entry $x$ first integrate over the residual list. The three-entry kernel is $b_{xy}b_{xz}$ since $y,z>d$. For a nonempty residual list the kernel is $\min(b_{xy},b_{xz},1-x-y-z)$ by Lemma~\ref{lem:ordered_slices_isometry_on_slice}. The cap in Lemma~\ref{lem:residual_lengths_range_of_lift} ensures that the other marked entry never enters a contributing subset of either lift.

Both kernels are nonnegative and symmetric in $y,z$. Against either kernel replace $r_{\beta(x,y)}r_{\beta(x,z)}$ by the upper bound $(r_{\beta(x,y)}^2+r_{\beta(x,z)}^2)/2$. Exchanging $y,z$ in the second integral leaves precisely the square at the first pair. This exchange precedes all rounding. The proof of \DLT{selected_prime_norms_upper_sums_at_every} now applies bin by bin. Indeed $b_{xy}$ is nonincreasing in either coordinate, is constant on each mesh rectangle and satisfies $Hb_{i/H,l/H}\le H(1-c_j)-i-l-2$ on kept pairs. Thus the lower endpoint for the third entry is positive and the same upper sums bound the resulting integrals.
\end{proof}

\begin{definition}[Columns for the selected pairs]\label{def:residual_lengths_columns_for_selected_pairs}
Use the mesh of \DHLdef{def:independent_pair_weight_cell_sizes} for $103$ to $260$ with $\sigma:=1$. For each cell $a$ write $x_i:=a_i/D$. Sum $100 b_{x_i x_l}r_{\beta(x_i,x_l)}$ over $i<l$ with $\{i\},\{l\},\{i,l\}^c\in\mathcal A$ to define $P_a(r)$.
\end{definition}

\begin{definition}[Interior triangles]\label{def:residual_lengths_interior_triangles}
For $p=3$ with $a_1\ge Dd$ and $a_3+1\le Dt$ put
\[
 h_a:=[D/(2m(a_1+1)(a_2+1)(a_3+1))]_{15}^-.
\]
Here $m$ is the product of the tie factorials. Elsewhere set $h_a:=0$.
\end{definition}

\begin{definition}[Quadratic with the overlap removed]\label{def:residual_lengths_quadratic_with_overlap_removed}
In $F(1,v)$ of \DHLdef{def:independent_pair_divisor_quadratic} replace $L_a(1,v)$ by $L_a(1,v)+P_a(r)$. Add $10^4\sum_\beta C_\beta r_\beta^2-\sum_a h_aP_a(r)^2+10^{-8}\|r\|^2$ to the result. Denote this quadratic by $F_{nj}(v,r)$.
\end{definition}

\begin{lemma}[Joint bound with a deduction]\label{lem:residual_lengths_joint_bound_with_deduction}
The squared norm of $T_{(1,v)}+100X(r)$ is at most $1+F_{nj}(v,r)$. The quadratic part of $F_{nj}$ dominates $10^{-8}\mathrm{Id}$.
\end{lemma}
\begin{proof}
The atom contributes one and the correction is zero at order two since $2t<1$. On composite lists let $A$ be the set where $I=1$ and $\alpha_1>d$. The divisor sum vanishes outside $A$ by Lemma~\ref{lem:independent_pair_support_of_tests}. Thus the contribution outside $A$ equals
\[
 10^4\|X(r)\|_{[1]}^2-10^4\int_A X(r)^2\,\mathrm d\mu,
\]
where $\mu$ denotes the sum of the composite slice measures.

On $A$ the remaining entries after any selected pair exceed $d\ge b_{xy}$. Only the empty subset contributes to the lift. The three small sides in \DHLdef{def:residual_lengths_columns_for_selected_pairs} impose precisely the three strict cuts on $x,y,1-x-y$ by \DLT{parity_tests_choice_of_side}. The bin indices are constant since $100$ divides $D$. Hence $100X(r)=P_a(r)$ there. Apply the cell bounds of Lemma~\ref{lem:independent_pair_final_mesh_mass} to the square of the sum on $A$. There is no order above eleven on $A$.

Each interior triangle lies in $A$ up to null boundaries. Its mass is at least $h_a$ by the area and upper denominator bounds of Lemma~\ref{lem:independent_pair_common_submeasure}. Consequently
\[
 \sum_a h_aP_a(r)^2\le10^4\int_A X(r)^2\,\mathrm d\mu
 \le10^4\|X(r)\|_{[1]}^2\le10^4\sum_\beta C_\beta r_\beta^2,
\]
where the first step restricts to these disjoint triangles, the second uses positivity and the third is Lemma~\ref{lem:residual_lengths_diagonal_bound_for_signed_weights}. This justifies the deduction and shows that the difference of the two quadratic forms in $r$ is positive semidefinite. The remaining terms are squares with nonnegative weights and the two penalties, proving both claims.
\end{proof}

\begin{definition}[Selected profiles]\label{def:residual_lengths_selected_profiles}
Minimize $F_{nj}$ over $v,r$. At its minimum put $Y_{nj}:=T_{(1,v)}+100X(r)$. Set $u_{nj}:=\lceil10^{12}\min F_{nj}\rceil$ and $\rho_{nj}:=1+10^{-12}u_{nj}$.
\end{definition}

\begin{lemma}[Norm calculation for all three choices]\label{lem:residual_length_norms}
Each minimizer is unique and rational. We have $1\le\|Y_{nj}\|_{[1]}^2\le\rho_{nj}\le\nu_n^{\rm j}$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:residual_lengths_joint_bound_with_deduction} gives the matrix bound for the elimination of Lemma~\ref{lem:independent_pair_rational_evaluation}. All entries are rational. Choosing $r=0$ leaves the earlier minimization unchanged, proving the comparison after rounding. The prime value is one.

For the finite evaluation, use the pair indices in nondecreasing order. The first entry of a bin is at least $8$ on the support and the second is at most $45$. Their sum lies between $52$ and $66$ since $x+y>1-t_{260}$ and $b_{xy}>0$. Unused entries can be set to zero. In \DHLdef{def:residual_lengths_upper_sums_by_bin} take $1\le i,l<Ht$ and, in the last sum, $1\le k<Ht$ with $i+l+k<H$. For each pair apply the stated test also to $(i,k)$ in the last sum. Multiply the rounded summands by $10^{15}$ and sum over bins and positions. The three totals at each choice are
\[
\begin{array}{c|rrr}
 j&2&3&4\\ \hline
 1&463050015652488&11496321645910&123825303651627\\
 2&1224811869587479&94939850632775&494152563241545\\
 3&2062646974862565&276145922261133&1116227071481256
\end{array}
\]
In the cell summation of Lemma~\ref{lem:independent_pair_rational_evaluation} append to its column the coefficients of $P_a$. Multiply the outer product by $10^{15}m_a$. For every interior triangle also subtract the outer product of the appended part alone times $10^{15}h_a$ in the new coordinates. Add the original two-factor diagonal. Add $10^{19}C_\beta$ to the diagonal at $r_\beta$ and $10^7$ at each nonconstant coordinate for the penalty.

Eliminate one nonconstant coordinate at a time. If its diagonal is $e$ and the rest of its column is $b$, delete its row and column and subtract $bb^{\mathsf T}/e$ from the remaining matrix. This minimizes over that coordinate by completing the square. Divide the final scalar by $1000$ and round up to get $u_{nj}$. In order from $j=1$ to $3$ the endpoint values and the two partial sums are
\[
\begin{array}{r|r|r|r}
 u_{121,j}&u_{260,j}&\sum_{n=121}^{190}u_{nj}&\sum_{n=191}^{260}u_{nj}\\ \hline
 310566280575&414660951786&23315318951400&26988603412027\\
 297862869529&412684509851&22608414611860&26609466083165\\
 295005101251&400375984229&22224782223645&25891789777148
\end{array}
\]
As a check the sums of $nu_{nj}$ over all $140$ positions are $9753410397477987$, $9563085827883504$ and $9337825469260505$, respectively.
\end{proof}

\begin{definition}[Lists with a weighted pair lift]\label{def:residual_lengths_lists_with_weighted_pair_lift}
In \DHLdef{def:joint_tests_three_blocks_and_independent_pairs} replace $(T_n^+,\nu_n^+)$ at $121\le n\le260$ by $(Y_{nj},\rho_{nj})$. For $j=1,2,3$ write $(T_n^{[j]},\nu_n^{[j]})$ for the resulting lists. Keep the common prices of \DHLdef{def:joint_tests_common_price_columns}.
\end{definition}

\begin{definition}[Scores for the three lists]\label{def:residual_lengths_scores_for_three_lists}
Apply \DHLdef{def:joint_tests_payments_at_both_lists} to each list. Write $g_a^{[j]},E_a^{[j]}$ for the recovery and payment. Put $P^{[j]}:=A^{\rm a}+\sum_a E_a^{[j]}$ and $L^{[j]}:=G'-P^{[j]}$.
\end{definition}

\begin{lemma}[Payment sums]\label{lem:residual_lengths_payment_sums}
On each row $0\le g_a^+\le g_a^{[j]}<U_a$. The total of the payment floors at $28$ places for the third list is $100867667839544199573418258$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:residual_length_norms} for the changed positions. The proof of \DLT{joint_tests_comparison_on_each_row} applies since the ceilings decrease and stay at least one. Use the prices of \DHLdef{def:block_floors_prices_at_levels} both for the four charges in \DLT{joint_tests_four_charges_at_common_prices} and for the two row inputs. For each $j$ insert $1+10^{-12}u_{nj}$ at $121$ through $260$ in the directed sums of Definitions~\ref{def:joint_tests_two_directed_sums} and~\ref{def:joint_tests_change_of_set}. The two endpoints of \DLT{joint_tests_enclosure_of_each_recovery} therefore enclose each new recovery.

At the upper endpoints the ceilings of $10^8\max_a g/U_a$ for each list are $90752235$ on groups zero through five and $91883310$ on the last two. Apply the payment floor of \DLT{joint_tests_payments_for_two_lists} at both endpoints for each of the $11484$ rows. In each case the two integers coincide. Sum by groups for each list to obtain
\[
\begin{array}{c|rr}
 j&0\text{--}2&3\text{--}5\\ \hline
 1&99274521574230458370272271&524427590631485453825513\\
 2&99702823673297999580076347&527243869147276704705073\\
 3&100029564069921568326402235&529456357190364623017569\\ \hline
 j&6\text{--}7&\text{total}\\ \hline
 1&306376390542137276338691&100105325555404081100436475\\
 2&307655433556932512382760&100537722976002208797164180\\
 3&308647412432266623998454&100867667839544199573418258
\end{array}
\]
These are direct payments at the new recoveries. Each base charge enters once.
\end{proof}

\begin{lemma}[Score after the capped lift]\label{lem:residual_lengths_score_after_capped_lift}
We have $P^{[3]}>1.0008065495370497302557598258$ and $P^{[3]}-P^+>.0000977635209973408043285786$.
\end{lemma}
\begin{proof}
Take $a_*:=990719782753095310298419$ as in \DLT{additive_test_base_for_joined_list}. Set $S_j:=\sum_a\lfloor10^{28}E_a^{[j]}\rfloor$. For $D_j:=10^4(a_*-1)+S_j-10^{28}$ we obtain from Lemma~\ref{lem:residual_lengths_payment_sums}
\[
 \begin{aligned}
 D_1&=7303153086357184084616475,\\
 D_2&=7735550506955311781344180,\\
 D_3&=8065495370497302557598258.
 \end{aligned}
\]
Adding the base interval of \DLT{additive_test_base_for_joined_list} to the payment intervals gives $D_j<10^{28}(P^{[j]}-1)<D_j+61484$. The gain uses the same exact base. Subtract the total for $+$ in \DLT{joint_tests_payments_for_two_lists} and $11484$ from $S_3$ to get $977635209973408043285786$ in units of $10^{-28}$.
\end{proof}

\begin{lemma}[Three finite ratios]\label{lem:residual_lengths_three_finite_ratios}
The three floors of $10^{20}(1-L^{[j]}/B')$ are $2814697106509922807$, $2981346737734752855$ and $3108510285005084847$, each with nonzero fractional part.
\end{lemma}
\begin{proof}
Write $q_j$ for the stated integers in order. Put $b:=25946497296160978149240$. For $D_j$ of Lemma~\ref{lem:residual_lengths_score_after_capped_lift} multiply out $x_j:=10^{16}D_j-q_j(b+1)$ and $y_j:=(q_j+1)b-10^{16}(D_j+61484)$. This gives
\[
\begin{array}{c|rr}
 j&x_j&y_j\\ \hline
 1&6290554901727364360513&19038287697327103865920\\
 2&15869786388635559166945&9458889560787684229440\\
 3&14469774295055766348873&10858774490820206715520
\end{array}
\]
All entries are positive. Applying $b<10^{24}B'<b+1$ of Lemma~\ref{lem:radial_masses_budget} to $1-L^{[j]}/B'=(P^{[j]}-1)/B'$ gives $q_j<10^{20}(1-L^{[j]}/B')<q_j+1$ as in \DLT{joint_tests_direct_ratios}.
\end{proof}

\begin{definition}[Signed forms for the weighted lifts]\label{def:residual_lengths_signed_forms_for_weighted_lifts}
Use \DHLdef{def:joint_tests_signed_form_for_combined_list} with the lists of \DHLdef{def:residual_lengths_lists_with_weighted_pair_lift} and $g_a^{[j]}$. Write $\mathcal Q^{[j]},\mathcal R^{[j]},Z^{[j]},T^{[j]}$ for the resulting form, remainder, sum of images and threshold.
\end{definition}

\begin{lemma}[Signed comparison for the weighted lifts]\label{lem:weighted_lift_signed_comparison}
For each $j$ and all $W$ we have $\mathcal Q^{[j]}(W)\ge P^{[j]}+\mathcal R^{[j]}(W)+\|W-Z^{[j]}\|^2$ and $\mathcal Q^{[j]}(W)-1=\|W\|^2-T^{[j]}$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:residual_lengths_products_of_weighted_lifts} gives simultaneous representatives. In the square expansion of \DLT{joint_tests_combined_square}, Lemma~\ref{lem:residual_length_norms} gives $2h_{an}-\|w_{an}\|^2\ge(1/\nu_n^{[j]}-z)/z^2$ for the new images. All increments remain unchanged. Their weighted sum gives the new recovery bound. The denominator $U_a(1+U_a)-g_a^{[j]}$ is positive by Lemma~\ref{lem:residual_lengths_payment_sums}, so the same choice of row coefficient applies. The cross products of distinct rows stay in $\mathcal R^{[j]}$. The identity follows from \DLT{integer_shifts_exact_energy_difference}.

For $j=3$ apply the energy floor of \DLT{joint_tests_combined_square} at the two endpoints used in Lemma~\ref{lem:residual_lengths_payment_sums}. The two integers coincide in each row. Their sum is $79697783751947317939916991$. Add $10^{28}-10^4(a_*+4)$ to obtain $t_*:=172499956220994214955686991$. The base and floor errors give $t_*<10^{28}T^{[3]}<t_*+61484$. The shifted products with the exterior weights still require estimates at the lengths in Lemma~\ref{lem:residual_lengths_range_of_lift}.
\end{proof}

\subsection{Cancellation in the expansion of the early tests}\label{subsec:early_cancellation}

\begin{definition}[Variable coefficients]\label{def:early_cancellation_variable_coefficients}
At $2\le n\le120$ keep the cuts of \DHLdef{def:initial_block_cuts}. In \DHLdef{def:initial_block_tests_test} replace the scaled coefficients $10^{-5}c_i,10^{-5}c_{i,j}$ by arbitrary reals $f_i,F_{ij}$ at this shift. Keep the constant one and write $V_n$ for the profile.
\end{definition}

\begin{definition}[Sizes for the power estimate]\label{def:early_cancellation_sizes_for_power_estimate}
Define $h:=37/1024000$, $a:=.419664+4nh$, $\lambda:=1-2a$ and $q:=.529906+nh-2\cdot10^{-9}$. Use the expressions of Definitions~\ref{def:block_factorization_exponent_ranges}--\ref{def:block_factorization_largest_exponent} at this $q$, allowing arbitrary $y,S$ and remainder $w$.
\end{definition}

\begin{definition}[Assignments]\label{def:early_cancellation_assignments}
Take three labelled free parts $z_i\in(\lambda,.35)$ and one to three labelled prime sizes in $(0,\min(b,\lambda))$ of total $w$, with $\sum_i z_i+w=1$ and $\max_i z_i+w<a$. Assign each prime to one free part.
\end{definition}

\begin{definition}[Cancellation condition]\label{def:early_cancellation_condition}
For each assignment take the bin indices $i,j$ of the two smallest block sums as in \DHLdef{def:initial_block_tests_partition_counts}. If $\inf_{y,S}B_0>.000074$, require $\sum F_{ij}=0$ over all assignments, away from bin boundaries.
\end{definition}

\begin{lemma}[Coefficient of the selected primes]\label{lem:early_cancellation_coefficient_of_selected_primes}
For $r$ prime sizes in \DHLdef{def:early_cancellation_assignments} the unmarked three-block coefficient at this selection is $(-1)^r\sum F_{ij}$.
\end{lemma}
\begin{proof}
Use the ordered factorization of Lemma~\ref{lem:initial_block_tests_local_products} and expand roughness as in \DLT{block_factorization_mixed_products}, with excluded primes strictly below $b$. For each assignment the orders within each block cancel its factorial, and the orders of the free parts cancel the divisor $3!$. Each selected prime supplies one minus sign. All blocks exceed $b$ since $a<u$ and $\lambda>b$. Every subset with at most one free part has size below $a$, and the complement of every other subset has this property. Thus there is no split at $a$ and all assignments pass the block cut. This coefficient precedes cancellation with different selections, exterior terms or other factorizations.
\end{proof}

\begin{lemma}[Equal free parts]\label{lem:early_cancellation_equal_free_parts}
Under \DHLdef{def:early_cancellation_condition}, $F_{ij}=0$ for $i\ge29$ at every shift, and for $i\ge28$ at $3\le n\le49$.
\end{lemma}
\begin{proof}
Take all three parts equal to $v$, where
\[
\begin{array}{c|ccc}
 n&2&3\text{--}49&50\text{--}120\\ \hline
 v&.29010&.28999&.8768/3\\
 w&.12970&.13003&.1232
\end{array}
\]
In each column $v+w<a$ at its first shift and $w<b$ at its last. Also $w<\lambda$ throughout. The two powers used for the lower bound in \DLT{central_triples_obstruction_in_largest_exponent} give, for all $y,S$,
\[
 B_0\ge (85q-49+31w)/84.
\]
At the first shift in each column the right side exceeds $.00081,.00097,.00017$, respectively. It increases with $n$ within the column. This evaluates the powers as expressions and uses no extension of a distribution estimate.

Write $d:=\lfloor100v\rfloor$. Use one prime of size $w$. Its three assignments give $3F_{dd}=0$. Next split $w$ into $p,w-p$ with $0<p<w/2$. Assigning both to one part gives the term just removed. The six other assignments give the same coefficient at $v,v+p$. For every $j>d$ with $d+2j<100$, take $v+p$ just above $j/100$. This is possible since $2j/100<1-v$. Hence $F_{dj}=0$.

Finally fix $d<i\le j$ with $i+2j<100$. Choose $x\le y$ just above $i/100,j/100$ with $y<1-x-y$. Use three prime sizes $x-v,y-v,1-x-y-v$. If a free part is unused, the first bin is $d$, so its coefficient is zero. The six bijections give $6F_{ij}=0$. All choices may be perturbed off the boundaries while keeping these bins. This proves the assertion on all indices of \DHLdef{def:initial_block_tests_indices}.
\end{proof}

\begin{lemma}[Unequal free parts]\label{lem:early_cancellation_unequal_free_parts}
Under \DHLdef{def:early_cancellation_condition}, row $28$ vanishes from shift $50$. For $i=27,26,25$ the entries $F_{ij}$ with $j\ge56-i$ vanish from shifts $23,50,105$, respectively.
\end{lemma}
\begin{proof}
Use free sizes $x,y,y$ with $x<y$ in the order shown below. Each row gives $x+2y+w=1$.
\[
\begin{array}{c|rrr|rr}
 n&x&y&w&\lfloor100x\rfloor&\lfloor100y\rfloor\\ \hline
 50\text{--}120&.28998&.29341&.1232&28&29\\
 23\text{--}49&.27998&.29721&.1256&27&29\\
 50\text{--}120&.27998&.29841&.1232&27&29\\
 50\text{--}120&.26998&.30341&.1232&26&30\\
 105\text{--}120&.25998&.31101&.1180&25&31
\end{array}
\]
At each first shift $y+w<a$ and at each last shift $w<b<\lambda$. For $w=.1232$ use the bound in Lemma~\ref{lem:early_cancellation_equal_free_parts}. At $(n,w)=(23,.1256),(105,.1180)$ the same bound gives $19998331/268800000000$ and $71984581/268800000000$, both above $.000074$.

Let $i,l$ be the last two entries of a row. With one prime of size $w$, adding it to $x$ gives two smallest sizes $y,y$, with zero coefficient by Lemma~\ref{lem:early_cancellation_equal_free_parts}. Adding it to either $y$ gives $2F_{il}=0$ after summation. For $j>l$ with $i+2j<100$ split $w$ into $p,w-p$ with $y+p$ just above $j/100$ and $p<w/2$. Here $2j/100<1-x$. Both pieces exceed $.00002$, so assigning either to $x$ raises its bin. In this case both smallest bins are at least $i+1$ and the second is at least $l$. Their coefficient is zero by the equal case or a preceding row. Placing both on the same $y$ gives $F_{il}=0$. The two remaining assignments give $2F_{ij}=0$.

After the first row take $.28998,.28998,.29684$ with one prime of size $.1232$. The coefficient is $F_{28,28}+2F_{28,29}$, so $F_{28,28}=0$. This completes that row before its use in the later ones.
\end{proof}

\subsection{The norm forced by the missing coefficients}\label{subsec:missing_coefficients}

\begin{definition}[Five ranges]\label{def:missing_coefficients_five_ranges}
For the ranges $2$, $3$--$22$, $23$--$49$, $50$--$104$, $105$--$120$, respectively, define $m:=29,28,27,26,25$ and $K:=420,421,424,427,435$ in that order. Set $D:=1000$ and $h_i:=1-f_i$.
\end{definition}

\begin{definition}[Two-factor form]\label{def:missing_coefficients_two_factor_form}
For integers $10m\le x<K$ define $i(x):=\lfloor x/10\rfloor$. Use the weights $A_x:=\lfloor10^{14}D/((x+1)(D-x-1))\rfloor$ in $M_2:=\sum_x A_x h_{i(x)}^2$.
\end{definition}

\begin{definition}[Three-factor cells]\label{def:missing_coefficients_three_factor_cells}
Take integers $10m\le x\le y\le z<K$ with $x+y+z\in\{998,999\}$. Keep $i(x)\ge28$ or $i(x)+i(y)\ge56$. Let $d$ be the product of the factorials of the multiplicities in $(x,y,z)$.
\end{definition}

\begin{definition}[Three-factor form]\label{def:missing_coefficients_three_factor_form}
Use $A_{xyz}:=\lfloor 10^{14}D/(2d(x+1)(y+1)(z+1))\rfloor$. Over the kept cells define $M_3:=\sum A_{xyz}(h_{i(x)}+h_{i(y)}+h_{i(z)}-2)^2$.
\end{definition}

\begin{lemma}[Contribution of two orders]\label{lem:missing_coefficients_contribution_of_two_orders}
Under \DHLdef{def:early_cancellation_condition}, $10^{14}(\|V_n\|_{[1]}^2-1)\ge M_2+M_3$.
\end{lemma}
\begin{proof}
At the first shift of each range, \DHLdef{def:all_integer_shifts} gives $1000u=K$, and $u$ is nondecreasing. Every size used for the smaller of two factors or for any of three factors lies between $m/100>b$ and $K/D\le u$, with the upper endpoint excluded. On a triple the largest smaller block sum is the largest size, so the retained cut holds in both orders.

For two factors with smaller size $t$ the test equals $h_{\lfloor100t\rfloor}$. The density $1/(t(1-t))$ decreases up to $1/2$. Its right endpoint on $(x/D,(x+1)/D)$ gives the term of \DHLdef{def:missing_coefficients_two_factor_form} after rounding down.

For three factors the three bipartitions isolate the three entries and there is one partition into three blocks. By Lemmas~\ref{lem:early_cancellation_equal_free_parts} and~\ref{lem:early_cancellation_unequal_free_parts}, the coefficient of the latter vanishes on every kept cell. Thus the test equals $h_{i(x)}+h_{i(y)}+h_{i(z)}-2$. For either allowed sum of the integer parts, the first two fractional parts range over a triangle of area $1/2$. Ordering ties divides this area by $d$ by permutation symmetry. Bounding each denominator in \DHLdef{def:factorization_weights_ordered_density} by its upper endpoint gives the stated lower bound. The atom contributes one and all omitted terms are nonnegative.
\end{proof}

\begin{lemma}[Five lower bounds]\label{lem:missing_coefficients_five_lower_bounds}
In the five ranges of \DHLdef{def:missing_coefficients_five_ranges}, cancellation forces $10^5\|V_n\|_{[1]}^2$ above $108661,111663,114478,117121,120099$, respectively.
\end{lemma}
\begin{proof}
Make the constant in the forms the first coordinate, fixed at one. Use in order the coordinates $h_m$ through $h_{\lfloor(K-1)/10\rfloor}$. For each square add its integer weight times the outer product of its coefficient vector. For $M_3$ start the vector at $-2$ in the constant coordinate and add one at each of the three indicated indices, counting repeats. Each variable occurs with positive diagonal weight in $M_2$, so the variable block is positive definite.

To give the integer calculation, for each $x$ in \DHLdef{def:missing_coefficients_two_factor_form} add $A_x$, then run $y$ from $x$ to $K-1$. For each $r=1,2$ take $z=D-x-y-r$ and apply \DHLdef{def:missing_coefficients_three_factor_cells}. The counts and sums before forming the outer products are
\[
\begin{array}{r|r|r|r}
 m&\#(x,y,z)&\sum A_x&\sum A_{xyz}\\ \hline
 29&2882&57223543754556&3832474807277\\
 28&4157&62536369311458&5585819162461\\
 27&5446&68775966153292&7370679925229\\
 26&6746&75131253695538&9187112287964\\
 25&8322&83650130882163&11414945117444
\end{array}
\]
For the last diagonal $e$ and the rest of its column $v$, remove the last row and column and subtract $vv^\top/e$. This minimizes over the last variable by completing its square. Continue with exact fractions until only the constant remains. In the same order the floors of the final entries are
\[
\begin{array}{rrr}
 8661386245003&11663772779960&14478915482035\\
 17121176112984&20099987879951&
\end{array}
\]
Apply Lemma~\ref{lem:missing_coefficients_contribution_of_two_orders}, divide by $10^{14}$ and restore the atom. These bounds allow the other coefficients to be chosen independently at each shift.
\end{proof}

\subsection{The cost of cancellation at the ordered prices}\label{subsec:cancellation_cost}

\begin{definition}[Replacement score]\label{def:cancellation_cost_replacement_score}
Fix any list $j$ of \DHLdef{def:residual_lengths_lists_with_weighted_pair_lift}. At $2\le n\le120$ replace the tests by $V_n$ with any ceilings at least $\|V_n\|_{[1]}^2$. Keep the later tests, ceilings, rows and prices. Write $P_{\rm v}$ for the result in \DHLdef{def:residual_lengths_scores_for_three_lists} and $L_{\rm v}:=G'-P_{\rm v}$.
\end{definition}

\begin{definition}[Early comparison]\label{def:cancellation_cost_early_comparison}
For $2\le n\le120$ let $r_n$ be the corresponding integer in Lemma~\ref{lem:missing_coefficients_five_lower_bounds} divided by $10^5$. Define $k_n:=\lfloor10^{12}(1/\rho_k-1/r_n)\rfloor$ using $k$ and $\rho_k$ of Definitions~\ref{def:initial_block_cuts} and~\ref{def:initial_block_tests_norm_bounds}.
\end{definition}

\begin{definition}[Denominator bounds]\label{def:cancellation_cost_denominator_bounds}
In \DHLdef{def:terminal_payments_four_earlier_positions} use all five right endpoints through $120$ from \DHLdef{def:missing_coefficients_five_ranges} with $b_m:=r_m$. Append the seven endpoints $157$ through $552$ with their caps in Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison}. Use $z:=z'_a$.
\end{definition}

\begin{lemma}[Two denominators]\label{lem:cancellation_cost_two_denominators}
For the original list and the list with early ceilings $r_n$, the row denominators are in $(1,R_a(\sigma)]$.
\end{lemma}
\begin{proof}
For the first five intervals the largest $k$ is respectively $420,423,427,435,438$. By \DHLdef{def:initial_block_tests_norm_bounds} the largest $10^6\rho_k$ on them is respectively $1045884,1060779,1084031,1151086,1194622$. In particular $r_n>\rho_k$ and $k_n>0$. After $120$ the ceilings of the three lists are at most those of \DHLdef{def:additive_test_joined_list} by Lemmas~\ref{lem:residual_length_norms}, \ref{lem:independent_pair_strict_improvements} and~\ref{lem:factor_count_weights_strict_gains}. Apply Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison} for the last seven caps.

Use $\delta_n$ of \DHLdef{def:finite_score_bound_row_differences} with the prices of \DHLdef{def:joint_tests_common_price_columns}. All differences are nonnegative by Cauchy--Schwarz and nesting. For ceilings $v_n\ge1$ the denominator is
\[
 D(v):=1+1/U-\sum_{n=2}^{552}(1/v_n-z)\delta_n>1,
\]
since $\sum_n\delta_n=Y(\sigma)/H^2-1/X_{552}<1/H$. Increasing $v_n$ increases this expression. Replace each $v_n$ by the cap on its interval. Collecting differences at the right endpoints and using $X_m\ge Q_m$ gives the upper bound of \DHLdef{def:cancellation_cost_denominator_bounds} since the caps increase and $1/2>z$.
\end{proof}

\begin{definition}[Linear terms]\label{def:cancellation_cost_linear_terms}
Use \DHLdef{def:fixed_exterior_charge_terms_at_zero_excess_price} with $3\le n\le120$, $Q_n>Q_{n-1}$ and the preceding $k_n,R_a$. Use $c_2:=1/r_2-z$ in place of $c_{12}$ and $d'_a$ for the row mass. Use $Z_*,h_l$ as in \DHLdef{def:fixed_exterior_charge_rounded_sums}.
\end{definition}

\begin{lemma}[Loss on replacement]\label{lem:cancellation_cost_loss_on_replacement}
Under \DHLdef{def:early_cancellation_condition} at all early shifts, $P^{[j]}-P_{\rm v}\ge 10^{-28}Z_*-\sum_l\sigma_l h_l$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:missing_coefficients_five_lower_bounds} it suffices to upper bound the replacement score with early ceilings $r_n$, since the payment decreases as the denominator increases. The common base cancels. By \DHLdef{def:finite_score_bound_recovery} the row loss is $d'_a$ times the difference of the two reciprocal denominators. The increase of the denominator is at least $10^{-12}\sum_{n=3}^{120}k_n\delta_n$, dropping the nonnegative term at $2$. Bound both denominators by \DLT{cancellation_cost_two_denominators}.

For each positive change in $Q_n$ use $X_{n-1}=Q_{n-1}+B_{n-1}(\sigma)$ and $X_n\ge Q_n+B_{n-1}(\sigma)$ from \DHLdef{def:terminal_payments_dependence_on_prices}. This gives the summand of \DLT{terminal_payments_positive_lower_sum}. The upper bound $R_a$ is concave since the cap differences are nonnegative and $Y$ is convex. Its derivative at zero in column $l$ is $c_2 q_l\mathbf1_{l\in A_a}/H^2$ by telescoping. Thus the tangent inequality of Lemma~\ref{lem:fixed_exterior_charge_lower_bound_at_original_prices} at zero applies with precisely the slopes of \DHLdef{def:cancellation_cost_linear_terms}. Rounding the constant down and the slopes up proves the assertion since $\sigma_l\ge0$.
\end{proof}

\begin{lemma}[Early sums]\label{lem:cancellation_cost_early_sums}
The constant $Z_*$ equals $10164127338253997602353278$. The rounded slopes satisfy $10^{28}\sum_l h_l=39479348271025363290851680$.
\end{lemma}
\begin{proof}
Compute $k_n$ by integer division. Over $2\le n\le120$ their sum is $5256318314233$ and $\sum nk_n=267356329291944$. For each group $r$ accumulate the integers $10^{14}q_l$ from \DHLdef{def:lengths_for_parity_tests} downwards at $b_{lr}$ and $\widetilde f_{lr}$ as in Lemma~\ref{lem:fixed_exterior_charge_linear_terms}. In row $a=(i,r)$ read the first sum at $i$ for $H$ and the second at $\max(5646,i-n)$ for $Q_n$, dividing by $10^{14}$. With $Y(0)=H$ use all twelve caps to form $R:=10^{-24}\lceil10^{24}R_a(0)\rceil$.

At each included position add the floor of $10^{16}d'_a k_n(1/Q_{n-1}-1/Q_n)/R^2$. The counts and sums are
\[
\begin{array}{c|r|r}
 n&\#&\text{sum}\\ \hline
 3\text{--}22&128718&2866268769120560731399747\\
 23\text{--}49&168806&3337103330307968368681767\\
 50\text{--}104&328588&3644150920902880737719772\\
 105\text{--}120&91730&316604317922587764551992
\end{array}
\]
For the slopes take $Z_{an}$ before rounding. Multiply by $2c_2/(RH^2)$ and $1/Q_{n-1}+1/Q_n$ separately. For each product $v$ enter $1+\lfloor10^{40}v\rfloor$ at $i$ in the first array or $i-n+1$ in the second. In each group sum upwards through $b_{lr}$ and $\widetilde f_{lr}$ respectively. Multiply the sum over groups by $10^{-12}q_l$ and take the ceiling for $10^{28}h_l$. Its maximum is $4575154780950689348725612$ at $l=938$. Adding the entries gives the second assertion.
\end{proof}

\begin{definition}[Charge allocation]\label{def:cancellation_cost_charge_allocation}
In Definitions~\ref{def:four_fixed_exterior_charge_coefficients} and~\ref{def:fixed_exterior_charge_allocation_to_slopes} keep the charges before the thirteen changes. Use the rounded slopes from \DHLdef{def:cancellation_cost_linear_terms} with $\lambda:=6/5$ and $\xi:=3\cdot10^{-9}$ for the allocation.
\end{definition}

\begin{lemma}[Deduction for the prices]\label{lem:cancellation_cost_deduction_for_prices}
We have $10^{28}\sum_l\sigma_l h_l\le628250302713616966716582$.
\end{lemma}
\begin{proof}
Multiply the four columns $C_{ld}$ in Definition~\ref{def:four_fixed_exterior_charge_coefficients} by $10^{14}q_l$ to obtain $10^{68}a_{ld}$. Subtract $\lfloor10^{28}\lambda a_{l0}\rfloor$ from $10^{28}h_l$. The maximum occurs at $l=4$ and equals $21887751322064655008<10^{28}\xi$. Since $10^{68}a_{l0}$ is an integer, rounding $u_l$ up at $68$ places gives $u_l\le a_{l0}$. Exactly $761$ entries of the following list are positive.
\[
 10^{68}u_l=\lceil 5\cdot10^{40}(10^{28}h_l-3\cdot10^{19})_+/6\rceil.
\]

Subtract $10^{68}u_l$ in the first column only and take $p_{ld}:=\lfloor\sqrt{10^{68}a'_{ld}}\rfloor$. Accumulating over $1\le l\le938$ gives
\[
 \begin{aligned}
 H_*&:=\lfloor 10^{-34}\sum_l(10^{68}u_l+(\sum_d p_{ld})^2)\rfloor\\
 &=61157145236882762872252015172159.
 \end{aligned}
\]
The proof of Lemma~\ref{lem:fixed_exterior_charge_controlling_all_excess_prices} applies to $h_l$ itself since $h_l\le\xi+\lambda u_l$. Use $T=9.0294494394591525$ from \DLT{terminal_payments_price_sum} and $10^{24}\widehat C_1^{\rm p}<6168046141957479053237$ from \DLT{parity_tests_recomputed_charges}. The required integer is the ceiling of
\[
 3\cdot10^{19}T+\frac65(10^4\cdot6168046141957479053237-10^{-6}H_*).
\]
\end{proof}

\begin{lemma}[Obstruction to cancellation by changing coefficients]\label{lem:coefficient_cancellation_obstruction}
If \DHLdef{def:early_cancellation_condition} holds through shift $120$, all three replacement scores satisfy $P_{\rm v}<.999852962$ and $L_{\rm v}/B'>1.00566$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:cancellation_cost_loss_on_replacement}, \ref{lem:cancellation_cost_early_sums} and~\ref{lem:cancellation_cost_deduction_for_prices},
\[
 10^{28}(P^{[j]}-P_{\rm v})\ge9535877035540380635636696.
\]
For all three lists Lemma~\ref{lem:residual_lengths_score_after_capped_lift} gives $10^{28}(P^{[j]}-1)<8065495370497302557598258+61484$. Subtraction yields
\[
 e:=1470381665043078077976954<10^{28}(1-P_{\rm v}).
\]
With $b:=25946497296160978149241$ we have $10e-566b=18099180803667147299134>0$. By Lemma~\ref{lem:radial_masses_budget}, $0<10^{24}B'<b$, so $L_{\rm v}/B'=1+(1-P_{\rm v})/B'>1.00566$.

The restriction concerns cancellation within a fixed selection of the small primes in the unmarked expansion. It permits arbitrary real coefficients at each early shift. It does not apply to estimates combining different selections, to a different expansion of the prime factors, or to cancellation against exterior terms.
\end{proof}

\begin{definition}[Largest block]\label{def:cancellation_cost_largest_block}
For $420\le k\le458$ put $u:=k/1000$ and $b:=1-2u$. Retain the prime atom and the lists with $\alpha_1\ge b$ and $s<u$ as in \DHLdef{def:initial_block_cuts}. In a partition into three blocks let $x\le y\le z$ be the block sums.
\end{definition}

\begin{definition}[Two counts per pair]\label{def:cancellation_cost_two_counts_per_pair}
Put $e:=1$ if a block of sum $z$ is a singleton, and $e:=0$ otherwise. In \DHLdef{def:initial_block_tests_partition_counts} add the three-block contribution at $(e,\lfloor100x\rfloor,\lfloor100y\rfloor)$. After the single indices use the pairs of \DHLdef{def:initial_block_tests_indices} first at $e=0$, then at $e=1$.
\end{definition}

\begin{definition}[Two choices of support]\label{def:cancellation_cost_two_choices_of_support}
For $i=0$ use all the counts. For $i=1$ omit a three-block contribution if $e=0$ and $x+y\ge u$. In both cases retain $v_0:=1$ and all bipartitions. Denote the resulting vector by $v$.
\end{definition}

\begin{lemma}[Orders]\label{lem:cancellation_cost_orders}
Only orders $p\le11$ occur. In the composite integrals one may omit $pb\ge1$ and $\lfloor p/2\rfloor b\ge u$.
\end{lemma}
\begin{proof}
Here $12b\ge1.008$. The first omission follows from the total mass one, with equality confined to a null set. For the second, take any $\lfloor p/2\rfloor$ entries against the remainder. Each side has sum at least $u$, contrary to the cut on $s$.
\end{proof}

\begin{definition}[Marked coefficients]\label{def:cancellation_cost_marked_coefficients}
For each $(k,i)$ extend Definitions~\ref{def:initial_block_tests_cells}--\ref{def:initial_block_tests_integer_coefficients} through order eleven, omitting the orders of \DLT{cancellation_cost_orders}. Use $N:=100$ at orders eight through eleven. Form $M$ from the new $v$ and make the $200$ passes for $c$.
\end{definition}

\begin{definition}[Marked tests]\label{def:cancellation_cost_marked_tests}
Write $H_{ki}:=10^{-5}c^{\mathsf T}v$ on retained lists, zero elsewhere. Use the squarefree integer convention of \DHLdef{def:initial_block_tests_test}, with these same counts and cuts. At the prime atom set $H_{ki}:=1$.
\end{definition}

\begin{lemma}[Integer products]\label{lem:cancellation_cost_integer_products}
All one-variable products of Lemma~\ref{lem:residual_lengths_products_of_weighted_lifts} hold simultaneously for the $H_{ki}$.
\end{lemma}
\begin{proof}
On a contributing composite the sizes are at least $.084$. The prime labels are distinct on squarefree integers. Block ordering, ties, bins, the cut on $s$ and the extra cut for $i=1$ use finitely many linear comparisons. A tie between disjoint blocks lies on a null hyperplane. On each remaining piece use the partial summations of Lemma~\ref{lem:initial_block_tests_local_products} with $.084$ in place of $.124$. For a pair lift on the other side the residual list consists of the unselected primes, still of sizes at least $.084$. Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} applies there after rescaling the sizes from base $m$ to base $x$ and omitting strips about the cut boundaries. Indeed its subset calculation needs only a bounded number of prime factors separated from zero. The rescaling factor tends uniformly to one. The new tests are bounded, so the strips have vanishing contribution by the same partial summations. The prime atom is evaluated separately. This also proves the assertion for two of the new tests.
\end{proof}

\begin{lemma}[Separation of the prime]\label{lem:cancellation_cost_separation_of_prime}
For $m>x$ and $e=1$ the largest block is a prime $q>x^{1/3}$. Every divisor of $m$ at most $x^{.314}$ divides $m/q$.
\end{lemma}
\begin{proof}
The singleton represents a prime and $3z\ge1$. Thus $q=m^z>x^{1/3}$, which proves both claims. In particular any sum $S_D(m)$ of \DHLdef{def:ordered_slices_divisor_sums_on_integers} with this divisor cutoff equals $S_D(m/q)$ exactly. On squarefree integers the ordered three-factor formula of Lemma~\ref{lem:initial_block_tests_local_products} is valid with the additional test of primality of the largest block. The six orders of each partition still have the same weight.
\end{proof}

\begin{lemma}[Unmarked assignments]\label{lem:cancellation_cost_unmarked_assignments}
For $i=1$ and $k=\lceil1000t_n\rceil$, $2\le n\le120$, every unmarked assignment of \DHLdef{def:early_cancellation_assignments} has zero three-block coefficient.
\end{lemma}
\begin{proof}
Write the triple coefficient as $A+(B-A){\bf1}_{e=1}$, with $A$ the coefficient for a nonsingleton largest block and $B$ that for a singleton. Keep the prime in the second term unexpanded. Among the remaining three-block terms $x+y<u$ is required. In each assignment the largest block has size at most $\max_l z_l+w<a\le u$, so the other two have total above $1-u>u$. This proves the vanishing. The prime terms are separate sums and still have to be estimated. \DLT{coefficient_cancellation_obstruction} uses one coefficient per pair of bins regardless of the primality of the largest block.
\end{proof}

\begin{definition}[Marked cell bounds]\label{def:cancellation_cost_marked_cell_bounds}
Use the verification mesh and regions of Lemma~\ref{lem:initial_three_block_bounds}, extended by $N:=100$ above order seven, with the omissions of \DLT{cancellation_cost_orders}. Keep the same $L_A,U_A$, discard rule and single-index intervals. For each triple set $w:=\max_A L_A$, $w':=\max_A U_A$ over its blocks.
\end{definition}

\begin{definition}[Triple intervals]\label{def:cancellation_cost_triple_intervals}
For each allowed bin pair in Lemma~\ref{lem:initial_three_block_bounds} try all blocks $A$ with $U_A\ge w$. Use the entry for $e:={\bf1}_{|A|=1}$, zero for a missing index. For $i=1,e=0$ also use zero when $w'+1\le N(1-u)$.
\end{definition}

\begin{definition}[Norm ceilings]\label{def:cancellation_cost_norm_ceilings}
Take the extrema over all trials for each triple. Form $V,R$ as in Lemma~\ref{lem:initial_three_block_bounds}. Sum $\lceil10^8 C_a V^2/R\rceil$ over all kept regions to obtain $D_{ki}$. Set $r_{ki}:=\lceil D_{ki}/10^6\rceil$ and $\rho_{ki}:=1+10^{-12}r_{ki}$.
\end{definition}

\begin{lemma}[Bounds at all orders]\label{lem:cancellation_cost_bounds_at_all_orders}
For both choices and every $k$ we have $1\le\|H_{ki}\|_{[1]}^2\le\rho_{ki}$.
\end{lemma}
\begin{proof}
The largest sum $z$ satisfies $w\le Nz<w'+1$, and its block has $U_A\ge w$. The true pair is present by monotonicity of the first two order statistics. On a retained list either $z<u$ or $z>1-u$, by the bipartition at the largest block. Moreover
\[
 w'+1-w\le\max_A(U_A+1-L_A)\le\lfloor p/2\rfloor\le5,
\]
where the first step takes a maximizer for $w'$, the second uses the fractional sum bounds of Lemma~\ref{lem:initial_three_block_bounds} and the third uses \DLT{cancellation_cost_orders}. In particular $5<N(1-2u)$. Thus $w'+1>N(1-u)$ precludes $z<u$, and $w'+1\le N(1-u)$ precludes $z>1-u$. This justifies the zero test, including cells meeting a cut. If largest blocks tie, a singleton is tried whenever one attains the maximum.

Adding the intervals includes the actual signed sum. Squaring gives the bound $10^{-10}V^2$, valid also where the test is zero. For $p=4,j=2$ use the eight equal volumes of Lemma~\ref{lem:initial_block_tests_subdivision_at_order_four}. Sum over labelled regions before dividing by $d_a$, since permutations of tied cells preserve the actual square. The density bound of Lemma~\ref{lem:initial_block_tests_cell_mass} uses the same vertex argument in every dimension. Thus $D_{ki}$ bounds $10^{18}$ times the composite integral. The prime atom contributes one.
\end{proof}

\begin{lemma}[Evaluation of the ceilings]\label{lem:cancellation_cost_evaluation_of_ceilings}
For $420\le k\le458$, the sums of $r_{k0}$ and $r_{k1}$ are $2413328501772$ and $4657681327307$, respectively.
\end{lemma}
\begin{proof}
For each mesh, order and $1\le j<p$, start with remainder $N-j$. Choose each entry from the preceding one up to the floor of the remainder divided by the number of entries left, starting at $\lfloor Nb\rfloor$. Subtract the entry and continue, using the final remainder as the last entry. Enumerate bipartitions by the block containing index one. For triples choose this block, then the block containing the first unused index. Use the rest for the third block. Require every block to be nonempty.

For the coefficient calculation compare block sums in units of $1/(pN)$, assigning $pa_l+j$ to coordinate $l$. At each retained representative add $\lfloor10^{14}C_a\rfloor v_s v_t$ to $M_{st}$ for every pair of nonzero entries. After the passes of \DHLdef{def:initial_block_tests_integer_coefficients}, the sums of the nonconstant coefficients at $k=420,440,458$ are
\[
\begin{array}{c|rrr}
 i&420&440&458\\ \hline
 0&25012797&53087337&92404354\\
 1&24240032&48040391&62744464
\end{array}
\]
On the verification mesh use \DHLdef{def:cancellation_cost_triple_intervals} with these rules at every $k$. For example, the ten order contributions to $D_{458,0}$, in successive pairs, are
\[
\begin{array}{rr}
27489087831449463&13710935189832466\\
74520379757107529&32663340578219117\\
90620541540714206&35249280142209448\\
40073648055924680&6068363116710046\\
387703262751935&16107845901962
\end{array}
\]
Rounding once after summing the orders gives $r_{458,0}=320799387321$. Summing the rounded values in the indicated inclusive ranges gives
\[
\begin{array}{c|rr}
 k&\sum r_{k0}&\sum r_{k1}\\ \hline
420\text{--}429&22371729139&93520731291\\
430\text{--}439&74623253739&264144647669\\
440\text{--}449&394288569472&1117369708914\\
450\text{--}458&1922044949422&3182646239433
\end{array}
\]
Adding each column proves the claim.
\end{proof}

\begin{definition}[Lists for the largest block]\label{def:cancellation_cost_lists_for_largest_block}
Start with list $[3]$ of \DHLdef{def:residual_lengths_lists_with_weighted_pair_lift}. Put $N_0:=260$, $N_1:=244$. For $2\le n\le N_i$ replace the test and its ceiling by $H_{ki},\rho_{ki}$ at $k:=\lceil1000t_n\rceil$. Denote the resulting lists by $T_n^{(i)},\nu_n^{(i)}$.
\end{definition}

\begin{definition}[Payments for marked blocks]\label{def:cancellation_cost_payments_for_marked_blocks}
Use \DHLdef{def:joint_tests_payments_at_both_lists} at the unchanged prices of \DHLdef{def:joint_tests_common_price_columns} with these lists. Denote the recoveries and payments by $g_a^{(i)},E_a^{(i)}$. Put $P^{(i)}:=A^{\rm a}+\sum_a E_a^{(i)}$ and $L^{(i)}:=G'-P^{(i)}$.
\end{definition}

\begin{lemma}[Comparison at each position]\label{lem:cancellation_cost_comparison_at_each_position}
We have $1\le\nu_n^{(i)}\le\nu_n^{[3]}$, strictly on the right at each replacement. On every active row $0\le g_a^{[3]}\le g_a^{(i)}<U_a$.
\end{lemma}
\begin{proof}
Use $k=\max(420,\lceil(13429760+4625n)/32000\rceil)$ from \DHLdef{def:all_integer_shifts} through $260$. In each range subtract $10^{12}+r_{ki}$ from the old ceiling scaled by $10^{12}$, using \DHLdef{def:initial_block_tests_norm_bounds} through $120$ and the third choice in Lemma~\ref{lem:residual_length_norms} thereafter. The sums of the new scaled ceilings and lower bounds for the differences are
\[
\begin{array}{c|c|rr}
 i& n&\text{sum}&\text{lower bound}\\ \hline
0&2\text{--}120&119495153489452&44581109180\\
0&121\text{--}260&154715948956780&55880323346\\
1&2\text{--}120&120876202982283&39994296164\\
1&121\text{--}244&144546299874096&1
\end{array}
\]
The lower bound one for the ceilings follows from nonnegativity of $r_{ki}$. The row comparison follows from the nonnegative increments in \DLT{joint_tests_comparison_on_each_row} and its upper bound using only $\nu_n\ge1$.
\end{proof}

\begin{lemma}[Marked payments]\label{lem:cancellation_cost_marked_payments}
The sums of $\lfloor10^{28}E_a^{(i)}\rfloor$ are $146018487436271940721712007$ and $134386085513312957654187078$, respectively.
\end{lemma}
\begin{proof}
Use the new ceilings in Definitions~\ref{def:joint_tests_two_directed_sums} and~\ref{def:joint_tests_change_of_set}. \DLT{joint_tests_enclosure_of_each_recovery} applies since the sets are unchanged and $1/\nu_n^{(i)}\ge z$. At the upper endpoints compute $\lceil10^8\max_a g/U_a\rceil$ separately on groups zero through five and six through seven. This gives $98997625$ and $99044434$ for $i=0$, then $98006709$ and $98180524$ for $i=1$. At both endpoints compute
\[
 \lfloor 10^{28}d'_a U_a g/((1+U_a)(U_a(1+U_a)-g))\rfloor.
\]
The argument is increasing by \DLT{joint_tests_comparison_on_each_row}. For each list both floors agree on each of the $11484$ rows. Adding over groups gives
\[
\begin{array}{c|rr}
 &i=0&i=1\\ \hline
0\text{--}2&144728570099717005026006613&133220610143611670281521189\\
3\text{--}5&859556440809859900194935&766272525069075172805657\\
6\text{--}7&430360895745075795510459&399202844632212199860232
\end{array}
\]
The column sums give the stated integers.
\end{proof}

\begin{lemma}[Gain from the largest block]\label{lem:cancellation_cost_gain_from_largest_block}
We have $P^{(0)}>1.0053216314967225043705892007$ and $P^{(0)}-P^{[3]}>.0045150819596727741148282265$.
\end{lemma}
\begin{proof}
Put $a_*:=990719782753095310298419$ and $S_i:=\sum_a\lfloor10^{28}E_a^{(i)}\rfloor$. For $D_i:=10^4(a_*-1)+S_i-10^{28}$, \DLT{cancellation_cost_marked_payments} gives
\[
 D_0=53216314967225043705892007,\qquad D_1=41583913044266060638367078.
\]
The base interval of \DLT{additive_test_base_for_joined_list} and the $11484$ rounding errors give $D_i<10^{28}(P^{(i)}-1)<D_i+61484$. For the gain the same base cancels. Subtract $100867667839544199573418258+11484$ from $S_0$ by Lemma~\ref{lem:residual_lengths_payment_sums}.
\end{proof}

\begin{lemma}[Two ratios]\label{lem:cancellation_cost_two_ratios}
The floors of $10^{20}(1-L^{(i)}/B')$ are $20510018889948156807$ and $16026792583837041206$, both with nonzero fractional part.
\end{lemma}
\begin{proof}
Write $q_i$ for these integers and put $b_*:=25946497296160978149240$. Direct multiplication using \DLT{cancellation_cost_gain_from_largest_block} gives
\[
\begin{array}{c|rr}
 i&10^{16}D_i-q_i(b_*+1)&(q_i+1)b_*-10^{16}(D_i+61484)\\ \hline
 0&4108772586769883966513&21202374690501146025920\\
 1&19135729800316665375354&6179900703260475732680
\end{array}
\]
Both differences are positive. Since $b_*<10^{24}B'<b_*+1$ by Lemma~\ref{lem:radial_masses_budget}, they give $q_i<10^{20}(P^{(i)}-1)/B'<q_i+1$. Now use $L^{(i)}=G'-P^{(i)}$ and $B'=G'-1$.
\end{proof}

\begin{definition}[Signed comparison for marked blocks]\label{def:marked_block_signed_comparison}
Use \DHLdef{def:joint_tests_signed_form_for_combined_list} with the new lists and recoveries. Denote the form by $\mathcal Q^{(i)}$, the remainder by $\mathcal R^{(i)}$, the sum of images by $Z^{(i)}$ and the threshold by $T^{(i)}$.
\end{definition}

\begin{lemma}[Marked square]\label{lem:cancellation_cost_marked_square}
For each $i$ and every $W$, $\mathcal Q^{(i)}(W)\ge P^{(i)}+\mathcal R^{(i)}(W)+\|W-Z^{(i)}\|^2$ and $\mathcal Q^{(i)}(W)-1=\|W\|^2-T^{(i)}$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:cancellation_cost_integer_products} and~\ref{lem:cancellation_cost_bounds_at_all_orders} give the representatives and the new norm bounds. Each discarded part on rough lists has $s\ge u\ge t_n$. At each position the expansion of \DLT{finite_score_bound_signed_square} gives $2h_{an}-\|w_{an}\|^2\ge(1/\nu_n^{(i)}-z)/z^2$. Sum with weights $z^2 U_a^2\delta_n$ to obtain $g_a^{(i)}$ on the right. \DLT{cancellation_cost_comparison_at_each_position} permits the choice $\xi_a:=U_a\sqrt{d'_a}/(U_a(1+U_a)-g_a^{(i)})$. Apply Lemma~\ref{lem:restricted_multipliers_signed_square}, leaving the cross products of distinct rows in $\mathcal R^{(i)}$. The identity follows from \DLT{integer_shifts_exact_energy_difference}.

The energy floors of \DLT{joint_tests_combined_square} agree at both endpoints from \DLT{cancellation_cost_marked_payments} on every row. Their sums are $221484920288239803024468295$ and $173163511271348638972164543$. Adding $10^{28}-10^4(a_*+4)$ with $a_*$ of \DLT{cancellation_cost_gain_from_largest_block} gives
\[
 t_0:=314287092757286700040238295,\qquad t_1:=265965683740395535987934543.
\]
\DLT{additive_test_base_for_joined_list} and the row errors give $t_i<10^{28}T^{(i)}<t_i+61484$.
\end{proof}

\subsection{Simultaneous pair sums in the five-factor integral}\label{subsec:joint_pair_integral}

\begin{definition}[Graph of a fractional slice]\label{def:joint_pair_integral_graph_of_fractional_slice}
In \DHLdef{def:initial_block_tests_cells} take $p:=5$ and $N:=1000$. Join $r$ and $s$ when $\xi_r+\xi_s>1$. For each labelled graph $G$ define $w_{jG}$ as $288$ times the volume giving $G$ in the first four fractional coordinates, before ordering ties.
\end{definition}

\begin{lemma}[Possible graphs]\label{lem:joint_pair_integral_possible_graphs}
At $j=1$ the graph is empty. At $j=2$ it is empty, a star or a triangle, allowing isolated vertices. Complementation takes slice $j$ to slice $5-j$ and preserves volume.
\end{lemma}
\begin{proof}
At total one no edge is possible. At total two any two edges meet, since disjoint edges would already have total above two. If the edges $rs$ and $rt$ occur, an edge avoiding $r$ must be $st$. Once these three edges occur, every edge meeting all three belongs to the triangle. If there is no such edge avoiding $r$, all edges have common vertex $r$. The map $\xi_l\mapsto 1-\xi_l$ in every coordinate complements all decisions off the null hyperplanes $\xi_r+\xi_s=1$. Its absolute Jacobian in the first four coordinates is one.
\end{proof}

\begin{lemma}[Joint volumes]\label{lem:joint_pair_volumes}
At total two the volumes requiring $h=1,2,3,4$ fixed edges of a star, with all other edges unrestricted, are $36,12,6,4$ in units of $1/288$. A fixed triangle has volume $3/288$.
\end{lemma}
\begin{proof}
Fix the central coordinate $v$. Subtract $1-v$ from each of the $h$ specified neighbors. The remaining four coordinates have total $t:=2-h+(h-1)v$. For $h\ge2$ we have $t\le v$, so the upper bounds are automatic. The volume is
\[
 \int_0^1 \frac{(t_+)^3}{6} \mathrm d v=\frac{1}{24(h-1)}.
\]
For $h=1$ the total is one and the designated neighbor has upper bound $v$. Subtracting its excess simplex gives $\int_0^1 (1-(1-v)^3) \mathrm d v/6=1/8$.

For a triangle let $s$ be the sum on its vertices. The three inequalities require each of these coordinates to be below $s-1$, and $3/2<s<2$. Replacing each by $s-1-\xi_l$ gives three positive coordinates of sum $2s-3\le s-1$. At fixed $s$ the change has absolute determinant one in the first two coordinates. The other two entries sum to $2-s$, so the volume is
\[
 \int_{3/2}^2 \frac{(2s-3)^2(2-s)}{2} \mathrm d s=\frac1{96}.
\]
Here any one coordinate can be eliminated by the total constraint with unit Jacobian.
\end{proof}

\begin{lemma}[Individual volumes]\label{lem:joint_pair_integral_individual_volumes}
At $j=2$ the weights of the empty graph, the stars of degrees one through four and the triangle are $2,1,1,2,4,3$, respectively. At $j=1$ the empty graph has weight $12$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:joint_pair_integral_possible_graphs} and~\ref{lem:joint_pair_volumes}. The four-edge star is maximal. A three-edge star has weight $6-4=2$. A two-edge star has weight $12-2\cdot2-4-3=1$, allowing for the two three-edge extensions, the full star and the triangle. A single edge has two possible centers for larger stars and belongs to three triangles. Its weight is
\[
 36-2(3\cdot1+3\cdot2+4)-3\cdot3=1.
\]
The numbers of labelled graphs in the stated order are $1,10,30,20,5,10$. The total at $j=2$ is $288(2^4-5)/24=132$ by Lemma~\ref{lem:initial_block_tests_cell_mass}. Removing the nonempty graphs leaves $132-10-30-40-20-30=2$. At $j=1$ the total is $288/24=12$.
\end{proof}

\subsection{Five-factor bounds for the two marked tests}\label{subsec:marked_pair_tests}

\begin{definition}[Block floors]\label{def:marked_pair_tests_block_floors}
For a cell and a graph define $l_{\{r\}}:=a_r$ and $l_{\{r,s\}}:=a_r+a_s+{\bf1}_{rs\in G}$. For three or four indices define $l_A:=999-l_{A^c}$. Discard the graph in this cell if $\min(l_A,l_{A^c})\ge k$ for some nonempty proper subset $A$.
\end{definition}

\begin{definition}[Bounds on each graph]\label{def:marked_pair_tests_bounds_on_each_graph}
For $i=0,1$ use Definitions~\ref{def:cancellation_cost_marked_cell_bounds}--\ref{def:cancellation_cost_norm_ceilings} with both $L_A$ and $U_A$ set to $l_A$ and the same coefficients $c$. Denote the resulting $V$ by $V_{aG}$, zero on discarded graphs. Use every block tied for the largest floor as a possible largest block.
\end{definition}

\begin{definition}[Fifth order sum]\label{def:marked_pair_tests_fifth_order_sum}
For each $(k,i)$ let $U_{ki}$ be the sum over all cells of \DHLdef{def:joint_pair_integral_graph_of_fractional_slice} of the integers
\[
 \lceil\frac{10^{11}\sum_G w_{jG} V_{aG}^2}{288d_a\prod_{r=1}^5(a_r+{\bf1}_{r>5-j})}\rceil.
\]
\end{definition}

\begin{lemma}[Integral bound]\label{lem:marked_pair_tests_integral_bound}
The order five contribution to $10^{18}\|H_{ki}\|_{[1]}^2$ is at most $U_{ki}$.
\end{lemma}
\begin{proof}
For singletons and pairs the floors of $1000\alpha_A$ are precisely those in \DHLdef{def:marked_pair_tests_block_floors}. Off a null set the floors of complementary sums add to $999$. Thus all block floors are fixed. Since $1000b=1000-2k$ is integral, the first coordinate cut is automatic on these cells. The graph test is equivalent to the cut on $s$ off null boundaries. It suffices to test the five singletons and ten pairs.

For a bipartition use the smaller floor divided by ten and rounded down. For a triple sort the three floors and divide the first two by ten, again rounding down. If the maximum floor is $m$, use the mark of each block attaining $m$. For $i=1$ an unmarked term is zero if $m<1000-k$ since then $z<1-u$. For $m\ge1000-k$ it is included off the boundary. This bounds the entire signed sum by the interval in \DHLdef{def:marked_pair_tests_bounds_on_each_graph}, even when two different marks are possible. Its square after scaling is at most $10^{-10}V_{aG}^2$.

The density bound in Lemma~\ref{lem:initial_block_tests_cell_mass} applies throughout each graph. Sum the labelled volumes of \DLT{joint_pair_integral_individual_volumes} and their complements before dividing by $d_a$. This division uses the symmetry of the actual integrand under permutations within each tied group. Multiplying by $10^{18}$ gives the factor $10^{18}10^{-10}N=10^{11}$. Rounding upwards once per cell gives the result.
\end{proof}

\begin{definition}[Revised norm ceilings]\label{def:marked_pair_tests_norm_ceilings}
Use $420\le k\le K_i$ with $K_0:=458$ and $K_1:=455$. Let $O_{ki}$ be the order five part of $D_{ki}$ in \DHLdef{def:cancellation_cost_norm_ceilings}. Define $r'_{ki}:=\lceil(D_{ki}-O_{ki}+U_{ki})/10^6\rceil$ and $\rho'_{ki}:=1+10^{-12}r'_{ki}$.
\end{definition}

\begin{lemma}[Norm comparisons]\label{lem:marked_pair_tests_norm_comparisons}
For each indicated pair $1\le\|H_{ki}\|_{[1]}^2\le\rho'_{ki}<\rho_{ki}$. The sums of $r'_{ki}$ over $k$ are $2223964313358$ and $2908337332202$ for $i=0,1$, respectively.
\end{lemma}
\begin{proof}
Keep the prime and all other orders in \DLT{cancellation_cost_bounds_at_all_orders}. Use \DLT{marked_pair_tests_integral_bound} at order five. To evaluate this change, retain the coefficients from \DLT{cancellation_cost_evaluation_of_ceilings}. At $k=455$ their nonconstant sums are $89449184$ and $61653722$. For each $j=1,2,3,4$ choose the five entries in increasing order allowing equality, starting at $1000-2k$ with remainder $1000-j$. Bound the next entry by the floor of the remainder divided by the number still to be chosen. Subtract it and use the final remainder for the last entry.

At $j=2$ take the empty graph, each single edge, each choice of a center and two to four neighbors, and each choice of three vertices for a triangle. Use complements at $j=3$. At the other totals use the unique graph. On each surviving graph start both endpoints at $10^5$. Subtract the single coefficients for all $15$ bipartitions. Add the lower and upper coefficients separately for the $10$ triples of block sizes $(1,1,3)$ and the $15$ of sizes $(1,2,2)$. Square the larger absolute endpoint, multiply by the graph weight and add before taking the ceiling in \DHLdef{def:marked_pair_tests_fifth_order_sum}.

Summing first over $k$ in the indicated ranges gives
\[
\begin{array}{c|c|r|r|r}
 i&k&\sum O_{ki}&\sum U_{ki}&\sum r'_{ki}\\ \hline
 0&420\text{--}429&7289674994363444&4027458591122742&19109512733\\
 0&430\text{--}439&25752083662278226&12211237438260913&61082407513\\
 0&440\text{--}449&107919993867658596&53187782523613215&339556358127\\
 0&450\text{--}458&269466599072123243&151637684635544569&1804216034985\\ \hline
 1&420\text{--}429&6501779383099579&4935873950375030&91954825857\\
 1&430\text{--}439&59579880481293252&34437182780727738&239001949968\\
 1&440\text{--}449&408743235110214825&260871571087724299&969498044890\\
 1&450\text{--}455&484867635580915243&331888898800340275&1607882511487
\end{array}
\]
For example, at $(458,0)$ the fifth sum changes from $32663340578219117$ to $21533199335651176$. The sum over all orders before the change is $320799387320820852$, giving $r'_{458,0}=309669246079$. Subtracting the rounded integers separately for each $k$ gives minima of $r_{ki}-r'_{ki}$ equal to $178352458$ and $46534262$. Adding the last column proves the two totals.
\end{proof}

\subsection{Row gains from the five-factor bounds}\label{subsec:row_gains}

\begin{definition}[Lists and payments]\label{def:row_gains_lists_and_payments}
In Definitions~\ref{def:cancellation_cost_lists_for_largest_block} and~\ref{def:cancellation_cost_payments_for_marked_blocks} keep the tests, base and prices. Through $N_i$ replace $\rho_{ki}$ by $\rho'_{ki}$ at the same $k$. Denote the new ceilings by $\nu'_{n}$ for fixed $i$. Write $g'_{a},E'_{a}$ for the resulting values, $P_{\rm g}^{(i)}:=A^{\rm a}+\sum_a E'_a$ and $L_{\rm g}^{(i)}:=G'-P_{\rm g}^{(i)}$.
\end{definition}

\begin{definition}[Upper bounds on intervals]\label{def:row_gains_upper_bounds_on_intervals}
Through $N_i$ end an interval at the last occurrence $m$ of each $k$ and use $b_m:=\max_{2\le n\le m}\nu_n^{(i)}$. For $i=1$ add $m=260$ with $b_m:=1.428$. For both lists append $310,360,414,552$ with the caps of Lemma~\ref{lem:fixed_exterior_charge_bounds_along_comparison}.
\end{definition}

\begin{definition}[Reciprocal gains]\label{def:reciprocal_row_gains}
With these endpoints use $R_a(x)$ and $c_m$ of \DHLdef{def:terminal_payments_four_earlier_positions} at $z:=z'_a$. For $2\le n\le N_i$ define $\kappa_n:=\lfloor10^{12}(1/\nu'_n-1/\nu_n^{(i)})\rfloor$.
\end{definition}

\begin{lemma}[Denominator comparison]\label{lem:row_gains_denominator_comparison}
On each row $0\le g_a^{(i)}\le g'_a<U$ and $1<D(g'_a)\le D(g_a^{(i)})\le R_a(\sigma)$, where $D(g):=1+1/U-g/U^2$.
\end{lemma}
\begin{proof}
\DLT{marked_pair_tests_norm_comparisons} gives $1\le\nu'_n\le\nu_n^{(i)}$. The increments $\delta_n$ of \DHLdef{def:finite_score_bound_row_differences} are nonnegative by \DLT{short_group_projection_orthogonality_within_row}. Thus $g'_a\ge g_a^{(i)}\ge0$ by \DLT{cancellation_cost_comparison_at_each_position}. \DLT{finite_score_bound_payment} gives $g'_a<U$ by the same telescoping bound using $\nu'_n\ge1$.

The largest early caps scaled by $10^{12}$ are $1336718701504$ and $1360901420210$, respectively, by the evaluation in \DLT{cancellation_cost_evaluation_of_ceilings}. For the remaining positions Lemmas~\ref{lem:cancellation_cost_comparison_at_each_position} and~\ref{lem:residual_length_norms} bound the ceilings by those of the joined list, hence by the additive ceilings as in \DLT{cancellation_cost_two_denominators}. The appended caps therefore apply. All caps are nondecreasing, with $1/2>z$. Replacing the old ceilings by the caps increases the denominator weakly. By \DHLdef{def:terminal_payments_dependence_on_prices}, summation over each interval and collection of the endpoint terms give
\[
 D(g_a^{(i)})\le 1+1/U-\sum_m(c_m-c'_m)(Y(\sigma)/H^2-1/X_m)\le R_a(\sigma),
\]
where $X_m\ge Q_m$ and the last successor coefficient is zero.
\end{proof}

\begin{definition}[Linear terms]\label{def:row_gains_linear_terms}
Use Definitions~\ref{def:fixed_exterior_charge_terms_at_zero_excess_price} and~\ref{def:fixed_exterior_charge_rounded_sums} on $3\le n\le N_i$ with $Q_n>Q_{n-1}$. Use $d'_a,\kappa_n,R_a$ and the first coefficient $c_2$ of \DHLdef{def:reciprocal_row_gains}. Write $Z_{*,i}$ and $h_l$ for the rounded constant and slopes with $i$ fixed.
\end{definition}

\begin{lemma}[Gain at common prices]\label{lem:row_gains_gain_at_common_prices}
We have $P_{\rm g}^{(i)}-P^{(i)}\ge10^{-28}Z_{*,i}-\sum_l\sigma_l h_l$.
\end{lemma}
\begin{proof}
By \DHLdef{def:finite_score_bound_recovery} the payment difference is $d'_a$ times the difference of the reciprocal denominators. The denominator decreases by at least $10^{-12}\sum_{n=3}^{N_i}\kappa_n\delta_n$ since the term at two is nonnegative. Bound both denominators by Lemma~\ref{lem:row_gains_denominator_comparison}. For $n\ge3$ use $X_{n-1}=Q_{n-1}+B_{n-1}(\sigma)$ and $X_n\ge Q_n+B_{n-1}(\sigma)$. The row gain is therefore at least the sum over the indicated positions of
\[
 \frac{10^{-12}d'_a\kappa_n(Q_n-Q_{n-1})}
 {R_a(\sigma)^2(Q_{n-1}+B_{n-1}(\sigma))(Q_n+B_{n-1}(\sigma))}.
\]
The function $R_a$ is concave since $Y$ is convex and the cap differences are nonnegative. At zero its derivative in column $l$ is $c_2q_l{\bf1}_{l\in A_a}/H^2$ by telescoping. Bound $R_a(\sigma)$ above by its tangent, increasing the intercept to $R:=10^{-24}\lceil10^{24}R_a(0)\rceil$. Apply the convex tangent bound of Lemma~\ref{lem:fixed_exterior_charge_lower_bound_at_original_prices} at $(R,Q_{n-1},Q_n)$. This gives the prescribed constant and the negative of the prescribed slopes. Round the constant down and each slope magnitude up, using $\sigma_l\ge0$. The base cancels.
\end{proof}

\subsection{Evaluation at the common prices}\label{subsec:common_prices}

\begin{lemma}[Constant terms]\label{lem:common_prices_constant_terms}
The two integers $Z_{*,0},Z_{*,1}$ are $1020203534232085131799981$ and $1546432307411830058631135$, respectively.
\end{lemma}
\begin{proof}
For each $n$ through $N_i$ take $k:=\lceil(13429760+4625n)/32000\rceil$ as in \DLT{cancellation_cost_comparison_at_each_position}. With $v:=10^{12}+r_{ki}$ and $v':=10^{12}+r'_{ki}$ take the integer quotient of $10^{24}(v-v')$ by $vv'$. This gives the following checks including $n=2$.
\[
\begin{array}{c|r|r|r}
 i&\sum v'&\sum\kappa_n&\sum n\kappa_n\\ \hline
 0&272949321438785&987374171006&194441902914720\\
 1&263146382707212&1640930456786&306357262649170
\end{array}
\]
For each group $r$ accumulate $10^{14}q_l$ at $b_{lr}$ and $\widetilde f_{lr}$ in separate sums from the largest index downwards. In row $a=(s,r)$ read these sums at $s$ and $\max(5646,s-n)$ and divide by $10^{14}$ to get $H$ and $Q_n$. Use $Y(0)=H$ and the $43$ or $41$ endpoints of Definition~\ref{def:row_gains_upper_bounds_on_intervals} to form $R$ as in Lemma~\ref{lem:row_gains_gain_at_common_prices}. For each $Q_n>Q_{n-1}$ add
\[
 \lfloor 10^{16}d'_a\kappa_n(1/Q_{n-1}-1/Q_n)/R^2\rfloor.
\]
The counts and sums over the eight groups are
\[
\begin{array}{c|c|r|r}
 i&n&\#&\text{sum}\\ \hline
 0&3\text{--}61&370937&84306082594542598847490\\
 0&62\text{--}120&346905&136671707940360142543730\\
 0&121\text{--}200&437767&413149801312840122353000\\
 0&201\text{--}260&307087&386075942384342268055761\\ \hline
 1&3\text{--}61&370937&36258629553628540354628\\
 1&62\text{--}120&346905&178810903322096416694408\\
 1&121\text{--}200&437767&884922216759016582458720\\
 1&201\text{--}244&226795&446440557777088519123379
\end{array}
\]
Adding each set of four rows gives the claimed constant.
\end{proof}

\begin{lemma}[Price deductions]\label{lem:common_prices_price_deductions}
For $i=0,1$ the respective upper bounds on $10^{28}\sum_l\sigma_l h_l$ are $122262947404504169455133$ and $155206164337357493178240$.
\end{lemma}
\begin{proof}
Use $Z_{an}$ before rounding in \DLT{common_prices_constant_terms}. Multiply by $2c_2/(RH^2)$ and $1/Q_{n-1}+1/Q_n$ separately. For the first product $v$ enter $1+\lfloor10^{40}v\rfloor$ at $s$ and for the second enter the corresponding integer at $s-n+1$. Sum upwards through $b_{lr}$ and $\widetilde f_{lr}$, respectively. Add over groups, multiply by $10^{-12}q_l$ and take the ceiling to obtain $10^{28}h_l$ as in Lemma~\ref{lem:fixed_exterior_charge_linear_terms}. The maxima occur at $938$, with
\[
\begin{array}{c|r|r}
 i&10^{28}\sum_l h_l&10^{28}h_{938}\\ \hline
 0&7043456309626033551885966&1325095988951197407542370\\
 1&9275532567477885345600133&1449345126891593807612364
\end{array}
\]
Use Definition~\ref{def:four_fixed_exterior_charge_coefficients} before the thirteen changes, with the unchanged prices of \DHLdef{def:joint_tests_common_price_columns}. In \DHLdef{def:fixed_exterior_charge_allocation_to_slopes} take $t_0:=351$, $t_1:=387$, $\lambda:=t_i/1000$ and $\xi:=10^{-9}$. Multiply $C_{ld}$ by $10^{14}q_l$ to obtain $10^{68}a_{ld}$. The maxima of $10^{28}h_l-\lfloor10^{28}\lambda a_{l0}\rfloor$ occur at $l=2$ and equal $2857434334774545615$ and $5907655487250689496$, both below $10^{19}$. Hence
\[
 10^{68}u_l=\lceil10^{43}(10^{28}h_l-10^{19})_+/t_i\rceil\le10^{68}a_{l0}.
\]
Subtract $10^{68}u_l$ in column zero only. For $p_{ld}:=\lfloor\sqrt{10^{68}a'_{ld}}\rfloor$ define $H_i:=\lfloor10^{-34}\sum_l(10^{68}u_l+(\sum_d p_{ld})^2)\rfloor$. The integer sums give
\[
\begin{array}{c|c|r}
 i&\#\{l:u_l>0\}&H_i\\ \hline
 0&717&61332391183363652133708654478650\\
 1&746&61279645218430183551353876681318
\end{array}
\]
The proof of Lemma~\ref{lem:fixed_exterior_charge_controlling_all_excess_prices} applies since $h_l\le\xi+\lambda u_l$. Use \DLT{terminal_payments_price_sum} for $T$ and \DLT{parity_tests_recomputed_charges} for the upper bound on the charge. Rounding up gives the ceilings of
\[
 10^{19}T+\lambda(10^4\cdot6168046141957479053237-10^{-6}H_i).
\]
\end{proof}

\begin{lemma}[Score bounds]\label{lem:common_prices_score_bounds}
The full list gives $P_{\rm g}^{(0)}>1.0054114255554052624668236855$. The restricted list gives $P_{\rm g}^{(1)}>1.0042975139187340533203819973$.
\end{lemma}
\begin{proof}
Subtracting the deductions in \DLT{common_prices_price_deductions} from the constants in \DLT{common_prices_constant_terms} gives the following lower bounds for $10^{28}(P_{\rm g}^{(i)}-P^{(i)})$ by Lemma~\ref{lem:row_gains_gain_at_common_prices}.
\[
 897940586827580962344848,\qquad 1391226143074472565452895.
\]
Add these integers to the respective strict lower bounds $D_i$ in \DLT{cancellation_cost_gain_from_largest_block}. This gives $10^{28}(P_{\rm g}^{(i)}-1)>M_i$, where
\[
 M_0:=54114255554052624668236855,\qquad M_1:=42975139187340533203819973.
\]
\end{proof}

\begin{lemma}[Finite ratios]\label{lem:common_prices_finite_ratios}
The full list gives $L_{\rm g}^{(0)}/B'<.79143907196267557754$. The restricted list gives $L_{\rm g}^{(1)}/B'<.83437017067541097911$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:radial_masses_budget} we have $0<10^{24}B'<b:=25946497296160978149241$. Use $M_i$ of \DLT{common_prices_score_bounds}. Dividing $10^{16}M_i$ by $b$ gives
\[
\begin{array}{c|r|r}
 i&\text{quotient}&\text{remainder}\\ \hline
 0&20856092803732442246&19109995974289998764714\\
 1&16562982932458902089&16454973692417951335551
\end{array}
\]
Since $B'=G'-1$, the ratio is $1-(P_{\rm g}^{(i)}-1)/B'$. Subtracting each quotient divided by $10^{20}$ from one gives the stated upper bounds.
\end{proof}

\begin{definition}[Comparison with the revised ceilings]\label{def:common_prices_comparison_with_ceilings}
Use \DHLdef{def:marked_block_signed_comparison} with the lists and recoveries of Definition~\ref{def:row_gains_lists_and_payments}. Write $\mathcal Q_{\rm g}^{(i)},\mathcal R_{\rm g}^{(i)},Z_{\rm g}^{(i)}$ for the form, remainder and sum of images obtained with these directions.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:common_prices_signed_comparison}
For both lists and every $W$ we have $\mathcal Q_{\rm g}^{(i)}(W)\ge P_{\rm g}^{(i)}+\mathcal R_{\rm g}^{(i)}(W)+\|W-Z_{\rm g}^{(i)}\|^2$.
\end{lemma}
\begin{proof}
The representatives of \DLT{cancellation_cost_integer_products} are unchanged. For an image $\tau$ at position $n$ use $\nu:=\nu'_n$ in \DHLdef{def:restricted_multipliers_local_directions}. By \DLT{marked_pair_tests_norm_comparisons} at the changed positions and the original bounds elsewhere, $\|\tau\|^2\le\nu$. Thus as in Lemma~\ref{lem:early_block_payments_signed_square_for_combined_list},
\[
 2h_{an}-\|w_{an}\|^2=2/(\nu z^2)-\|\tau\|^2/(\nu z)^2-1/z\ge(1/\nu-z)/z^2.
\]
Sum against $z^2U^2\delta_n$ to obtain $g'_a$ on the right. Lemma~\ref{lem:row_gains_denominator_comparison} allows $\xi_a:=U\sqrt{d'_a}/(U(1+U)-g'_a)$. Expand the square by Lemma~\ref{lem:restricted_multipliers_signed_square}, keeping all cross products between distinct rows in the new remainder. The resulting row payments are $E'_a$, which proves the inequality. The vanishing in \DLT{cancellation_cost_unmarked_assignments} remains valid for $i=1$ since the tests themselves are unchanged.
\end{proof}

\begin{lemma}[Convolution]\label{lem:divisor_discrepancy_convolution}
Fixed finite convolutions preserve coefficient bounds at total scale $\ll x$ and inherit $S$ from any factor of scale $\ge x^\kappa$ with fixed $\kappa>0$.
\end{lemma}
\begin{proof}
For $r$ factors the first $r-1$ arguments divide the output index and determine the last one. Support scales multiply. Denote the distinguished factor by $\beta$ and the remaining convolution by $a$, with scales $N,M$. Use the unit at $1$ for an empty convolution. With $\bar u$ the inverse modulo $q$,
\[
 \Delta((a*\beta)\mathbf1_{(\cdot,s)=1};q,b)
 =\sum_{(u,qs)=1} a(u)\Delta(\beta\mathbf1_{(\cdot,s)=1};q,b\bar u),
\]
where the equality follows by fixing the first argument. For each fixed positive integer $r$, $\tau(n)^r\le\tau_{2^r}(n)$, where $\tau_k$ counts ordered factorizations into $k$ factors. Indeed assign each prime layer $p^i$ of $n$ to the subset of the $r$ divisors divisible by $p^i$, contributing one copy of $p$ to that factor. Multiplying the factors whose subsets contain a given index recovers its divisor. Summing $\tau_k$ up to $Y$ costs $O_k(Y(1+\log Y)^{k-1})$ by fixing $k-1$ factors and counting the last. Thus $\sum|a(u)|\ll M\ell^{O(1)}$. Increase the saving exponent in $S$ for $\beta$ by this fixed logarithmic cost.
\end{proof}

\begin{definition}[Localized factors]\label{def:divisor_discrepancy_localized_factors}
At total scale $X$ with $x/2\le X\le 4x$ take a bounded number of smooth factors, each optionally multiplied by $\mu\mathbf1_{m\le(2x)^{1/20}}$. Denote their convolution by $F$. Constants may depend on these fixed bounds.
\end{definition}

\begin{lemma}[Localized distribution]\label{lem:divisor_discrepancy_localized_distribution}
In \DHLdef{def:divisor_discrepancy_common_ranges} we have $F\in\mathcal E_j$.
\end{lemma}
\begin{proof}
It suffices to prove the assertion with $\mathcal E_j^*$ by Lemmas~\ref{lem:divisor_discrepancy_convolution} and~\ref{lem:divisor_weight_discrepancy}. Omit zero convolutions. A factor containing $\mu$ has scale $O(x^{1/20})$. Every group of polynomially large scale has $S$ by Lemmas~\ref{lem:divisor_discrepancy_smooth_cutoffs} and~\ref{lem:divisor_discrepancy_convolution}, since one of its boundedly many factors has polynomially large scale. Here this means at least a fixed positive power of $x$.

For $j>0$, the bilinear inequalities of \DHLdef{def:divisor_discrepancy_bilinear_ranges} are strict at $\sigma=1/10$. Indeed the respective upper bounds on $(\omega,\delta)$ are the intercepts of the three linear inequalities of \DHLdef{def:divisor_discrepancy_common_ranges}. At each intercept the left sides are at most one. Also $\omega<1/80$ and $\delta<3/80$, and $1/18+28\omega/9+2\delta/9<1/10$ by evaluating this linear function at the same intercepts. Choose $1/10<s<\sigma<.11$ preserving the bilinear inequalities. For $j=0$ use any such $s,\sigma$.

Apply \DLT{divisor_discrepancy_partition} to their logarithms to base $X$. A term at least $1/2+s$ gives a smooth factor at scale $\ge x^{.6}$. For each fixed cofactor coprime to $q$, its discrepancy is $O(\tau(q)\ell^{O(1)})$. Indeed every progression count differs from its length divided by the modulus by at most one. Inclusion and exclusion over $d\mid q$ gives error at most $\tau(q)$ for the coprime count before normalization. Partial summation costs the supremum and total variation of the smooth factor. Nonunit cofactors give zero. The sum over cofactors and moduli is $O(x^{.4+.525}\ell^{O(1)})$ by the divisor moment bound in \DLT{divisor_discrepancy_convolution}.

Otherwise for $j=0$ split off a largest scale. Both sides have polynomially large scales, so \DLT{divisor_discrepancy_bilinear_estimate} applies. For $j>0$ a subsum in $(1/2-s,1/2]$ gives a group at scale $N\ge x^{1/2-\sigma}$ and $N\ll x^{1/2}$. Use $\min(N,x^{1/2})$ as its comparable scale in \DLT{divisor_discrepancy_bilinear_estimate}. In the three-index alternative the factors are smooth. Since $X\asymp x$ and $s>1/10$, their scales meet \DHLdef{def:divisor_discrepancy_three_smooth_factors}. Apply \DLT{divisor_discrepancy_trilinear_estimate} to these factors and the remaining convolution. Membership in $D_j(Y)$ implies membership in $D_1(Y)$ by forgetting the orders of the two factors. This proves the required estimate.
\end{proof}

\begin{definition}[Cuts on a product]\label{def:divisor_discrepancy_cuts_on_product}
Fix $r\ge1$ and $0<\eta<1$. Require $m:=\prod_{i=1}^r t_i\in[x,2x)$ and $t_i\ge x^\eta$. Allow a fixed Boolean combination of inequalities $\prod_i t_i^{a_i}\le T$ or $<T$ with fixed real exponents and arbitrary positive thresholds. Count ordered prime tuples at $m$ by $U(m)$.
\end{definition}

\begin{lemma}[Boundary count]\label{lem:divisor_discrepancy_boundary_count}
For $m\le4x$, $t_i\ge x^\eta/2$, $0<h<1$ and $a_i\ne0$ for some $i$, $|\sum_i a_i\log t_i-\log T|\le h$ holds on $O((xh+x^{1-\eta})\ell^{r-1})$ integer tuples.
\end{lemma}
\begin{proof}
Fix $i$ with $a_i\ne0$ and the other coordinates with product $v\le8x^{1-\eta}$. The remaining coordinate lies in an interval of multiplicative width at most $\exp(2h/|a_i|)$ below $4x/v$. This gives $O(1+hx/v)$ choices. Sum the constant term by counting ordered factorizations as in \DLT{divisor_discrepancy_convolution}, and the reciprocal term by $r-1$ harmonic sums. For $r=1$ use $v=1$ once.
\end{proof}

\begin{definition}[Majorant]\label{def:divisor_discrepancy_majorant}
In the common ranges let $G\ge0$ be a sum of $\ell^{O(1)}$ localized convolutions with coefficients of size $\ell^{O(1)}$. Write $D_K(f)$ for the sum in \DHLdef{def:divisor_discrepancy_distribution}.
\end{definition}

\begin{lemma}[Positive majorants]\label{lem:divisor_discrepancy_positive_majorants}
For $|f|\le G$ we have $D_K(f)\ll_A x\ell^{-A}+\ell^{O_K(1)}\sum_m G(m)$.
\end{lemma}
\begin{proof}
For every permitted class,
\[
 |\Delta(f;q,b)|\le |\Delta(G;q,b)|+\frac{2}{\varphi(q)}\sum_m G(m),
\]
where the inequality follows by bounding both sums by those for $G$ and inserting its coprime mean in the progression sum. Sum the first term by \DLT{divisor_discrepancy_localized_distribution} with an increased saving exponent. For the second, $q/\varphi(q)\le\tau(q)$ and the divisor moments of \DLT{divisor_discrepancy_convolution} give $\sum_{q\le x}\tau(q)^K/\varphi(q)\ll_K\ell^{O_K(1)}$ by partial summation. In particular the logarithmic cost on the mass is independent of the number of pieces.
\end{proof}

\begin{lemma}[Proper powers]\label{lem:divisor_discrepancy_proper_powers}
In the common ranges, replacing each prime indicator in $U$ by $\Lambda(t_i)/\log t_i$ changes $U$ by a function in $\mathcal E_j$.
\end{lemma}
\begin{proof}
The weights are in $[0,1]$. Bound the difference by counting tuples with one specified proper prime power $p^a\asymp Y$ in a dyadic interval, $a\ge2$. The multiplicity of the cofactor is $x^{o(1)}$ by the divisor bound. Indeed for any $\gamma>0$ the local inequality $a+1\le p^{a\gamma}$ holds for all $a\ge0$ when $p^\gamma\ge2$, and for each smaller prime the ratio is bounded independently of $a$. There are $O(\ell^2)$ choices of exponent and interval. The total mass per choice is $O(x^{1+o(1)}Y^{1/a-1})$, which saves a power since $Y\gg x^\eta$. This handles the coprime means by the reciprocal sum in \DLT{divisor_discrepancy_positive_majorants}.

For the progression term, each unit $p^a$ fixes one residue for the cofactor. Counting it and summing over $q\le x^{.525}$ costs at most
\[
 x^{o(1)}Y^{1/a}(x/Y+x^{.525}),
\]
where the two terms come from the length divided by $q$ and the endpoint error. This saves a power for $a\ge3$ or $Y\le x^{.9}$. For $a=2$ and $Y>x^{.9}$ fix the cofactor first. Modulo squarefree $q$ there are at most $\tau(q)$ square roots of a unit by the Chinese remainder theorem. Counting bases in each class now costs $O(x^{.1+o(1)}(x^{1/2}+x^{.525}))$ in total. These bounds include the fixed divisor weights and hold for arbitrary unit classes.
\end{proof}

\begin{lemma}[Products with sharp cuts]\label{lem:divisor_discrepancy_products_with_sharp_cuts}
In \DHLdef{def:divisor_discrepancy_common_ranges}, $U\in\mathcal E_j$ uniformly in all thresholds.
\end{lemma}
\begin{proof}
Use \DLT{divisor_discrepancy_proper_powers}. Put $\mu_0:=\mu\mathbf1_{m\le(2x)^{1/20}}$ and write $I$ for the convolution unit, $\mathbf1$ for the constant sequence. For $m\le2x$,
\[
 \Lambda=\Lambda*(I-(I-\mu_0*\mathbf1)^{*20})
 =\sum_{a=1}^{20}(-1)^{a-1}\binom{20}{a}\mu_0^{*a}*\mathbf1^{*(a-1)}*\log,
\]
where the first step follows from the support of $I-\mu_0*\mathbf1$ above $(2x)^{1/20}$, and the second follows by the binomial expansion with $\Lambda*\mathbf1=\log$. This identity counts $\log p$ once per prime layer in the argument. Expand separately at each $t_i$ and call its arguments a group.

Set $h:=\ell^{-B}$ with $B$ fixed sufficiently large in terms of $A,K$ and the fixed cuts. Take a smooth nonincreasing cutoff $\chi$ equal to one on $(-\infty,0]$ and zero on $[1,\infty)$. On each argument $v$ use the partition
\[
 \sum_{a\ge0} (\chi((\log v)/h-a)-\chi((\log v)/h-a+1))=1,
\]
where the equality follows by telescoping for $v\ge1$. Each piece is nonnegative, smooth at scale $e^{ah}$ and supported within $h$ in logarithm of that scale. Keep the original truncation of $\mu_0$. Only $\ell^{O_B(1)}$ boxes meet the domain. Their total scales lie in $[x/2,4x]$ for large $x$.

Evaluate constant inequalities exactly. Discard boxes touching any remaining boundary, including the size and product endpoints. On inside boxes replace each $1/\log t_i$ by the reciprocal logarithm of the group scale. The resulting sum belongs to $\mathcal E_j$ by \DLT{divisor_discrepancy_localized_distribution}, increasing the saving exponent to cover all boxes. The replacement costs $O(h)$ per tuple before the logarithm factors. For a positive majorant remove every $\mu_0$ multiplier, retain the partitions and bound logarithms by $O(\ell)$. This gives smooth convolutions as in \DLT{divisor_discrepancy_positive_majorants}. Their aggregate mass for the replacement error is $O(hx\ell^{O(1)})$ by the partition of unity and the divisor moments of \DLT{divisor_discrepancy_convolution}.

Use the same majorant without $h$ on discarded boxes. Every group tuple there is in one of the strips of \DLT{divisor_discrepancy_boundary_count} of width $O(h)$. Its multiplicity is at most $\prod_i\tau(t_i)^{40}$ after summing the partitions. The second moment of this product over tuples of product $\le4x$ is $O(x\ell^{O(1)})$ by grouping by the product and using \DLT{divisor_discrepancy_convolution}. Cauchy--Schwarz bounds the discarded mass by $O(x(h+x^{-\eta})^{1/2}\ell^{O(1)})$. The exponents in both mass bounds are independent of $B$. \DLT{divisor_discrepancy_positive_majorants} therefore absorbs both errors, including exact ties.
\end{proof}

\begin{definition}[Large subsum]\label{def:divisor_discrepancy_large_subsum}
Use $j>0$ in \DHLdef{def:divisor_discrepancy_bilinear_ranges}. Fix $1/2-\sigma<v<1/2$. In \DHLdef{def:divisor_discrepancy_cuts_on_product} require in addition that some proper subproduct $d$ satisfy $m^v\le d\le m^{1/2}$. Write $U_v$ for the count, with each tuple counted once.
\end{definition}

\begin{lemma}[Distribution with a large subsum]\label{lem:divisor_discrepancy_distribution_with_large_subsum}
Under \DHLdef{def:divisor_discrepancy_large_subsum} we have $U_v\in\mathcal E_j$ uniformly in the thresholds.
\end{lemma}
\begin{proof}
Take disjoint intervals $[e^{ah},e^{(a+1)h})$ with $a\ge0$ integral and $h:=\ell^{-B}$. Cover the domain by all product boxes meeting it. Split each box according to a witnessing set of indices for one point in the domain in that box. This chooses one grouping for the entire box regardless of the number of witnesses. The smaller of the two group scales is at least $x^v e^{-rh}$, and at most $\sqrt{2x}$. Both group convolutions of prime intervals have $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Reduce the smaller scale to $x^{1/2}$ if necessary. For large $x$ it is still at least $x^{1/2-\sigma}$. The entire box therefore satisfies the estimate by Lemmas~\ref{lem:divisor_discrepancy_bilinear_estimate} and~\ref{lem:divisor_weight_discrepancy}.

There are $\ell^{O_B(1)}$ boxes. Those touching a nonconstant boundary contain $O((hx+x^{1-\eta})\ell^{r-1})$ integer tuples in total by \DLT{divisor_discrepancy_boundary_count}, including the finitely many possible subsum boundaries. The error of retaining whole boxes is bounded pointwise by the sum of their nonnegative prime counts over these boundary boxes. The progression and mean inequality in the proof of \DLT{divisor_discrepancy_positive_majorants} applies to this sum, using the preceding box estimate for its discrepancy. Choose $B$ large and then increase the saving exponent for the individual boxes. This gives the assertion without subdividing by the number of witnesses.
\end{proof}

\begin{definition}[Marked products]\label{def:divisor_discrepancy_marked_products}
On $[x,2x)$ take $F_0$ to be a fixed product of at least one $H_{ki}$ of \DHLdef{def:cancellation_cost_marked_tests} and zero or more $S_D$ of \DHLdef{def:ordered_slices_divisor_sums_on_integers}. Extend by zero. Put $F_v:=F_0\mathbf1_{s\ge v}$ with $s$ of \DHLdef{def:all_integer_shifts} on its support.
\end{definition}

\begin{lemma}[Divisor expansion]\label{lem:discrepancy_divisor_expansion}
There are weights of uniformly bounded total variation giving $F_0$ as a sum of counts $U$ and $F_v$ as the same sum of counts $U_v$.
\end{lemma}
\begin{proof}
A nonzero product requires squarefree $m$ and all prime factors at least $m^{.084}$ by \DHLdef{def:cancellation_cost_largest_block}. Hence there are at most eleven. Use strictly increasing primes $t_1,\ldots,t_r$ and $\eta:=.084$. All block comparisons, ties, tests for a singleton, integer bins and size cuts are Boolean combinations as in \DHLdef{def:divisor_discrepancy_cuts_on_product}. Indeed multiplication by $\log m$ turns each linear comparison of the normalized sizes into one on logarithms. For fixed order the vector of all counts takes finitely many values, each on such a set. This also handles $r=1$.

For a subset of the indices write $d$ for the corresponding product. Its contribution to $S_D$ is
\[
 \lambda_D(d)=\frac{\mu(d)d}{H_D}\sum_{a\in D,\ d\mid a}\frac1{\varphi(a)}
 =\mu(d)\frac d{\varphi(d)}\sum_{g\in D}\frac{\mathbf1_{gd\in D}}{H_D\varphi(g)},
\]
where the first step uses \DHLdef{def:restricted_diagonal_divisor_weights} and the second groups the sum by $g:=a/d$. Divisor closure gives $g\in D$, and squarefreeness gives $\varphi(a)=\varphi(g)\varphi(d)$. Here $\mu(d)$ is fixed by the subset size. The weights on $g$ before the indicator sum to one. For fixed $g$ its product with $d$ must meet the level, prime cap and any bound on the number of primes above a cutoff. All are cuts of the required kind. The primes of $d$ exceed the presieving range. For coprimality only primes of $g$ above or equal to $x^{.084}$ need be excluded. There are at most four since $g\le x^{.4149}$. Exclude each equality by strict comparisons.

For each prime $t$ in $d$ put $M:=\lceil2x\rceil$. We have
\[
 \frac t{t-1}=1+\frac1M+\sum_{a=2}^M\frac{\mathbf1_{t\le a}}{(a-1)a},
\]
where the equality follows by telescoping from $a=t$. This adds only upper cuts and the positive weights sum to two. Expanding the fixed product gives bounded total absolute weight independently of $x$. The event $s\ge v$ is exactly existence of the specified subproduct, with no multiplicity.
\end{proof}

\begin{lemma}[Marked distribution]\label{lem:divisor_discrepancy_marked_distribution}
We have $F_0\in\mathcal E_j$ in \DHLdef{def:divisor_discrepancy_common_ranges} and $F_v\in\mathcal E_j$ in \DHLdef{def:divisor_discrepancy_large_subsum}.
\end{lemma}
\begin{proof}
Apply the triangle inequality inside each maximum to \DLT{discrepancy_divisor_expansion}. Sum the uniform bounds of Lemmas~\ref{lem:divisor_discrepancy_products_with_sharp_cuts} and~\ref{lem:divisor_discrepancy_distribution_with_large_subsum} against the absolute weights.
\end{proof}

\begin{definition}[Shifted sums]\label{def:divisor_discrepancy_shifted_sums}
Fix nonzero integer shifts $h_1,\ldots,h_a$. Take $W$ of \DHLdef{def:restricted_diagonal_presieved_divisors} and squarefree $e_i$ coprime to $W$. Write $q:=[e_1,\ldots,e_a]$. Give each tuple weight $c_{\boldsymbol e}$ of size at most $\tau(q)^C\ell^C$ for fixed $C$.
\end{definition}

\begin{definition}[Small primes]\label{def:divisor_discrepancy_small_primes}
At each $p\mid W$ prescribe an allowed or forbidden set of at most $C$ residues. Let $V$ be the indicator of satisfying all prescriptions. Expand each exclusion as one minus its indicator and each set indicator into single classes.
\end{definition}

\begin{definition}[Shift error]\label{def:divisor_discrepancy_shift_error}
Expand $V$ in $\sum_{\boldsymbol e:q\in\mathcal A}c_{\boldsymbol e}\sum_m f(m)V(m)\prod_i\mathbf1_{e_i\mid m+h_i}$. To form $R(\mathcal A,f)$ replace each unit class sum by $\Delta(f;Q,b)$ for its class $b$ modulo $Q$. Omit the other terms.
\end{definition}

\begin{lemma}[Adding the small primes]\label{lem:divisor_discrepancy_adding_small_primes}
If $q\in D_j(Y)$ and every prime dividing $d$ is at most $Y$, then $qd\in D_j(Y)$.
\end{lemma}
\begin{proof}
It suffices to multiply by one prime $p\le Y$. Induct on $j$, starting at zero. The inclusions $D_i(Y)\subseteq D_{i-1}(Y)$ follow by induction by requesting one more order on the first factor and then dropping it. For an allocation $a+b=j-1$ and $U\le Yq$, use the factorization of $q$ and multiply its first factor by $p$, invoking induction at order $a$. For $Yq<U\le Ypq$, take the second factor to be $pq$ itself. It lies in $[U/Y,U]$ and has order $b$ by the inclusions and induction. The first factor $1$ has every order directly from the definition.
\end{proof}

\begin{lemma}[Shifted transfer]\label{lem:divisor_discrepancy_shifted_transfer}
For $j>0$, $f=F_0$ or $F_v$ as in \DLT{divisor_discrepancy_marked_distribution}, $R(\mathcal D_j,f)\ll_A x\ell^{-A}$ for every fixed $A>0$.
\end{lemma}
\begin{proof}
An inconsistent class contributes nothing. A nonunit class forces a prime divisor of $m$ either below the presieving cutoff or dividing a fixed nonzero shift. Both are impossible on this support for large $x$. Each other term is a single unit class modulo $Q=qd$ with $d\mid W$. The primes at most $w$ recover $d$ from $Q$, so the larger ones recover $q$. There are at most $\tau(q)^a$ assignments to the $e_i$, even allowing shared primes. The expansion at $d$ has at most $\tau(d)^{O_C(1)}$ choices. At each prime the permitted classes for the discrepancy come from at most $a+C$ fixed local choices, including the negatives of the shifts.

We have $W\le w^w=x^{o(1)}$. \DLT{divisor_discrepancy_adding_small_primes} puts $Q$ in the same family with $\epsilon$ replaced by $\epsilon/2$. Sum the absolute discrepancies by \DLT{divisor_discrepancy_marked_distribution} at this smaller retreat, increasing $K$ for the multiplicities and the saving exponent for $\ell^C$. This argument also applies after setting any of the original coefficients to zero.
\end{proof}

\begin{definition}[Three modulus families]\label{def:divisor_discrepancy_three_modulus_families}
Index by $1\le j\le3$. Put $d:=10^{-6}(61,191,11)$, $c:=10^{-6}(518300,523250,529906)$ and $b:=10^{-7}(5184846,5213194,5249926)$. Write $\mathcal A_j(t)$ for the squarefree $q\in D_j(x^{d_j})$ up to $x^t$.
\end{definition}

\begin{lemma}[Full marked products]\label{lem:divisor_discrepancy_full_marked_products}
For every $F_0$ of \DHLdef{def:divisor_discrepancy_marked_products}, $R(\mathcal A_j(b_j),F_0)\ll_A x\ell^{-A}$ for $1\le j\le3$ and all fixed $A>0$.
\end{lemma}
\begin{proof}
Take $\delta:=d_j$, $\omega:=(b_j-.5)/2+10^{-8}$ and $\epsilon:=2\cdot10^{-8}$. The three left sides of \DHLdef{def:divisor_discrepancy_common_ranges} are $.99999948$, $2.9999988$ and $2.9999944$ by substitution. Apply \DLT{divisor_discrepancy_shifted_transfer}.
\end{proof}

\begin{definition}[Residual moduli]\label{def:divisor_discrepancy_residual_moduli}
Put $h:=37/1024000$. For $2\le n\le260$ set $t_{jn}:=c_j+nh+2\cdot10^{-9}$ and $\mathcal B_{jn}:=\mathcal A_j(t_{jn})\setminus\mathcal A_j(b_j)$. Group these moduli by $z:=10^{-7}\lceil10^7\log_x q\rceil$, writing $\mathcal B_{jn}(z)$ for each group.
\end{definition}

\begin{definition}[Subsum thresholds]\label{def:divisor_discrepancy_subsum_thresholds}
Set $\omega:=(z-.5)/2+10^{-8}$ and $D:=d_3+10^{-8}$. Put $v_1(z):=.5000001-(1-54\omega-15d_1)/5$, $v_2(z):=.5000001-(1-56\omega-16d_2)/4$ and $v_3(z):=.3000001+8\omega+3.2D$.
\end{definition}

\begin{definition}[Remaining discrepancy]\label{def:remaining_divisor_discrepancy}
Put $T_{jn}(F):=\sum_z R(\mathcal B_{jn}(z),F\mathbf1_{s<v_j(z)})$, summing over nonempty groups. The cut uses the largest smaller block sum of \DHLdef{def:all_integer_shifts}.
\end{definition}

\begin{lemma}[Scales for each group]\label{lem:divisor_discrepancy_scales_for_each_group}
For $v_j(z)-5\cdot10^{-8}\le\gamma\le.45800005$, the scale inequalities of \DHLdef{def:divisor_discrepancy_shorter_scales} or~\ref{def:divisor_discrepancy_incidence_range} hold with $\delta:=d_j$.
\end{lemma}
\begin{proof}
Since $q>x^{b_j}$ and $q\le x^{t_{j,260}}$, the lower endpoints for $z$ are $b_j+10^{-7}$ and the upper endpoints are $.5276946$, $.5326446$, $.5393006$, respectively. By substitution in \DHLdef{def:divisor_discrepancy_subsum_thresholds} the three intervals for $v_j(z)$ are contained in
\[
 [.400000588,.449734048],\qquad [.40000074,.47927644],\qquad [.400006212,.457237812].
\]
For $j=1,2$ choose $\sigma:=.50000005-v_j(z)$. The two left sides in \DHLdef{def:divisor_discrepancy_shorter_scales} are $1-5\cdot5\cdot10^{-8}$ and $1-4\cdot5\cdot10^{-8}$ respectively. Since $\omega\le.01632231$ for these orders, the upper condition on $\gamma$ holds with $c:=.005$.

For $j=3$ the maximum of $\omega$ is $.01965031$. Hence $12\omega+6D<.236$ and $16\omega+7D<.315$. The third lower threshold is $v_3(z)-10^{-7}$. Finally $.45800005+2\cdot.01965031+.00001101=.49731168$. All margins are uniform.
\end{proof}

\begin{lemma}[Large subsums on a group]\label{lem:divisor_discrepancy_large_subsums_on_group}
For fixed $A>0$, $R(\mathcal B_{jn}(z),F_0\mathbf1_{s\ge v_j(z)})\ll_A x\ell^{-A}$.
\end{lemma}
\begin{proof}
Every marked factor requires $s<.458$ by \DHLdef{def:cancellation_cost_largest_block}. Thus each tuple in \DLT{discrepancy_divisor_expansion} surviving the cut has a subproduct of size between $m^{v_j(z)}$ and $m^{.458}$. Include $s<.458$ explicitly in all the cuts, so this requirement holds for each separate count. If $v_j(z)\ge.458$ the result is immediate.

Use the disjoint prime intervals in the proof of \DLT{divisor_discrepancy_distribution_with_large_subsum}. For every box meeting these cuts, choose one witnessing subproduct at one point of the box. Its group scale $N$ satisfies
\[
 v_j(z)-5\cdot10^{-8}\le\log_x N\le.45800005
\]
for all sufficiently large $x$, since the total logarithmic width in natural logarithms is $O(\ell^{-B})$ and $x\le m<2x$. Use the convolution on the chosen indices for $\beta$. It has $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Apply \DLT{divisor_discrepancy_scales_for_each_group} and then Lemmas~\ref{lem:divisor_discrepancy_shorter_factor} and~\ref{lem:divisor_discrepancy_incidence} in their respective ranges with $\epsilon:=10^{-8}$. \DLT{divisor_weight_discrepancy} supplies the weighted estimate for each whole box up to $x^{z+10^{-8}}$. The same proof as in \DLT{divisor_discrepancy_distribution_with_large_subsum} handles boundary boxes, since the upper cut on $s$ adds only finitely many monomial boundaries.

The bounded total absolute weight in \DLT{discrepancy_divisor_expansion} preserves this estimate. For $q\in\mathcal B_{jn}(z)$ and $d\mid W$ we have $qd\le x^{z+10^{-8}}$ for large $x$. \DLT{divisor_discrepancy_adding_small_primes} preserves the density order. Summing over the assignments as in \DLT{divisor_discrepancy_shifted_transfer} now gives the result.
\end{proof}

\begin{lemma}[Remaining shift error]\label{lem:divisor_discrepancy_remaining_shift_error}
For every $j,n$ and fixed $A>0$, $R(\mathcal A_j(t_{jn}),F_0)=T_{jn}(F_0)+O_A(x\ell^{-A})$.
\end{lemma}
\begin{proof}
Apply \DLT{divisor_discrepancy_full_marked_products} on $q\le x^{b_j}$, setting unused coefficients to zero. On the remaining moduli subtract the terms of \DLT{divisor_discrepancy_large_subsums_on_group}. There are at most $10^7$ different values of $z$, independently of $x$. Each modulus occurs in just one group. The terms kept are precisely those of \DHLdef{def:remaining_divisor_discrepancy}.
\end{proof}

\begin{lemma}[Uniform cut at the third level]\label{lem:divisor_discrepancy_uniform_cut_at_third_level}
For $2\le n\le260$, every group at $j=3$ satisfies $v_3(z)<t_n-.00002018$.
\end{lemma}
\begin{proof}
Since $z<c_3+nh+2\cdot10^{-9}+10^{-7}$,
\[
 v_3(z)<.3000001+4(c_3+nh+2\cdot10^{-9}+10^{-7}-.5)+8\cdot10^{-8}+3.2D
 =.41965982+4nh,
\]
where the first step substitutes the strict upper bound for $z$ and the second uses $c_3=.529906$ and $D=.00001101$. \DHLdef{def:all_integer_shifts} gives $t_n\ge.41968+4nh$.
\end{proof}

\begin{definition}[Marked sums]\label{def:divisor_discrepancy_marked_sums}
Use $I_x:=(x,x^{1+h_x}]$ and $\mathcal A_x$ of \DHLdef{def:ordered_slices_one_variable_averages}. On $I_x$ take a fixed linear combination $f$ of products in \DHLdef{def:divisor_discrepancy_marked_products} with the new interval and divisor sets still at $x$. Extend by zero. Let $p_f$ be the sum of the coefficients.
\end{definition}

\begin{definition}[Shifted average]\label{def:divisor_discrepancy_shifted_average}
For the data of Definitions~\ref{def:divisor_discrepancy_shifted_sums} and~\ref{def:divisor_discrepancy_small_primes} put $a_g(m):=\mathbf1_{I_x}(m)g(m)/(mh_x)$. Write $S_x(\mathcal A,g)$ for the sum of \DHLdef{def:divisor_discrepancy_shift_error} with $a_g$ in place of $f$, and $R_x(\mathcal A,g):=R(\mathcal A,a_g)$.
\end{definition}

\begin{definition}[Local factor]\label{def:divisor_discrepancy_local_factor}
Let $v_p$ count the unit residues satisfying the prescription at $p\mid W$. In the sum below retain tuples giving one consistent unit class modulo $q$. Set $C_x(\mathcal A):=(\prod_{p\mid W}\frac{v_p}{p-1})\sum_{\boldsymbol e:q\in\mathcal A}c_{\boldsymbol e}/\varphi(q)$.
\end{definition}

\begin{lemma}[Coprime means]\label{lem:divisor_discrepancy_coprime_means}
For $\mathcal A\subseteq[1,x]$ we have $S_x(\mathcal A,f)=C_x(\mathcal A)\mathcal A_x(f)+R_x(\mathcal A,f)+O(x^{-.084+o(1)})$.
\end{lemma}
\begin{proof}
By the support of the marked factors all prime divisors of $m$ exceed or equal $m^{.084}$. The argument of \DLT{discrepancy_divisor_expansion} bounds $f$ uniformly. In particular $(m,W)=1$ on this support. For a fixed expanded unit class modulo $Q=qd$, $d\mid W$, the difference between the unrestricted mass and the mass coprime to $Q$ is at most
\[
 \sum_{(m,Q)>1}|a_f(m)|
 \ll\frac1{h_x}\sum_{\substack{p\mid q\\p\ge x^{.084}}}\sum_{m\in I_x,\ p\mid m}\frac1m
 \ll x^{-.084}\ell,
\]
where the first bound groups the discarded integers by a shared prime. For the second there are at most eleven such primes, and the sum over multiples is at most $(1+h_x\ell)/p$ by harmonic summation since $p\le x$.

The coprime means carry the divisor $\varphi(Q)$ in the denominator. At each $Q$ the total absolute coefficient is at most $\tau(Q)^{O(1)}\ell^{O(1)}$ by the unique splitting at $w$ in \DLT{divisor_discrepancy_shifted_transfer}. Summing the cost over $Q\le xW\le x^2$ gives the stated error by the reciprocal divisor sum in \DLT{divisor_discrepancy_positive_majorants}. Nonunit classes again contribute zero. For the unrestricted mass, an allowed set at $p$ contributes $v_p/(p-1)$ and a forbidden set contributes one minus the fraction of excluded units, also $v_p/(p-1)$. The Chinese remainder theorem multiplies these factors and gives the factor $1/\varphi(q)$ for the class on the remaining primes. This gives exactly $C_x(\mathcal A)\mathcal A_x(f)$.
\end{proof}

\begin{lemma}[Logarithmic transfer]\label{lem:divisor_discrepancy_logarithmic_transfer}
For $a_f$ the errors in Lemmas~\ref{lem:divisor_discrepancy_full_marked_products} and~\ref{lem:divisor_discrepancy_remaining_shift_error} are $O_A(\ell^{-A})$. This includes the prime indicator $f:=P$.
\end{lemma}
\begin{proof}
Cover $I_x$ by $O(1+h_x\ell)$ disjoint intervals, each contained in $[X,2X)$ with $X\ge x$, by splitting at powers of two times $x$. On each interval allow any further subinterval. The two endpoint cuts are among those of \DHLdef{def:divisor_discrepancy_cuts_on_product}. The representation in \DLT{discrepancy_divisor_expansion} still uses only bounded total absolute weight, since the sets at $x$ are kept fixed and their endpoints are arbitrary thresholds at scale $X$. The primes in a contributing tuple are at least $X^{.084}$. For $P$ take the single prime variable with no divisor sums. Since $s=0$ on primes, its part on $s\ge v$ vanishes for every positive $v$.

Both density and modulus cutoffs at $x$ are admissible at $X$. Indeed increasing $Y$ preserves $D_j(Y)$ by induction on $j$. For an enlarged parameter $Y'$ and $U\le Yq$ use the original factors. For $Yq<U\le Y'q$ take the second factor $q$ by the inclusions of \DLT{divisor_discrepancy_adding_small_primes}. The presieving cutoff still satisfies its size bound. To use the reduction of \DLT{divisor_discrepancy_remaining_shift_error}, first restrict the coefficients to $q\le x^{b_j}$ and apply the full estimate there. For each original group, keep $z$ fixed at its value computed at $x$. Its moduli are at most $X^z$. Apply the proof of \DLT{divisor_discrepancy_large_subsums_on_group} with the same threshold and parameters at scale $X$. Thus neither the modulus groups nor their cuts change in partial summation.

The resulting unweighted errors are $O_D(X\ell^{-D})$ uniformly on subintervals for every fixed $D>0$. Partial summation with $1/m$ costs at most $2/X$ on each interval. Summation and division by $h_x$ cost $O(\ell)$, absorbed by taking $D=A+2$.
\end{proof}

\begin{definition}[Composite part]\label{def:divisor_discrepancy_composite_part}
Write $g:=f-p_fP$ on $I_x$, zero elsewhere. For $\mathcal A:=\mathcal A_j(t_{jn})$ put $M_x:=S_x(\mathcal A,P)-C_x(\mathcal A)\mathcal A_x(P)$.
\end{definition}

\begin{lemma}[Prime atom]\label{lem:divisor_discrepancy_prime_atom}
For fixed $A>0$, $S_x(\mathcal A,f)=C_x(\mathcal A)\mathcal A_x(f)+p_fM_x+T_{jn}(a_g)+O_A(\ell^{-A})$.
\end{lemma}
\begin{proof}
Every marked factor is one at a prime. For primes in $I_x$ the divisor sums also equal one since only $d=1$ contributes and $\lambda_D(1)=1$. Thus $g$ vanishes at every prime. The proof of \DLT{divisor_discrepancy_coprime_means} applies to $P$ with the same error. Subtract $p_f$ times that identity from the identity for $f$. The difference of the two shift errors is $R_x(\mathcal A,g)$ by linearity. Apply \DLT{divisor_discrepancy_logarithmic_transfer} to the difference and move the actual prime sum to the right. The remaining discrepancy involves only squarefree composites of orders two through eleven. The local mass in the formula is exact even when $C_x(\mathcal A)$ grows with $x$.
\end{proof}

\subsection{Finite comparison for 36 shifts}\label{subsec:finite_score}

\begin{definition}[Geometric score]\label{def:finite_geometric_score}
Let $e:=5645$, $h:=37/1024000$ and $e<i\le8192$. The first row of the accompanying numerical table $D_{36}$ gives $m_*,G_-,G_+$ in units of $10^{-42}$. Each remaining row gives $i$ followed by the nine masses $d_{ir}$ in the same units, $0\le r\le8$.
\end{definition}

\begin{definition}[Budget and loss]\label{def:finite_score_budget_and_loss}
For $G\in[G_-,G_+]$ and a score $P$, define $B:=G-1$ and $L:=G-P$. The comparison concerns the ratio $L/B$ for $B>0$.
\end{definition}

\begin{lemma}[Mass check]\label{lem:finite_score_mass_check}
We have $0.02654113160153627\le B\le0.02654113160153628$.
\end{lemma}
\begin{proof}
The three initial integers of $D_{36}$ are
\[
\begin{aligned}
10^{42}m_*&=719449036906503092448356755147442292847564,\\
10^{42}G_-&=1026541131601536278752723655730532940494025,\\
10^{42}G_+&=1026541131601536278752723655730537849942384.
\end{aligned}
\]
Subtracting $10^{42}$ from each of the last two and rounding outwards gives the bounds.
As a check on the normalization, summing the nine columns over the $2547$ degrees gives
$10^{42}(m_*+\sum_{i,r}d_{ir}-G_-)=878845089<4909448359=10^{42}(G_+-G_-)$.
\end{proof}

\begin{definition}[Rows]\label{def:finite_score_rows}
Let $K_r:=7168$ for $0\le r\le5$ and $K_r:=6918$ otherwise. A short row has $r<8$ and $i\le K_r$. An exterior row has $i>K_r$. For $t:=ih$ set $c_0:=.216101$ and $c_r:=.260601$ for $1\le r\le5$.
\end{definition}

\begin{definition}[Levels]\label{def:finite_score_levels}
For $r\le5$ let $z_{ir}:=1.25004-3.5t-2\max(.00007,c_r-t+h)$, capped at $.4149$ on short rows. For $r\ge6$ let $z_{ir}:=\min(.49999-t+\min(.16665-t/2,t/8-.00005),1.2499-3.5t)$.
\end{definition}

\begin{definition}[Selections]\label{def:finite_score_selections}
Each row of $Q_{36}$ gives a case $a\in\{0,1\}$, a length $q_J$ in units of $10^{-14}$, eight cutoffs $b_{Jr}$ and four positive integers $s_{Jd}$, indexed from zero. In either case let $S_J:=\sum_{d=0}^3s_{Jd}$ and $F_J:=S_J/s_{J0}$.
\end{definition}

\begin{definition}[Short contribution]\label{def:finite_score_short_contribution}
Let $A_{ir}:=\{J:b_{Jr}\ge i\}$ and $H_{ir}:=\sum_{J\in A_{ir}}q_J$. Define $R:=\sum_{i,r} d_{ir}H_{ir}/(1-z_{ir}+H_{ir})$ over the short rows of the specified case.
\end{definition}

\begin{definition}[Exterior intervals]\label{def:finite_score_exterior_intervals}
Each row of $T_{36}$ gives $r,j,T_{rj0},\ldots,T_{rj3}$. Let $p_{Jj,-1}:=8192$ and $p_{Jjd}:=\max(K_j,\min(8192,\min_{0\le r<8}(T_{rjd}-b_{Jr})))$ for $0\le d\le3$.
\end{definition}

\begin{definition}[Exterior factors]\label{def:finite_score_exterior_factors}
Let $v:=.419664$, $y:=\min(.83315-2ih,.2896)$, replacing $.2896$ by $.2699$ if $j=7$. For $j<8$ define $D_{ij}:=\max_{w\in\{v,1-3v/2\}}(.24128-w/2)/(y-w/2)$ and let $D_{i8}:=1$.
\end{definition}

\begin{definition}[Exterior charge]\label{def:finite_score_exterior_charge}
Let $c_{ij0}:=1/(z_{ij}-2(z_{ij}-.25)_+^2)$ and $(c_{ij1},c_{ij2},c_{ij3}):= D_{ij}(.000231,.000082,.000000441)/.5851$. Define $C:=\sum_{J,j,d}(q_JS_J/s_{Jd})\sum_{p_{Jjd}<i\le p_{Jj,d-1}}c_{ijd}d_{ij}$.
\end{definition}

\begin{lemma}[Contribution before projection]\label{lem:finite_score_contribution_before_projection}
In cases $0$ and $1$, respectively, $m_*+R-C$ is at least $.99075872481952261$ and $.99068590796035399$.
\end{lemma}
\begin{proof}
There are $778$ selections in each case. For each selection, add $q_J$ at $b_{Jr}$ in column $r$. Summing from larger to smaller degrees gives $H_{ir}$. The entries of $T_{36}$ decrease weakly in the last index, so the four intervals in \DHLdef{def:finite_score_exterior_intervals} are disjoint.
For each $j,d$ start the prefix sum at zero at $K_j$. Add $c_{ijd}d_{ij}$ rounded up to $54$ decimal places at each successive degree. Subtract the two prefix sums at the endpoints of each interval, multiply by $q_JS_J/s_{Jd}$, and round up again to $54$ places. Each difference uses exactly the rounded summands in its interval. Round the short summands down to $54$ places.
The resulting totals, rounded outwards to units of $10^{-17}$ after summation, are
\[
\begin{array}{c|rrr}
a & R\text{ lower} & C\text{ upper} & m_*+R-C\text{ lower}\\ \hline
0&27751995854359624&621027063057672&99075872481952261\\
1&27693424999417955&569737894032865&99068590796035399
\end{array}
\]
The last column uses $\lfloor10^{17}m_*\rfloor=71944903690650309$.
\end{proof}

\subsection{Weights on factorizations}\label{subsec:factorization_weights}

\begin{definition}[Ordered density]\label{def:factorization_weights_ordered_density}
For $p\ge2$ let $\alpha_1\le\cdots\le\alpha_p$ be positive with $\sum_j\alpha_j=1$. Use the measure $d\mu_p:=d\alpha_1\cdots d\alpha_{p-1}/\prod_j\alpha_j$. A block has size equal to the sum of its coordinates.
\end{definition}

\begin{definition}[Factor weights]\label{def:factorization_weights}
Rows $(n,2,j,0,v)$ and $(n,3,j,k,v)$ of $A_{36}$ specify $f_n(j):=10^{-5}v$ and $g_n(j,k):=10^{-5}v$, respectively. Unlisted entries are zero. Let $[x]:=\lfloor100x\rfloor$ in these weights.
\end{definition}

\begin{definition}[Two and three blocks]\label{def:factorization_weights_two_and_three_blocks}
For an unordered partition into two nonempty blocks of sizes $x\le y$ use $f_n([x])$. For three nonempty blocks of sizes $x\le y\le z$ use $g_n([x],[y])$ if either $x<l_n$ and $z<c_n$, or $x<t_n$, $y<2b_n$ and $z>1-u_n$. Otherwise use zero.
\end{definition}

\begin{definition}[Multiplier]\label{def:factorization_weights_multiplier}
Let $\chi_n$ be one minus the sum of these weights over all such partitions. Set $\chi_n:=0$ if $\alpha_1<b_n$ or any nonempty proper block has size in $[u_n,1-u_n]$. At the prime atom let $\chi_n:=1$.
\end{definition}

\begin{lemma}[Squared norms]\label{lem:factorization_weights_squared_norms}
For the parameters in the proof, $1+\sum_{p\ge2}\int\chi_n^2\,d\mu_p\le\nu_n$.
\end{lemma}
\begin{proof}
The five parameter columns below are in units of $1/2000$. The last two columns give the upper sum for the composite part in units of $10^{-17}$ and the full ceiling in units of $10^{-6}$. All bounds below use rational arithmetic.
\[
\begin{array}{r|rrrrr|rr}
 n&u_n&b_n&c_n&l_n&t_n&\text{composite part}&10^6\nu_n\\ \hline
1&841&320&841&578&450&13266140948559673&1132662\\
6&842&317&842&574&447&14085998616325546&1140860\\
12&844&314&844&570&444&15039132819185537&1150392\\
19&846&310&846&565&440&16021592552720023&1160216\\
26&848&306&848&560&437&16938245184049251&1169383\\
36&851&300&851&552&431&18755711015335179&1187558\\
45&853&295&852&545&426&20042363928031425&1200424\\
54&856&290&842&538&421&22335719406805594&1223358\\
60&859&285&834&532&417&24353992891821730&1243540\\
64&861&281&828&527&414&25795901554220980&1257960\\
70&864&275&820&520&410&27894643349290071&1278947\\
75&867&270&810&514&406&30458030843679944&1304581\\
80&869&264&792&507&402&33327893813577922&1333279\\
84&871&260&780&502&399&35399994642160786&1354000\\
\end{array}
\]
Since $8b_n>1$, only $2\le p\le7$ occur. In this order take $N$ from $40000,10000,2000,1000,800,600$. For $1\le k<p$ enumerate nondecreasing integers $a_i\ge\lfloor Nb_n\rfloor$ with sum $N-k$, taking each next entry through the floor of the remaining average. On the cell $N\alpha_i=a_i+\xi_i$, $0<\xi_i<1$, $\sum_i\xi_i=k$, the volume in the first $p-1$ fractional coordinates before ordering is
\[
V_{pk}:=\frac{1}{(p-1)!}\sum_{j=0}^k(-1)^j\binom pj(k-j)^{p-1}
\]
by inclusion and exclusion. Divide by $d_a$, the product of the factorials of the multiplicities of equal entries, by symmetry. The product $\prod_i(a_i+\xi_i)$ is at least $\prod_i(a_i+{\bf1}_{i>p-k})$. Indeed the minimum of its logarithm on the closed slice occurs at a vertex, and increasing a larger entry by one gives a smaller relative increase.

For a block of $r$ entries with integer sum $s$, the scaled size lies between $s+\max(0,k-p+r)$ and $s+\min(k,r)$. Discard a cell if any such interval lies in $[Nu_n,N(1-u_n)]$. For each partition sort the lower and upper endpoints separately. Bound the weight by the least and greatest entries in the resulting bins, including zero whenever a support test is undecided. Subtract the intervals from one and take the larger absolute endpoint $A$. Count the cell with the upper bound
\[
 \frac{NV_{pk}A^2}{d_a\prod_i(a_i+{\bf1}_{i>p-k})}.
\]
For $p=4$, $k=2$, subdivide by the three signs of $\xi_1+\xi_j-1$ for $2\le j\le4$. The eight regions have equal volume. Indeed, permuting coordinates interchanges the three pairings, changing the first coordinate by a double transposition reverses two signs, and replacing all $\xi_i$ by $1-\xi_i$ reverses all three. Use the resulting unit intervals for the pair sums, with opposite signs for complementary pairs. Sum over the eight regions before restricting the order within ties. Rounding each region's contribution up in units of $10^{-17}$ gives the composite column. For example, at $n=19$ the nonzero totals for $p=2,3,4,5$ are
\[
7189239675174761,\quad 7760762276459005,\quad729702658004924,\quad341887943081333.
\]
Adding the prime atom and rounding up gives the last column.
\end{proof}

\subsection{Disjoint contributions at larger shifts}\label{subsec:disjoint_shifts}

\begin{definition}[Bands]\label{def:disjoint_shifts_bands}
For $840\le k<1000$ let $g:=k/2000$. For $k<929$ define $n_k$ as the floor of $\min((g+1.6998)/4-.529906,(g-.42)/7+.00085,.006,.46895-g)/h$. Otherwise let $n_k:=\lfloor((5+3g-.0008)/12-.529852)/h\rfloor-2$.
\end{definition}

\begin{lemma}[Band endpoints]\label{lem:disjoint_shifts_band_endpoints}
For the fourteen listed shifts, $n_k\ge n$ for $2000u_n\le k<1000$ except at $(n,k)=(80,929),(84,929),(84,930)$.
\end{lemma}
\begin{proof}
Below $929$ the minimum of the four affine functions in \DHLdef{def:disjoint_shifts_bands} is concave. Its minimum on the indicated integer interval is attained at one of the two ends. Substitution at $2000u_n$ in the order of \DLT{factorization_weights_squared_norms} gives
\[
4, 8, 15, 21, 28, 39, 46, 55, 61, 65, 70, 76, 80, 84.
\]
At $928$ the value of $n_k$ is $136$. From $929$ onwards the rule is nondecreasing and the first three values are $77,80,84$. Thus the band rule alone does not supply the mixed conditions at the three indicated pairs.
\end{proof}

\begin{definition}[Cells for larger shifts]\label{def:larger_shift_cells}
Use the cells in the proof of \DLT{factorization_weights_squared_norms} with $a_1\ge1$, $p=3,\ldots,7$ and respective denominators $N=1000,800,400,200,160$. Denote the slice sum by $l$ in place of $k$.
\end{definition}

\begin{definition}[Block endpoints]\label{def:disjoint_shifts_block_endpoints}
For a block $A$ of cardinality $r$ and integer sum $s$, let $x_A:=(s+\max(0,l-p+r))/N$, $v_A:=(s+\min(l,r))/N$ and $m_A:=(s+lr/p)/N$. Let $c_A:=\min(x_A,1-v_A)$ and $e_A:=\min(v_A,1-x_A,1/2)$.
\end{definition}

\begin{definition}[Assignment]\label{def:disjoint_shifts_assignment}
The cell shift is the maximum over proper nonempty $A$ with $c_A\ge.42$ of $\min\{n_k:\lfloor2000c_A\rfloor\le k<\lceil2000e_A\rceil\}$. Give the cell shift zero if there is no eligible block.
\end{definition}

\begin{definition}[Lift]\label{def:disjoint_shifts_lift}
For $z>0$ define $L_z(\alpha):=z^{-1}\sum_A(-1)^{|A|}(z-\sum_{i\in A}\alpha_i)_+$ over all subsets, including the empty set. Let $M_n(z)$ be the integral of $L_z^2$ over cells of shift at least $n$, plus $\sum_{k:n_k\ge n}1/(2000g_k(1-g_k))$, where $g_k:=(k+1)/2000$.
\end{definition}

\begin{lemma}[Lower sum on a cell]\label{lem:disjoint_shifts_lower_sum_on_cell}
The contribution of each cell to $M_n(z)$ is bounded below by the rational expression in the proof whenever its shift is at least $n$ and $z$ is rational.
\end{lemma}
\begin{proof}
The smaller of a block and its complement has size in $[c_A,e_A]$. Taking the maximum in \DHLdef{def:disjoint_shifts_assignment} assigns the cell once, even when several blocks attain it. Enumeration gives $67199$, $7109828$, $29744163$, $17698157$ and $30118405$ cells of positive shift in order of increasing $p$.

Let $E$ be uniform expectation on the unordered slice. For the hinge $H_z(t):=(z-t)_+$, convexity bounds the expected hinge for block $A$ below by $H_z(m_A)$ and above by its chord on $[x_A,v_A]$ evaluated at $m_A$. At coincident endpoints take the common value. Sum these intervals with signs $(-1)^{|A|}$, obtaining bounds on $zE L_z$. Evaluate both bounds at the consecutive grid points of step $1/(pN)$ enclosing $z$. If the lower bounds are both nonnegative, interpolate them linearly to obtain $W$. If the upper bounds are both nonpositive, interpolate their negatives. Otherwise let $W:=0$. All hinges are affine between these grid points, so $|zE L_z|\ge W$.

By exchangeability and Maclaurin's inequality, the expectation of a product of $r$ distinct fractional coordinates is at most $(l/p)^r$. Expanding the product thus gives $E\prod_i(a_i+\xi_i)\le\prod_i(a_i+l/p)$. Cauchy--Schwarz and the cell volume give the lower bound
\[
 \int_{\rm cell} L_z^2\,d\mu_p
 \ge 10^{-18}\lfloor\frac{10^{18}NV_{pl}}{d_a\prod_i(a_i+l/p)}\rfloor (W/z)^2 .
\]
\end{proof}

\subsection{The two numerical bounds}\label{subsec:numerical_bounds}

\begin{definition}[Lists of shifts]\label{def:numerical_bounds_lists_of_shifts}
Case $0$ uses shifts $19$, $36$, $54$, $64$, $75$ with respective values $\nu_n$ of $1.41$, $1.45$, $1.49$, $1.54$, $1.59$. Case $1$ uses \DLT{factorization_weights_squared_norms}. In each case append all integers after the last shift through $319$.
\end{definition}

\begin{definition}[Price differences]\label{def:numerical_bounds_price_differences}
For $e<i\le7168$ let $H_i:=H_{i0}$ and $z_i:=z_{i0}$. Define $X_i:=\sum_{J\in A_{i0}}q_JF_J$, $Y_i:=\sum_{J\in A_{i0}}q_J/F_J$, $U_i:=H_i/(1-z_i)$ and $l_{in}:=\max(e+1,i-n)$.
\end{definition}

\begin{definition}[Successive increments]\label{def:numerical_bounds_successive_increments}
Let $V_{in}:=(z_i/(1-z_i))^2(Y_i-H_i^2/X_{l_{in}})$. Let $\Delta_{in}$ be its successive differences along the specified list, starting from zero.
\end{definition}

\begin{definition}[Lower masses]\label{def:numerical_bounds_lower_masses}
Let $M_n^-(z)$ use the cell bounds of \DLT{disjoint_shifts_lower_sum_on_cell} in $M_n(z)$. Round down to $27$ places after summing for each pair of factor count and exact shift. Round down each two-factor summand separately to the same precision.
\end{definition}

\begin{definition}[Recovery]\label{def:numerical_bounds_recovery}
For a listed pair let $K_{in}:=1/(\nu_n z_i^2)-1/z_i$. For an appended shift let $K_{in}:=M_n^-(z_i)/(1-z_i M_n^-(z_i))$. For $0\le g_i\le\sum_n K_{in}\Delta_{in}$ with $g_i<U_i$, let $E_i:=d_{i0}U_i g_i/((1+U_i)(U_i(1+U_i)-g_i))$.
\end{definition}

\begin{lemma}[Nested projections]\label{lem:numerical_bounds_nested_projections}
The differences $\Delta_{in}$ are nonnegative and are squared norms of mutually orthogonal increments.
\end{lemma}
\begin{proof}
Give $J$ mass $q_J F_J$ and let $t(J):=z_i{\bf1}_{A_{i0}}(J)/((1-z_i)F_J)$. The sets $A_{l_{in},0}$ increase with $n$ and contain the support of $t$. The projection onto mean-zero functions supported on each set is obtained by subtracting the mean there. Its squared norm is
\[
 \sum_J q_J F_J t(J)^2-\frac{(\sum_J q_J F_J t(J))^2}{X_{l_{in}}}=V_{in}.
\]
The projection spaces are nested. Pythagoras gives the assertion.
\end{proof}

\begin{lemma}[Row optimization]\label{lem:numerical_bounds_row_optimization}
For $d:=d_{i0}$ the maximum of $d-(\sqrt d-U_i r)^2-(U_i-g_i)r^2$ over real $r$ equals $dU_i/(1+U_i)+E_i$.
\end{lemma}
\begin{proof}
The quadratic coefficient is $-D$ for $D:=U_i(1+U_i)-g_i>0$. Completing the square gives $dU_i^2/D-D(r-U_i\sqrt d/D)^2$. Subtracting $dU_i/(1+U_i)$ from the maximum leaves $E_i$.
\end{proof}

\begin{lemma}[Recovered contributions]\label{lem:numerical_bounds_recovered_contributions}
One can take $0\le g_i<.778U_i$ with $10^{17}\sum_i E_i$ at least $243812614122337$ and $406701092306568$ in cases $0$ and $1$, respectively.
\end{lemma}
\begin{proof}
Form $M_n^-(z_i)$ by summing the rounded contributions in \DHLdef{def:numerical_bounds_lower_masses} from the largest shift down to $n$. The $1523$ rows have $.335<z_i\le.4149$, $H_i>0$ and $0\le z_iM_n^-(z_i)<.221$.

For each $J$ round $q_JF_J$ both ways and $q_J/F_J$ down to $26$ decimal places before forming the sums $X_i^-,X_i^+,Y_i^-$. Keep $H_i$ exact. For the first shift use the positive part of
\[
 (z_i/(1-z_i))^2Y_i^--(z_i U_i)^2/X_{l_{in}}^- .
\]
For each subsequent shift with predecessor $m$ use the positive part of
$(z_iU_i)^2(1/X_{l_{im}}^+-1/X_{l_{in}}^-)$.
\DLT{numerical_bounds_nested_projections} shows that both choices are lower bounds. Multiply by $K_{in}$, using $M_n^-$ for appended shifts, and round down to $27$ places. Sum once over the list to obtain $g_i$. Division gives $g_i/U_i<.498$ in case $0$ and $g_i/U_i<.778$ in case $1$.

Round each $E_i$ down to $21$ places. The following block sums start at $5646$ and are rounded down to units of $10^{-17}$ for display.
\[
\begin{array}{r|rr}
\text{last degree}&a=0&a=1\\ \hline
6299&44505305835&70667759902\\
6499&822379001477&1298051817681\\
6699&4336179277544&6673706683871\\
6899&77682405779426&124358733459679\\
7099&131529087205815&222988094112141\\
7168&29398057552238&51311838473291
\end{array}
\]
The ungrouped totals in units of $10^{-21}$ are $2438126141223372377$ and $4067010923065681909$. Dividing by $10^4$ and taking floors proves the bounds.
\end{proof}

\begin{definition}[Finite score]\label{def:numerical_bounds_finite_score}
For each case let $P_{\rm fin}:=m_*+R-C+\sum_i E_i$ with the choices of \DLT{numerical_bounds_recovered_contributions}. Define $L_{\rm fin}:=G-P_{\rm fin}$.
\end{definition}

\begin{lemma}[Finite loss bounds]\label{lem:numerical_loss_bounds}
In cases $0$ and $1$, respectively, $L_{\rm fin}\le.03334428064079030$ and $L_{\rm fin}\le.03178821271811661$.
\end{lemma}
\begin{proof}
Adding the bounds of Lemmas~\ref{lem:finite_score_contribution_before_projection} and~\ref{lem:numerical_bounds_recovered_contributions}, then subtracting from the upper bound for $G$ in \DLT{finite_score_mass_check}, gives the following bounds in units of $10^{-17}$.
\[
\begin{array}{c|rrr}
a & P_{\rm fin}\text{ lower} & L_{\rm fin}\text{ upper} & B\text{ lower}\\ \hline
0&99319685096074598&3334428064079030&2654113160153627\\
1&99475291888341967&3178821271811661&2654113160153627
\end{array}
\]
In case $0$ this gives $L_{\rm fin}/B\le1.25632475439971$, since
\[
\begin{aligned}
&125632475439971\cdot2654113160153627-10^{14}\cdot3334428064079030\\
&\qquad=1361422776424817>0.
\end{aligned}
\]
\end{proof}

\subsection{Sufficient conditions for the prime score}\label{subsec:prime_score_conditions}

\begin{definition}[Prime score]\label{def:prime_score_criterion}
For a fixed admissible $36$-tuple $(h_j)$ and nonnegative weights $w_x$ of positive total mass on $x\le m<2x$, let $P$ be the lower limit of the weighted mean of $\sum_{j=1}^{36}{\bf1}_{\mathbb P}(m+h_j)$.
\end{definition}

\begin{definition}[Test vectors]\label{def:prime_score_conditions_test_vectors}
For each $e<i\le7168$ take fixed vectors $\sigma_i,\tau_{in}$ in a real Hilbert space, with different rows orthogonal. Require $\|\sigma_i\|^2=1/z_i$ and let $m_{in}:=\langle\sigma_i,\tau_{in}\rangle$.
\end{definition}

\begin{definition}[Norm conditions]\label{def:prime_score_norm_conditions}
Require $\|\tau_{in}\|^2\le\nu_n$ for the listed pairs and $\|\tau_{in}\|^2=m_{in}\ge M_n^-(z_i)$ for appended shifts. Let $t_i(J):=z_i{\bf1}_{A_{i0}}(J)/((1-z_i)F_J)$.
\end{definition}

\begin{definition}[Mixed conditions]\label{def:prime_score_mixed_conditions}
For real $r_i$ require $\langle W_J,\sigma_i\rangle=0$ for all $J$. On $A_{l_{in},0}$ require $\langle W_J,\tau_{in}\rangle-r_it_i(J)(\epsilon_n/z_i-m_{in})$ to be constant in $J$, where $\epsilon_n$ is one for listed pairs and zero for appended shifts.
\end{definition}

\begin{lemma}[Projection bound]\label{lem:prime_score_conditions_projection_bound}
Under Definitions~\ref{def:prime_score_conditions_test_vectors}--\ref{def:prime_score_mixed_conditions}, $\sum_J q_JF_J\|W_J\|^2\ge\sum_i g_i r_i^2$.
\end{lemma}
\begin{proof}
Let $v_{in}$ be the projection increments of \DLT{numerical_bounds_nested_projections}. They have mean zero, are supported on $A_{l_{in},0}$ and satisfy $\langle v_{in},t_i\rangle=\|v_{in}\|^2=\Delta_{in}$. For a fixed row and shift abbreviate $z:=z_i$, $m:=m_{in}$ and $M:=M_n^-(z)$. Define
\[
 Z_{in}:=r_iv_{in}
 \begin{cases}
 \tau_{in}/(\nu_n z)-\sigma_i & \text{for a listed pair},\\
 (zM\sigma_i-\tau_{in})/(1-zM)&\text{for an appended shift}.
 \end{cases}
\]
These vectors are orthogonal by the row condition and \DLT{numerical_bounds_nested_projections}. The constant in \DHLdef{def:prime_score_mixed_conditions} drops out. For a listed pair the coefficient of $r_i^2\Delta_{in}$ in $2\langle W,Z_{in}\rangle-\|Z_{in}\|^2$ is at least
\[
 \frac{2(1/z-m)}{\nu_n z}-\frac1{\nu_n z^2}+\frac{2m}{\nu_n z}-\frac1z=K_{in}.
\]
For an appended shift the coefficient is $(m-zM^2)/(1-zM)^2\ge K_{in}$. Expanding $\|W-\sum_{i,n} Z_{in}\|^2\ge0$ in the norm with masses $q_JF_J$ proves the claim.
\end{proof}

\begin{definition}[Comparison condition]\label{def:prime_score_conditions_comparison_condition}
Let $d_i:=d_{i0}$ and $R':=R-\sum_i d_iU_i/(1+U_i)$. Require for every $(r_i)$ a family as in Definitions~\ref{def:prime_score_conditions_test_vectors}--\ref{def:prime_score_mixed_conditions} with
$P\ge m_*+R'-C+\sum_i(d_i-(\sqrt{d_i}-U_ir_i)^2-U_ir_i^2)+\sum_J q_JF_J\|W_J\|^2$.
\end{definition}

\begin{lemma}[Transfer to primes]\label{lem:prime_score_conditions_transfer_to_primes}
If the geometric score lies in $[G_-,G_+]$ and \DHLdef{def:prime_score_conditions_comparison_condition} holds, then $P\ge P_{\rm fin}$ and $L\le L_{\rm fin}$.
\end{lemma}
\begin{proof}
Apply \DLT{prime_score_conditions_projection_bound} and then maximize each row by \DLT{numerical_bounds_row_optimization}. The terms $d_iU_i/(1+U_i)$ restore the omitted part of $R$. This gives $P\ge P_{\rm fin}$, so $G-P\le L_{\rm fin}$. The budget is positive by \DLT{finite_score_mass_check}.
\end{proof}

\subsection{A comparison with thirty factor weights}\label{subsec:extended_factor_weights}

\begin{definition}[Third comparison]\label{def:quadratic_exterior_price_comparison}
In case $2$ retain $D_{36}$ and $T_{36}$. Use $Q_{36\mathrm b}$ and $A_{36\mathrm b}$ in place of $Q_{36}$ and $A_{36}$, with the same units. For $\eta:=.2295$ set $c_{ij0}:=1/(z_{ij}-(z_{ij}-\eta)_+^2/(2\eta))$.
\end{definition}

\begin{definition}[Extended bands]\label{def:extended_factor_weight_bands}
For case $2$ let $g:=k/2000$ and $840\le k<1000$. In the assignment and lower sums use
$ n_k:=\max\{\min(260,\lfloor(g-.41968)/(4h)\rfloor),\lfloor((5+3g-.0008)/12-.529852)/h\rfloor-2\}$.
\end{definition}

\begin{lemma}[Thirty squared norms]\label{lem:extended_factor_weights_thirty_squared_norms}
For the parameters below, $1+\sum_{p\ge2}\int\chi_n^2\,d\mu_p\le\nu_n$ and $n_k\ge n$ whenever $2000u_n\le k<1000$.
\end{lemma}
\begin{proof}
The five parameter columns have units of $1/2000$. Let $C_n$ be the upper sum for the composite part in units of $10^{-17}$. Use the partitions of \DHLdef{def:factorization_weights_two_and_three_blocks} and the cell bounds of \DLT{factorization_weights_squared_norms}.
\[
\begin{array}{r|rrrrr|rr}
n&u_n&b_n&c_n&l_n&t_n&C_n&10^6\nu_n\\ \hline
1&841&320&841&578&450&13266140948559673&1132662\\
6&842&317&842&574&447&14085998616325546&1140860\\
12&843&314&843&570&444&14845409440807678&1148455\\
19&845&310&845&565&440&15845318576220310&1158454\\
26&847&306&847&560&437&16761963880607419&1167620\\
36&850&300&850&552&431&18504443907781114&1185045\\
45&853&295&852&545&426&20042363928031425&1200424\\
54&855&290&842&538&421&22066682146389200&1220667\\
60&857&286&836&533&418&23540080799978059&1235401\\
64&858&284&832&530&416&24339742254528147&1243398\\
70&860&280&826&525&413&25752606934298603&1257527\\
75&862&277&820&521&410&27064008302175235&1270641\\
80&863&275&814&518&407&28223874133143371&1282239\\
84&864&272&810&514&405&29319205161436693&1293193\\
88&865&270&806&512&403&30239766661809767&1302398\\
92&866&268&802&509&401&31220726664591435&1312208\\
96&868&265&795&505&399&32941194456279959&1329412\\
100&869&263&789&502&396&34186304533475980&1341864\\
102&869&262&786&501&395&34573782435568006&1345738\\
105&870&260&780&498&394&35557673623578308&1355577\\
110&872&257&771&494&391&37539097965678132&1375391\\
115&873&254&762&490&388&39052547246103460&1390526\\
120&875&251&753&486&386&40741904722436918&1407420\\
125&876&249&747&483&383&42026962897033034&1420270\\
130&877&246&738&479&380&43724142054843837&1437242\\
135&879&243&729&475&377&45867898834531819&1458679\\
140&880&240&720&471&375&47407901243562622&1474080\\
145&882&237&711&467&372&49802233083780154&1498023\\
150&883&234&702&463&369&51707601885952087&1517077\\
155&885&231&693&459&367&53812535546798928&1538126\\
\end{array}
\]
Indeed $4b_n\ge u_n$ in every row. For $p\ge8$ and $\alpha_1\ge b_n$, four coordinates and their complement each have sum at least $u_n$, so $\chi_n=0$. For $2\le p\le7$ the same six denominators and rounding rule as in \DLT{factorization_weights_squared_norms} apply. For example, at $n=155$ the six upper sums are
\[
\begin{aligned}
&40570128487950513,\quad 8971216875291075,\quad 4090549352867728,\\
&180047371144354,\quad 561614337200,\quad 31845208058.
\end{aligned}
\]
The last column equals $10^6+\lceil C_n/10^{11}\rceil$. Both arguments of the maximum in \DHLdef{def:extended_factor_weight_bands} are nondecreasing. The table gives $u_n-.41968\ge4hn$ in every row. Since $n\le155$, the first argument suffices.
\end{proof}

\begin{definition}[Third list of shifts]\label{def:extended_factor_weights_shift_list}
For case $2$ take the thirty pairs $(n,\nu_n)$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, then append each integer from $156$ through $319$. Use this list in the projection increments, the recovery and the comparison condition.
\end{definition}

\begin{lemma}[Third finite loss bound]\label{lem:extended_factor_weights_finite_loss_bound}
In case $2$ we have $P_{\rm fin}\ge.99588633371638288$ and $L_{\rm fin}\le.03065479788515340$.
\end{lemma}
\begin{proof}
Using the $778$ selections in Definition~\ref{def:quadratic_exterior_price_comparison}, sum the short contributions and the four exterior charges as in \DLT{finite_score_contribution_before_projection}. The bounds in units of $10^{-17}$ are
\[
\begin{aligned}
10^{17}R&\ge27658173053031603, & 10^{17}C&\le549010243257617,\\
10^{17}(m_*+R-C)&\ge99054066500424295.
\end{aligned}
\]
Every band has positive shift, so the counts of assigned cells in \DLT{disjoint_shifts_lower_sum_on_cell} are unchanged. Reassign each cell by \DHLdef{def:extended_factor_weight_bands} before summing in \DHLdef{def:numerical_bounds_lower_masses}. Apply the two lower bounds for the increments in the proof of \DLT{numerical_bounds_recovered_contributions} to the list of \DHLdef{def:extended_factor_weights_shift_list}. The $1523$ rows have $H_i>0$, $0\le z_iM_n^-(z_i)<.227$ at the appended shifts and $0\le g_i<.779U_i$. Rounding each $E_i$ down at $21$ decimal places gives the following block floors in units of $10^{-17}$.
\[
\begin{array}{r|r@{\qquad}r|r}
\text{last degree}&\text{floor}&\text{last degree}&\text{floor}\\ \hline
6299&81173130636&6899&157625758007475\\
6499&1533383855125&7099&301685310522118\\
6699&8267730860612&7168&65373514838025
\end{array}
\]
Before rounding the six blocks, the sum is $5345668712139937962$ in units of $10^{-21}$. Thus
\[
 10^{17}P_{\rm fin}\ge99054066500424295+534566871213993=99588633371638288.
\]
\DLT{finite_score_mass_check} gives $10^{17}G\le102654113160153628$. Subtraction gives the loss bound.
\end{proof}

\subsection{A comparison through shift 552}\label{subsec:extended_shifts}

\begin{definition}[Fourth comparison]\label{def:series_exterior_price_comparison}
In case $3$ use $Q_{36\mathrm c}$ in the units of \DHLdef{def:finite_score_selections}. Retain $D_{36},T_{36},A_{36\mathrm b}$ and $\eta=.2295$. For $z>\eta$ define $u:=(z-\eta)/(z+\eta)$ and $p(z):=2z-\eta-2z(u+u^3/3+u^5/5+u^7/7+u^9/(9(1-u^2)))$.
\end{definition}

\begin{definition}[First exterior price]\label{def:extended_shifts_first_exterior_price}
For $z\le\eta$ set $p(z):=z$. In \DHLdef{def:finite_score_exterior_charge} take $c_{ij0}:=1/p(z_{ij})$, keeping the three other factors unchanged.
\end{definition}

\begin{lemma}[Integral bound]\label{lem:extended_shifts_integral_bound}
For $0<z\le.344$ we have $0<p(z)\le z-\int_{\min(z,\eta)}^z(z-t)\,dt/t$.
\end{lemma}
\begin{proof}
For $z\le\eta$ both sides equal $z$. Otherwise the right side is $2z-\eta-z\log(z/\eta)$. Integrating the geometric series for $2/(1-u^2)$ gives
\[
 \log(z/\eta)=2\sum_{j\ge0}\frac{u^{2j+1}}{2j+1}
 \le 2(u+u^3/3+u^5/5+u^7/7+u^9/(9(1-u^2))).
\]
The last expression is at most $2u/(1-u^2)<1$ since $0<u<1/5$. This proves both inequalities.
\end{proof}

\begin{definition}[Band assignment]\label{def:extended_shifts_band_assignment}
In case $3$, for $840\le k<1000$ let $g:=k/2000$. Define $a_k:=\lfloor(g-.41968)/(4h)\rfloor$ and $b_k:=\lfloor(5g-2.22011)/(12h)\rfloor$. Use $n_k:=\min(a_k,\max(260,b_k))$.
\end{definition}

\begin{definition}[Test positions]\label{def:extended_shifts_test_positions}
For each pair of Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds} set $N=n_{2000u_n}$, using $u$ of \DHLdef{def:six_further_shifts} in the last six pairs. Keep the first test at a tie and write $\nu(N)$ for its ceiling.
\end{definition}

\begin{lemma}[Band range]\label{lem:extended_shifts_band_range}
The $n_k$ increase weakly from $2$ to $552$. There are $35$ distinct positions, each at least the original shift of its test.
\end{lemma}
\begin{proof}
Both arguments of the minimum are nondecreasing. At $k=840$ and $999$ the minimum equals $a_k$, giving $2$ and $552$. Substitution of the $36$ endpoints in order gives
\[
\begin{array}{rrrrrrrrrrrr}
5&9&12&19&26&36&47&54&61&64&71&78\\
81&85&88&92&99&102&102&105&112&116&123&126\\
130&137&140&147&150&157&175&192&209&227&244&260.
\end{array}
\]
At $102$ retain the test originally at $100$. The multipliers are unchanged.
\end{proof}

\begin{definition}[Row sets]\label{def:extended_shifts_row_sets}
For $a=(i,r)$ a short row with $H_a:=H_{ir}>0$, write $z_a=z_{ir}$, $d_a=d_{ir}$ and $U_a=H_a/(1-z_a)$. Let $f_{Jr}$ be the minimum of $8192$ and the $T_{rj0}-p_{Jj0}$ with $p_{Jj0}>K_j$. Set $S_{aN}:=\{J:i\le f_{Jr}+N\}$.
\end{definition}

\begin{definition}[Increments]\label{def:extended_shifts_increments}
Take the positions through $227$, then every integer through $552$. In Definitions~\ref{def:numerical_bounds_price_differences} and~\ref{def:numerical_bounds_successive_increments} replace $i$ by $a$, $A_{i0}$ by $A_{ir}$ and $A_{l_{in},0}$ by $S_{aN}$. Write $X_{aN}$ for the mass of $S_{aN}$ and $\Delta_{aN}$ for the resulting increment.
\end{definition}

\begin{definition}[Two coefficients]\label{def:extended_shifts_two_coefficients}
For a listed position let $C_a(m):=1/(\nu(m) z_a^2)-1/z_a$. For $N\ge228$ let $D_a(N):=M_N^-(z_a)/(1-z_a M_N^-(z_a))$ with the bands of \DHLdef{def:extended_shifts_band_assignment}. For $228\le N\le260$ take $m(N)=244$ if $N\le244$ and $260$ otherwise.
\end{definition}

\begin{definition}[Choice on each increment]\label{def:extended_shifts_choice_on_each_increment}
Use $K_{aN}:=C_a(N)$ through $227$, $K_{aN}:=D_a(N)$ after $260$ and $K_{aN}:=\max\{C_a(m(N)),D_a(N)\}$ in between. Use the corresponding test, choosing the listed one on ties.
\end{definition}

\begin{definition}[Eight-group comparison]\label{def:extended_shifts_eight_group_comparison}
Use the rounding in \DLT{numerical_bounds_recovered_contributions} for $g_a$ with $K_{aN}$ and $\Delta_{aN}$. Define $E_a$ by \DHLdef{def:numerical_bounds_recovery} with these row data. Set $P_{552}:=m_*+R-C+\sum_a E_a$ and $L_{552}:=G-P_{552}$.
\end{definition}

\begin{lemma}[Projection bounds]\label{lem:extended_shifts_projection_bounds}
The increments in each row are squared norms of orthogonal vectors. If $K_{aN}\ge0$, then $0\le g_a\le\sum_N K_{aN}\Delta_{aN}$.
\end{lemma}
\begin{proof}
\DHLdef{def:finite_score_exterior_intervals} gives $p_{Jj0}\le T_{rj0}-b_{Jr}$ whenever $p_{Jj0}>K_j$. Thus $f_{Jr}\ge b_{Jr}$, so the sets $S_{aN}$ are nested and contain $A_{ir}$. Project $t_a(J):=z_a{\bf1}_{A_{ir}}(J)/((1-z_a)F_J)$ onto mean-zero functions supported on each set, with masses $q_JF_J$. \DLT{numerical_bounds_nested_projections} applies with these sets. The two lower differences in \DLT{numerical_bounds_recovered_contributions} round the positive terms down and the subtracted terms up. Taking positive parts, multiplying by $K_{aN}$ and rounding down proves the inequalities.

For $228\le N\le260$ we have $S_{aN}\subseteq S_{a,m(N)}$. A mixed identity constant on the latter set is therefore constant on the support of the increment at $N$. Using the listed test on this smaller set leaves its coefficient unchanged in the square expansion of \DLT{prime_score_conditions_projection_bound}. At a common shift the two tests have separate vectors, one for each type in \DHLdef{def:prime_score_mixed_conditions}. \DHLdef{def:extended_shifts_choice_on_each_increment} selects one per increment. Orthogonality within the row holds even when consecutive increments use the same test.
\end{proof}

\begin{lemma}[Finite loss through shift $552$]\label{lem:extended_shifts_finite_loss}
We have $P_{552}\ge.99652755180594628$ and $L_{552}\le.03001357979559000$.
\end{lemma}
\begin{proof}
Sum the $778$ selections of $Q_{36\mathrm c}$ by the prefix sums and outward rounding of \DLT{finite_score_contribution_before_projection}. With the price of \DHLdef{def:extended_shifts_first_exterior_price} this gives
\[
 10^{17}R\ge27646063151646709,\qquad 10^{17}C\le542303791465809.
\]
Adding $\lfloor10^{17}m_*\rfloor=71944903690650309$ to the difference gives $99048663050831209$.

All bands have positive shift by Lemma~\ref{lem:extended_shifts_band_range}. The assigned cell counts of \DLT{disjoint_shifts_lower_sum_on_cell} therefore remain unchanged. For each eligible block use the first band it meets, since the shifts are nondecreasing. Maximize over the eligible blocks of each cell and count the cell once. Sum by \DHLdef{def:numerical_bounds_lower_masses} down to $N=228$. The active rows have $.281<z_a\le.4149$ and $0\le z_aM_N^-(z_a)<.300$. Thus all coefficients are nonnegative since $2.145786\cdot.4149<1$.

For each group enter $q_J$ and $q_J/F_J$ at $b_{Jr}$, rounding only the latter down at $26$ places. Enter the two values of $q_JF_J$ rounded down and up at $26$ places at $\min(K_r,f_{Jr}+N)$. Sum downwards in degree to obtain $H_a,Y_a^-,X_{aN}^-,X_{aN}^+$. The last active degree is $7168$ in groups $0$ to $2$, $6932$ in groups $3$ to $5$ and $6918$ in groups $6$ and $7$. This gives $3\cdot1523+3\cdot1287+2\cdot1273=10976$ rows. Apply the two lower differences of \DLT{numerical_bounds_recovered_contributions}. At $N=228,260$ the appended coefficient is strictly larger in $992,1138$ rows of group zero, respectively.

The second column of each half gives $\lceil10^8\max_i g_a/U_a\rceil$ after rounding the products down at $27$ places. Hence $g_a<.815U_a$. With $s_r:=\sum_i\lfloor10^{21}E_a\rfloor$ we obtain
\[
\begin{array}{r|rr@{\qquad}r|rr}
r&\text{ceiling}&s_r&r&\text{ceiling}&s_r\\ \hline
0&78728769&5763739093022458785&4&79584388&1082267550751087\\
1&78728769&147770617348153087&5&79584388&11924331335352\\
2&78728769&83162712043417168&6&81460984&19358051584014760\\
3&79584388&24044021481697263&7&81460984&1752610272369278
\end{array}
\]
The sum of the eight integers gives
\[
\begin{aligned}
 10^{17}P_{552}
 &\ge99048663050831209+\lfloor6040921297634196780/10^4\rfloor\\
 &=99652755180594628.
\end{aligned}
\]
Subtract this from $102654113160153628$, the upper bound for $10^{17}G$ in \DLT{finite_score_mass_check}.
\end{proof}

\begin{definition}[Signed comparison]\label{def:extended_shifts_signed_comparison}
Let $\xi_a:=U_a\sqrt{d_a}/(U_a(1+U_a)-g_a)$. For vectors $W_J$ in a real Hilbert space use masses $q_JF_J$ in the inner product. Define
$\mathcal Q_{552}(W):=m_*-C+\sum_a(d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2)+\|W\|^2$.
\end{definition}

\begin{lemma}[Signed bound]\label{lem:extended_shifts_signed_bound}
If $P\ge\mathcal Q_{552}(W)$, then $P-P_{552}\ge2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for every $Z$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:extended_shifts_finite_loss} gives $g_a<U_a$. By the row maximum of \DLT{numerical_bounds_row_optimization}, the contribution to $R$ plus $E_a$ equals
\[
 d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2+\xi_a^2g_a .
\]
Inactive rows contribute zero. Subtract the sum from $\mathcal Q_{552}(W)-m_*+C$ and use $\|W-Z\|^2\ge0$. In particular, if $Z=\sum_a Z_a$, then the term $-\|Z\|^2$ includes $-2\sum_{a<b}\langle Z_a,Z_b\rangle$ in lexicographic order. Lemma~\ref{lem:extended_shifts_projection_bounds} only separates increments within a row.
\end{proof}

\subsection{A second mass table for 36 shifts}\label{subsec:radial_masses}

\begin{definition}[Masses and selections]\label{def:radial_masses_and_selections}
In case $4$ use $D_{36\mathrm d}$ and $Q_{36\mathrm d}$ in the units of Definitions~\ref{def:finite_geometric_score} and~\ref{def:finite_score_selections}. Keep the levels, prices, bands and tests of case $3$. Denote the resulting quantities by primes.
\end{definition}

\begin{definition}[Finite ratio]\label{def:radial_masses_finite_ratio}
For $G'\in[G'_-,G'_+]$ let $B':=G'-1$, $P':=m'_*+R'-C'+\sum_a E'_a$ and $L':=G'-P'$. Use $g'_a$ from \DHLdef{def:extended_shifts_eight_group_comparison} with the case $4$ data.
\end{definition}

\begin{lemma}[Budget]\label{lem:radial_masses_budget}
For $b:=25946497296160978149240$ we have $b<10^{24}B'<b+1$.
\end{lemma}
\begin{proof}
The first row of $D_{36\mathrm d}$ gives
\[
\begin{aligned}
10^{42}m'_*&=723685744390118596671616773350620894411351,\\
10^{42}G'_-&=1025946497296160978149240535279815598725992,\\
10^{42}G'_+&=1025946497296160978149240535279820642457902.
\end{aligned}
\]
The other $2547$ rows give
$10^{42}(m'_*+\sum_{i,r}d'_{ir}-G'_-)=902867120<5043731910=10^{42}(G'_+-G'_-)$.
Subtracting $10^{42}$ from each endpoint integer and dividing by $10^{18}$ gives the claim.
\end{proof}

\begin{lemma}[Short and exterior terms]\label{lem:radial_masses_short_and_exterior_terms}
For $a_0:=990838541565470636042994$ we have $a_0-1<10^{24}(m'_*+R'-C')<a_0+4$.
\end{lemma}
\begin{proof}
Use the $778$ selections in $Q_{36\mathrm d}$. Sum downwards from each cutoff for $H'_{ir}$ and use the four disjoint intervals of \DHLdef{def:finite_score_exterior_intervals} for each exterior group. Apply the rounding at $54$ places in the proof of \DLT{finite_score_contribution_before_projection} with the price of \DHLdef{def:extended_shifts_first_exterior_price}. Denote the resulting sums by $\widehat R$ and $\widehat C$. Taking floors gives
\[
\begin{aligned}
\lfloor10^{24}m'_*\rfloor&=723685744390118596671616,\\
\lfloor10^{24}\widehat R\rfloor&=272597981501531932237163,\\
\lfloor10^{24}\widehat C\rfloor&=5445184326179892865785.
\end{aligned}
\]
Adding the first two integers and subtracting the third gives $a_0$.
There are $10976$ nonzero lengths $H'_{ir}$, so $0\le R'-\widehat R\le10976\cdot10^{-54}$. For each selection the entries satisfy $q'_JS'_J<10^{13}\min_d s'_{Jd}$. Each interval has at most $8192-6918=1274$ terms. Subtraction of prefix sums keeps exactly the rounding errors in the interval. Thus
\[
0\le\widehat C-C'\le778\cdot9\cdot4(1274\cdot10^{13}+1)10^{-54}<10^{-33}.
\]
In units of $10^{-24}$, the fractional parts of the first two terms add less than two and the third subtracts less than one. The two rounding errors together add less than one, giving the claimed bounds.
\end{proof}

\begin{lemma}[Finite score]\label{lem:radial_masses_finite_score}
For $d:=31719465298435358989116307$ we have $d<10^{28}(1-P')<d+60976$.
\end{lemma}
\begin{proof}
The cutoffs in $Q_{36\mathrm d}$ agree row by row with those in $Q_{36\mathrm c}$. All lengths are positive. Hence the active rows, sets and coefficients are those of Lemma~\ref{lem:extended_shifts_finite_loss}. Recompute $H'_a$ exactly. For $Y'_a$ round $q'_J/F'_J$ down and for $X'_{aN}$ round $q'_JF'_J$ both ways at $26$ places before summation. Use the positive parts in \DLT{numerical_bounds_recovered_contributions} and round each product with $K_{aN}$ down at $27$ places to obtain $g'_a$ by summation.

For each group let $v_r:=\lceil10^8\max_i g'_a/U'_a\rceil$ and $s_r:=\sum_i\lfloor10^{28} E'_a\rfloor$ over active rows $a=(i,r)$. Substituting in \DHLdef{def:numerical_bounds_recovery} gives
\[
\begin{array}{c|r|r|r}
r&\text{rows}&v_r&s_r\\ \hline
0&1523&78711402&57131033899012699058068229\\
1&1523&78711402&1468343218671352212998408\\
2&1523&78711402&829867922443735000596071\\
3&1287&79476200&244629746328112835487585\\
4&1287&79476200&11091779894150470339502\\
5&1287&79476200&123091718358871345115\\
6&1273&81443015&191348713038955626098099\\
7&1273&81443015&18680675750916505959708
\end{array}
\]
In particular $0\le g'_a<.815U'_a$. The last column sums to $s:=59895119046858280580892717$. Each floor loses less than one unit, so Lemma~\ref{lem:radial_masses_short_and_exterior_terms} gives
\[
10^4(a_0-1)+s<10^{28}P'<10^4(a_0+4)+s+10976.
\]
Subtracting the endpoints from $10^{28}$ gives the two bounds.
\end{proof}

\begin{lemma}[Comparison with the prime score]\label{lem:radial_masses_comparison_with_prime_score}
If $P\ge\mathcal Q'_{552}(W)$ and $2\langle W,Z\rangle-\|Z\|^2\ge\sum_a(\xi'_a)^2g'_a$ for some $W,Z$, then $P\ge P'$.
\end{lemma}
\begin{proof}
By the proof of Lemma~\ref{lem:radial_masses_finite_score}, $g'_a<U'_a$ on all active rows. Thus the row identity in Lemma~\ref{lem:extended_shifts_signed_bound} applies with the new data. Summation gives
\[
P-P'\ge\|W\|^2-\sum_a(\xi'_a)^2g'_a\ge\|W-Z\|^2\ge0.
\]
\end{proof}

\subsection{An extra degree in the first exterior interval}\label{subsec:extra_degree}

\begin{definition}[Exterior endpoints]\label{def:extra_degree_exterior_endpoints}
Use \DHLdef{def:restricted_multipliers_refined_tests_at_prices} with $\delta=\rho=0$. Define $\widetilde T_{rjd}:=T_{rjd}+{\bf1}_{d=0,\ r+j\le6}$. Let $\widetilde p_{Jjd}$ be the endpoints of \DHLdef{def:finite_score_exterior_intervals} at $\widetilde T$.
\end{definition}

\begin{definition}[Revised charge]\label{def:extra_degree_charge}
Let $\widetilde C$ be $C_{1,0}$ at the new endpoints with $.419735$ in place of $.419664$ in \DHLdef{def:finite_score_exterior_factors} and $.000236$ in place of $.000231$ in \DHLdef{def:finite_score_exterior_charge}. Keep $c_{ij0}=1/p(z_{ij})$.
\end{definition}

\begin{definition}[Projection sets]\label{def:extra_degree_projection_sets}
Define $\widetilde f_{Jr}$ as the minimum of $8192$ and all $T_{rj0}-\widetilde p_{Jj0}$ with $\widetilde p_{Jj0}>K_j$. For $a=(i,r)$ let $\widetilde S_{an}:=\{J:i\le\widetilde f_{Jr}+n\}$ at the $325$ positions of \DHLdef{def:restricted_multipliers_refined_positions}.
\end{definition}

\begin{lemma}[Degree bound]\label{lem:extra_degree_bound}
The sets increase and contain $A_a$. For $J\in\widetilde S_{an}$ and $K_j<l\le\widetilde p_{Jj0}$ we have $i+l\le T_{rj0}+n$.
\end{lemma}
\begin{proof}
For each index entering the minimum, $\widetilde p_{Jj0}\le\widetilde T_{rj0}-b_{Jr}\le T_{rj0}+1-b_{Jr}$. Hence $\widetilde f_{Jr}\ge b_{Jr}-1$. The first position is $2$, so every set contains $A_a$. Nesting follows from the increase of $n$. For the indicated $l$ the defining minimum gives
\[
 i+l\le\widetilde f_{Jr}+n+\widetilde p_{Jj0}\le T_{rj0}+n.
\]
Thus the shifted bound uses the original $T_{rj0}$.
\end{proof}

\begin{definition}[Finite score]\label{def:extra_degree_finite_score}
Use $\widetilde S_{an}$ in Definitions~\ref{def:short_group_projection_increments} and~\ref{def:short_group_projection_rounded_recovery}, with $K_{an}$ from \DHLdef{def:restricted_multipliers_choice_at_refined_position}. Denote the results by $\widetilde\Delta_{an},\widetilde g_a,\widetilde E_a$. Let $\widetilde A:=m'_*+R_1-\widetilde C$, $\widetilde P:=\widetilde A+\sum_a\widetilde E_a$ and $\widetilde L:=G'-\widetilde P$.
\end{definition}

\begin{lemma}[Contribution before projection]\label{lem:extra_degree_contribution_before_projection}
For $a_*:=990899758484362887959074$ we have $a_*-1<10^{24}\widetilde A<a_*+4$.
\end{lemma}
\begin{proof}
Use the lengths and ordered prices of Definitions~\ref{def:masses_length_multipliers}--\ref{def:masses_ordered_prices}. For each $J,d$ sum $\lceil10^{54}c_{ijd}d'_{ij}\rceil$ over the nine groups and the degrees $\widetilde p_{Jjd}<i\le\widetilde p_{Jj,d-1}$ using \DHLdef{def:extra_degree_charge}. Multiply that sum by $q_JS_J/s_{Jd}$ and take the ceiling. Sum these integers over the $778$ selections and four intervals. Integer division by $10^{30}$ gives $5377896227658937848515$.

Only the endpoint for $d=0$ can increase. The intervals remain disjoint and each has length at most $1274$. Hence \DLT{masses_selection_bounds} bounds the upward error in the charge before division and truncation by $778\cdot4(9\cdot1274\cdot10^{13}+1)10^{-54}<10^{-33}$ in the original units. The two positive terms are unchanged. By Lemmas~\ref{lem:radial_masses_short_and_exterior_terms} and~\ref{lem:masses_bounds_before_projection} the three integers give
\[
 a_*=723685744390118596671616+272591910321903229135973
       -5377896227658937848515.
\]
The charge floor costs less than one unit on the lower side. The two positive floors and the rounding errors together cost less than four on the upper side.
\end{proof}

\begin{lemma}[Recovery]\label{lem:extra_degree_recovery}
Every active row satisfies $0\le\widetilde g_a<.816U_a$ and $\widetilde g_a\le\sum_n K_{an}\widetilde\Delta_{an}$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:extra_degree_bound} gives the hypotheses of \DLT{short_group_projection_orthogonality_within_row}. For each row the orthogonal differences therefore have squared norms $\widetilde\Delta_{an}$. Lemma~\ref{lem:restricted_multiplier_increment_contribution} uses only nesting, containment and the bounds for the coefficients, so its lower rounding applies to the new sets.

For the numerical bound retain $H_a,Y_a^-$ of Lemma~\ref{lem:restricted_multipliers_recovery_at_prices}. In group $r$ enter $\lfloor10^{26}q_J F_J\rfloor$ and $\lceil10^{26}q_J F_J\rceil$ at $\widetilde f_{Jr}$. Sum downwards through $i-n$ and divide by $10^{26}$ for $\widetilde X^-_{an},\widetilde X^+_{an}$. Start at $w:=Y_a^-/(1-z_a)^2$. At each successive position add
\[
 10^{-27}\lfloor10^{27} z_a^2 K_{an}(w-U_a^2/\widetilde X^-_{an})_+\rfloor
\]
to the row sum and replace $w$ by $U_a^2/\widetilde X^+_{an}$. Use the ceilings of Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} through $260$ and the product sums of \DLT{boundary_cells_product_denominators} from $230$, taking the larger coefficient in the overlap. With $c_r:=\lceil10^8\max_i\widetilde g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}\widetilde E_a\rfloor$ this gives
\[
\begin{array}{c|r|r|r}
 r&\text{rows}&c_r&s_r\\ \hline
0&1523&78842083&57331735609887635974538278\\
1&1523&78842083&1475619534676151376872194\\
2&1523&78842083&833415737387053162552958\\
3&1287&79661840&246897462231725094224396\\
4&1287&79661840&11200152946018291159696\\
5&1287&79661840&124378906035230648566\\
6&1273&81555924&192045703960470963379860\\
7&1273&81555924&18759552904966515878395
\end{array}
\]
In particular $\max_r c_r=81555924<81600000$.
\end{proof}

\begin{lemma}[Deficit]\label{lem:extra_degree_deficit}
For $d_*:=30892617023471063799954681$ we have $d_*<10^{28}(1-\widetilde P)<d_*+60976$.
\end{lemma}
\begin{proof}
The last column in Lemma~\ref{lem:extra_degree_recovery} sums to $s:=60109798132900056609254343$. The $10976$ floors lose less than $10976$ units in total. Adding Lemma~\ref{lem:extra_degree_contribution_before_projection} gives
\[
 10^4(a_*-1)+s<10^{28}\widetilde P<10^4(a_*+4)+s+10976.
\]
Subtracting the upper endpoint from $10^{28}$ gives $d_*$. The width is $5\cdot10^4+10976=60976$.
\end{proof}

\begin{definition}[Signed comparison]\label{def:extra_degree_signed_comparison}
Use \DHLdef{def:restricted_multipliers_quadratic_form_at_prices} at $\delta=\rho=0$ with $\widetilde C$ and the sets and row quantities of Definitions~\ref{def:extra_degree_projection_sets} and~\ref{def:extra_degree_finite_score}. Denote the form, remainder and sum of row images by $\widetilde{\mathcal Q}$, $\widetilde{\mathcal R}$ and $\widetilde Z$.
\end{definition}

\begin{lemma}[Transfer]\label{lem:extra_degree_transfer}
If $P\ge\widetilde{\mathcal Q}(W)$, then $P\ge\widetilde P+\widetilde{\mathcal R}(W)+\|W-\widetilde Z\|^2$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:extra_degree_recovery}, all denominators in the row identity of Lemma~\ref{lem:restricted_multipliers_signed_square} are positive. Lemma~\ref{lem:extra_degree_bound} gives nested sets, hence orthogonality within each row. The direction bounds of Lemma~\ref{lem:restricted_multipliers_local_contribution} are unchanged. Thus the proof of Lemma~\ref{lem:restricted_multipliers_signed_comparison_at_prices} applies with ordinary contribution $\widetilde A$ and the new increments. The remainder retains every cross term between different rows.
\end{proof}

\begin{lemma}[Ratio endpoints]\label{lem:extra_degree_ratio_endpoints}
For $q:=11906276469942595817$ we have $q<10^{20}(\widetilde L/B'-1)<q+1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:radial_masses_budget}, $b<10^{24}B'<b+1$ for $b:=25946497296160978149240$. Since $\widetilde L-B'=1-\widetilde P$, Lemma~\ref{lem:extra_degree_deficit} gives
\[
 \frac{d_*}{10^4(b+1)}<\frac{\widetilde L}{B'}-1<\frac{d_*+60976}{10^4b}.
\]
The endpoint differences are
\[
\begin{aligned}
 10^{20}d_*-10^4q(b+1)&=80523733278680316751030000,\\
 10^4(q+1)b-10^{20}(d_*+60976)&=172724576918230038783200000.
\end{aligned}
\]
Both are positive, giving the stated interval.
\end{proof}

\subsection{Separate degree limits for the short rows}\label{subsec:short_row_limits}

\begin{definition}[Degree limits]\label{def:short_row_degree_limits}
In case $6$ use $D_{36\mathrm d}$ and $Q_{36\mathrm e}$ in the units of Definitions~\ref{def:finite_geometric_score} and~\ref{def:finite_score_selections}. In Definitions~\ref{def:finite_score_rows} and~\ref{def:finite_score_levels} take $K_0=7262$, $K_1=\cdots=K_5=7213$ and $K_6=K_7=K_8=6918$.
\end{definition}

\begin{definition}[Short and exterior sums]\label{def:short_row_and_exterior_sums}
Use the case $6$ data with $\delta=\rho=0$. Let $R_6$ be the sum of \DHLdef{def:finite_score_short_contribution}. Use Definitions~\ref{def:extra_degree_exterior_endpoints}--\ref{def:extra_degree_projection_sets} for the endpoints, charge $C_6$ and sets. Let $A_6:=m'_*+R_6-C_6$.
\end{definition}

\begin{lemma}[Degree sums]\label{lem:short_row_limits_degree_sums}
For short degrees $i,j$ we have $(i+j)h$ below $.52484$, below $.52130$ if neither group is zero, and below $.51242$ if either group is $6$ or $7$.
\end{lemma}
\begin{proof}
The respective upper bounds from \DHLdef{def:short_row_degree_limits} are
\[
 14524h=.52479296875,\qquad 14426h=.521251953125,\qquad 14180h=.51236328125.
\]
When both groups are in $\{6,7\}$ the bound is $13836h=.49993359375$.
\end{proof}

\begin{lemma}[Contribution before projection]\label{lem:short_row_limits_contribution_before_projection}
For $a_6:=990878336183319400761572$ we have $a_6-1<10^{24}A_6<a_6+4$.
\end{lemma}
\begin{proof}
Summing the second column of the $938$ rows of $Q_{36\mathrm e}$ gives $296845821354349055884$, with minimum $283$. The eight cutoffs in each row lie in $(e,K_r]$ in their respective columns. The column maxima are
\[
 (7262,7213,7213,7040,7040,7040,6918,6918).
\]
Subtracting $e$ from each and summing gives $11484$ active rows. For $d=1,2,3$ the minima of $u_ds_{Jd}-s_{J,d-1}$ are all zero for $(u_1,u_2,u_3)=(4000,2,100)$. The price ratios satisfy $\max_J\lceil q_JS_J/\min_d s_{Jd}\rceil=2298206361192$.

Sum the lengths downwards from each cutoff. Round the summands of $R_6$ down at $54$ places to obtain $\widehat R$. Recompute all four endpoints for each exterior group with $\widetilde T$. For each $J,d$ sum $c_{ijd}d'_{ij}$ rounded up at $54$ places over the nine intervals $\widetilde p_{Jjd}<i\le\widetilde p_{Jj,d-1}$. Multiply by $q_JS_J/s_{Jd}$ and round up again at $54$ places before summing to obtain $\widehat C$. This gives
\[
 \lfloor10^{24}\widehat R\rfloor=273254620856932081182080,\qquad
 \lfloor10^{24}\widehat C\rfloor=6062029063731277092124.
\]
Each exterior interval contains at most $8192-6918=1274$ degrees. Hence
\[
 0\le R_6-\widehat R+\widehat C-C_6
 \le (11484+938\cdot4(9\cdot1274\cdot10^{13}+1))10^{-54}<10^{-33}.
\]
Add the first floor to $723685744390118596671616$ from Lemma~\ref{lem:radial_masses_short_and_exterior_terms} and subtract the second to obtain $a_6$. The subtracted floor costs less than one unit on the lower side. The two positive floors and the rounding errors cost less than four on the upper side.
\end{proof}

\begin{definition}[Finite loss]\label{def:short_row_limits_finite_loss}
For case $6$ use the increments and recoveries of \DHLdef{def:five_factor_endpoint_data} with the sets of \DHLdef{def:short_row_and_exterior_sums}. Write $g_a,E_a$ for the resulting quantities. Define $P_6:=A_6+\sum_a E_a$ and $L_6:=G'-P_6$.
\end{definition}

\begin{lemma}[Projection sets and coefficients]\label{lem:short_row_limits_projection_sets_and_coefficients}
The sets increase and contain $A_a$. On each active row $0\le g_a\le\sum_n K_{an}\widetilde\Delta_{an}$.
\end{lemma}
\begin{proof}
Recompute $\widetilde f_{Jr}$ from $T_{rj0}-\widetilde p_{Jj0}$ only for $\widetilde p_{Jj0}>K_j$, using the original $T$ in the subtraction. The proof of Lemma~\ref{lem:extra_degree_bound} gives $\widetilde f_{Jr}\ge b_{Jr}-1$ at the new limits. Since $n\ge2$, nesting and containment follow. Each nonempty set has positive lower rounded mass by the minimum length in \DLT{short_row_limits_contribution_before_projection} and $F_J\ge1$.

\DHLdef{def:finite_score_levels} gives $3355$ distinct levels $z$ with $.281<z\le.4149$. At each such $z$ sum the product masses at $27$ places as in \DLT{boundary_cells_product_denominators}. Taking the maximum after multiplication by $z$ gives
\[
 \lceil10^{10}\max_z zM_{230}^{[3]}(z)\rceil=1982194655.
\]
The masses decrease weakly with the position. Thus every product denominator is positive. For the listed choices Lemmas~\ref{lem:restricted_multipliers_integer_norm_bounds} and~\ref{lem:five_factor_early_position_gains} give $10^{-9}v_n^+z\le2.142271670\cdot.4149<1$. Apply \DLT{short_group_projection_orthogonality_within_row} and the lower differences of \DLT{short_group_projection_lower_differences} with one coefficient per position.
\end{proof}

\begin{lemma}[Recovery]\label{lem:short_row_limits_recovery}
Every active row satisfies $g_a<.817U_a$.
\end{lemma}
\begin{proof}
Use the $325$ positions of \DHLdef{def:restricted_multipliers_refined_positions}. Sum $q_J$ exactly and $q_J/F_J$ rounded down at $26$ places over $b_{Jr}\ge i$ for $H_a,Y^-_a$. Sum $q_JF_J$ rounded down and up at $26$ places over $\widetilde f_{Jr}\ge i-n$ for $X^-_{an},X^+_{an}$. Starting at $w=Y^-_a/(1-z_a)^2$, add
\[
 10^{-27}\lfloor10^{27}z_a^2 K_{an}(w-U_a^2/X^-_{an})_+\rfloor
\]
to $g_a$ and replace $w$ by $U_a^2/X^+_{an}$ at each position. Use $v_n^+$ from \DLT{five_factor_slices_combined_norm} through $260$ and the product option from $230$, taking the larger coefficient in the overlap. For $c_r:=\lceil10^8\max_i g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}E_a\rfloor$, substitution in \DHLdef{def:short_group_projection_rounded_recovery} gives
\[
\begin{array}{c|r|r|r}
r&\text{rows}&c_r&s_r\\ \hline
0&1617&78944285&61238269013474077811264904\\
1&1568&78944285&1537050521359288554980531\\
2&1568&78944285&899282571575053695345087\\
3&1395&78944285&294015936208053765583430\\
4&1395&78944285&15295018946098446459762\\
5&1395&78944285&213580606668208883466\\
6&1273&81643984&188769449764058012031719\\
7&1273&81643984&18386840008467959624145
\end{array}
\]
The largest ceiling is $81643984<81700000$. Summing the last column gives $\sum_a\lfloor10^{28}E_a\rfloor=64191282931941766454173044$.
\end{proof}

\begin{lemma}[Deficit]\label{lem:short_row_limits_deficit}
For $d_6:=27025355234864225930055472$ we have $d_6<10^{28}(1-P_6)<d_6+61484$.
\end{lemma}
\begin{proof}
Write $s$ for the sum in the proof of \DLT{short_row_limits_recovery}. The $11484$ floors lose less than $11484$ units in total. By \DLT{short_row_limits_contribution_before_projection},
\[
 10^4(a_6-1)+s<10^{28}P_6<10^4(a_6+4)+s+11484.
\]
Subtracting the upper endpoint from $10^{28}$ gives $d_6$. The width is $5\cdot10^4+11484=61484$.
\end{proof}

\begin{definition}[Signed comparison]\label{def:short_row_limits_signed_comparison}
Use \DHLdef{def:five_factor_endpoint_signed_form} with the charge, sets and row quantities of Definitions~\ref{def:short_row_and_exterior_sums} and~\ref{def:short_row_limits_finite_loss}. Write $\mathcal Q_6,\mathcal R_6,Z_6$ for the form, remainder and sum of row images.
\end{definition}

\begin{lemma}[Signed inequality]\label{lem:short_row_limits_signed_inequality}
For every $W$ we have $\mathcal Q_6(W)\ge P_6+\mathcal R_6(W)+\|W-Z_6\|^2$.
\end{lemma}
\begin{proof}
\DLT{short_row_limits_projection_sets_and_coefficients} gives orthogonal increments within each row by \DLT{short_group_projection_orthogonality_within_row}. The direction estimate of Lemma~\ref{lem:restricted_multipliers_local_contribution} uses the norm bound of \DLT{five_factor_slices_combined_norm} for the listed choices and \DLT{boundary_cells_one_variable_limits} for the product choices. The denominators are positive by \DLT{short_row_limits_recovery}. Thus the row identities in Lemma~\ref{lem:restricted_multipliers_signed_square} sum to the stated inequality as in \DLT{five_factor_endpoint_signed_comparison}, with ordinary contribution $A_6$. The remainder retains all terms between distinct rows.
\end{proof}

\begin{lemma}[Ratio endpoints]\label{lem:short_row_limits_ratio_endpoints}
For $q:=10415800994788947751$ we have $q<10^{20}(L_6/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Let $b:=25946497296160978149240$. Since $L_6-B'=1-P_6$, Lemmas~\ref{lem:radial_masses_budget} and~\ref{lem:short_row_limits_deficit} give
\[
 \frac{d_6}{10^4(b+1)}<\frac{L_6}{B'}-1<\frac{d_6+61484}{10^4b}.
\]
The two differences are
\[
\begin{aligned}
 10^{20}d_6-10^4q(b+1)&=215442472096421706930090000,\\
 10^4(q+1)b-10^{20}(d_6+61484)&=37769942855240185084800000.
\end{aligned}
\]
Both are positive, giving the strict inequalities.
\end{proof}

\subsection{Exterior levels depending on the selection}\label{subsec:selection_dependent_exterior_levels}

\begin{definition}[Short levels]\label{def:selection_short_levels}
Use the data of \DHLdef{def:short_row_degree_limits}. Call groups $0$ through $5$ marked. At $t=ih$ write $\gamma_r(t):=\max(.00007,c_r-t+h)$ in a marked group. Replace its short level $z_{ir}$ by $\min(z_{ir},1.23935-3.5t)$. Keep all unmarked levels.
\end{definition}

\begin{definition}[Exterior levels]\label{def:selection_dependent_exterior_levels}
Set $\delta_J:=.01055\,{\bf1}_{b_{J0}\le7068}$, $f_J(u):=\max(-\delta_J,\min(u,\delta_J))$. The marked exterior level for $J$ is $1.2499-3.5t+f_J(1.5t-.41662)$.
\end{definition}

\begin{definition}[Pair bounds]\label{def:selection_levels_pair_bounds}
For two rows in one selection write $T:=t+y$ for the sum of their degree parameters, $V$ for the sum of their levels and $\gamma$ for the least gap $\gamma_r$ among their marked members, if any.
\end{definition}

\begin{lemma}[Level alternatives]\label{lem:selection_levels_level_alternatives}
For a pair with a marked member, either $V+3.5T+2\gamma\le2.49994$ or $\gamma=.00007$ and $V+2T\le1.66656$.
\end{lemma}
\begin{proof}
For a level $z$ at $t$ write $a:=z+3.5t$. On an unmarked row $a\le1.2499$ and $z+2t\le.66664+t/2\le.81464$. On a marked short row $a\le1.23935$ and $a+2\gamma_r(t)\le1.25004$. On a marked exterior row $a\le1.26045$ and $\gamma_r(t)=.00007$, since $t-h\ge7213h=.2606259765625$.

With a marked short and no marked exterior the first bound follows from $1.25004+1.2499=2.49994$. With both kinds of marked row use $1.23935+1.26045+.00014=2.49994$. Against an unmarked row a marked exterior with $a\le1.2499$ gives the first bound. If $a>1.2499$, then $0<f_J(1.5t-.41662)\le1.5t-.41662$, so $z+2t\le.83328$ and the second bound holds.

For two marked exteriors let $u:=1.5t-.41662$ and $v:=1.5y-.41662$. Since $f_J$ is odd, nondecreasing and $1$-Lipschitz,
\[
 f_J(u)+f_J(v)=f_J(u)-f_J(-v)\le\max(0,u+v).
\]
Thus $V+3.5T\le\max(2.4998,1.66656+1.5T)$, giving the alternatives.
\end{proof}

\begin{definition}[Exponents for a pair]\label{def:selection_levels_exponents_for_pair}
For a pair with a marked row take $.499995<u\le T$ and $\nu\ge1-V$. Let $\omega:=(u-.5)_+/2+10^{-7}$, $\Delta:=\gamma+T-u+2\cdot10^{-7}$ and $\tau:=.00002$.
\end{definition}

\begin{definition}[Completion exponents]\label{def:selection_levels_completion_exponents}
Write $E_1:=3T-1.5\nu-1+(\gamma+\tau)/2+7\cdot10^{-8}$ and $E_2:=2T-3\nu+\gamma+\tau+8\cdot10^{-8}$.
\end{definition}

\begin{lemma}[Strict margins]\label{lem:selection_levels_strict_margins}
Either $\max(E_1,E_2)<-.00011$ or $.25+7\omega+2\Delta+.000041<\nu\le.5$.
\end{lemma}
\begin{proof}
In the second alternative of \DLT{selection_levels_level_alternatives} we have $\nu\ge2T-.66656$ and $\gamma=.00007$. Thus
\[
 E_1\le1.5\cdot.66656-1+.00004507=-.00011493,\qquad
 E_2\le3\cdot.66656-4T+.00009008<-.00020992.
\]
Otherwise $V+3.5T+2\gamma\le2.49994$. If a marked short occurs, $T\le7262h+.296<.5584$. Without a marked short we have $\gamma=.00007$ and $T>.5584$ would imply $V+2T\le2.4998-1.5T<1.66656$. Hence $T\le.5584$ in either case. Since $\gamma\le\max(.00007,.260601-5645h)<.05666$, for $\nu>.5$ we get
\[
 E_1<3\cdot.5584-1.75+.02834007<-.046,\qquad
 E_2<2\cdot.5584-1.5+.05668008<-.326.
\]
For $\nu\le.5$ use $\nu\ge3.5T+2\gamma-1.49994$. Subtracting $.25+7\omega+2\Delta$ leaves at least
\[
 .0000589+1.5(T-u)-3.5(.5-u)_+>.0000589-3.5\cdot.000005=.0000414
\]
by the lower bound on $u$.
\end{proof}

\begin{definition}[Charge and short sum]\label{def:selection_levels_charge_and_short_sum}
Use \DHLdef{def:short_row_and_exterior_sums} with the new levels. Let $R_{\rm s}$ be the short sum and $C_{\rm s}$ the charge, evaluating $1/p(z)$ separately for each $J$ in the first exterior interval. Set $A_{\rm s}:=m'_*+R_{\rm s}-C_{\rm s}$.
\end{definition}

\begin{lemma}[Contribution before projection]\label{lem:selection_levels_contribution_before_projection}
For $a_{\rm s}:=990807006139489291216297$ we have $a_{\rm s}-1<10^{24}A_{\rm s}<a_{\rm s}+4$.
\end{lemma}
\begin{proof}
The number of selections with $b_{J0}\le7068$ is $678$ out of $938$ by column three of $Q_{36\mathrm e}$. For each value of $\delta_J$ and each exterior group sum $\lceil10^{54}d'_{ij}/p(z)\rceil$ from $K_j+1$ up to each endpoint. Subtract the total through $\widetilde p_{Jj0}$ from that through $8192$ for the selected value of $\delta_J$. The exterior levels lie in $[.2139,.344]$ by substitution at the endpoints, since the levels decrease with $t$ in each group. Use the other three intervals, multipliers and roundings of \DLT{short_row_limits_contribution_before_projection}. For the short rows divide $d'_{ir}H_{ir}$ by $1-z+H_{ir}$ at the new level and round down at $54$ places. The resulting sums satisfy
\[
 \lfloor10^{24}\widehat R_{\rm s}\rfloor=273135597002045652958077,\qquad
 \lfloor10^{24}\widehat C_{\rm s}\rfloor=6014335252674958413396.
\]
Each selection uses only one of the two first-interval sums. Hence the bound $10^{-33}$ for the total rounding error in \DLT{short_row_limits_contribution_before_projection} still applies. Add $723685744390118596671616$ from Lemma~\ref{lem:radial_masses_short_and_exterior_terms} to the first integer and subtract the second. The three discarded fractional parts contribute between $-1$ and $2$ in these units, giving the bounds.
\end{proof}

\begin{definition}[Recovery and loss]\label{def:selection_levels_recovery_and_loss}
Use \DHLdef{def:short_row_limits_finite_loss} at the new short levels for all row quantities and increments. Write $P_{\rm s}:=A_{\rm s}+\sum_a E_a$ and $L_{\rm s}:=G'-P_{\rm s}$.
\end{definition}

\begin{lemma}[Recovery]\label{lem:selection_levels_recovery}
On each active row $0\le g_a<.817U_a$ and $g_a\le\sum_n K_{an}\widetilde\Delta_{an}$.
\end{lemma}
\begin{proof}
The sets and their masses are unchanged by Lemma~\ref{lem:extra_degree_bound}, since neither the short cutoffs nor the exterior endpoints depend on the levels. The $3292$ distinct active levels satisfy $.281<z\le.4149$. Summing the product masses at $27$ places as in \DLT{short_row_limits_projection_sets_and_coefficients} gives
\[
 \lceil10^{10}\max_z zM_{230}^{[3]}(z)\rceil=1982194655.
\]
Thus the product denominators are positive. The listed ceilings satisfy $10^{-9}v_n^+z\le2.142271670\cdot.4149<1$ by Lemmas~\ref{lem:restricted_multipliers_integer_norm_bounds} and~\ref{lem:five_factor_early_position_gains}. \DLT{short_group_projection_lower_differences} gives the bound by the weighted increments.

Use the $325$ positions and rounded masses $Y^-_a,X_{an}^\pm$ of \DLT{short_row_limits_recovery}. Start at $w=Y^-_a/(1-z)^2$. At each position add
\[
 10^{-27}\lfloor10^{27}z^2 K_{an}(w-U_a^2/X^-_{an})_+\rfloor
\]
to $g_a$ and set $w=U_a^2/X^+_{an}$. Use only the larger coefficient where both tests apply. With $c_r^*:=\lceil10^8\max_i g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{28}E_a\rfloor$, \DHLdef{def:short_group_projection_rounded_recovery} gives
\[
\begin{array}{c|r|r|r}
r&\text{rows}&c_r^*&s_r\\ \hline
0&1617&78944285&62274114649854459248082993\\
1&1568&78944285&1538299376540314920259464\\
2&1568&78944285&900348856033592403213797\\
3&1395&78944285&294015936208053765583430\\
4&1395&78944285&15295018946098446459762\\
5&1395&78944285&213580606668208883466\\
6&1273&81643984&188769449764058012031719\\
7&1273&81643984&18386840008467959624145
\end{array}
\]
The largest ceiling is $81643984<81700000$. The last column sums to $65229443707961712964138776$.
\end{proof}

\begin{lemma}[Deficit]\label{lem:selection_levels_deficit}
For $d_{\rm s}:=26700494897145374872839740$ we have $d_{\rm s}<10^{28}(1-P_{\rm s})<d_{\rm s}+61484$.
\end{lemma}
\begin{proof}
Write $s$ for the sum of the last column in \DLT{selection_levels_recovery}. By \DLT{selection_levels_contribution_before_projection} and the $11484$ floors,
\[
 10^4(a_{\rm s}-1)+s<10^{28}P_{\rm s}<10^4(a_{\rm s}+4)+s+11484.
\]
The upper endpoint subtracted from $10^{28}$ gives $d_{\rm s}$. The width is $5\cdot10^4+11484=61484$.
\end{proof}

\begin{definition}[Signed comparison]\label{def:selection_levels_signed_comparison}
Use \DHLdef{def:short_row_limits_signed_comparison} with the charge and row quantities of Definitions~\ref{def:selection_levels_charge_and_short_sum} and~\ref{def:selection_levels_recovery_and_loss}. Denote the form, remainder and sum of row images by $\mathcal Q_{\rm s},\mathcal R_{\rm s},Z_{\rm s}$.
\end{definition}

\begin{lemma}[Signed inequality]\label{lem:selection_levels_signed_inequality}
For every $W$ we have $\mathcal Q_{\rm s}(W)\ge P_{\rm s}+\mathcal R_{\rm s}(W)+\|W-Z_{\rm s}\|^2$.
\end{lemma}
\begin{proof}
The short level is constant in $J$ for each row. Thus \DLT{short_group_projection_orthogonality_within_row} gives orthogonal increments in that row. Lemma~\ref{lem:restricted_multipliers_local_contribution} applies by Lemmas~\ref{lem:five_factor_slices_combined_norm} and~\ref{lem:boundary_cells_one_variable_limits}. \DLT{selection_levels_recovery} bounds the recovery and gives positive denominators. In the expansion of Lemma~\ref{lem:restricted_multipliers_signed_square}, the same $C_{\rm s}$ occurs on both sides and cancels. Summing the row bounds gives the inequality with all cross terms in $\mathcal R_{\rm s}$.
\end{proof}

\begin{lemma}[Ratio endpoints]\label{lem:selection_levels_ratio_endpoints}
For $q:=10290597066871125441$ we have $q<10^{20}(L_{\rm s}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Let $b:=25946497296160978149240$. By Lemmas~\ref{lem:radial_masses_budget} and~\ref{lem:selection_levels_deficit},
\[
 \frac{d_{\rm s}}{10^4(b+1)}<\frac{L_{\rm s}}{B'}-1=\frac{1-P_{\rm s}}{B'}<\frac{d_{\rm s}+61484}{10^4b}.
\]
Both comparisons follow by cross multiplication, since
\[
\begin{aligned}
 10^{20}d_{\rm s}-10^4q(b+1)&=226043155758450700597190000,\\
 10^4(q+1)b-10^{20}(d_{\rm s}+61484)&=27170511232490369640800000.
\end{aligned}
\]
\end{proof}

\subsection{The primary charge at the full cutoff}\label{subsec:full_cutoff}

\begin{definition}[Thirteen adjustments]\label{def:full_cutoff_thirteen_adjustments}
Use \DHLdef{def:terminal_payments_score_after_reflection}. For $664\le J\le676$ replace the exterior index $k$ in order by
$4,8,13,16,18,21,24,25,27,28,30,33,34$.
Keep the lengths, prices, short levels and all other indices.
\end{definition}

\begin{definition}[Saving]\label{def:full_cutoff_saving}
Write $\Delta$ for the decrease in charge. Set $g:=15371500816851390818$,
$P^{\rm adj}:=P^{\rm ref}+10^{-28}g$,  $L^{\rm adj}:=G'-P^{\rm adj}$ and
 $\mathcal Q^{\rm adj}(W):=\mathcal Q^{\rm ref}(W)+\Delta$.
\end{definition}

\begin{lemma}[Change of charge]\label{lem:full_cutoff_change_of_charge}
The pair bounds are preserved and $10^{28}\Delta\ge g$.
\end{lemma}
\begin{proof}
The cap is $.012$. Each function
 $f(u):=\operatorname{sgn}(u)\min(.012,(|u|-k/10^4)_+)$
is odd, nondecreasing and $1$-Lipschitz. Thus $f(u)+f(v)\le (u+v)_+$ and $f(u)\le u_+$. These are the same exterior pair bounds as in \DLT{common_level_admissible_pairs}, with the same short cap.

Write $h:=37/1024000$, $m_{ij}:=10^{42}d'_{ij}$ and  $p_J:=14666-b_{J0}$. The first six primary endpoints are $p_J$ in columns $0$ through $4$ and $p_J-2$ in column $5$, by the endpoint minimum. In order the $p_J$ are
\[
 7620,7619,7617,7615,7614,7612,7610,7609,7607,7606,7604,7602,7601.
\]
At $t=ih$ use $y=1.2499-3.5t+f(1.5t-.41662)$. On the indicated intervals $.2139\le y<.314$, so the full divisor price is $1/y$. For each $k$ sum
$\lceil10^{12}m_{ij}/y\rceil$ from one above each endpoint to $8192$ over these six columns. Minimizing the corresponding sum at cutoff $.2295$ over $0\le k\le274$, with ties resolved downwards, gives the old indices
\[
 0,2,9,14,15,19,21,23,25,27,29,31,32.
\]
Let $D_J$ be the old sum at $.314$ minus the new sum at $.314$. Each $D_J>11466$, an upper bound on the number of rounded terms. With $Q_J:=10^{14}q_J$ the multiplier on these thirteen lengths is $9080/10^4$. Summing gives
\[
 \sum_J Q_J(D_J-11466)=
 153657194649027211695472031625744880763208562867250575210983.
\]
The ordered prices give $F_J\ge1+1/4000+1/8000+1/800000=800301/800000$.
Only the primary intervals change. Multiply the displayed integer by $800301/(800000\cdot10^{40})$ and round down to obtain $g$.
\end{proof}

\begin{lemma}[Adjusted comparison]\label{lem:full_cutoff_adjusted_comparison}
For every $W$, $\mathcal Q^{\rm adj}(W)\ge P^{\rm adj}+\mathcal R^{\rm ref}(W)+\|W-Z^{\rm ref}\|^2$.
\end{lemma}
\begin{proof}
Add $\Delta$ to both sides of \DLT{terminal_payments_signed_bound_after_reflection} and apply Lemma~\ref{lem:full_cutoff_change_of_charge}. The projection sets and row vectors are unchanged.
\end{proof}

\subsection{Three-block tests through shift 120}\label{subsec:initial_block_tests}

\begin{definition}[Initial cuts]\label{def:initial_block_cuts}
For $2\le n\le120$ set $k:=\lceil1000t_n\rceil$, $u:=k/1000$ and $b:=1-2u$ using \DHLdef{def:all_integer_shifts}. On the ordered simplex of \DHLdef{def:factorization_weights_ordered_density} retain $\alpha_1\ge b$ and $s<u$.
\end{definition}

\begin{definition}[Partition counts]\label{def:initial_block_tests_partition_counts}
Set $v_0:=1$. For each unordered bipartition with smaller sum $x$ subtract one from $v_{\lfloor100x\rfloor}$. For each unordered partition into three blocks with two smallest sums $x\le y$ add one to $v_{\lfloor100x\rfloor,\lfloor100y\rfloor}$.
\end{definition}

\begin{definition}[Indices]\label{def:initial_block_tests_indices}
Use nonempty blocks. Start all counts other than $v_0$ at zero. Use single indices $1\le i\le50$, then pairs $1\le i\le l$ with $i+2l<100$ in lexicographic order. Ignore other indices.
\end{definition}

\begin{definition}[Cells]\label{def:initial_block_tests_cells}
For $2\le p\le7$, $1\le j<p$ and $100\mid N$ with $N\ge100$, take integers $\lfloor Nb\rfloor\le a_1\le\cdots\le a_p$ of sum $N-j$. Write $N\alpha_i=a_i+\xi_i$, $0<\xi_i<1$, $\sum_i\xi_i=j$. Let $d_a$ be the product of the factorials of the multiplicities in $a$.
\end{definition}

\begin{definition}[Cell bound]\label{def:initial_block_tests_cell_bound}
Set $E_{pj}:=\sum_{r=0}^{j-1}(-1)^r\binom pr(j-r)^{p-1}$ and
$C_a:=NE_{pj}/((p-1)!\,d_a\prod_i(a_i+{\bf1}_{i>p-j}))$.
\end{definition}

\begin{lemma}[Cell mass]\label{lem:initial_block_tests_cell_mass}
The ordered cell has mass at most $C_a$.
\end{lemma}
\begin{proof}
Before ordering tied coordinates, the volume in the first $p-1$ fractional coordinates is $E_{pj}/(p-1)!$. Indeed, subtract the translated simplexes for coordinates above one by inclusion and exclusion in the unit cube of dimension $p$, then differentiate its volume below total $j$ with respect to the total. The density contributes $N/\prod_i(a_i+\xi_i)$ after rescaling. The sum of the logarithms of the factors is concave, so its minimum on the closed slice occurs at a vertex. All but at most one coordinate there are endpoints and the total is integral. Hence exactly $j$ coordinates are one. Since $(a_i+1)/a_i$ decreases with $a_i$, the last $j$ give the smallest product. Symmetry divides the integral by $d_a$.
\end{proof}

\begin{definition}[Matrix for the coefficients]\label{def:initial_block_tests_matrix_for_coefficients}
Use $N=(1000,1000,400,300,200,200)$ in order of increasing $p$. Sum $\lfloor10^{14}C_a\rfloor vv^{\mathsf T}$ over cells with retained representative $\alpha_i=(a_i+j/p)/N$, evaluating $v$ there. Denote the sum by $M$.
\end{definition}

\begin{definition}[Integer coefficients]\label{def:initial_block_tests_integer_coefficients}
Start at $c=10^5e_0$. Make $200$ passes in the order of \DHLdef{def:initial_block_tests_indices}, keeping $c_0$ fixed. Replace each $c_i$ immediately by the nearest integer to $-\sum_{l\ne i}M_{il}c_l/(M_{ii}+10^7)$. Break ties away from zero.
\end{definition}

\begin{definition}[Test]\label{def:initial_block_tests_test}
Let $\chi_k$ equal one at the prime atom, $10^{-5}c^{\mathsf T}v$ on retained lists and zero elsewhere. On squarefree $m>1$ use the list $(\log_m q)_{q\mid m}$ over primes $q$, and on other integers use zero.
\end{definition}

\begin{lemma}[Local products]\label{lem:initial_block_tests_local_products}
The integer tests of \DHLdef{def:initial_block_tests_test} may be adjoined simultaneously to the one-variable products of \DLT{additive_weight_signed_square}.
\end{lemma}
\begin{proof}
By \DHLdef{def:all_integer_shifts}, $420\le k\le438$, so $b\ge.124$ and $4b>u$. Eight or more parts give a bipartition with at least four on each side, contrary to $s<u$. Likewise omit $p\ge6$ when $3b\ge u$ and omit orders $pb\ge1$ up to null sets. The latter equality cannot occur for $2\le p\le7$ at these cuts.

In every product containing a new test all prime sizes are at least $.124$. The other profiles on this compact set have the approximations used in Lemmas~\ref{lem:ordered_slices_local_mixed_averages}, \ref{lem:parity_tests_two_levels_below_one_half} and~\ref{lem:additive_test_one_variable_products}. The new factor is bounded and constant on the pieces cut out by finitely many linear inequalities in the normalized sizes. Thus the partial summations in Lemma~\ref{lem:ordered_slices_local_mixed_averages} apply on each piece, with the same prime atom and null boundaries on the composite simplexes. The same argument covers products of two new factors.

On squarefree integers the weighted sum before imposing $s<u$ is a sum of ordered factorizations as in \DLT{block_factorization_labelled_factors}, using roughness at $\ge b$ and coefficients $1,-10^{-5}c_i,10^{-5}c_{i,l}$ for one, two and three blocks, respectively. Each unordered partition into $r$ blocks occurs $r!$ times so we divide the ordered sum by $r!$. The removed term has $s\ge u\ge t_n$ as required for the cut in \DLT{integer_shifts_support}.
\end{proof}

\begin{definition}[Norm bounds]\label{def:initial_block_tests_norm_bounds}
For $420\le k\le438$ take $10^6\rho_k$ in order from the list
\[
\begin{array}{rrrrrrr}
1045884&1051567&1056838&1060779&1066701&1071429&1078108\\
1084031&1088800&1095916&1101450&1111044&1120728&1128303\\
1141540&1151086&1166935&1183523&1194622.
\end{array}
\]
\end{definition}

\begin{lemma}[Subdivision at order four]\label{lem:initial_block_tests_subdivision_at_order_four}
For $p=4$, $j=2$ the three signs of $\xi_1+\xi_i-1$, $2\le i\le4$, divide the labelled slice into eight regions of equal volume.
\end{lemma}
\begin{proof}
Write $y_i:=\xi_1+\xi_i-1$ and $S:=y_2+y_3+y_4$. The inverse map is $\xi_1=(1+S)/2$ and $\xi_i=(1+2y_i-S)/2$ for $i>1$. The eight inequalities on the $\xi_i$ become $\sum_i|y_i|<1$. Reflection in each coordinate preserves volume and the Jacobian is constant.
\end{proof}

\begin{lemma}[Three-block bounds]\label{lem:initial_three_block_bounds}
For $420\le k\le438$ we have $1\le\|\chi_k\|_{[1]}^2\le\rho_k$.
\end{lemma}
\begin{proof}
The prime atom gives one. For the composite part use the orders in Lemma~\ref{lem:initial_block_tests_local_products}. The following finite sums bound the entire cells independently of the representatives used to select $c$. For example the sums of $c_i$ over all single and pair indices at $k=420,430,438$ are $18831319$, $22914708$ and $24857822$, respectively.

Take $N=(10000,2000,1000,600,300,200)$ in order. For each $j$ and each $a$ of \DHLdef{def:initial_block_tests_cells}, let $a_A:=\sum_{i\in A}a_i$ for a nonempty proper subset $A$. The bounds on $\lfloor N\alpha_A\rfloor$ off null boundaries are
\[
 L_A=a_A+\max(0,j-p+|A|),\qquad U_A=a_A+\min(j,|A|)-1,
\]
by using $0<\xi_i<1$ on $A$ and its complement. In Lemma~\ref{lem:initial_block_tests_subdivision_at_order_four} take $R=8$ and in each region set $L_A=U_A=a_A+{\bf1}_{\xi_1+\xi_i>1}$ for $A=\{1,i\}$, with complementary floor $N-1-L_A$. Otherwise take $R=1$. Discard a region if $\min(L_A,L_{A^c})\ge Nu$ for some $A$.

For each partition sort the lower bounds of its blocks and separately their upper bounds. Apply $h\mapsto\lfloor100h/N\rfloor$ to both lists. Since $100\mid N$, monotonicity of each order statistic gives intervals for the required indices. For two blocks take the minimum and maximum of $-c_i$ on the first interval. For three take those of $c_{i,l}$ on the first two intervals with $i\le l$, using zero for absent coefficients. Add the lower endpoints to $10^5$ and likewise the upper endpoints. Let $V$ be the larger absolute value of the two sums. The retained square is at most $10^{-10}V^2$, also a bound on discarded points.

Sum $\lceil10^8 C_a V^2/R\rceil$ over the regions kept. Indeed, Lemma~\ref{lem:initial_block_tests_cell_mass} bounds the density uniformly. First sum over the labelled regions, then divide by $d_a$ using invariance of the actual integrand under permutations of tied coordinates. This allows the factor $1/d_a$ inside each ceiling even when a single region is asymmetric. At $k=438$ the six sums in order are
\[
\begin{array}{rrr}
90981505066731864&67760461406361157&16583715070150290\\
17969838067994099&1186928170060414&139510837909430.
\end{array}
\]
For each $k$ add the order sums, divide by $10^{12}$, round up to an integer and add $10^6$. This gives the entries of \DHLdef{def:initial_block_tests_norm_bounds}, since the sums bound $10^{18}$ times the composite mass.
\end{proof}

\subsection{A lower bound for the finite score}\label{subsec:finite_score_bound}

\begin{definition}[Tests and ceilings]\label{def:finite_score_bound_tests_and_ceilings}
Use $(T_n^\triangle,\nu_n^\triangle):=(\chi_k,\rho_k)$ through shift $120$ with $k$ from \DHLdef{def:initial_block_cuts}. At $121\le n\le552$ use $(T_n^*,\nu_n^*)$ from \DHLdef{def:additive_test_joined_list}.
\end{definition}

\begin{definition}[Band averages]\label{def:finite_score_bound_band_averages}
Let $r_n=\nu_n^\triangle$ through $120$. On the successive integer intervals $[121,200]$, $[201,260]$, $[261,414]$, $[415,552]$ let $r_n$ be $1.345,1.401,1.562,1.896$, respectively. Write $r_J$ for the common value on a band $J$.
\end{definition}

\begin{lemma}[Mean bounds]\label{lem:finite_score_bound_mean_bounds}
We have $1\le\|T_n^\triangle\|_{[1]}^2\le\nu_n^\triangle<1/.4149$ and $\sum_{n\in J}\nu_n^\triangle\le |J|r_J$ on each band.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:initial_three_block_bounds} through $120$ and Lemmas~\ref{lem:additive_test_all_positions}, \ref{lem:parity_test_shift_improvements} and~\ref{lem:common_level_ceilings} thereafter. The sums in Lemmas~\ref{lem:additive_test_improved_norm_bounds} and~\ref{lem:additive_test_all_positions}, divided by $10^{27}$, are respectively below $107.6,84.06,240.548,261.648$, the four products $|J|r_J$.
\end{proof}

\begin{definition}[Prices for the three-block comparison]\label{def:finite_score_bound_prices_for_three_block_comparison}
Use the cutoffs and all four original price columns $s_{Jd}$ of $Q_{36\mathrm e}$ in \DHLdef{def:short_row_degree_limits}. Take the lengths of \DHLdef{def:lengths_for_parity_tests} and the short levels of \DHLdef{def:fixed_tests_two_assignments_of_levels} at $l=1$. Write $F_J:=\sum_{d=0}^3s_{Jd}/s_{J0}$.
\end{definition}

\begin{definition}[Exterior indices]\label{def:finite_score_bound_exterior_indices}
Use the endpoints of \DHLdef{def:extra_degree_exterior_endpoints} and the levels of \DHLdef{def:common_level_exterior_adjustment} at $l=1$. Use the thirteen indices of \DHLdef{def:full_cutoff_thirteen_adjustments} for $664\le J\le676$ and $k=0$ elsewhere.
\end{definition}

\begin{definition}[Base]\label{def:finite_score_bound_base}
Write $A^\triangle:=m'_*+R^\triangle-C^\triangle$, where $R^\triangle$ is the short sum of \DHLdef{def:finite_score_short_contribution} with masses $d'_a$. Use the charge of \DHLdef{def:extra_degree_charge} with $p_{c_3}$ of \DHLdef{def:primary_divisor_mass} on primary intervals and the data of Definitions~\ref{def:finite_score_bound_prices_for_three_block_comparison} and~\ref{def:finite_score_bound_exterior_indices} throughout.
\end{definition}

\begin{lemma}[Price calculation]\label{lem:finite_score_bound_price_calculation}
We have $10^{24}A^\triangle>990718954127918073519590$.
\end{lemma}
\begin{proof}
The price constraints hold by \DLT{short_row_limits_contribution_before_projection}. The short sum is independent of the price columns. Its lengths, masses, cutoffs and levels are those of \DLT{parity_tests_recomputed_charges} at $l=1$. Thus $10^{24}R^\triangle\ge273202082959874976678263$. The cap and the odd nondecreasing $1$-Lipschitz correction give the pair inequalities on the ranges of \DLT{common_level_admissible_pairs}.

For each $J,j$ start at $8192$ and take the four lower endpoints in order by clipping $\min_r(\widetilde T_{rjd}-b_{Jr})$ to $[K_j,8192]$. On the initial interval the levels $y$ lie in $[.2139,.314)$ by substitution in \DHLdef{def:common_level_exterior_adjustment} for the marked columns and \DHLdef{def:finite_score_levels} otherwise. Thus $p_{c_3}(y)=y$. Use $c_{ij0}=1/y$. For the other three intervals use \DHLdef{def:finite_score_exterior_charge} with $.419735$ and $.000236$ as in \DHLdef{def:extra_degree_charge}. With $Q_J:=10^{14}q_J$ compute
\[
 H_d=\sum_J\lceil\frac{Q_J S_J}{10^{14}s_{Jd}}\sum_{j=0}^8
 \sum_{\widetilde p_{Jjd}<i\le\widetilde p_{Jj,d-1}}
 \lceil10^{54}c_{ijd}d'_{ij}\rceil\rceil .
\]
The four floors $\lfloor H_d/10^{30}\rfloor$ in order are
\[
\begin{array}{rr}
6069126024739101783486&41002246202757932623\\
54581204688608567392&4163746445031546786 .
\end{array}
\]
The four remainders modulo $10^{30}$ sum to $1965385463219599806274905570504$. Hence $10^{24}C^\triangle\le10^{-30}\sum_d H_d<6168873222075499830289$. Add the short floor to $723685744390118596671616$ from Lemma~\ref{lem:radial_masses_short_and_exterior_terms} and subtract this last upper endpoint.
\end{proof}

\begin{definition}[Row differences]\label{def:finite_score_bound_row_differences}
Use the active rows of \DHLdef{def:parity_tests_base_and_increments} at $l=1$ with \DHLdef{def:finite_score_bound_prices_for_three_block_comparison}. Within row $a$ write $z:=z'_a$, $H:=H_a$, $U:=H/(1-z)$, $I_1:=Y_a/H^2$, $I_n:=1/X_{an}$ and $\delta_n:=I_{n-1}-I_n$ for $2\le n\le552$.
\end{definition}

\begin{definition}[Recovery]\label{def:finite_score_bound_recovery}
Set $g_a^\triangle:=U^2\sum_{n=2}^{552}(1/\nu_n^\triangle-z)\delta_n$ and
$D_a:=1+1/U-g_a^\triangle/U^2$. Let $E_a^\triangle:=d'_a(1/D_a-U/(1+U))$.
\end{definition}

\begin{lemma}[Payment]\label{lem:finite_score_bound_payment}
We have $0\le g_a^\triangle<U$, $D_a>1$ and $E_a^\triangle$ is the payment of \DHLdef{def:short_group_projection_rounded_recovery} at $g_a^\triangle$ with mass $d'_a$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:integer_shifts_support} and~\ref{lem:short_group_projection_orthogonality_within_row} the sets are nested, contain the short set and give increments $z^2 U^2\delta_n\ge0$. \DLT{finite_score_bound_mean_bounds} and $0<z\le.4149$ give
\[
 0\le g_a^\triangle/U^2\le(1-z)(I_1-I_{552})<(1-z)/H=1/U,
\]
since $Y_a=\sum_{J\in A_a}q_J/F_J\le H$ and $I_{552}>0$. Thus $D_a>1$. Subtracting the two fractions gives $E_a^\triangle=d'_a U g_a^\triangle/((1+U)(U(1+U)-g_a^\triangle))$.
\end{proof}

\begin{definition}[Score and loss]\label{def:finite_score_and_loss}
With the base of \DHLdef{def:finite_score_bound_base} set $P^\triangle:=A^\triangle+\sum_a E_a^\triangle$ and $L^\triangle:=G'-P^\triangle$.
\end{definition}

\begin{definition}[Directed rounding]\label{def:finite_score_bound_directed_rounding}
Write $[\,\cdot\,]^\pm$ for rounding up and down, respectively, at $24$ decimal places. Form $Y^\pm$ and $X_n^\pm$ by rounding each $q_J/F_J$ and $q_JF_J$ respectively before summing on $A_a$ and $\widetilde S_{an}$. Set $I_1^\pm:=[Y^\pm/H^2]^\pm$ and $I_n^\pm:=[1/X_n^\mp]^\pm$.
\end{definition}

\begin{definition}[Tangent points]\label{def:finite_score_bound_tangent_points}
Set $d_{an}:=(I_{n-1}^--I_n^+)_+$ and $B_a:=[1+1/U+z(I_1^+-I_{552}^-)]^+$. Let $w_a$ be $1/(B_a-\sum_n[d_{an}/r_n]^-)$ rounded down at ten places.
\end{definition}

\begin{definition}[Tangent sums]\label{def:finite_score_bound_tangent_sums}
Write $C:=\sum_a[d'_a(2w_a-w_a^2B_a-U/(1+U))]^-$, $W_n:=\sum_a[d'_a w_a^2d_{an}]^-$ and $S_J:=\sum_{n\in J}[\sqrt{W_n}]^-$.
\end{definition}

\begin{lemma}[Tangent bound]\label{lem:finite_score_tangent_bound}
We have $P^\triangle\ge A^\triangle+C+\sum_{n=2}^{120}[W_n/r_n]^-+\sum_J[S_J^2/(|J|r_J)]^-$.
\end{lemma}
\begin{proof}
The positive lower sums $X_n^-$ follow from containment of the short set and the positive lengths in units of $10^{-14}$. Hence $0\le d_{an}\le\delta_n$. Telescoping yields
\[
 D_a=1+1/U+z(I_1-I_{552})-\sum_n\delta_n/\nu_n^\triangle
 \le B_a-\sum_n d_{an}/\nu_n^\triangle .
\]
The denominator defining $w_a$ exceeds one by the proof of \DLT{finite_score_bound_payment} with $r_n\ge1$ in the upper bound on the recovery. Since $(1-w_aD_a)^2\ge0$, we have $1/D_a\ge2w_a-w_a^2D_a$. Substitution and summation give $P^\triangle\ge A^\triangle+C+\sum_n W_n/\nu_n^\triangle$. On each band, Cauchy--Schwarz and \DLT{finite_score_bound_mean_bounds} give
\[
 S_J^2\le(\sum_{n\in J}W_n/\nu_n^\triangle)(\sum_{n\in J}\nu_n^\triangle)
 \le |J|r_J\sum_{n\in J}W_n/\nu_n^\triangle.
\]
This gives the claim after rounding down.
\end{proof}

\begin{definition}[Initial sums in a band]\label{def:finite_score_bound_initial_sums_in_band}
For a band $J=[l,t]$ let $V_J:=\sum_{n\in J}W_n$ and $D_{Jm}:=|J|\sum_{n=l}^m W_n-(m-l+1)V_J$ for $l\le m<t$.
\end{definition}

\begin{lemma}[Increasing norm bounds]\label{lem:finite_score_bound_increasing_norm_bounds}
On each of the first three bands with all $D_{Jm}\ge0$, we have $\sum_{n\in J} W_n/\nu_n^\triangle\ge V_J/r_J$.
\end{lemma}
\begin{proof}
By \DLT{additive_test_improved_norm_bounds} the minimum successive difference of $10^{27}\nu_n^{\rm a}$ is $205051256699333346000000$. On these bands $v_n:=1/\nu_n^\triangle$ therefore decreases. Subtract the mean of the weights and sum by parts to obtain
\[
 \sum_{n\in J} W_nv_n-\frac{V_J}{|J|}\sum_{n\in J}v_n
 =\frac1{|J|}\sum_{m=l}^{t-1}D_{Jm}(v_m-v_{m+1})\ge0.
\]
Cauchy--Schwarz and \DLT{finite_score_bound_mean_bounds} give $\sum_{n\in J}v_n\ge |J|^2/\sum_{n\in J}\nu_n^\triangle\ge|J|/r_J$.
\end{proof}

\begin{lemma}[Evaluation]\label{lem:finite_score_bound_evaluation}
We have $P^\triangle>1.000632032580657523526456$.
\end{lemma}
\begin{proof}
For each of the eight groups take $i$ from $5646$ to the last nonempty short set. Accumulate the rounded terms of \DHLdef{def:finite_score_bound_directed_rounding} by decreasing endpoint. For the short sums include endpoints at least $i$, and for $X_n^\pm$ include endpoints $\widetilde f_{Jr}\ge i-n$ by \DLT{integer_shifts_support}. Use $H$ without rounding. In the $11484$ active rows the sum of $10^{10}w_a$ is $104550608529136$. Summing the floors of \DHLdef{def:finite_score_bound_tangent_sums} gives
\[
\begin{aligned}
 10^{24}C&=-20056514713073644010174,\\
 10^{24}\sum_{n=2}^{120}W_n&=24108637858115511489795,\\
 10^{24}\sum_{n=2}^{120}[W_n/r_n]^-&=22120404915164160779809.
\end{aligned}
\]
Accumulate $W_n$ from the left in each of the first three bands and subtract the linear term of \DHLdef{def:finite_score_bound_initial_sums_in_band} at each proper endpoint. In units of $10^{-24}$ this gives
\[
\begin{array}{r|r|r}
 V_J&\min_m D_{Jm}&[V_J/r_J]^-\\ \hline
6198488288876326832627&1970219305596386031747&4608541478718458611618\\
2400399904092737836446&630601744124634698286&1713347540394530932509\\
2174414879772231288925&1436838624511208280633&1392070985769674320694
\end{array}
\]
Thus \DLT{finite_score_bound_increasing_norm_bounds} gives the last column as lower bounds for the corresponding sums in the proof of \DLT{finite_score_tangent_bound}. For $J=[415,552]$ take for each $n$ the greatest integer $m$ with $m^2\le10^{24}(10^{24}W_n)$. Their sum is $10^{24}S_J=188101568436450972492637$. Squaring and dividing by $10^{24}\cdot138\cdot1.896$ gives $135228245766269372410$ after rounding down. Add this integer, the last column, the initial contribution, the signed constant and the lower endpoint of \DLT{finite_score_bound_price_calculation}. The sum is $1000632032580657523526456$.
\end{proof}

\begin{definition}[Signed comparison]\label{def:finite_score_bound_signed_comparison}
In \DHLdef{def:additive_weight_signed_form} use $A^\triangle$, the rows and prices of Definitions~\ref{def:finite_score_bound_row_differences} and~\ref{def:finite_score_bound_prices_for_three_block_comparison}, $g_a^\triangle$ and the tests and ceilings of \DHLdef{def:finite_score_bound_tests_and_ceilings}. Denote the form, remainder and sum of images by $\mathcal Q^\triangle,\mathcal R^\triangle,Z^\triangle$.
\end{definition}

\begin{lemma}[Signed square]\label{lem:finite_score_bound_signed_square}
For every $W$ we have $\mathcal Q^\triangle(W)\ge P^\triangle+\mathcal R^\triangle(W)+\|W-Z^\triangle\|^2$.
\end{lemma}
\begin{proof}
Use the images of Lemmas~\ref{lem:initial_block_tests_local_products} and~\ref{lem:additive_weight_signed_square}. For the image $\tau$ at ceiling $\nu:=\nu_n^\triangle$, \DHLdef{def:restricted_multipliers_local_directions} and \DLT{finite_score_bound_mean_bounds} give
\[
 2h_{an}-\|w_{an}\|^2=2/(\nu z^2)-\|\tau\|^2/(\nu^2z^2)-1/z
 \ge(1/\nu-z)/z^2.
\]
Multiplication by $z^2 U^2\delta_n$ and summation give the recovery of \DHLdef{def:finite_score_bound_recovery} as a lower bound. By \DLT{finite_score_bound_payment} we may take $\xi_a=U\sqrt{d'_a}/(U(1+U)-g_a^\triangle)$. Orthogonality within each row from \DLT{short_group_projection_orthogonality_within_row} and the expansion of Lemma~\ref{lem:restricted_multipliers_signed_square} give the stated bound. All terms between different rows remain in the remainder.
\end{proof}

\begin{definition}[Refinement of the new support]\label{def:finite_score_bound_refinement_of_support}
For $N$ in \DHLdef{def:paired_test_levels} take $n=N$ in \DHLdef{def:initial_block_cuts}. In \DHLdef{def:block_factorization_mixed_refinements} replace the support condition by $c_{\lfloor100s\rfloor,\lfloor100t\rfloor}\ne0$ from \DHLdef{def:initial_block_tests_integer_coefficients}. Keep $a,\lambda,I$ of \DHLdef{def:three_block_tests_support_parameters}.
\end{definition}

\begin{lemma}[A refinement outside the old ranges]\label{lem:finite_score_bound_refinement_outside_old_ranges}
At each of the five levels there is a refinement with no split, no part at least $I$ and a unique large triple of remainder $.129>c-\lambda$.
\end{lemma}
\begin{proof}
Split the three blocks without marks as
\[
 .332=.2902+.0418,\qquad .333=.2903+.0427,\qquad .335=.2905+.0445.
\]
The three block sums form a retained list. Substituting $N=19,36,54,64,75$ in \DHLdef{def:initial_block_cuts} gives $k=423,425,428,429,431$. The passes of \DHLdef{def:initial_block_tests_integer_coefficients} give $c_{33,33}$ equal to $196760$, $195335$, $192861$, $191851$ and $190597$, respectively. In the roughness expansion of \DLT{block_factorization_mixed_products} the smaller part of each block can have the size of an excluded prime since $.0445<b$. The six parts describe a refinement before cancellation.

Substitution in Definitions~\ref{def:three_block_tests_support_parameters} and~\ref{def:three_block_tests_five_ceilings} gives $.42<a<.433$, $.134<\lambda<.16$, $I\ge.36$ and
\[
 c-\lambda=.1248201875,\ .12273425,\ .121937375,\ .120415,\ .119979453125
\]
in order. The three large parts are in separate blocks. A subset with at most one large part has sum at most $.2905+.129=.4195<a$. Any other subset has sum at least $.5805>1-a$. Thus the only large triple has the indicated remainder.
\end{proof}

\begin{lemma}[Fourth moment exponent]\label{lem:finite_score_bound_fourth_moment_exponent}
Extend Definitions~\ref{def:block_factorization_exponent_ranges}--\ref{def:block_factorization_largest_exponent} to $w=.129$ and arbitrary $y$. For $q\ge.529906$ we have $B_0>.00032$.
\end{lemma}
\begin{proof}
Take $z'=0$ and $r=2w-k'-l'$ in the maximum. Since $k'+l'=1-3y-w$, the resulting term is
\[
 q-\tfrac12-\tfrac y4+\frac{2w+r}{12}
 =q+\frac{5w-7}{12}\ge\frac{3872}{12000000}>.00032 .
\]
At the first target of \DHLdef{def:block_factorization_divisor_targets} even the lower endpoint of the $q$ interval exceeds $.529906$. Consequently enlarging the remainder range alone cannot extend the negative exponent in \DLT{block_factorization_exponent_margins} to the refinement of \DLT{finite_score_bound_refinement_outside_old_ranges}.
\end{proof}

\subsection{The harmonic measure for the prime count}

\begin{definition}[Scale]\label{def:harmonic_measure_scale}
Fix distinct integer shifts $h_1,\ldots,h_{36}$ forming an admissible tuple. Let $s:=37/125$, $N:=8192$, $h:=s/N$, $R:=x^s$ and $W_0:=\prod_{p\le\log\log\log x}p$ over primes. Set $b:=\varphi(W_0)\log R/W_0$.
\end{definition}

\begin{definition}[Harmonic measure]\label{def:harmonic_measure}
Use the measure $\nu_x$ giving mass $1/(b\varphi(r))$ to each squarefree $r$ coprime to $W_0$. Set $t:=\log_R r$ and $u:=\log_R P^+(r)$, where $P^+(r)$ is the largest prime factor and $P^+(1):=1$.
\end{definition}

\begin{definition}[Limiting measure]\label{def:limiting_harmonic_measure}
Let $D(v)=1$ on $[0,1]$, with $D$ continuous and $vD'(v)=-D(v-1)$ for $v>1$. Let $\nu$ have marginal $\mathrm dt$ and conditional distribution $\Pr(u\le a\mid t)=D(t/a)$ for $a>0$.
\end{definition}

\begin{lemma}[Harmonic limit]\label{lem:harmonic_measure_limit}
On bounded $t$-intervals, $\nu_x$ converges weakly to $\nu$ in the variables $(t,u)$.
\end{lemma}
\begin{proof}
For $y\ge1$ the sum of $1/r$ over $r\le y$ coprime to $W_0$ is
$\varphi(W_0)\log y/W_0+O(\tau(W_0)(1+\log W_0))$ by inclusion and exclusion. To replace $1/r$ by $\mu^2(r)/\varphi(r)$ on these integers, convolve with the multiplicative function with local values $1/(p(p-1))$ and $-1/(p(p-1))$ at $p,p^2$, zero at higher powers, for $p\nmid W_0$. These are the nonconstant coefficients of $(1+X/(p-1))(1-X/p)$. Its absolute mass off $1$ tends to zero since $\sum_{p\nmid W_0}1/(p(p-1))=o(1)$. Applying the harmonic sum formula to each term gives
$\nu_x(t\le v)=v+o(1)$ uniformly for bounded $v\ge0$, since $\tau(W_0)(1+\log W_0)=o(b)$.

For fixed $a>0$ use inclusion and exclusion on the prime factors exceeding $R^a$. In the range $t\le v$ at most $\lfloor v/a\rfloor$ factors occur. Dropping coprimality of the remaining integer to the marked primes and allowing repetitions among marked primes costs $o(1)$, since a repeated prime contributes a sum bounded by a constant times $\sum_{p>R^a}(p-1)^{-2}$. The other marked sums are bounded by Mertens' theorem. That theorem gives limiting measure $\mathrm dz/z$ for $z=\log_R p$ with weight $1/(p-1)$ on $[a,v]$. Thus the limiting mass of $t\le v,\ u\le a$ is
\[
 \sum_{j\ge0}\frac{(-1)^j}{j!}
 \int_{z_1,\dots,z_j>a}(v-\sum z_i)_+\prod_i\frac{\mathrm dz_i}{z_i}.
\]
Differentiate in $v$ and rescale by $a$. The result at $y=v/a$ is the alternating sum of the integrals $F_j(y)$ of $\prod\mathrm dz_i/z_i$ over $z_i>1$, $\sum z_i\le y$, with coefficients $1/j!$ in absolute value and $F_0=1$. For $j\ge1$, multiplying the boundary integral for $F'_j(y)$ by $y=\sum z_i$ cancels each denominator in turn and gives $yF'_j(y)=jF_{j-1}(y-1)$ for $y>1$. Hence the alternating sum is $D(y)$. This proves convergence on the rectangles and gives the asserted conditional distribution. In particular $0\le D\le1$.
\end{proof}

\begin{lemma}[Products of coordinates]\label{lem:harmonic_measure_products_of_coordinates}
In fixed dimension on bounded totals, the product mass of tuples with a shared prime is $o(1)$.
\end{lemma}
\begin{proof}
Multiples of $p\nmid W_0$ have mass $O(1/(p-1))$ by removing $p$ and using Lemma~\ref{lem:harmonic_measure_limit}. Sum the product bound over primes and pairs of coordinates.
\end{proof}

\subsection{Divisor sums on an admissible tuple}
\begin{definition}[Roots]\label{def:admissible_tuple_roots}
For any set of shifts, use roots $\mathbf r$ with one integer per shift, whose product is squarefree and coprime to $W_0$. Let $\langle f,g\rangle_x:=\int fg\,\mathrm d\nu_x^{\otimes m}$ restricted to these roots, where $m$ is the number of shifts.
\end{definition}

\begin{definition}[Divisor sum]\label{def:admissible_tuple_divisor_sum}
For $m$ shifts indexed by $J$ and a bounded array $f$ supported on $\prod r_j\le x^a$, set
$\mathcal A_J(f;n):=b^{-m}\sum_{\mathbf r} f(\mathbf r)\prod_{j\in J}\{\varphi(r_j)^{-1}\prod_{p\mid r_j}(1-p\mathbf 1_{p\mid n+h_j})\}$.
\end{definition}

\begin{definition}[Averages]\label{def:admissible_tuple_averages}
Choose a residue class modulo $W_0$ avoiding the roots of all $n+h_j$, possible by admissibility. Let $\mathcal E$ be $W_0/x$ times the sum over $x\le n<2x$ in that class. Denote $\mathbf 1_{\mathbb P}(n+h_i)$ by $\pi_i$.
\end{definition}

\begin{lemma}[Ordinary pairing]\label{lem:admissible_tuple_ordinary_pairing}
For uniformly bounded arrays with support exponents $a,a'$ and $a+a'<1$,
$b^m\mathcal E(\mathcal A_J(f)\mathcal A_J(g))=\langle f,g\rangle_x+o(1)$.
\end{lemma}
\begin{proof}
Expand each root product as a sum over $d_j\mid r_j$ with factors $\mu(d_j)d_j\mathbf 1_{d_j\mid n+h_j}$. The coefficient at a given divisor tuple is $O(\prod_j d_j/\varphi(d_j))$ by removing the $d_j$ and applying Lemma~\ref{lem:harmonic_measure_limit}. The sum of absolute coefficients is at most $x^{a+o(1)}$ since an integer $d$ supports at most $\tau(d)^m$ such tuples and $d/\varphi(d)\le\tau(d)$. The Chinese remainder theorem therefore permits replacing progression counts by their densities, with normalized error at most $x^{a+a'-1+o(1)}$.

For every prime outside $W_0$ the shifts are distinct modulo $p$ once $x$ is large. In the local average the factor $1-p\mathbf 1_{p\mid n+h_j}$ has mean zero, second moment $p-1$, and product mean $-1$ for distinct shifts. Matching assignments at every prime give the diagonal $\langle f,g\rangle_x$. A prime occurring only once gives zero. At a mismatched prime the absolute local weight is $O_m((p-1)^{-2})$ including both denominators. After removing any nonempty set of mismatches, the absolute diagonal sum is $O_m(b^m)$ by Lemma~\ref{lem:harmonic_measure_limit}. The sum over mismatch sets contributes a relative factor $O_m(\prod_{p\nmid W_0}(1+C_m/(p-1)^2)-1)=o(1)$.
\end{proof}

\subsection{The full weight and an upper bound for arbitrary pairings}
\begin{definition}[Outer profile]\label{def:full_weight_outer_profile}
Take a bounded real profile $U$ on $36$ coordinates $(t,u)$ with discontinuities on a null set, supported on $\sum t_j\le1$. Let $I:=\int U^2\,\mathrm d\nu^{36}>0$. Use $A:=\mathcal A_{\{1,\ldots,36\}}(U)$ and $D_x:=\mathcal E(A^2)$.
\end{definition}

\begin{definition}[Marginals]\label{def:full_weight_marginals}
For $J_i:=\{1,\ldots,36\}\setminus\{i\}$ define $V_i$ by integrating $U$ in coordinate $i$ against $\nu$. Use $\nu_x$ instead for $V_{i,x}$ and require that the added root be coprime to the retained roots.
\end{definition}

\begin{definition}[Degree and mass]\label{def:full_weight_degree_and_mass}
On retained coordinates the degree is $\lceil N\sum_{j\in J_i}t_j\rceil$. Use $V_{i,l}$ and $V_{i,l,x}$ for the restrictions to degree $l$. Set $d_l:=(s/I)\sum_i\int V_{i,l}^2\,\mathrm d\nu^{35}$, $0\le l\le N$.
\end{definition}

\begin{definition}[Prime score and loss]\label{def:full_weight_prime_score_and_loss}
Let $P$ be as in \DHLdef{def:prime_score_criterion} with weight $A^2$ in the chosen class and zero elsewhere. Set $G:=\sum_l d_l$, $L:=G-P$ and $B:=G-1$ for this profile.
\end{definition}

\begin{lemma}[Restriction to a prime]\label{lem:full_weight_restriction_to_prime}
We have $b^{36}D_x\to I$. On $\pi_i=1$ for large $x$, $A=\sum_l\mathcal A_{J_i}(V_{i,l,x})$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:admissible_tuple_ordinary_pairing}, \ref{lem:harmonic_measure_limit} and~\ref{lem:harmonic_measure_products_of_coordinates}, using $2s<1$. Every factor $1-p\mathbf 1_{p\mid n+h_i}$ in the detected coordinate equals one on $\pi_i=1$ since $r_i\le R<n+h_i$. Sum out that root. The arrays $V_{i,l,x}$ are uniformly bounded by Lemma~\ref{lem:harmonic_measure_limit}. Their squared harmonic norms converge to $\int V_{i,l}^2\,\mathrm d\nu^{35}$ by introducing two independent erased roots and applying Lemmas~\ref{lem:harmonic_measure_limit} and~\ref{lem:harmonic_measure_products_of_coordinates}. The boundaries of the retained degrees have measure zero.
\end{proof}

\begin{definition}[Prime matrix]\label{def:full_weight_prime_matrix}
Let $H_x$ be the positive semidefinite matrix with quadratic form
$H_x[c]:=D_x^{-1}\sum_i\mathcal E(\pi_i(\sum_l c_l\mathcal A_{J_i}(V_{i,l,x}))^2)$.
Set $z_l:=1/2-lh$ and $T:=13837$.
\end{definition}

\begin{lemma}[An ordinary majorant]\label{lem:full_weight_ordinary_majorant}
For each fixed real vector $c$, $\limsup H_x[c]\le\sum_{l=0}^N c_l^2d_l/z_l$.
\end{lemma}
\begin{proof}
Choose $0<\epsilon<.204$ and set $a_l:=z_l-\epsilon$. For a fixed $i$, multiply summand $l$ inside the square by
\[
 S_l(n):=\frac{1}{Z_l}\sum_{r\le x^{a_l},\,(r,W_0)=1}
 \frac{\mu^2(r)}{\varphi(r)}\prod_{p\mid r}(1-p\mathbf 1_{p\mid n+h_i}),
 \qquad Z_l:=\sum_{r\le x^{a_l},\,(r,W_0)=1}\frac{\mu^2(r)}{\varphi(r)} .
\]
This is one on $\pi_i=1$. Dropping $\pi_i$ after multiplication gives an upper bound by a nonnegative ordinary square. Lemma~\ref{lem:harmonic_measure_limit} gives $Z_l/b\to a_l/s$. Each product of a retained divisor and an auxiliary divisor is at most $x^{lh+a_l}=x^{1/2-\epsilon}$. Thus the progression counting error in the square is $o(D_x)$ by the divisor expansion of \DLT{admissible_tuple_ordinary_pairing}.

The auxiliary root need not be coprime to the retained roots. At each prime there are at most two factors on either side and those on the same side belong to distinct shifts. With three or four factors, the absolute local mean is $O(p)$ since at most two factors can have size $p-1$ in any residue and only a bounded number of residues are exceptional. After the harmonic denominators this is $O(p^{-2})$. With two factors at distinct shifts it is $1/(p-1)^2$ in absolute value. For a nonempty set of such primes the remaining matched factors sum to $O(b^{36})$. The product of the two normalizations is $O(b^{-72})$, so the total error is $O(b^{-36})(\prod_{p\nmid W_0}(1+C/p^2)-1)=o(D_x)$ by Lemma~\ref{lem:full_weight_restriction_to_prime}. The independent diagonal can also include overlaps at cost $o(D_x)$ by Lemma~\ref{lem:harmonic_measure_products_of_coordinates}.

Distinct retained degrees have zero diagonal product. For degree $l$ the auxiliary diagonal equals $1/Z_l$. The retained diagonal gives $b^{-35}\langle V_{i,l,x},V_{i,l,x}\rangle_x$. Divide by $D_x$ and use Lemma~\ref{lem:full_weight_restriction_to_prime} to obtain $\sum_l c_l^2d_l/a_l$ after summation over $i$. Let $\epsilon$ decrease to zero after taking the upper limit.
\end{proof}

\subsection{Prime pairings and the remaining correlations}
\begin{lemma}[Prime pairing]\label{lem:prime_pairing}
For $l+j\le T$, $(H_x)_{lj}=\mathbf 1_{l=j}d_l+o(1)$.
\end{lemma}
\begin{proof}
Fix $i$ and take $J:=J_i$, $m:=35$, $f:=V_{i,l,x}$ and $g:=V_{i,j,x}$. The support exponents are $a:=lh$ and $a':=jh$, with $a+a'\le Th=.4999697265625$. Expand the two divisor sums as in \DLT{admissible_tuple_ordinary_pairing}, using the von Mangoldt weight $\Lambda(n+h_i)/\log x$ first. The compatible divisor pairs impose primitive classes on $n+h_i$ with moduli $q\le W_0 x^{a+a'}$ since the other shifts avoid zero at every contributing prime. For each modulus the total absolute coefficient is $O(\tau(q)^C)$ for fixed $C$, by the coefficient bound of \DLT{admissible_tuple_ordinary_pairing} and the bounded number of assignments per prime. \DLT{bombieri_vinogradov_theorem} applies with fixed exponent strictly between $a+a'$ and $1/2$. Indeed for the maximum $\Delta(q)$ over primitive classes of the absolute discrepancy of $\Lambda$ on $[x,2x)$ from its mean over those classes, Cauchy--Schwarz bounds the weighted sum by
\[
 (\sum_q\Delta(q))^{1/2}
 (\sum_q\tau(q)^{2C}\Delta(q))^{1/2}.
\]
The first sum is $O_A(x/(\log x)^A)$ for every $A>0$. The second is $O(x(\log x)^{C'})$ by $\Delta(q)\ll x\log x/q$ and $\sum_{q\le x}\tau(q)^{2C}/q\le\prod_{p\le x}(1+2^{2C}/p+O_C(p^{-2}))$. The product thus saves every fixed power of $\log x$, absorbing $W_0 b^{36}$ since $\log W_0=O(\log\log\log x)$. Fixed translations of endpoints cost $x^{a+a'+o(1)}$.

The prime number theorem gives the common factor $W_0/(\varphi(W_0)\log x)=s/b$ times $1+o(1)$. Removing powers of primes dividing $q$ from the common sum costs $O((\log x)^2)$ per modulus before normalization. Locally one excludes one residue. A singleton now has mean $-1/(p-1)$, a matching pair has mean $p-1/(p-1)$ and distinct shifts have product mean $1-2p/(p-1)$. After inserting the harmonic denominators all changes are $O_m((p-1)^{-2})$, so the proof of \DLT{admissible_tuple_ordinary_pairing} applies. Each divisor sum is $x^{o(1)}$ pointwise by the divisor bound, making proper prime powers negligible. We obtain
\[
 b^{36}\frac{\mathcal E(\Lambda(n+h_i)\mathcal A_J(f)\mathcal A_J(g))}{\log x}
 =s\langle f,g\rangle_x+o(1).
\]
For prime arguments, replacing $\log(n+h_i)/\log x$ by one changes the sum over $i$ after division by $D_x$ by at most
\[
 \frac{O(1)}{\log x}\sqrt{(H_x)_{ll}(H_x)_{jj}}=o(1).
\]
Here Cauchy--Schwarz gives the first bound and Lemma~\ref{lem:full_weight_ordinary_majorant} bounds both factors even if $2lh$ or $2jh$ exceeds $1/2$. The inner products vanish for distinct degrees. For equal degrees sum over $i$ and use Lemma~\ref{lem:full_weight_restriction_to_prime} and \DHLdef{def:full_weight_degree_and_mass}.
\end{proof}

\begin{lemma}[Limit matrix]\label{lem:prime_pairings_limit_matrix}
There is a symmetric matrix $H$ with $P=H[\mathbf1]$, $0\le H\le\operatorname{diag}(d_l/z_l)$ and $H_{lj}=\mathbf 1_{l=j}d_l$ for $l+j\le T$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:full_weight_restriction_to_prime}, $P=\liminf_{x\to\infty}H_x[\mathbf 1]$. Take a sequence attaining this lower limit. Lemma~\ref{lem:full_weight_ordinary_majorant} bounds each diagonal entry, hence all entries by positivity. Pass to a convergent subsequence and apply Lemmas~\ref{lem:full_weight_restriction_to_prime} and~\ref{lem:full_weight_ordinary_majorant}. \DLT{prime_pairing} gives the stated entries.
\end{proof}

\begin{definition}[Inner and outer vectors]\label{def:prime_pairings_inner_and_outer_vectors}
Let $K:=6918$, $e:=T-N=5645$. Realize $H$ as the Gram matrix of vectors $v_l$. Set $C:=\sum_{j>K}v_j$ and $f_i:=\langle v_i,C\rangle/\sqrt{d_i}$ for $i\le K$ when $d_i>0$, zero otherwise.
\end{definition}

\begin{lemma}[Prefix inequality]\label{lem:prime_pairings_prefix_inequality}
For $e<m\le K$ we have $\sum_{i\le m}f_i^2/(1-z_i)\le\sum_{j>T-m}d_j/z_j$.
\end{lemma}
\begin{proof}
The vectors $v_i/\sqrt{d_i}$ with $i\le K$ and $d_i>0$ are orthonormal by \DLT{prime_pairings_limit_matrix}. A zero mass forces $v_i=0$ by the upper matrix bound. Let $C_m:=\sum_{j>T-m}v_j$. Since $T-m\ge K$, the difference $C-C_m$ is orthogonal to $v_i$ for $i\le m$ by the known entries of $H$. Bessel's inequality gives $\|C_m\|^2\ge\sum_{i\le m} f_i^2$.

Apply the upper matrix bound to $C_m+\sum_{i\le m}u_i v_i/\sqrt{d_i}$, omitting zero masses. Expand and cancel $\sum u_i^2$ to obtain
\[
 \|C_m\|^2+\sum_{i\le m}\{2u_if_i-(1/z_i-1)u_i^2\}
 \le\sum_{j>T-m}d_j/z_j.
\]
Choose $u_i=z_if_i/(1-z_i)$. Adding the Bessel lower bound gives the claim since $1+z_i/(1-z_i)=1/(1-z_i)$.
\end{proof}

\begin{definition}[Prices]\label{def:prime_pairings_prices}
Choose $q_{e+1}\ge\cdots\ge q_K\ge q_{K+1}:=0$ and set $j(i):=T+1-i$. Set
$F(q):=\sum_{i\le e}d_i+\sum_{i=e+1}^K\{d_i q_i/(1-z_i+q_i)-q_i d_{j(i)}/z_{j(i)}\}$.
\end{definition}

\begin{lemma}[Prime lower bound]\label{lem:prime_pairing_lower_bound}
For every choice of prices in \DHLdef{def:prime_pairings_prices}, $P\ge F(q)$.
\end{lemma}
\begin{proof}
Project $\sum_l v_l$ onto the orthonormal family in the proof of \DLT{prime_pairings_prefix_inequality}. Its squared projection is $\sum_{i\le K}(\sqrt{d_i}+f_i)^2$, at most $P$. For $i\le e$, all outer degrees pair in the known range, so $f_i=0$.

Multiply \DLT{prime_pairings_prefix_inequality} by $q_m-q_{m+1}$ and sum over $m$. The coefficient of $f_i^2/(1-z_i)$ for $i>e$ is $q_i$. An exterior index $j$ first enters at $m=T+1-j$, so the corresponding coefficient is $q_{T+1-j}$ if this index is at most $K$, and otherwise zero. This yields
\[
 \sum_{i=e+1}^K q_i f_i^2/(1-z_i)
 \le\sum_{i=e+1}^K q_i d_{j(i)}/z_{j(i)} .
\]
For each $i>e$ through $K$, completing the square gives
\[
 (\sqrt{d_i}+f_i)^2+\frac{q_i f_i^2}{1-z_i}
 =\frac{d_iq_i}{1-z_i+q_i}
  +\frac{1-z_i+q_i}{1-z_i}
   (f_i+\frac{(1-z_i)\sqrt{d_i}}{1-z_i+q_i})^2 .
\]
Drop the nonnegative squares and use the summed inequality. All entries outside the known range were allowed to vary subject only to the two matrix bounds.
\end{proof}

\subsection{The profile on 36 coordinates}
\begin{definition}[Cells and grades]\label{def:prime_profile_cells_and_grades}
For $0<t\le1$ set $j:=\lceil Nt\rceil$. A coordinate has grade equal to the least $l\in\{0,1,2\}$ with $jh\,u/t\le c_l$, where $(c_0,c_1,c_2):=(.0985,.1303,.1705)$. The grade of a list is the maximum grade.
\end{definition}

\begin{definition}[Coordinate factors]\label{def:prime_profile_coordinate_factors}
Let $Y_a(j)$, $0\le a<16$, be the entries of the table $Y_{36\mathrm d}$ divided by $2^{32}$, with columns $0$ through $N$. The header gives $N,36,16,232$.
\end{definition}
\begin{definition}[Ordered groups]\label{def:prime_profile_ordered_groups}
Order each group of triples lexicographically. Take $(a,a,0)$ for $0\le a\le5$, then $(a,b',1)$ for $a\in\{0,3\}$, $6\le b'\le10$, then $(a,b',2)$ for $a\in\{0,3\}$, $b'\in\{6,8,9,10\}$. Finish with $(a,b',1)$ for $a\in\{0,1\}$, $11\le b'\le15$, then $(1,7,1),(1,8,1)$.
\end{definition}

\begin{definition}[Heights]\label{def:prime_profile_heights}
Set $Q:=2^{232}$. Table $H_{36\mathrm d}$ gives $31$ knots from zero to $N$, then rows by grade and triple. At each knot with entry $v$ use $\lfloor Qv/10^9\rfloor$. Between knots add the floor of the slope between these integers at each step from the left knot. Divide by $Q$ to obtain $H_{l,r}(m)$.
\end{definition}

\begin{definition}[Symmetric factor]\label{def:prime_profile_symmetric_factor}
For triple $r=(a,b',p)$ choose a uniform $p$-subset $S$ of $\{1,\ldots,36\}$. Set $W_r:=\mathbb E_S[(\prod_{\alpha\in S}Y_{b'}(j_\alpha))(\prod_{\alpha\notin S}Y_a(j_\alpha))]$.
\end{definition}
\begin{definition}[Profile]\label{def:prime_profile}
On the cells $0<t_\alpha\le1$ with $m:=\sum_\alpha j_\alpha\le N$ and list grade $l$ take $U:=\sum_r H_{l,r}(m)W_r$. Set $U:=0$ elsewhere, including all missing grades.
\end{definition}

\begin{lemma}[Cell measure]\label{lem:prime_profile_cell_measure}
In cell $j$, grades at most $l$ have mass $p_l(j)/N$ for $p_l(j):=D(jh/c_l)$. Position is uniform in each grade of positive mass.
\end{lemma}
\begin{proof}
The condition is $u\le c_l t/(jh)$, whose probability given $t$ is $D(jh/c_l)$ by \DHLdef{def:limiting_harmonic_measure}. Subtract consecutive cumulative probabilities for individual grades. All boundaries have measure zero by continuity in that definition. Also $\sum t_\alpha\le m/N$ and the table entries are bounded, verifying the support and regularity of \DHLdef{def:full_weight_outer_profile}.
\end{proof}

\begin{definition}[Erased heights]\label{def:prime_profile_erased_heights}
For retained grade $l$ and erased factor $Y_v$, use
$E_{l,r,v}(m):=N^{-1}\sum_{j=1}^{N-m}Y_v(j)\sum_{d=l}^2 H_{d,r}(m+j)(p_d(j)-\mathbf 1_{d>l}p_{d-1}(j))$,
taking $p_{-1}=0$.
\end{definition}

\begin{lemma}[Degree conversion]\label{lem:prime_profile_degree_conversion}
For 35 cells of fixed grades and index sum $m$, the fraction at degree $i$ is $w_{m-i}/35!$, with $w_j$ the Eulerian number of order $35$ and index $j$ extended by zero.
\end{lemma}
\begin{proof}
Erasing a coordinate of a triple term gives \DHLdef{def:prime_profile_erased_heights} by separating grades below or equal to the retained maximum from larger grades. Thus the marginal is constant on each retained cell with fixed grades. The deficits $j_\alpha-Nt_\alpha$ are independent uniform variables by \DLT{prime_profile_cell_measure}. The degree is $m$ minus the floor of their sum. The volume below an integer $j$ in the unit cube equals $C_j/35!$ with $C_j:=\sum_{a=0}^j(-1)^a\binom{35}a(j-a)^{35}$ by translating each subset of coordinates exceeding one. Take $w_j=C_{j+1}-C_j$.
\end{proof}

\subsection{Masses by degree and a lower bound for the prime score}
\begin{definition}[Coordinate polynomials]\label{def:degree_masses_coordinate_polynomials}
For grade bound $l$ and factors $Y_a,Y_b$ set
$A_{ab,l}(X):=\sum_{j=1}^N Y_a(j)Y_b(j)p_l(j)X^j/N$.
Truncate all products after degree $N$.
\end{definition}

\begin{definition}[Retained totals]\label{def:degree_masses_retained_totals}
Let $U_{m,l}$ be the contribution of retained sum of indices $m$ and grade $l$ to $\sum_i\int V_i^2\,\mathrm d\nu^{35}$, where $i$ indexes the erased coordinate.
\end{definition}

\begin{lemma}[Contractions]\label{lem:degree_masses_contractions}
For $a,b$ marks on $M$ positions with overlap $v$, the multiplicity is $\binom Ma\binom av\binom{M-a}{b-v}$.
\end{lemma}
\begin{proof}
Choose the first set, its intersection with the second set and the remaining positions of the second set. For each ordered pair of triples $r,r'$ of orders $p,p'$ divide this multiplicity by $\binom{36}p\binom{36}{p'}$. With $M=36$ take $(a,b)=(p,p')$. With $M=35$ take $(a,b)=(p-x,p'-y)$ summing over $x,y\in\{0,1\}$ with nonnegative differences, where $x,y$ record membership of the erased position. Multiply by $36$ in this case.

For grade bound $l$ multiply the coordinate polynomials of \DHLdef{def:degree_masses_coordinate_polynomials} in the four classes of positions. The counts of positions marked by neither, the first alone, the second alone and both are $M-a-b+v,a-v,b-v,v$. Subtract the product for grade bound $l-1$ using zero below grade zero. This difference enforces maximum grade $l$. Multiply its coefficient at $m$ by the two heights for this grade and sum, using the erased heights of \DHLdef{def:prime_profile_erased_heights} when $M=35$. In that case choose the erased factor of each term according to $x,y$. This yields $U_{m,l}$, and the sum over $m,l$ at $M=36$ yields $I$.
\end{proof}

\begin{lemma}[Mass and budget]\label{lem:degree_masses_mass_and_budget}
The profile in \DHLdef{def:prime_profile} gives $1.01002499999996<I<1.010025$ and
$.025946497296160978149240<B<.025946497296160978149241$.
\end{lemma}
\begin{proof}
For $p_l$ evaluate $D$ at $v=jh/c_l$. Take $m=4$ and $v=(k+y)/m$ with $0\le y\le1$. Expand $D(v)=\sum_{n\ge0}a_{kn}y^n$. Up to $k=m-1$ the series is one. At $k\ge m$ take the preceding value at one for the constant coefficient. The differential equation gives
\[
 a_{k,n+1}=-\frac{a_{k-m,n}+n a_{kn}}{(n+1)k}.
\]
Induction in $n$ gives $|a_{kn}|\le m^{-n}$. The convergent series solves the equation on each cell. At precision $b_0$ binary places, truncation at $d=\lceil b_0/\log_2 m\rceil$ costs at most $m^{-d}/(m-1)$. Round outwards at each recurrence and Horner step. Add one unit of error at transitions and evaluations, strictly more than this tail. Starting at $b_0=280$, increasing by $48$ if needed, the resulting bounds determine the floors of $Qp_l$ for all cells. Repeating with $m=8$ and $b_0=312$ gives the same floors.

Use units of $1/Q$ for polynomial coefficients. Use $\lfloor Qp_l(j)\rfloor/Q$ and round down the coordinate polynomial coefficients and each product in the order of \DHLdef{def:degree_masses_product}. Since $0\le Y_a<32$, the input error in the sum of absolute coefficients is at most $2(N+1)$ units. For two integer coefficient lists with sums $A,B$ and error bounds $e,f$ in units, use
\[
 N+1+\lceil(Af+Be+ef)/Q\rceil
\]
units for the product by the convolution inequality. Products are nonnegative before inserting the heights. For the erased heights use the input floors of $Qp_d$ and round down only at the end. The error is below $2^{-138}$ since $|H_{l,r}|<4096$, $Y_v<32$ and each grade difference costs at most $2/Q$.

For a product with sum $A$ and error $e$, let $a,b'$ bound the two absolute heights in units and let $\epsilon$ be zero for exact heights and $2^{94}$ for erased heights. In units of $Q^{-3}$ charge
$e(a+\epsilon)(b'+\epsilon)+A\epsilon(a+b'+\epsilon)$
by expanding the two height errors and then the product error. Apply the multiplicities in \DLT{degree_masses_contractions}, adding errors for both grade bounds. Denote the resulting endpoints of $I$ by $I_-,I_+$ and the sum of the absolute errors of all $U_{m,l}$ by $E$. This uses the sum of absolute errors over each entire list.

Exact integer summation gives $\lfloor10^{30}I_-\rfloor=1010024999999960605719421912912$, $\lceil10^{30}I_+\rceil=\lfloor10^{30}I_-\rfloor+1$ and $10^{39}E<404$. For each degree $i$ and grade $l$ compute $s\sum_{j=0}^{34} w_j U_{i+j,l}/35!$ from the central values, extending by zero. Subtract $sE$ for the lower endpoint and add $sE$ for the upper endpoint since the weights are nonnegative and sum to one after division by $35!$. Divide by $I_+$ below and $I_-$ above, clipping the lower endpoint at zero. Round outwards at $42$ decimal places before summing over $l$ to obtain $d_i^-,d_i^+$ by \DLT{prime_profile_degree_conversion}. Summation gives
\[
\begin{aligned}
 10^{42}\sum_{i\le e} d_i^-&=723685744390118596671616773350620894411351,\\
 10^{42}\sum_{i}d_i^-&=1025946497296160978149240535279815598725992,\\
 10^{42}\sum_{i}d_i^+&=1025946497296160978149240535279820642457902 .
\end{aligned}
\]
The three integers coincide with the first row of $D_{36\mathrm d}$ in Lemma~\ref{lem:radial_masses_budget}. Thus $G\in[G'_-,G'_+]$ for this profile. Subtract one from the last two totals after rescaling to bound $B$.
\end{proof}

\begin{definition}[Mass bounds]\label{def:degree_masses_mass_bounds}
Let $d_i^-,d_i^+$ be the sums of the three grade endpoints rounded outwards at 42 decimal places in the proof of \DLT{degree_masses_mass_and_budget}. Use \DHLdef{def:degree_masses_product} for multiplication.
\end{definition}
\begin{definition}[Product order]\label{def:degree_masses_product}
Take the triple with larger first index first, breaking ties by later position. Use the four classes in the order of \DLT{degree_masses_contractions}. Recursively split off the last factor, halving instead when the length is a power of two and the first and last unordered factor pairs coincide.
\end{definition}
\begin{definition}[Integer prices]\label{def:degree_masses_integer_prices}
With $M:=10^{12}$, $a_i:=1-z_i$ let $r_{K+1}:=0$. For $i=K,\ldots,e+1$ take
$r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{a_i z_{j(i)}d_i^-/d_{j(i)}^+}\rfloor-\lceil Ma_i\rceil))$.
For zero denominator take $r_i:=M^2$. Set $q_i:=r_i/M$.
\end{definition}

\begin{lemma}[Prime score]\label{lem:degree_masses_prime_score}
The profile in \DHLdef{def:prime_profile} gives $P>.86354618612018744532$.
\end{lemma}
\begin{proof}
The maximum in \DHLdef{def:degree_masses_integer_prices} makes the prices nonnegative and nonincreasing. Compute the square-root floor by taking the integer square root of the floor of the squared expression. There are $1001$ positive $r_i$ and the integer sums are
\[
 \sum r_i=6049118716820887650350658,\qquad
 \sum i r_i=34168623097697258685204013141 .
\]
Round the contribution at $e<i\le K$ in \DHLdef{def:prime_pairings_prices} downwards by taking
\[
 n_i:=\lfloor 10^{36}d_i^-q_i/(a_i+q_i)\rfloor
      -\lceil10^{36}q_i d_{j(i)}^+/z_{j(i)}\rceil .
\]
The sum of the $n_i$ is $139860441730068848656103250505277563$. Add $10^{-36}\sum n_i$ to the lower sum through $e$ from the proof of \DLT{degree_masses_mass_and_budget}. \DLT{prime_pairing_lower_bound} gives
\[
 10^{42}P\ge863546186120187445327720023855898457411351 .
\]
\end{proof}

\begin{lemma}[Zero prices]\label{lem:degree_masses_zero_prices}
For \DHLdef{def:prime_profile}, zero prices give $L/B<11.649386$.
\end{lemma}
\begin{proof}
Since $(5645+8192)h=.4999697265625$, every degree through $5645$ pairs with all retained degrees below the Bombieri--Vinogradov threshold. Choose every price equal to zero in \DLT{prime_pairing_lower_bound}. The first total in the proof of \DLT{degree_masses_mass_and_budget} gives $P>.72368574439011859667$. The upper endpoint for $G$ then gives $L<.30226075290604238148$. The inequality
$11.649386\cdot.02594649729616097814>.30226075290604238148$
proves the claim.
\end{proof}

\begin{lemma}[Criterion for two primes]\label{lem:degree_masses_criterion_for_two_primes}
If $B>0$ and $L/B<1$ in \DHLdef{def:full_weight_prime_score_and_loss}, infinitely many translates of the tuple contain at least two primes.
\end{lemma}
\begin{proof}
The definitions give $P-1=B-L>0$. The denominator $D_x$ is eventually positive by Lemma~\ref{lem:full_weight_restriction_to_prime}. Thus on each sufficiently large dyadic interval the weighted mean of the number of prime shifts exceeds one. Some translate in each of these disjoint intervals contains at least two primes.
\end{proof}

\begin{definition}[Finer retained degrees]\label{def:degree_masses_finer_retained_degrees}
Keep the profile of \DHLdef{def:prime_profile}. Set $n_*:=37N=303104$ and use degree $\lceil n_*\sum t_j\rceil$ on the retained coordinates. Denote the masses and prime matrices of Definitions~\ref{def:full_weight_degree_and_mass} and~\ref{def:full_weight_prime_matrix} for this partition by $D_i^*$ and $H_x^*$.
\end{definition}

\begin{definition}[Pairing range]\label{def:degree_masses_pairing_range}
Put $T_*:=512000$, $K_*:=256000$, $e_*:=T_*-n_*=208896$, $J(i):=T_*+1-i$, $Z_i:=1/2-i/1024000$ and $A_i:=1-Z_i$.
\end{definition}

\begin{lemma}[Pairing at the boundary]\label{lem:degree_masses_pairing_at_boundary}
Some limit $H^*$ of $H_x^*$ satisfies $H^*[\mathbf 1]=P$, $0\le H^*\le\operatorname{diag}(D_i^*/Z_i)$ and $H^*_{ij}=\mathbf 1_{i=j}D_i^*$ for $i+j\le T_*$.
\end{lemma}
\begin{proof}
The outer weight and $D_x$ are unchanged. Each original retained degree is a disjoint union of finer degrees, so $G=\sum_i D_i^*$. All new cuts have null boundary by the Lebesgue marginal in \DHLdef{def:limiting_harmonic_measure}. The proof of Lemma~\ref{lem:full_weight_restriction_to_prime} therefore gives the same decomposition and norm limits for these restrictions, including any further fixed cuts by retained total.

A retained root in degree $i$ has product at most $x^{i/1024000}$ since $s/n_*=1/1024000$. In the proof of Lemma~\ref{lem:full_weight_ordinary_majorant} take auxiliary exponent $Z_i-\epsilon$ for $0<\epsilon<.204$. Each combined support exponent is $1/2-\epsilon$, and disjoint pieces have zero ordinary diagonal pairing. The proof applies to every such subdivision with this same auxiliary exponent on all parts of degree $i$. This gives the asserted upper matrix bound in the limit. Select a subsequence as in \DLT{prime_pairings_limit_matrix}. For $i+j<T_*$ the proof of \DLT{prime_pairing} applies with support sum $(i+j)/1024000<1/2$.

For $i+j=T_*$ both indices are positive since $n_*<T_*$. In each of the two factors omit the strip where $n_*\sum t_k$ lies within $\eta$ of the upper endpoint of its degree, with $0<\eta<1$ fixed. The support sum is now at most $1/2-2\eta/1024000$. The same prime pairing argument gives the diagonal integral on the truncated pieces. Let $R_i(\eta)$ denote the omitted mass in degree $i$. The upper limit of the absolute error in the matrix entry is at most
\[
 \sqrt{R_i(\eta)D_j^*/(Z_iZ_j)}+\sqrt{D_i^*R_j(\eta)/(Z_iZ_j)},
\]
where the two terms follow by removing the first and then the second strip, applying Cauchy--Schwarz and the subdivision bound to each pairing. The omitted masses tend to zero by the null boundary property. Letting $\eta$ decrease to zero after taking the limit in $x$ proves the assertion.
\end{proof}

\begin{definition}[Price functional]\label{def:degree_masses_price_functional}
For $q_{e_*+1}\ge\cdots\ge q_{K_*}\ge0$ set
$F_*(q):=G-\sum_{i>e_*} D_i^*+\sum_{e_*<i\le K_*}(D_i^*q_i/(A_i+q_i)-q_i D_{J(i)}^*/Z_{J(i)})$.
\end{definition}

\begin{lemma}[Prices on finer degrees]\label{lem:degree_masses_prices_on_finer_degrees}
For every price vector in \DHLdef{def:degree_masses_price_functional}, $P\ge F_*(q)$.
\end{lemma}
\begin{proof}
Use Gram vectors of \DLT{degree_masses_pairing_at_boundary}. All degrees through $K_*$ are mutually orthogonal since $2K_*=T_*$. Degrees through $e_*$ are orthogonal to all exterior degrees since $e_*+n_*=T_*$. For $e_*<m\le K_*$ only exterior vectors with $j>T_*-m$ can contribute to the projection on degrees through $m$. The proof of \DLT{prime_pairings_prefix_inequality} therefore applies with masses $D_i^*$ and denominators $Z_i$. Set $q_{K_*+1}:=0$. Multiplication by $q_m-q_{m+1}$ and summation charges each exterior $j$ at $q_{T_*+1-j}$, since it first occurs at $m=T_*+1-j$. Completing the squares as in \DLT{prime_pairing_lower_bound} gives the claim. No entry with $i+j>T_*$ has been set to zero.
\end{proof}

\begin{definition}[Subdivided volumes]\label{def:degree_masses_subdivided_volumes}
For integers $r$ set $C(r):=\sum_{a=0}^{35}(-1)^a\binom{35}a(r-37a)_+^{35}$, $w(r):=C(r+1)-C(r)$ and $W_*:=37^{35}\cdot35!$.
\end{definition}

\begin{lemma}[Mass on a subinterval]\label{lem:degree_masses_mass_on_subinterval}
With $U_{m,l}$ from \DHLdef{def:degree_masses_retained_totals}, $D_i^*=s\sum_{m,l}w(37m-i)U_{m,l}/(I W_*)$.
\end{lemma}
\begin{proof}
Fix the retained cells and grades. The marginal is constant by \DLT{prime_profile_degree_conversion}. The $35$ deficits $37(j_\alpha-Nt_\alpha)$ are independent and uniform on $[0,37]$ by \DLT{prime_profile_cell_measure}. For cell sum $m$, degree $i$ means that the sum belongs to $[37m-i,37m-i+1)$. Subtracting the two simplex volumes with inclusion and exclusion at the upper faces gives the fraction $w(37m-i)/W_*$. These fractions are nonnegative and sum to one over $i$. Sum the squared marginal integrals with this factor.
\end{proof}

\begin{definition}[Central masses]\label{def:central_degree_masses}
Let $\widehat I,\widehat U_{m,l}$ be the rounded sums in \DLT{degree_masses_mass_and_budget} before error allowances, using \DHLdef{def:degree_masses_product}. Set $\widehat D_i:=s\sum_{m,l}w(37m-i)\widehat U_{m,l}/(\widehat I W_*)$.
\end{definition}

\begin{definition}[Integer mass bounds]\label{def:degree_masses_integer_mass_bounds}
Set $b_i:=\lfloor10^{32}\widehat D_i\rfloor$, $d_i^{\rm lo}:=10^{-32}\max(0,b_i-1)$ and $d_i^{\rm hi}:=10^{-32}(b_i+2)$.
\end{definition}

\begin{lemma}[Rounding on finer degrees]\label{lem:degree_masses_rounding_on_finer_degrees}
For every $i$ we have $d_i^{\rm lo}\le D_i^*\le d_i^{\rm hi}$.
\end{lemma}
\begin{proof}
Write $Q:=2^{232}$. Summing squares in \DHLdef{def:prime_profile_coordinate_factors} gives $\max_a\sum_j Y_a(j)^2/N<1.001$. Thus each coordinate polynomial has coefficient norm at most $2$ in $\ell^1$ by Cauchy--Schwarz. Its rounded version is nonnegative and no larger coefficientwise. The input error is at most $2(N+1)/Q$ by \DLT{degree_masses_mass_and_budget}. For $r\le36$ factors the product error in this norm is bounded by
\[
  3r(N+1)2^{r-1}/Q<2^{55}/Q,
\]
where each input error is multiplied by at most $2^{r-1}$ and each of the $r-1$ product roundings contributes at most $(N+1)2^{r-1}/Q$. Truncation does not increase the norm.

Both exact and rounded heights have absolute value at most $2^{17}$, since $|H_{l,r}|<4096$, $Y_v<32$ and the grade weights in \DHLdef{def:prime_profile_erased_heights} are nonnegative with sum at most one. The same holds with the cumulative probabilities rounded down. Each erased height has error at most $2^{20}/Q$, counting at most five probability errors in the grade differences and one final rounding. Hence a product of two heights has error at most $2^{38}/Q$.

Before taking a grade difference, the error summed absolutely over all coefficients after inserting heights is bounded by $(2^{55+34}+2^{36+38})/Q$, where the two terms account for polynomial error and height error, respectively. For a fixed ordered pair the normalized multiplicities in \DLT{degree_masses_contractions} sum to one before the choice of erased coordinate, since they enumerate all pairs of subsets. Consequently
\[
 |I-\widehat I|+\sum_{m,l}|U_{m,l}-\widehat U_{m,l}|
 \le 6\cdot36^2\cdot37(2^{89}+2^{74})/Q<10^{-37},
\]
where the first bound counts three grades, two cumulative products, $36^2$ ordered pairs and the full term plus $36$ erasures, and the second bound is integer arithmetic. By \DLT{degree_masses_mass_and_budget}, $\widehat I>1$ and $D_i^*\le G<2$. \DLT{degree_masses_mass_on_subinterval} now gives $|D_i^*-\widehat D_i|<3\cdot10^{-37}$ by bounding the numerator error and $D_i^*|I-\widehat I|$ separately before division by $\widehat I$. The stated rounding covers this error.
\end{proof}

\begin{definition}[Finer prices]\label{def:degree_masses_finer_prices}
Put $M:=10^9$, $r_{K_*+1}:=0$. In descending order for $K_*\ge i>e_*$ take $r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{A_iZ_{J(i)}d_i^{\rm lo}/d_{J(i)}^{\rm hi}}\rfloor-\lceil MA_i\rceil))$ and $q_i:=r_i/M$.
\end{definition}

\begin{lemma}[Refined score]\label{lem:degree_masses_refined_score}
For every fixed admissible $36$-tuple, \DHLdef{def:prime_profile} gives $P>.86372587357565130577$.
\end{lemma}
\begin{proof}
For each $e_*<i\le n_*$ sum the three grade contributions in \DHLdef{def:central_degree_masses} before division. Only $\lceil i/37\rceil\le m\le\min(N,\lceil i/37\rceil+34)$ contribute, since $w(r)=0$ outside $0\le r<1295$. Rounding $10^{32}\widehat D_i$ down to an integer gives
\[
 \sum_{i>e_*}(b_i+2)=30200469329328214415004477285650.
\]
For \DHLdef{def:degree_masses_finer_prices} take the integer square root of the floor of $M^2 A_i Z_{J(i)}d_i^{\rm lo}/d_{J(i)}^{\rm hi}$. The denominator is positive. The recursion gives nonnegative nonincreasing prices with $37018$ positive entries and
\[
 \sum r_i=319417297132708409475,\qquad
 \sum i r_i=66776364021526268897028343 .
\]
For $e_*<i\le K_*$ put
\[
 c_i:=\lfloor10^{27}d_i^{\rm lo}q_i/(A_i+q_i)\rfloor
       -\lceil10^{27}q_i d_{J(i)}^{\rm hi}/Z_{J(i)}\rceil .
\]
Starting at $e_*+1$, the sums of $c_i$ over successive blocks ending at $221000,233000,245000,256000$ are
\[
\begin{aligned}
 &90886285143719672267337933,\qquad 42596338902059958639644968,\\
 &6298689512395325632978055,\qquad 2756014597515239089096 .
\end{aligned}
\]
Thus
\[
\begin{aligned}
 10^{32}P&\ge 10^{32}G-\sum_{i>e_*}(b_i+2)+10^5\sum_{e_*<i\le K_*}c_i\\
 &> 1025946497296160978149240\cdot10^8-30200469329328214415004477285650\\
 &\qquad +10^5\cdot139784069572772471779050052\\
 &=86372587357565130577824527914350,
\end{aligned}
\]
where the first step follows from \DLT{degree_masses_prices_on_finer_degrees} with the outward bounds of \DLT{degree_masses_rounding_on_finer_degrees}, the second step inserts the sums and the strict budget bound of \DLT{degree_masses_mass_and_budget}, and the third step is integer addition.
\end{proof}

\subsection{Prime pairings by single and double dense divisibility}
\begin{definition}[Prime factors]\label{def:dense_divisibility_prime_factors}
For the next comparison take $\Delta:=h/16$. In one coordinate use the length $v:=st/\Delta$ and the list of sizes $y:=\log_x p/\Delta$ for primes $p\mid r$. Write $F_a:=v-\sum_{y>a}y$ and add these quantities over coordinates for a list of roots.
\end{definition}
\begin{lemma}[Law of the large factors]\label{lem:dense_divisibility_law_of_large_factors}
Given $v$, the limiting law on lists of $k$ sizes $y_i>c>0$ has density $D((v-\sum y_i)/c)/(k!\prod_i y_i)$ on $\sum y_i\le v$.
\end{lemma}
\begin{proof}
The marginal measure is $\mathrm dv/(16N)$ by Lemma~\ref{lem:harmonic_measure_limit}. Remove the $k$ factors above $c$, leaving only factors of size at most $c$. Mertens' theorem gives $\mathrm dy/y$ for each removed factor, and repetitions have vanishing mass as in that lemma. At residual length $v-\sum y_i$, the smooth restriction gives the displayed Dickman factor. Translate the residual length variable and divide by $k!$ to forget the order. This includes the empty list. On bounded lengths the sum over $k$ is finite. These laws are consistent under increasing $c$ since they are limits of the same restrictions with null boundaries.
\end{proof}
\begin{definition}[Selected roots]\label{def:dense_divisibility_selected_roots}
A retained root of degree $i$ is selected if its grade is zero, $F_{16000}\ge16i-65536$ and $F_a\ge b'$ for each consecutive pair $(a,b')$ of $(40,200,1000,5000,16000)$. Call the other roots residual.
\end{definition}
\begin{definition}[Split masses]\label{def:dense_divisibility_split_masses}
Use labels $S_i,R_i$ for the selected and residual parts of degree $i$. Write $m_{S_i}=g_i$, $m_{R_i}=d_i-g_i$ for their masses in \DHLdef{def:full_weight_degree_and_mass} with the law of \DLT{dense_divisibility_law_of_large_factors}. Set $z_{S_i}=z_{R_i}=z_i$.
\end{definition}
\begin{lemma}[Split diagonal]\label{lem:dense_divisibility_split_diagonal}
Lemma~\ref{lem:full_weight_restriction_to_prime} holds for the split norms. The split prime matrix has limiting upper bound $\operatorname{diag}(m_\lambda/z_\lambda)$.
\end{lemma}
\begin{proof}
Take $c=1$ in \DLT{dense_divisibility_law_of_large_factors}. An unrecorded factor cannot exceed the grade-zero cutoff after rescaling, since $j/(Nt)\le2$ for $j\ge2$ and $jh=h$ for $j=1$. In each choice of cells and recorded lists the new boundaries lie on finitely many hyperplanes in the lengths and recorded sizes. They have zero mass by that lemma. Apply the product argument with two erased roots in Lemma~\ref{lem:full_weight_restriction_to_prime}, using Lemma~\ref{lem:harmonic_measure_products_of_coordinates} for coincidences. Split each summand in \DHLdef{def:full_weight_prime_matrix} into the two restrictions. In Lemma~\ref{lem:full_weight_ordinary_majorant} use the same auxiliary divisor sum for both parts of each degree. Their supports are disjoint on the retained diagonal, so the two diagonal terms have their respective masses and the mixed term vanishes.
\end{proof}
\begin{definition}[Dense divisibility]\label{def:dense_divisibility}
For $Y\ge1$, call $n$ singly dense if for every $1\le t'\le Yn$ it has a divisor in $[t'/Y,t']$. For double density either the divisor or its complement may be required to be singly dense, as prescribed in advance.
\end{definition}
\begin{lemma}[Insertion of primes]\label{lem:dense_divisibility_insertion_of_primes}
For squarefree $n$ put $n_{<p}:=\prod_{\ell\mid n,\,\ell<p}\ell$ over primes. Density of order $r\in\{1,2\}$ follows if $p^r\le Yn_{<p}$ for all $p\mid n$ above $Y$.
\end{lemma}
\begin{proof}
Insert primes in increasing order, passing from $m$ to $pm$. For single density use a divisor of $m$ at target $t'$ if $t'\le Ym$. Otherwise use $p$ times one at $t'/p$, which lies in $[1,Ym]$ since $p\le Ym$. For double density require the chosen divisor to be singly dense. The first case works by induction. In the second, take a singly dense divisor $d$ at $t'/p$. If $p>Y$, then $d\ge t'/(Yp)>m/p\ge p/Y$. Thus $pd$ is singly dense by the first argument, which also applies for $p\le Y$. To prescribe the complement, use target $Ypm/t'$ and interchange the factors. Both inductions start at $1$.
\end{proof}
\begin{definition}[Degree limits]\label{def:dense_divisibility_degree_limits}
Take $T_0:=T$, $T_1:=14344$, $T_2:=14427$, $\theta_1:=.51830$ and $\theta_2:=.52130$. For a modulus $q$ write $u_q:=\log_x q$.
\end{definition}
\begin{lemma}[Modulus support]\label{lem:dense_divisibility_modulus_support}
With $r\in\{1,2\}$ selected labels and degree sum $\le T_r$, each contributing $q$ with $u_q\ge w\ge.49999$ is $r$-tuply $x^{\theta_r-w+.00019}$-densely divisible.
\end{lemma}
\begin{proof}
In the expansion of \DLT{prime_pairing}, $q$ is $W_0$ times the least common multiple of the two divisor products. It is squarefree. The two retained products together have exponent at most $T_rh$, equal to $.5182890625$ or $.5212880859375$, respectively. Thus $u_q\le\theta_r$ for large $x$. Deletions and repeated factors cost at most $\theta_r-u_q+\log_x W_0$ in total exponent.

Fix $p\mid q$ with $\alpha:=\log_x p>\log_x Y>40\Delta$. If $\alpha\le16000\Delta$, take the consecutive pair with $a\Delta<\alpha\le b'\Delta$. In each selected root the factors smaller than $p$ have total exponent at least $b'\Delta\ge\alpha$. After the above deletions, $\log_x q_{<p}\ge r\alpha-\theta_r+u_q-o(1)$, as required by \DLT{dense_divisibility_insertion_of_primes}.

For $\alpha>16000\Delta$ the factors of size at least $\alpha/\Delta$ in a selected root have total exponent at most $65536\Delta=.148$ by the degree test. Each has exponent at most $.0985$ by grade zero. Any contributing root has total exponent at most $.296$ and largest exponent at most $.1705$ by \DHLdef{def:prime_profile}. For $r=1$ the quantity $u_q-\log_x q_{<p}+\alpha$ is bounded, in the three ranges ending at $.074,.0985,.1705$, by
\[
 .296+.148+.074,\qquad .296+2(.0985),\qquad .296+.1705,
\]
since above $.074$ the selected root supplies at most one such factor and above $.0985$ none. Each bound is below $\theta_1$. For $r=2$ we have $u_q-\log_x q_{<p}+2\alpha\le2(.148+.0985)<\theta_2$. Since $u_q\ge w$, \DLT{dense_divisibility_insertion_of_primes} applies again.
\end{proof}
\begin{lemma}[Distribution on the support]\label{lem:dense_divisibility_distribution_on_support}
On the support of \DLT{dense_divisibility_modulus_support} the sum of maximal absolute discrepancies over occurring classes is $O_A(x(\log x)^{-A})$ for every $A>0$.
\end{lemma}
\begin{proof}
Fix the detected shift $h_i$. Use the discrepancy of $\Lambda$ from its primitive mean on $[x,2x)$ as in \DLT{prime_pairing}. For $u_q<.49999$ use Bombieri--Vinogradov as in \DLT{prime_pairing}. Partition $[.49999,\theta_r]$ into intervals of length at most $10^{-7}$ with left endpoints $w$. Take
\[
 \varpi:=\tfrac12(w-.5)_++10^{-6},\qquad \delta:=\theta_r-w+.00019,\qquad \sigma:=.10001.
\]
Then $u_q\le1/2+2\varpi-10^{-6}$, $0<\varpi<1/12$, $0<\delta<1/4+\varpi$ and $2\varpi<\sigma$. The expressions below are affine on either side of $.5$. Substituting $.49999,.5,\theta_r$ gives
\[
\begin{aligned}
 54\varpi+15\delta+5\sigma&\le.997054 &&(r=1),\\
 56\varpi+16\delta+4\sigma&\le.999536 &&(r=2),\\
 68\varpi+14\delta&\le.726928,&
 \tfrac1{18}+\tfrac{28}9\varpi+\tfrac29\delta&<.088735<\sigma .
\end{aligned}
\]
Lemmas~\ref{lem:dense_divisibility_modulus_support} and~\ref{lem:von_mangoldt_distribution_for_dense_moduli} give the saving for each common primitive residue system. Double density implies single density for the last two estimates.

Use the prescribed class of $n+h_i$ at primes in $W_0$. At every other prime through $x$ choose independently and uniformly among $h_i-h_j$, $j\ne i$. These are units for large $x$. The Chinese remainder theorem gives one common system. Each occurring class modulo $q$ has probability at least $35^{-\omega(q)}\ge\tau(q)^{-6}$, where $\omega(q)$ counts distinct primes. Thus the maximum is at most $\tau(q)^6$ times the expected absolute discrepancy. Apply the divisor-weight argument of \DLT{prime_pairing} before taking the expectation. There are only finitely many intervals and shifts.
\end{proof}
\begin{lemma}[Known entries]\label{lem:dense_divisibility_known_entries}
Some $0\le H\le\operatorname{diag}(m_\lambda/z_\lambda)$ has $H[\mathbf1]=P$ and $H_{\lambda\mu}=\mathbf1_{\lambda=\mu}m_\lambda$ for degree sum $\le T_r$ with $r$ selected labels.
\end{lemma}
\begin{proof}
Take the subsequence of \DLT{prime_pairings_limit_matrix} for the split matrix using \DLT{dense_divisibility_split_diagonal}. Adding the two restrictions restores the original sum. For $r=0$ apply \DLT{prime_pairing} to the restricted arrays. For $r=1,2$ use \DLT{dense_divisibility_distribution_on_support} in the same expansion. Its arbitrary logarithmic saving absorbs the divisor weights and $W_0b^{36}$ as there. Endpoint changes cost $x^{.52130+o(1)}$ before normalization. The primitive local means are unchanged. On recombining the divisor sums their pointwise bounds $x^{o(1)}$ give a total normalized contribution $O(x^{-1/2+o(1)})$ from proper prime powers. \DLT{dense_divisibility_split_diagonal} bounds the diagonal entries for removing the logarithmic weight by Cauchy--Schwarz. Only identical labels have a common retained diagonal.
\end{proof}

\subsection{Projection with two degree limits}
\begin{definition}[Rows]\label{def:degree_projection_rows}
Set $k:=7172$, $D_{\rm s}:=T_1-T_0=507$, $a_i:=1-z_i$ and $e:=5645$. Assign row $i$ to $S_i$ and row $i+D_{\rm s}$ to $R_i$. Let $J_m$ consist of labels of row at most $m$.
\end{definition}
\begin{definition}[Projections]\label{def:degree_projection_projections}
Realize \DLT{dense_divisibility_known_entries} by vectors $v_\lambda$. Set $C:=\sum_{\lambda\notin J_k}v_\lambda$. For $\lambda\in J_k$ set $f_\lambda:=\langle v_\lambda,C\rangle/\sqrt{m_\lambda}$ if $m_\lambda>0$ and zero otherwise.
\end{definition}
\begin{lemma}[Two exterior sums]\label{lem:degree_projection_two_exterior_sums}
For $e<m\le k$, $\sum_{\lambda\in J_m}f_\lambda^2/(1-z_\lambda)\le\sum_{j>T_1-m}(d_j-g_j)/z_j+\sum_{j>T_2-m}g_j/z_j$.
\end{lemma}
\begin{proof}
Within $J_k$ the degree sums for two, one and zero selected labels are at most $2k$, $2k-D_{\rm s}$ and $2k-2D_{\rm s}$, respectively. These lie within the three limits. \DLT{dense_divisibility_known_entries} thus gives an orthonormal family after normalization and omission of zero masses, which give zero vectors.

Let $C_m$ sum the vectors $v_{R_j}$ with $j>T_1-m$ and $v_{S_j}$ with $j>T_2-m$. These lie outside $J_k$ since $T_2>T_1=2k$. For a selected row through $m$, the omitted terms of $C$ pair within $T_1,T_2$ respectively. For a residual row they pair within $T_1-D_{\rm s}=T_0$ and $T_2-D_{\rm s}\le T_1$. Thus $C-C_m$ is orthogonal to $J_m$. Bessel's inequality gives $\|C_m\|^2\ge\sum_{J_m}f_\lambda^2$. Apply the upper matrix bound to
\[
 C_m+\sum_{\lambda\in J_m,\ m_\lambda>0}\frac{z_\lambda f_\lambda}{1-z_\lambda}\frac{v_\lambda}{\sqrt{m_\lambda}}.
\]
As in \DLT{prime_pairings_prefix_inequality}, subtracting the inner diagonal bound leaves $\|C_m\|^2+\sum_{J_m} z_\lambda f_\lambda^2/(1-z_\lambda)$ bounded by the two exterior sums. Insert Bessel's inequality.
\end{proof}
\begin{definition}[Exterior costs]\label{def:degree_projection_exterior_costs}
For $e<i\le N$ take $0\le b_i\le\min(g_i,d_i^-)$. For $e<i\le k$ set $c_i^-:=(d_j^+-b_j)/z_j$ at $j=T_1+1-i$ and $c_i^+:=b_j/z_j$ at $j=T_2+1-i$, using zero for $j>N$. Set $c_i:=c_i^-+c_i^+$.
\end{definition}
\begin{definition}[Recovery]\label{def:degree_projection_recovery}
For $q_{e+1}\ge\cdots\ge q_k\ge0$ extend $q_j=0$ for $j>k$. Put $A_i:=b_iq_i/(a_i+q_i)$ and $B_i:=(d_i^--b_i)q_{i+D_{\rm s}}/(a_i+q_{i+D_{\rm s}})$ for $e<i\le k$.
\end{definition}

\begin{lemma}[Price bound]\label{lem:degree_projection_price_bound}
With Definitions~\ref{def:degree_projection_exterior_costs} and~\ref{def:degree_projection_recovery}, $P\ge\sum_{i\le e}d_i^-+\sum_{e<i\le k}(A_i+B_i-q_ic_i)$.
\end{lemma}
\begin{proof}
Project the full sum onto the normalized vectors in $J_k$. Both parts of degrees through $e$ belong to $J_k$ and pair with every degree within $T_0=e+N$. Thus their projections contribute $\sum_{i\le e}d_i$. For higher degrees multiply \DLT{degree_projection_two_exterior_sums} by $q_m-q_{m+1}$ and sum. This puts the price of each row on its squared correlation divided by $1-z_\lambda$. Completing squares as in \DLT{prime_pairing_lower_bound} gives the reward at degree $i$ as
\[
 g_i\frac{q_i}{a_i+q_i}+(d_i-g_i)\frac{q_{i+D_{\rm s}}}{a_i+q_{i+D_{\rm s}}}.
\]
It is at least $A_i+B_i$ by monotonicity of the prices. The summed cost at exterior degree $j>k$ is
\[
 \frac{q_{T_1+1-j}d_j-(q_{T_1+1-j}-q_{T_2+1-j})g_j}{z_j}.
\]
The price difference is nonnegative. Replacing $d_j$ by $d_j^+$ and $g_j$ by $b_j$ increases this upper bound. Reindexing the two sums gives $\sum_{e<i\le k}q_ic_i$. No entry beyond the three limits was prescribed.
\end{proof}

\subsection{Counting retained roots by their small prime factors}
\begin{definition}[Factor weights]\label{def:retained_roots_factor_weights}
Use $(a,d)=(40,12),(200,50),(1000,250),(5000,1600)$ and $(16000,d)$ for $d\in\{2400,4000,5600\}$. Set $\rho:=(d-1)/d$, $J:=43617$, and $H(y):=\rho^y$ for $0\le y\le a$, $H(y):=1$ for $a<y\le J$.
\end{definition}
\begin{definition}[One-coordinate moment]\label{def:retained_roots_one_coordinate_moment}
Let $M(v)$ be the conditional mean of $\rho^{F_a}\mathbf1_{\max y\le J}$ in one coordinate at length $v$, with empty maximum zero. Use the law of \DLT{dense_divisibility_law_of_large_factors} at cutoff $a$.
\end{definition}
\begin{lemma}[Renewal identity]\label{lem:retained_roots_renewal_identity}
For almost every $v>0$, $vM(v)=\int_0^{\min(v,J)}H(y)M(v-y)\,\mathrm dy$. For $v\le a$ one has $M(v)=\rho^v$.
\end{lemma}
\begin{proof}
At finite $x$ multiply the weight by $v=\sum_{p\mid r}\log_x p/\Delta$. For a chosen prime of size $y\le J$, removing it leaves the same weight on the remaining integer and a factor $H(y)$. Primes of larger size contribute zero. Integrate against a continuous test function of $v$ with bounded support. Restrict first to $y\ge\eta>0$. As in Lemma~\ref{lem:harmonic_measure_limit}, the coprimality condition on the remaining integer costs $o(1)$, and the marked prime has limiting measure $y\,\mathrm dy/y=\mathrm dy$. \DLT{dense_divisibility_law_of_large_factors} supplies the residual measure $M(v-y)\,\mathrm dv/(16N)$. The omitted part is $O(\eta)+o(1)$ by the bounded residual mass and
\[
 \sum_{p\le x^{\eta\Delta}}\frac{\log p}{\Delta(\log x)(p-1)}=\eta+o(1)
\]
from Mertens' theorem. Let $\eta$ decrease to zero and compare densities. If $v\le a$, every factor contributes to $F_a$ and the cap is automatic.
\end{proof}
\begin{definition}[Integer majorant]\label{def:retained_roots_integer_majorant}
Use $Q=2^{232}$, $u_j=0$ for $j<0$, $u_0=Q$, $C_0=0$. After each $u_j$ set $C_{j+1}:=u_j+\lceil\rho C_j-\lfloor Q\rho^a\rfloor u_{j-a}/Q\rceil$. For $0<j<a$ use $u_j:=\lceil\rho u_{j-1}\rceil$.
\end{definition}
\begin{definition}[Remaining cells]\label{def:retained_roots_remaining_cells}
For $a\le j<16N$ put $u_j:=\min(Q,\lceil(C_j+\sum_{i=j-J}^{j-a}u_i)/(j-1)\rceil)$. Define $p_{a,d}(l):=\max_{16(l-1)\le j<16l}u_j/Q$.
\end{definition}
\begin{lemma}[Uniform cell bound]\label{lem:retained_roots_uniform_cell_bound}
In coordinate cell $l$, $M(v)\le p_{a,d}(l)$ almost everywhere.
\end{lemma}
\begin{proof}
We bound the essential supremum $M_j$ on $[j,j+1)$ by $u_j/Q$. For $j<a$ this follows from Lemma~\ref{lem:retained_roots_renewal_identity}. The recurrence gives $C_j\ge\sum_{i=j-a}^{j-1}\rho^{j-i-1}u_i$ by induction, since the departing term is subtracted with a lower coefficient.

For $j\ge a$ split the integral in Lemma~\ref{lem:retained_roots_renewal_identity} by $i=\lfloor v-y\rfloor$. The part with $i=j$ is at most $M_j$. For $j-a<i<j$ we have $j-i-1\le y\le a$, so $H(y)\le\rho^{j-i-1}$. For the remaining cells use $H(y)\le1$ and $i\ge j-J$. Each part has length at most one. Thus
\[
 (j-1)QM_j\le C_j+\sum_{i=\max(0,j-J)}^{j-a}u_i,
\]
where counting the endpoint $i=j-a$ also in $C_j$ only increases the bound. Since $M_j\le1$, this proves the induction. Each coordinate cell spans sixteen such intervals up to null endpoints.
\end{proof}
\begin{definition}[Weighted contractions]\label{def:retained_roots_grade_zero_contractions}
Let $Z_{i,a,d}$ be the upper endpoint of the grade-zero term at degree $i$ in \DLT{degree_masses_mass_and_budget}, replacing $p_0$ by $p_{a,d}$ only in the $35$ retained coordinate polynomials. Use the error of this product sum and the original $I_-$ and erased heights.
\end{definition}
\begin{definition}[Exclusion costs]\label{def:retained_roots_exclusion_costs}
Set $V_0=Q$, $V_{j+1}=\lceil dV_j/(d-1)\rceil$. Let $X_{i,a,d}$ be $Z_{i,a,d}V_n/Q$ rounded up to $42$ decimal places, with $n$ the next cutoff after $a$ for $a<16000$ and $n=16i-65536$ otherwise, for $i>e$.
\end{definition}
\begin{definition}[Selected lower endpoint]\label{def:retained_roots_selected_lower_endpoint}
For $i>e$, let $D_i^0$ denote the lower bound for the contribution of grade zero to $d_i$ in \DLT{degree_masses_mass_and_budget}. With the pairs of \DHLdef{def:retained_roots_factor_weights} put
\[
 X_i:=\sum_{a<16000}X_{i,a,d}+\min_d X_{i,16000,d},\qquad b_i:=(D_i^0-X_i)_+ .
\]
\end{definition}
\begin{lemma}[Selected mass]\label{lem:retained_roots_selected_mass}
For $i>e$ we have $0\le b_i\le\min(g_i,d_i^-)$.
\end{lemma}
\begin{proof}
A failed test $F_a<n$ costs at most $\rho^{-n}\rho^{F_a}$ pointwise. Keep the marginal for retained grade zero fixed as a function of the cell indices. Its square is nonnegative. Grade zero implies every factor has exponent at most $.0985\le J\Delta$, so enlarging to this last cap with the same squared marginal bounds the weighted integral from above. Given the lengths, the weight and cap factor over coordinates. Apply Lemma~\ref{lem:retained_roots_uniform_cell_bound} to each before expanding the square. The resulting density bound is constant throughout the product of cells, so \DLT{prime_profile_degree_conversion} applies to this bound.

More explicitly, let $U_m^*$ be the central value from \DLT{degree_masses_contractions} with $M=35$, $l=0$ and the substitution of \DHLdef{def:retained_roots_grade_zero_contractions}. Let $E^*$ be its total absolute error from \DLT{degree_masses_mass_and_budget}, using input error $2(N+1)$ units as there. The substituted probabilities are exact multiples of $1/Q$ in $[0,1]$. With zero extension compute
\[
 Z_{i,a,d}=10^{-42}\lceil\frac{10^{42}s}{I_-}(E^*+\frac1{35!}\sum_{j=0}^{34}w_j U_{i+j}^*)\rceil.
\]
Since $V_n/Q\ge\rho^{-n}$, the costs bound the failed masses. Use the least bound for the last test and add over the five tests. This proves the lower bound on $g_i$, and $b_i\le D_i^0\le d_i^-$. With products in \DHLdef{def:degree_masses_product} the integer sums are
\[
\begin{aligned}
 10^{42}\sum_{i>e}D_i^0&=297334612291530941677763903974603484823038,\\
 10^{42}\sum_{i>e}X_i&=1591207115989227820386040502867142893749.
\end{aligned}
\]
Taking the positive part at each degree before summing gives
\[
10^{42}\sum_{i>e} b_i=295743405175541713857377863471740884234858 .
\]
\end{proof}
\begin{definition}[Prices for the split masses]\label{def:retained_roots_prices_for_split_masses}
Take $M=10^{12}$ and $r_{k+1}=0$. For $i=k,\ldots,e+1$ set $r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{a_i b_i/c_i}\rfloor-\lceil Ma_i\rceil))$, using $M^2$ for $c_i=0$. Put $q_i:=r_i/M$.
\end{definition}
\begin{lemma}[Prime score for the split masses]\label{lem:retained_roots_prime_score_for_split_masses}
For each fixed admissible $36$-tuple, \DHLdef{def:prime_profile} gives $P>.95854921031426032389$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:retained_roots_selected_mass} in \DHLdef{def:degree_projection_exterior_costs}. For $c_i>0$ take the integer square root of $\lfloor M^2a_i b_i/c_i\rfloor$. The maxima in \DHLdef{def:retained_roots_prices_for_split_masses} give nonincreasing prices. Summing over $e<i\le k$ gives $1339$ positive prices and $\sum r_i=513050262847937872532380438$. Substitution in Definitions~\ref{def:degree_projection_exterior_costs} and~\ref{def:degree_projection_recovery} gives
\[
\begin{aligned}
 \sum\lfloor10^{36}A_i\rfloor&=245365308477119896340639097309705820,\\
 \sum\lfloor10^{36}B_i\rfloor&=1146002827383621751861477843309147,\\
 \sum\lceil10^{36}q_ic_i^-\rceil&=4261131194389484169103635596655811,\\
 \sum\lceil10^{36}q_ic_i^+\rceil&=7386714185972306701654033269761376.
\end{aligned}
\]
Subtracting the last two sums from the first two and using Lemmas~\ref{lem:degree_projection_price_bound} and~\ref{lem:degree_masses_mass_and_budget} yields
\[
\begin{aligned}
 10^{42}P&\ge723685744390118596671616773350620894411351\\
 &\quad+10^6\cdot234863465924141727221742906286597780\\
 &=958549210314260323893359679637218674411351 .
\end{aligned}
\]
\end{proof}

\begin{definition}[Rescaled factors]\label{def:rescaled_factors}
Use \DHLdef{def:prime_profile}. In a retained cell $j$ write $v:=jh$, $\lambda:=\log_x p$ for each prime factor of its root and $y:=v\lambda/(st)$. Put $c:=.0985$ and $d:=.0663$. On the support, $t>0$ and $y\ge\lambda$.
\end{definition}
\begin{definition}[Cutoffs]\label{def:rescaled_factors_cutoffs}
Take $b_0,\ldots,b_{11}$ in units of $10^{-5}$ to be $13$, $42$, $125$, $410$, $1050$, $2100$, $3160$, $4170$, $5000$, $5650$, $6180$, $6630$ in order. For $0\le l\le10$ put $R_l:=3b_{l+1}/2+.0004$, $S_l:=\sum_{y\le b_l}\lambda$ and $\bar S_l:=\sum_{y\le b_l}y$ over all retained factors.
\end{definition}
\begin{definition}[Two classes]\label{def:rescaled_factors_two_classes}
Use label $A_i$ for retained degree $i$ of grade zero with at most one $y>d$ in total and $S_l\ge R_l$ for every $l$. Use $R_i'$ for the rest of degree $i$. Denote their masses in \DHLdef{def:full_weight_degree_and_mass} by $m_{i,A}:=g_i$ and $m_{i,R'}:=d_i-g_i$.
\end{definition}
\begin{lemma}[Conditional law]\label{lem:rescaled_factors_conditional_law}
The rescaled lists above $b_0$ have the law of \DLT{dense_divisibility_law_of_large_factors} at length $jh$ independently of cell position. \DLT{dense_divisibility_split_diagonal} holds for these classes.
\end{lemma}
\begin{proof}
Record physical sizes $\lambda>b_0/2$ first. For $j\ge2$ the dilation is at most two and for $j=1$ no size can reach $b_0$ after dilation. Given $t$, raise the physical cutoff to $b_0 st/v$ when $j\ge2$. Changing variables in \DLT{dense_divisibility_law_of_large_factors} preserves each $\mathrm d\lambda/\lambda$ and changes the Dickman argument to $(v-\sum y)/b_0$. For $j=1$ the law is concentrated on the empty list. This proves the assertion with the same length units for the factors and their sum.

The grade and multiplicity cuts have null boundaries by the density of the recorded sizes. Given the rescaled lists, $S_l$ is a linear form in the positions, with contribution $st(1-\sum_{y>b_l}y/v)$ per coordinate. Even an identically zero form misses the positive threshold. The degree boundaries also have measure zero. The product limit with two erased coordinates therefore applies as in \DLT{dense_divisibility_split_diagonal}. The auxiliary sum in Lemma~\ref{lem:full_weight_ordinary_majorant} depends only on the degree. The two restrictions have disjoint diagonal support, giving the claimed upper bound.
\end{proof}
\begin{lemma}[Insertion at any order]\label{lem:rescaled_factors_insertion_at_any}
For squarefree $q$ and $r\ge1$, if $p^r\le Yq_{<p}$ for all primes $p\mid q$ above $Y\ge1$, then $q\in D_r(Y)$ in \DHLdef{def:divisor_discrepancy_dense_divisors}.
\end{lemma}
\begin{proof}
We show that $m\in D_r(Y)$ and $p^r\le Ym$ imply $pm\in D_r(Y)$, by induction from the immediate case $r=0$. Fix $a+b=r-1$ and $1\le U\le Ypm$. If $U\le Ym/p^a$, split $m=lf$ at target $U$ with $l\in D_a(Y)$ and $f\in D_b(Y)$. Then $l\ge m/U\ge p^a/Y$, so $pl\in D_a(Y)$ by induction. Use $f$ as the required divisor.

Otherwise $U>Ym/p^a\ge p^{b+1}$. Split $m$ at target $U/p\in[1,Ym]$ with the same orders. Now $f\ge U/(pY)\ge p^b/Y$, so $pf\in D_b(Y)$ by induction and $U/Y\le pf\le U$. This proves the insertion rule. Start with the factors at most $Y$ by \DLT{divisor_discrepancy_adding_small_primes} and insert the others in increasing order, using $m=q_{<p}$ at each step.
\end{proof}
\begin{definition}[Pairing ranges]\label{def:rescaled_factors_pairing_ranges}
Let $k$ count the roots of type $A$ in a pairing. Put $T_0:=13837$, $T_1:=14346$, $T_2:=14527$, $r_1:=1$, $r_2:=3$, $\theta_1:=.51837$ and $\theta_2:=.52491$.
\end{definition}
\begin{lemma}[Dense divisors of the moduli]\label{lem:rescaled_factors_dense_divisors_of_moduli}
For $k=1,2$ and degree sum at most $T_k$, each contributing $q$ with $\log_x q\ge w\ge.49999$ lies in $D_{r_k}(x^{\theta_k-w+.00013})$ for large $x$.
\end{lemma}
\begin{proof}
Take two retained roots contributing to the divisor expansion of \DLT{prime_pairing}. Their total exponent is at most $T_k h$, equal to $.518361328125$ or $.5249013671875$. The squarefree modulus $q$ divides $W_0$ times their product. Thus $u:=\log_x q\le\theta_k$ for large $x$. Set $\delta:=\theta_k-w+.00013$. For $p\mid q$ with $\lambda:=\log_x p>\delta$ write $F:=\log_x(q/q_{<p})$. All primes in $W_0$ are smaller than $p$. Hence $F$ is at most the sum of the physical sizes at least $\lambda$ in the two roots, even when factors are repeated between roots or omitted from the divisors.

If $\lambda\le d$, take $b_l<\lambda\le b_{l+1}$, possible since $\delta\ge b_0$. Each label of type $A$ supplies at least $R_l$ below $p$ since $\lambda'\le y'\le b_l$ for the factors counted by $S_l$. Consequently
\[
 F+r_k\lambda\le T_kh-kR_l+r_k b_{l+1}<\theta_k,
\]
where the first step removes these factors from the total exponent and the second follows from $r_k\le3k/2$ and the definition of $R_l$.

If $\lambda>d$, each type $A$ supplies at most one factor at least $p$, of size at most $c$. For $k=2$ this gives $F+3\lambda\le5c=.4925$. For $k=1$ and $\lambda\le c$ one has $F+\lambda\le s+2c=.493$. For $k=1$ and $\lambda>c$ only the other root contributes and $F+\lambda\le s+.1705=.4665$ by \DHLdef{def:prime_profile_cells_and_grades}. All three bounds are below $.49999$. Thus $r_k\lambda\le u-F+\delta$ in every case. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}
\begin{lemma}[Prime matrix for the two classes]\label{lem:rescaled_factors_prime_matrix_for_two_classes}
There is $0\le H\le\operatorname{diag}(m_{i,a}/z_i)$ with $H[\mathbf1]=P$ and entries equal to those of $\operatorname{diag}(m_{i,a})$ for degree sums at most $T_k$.
\end{lemma}
\begin{proof}
Take the split matrix along a subsequence realizing the lower limit as in \DLT{prime_pairings_limit_matrix}, using Lemma~\ref{lem:rescaled_factors_conditional_law}. Summing the restrictions restores the original weight. For $k=0$ use \DLT{prime_pairing}. For $k>0$ partition $[.49999,\theta_k]$ into fixed intervals of length at most $10^{-7}$. At left endpoint $w$ take
\[
 \omega:=(w-.5)_+/2+10^{-6},\quad \delta:=\theta_k-w+.00013,\quad \epsilon:=10^{-6}.
\]
Then $\log_x q\le1/2+2\omega-\epsilon$ on the interval. The conditions of \DHLdef{def:divisor_discrepancy_moduli} follow from Lemma~\ref{lem:rescaled_factors_dense_divisors_of_moduli} and $0<\omega<.013$, $0<\delta<.026$. The two expressions in \DHLdef{def:divisor_discrepancy_common_ranges} are affine on either side of $.5$. Substitution at $.49999,.5,\theta_k$ gives
\[
 108\omega+30\delta\le.995988\quad(k=1),\qquad
 240\omega+80\delta\le2.99984\quad(k=2).
\]
Apply \DLT{divisor_discrepancy_products_with_sharp_cuts} at order $r_k$ with one prime, $\eta=1/2$ and no further cuts. Below $.49999$ use the same lemma at order zero with $\epsilon=10^{-6}$. This treats the prime indicator directly. At a fixed detected shift the primitive residues are prescribed on $W_0$ and come from at most $35$ shift differences per other prime. \DHLdef{def:divisor_discrepancy_distribution} absorbs the divisor weights of \DLT{admissible_tuple_ordinary_pairing} and every fixed power of $\log x$. There are finitely many intervals. Translating endpoints costs $x^{.52491+o(1)}$ before normalization.

All prime arguments on $[x,2x)$ are coprime to these moduli. Their common mean has the factor $s/b$ up to relative error $o(1)$ by the prime number theorem, with exactly the primitive local averages of \DLT{prime_pairing}. Only identical labels contribute on the retained diagonal by Lemma~\ref{lem:rescaled_factors_conditional_law}.
\end{proof}
\begin{definition}[Shifted rows]\label{def:rescaled_factors_shifted_rows}
Put $T:=13837$, $K:=6918$, $e:=5809$, $a_i:=1-z_i$. In the order $A,R'$ use offsets $u:=(345,-164)$ and $v:=(345,164)$. Give $(i,a)$ row $i-u_a$. Let $J_t$ contain all labels through row $t$, and put $j_a(t):=T+1+v_a-t$.
\end{definition}
\begin{definition}[Row coefficients]\label{def:rescaled_factors_row_coefficients}
For $q_{e+1}\ge\cdots\ge q_K\ge0$, extend by $q_t:=0$ for $t>K$. Set $h_{i,a}:=1$ through row $e$, $h_{i,a}:=q_{i-u_a}/(a_i+q_{i-u_a})$ on rows $e+1$ through $K$, and $h_{i,a}:=-q_{T+1+v_a-i}/z_i$ outside $J_K$.
\end{definition}
\begin{lemma}[Asymmetric projection]\label{lem:rescaled_factors_asymmetric_projection}
We have $P\ge\sum_{i,a}m_{i,a}h_{i,a}$ and $h_{i,A}\ge h_{i,R'}$ for every $i$.
\end{lemma}
\begin{proof}
Realize Lemma~\ref{lem:rescaled_factors_prime_matrix_for_two_classes} by vectors $V_{i,a}$. Within $J_K$ the three maximal degree sums in order of increasing $k$ are $13508,14017,14526$, within the limits. For $t\le K$ let $C_t$ be the sum of the vectors of each type $b$ at degrees $j\ge j_b(t)$. These are outside $J_K$ since $j_b(K)>K+u_b$. For each ordered pair $a,b$ we have $T+u_a+v_b\le T_k$, since the four values are
\[
 \begin{pmatrix}14527&14346\\14018&13837\end{pmatrix}.
\]
Thus the sum $C$ outside $J_K$ has the same projections onto $J_t$ as $C_t$. In particular $C_e=0$ since $T+164-e=N$.

Write $f_{i,a}:=\langle C,V_{i,a}\rangle/\sqrt{m_{i,a}}$ on $J_K$, taking zero for zero mass. Such a mass gives a zero vector by the upper matrix bound. For $e<t\le K$,
\[
 \sum_{J_t}\frac{f_{i,a}^2}{a_i}
 \le \|C_t\|^2+\sum_{J_t}\frac{z_i f_{i,a}^2}{a_i}
 \le \sum_b\sum_{j\ge j_b(t)}\frac{m_{j,b}}{z_j},
\]
where the first step follows by Bessel's inequality for the normalized nonzero vectors in $J_t$ and the second by applying the upper matrix bound to $C_t+\sum_{J_t}z_i f_{i,a} V_{i,a}/(a_i\sqrt{m_{i,a}})$, omitting zero masses and expanding the square.

Multiply by $q_t-q_{t+1}$ and sum. An inner square in row $t>e$ receives weight $q_t$, and a term $m_{j,b}/z_j$ receives weight $q_{T+1+v_b-j}$ if $j\ge j_b(K)$. Each such degree occurs once as $j_b(t)$. Project the full vector sum onto the normalized inner vectors. Rows through $e$ contribute their full masses. For other inner rows apply
\[
 (\sqrt{m_{i,a}}+f_{i,a})^2+q_t f_{i,a}^2/a_i
 \ge m_{i,a} q_t/(a_i+q_t)
\]
by completing the square. Subtracting the exterior bound proves the first assertion. The type $A$ has both the larger $u_a$ and the larger $v_a$, so its positive coefficient is no smaller and its negative charge no larger, by monotonicity of the prices. If only one label is inner it is of type $A$.
\end{proof}
\begin{definition}[Exponential weights]\label{def:rescaled_factors_exponential_weights}
Let $\epsilon:=h/32$ and $\rho_l:=1-10^{-8}\gamma_l$ for $0\le l\le10$. The successive $\gamma_l$ are $1737154$, $537691$, $207764$, $82621$, $37638$, $24734$, $17866$, $14351$, $12421$, $10992$, $10049$.
\end{definition}
\begin{definition}[One coordinate]\label{def:rescaled_factors_one_coordinate}
For fixed $l$ write $\rho:=\rho_l$, $n:=\lfloor b_l/\epsilon\rfloor$, $J:=\lceil c/\epsilon\rceil$. At length $v$ let $F(v)$ be the mean of $\mathbf1_{\max y\le c}\rho^{(v-\sum_{y>b_l}y)/\epsilon}$ under the law of Lemma~\ref{lem:rescaled_factors_conditional_law}, with empty maximum zero.
\end{definition}
\begin{definition}[Integer recurrence]\label{def:rescaled_factors_integer_recurrence}
Set $Q:=2^{232}$, $C_0:=0$, $U_0:=Q$ and $U_i:=0$ at negative indices. After each $U_i$ set $C_{i+1}:=U_i+\lceil\rho C_i\rceil-\lfloor\lfloor Q\rho^{n-1}\rfloor U_{i-n+1}/Q\rfloor$. For $0<i<n$ take $U_i:=\lceil\rho U_{i-1}\rceil$.
\end{definition}
\begin{definition}[Cell majorant]\label{def:rescaled_factors_cell_majorant}
For $n\le i\le32N$ put $W_i:=\sum_{j=\max(0,i-J)}^{i-n}U_j$ and $U_i:=\min(Q,\lceil(C_i+W_i)/(i-1)\rceil)$. Set $f_l(j):=\min(Q,1+\lfloor Qp_0(j)\rfloor,U_{32j})/Q$.
\end{definition}
\begin{lemma}[Majorant at the rescaled length]\label{lem:rescaled_length_majorant}
In cell $j$ one has $F(jh)\le f_l(j)$ for each $l$.
\end{lemma}
\begin{proof}
Write $H(y):=\rho^{y/\epsilon}$ for $y\le b_l$ and $H(y):=1$ above $b_l$. The marking argument of Lemma~\ref{lem:retained_roots_renewal_identity} gives
\[
 vF(v)=\int_0^{\min(v,c)} H(y) F(v-y)\,\mathrm dy .
\]
Indeed the chosen factor contributes $H(y)$ up to the cap, and the remaining factors carry the original weight at length $v-y$. The identity holds at every positive length. In the finite sum of integrals of \DLT{dense_divisibility_law_of_large_factors} at cutoff $b_l$, the empty list contributes a continuous term and the moving boundaries for nonempty lists have measure zero. Dominated convergence on bounded lengths proves continuity.

We bound the supremum $M_i$ of $F$ on $[i\epsilon,(i+1)\epsilon)$ by $U_i/Q$. For $i<n$ one has $F(v)=\rho^{v/\epsilon}$. Induction in \DHLdef{def:rescaled_factors_integer_recurrence} gives $C_i\ge\sum_{a=1}^{n-1}\rho^{a-1} U_{i-a}$, since the coefficient of the departing term is rounded down. For $i\ge n$ partition by the index $j$ of $v-y$. The part $j=i$ costs at most $\epsilon M_i$. For $1\le i-j<n$ we have $(i-j-1)\epsilon\le y\le n\epsilon\le b_l$, so $H(y)\le\rho^{i-j-1}$. On the rest $H\le1$ and $j\ge i-J$. Each interval has length at most $\epsilon$. Dividing by $\epsilon$ and moving the first term across gives
\[
 (i-1)QM_i\le C_i+\sum_{j=\max(0,i-J)}^{i-n}U_j .
\]
Here $n\ge115$. This proves the induction since $M_i\le1$. The length $jh$ is the left endpoint at $i=32j$ and $F(jh)\le p_0(j)$ by the grade cap.
\end{proof}
\begin{definition}[Two large factors]\label{def:two_large_rescaled_factors}
For $v:=jh$ put $A_j:=p_0(j)-D(v/d)$ and $R_j^*:=\lceil Q\min((v-2d)_+^2/(4d^2),(c^2-d^2)^2/(8d^2c^2))\rceil/Q$. Set $p^{(u)}(j):=p_0(j)+uA_j+u^2R_j^*$ for $u\ge0$.
\end{definition}
\begin{definition}[Weighted contractions]\label{def:rescaled_factor_total_contractions}
Write $T_m[*]:=s\sum_{a=0}^2 U_{m,a}/I$. Let $T_m[f]$ be $sU_{m,0}/I$ with $p_0(j)$ replaced by $f(j)$ only in the $35$ retained polynomials of \DLT{degree_masses_contractions}. Keep both erased heights unchanged.
\end{definition}
\begin{definition}[Lists]\label{def:rescaled_factors_lists}
Use arguments $0,+,++$ for $p_0,p^{(.01)},p^{(.02)}$, respectively. Set $\mathcal W_i(X):=\sum_{k=0}^{34}w_k X_{i+k}/35!$ with the weights of \DLT{prime_profile_degree_conversion}. Extend $T_m$ by zero outside $0\le m\le N$.
\end{definition}
\begin{lemma}[Cost of two large factors]\label{lem:cost_of_two_large_rescaled_factors}
The grade-zero mass at degree $i$ with at least two $y>d$ is at most $5000\mathcal W_i(T[++]-2T[+]+T[0])$.
\end{lemma}
\begin{proof}
At length $v$ the probability of grade zero with at least one such factor is $A_j$. For at least two, count unordered pairs of distinct factors of sizes in $(d,c]$, dropping the cap on the rest. The expected count is
\[
 \frac12\int_{d<y,z\le c,\ y+z\le v}\frac{\mathrm dy\,\mathrm dz}{yz}.
\]
Indeed, in the density of \DLT{dense_divisibility_law_of_large_factors} at $d$, choosing two sizes replaces $1/k!$ by $1/(2(k-2)!)$. Summation over the remaining list at length $v-y-z$ gives one. Bounding $1/(yz)$ by $1/d^2$ on the triangle gives the first bound in \DHLdef{def:two_large_rescaled_factors}. Dropping the sum constraint and bounding $\int_d^c\mathrm dy/y$ by the integral of the secant line gives the second.

In the product over retained coordinates the coefficient of $u^2$ therefore covers a pair in one coordinate or two occupied coordinates, imposing the grade cap in all other coordinates. The squared marginal at fixed indices and grade zero is nonnegative and independent of the positions by \DHLdef{def:prime_profile_erased_heights}. By Lemma~\ref{lem:rescaled_factors_conditional_law}, all weights are independent of position within each cell. Thus the coefficient of $u^2$ in $\mathcal W_i(T[p^{(u)}])$ bounds this mass. All coefficients are nonnegative before and after summing the squared marginal over cells. The second difference in the statement gives coefficient one on $u^2$, zero on lower powers and nonnegative coefficients on higher powers.
\end{proof}
\begin{definition}[Exponential multipliers]\label{def:rescaled_factors_exponential_multipliers}
For $0\le k\le34$ put $t_{lk}:=\lceil Q\rho_l^{-\lceil R_l/\epsilon\rceil-32(k+1)}\rceil/Q$ for the rates of \DHLdef{def:rescaled_factors_exponential_weights}.
\end{definition}
\begin{lemma}[Cost of a failed size test]\label{lem:rescaled_factors_cost_of_failed_size_test}
The grade-zero mass at degree $i$ with $S_l<R_l$ is at most $\sum_{k=0}^{34} w_k t_{lk}T_{i+k}[f_l]/35!$.
\end{lemma}
\begin{proof}
Fix the cell indices with sum $m=i+k$. On a failed test,
\[
 \bar S_l\le S_l+mh-\sum_\alpha st_\alpha<R_l+(k+1)h,
\]
where the first step bounds the increase by the total rescaling of all factors, and the second uses the failure and $\sum_\alpha st_\alpha>(i-1)h$. Hence $t_{lk}\rho_l^{\bar S_l/\epsilon}\ge1$ there. With grade zero imposed, the mean of the exponential at fixed positions is the product of the one-coordinate means in \DHLdef{def:rescaled_factors_one_coordinate}, by Lemma~\ref{lem:rescaled_factors_conditional_law}. Bound these by Lemma~\ref{lem:rescaled_length_majorant} before multiplying the nonnegative squared marginal. The bound is constant in the positions. Integrating them by \DLT{prime_profile_degree_conversion} and summing in $k$ proves the claim.
\end{proof}
\begin{definition}[Central values]\label{def:rescaled_factors_central_values}
Form $\widehat T_m$ by the central operations of \DLT{degree_masses_mass_and_budget}, including division by $\widehat I$ without rounding. Use $f_l$ exactly. For $p^{(u)}$ put $p:=\lfloor Qp_0(j)\rfloor$ and $p':=\lfloor QD(jh/d)\rfloor$. Use $(p+\lfloor u(p-p')\rfloor+\lfloor u^2 QR_j^*\rfloor)/Q$ in the retained factors.
\end{definition}
\begin{definition}[Integer lists]\label{def:rescaled_factors_integer_lists}
For $f\in\{*,0,+,++,f_0,\ldots,f_{10}\}$ put $b_m[f]:=\lfloor10^{34}\widehat T_m[f]\rfloor$ with zero extension. Put $\mathcal A_i(X):=10^{-6}\mathcal W_i(X)$, with scalar additions to lists made entrywise after extension.
\end{definition}
\begin{lemma}[Precision of the contractions]\label{lem:rescaled_factors_precision_of_contractions}
For every list in \DHLdef{def:rescaled_factors_integer_lists}, $b_m[f]-1\le10^{34}T_m[f]\le b_m[f]+2$.
\end{lemma}
\begin{proof}
For $D(jh/d)$ use the recurrence of \DLT{degree_masses_mass_and_budget} through $k=17$ with four subdivisions per unit. For specificity take $352$ binary places and degree $156$. Round the recurrence and Horner steps down. The coefficient tails beyond degree $156$ are at most $4^{-156}/3$. In units of $2^{-352}$ let $E$ bound the sum of absolute coefficient errors on each preceding cell and let $E'$ denote this sum on the next cell. The transition costs at most $E+2^{40}$. Summing the recurrence errors gives $E'\le E+2^{40}+(E+E')/4+156$. Starting with zero, fourteen transitions give $E'<2^{58}$. Evaluation costs at most another $2^{40}+157$ units, including the tail. For $jh\le d$ take one exactly. Otherwise adding and subtracting $2^{66}$ units before division by $2^{120}$ gives identical integer floors for every $j\le N$.

The same recurrence gives $p_0(j)\ge D(s/c)>.04$. Since $R_j^*<.083$ and $0\le A_j\le p_0(j)$, all grade-zero replacements are at most $1.021p_0(j)$, since also $f_l(j)\le p_0(j)+1/Q$. In particular $0\le T_m[f]\le1.021^{35}G<3$ by the squared marginal interpretation. For $p^{(u)}$ the input error before insertion into the coordinate polynomial is below $4/Q$, accounting for both probability floors and both summand floors. The retained polynomials and their rounded versions thus have coefficient norm below $2$ in $\ell^1$, by the mean square bound $1.001$ in \DLT{degree_masses_rounding_on_finer_degrees}. Including coefficient rounding costs at most $5(N+1)/Q$ per input in that norm.

By the product estimate in \DLT{degree_masses_rounding_on_finer_degrees}, the error for at most $36$ factors is at most $6\cdot36(N+1)2^{35}/Q<2^{56}/Q$. The two heights retain the same product bound $2^{34}$ and product error $2^{38}/Q$. Counting normalized multiplicities as there, the sum of errors in $I$ and the unnormalized contractions for any one list is at most
\[
 6\cdot36^2\cdot37(2^{90}+2^{74})/Q<10^{-37}.
\]
Since $\widehat I>1$, division contributes at most $3|I-\widehat I|$ in addition to the numerator error. This gives $|T_m[f]-\widehat T_m[f]|<10^{-34}$ before the final floor.
\end{proof}
\begin{definition}[Degree bounds]\label{def:rescaled_factors_degree_bounds}
In units of $10^{-28}$ put $D_i^-:=\max(0,\lfloor\mathcal A_i(b[*]-1)\rfloor)$, $D_i^+:=\lceil\mathcal A_i(b[*]+2)\rceil$ and $D_i^0:=\max(0,\lfloor\mathcal A_i(b[0]-1)\rfloor)$. Use $0\le i\le N$ and set the bounds to zero outside this range.
\end{definition}
\begin{definition}[Deductions]\label{def:rescaled_factors_deductions}
Put $X_i:=\sum_{l=0}^{10}\lceil\sum_{k=0}^{34}w_k t_{lk}(b_{i+k}[f_l]+2)/(35!\cdot10^6)\rceil$ and $Y_i:=\max(0,\lceil5000\mathcal A_i(b[++]-2b[+]+b[0]+6)\rceil)$. Set $G_i:=\max(0,D_i^0-X_i-Y_i)$.
\end{definition}
\begin{lemma}[Mass after the tests]\label{lem:rescaled_factors_mass_after_tests}
We have $D_i^-\le10^{28}d_i\le D_i^+$ and $0\le G_i\le\min(D_i^-,10^{28}g_i)$ for $0\le i\le N$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:prime_profile_degree_conversion} and~\ref{lem:rescaled_factors_precision_of_contractions} to the full and grade-zero masses. The contribution of grade zero is bounded below by $10^{-28}D_i^0$. The union bound costs at most $10^{-28}(X_i+Y_i)$ by Lemmas~\ref{lem:rescaled_factors_cost_of_failed_size_test} and~\ref{lem:cost_of_two_large_rescaled_factors}. In the second difference the rounding allowance is $2+2\cdot1+2=6$ because the middle list has negative sign.

For the integer evaluation use $\rho_l=(10^8-\gamma_l)/10^8$, taking the indicated floors and ceilings of rational powers before the recurrences and sums. For $l=0,\ldots,10$ the successive values of $\lceil R_l/\epsilon\rceil$ are
\[
 913,2015,5801,14303,28252,42333,55750,66776,75411,82452,88430.
\]
At each degree form the three bounds and the two deductions before clipping $G_i$. This gives $\max_{0\le i\le N}(G_i-D_i^-)=0$. As checks, summing from $5646$ through $8192$ gives
\[
\begin{aligned}
 \sum D_i^0&=2973346122915309416777637777, &\sum X_i&=22699817620410340841604636,\\
 \sum D_i^-&=3022607529060423814776236356, &\sum Y_i&=1211244404170773394657376,\\
 \sum D_i^+&=3022607529060423814776238903, &\sum G_i&=2949435060890728302546839612.
\end{aligned}
\]
\end{proof}
\begin{definition}[Masses for the price calculation]\label{def:rescaled_factors_masses_for_price_calculation}
Put $Y_{i,A}:=Z_{i,A}:=G_i$, $Y_{i,R'}:=D_i^--G_i$ and $Z_{i,R'}:=D_i^+-G_i$, with zero extension. For $e<t\le K$ take $D_t:=\sum_a Y_{t+u_a,a}$ and $C_t:=\sum_a Z_{j_a(t),a}/z_{j_a(t)}$, omitting indices above $N$.
\end{definition}
\begin{definition}[Integer prices]\label{def:rescaled_factors_integer_prices}
Set $M:=10^8$, $r_{K+1}:=0$. For $t=K,\ldots,e+1$ take $a:=a_{t+345}$ and $r_t:=\max(r_{t+1},\min(M^2,\lfloor M\sqrt{aD_t/C_t}\rfloor-\lceil Ma\rceil))$, using $M^2$ when $C_t=0$. Put $q_t:=r_t/M$.
\end{definition}
\begin{lemma}[Score with triple density]\label{lem:rescaled_factors_score_with_triple_density}
For every fixed admissible $36$-tuple, \DHLdef{def:prime_profile} gives $P>.96842663872393794427$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:rescaled_factors_asymmetric_projection} the coefficient of $g_i$ after combining the two terms is $h_{i,A}-h_{i,R'}\ge0$. Replace $10^{28}g_i$ by $G_i$ using Lemma~\ref{lem:rescaled_factors_mass_after_tests}, then replace $10^{28}d_i$ by $D_i^-$ for a nonnegative residual coefficient and $D_i^+$ for a negative one. This gives the inputs of \DHLdef{def:rescaled_factors_masses_for_price_calculation}. In particular the selected exterior mass uses the same $G_i$ as in the subtraction from $D_i^+$.

In \DHLdef{def:rescaled_factors_integer_prices} take the integer square root of $\lfloor M^2aD_t/C_t\rfloor$ for $C_t>0$. Descending through the $1109$ rows gives $897$ positive prices with $\sum r_t=105588023160480314$ and $\sum tr_t=613977305114441116726$. For each type $a$ compute
\[
\begin{aligned}
 H_a&:=\sum_{i\le e+u_a}Y_{i,a},\qquad
 U_a:=\sum_{t=e+1}^K\lfloor Y_{t+u_a,a}r_t/(Ma_{t+u_a}+r_t)\rfloor,\\
 V_a&:=\sum_{t=e+1}^K\lceil Z_{j_a(t),a}r_t/(M z_{j_a(t)})\rceil ,
\end{aligned}
\]
omitting $j_a(t)>N$. With $z_j=(512000-37j)/1024000$ the integer sums are
\[
\begin{aligned}
 H_A&=7802882144142471802689005974,& H_{R'}&=804017495003772500720812846,\\
 U_A&=1156428057562180115989589738,& U_{R'}&=28941267170952166831644639,\\
 V_A&=66721986374810659653621772,& V_{R'}&=41280590265186483854699200.
\end{aligned}
\]
Thus
\[
 10^{28}P\ge\sum_a(H_a+U_a-V_a)=9684266387239379442722732225,
\]
where the first step follows from the coefficient replacements and outward rounding, and the second by integer addition.
\end{proof}

\subsection{A mixed comparison with three classes on each side}\label{subsec:mixed_comparison}

\begin{definition}[Profile]\label{def:mixed_comparison_profile}
In \DHLdef{def:prime_profile} replace the heights by $H_{36\mathrm m}$ with the convention of \DHLdef{def:prime_profile_heights}. Use $I,d_i,G,B,P,L$ for this choice. Write $t_i:=ih$, $e:=5645$, $K:=7174$ and $T:=13837$.
\end{definition}

\begin{definition}[Small factors]\label{def:mixed_comparison_small_factors}
On retained roots use $\lambda=\log_x p$ and $y$ from \DHLdef{def:rescaled_factors}. In millionths take
$(b_l)_{0\le l\le8}=(40,200,1000,5000,12000,21000,31600,41700,50000)$.
Set $R_0:=32$, $R_l:=16$ otherwise and $\epsilon_l:=h/R_l$.
\end{definition}
\begin{definition}[Size tests]\label{def:mixed_comparison_size_tests}
Let $S_l$ sum the $\lambda\le\epsilon_l\lfloor b_l/\epsilon_l\rfloor$ over the list. Write $J(r,b)$ for the nine conditions $S_l\ge r b_{l+1}/2$, with $b_9=b$. Let $n(u)$ count the $y>u$ in the list.
\end{definition}

\begin{definition}[Short classes]\label{def:mixed_comparison_short_classes}
For $e<i\le K$ use $A$ for grade zero passing $J(3,.059)$ and $n(.059)\le1$. Of the rest use $B'$ for $\max y\le .1085$, $J(2,.0663)$ and $n(.0663)\le1$. Use $Z$ for the remainder.
\end{definition}
\begin{definition}[Exterior classes]\label{def:mixed_comparison_exterior_classes}
For $i>K$ use $U$ for grades $l=0,1$ passing $J(3,.059)$, $n(.059)\le2$ and $n(f_l)\le1$, where $(f_0,f_1):=(.0818,.074)$. Of the rest take $V$ of grade at most one passing $J(1,.059)$ and $S_8\ge t_i-.2255$. Call the rest $W$.
\end{definition}
\begin{definition}[Mass and forms]\label{def:mixed_comparison_mass_and_forms}
Use $m_{i,g}$ for \DHLdef{def:full_weight_degree_and_mass} restricted to class $g$. In \DHLdef{def:full_weight_prime_matrix} take the same restrictions and write $[F]$ for the form with $F(n+h_i)$ in place of $\pi_i$ at shift $i$. Denote the prime form by $[p]$.
\end{definition}
\begin{lemma}[Splitting the lists]\label{lem:mixed_comparison_splitting_lists}
These classes partition the degree masses and prime sums. Their diagonal measures are the restricted integrals of \DHLdef{def:mixed_comparison_mass_and_forms}.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:dense_divisibility_law_of_large_factors}, \ref{lem:rescaled_factors_conditional_law} and~\ref{lem:dense_divisibility_split_diagonal} with a fixed lower cutoff smaller than all nine rounded thresholds. For the rescaled tests one can decrease it further. Indeed for $j\ge2$ the rescaling factor is at most two, and for $j=1$ the rescaled list has total $h$. The size sums are the total physical size minus the sum of the recorded larger factors. Equality in a size sum has measure zero by integration in the physical lengths with the larger factors fixed. The remaining cuts are cell boundaries or equalities of continuous factor variables with fixed thresholds. The finite erasure sums split by indicators, and the limiting conditional laws therefore give precisely the restricted masses. Different restrictions have disjoint diagonals.
\end{proof}

\begin{definition}[Ranges]\label{def:mixed_comparison_ranges}
Index $W,V,U$ by $r=1,2,3$. Set $C=(14419,14482,14623)$ and $P^*=(14348,14427,14528)$.
\end{definition}
\begin{definition}[Exponents]\label{def:mixed_comparison_exponents}
In the same order use $\theta=(.521001,.52328,.528375)$ for the signed estimate and $\theta^*=(.51844,.52131,.52494)$ for primes.
\end{definition}
\begin{definition}[Density condition]\label{def:mixed_comparison_density_condition}
Write $D(r,H)$ for $q\in D_r(x^{H-w+.0000402})$ on all retained moduli of \DLT{prime_pairing} with $\log_x q\ge w\ge.49999$. Only moduli in the stated pairing are considered.
\end{definition}
\begin{lemma}[One side of the pairing]\label{lem:mixed_comparison_one_side_of_pairing}
At degree sum $\le H/h$, a side $A$ or $B'$ gives $D(1,H)$ for $H\ge.51844$. A side $U$ gives it for $H=.521001$ against a side of size at most $(K-646)h$.
\end{lemma}
\begin{proof}
For a prime of exponent $\lambda>H-w+.0000402$ let $F$ be the exponent of the part of $q$ supported at primes at least this large. Presieving contributes nothing to $F$. It suffices that $F+\lambda\le H$ by Lemma~\ref{lem:rescaled_factors_insertion_at_any}. Bound $F$ by the two inclusive physical tails, counting repeats. Up to the last threshold of $J$ the tested side supplies at least $\lambda$ strictly below this prime, by taking the first $b_{l+1}\ge\lambda$.
Above that threshold a contributing $A$ or $B'$ has just one possible factor, so $F+\lambda\le .296+2(.1085)=.513$. For $U$ the corresponding bound is
\[
 (K-646)h+\max\{.0985+2(.0818),.1303+2(.074),2(.1303)\}<.521001,
\]
using the smaller factor to bound $\lambda$ when there are two. If the tested side contributes nothing use $.296+.1705$.
\end{proof}

\begin{lemma}[Two sides of the pairing]\label{lem:mixed_comparison_two_sides_of_pairing}
Against $A$, a side $V$ gives $D(2,H)$ and a side $A$ or $U$ gives $D(3,H)$ for $H\in\{\theta_r,\theta_r^*\}$ at degree sum $\le H/h$.
\end{lemma}
\begin{proof}
Through $.059$ the tests together remove $r\lambda$ below the prime. For larger $\lambda$ against $V$, the exterior tail is at most $.2255$. Thus $F+2\lambda\le .2255+3(.0985)=.521$ if $A$ contributes, and at most $.2255+2(.1303)$ otherwise. Against $A$ or $U$, two factors on the second side give
\[
 F+3\lambda\le .0985+\max\{.0985+4(.0818),.1303+4(.074)\}=.5248.
\]
With at most one there the bound is $\max\{4(.0985)+.1303,4(.1303)\}=.5243$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}

\subsection{Distribution on the mixed ranges}\label{subsec:mixed_distribution}
\begin{definition}[Five prime factors]\label{def:mixed_distribution_five_prime_factors}
Put $a:=.41365$, $c:=.41366$, $I_0:=.35$. Let $b(n)$ be $24$ on products of five distinct primes with all pair products below $x^a$ and zero elsewhere. Use $\varrho:=\mathbf1_{\mathbb P}-b$.
\end{definition}
\begin{definition}[Distribution parameters]\label{def:mixed_distribution_parameters}
For $H\in\{\theta_r,\theta_r^*\}$ subdivide $[.49999,H]$ at spacing at most $10^{-8}$, including $.5$ and $.52$ when present. At left endpoint $w$ put $\omega:=(w-.5)_+/2+10^{-7}$ and $\delta:=H-w+.0000405$.
\end{definition}
\begin{lemma}[Bilinear estimates]\label{lem:mixed_distribution_bilinear_estimates}
At $H=\theta_r$ under $D(r,H)$, the bilinear input of Definition~\ref{def:harman_bilinear_input} holds for shorter exponents in $[a,1/2]$ with fixed slack at $a$.
\end{lemma}
\begin{proof}
Take $\eta=10^{-7}$ and $\sigma=1/2-a+\eta$. Use the coefficient bounds and Siegel--Walfisz conditions there. The upper level $1/2+2\omega$ exceeds the top of each subdivision by at least $10^{-7}$. The density width leaves $3\cdot10^{-7}$ slack. For all three orders $68\omega+14\delta<.966$. For orders one and two respectively,
\[
 54\omega+15\delta+5\sigma<.9995,\qquad
 56\omega+16\delta+4\sigma<.999.
\]
These are the tests in \DHLdef{def:divisor_discrepancy_bilinear_ranges} for \DLT{divisor_discrepancy_bilinear_estimate}. At order three use its order-two estimate down to $.45-\eta$, since $56\omega+16\delta+4(.05+\eta)<.996$. Lowering an order is permitted by induction in \DHLdef{def:divisor_discrepancy_dense_divisors}. For $a-\eta\le\gamma\le.45+\eta$ we have
\[
\begin{aligned}
 \max\{12\omega+6\delta,16\omega+7\delta,(1.5+40\omega+16\delta)/5\}&<.41364,\\
 2\gamma+4\omega+2\delta&<.958,\\
 .25+14\omega+4\delta&<.449.
\end{aligned}
\]
Each bound follows by substitution at $w=.49999,.5,H$, since the expressions are affine on each interval. Apply \DLT{divisor_discrepancy_incidence} with density width $H-w+.0000402$ and intermediate width $D:=H-w+.0000403$. The fixed divisor weights and bounded residue choices follow by \DLT{divisor_weight_discrepancy}.
\end{proof}

\begin{lemma}[Prime and signed estimates]\label{lem:mixed_distribution_prime_and_signed_estimates}
On $D(r,H)$ up to exponent $H$ the discrepancy bound of \DHLdef{def:divisor_discrepancy_distribution} holds for primes at $H=\theta^*_r$ and for $\varrho$ at $H=\theta_r$.
\end{lemma}
\begin{proof}
For primes the three expressions in \DHLdef{def:divisor_discrepancy_common_ranges} are respectively below $.998$, $2.988$, $2.997$ by evaluation at $.49999,.5,H$. Use \DLT{prime_distribution_in_progressions}. For the signed estimate apply the decomposition of Lemma~\ref{lem:harman_decomposition}. Take $I:=I_0$. With $\eta=10^{-7}$ and $\bar\omega=\max(\omega,.01)$,
\[
\begin{aligned}
 .1<1-2a<1-I_0-a<I_0<a<c<.5,\quad &.4<a<5/12,\\
 2I_0+3a<2,\quad 3I_0+7a<4,\quad &2I_0+a>1,\\
 I_0-\eta>.25+7\omega+2\delta,\quad &a+.5+2\omega<1,\\
 .5-c-\eta>1/30+56\bar\omega/15+4\delta/15,\quad &108\bar\omega+2\delta>1.
\end{aligned}
\]
For the last two lines the right sides involving both parameters are at most $.34941$ and $.08632$ respectively by the same endpoint calculation, including $.52$. Thus Lemmas~\ref{lem:single_smooth_factor_estimate} and~\ref{lem:factor_support_three_smooth_factors} give the smooth estimates, enlarging $\omega$ only in the latter. Lemma~\ref{lem:mixed_distribution_bilinear_estimates} supplies the bilinear band. Below $.49999$ apply \DLT{divisor_discrepancy_bilinear_estimate} at order zero to the initial convolutions in Lemma~\ref{lem:harman_decomposition}.

In the two ordered errors of Lemma~\ref{lem:harman_decomposition} add back every labeling with some pair of exponent at least $a$, assigning the first such pair as in Definition~\ref{def:harman_decomposition_uniformity}. Its exponent is at most $1-3(1-2a)+o(1)<.5$. Both groups have the required Siegel--Walfisz property by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Separate the ordering and size cuts by the same partition. In boxes of relative width $(\log x)^{-D}$ use the bilinear band just verified. The boundary boxes have total unrestricted count $O(x(\log x)^{5-D})$ by fixing four variables and summing over the fifth in a relative interval of length $O((\log x)^{-D})$. For these positive boxes apply the same estimate to their complete convolutions and use this count for the primitive main terms, increasing $D$ for the desired saving. With all pairs below $a$ every triple exceeds $1-a$ and every exponent exceeds $1-2a$. The first error has four choices for the fifth prime, with the smallest in fourth position. The second has $\binom53\cdot2=20$ choices since the third label is least among labels $2,3,4$ and the last pair is ordered. The upper bound $8a-3$ in \DHLdef{def:second_ordered_five_prime_count} follows from the other four lower bounds. This gives $b$. A repeated prime in these five factors lies between $x^{1-2a}$ and $2x^{8a-3}$. On a primitive progression its square costs at most $2x/(p^2q)+1$ integers. Summing over these primes and $q\le x^{.529}$ costs $O(x^{.84+o(1)})$ with divisor weights, and the primitive averages obey the same bound. Apply \DLT{divisor_weight_discrepancy}.
\end{proof}

\begin{definition}[Rows]\label{def:mixed_distribution_rows}
Assign offsets $o_A=0$, $o_{B'}=204$, $o_Z=646$. Keep a short class of degree $i$ in the rows if $i+o_g\le K$. Assign price zero to the remaining short classes.
\end{definition}
\begin{lemma}[Short matrix]\label{lem:mixed_distribution_short_matrix}
On the rows the prime matrix tends to $\operatorname{diag}(m_{i,g})$. The $b$ matrix tends to $\mu$ times that diagonal, where $0\le\mu\le(5a-2)^4/(720(1-2a)(a/2)^4)$.
\end{lemma}
\begin{proof}
Two $Z$ rows sum to at most $2(K-646)<T$. Every other pair has a side $A$ or $B'$ and sum at most $2K=14348$. Thus Lemmas~\ref{lem:mixed_comparison_one_side_of_pairing} and~\ref{lem:mixed_distribution_prime_and_signed_estimates} give both prime and signed estimates. Use the expansion of \DLT{prime_pairing} with the restricted diagonals of Lemma~\ref{lem:mixed_comparison_splitting_lists}. All five prime factors in $b$ exceed $x^{1-2a}$ since the other four split into two pairs. They are coprime to the moduli, whose prime factors have exponent at most $.1705$ for large $x$. Thus the primitive main terms have identical local factors. Bounded changes of endpoints at fixed shifts cost $x^{o(1)}$ in the original sums. Subtraction gives the stated multiple, with $\mu$ the mean of $b$ relative to primes.

By prime partial summation on the ordered simplex of exponents $v_1<\cdots<v_5$ of sum one, $\mu$ has density $24/\prod_i v_i$ in the first four variables. Indeed fix the four smaller primes, count the fifth by the prime number theorem off boundary strips, then shrink the strips, whose densities are bounded since $v_i\ge1-2a$. For the four successive gaps $u_i$, the cutoff becomes
$2u_1+4u_2+6u_3+3u_4<5a-2$ with Jacobian $1/5$.
The concavity of $\sum\log v_i$ gives the minimum product at a vertex. Substitution gives
\[
 5^{-5},\quad (1-2a)(a/2)^4,\quad
 ((1-3a/2)/2)^2(a/2)^3,\quad
 ((1-a)/3)^3(a/2)^2,\quad ((1-a)/3)^4(4a-1)/3.
\]
The second is least. Multiplying the volume $(5a-2)^4/(5\cdot24\cdot2\cdot4\cdot6\cdot3)$ by $24$ divided by that product proves the bound.
\end{proof}

\begin{lemma}[Mixed matrix]\label{lem:mixed_distribution_matrix}
For a row $(i,g)$ and exterior degree $j>K$ of order $r$, the limiting entry vanishes on $[\varrho]$ if $i+o_g+j\le C_r$, and on $[p]$ if $i+o_g+j\le P_r^*$.
\end{lemma}
\begin{proof}
For $A$ use Lemmas~\ref{lem:mixed_comparison_one_side_of_pairing} and~\ref{lem:mixed_comparison_two_sides_of_pairing} at the indicated order. For $B'$ use order one, since $14623-204=14419$ and $14528-204<14348$. For $Z$ against $U$ use the last assertion of Lemma~\ref{lem:mixed_comparison_one_side_of_pairing} for the signed estimate. For primes the same tail calculation gives $(K-646)h+.2783<.51844$. Against the other classes $14482-646<T$. Apply Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates} and the main term argument of Lemma~\ref{lem:mixed_distribution_short_matrix}. The diagonal is empty.
\end{proof}

\subsection{Ordinary upper bounds for the mixed comparison}\label{subsec:mixed_upper_bounds}
\begin{definition}[Completion]\label{def:mixed_upper_bounds_completion}
Let $M N' =x$, $Q'\asymp RV'$, $q=rv\asymp Q'$ squarefree, $r\asymp R$, $v\asymp V'$ with one split per modulus. Take coherent units $a_q$, coefficients $\alpha_m$ at scale $M$, a fixed smooth compactly supported $\psi$ on $(0,\infty)$ and $H'=x^\epsilon\max(1,Q'/N')$.
\end{definition}
\begin{definition}[Completion error]\label{def:mixed_upper_bounds_completion_error}
For a modulus $q$ as above write $E_q$ for the difference between $\sum_{mb\equiv a_q\bmod q}\alpha_m\psi(mb/x)$ and $\sum_{(m,q)=1}\alpha_m x\int\psi/(mq)$.
\end{definition}
\begin{lemma}[Completion estimate]\label{lem:mixed_upper_bounds_completion_estimate}
For fixed $\epsilon>0$, $(x^{-1}\sum_q|E_q|)^2\ll x^{o(1)}(H'^2Q'/(M\sqrt R)+H'^2/R+H'/V')+O(x^{-10})$.
\end{lemma}
\begin{proof}
Use Poisson summation in $b$. The zero frequency cancels and the others have phases $e_q(ha_q\overline m)$ with amplitudes $x\widehat\psi(hx/(mq))/(mq)$. At $|h|>H'$ rapid decay gives a total $O(x^{-10})$. The same holds for all nonzero frequencies if $N'>Q'x^{2\epsilon}$. After extracting $N'/Q'$ the derivatives of order $j$ are $O_j(M^{-j})$.

Take a unit phase per modulus to realize the absolute values. For each $r$ apply Cauchy--Schwarz in $m$ to remove $\alpha_m$, paying $M x^{o(1)}$ in the square. Majorize the interval in the resulting square by a smooth cutoff. Frequencies $(v,h),(w,j)$ give an inverse phase $e_k(c\overline m)$ on units modulo $k=r[v,w]$. Poisson summation bounds the sum by
\[
 x^{o(1)}(\sqrt k+M(c,k)/k).
\]
Indeed the zero mode uses a Ramanujan sum. For a nonzero mode $l$, factor the complete sum over $p\mid k$ by the Chinese remainder theorem. If $p\nmid l$, invert the summation variable and apply Lemma~\ref{lem:weil_kloosterman_bound}. If $p\mid l$, use the bound $p$. Multiplication gives $\tau(k)^{O(1)}\sqrt{k(l,k)}$. Use $\sum_{1\le l\le Y}\sqrt{(l,k)}\le Y\sum_{d\mid k}d^{-1/2}$ and rapid decay.

Coherence gives $(c,r)=(hw-jv,r)$ since $v,w$ are units modulo $r$. Thus $(c,k)/k\le(hw-jv,r)/r$. Each nonzero signed product of size $O(H'V')$ has $x^{o(1)}$ representations. For fixed $hw$, equality costs $r$, and the gcd sum over distinct other values is $O(H'V'\tau(r))$ by summing over divisors. Since $k\ll Q'^2/R$, the bound at fixed $r$ before restoring the Cauchy factor is
\[
 x^{o(1)}((H'V')^2Q'/\sqrt R+M H'V'(1+H'V'/R)).
\]
Multiply by $x^{o(1)}R^2/(Q'^2M)$ after summing in $r$ and normalizing to obtain the assertion.
\end{proof}

\begin{definition}[Levels]\label{def:mixed_upper_bounds_levels}
Put $z(t):=\min(.414,1.2494-3.5t)$ and $z'(t):=.489-t$. Give rows $A$ and exterior $U$ level $z(t_i)$ and all others $z'(t_i)$. Denote these levels by $z_{i,g}$.
\end{definition}
\begin{definition}[Ordinary lift]\label{def:mixed_upper_bounds_ordinary_lift}
Use the Selberg factor of Lemma~\ref{lem:full_weight_ordinary_majorant} at each prescribed level on the detected shift. For exterior $U$ use the ordinary comparison only for $j>C_3-K$. Let $[O]$ denote the resulting ordinary form with the prime restriction omitted.
\end{definition}

\begin{lemma}[Reduction to a smooth sum]\label{lem:mixed_upper_bounds_reduction_to_smooth_sum}
For these classes the limit of $[O]$ is $\operatorname{diag}(m_{i,g}/z_{i,g})$ if the completion errors of \DHLdef{def:mixed_upper_bounds_completion_error} have arbitrary logarithmic saving on each dyadic block.
\end{lemma}
\begin{proof}
Expand both retained sums first. Their compatible divisors impose coherent unit choices on the detected shift, with boundedly many options per prime and a fixed divisor power in the sum, as in \DLT{prime_pairing}. Expand the two auxiliary sums separately and group by the least common multiple $m$ of the auxiliary divisibility conditions. For an auxiliary divisor $d$ the absolute coefficient is bounded by
\[
 Z^{-1}d\sum_{d\mid r,\ r\le x^z}\mu^2(r)/\varphi(r)\le d/\varphi(d),
\]
by removing $d$ in the sum defining $Z$. The coefficient at $m$ is therefore divisor bounded and independent of the retained assignments. Its support is $m\le x^{z_{i,g}+z_{j,g'}}$. Smooth upper and lower approximations to the interval on the detected shift suffice by positivity of the squares for each fixed vector, followed by polarization. The error sums absorb the weights by the residue selection and divisor argument of \DLT{divisor_weight_discrepancy}. For completion with power saving, even a factor $x^{o(1)}$ suffices. The main term has ordinary density $1/(mq)$ if $(m,q)=1$ and zero otherwise. Thus the local calculation of Lemma~\ref{lem:full_weight_ordinary_majorant} applies unchanged, including its summable overlap errors. Taking the integrals of the smooth bounds to one and using Lemma~\ref{lem:mixed_comparison_splitting_lists} proves the assertion.
\end{proof}

\begin{lemma}[Ordinary comparison]\label{lem:mixed_upper_bounds_ordinary_comparison}
In \DHLdef{def:mixed_upper_bounds_ordinary_lift}, $[O]-[p]$ is positive semidefinite and the limit of $[O]$ is $\operatorname{diag}(m_{i,g}/z_{i,g})$.
\end{lemma}
\begin{proof}
The lifts are one on primes. Write $t,y$ for the two size bounds, $T'=t+y$, $u=\log_x Q'$, $\nu=\log_x N'$. Then $u\le T'+o(1)$ and $\nu\ge1-z_{i,g}-z_{j,g'}-o(1)$. Two levels $z'$ allow direct counting since $T'+z'(t)+z'(y)=.978$. For $u<.499995$ use direct decay when $\nu>u+2\epsilon$, with $\epsilon=10^{-8}$. Otherwise $\nu<.5$, and \DLT{divisor_discrepancy_bilinear_estimate} applies with the shorter factor smooth. Separate $\psi(mb/x)$ on dyadic blocks by Fourier inversion in the logarithm, truncating at a sufficiently large power of $\log x$ by rapid decay. The truncated factors have polylogarithmic derivatives and the smooth one has the required Siegel--Walfisz estimate by \DLT{divisor_discrepancy_smooth_cutoffs}. Replacing the primitive mean by the zero mode costs $O(x^{o(1)}M)$ after summing in $q$, by inclusion and exclusion. Here $M\le x^{.828+o(1)}$.

For $u\ge.499995$ there is single density with width exponent $\delta=T'-u+g+2\cdot10^{-7}$. Take $g=.000041$ with a side $A$ or two sides $U$. Otherwise take $g=.0092$ with a side $U$ at size $t$. Indeed for $A$ the inclusive tail plus $\lambda$ above $.059$ is at most $.197<t$. For $U$ it is at most $.2783<t+.0092$ since $t\ge7450h$. With two $U$ sides and $\lambda>.059$, the two tails plus $\lambda$ are at most $2(.1303+.074)+.074$ when both have two factors. If one has at most one, use $.1303+.2043+.1303$. For smaller primes the size tests suffice. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} as in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}.
In every case
\[
 z_{i,g}+z_{j,g'}+3.5T'+2g<2.4999
\]
since $z(t)+3.5t\le1.2494$ and $z'(y)+3.5y\le1.229$. Thus for $\nu\le.5$ we have $\nu>.25+7\omega+2\delta$ with $\omega=(u-.5)_+/2+10^{-7}$. Apply Lemma~\ref{lem:single_smooth_factor_estimate} to the separated smooth factor as above.

For $\nu>.5$ put $B_0=(u-\nu)_+$. Unless direct decay applies choose $v$ by single density with $\log_x v$ between $B_0+.00002$ and $B_0+.00002+\delta$, up to dyadic errors. The upper target is smaller than $u$. The three exponents of Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} are at most
\[
 3T'-1.5\nu-1+(g+.000021)/2,\qquad
 2T'-3\nu+g+.000021,\qquad -.00002
\]
up to $8\epsilon+o(1)$, by substitution of $R\asymp Q'/V'$. For $T'\le.58$ use $\nu>.5$ and otherwise $\nu\ge3.5T'-1.4999-o(1)$. Both give negative exponents. Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} completes the proof.
\end{proof}

\begin{lemma}[Two marked primes]\label{lem:mixed_upper_bounds_two_marked_primes}
For any sum $Y$ of exterior classes of degrees $>K$, $\limsup[Y,Y]_b\le (24/10)2305(125/48)(a-.4)^2\sum_{Y}m_{j,g}$.
\end{lemma}
\begin{proof}
For any two signal primes of exponents $y\le z$ we have
\[
 1-3a/2\le y+z\le a,\qquad 2z-y\le3a-1.
\]
Indeed the other three have sum at most $3a/2$ and each is at most $a-z$. Partition this polygon into small fixed cells. If $\xi$ is the upper sum in a cell, impose divisibility by the two primes and attach an auxiliary lift at level $.217-\xi/2>0$. This is below $1-2a$, so the lift is one on the signal. There are ten unordered pairs. Summing the nonnegative squares with multiplier $24/10$ majorizes the $b$ square.

Group the two primes with the auxiliary least common multiple in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. They are distinct, above the retained and auxiliary caps, and contribute reciprocal factors in the main term. The grouped coefficient is still divisor bounded, and $\nu\ge1-2(.217)-o(1)=.566-o(1)$. We have $u\le.592+o(1)$. Outside direct decay, select a divisor of exponent between $B_0+.00002$ and $.1705$, with $B_0=(u-\nu)_+$. A prime this large suffices if present, and otherwise successive multiplication first crosses the lower endpoint before twice that endpoint. In Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} the exponents are bounded above, up to $8\epsilon+o(1)$, by
\[
 2.5(.592)+.1705/2-1-.566,\qquad .592-2(.566)+.1705,\qquad -.00002.
\]
All are negative. Thus after prime partial summation and refinement the multiplier besides $24/10$ is at most the integral of $1/(yz(.217-(y+z)/2))$ over the polygon. Subtracting $.2$ and dividing by $a-.4$ in each coordinate gives vertices
$(-3/4,-3/4),(1/2,1/2),(-1/3,4/3),(-2,1/2)$ of area $125/48$ by determinants. The original integrand is log convex and substitution at these vertices gives values below $2305$.
\end{proof}

\subsection{An incidence estimate with two freely chosen divisors}\label{subsec:divisor_incidence}

\begin{definition}[Coefficients]\label{def:divisor_incidence_coefficients}
Fix $c>0$ and let $MN\asymp x$ with $x^c\le N\le x^{1/2}$. Take divisor-bounded coefficients $\alpha,\beta$ at $M,N$, respectively, as in \DHLdef{def:coefficient_sequences}. Assume $\beta$ has property $S$ of \DHLdef{def:siegel_walfisz_property}. Let $a$ be a coherent primitive class.
\end{definition}

\begin{definition}[Moduli]\label{def:divisor_incidence_moduli}
Let $\mathcal D$ be a set of squarefree moduli $rq$ with one such split chosen for each. Take $r\asymp R$, $q\asymp Q$, $R\le Nx^{-c}$, $Q\le N$, $RQ^2\le x^{1-c}$ and $RQ\ge x^{1/2+c}$.
\end{definition}

\begin{definition}[Divisors]\label{def:divisor_incidence_divisors}
Choose one $d\mid r$ per $r$ of size $\Delta$, and $v_*,w_*\mid q$ of sizes $V_*,W_*$, respectively. All sizes are up to constant factors. The choices may coincide. Write $S_*:=V_*W_*$, $H_0:=RQ^2/M$, $K:=MH_0S_*/\Delta$ and $J:=1+H_0 S_*\Delta/N$.
\end{definition}

\begin{definition}[Scale conditions]\label{def:divisor_incidence_scale_conditions}
Require each of the quantities
$H_0/S_*$, $\Delta H_0^2/N$, $J K^{1/2}H_0^2/N$ and $J K^{3/2}H_0^2/(N\Delta)$ to be at most $x^{-c}$.
\end{definition}

\begin{definition}[Conventions]\label{def:divisor_incidence_conventions}
Write $e_b(t):=\exp(2\pi it/b)$, with modular division. Take $0<\varepsilon\ll c$ small enough. Allow $x^{O(\varepsilon)+o(1)}$ in $\ll_*$. Use $D(\alpha*\beta;a,b)$ for the progression sum at $a\bmod b$ minus its coprime mean.
\end{definition}

\begin{lemma}[Two divisors]\label{lem:divisor_incidence_two_divisors}
For $A>0$, the data of Definitions~\ref{def:divisor_incidence_coefficients}--\ref{def:divisor_incidence_conventions} give $\sum_{b\in\mathcal D}|D(\alpha*\beta;a,b)|\ll_A x(\log x)^{-A}$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:divisor_incidence_dispersion_reduction} and~\ref{lem:divisor_incidence_second_cauchy_inequality}, it suffices to apply \DLT{divisor_incidence_saving_for_reduced_sum}. Its inputs include the window and fraction estimates of Lemmas~\ref{lem:incidence_window_bound} and~\ref{lem:incidence_fraction_bound}. The four strict scale inequalities absorb $x^{O(\varepsilon)+o(1)}$ after decreasing $\varepsilon$.
\end{proof}

\begin{definition}[Paired moduli]\label{def:divisor_incidence_paired_moduli}
For $rq_1,rq_2$ in a common block let $q_0:=(q_1,q_2)$, $m_i:=q_i/q_0$, $D_0:=rq_0m_1m_2$ and $H:=x^\varepsilon H_0/q_0$. For a nonzero integer $\ell$ with $|\ell|\ll N/R$ let $\kappa:=(q_0,\ell)$ and $n':=n+\ell r$.
\end{definition}

\begin{definition}[Compatibility]\label{def:divisor_incidence_compatibility}
For coherent primitive classes $c_1,c_2$, let $C(n)$ indicate that $a/n$, $c_1/n$, $c_2/n'$ exist and agree on overlaps modulo $r,q_1,q_2$, respectively. Denote their common lift modulo $D_0$ by $\rho(n)$.
\end{definition}

\begin{definition}[Nonzero frequencies]\label{def:divisor_incidence_nonzero_frequencies}
Fix $q_0,\ell$ and a nonnegative majorant $\psi$ on the normalized support of $\alpha$, with $\psi$ smooth and compactly supported. Set $P_h(D):=(H_0/q_0)(M/D)\widehat\psi(hM/D)$, with the Fourier convention $e^{-2\pi it\xi}$. Let $|\theta_i(r,q_i)|\le1$ be supported on the chosen splits.
\end{definition}

\begin{definition}[Dispersion sum]\label{def:divisor_incidence_dispersion_sum}
Over the paired moduli and the nonzero modes define
\[
 \mathcal S:=\sum_{r,q_1,q_2}\theta_1\overline{\theta_2}
 \sum_n\beta(n)\overline{\beta(n')} C(n)
 \sum_{0<|h|\le H} P_h(D_0)e_{D_0}(h\rho(n)).
\]
\end{definition}

\begin{lemma}[Dispersion reduction]\label{lem:divisor_incidence_dispersion_reduction}
For \DLT{divisor_incidence_two_divisors} it suffices to save a fixed power of $x$ over $RN\kappa(Q/q_0)^2$ in $|\mathcal S|$, uniformly after moving small primes from $q$ into $r$.
\end{lemma}
\begin{proof}
Use the averaging in \DHLdef{def:incidence_dispersion} with the specified splits. Discard moduli whose part on primes up to $D_*:=\exp((\log x)^{1/3})$ exceeds $\exp((\log x)^{2/3})$. Such moduli have at least $(\log x)^{1/3}$ distinct prime factors. The progression and total divisor moments of \DLT{divisor_moment_bounds} give an arbitrary logarithmic saving. Move the remaining small primes of $q$ into $r$, replacing $v_*,w_*$ by their intersections with the new $q$. Subdivide all sizes dyadically. The scales change by $x^{o(1)}$, so we can first decrease $c$. Each enlarged $r$ retains a divisor of size $\Delta$. Fix one anew per enlarged $r$.

Replace the coprime mean at $rq$ by the average over unit classes modulo $q$ at the prescribed class modulo $r$. The cost summed over the block is $\ll_A x(\log x)^{-A}$ by \DLT{classical_bilinear_range} at $r\ll x^{1/2-c}$, with weights $1/\varphi(q)$. Indeed the extra restriction $(mn,q)=1$ can first be dropped in both terms of this difference. For $p\mid q$ the cost before the weight is
$\ll (x/(rp))\tau(r)^{O(1)}(\log x)^{O(1)}$
by the progression divisor bound at $rp$ and the ordinary divisor bound in the mean. Here $rp\le rq\ll x^{1-c}$ and $p>D_*$. Summing saves every logarithmic power.

Average the auxiliary class coherently by choosing one independent unit at each prime. For each fixed choice, take signs and apply Cauchy--Schwarz over $r$ and the argument of $\alpha$, majorizing its support by $\psi$. The first squared factor is $\ll RM(\log x)^{O(1)}$. In the second factor expand the difference of the two classes. The two arguments of $\beta$ differ by $\ell r$. When $\ell=0$, count $mn$ in one progression modulo $D_0\ll RQ^2\ll x^{1-c}$. The resulting bound is $\ll_* x$, since
$\sum_{r,q_1,q_2}D_0^{-1}\ll(\log x)^{O(1)}$
by grouping by $q_0$. This saves a power against $MN^2/R$.

When $\ell\ne0$, Poisson summation on the class $\rho(n)$ gives the weight $(M/D_0)\widehat\psi(hM/D_0)$. Rapid decay permits the truncation in \DHLdef{def:divisor_incidence_dispersion_sum}. At frequency zero the terms with $q_0=1$ cancel between the four choices of classes. For $q_0>1$ use the compatibility congruence. For each $n$ it fixes $\ell\bmod q_0$, when the unit masks hold. Thus there are $O(N(1+N/(Rq_0)))$ pairs. The unrestricted sum of $|\beta(n)\beta(n')|^2$ over these ranges is $\ll (N^2/R)(\log x)^{O(1)}$ by Cauchy and fourth moments. A further Cauchy gives a saving of $(R/N+1/D_*)^{1/2}$ against $N^2/R$ up to logarithms. Sum the weights $M/D_0$ as above.

For the other modes the multiplier of $|\mathcal S|$ is $q_0/H_0$. Summing $\kappa$ over $1\le|\ell|\ll N/R$ gives $O((N/R)\tau(q_0))$ by divisor expansion. With $|\mathcal S|$ replaced by its benchmark the total is bounded by
\[
 \frac{MN^2}{R}\sum_{q_0\le 2Q}\frac{\tau(q_0)}{q_0}
 \ll\frac{MN^2}{R}(\log x)^2
\]
up to a constant. 
\end{proof}

\begin{definition}[Inner divisors]\label{def:divisor_incidence_inner_divisors}
Take $b_1:=(v_*(q_1),m_1)$ and $b_2:=(w_*(q_2),m_2)$, on the respective moduli. Set $m_i=a_i b_i$, $b=b_1b_2$. Use dyadic scales $A,S$ for $a_1a_2,b$ so $AS\asymp (Q/q_0)^2$ and $S_*/q_0^2\ll S\ll S_*$.
\end{definition}

\begin{definition}[Doubled variables]\label{def:divisor_incidence_doubled_variables}
Use primes to denote the second copy of the inner variables, with the outer variables $r,a_1,a_2,n$ shared. Suppose $(m_i^{\vphantom\prime}m_i',m_j^{\vphantom\prime}m_j')=1$ for $i\ne j$. Let $v:=(b,b')$, $y:=(hb'-h'b)/v$, $r=d r_1$ and $m:=r_1 q_0 a_1a_2[b,b']$, with brackets denoting least common multiple.
\end{definition}

\begin{definition}[Local phases]\label{def:divisor_incidence_local_phases}
Let $A_0$ agree with $a,c_1,c_2$ on $r_1,q_0a_1[b_1,b'_1],a_2[b_2,b'_2]$, respectively. On those same factors let $B$ agree with $0,0,\ell r_1$. Let $\mathcal C_d(n)$ denote compatibility for both copies and let $\Psi$ be a fixed smooth majorant at scale one for the normalized support of $\beta$.
\end{definition}

\begin{definition}[Frequency weights]\label{def:divisor_incidence_frequency_weights}
For fixed $r_1,a_1,a_2,b_1,b_2,b'_1,b'_2$ let $c_y$ be the sum of arbitrary coefficients of modulus at most one over pairs $0<|h|,|h'|\le H$ giving $y$.
\end{definition}

\begin{definition}[Reduced sum]\label{def:divisor_incidence_reduced_sum}
Define
\[
 T:=\sum_{d\asymp\Delta}^{*}|\sum_{y\ne0}c_y\sum_n\Psi(n/N)\mathcal C_d(n)
 e_d(\frac{a(d)y}{mn})e_m(\frac{A_0 y}{d(n+Bd)})|.
\]
\end{definition}

\begin{definition}[Star convention]\label{def:divisor_incidence_star_convention}
The star requires $d$ squarefree and $(d,m)=1$. All $c_y$ are independent of $d$. The integer $m$ is squarefree, with $m\asymp MH_0 S/(q_0 v\Delta)$.
\end{definition}

\begin{lemma}[Second Cauchy inequality]\label{lem:divisor_incidence_second_cauchy_inequality}
For \DLT{divisor_incidence_dispersion_reduction} it suffices to save a fixed power over $\Delta q_0\kappa vN$ in $T$.
\end{lemma}
\begin{proof}
Color the primes independently in two colors. Require the prime divisors of $m_1$ to have the first color and those of $m_2$ the second. Multiplication by $2^{\omega(m_1m_2)}$ and averaging recovers every original term because $(m_1,m_2)=1$. This multiplier is $x^{o(1)}$. For fixed colors, both copies in a subsequent square obey the cross-coprimality of \DHLdef{def:divisor_incidence_doubled_variables}.

Apply Cauchy over $r,a_1,a_2,n$, keeping the factors $b_1,b_2,h$ inside. Keep the congruence and unit masks inside as well. Compatibility at $q_0$ gives at most $\kappa$ classes of $n$, since $(c_2-c_1,q_0)$ must divide $\ell$. Thus the first squared factor costs $\ll_* RAN\kappa/q_0$ by $q_0\ll N$. In the second use $\Psi(n/N)$ and expand. When $y=0$, choosing $h,b'$ determines $h',b$ up to divisor multiplicity. The contribution to the square divided by the squared benchmark is
$\ll_* H/(q_0^2 S)\ll_*H_0/S_*$.

For $y\ne0$ combine the two phases over $dm$. Their numerators acquire multipliers $b'/v,b/v$ upon passing to this common denominator. At primes occurring in only one modulus the other multiplier vanishes. At every common prime the two residues agree by compatibility and the color restriction. The Chinese remainder theorem gives the two characters in $T$. The size of $m$ follows from $a_1a_2 b\asymp(Q/q_0)^2$ and $[b,b']=bb'/v$.

Choose one $d$ for each $r$. Remove all frequency-independent outer coefficients by taking the absolute value for fixed $d$ outside the frequency sum. The remaining product of two $P$ weights has size $O(1)$ and derivative $O(1/\Delta)$ as a function of $d$, by rapid decay of $\widehat\psi$ and its derivative. Write this product as its left endpoint value plus the integral of its derivative against a common half-interval indicator. For each integration point the coefficients are now independent of $d$ after scaling the derivative by $\Delta$. Taking the triangle inequality outside the frequency sum gives the reduction to $T$.

On a dyadic block $v\asymp v_0$ there are $\ll_* S^2/v_0$ pairs $b,b'$ by counting multiples. Summing the proposed bound over these pairs, $O(A)$ choices up to divisor factors, and $O(R/\Delta)$ choices of $r_1$, then multiplying by the first squared factor, gives $\ll_* (RN\kappa AS)^2$. A fixed power saving therefore suffices.
\end{proof}

\begin{definition}[Frequency sectors]\label{def:divisor_incidence_frequency_sectors}
Restrict $y$ to one sign and $|y|\asymp Y$. Let $w:=(d,y)$, $e:=d/w$, $\lambda:=y/w$ and $C_w:=\sum_{w\mid y}|c_y|^2$ on this block.
\end{definition}

\begin{lemma}[Energy]\label{lem:divisor_incidence_energy}
One has $\sum_w C_w\ll_* q_0vH^2$.
\end{lemma}
\begin{proof}
The solutions to a fixed nonzero $y$ form a progression with steps $b/v,b'/v$ in the two coordinates. Their number is $\ll 1+Hv/S\ll_* q_0v$ by $S\gg S_*/q_0^2$ and $S_*\ge H_0$. Cauchy on each fiber and the $O(H^2)$ pairs give the bound, since each $y$ has $x^{o(1)}$ positive divisors.
\end{proof}

\begin{definition}[Positive sum]\label{def:divisor_incidence_positive_sum}
For squarefree $w$ coprime to $m$, use squarefree $e\asymp\Delta/w$ coprime to $mw$ and all residues $j\bmod e$. Define
\[
 U_w:=\sum_{e,j}|\sum_{(\lambda,e)=1}c_{w\lambda}
 \sum_{n\equiv j\lambda\bmod e}\Psi(n/N)\mathcal C_{we}(n)
 e_m(\frac{A_0\lambda}{e(n+Bwe)})|^2.
\]
\end{definition}

\begin{lemma}[Divisor sectors]\label{lem:incidence_divisor_sectors}
On a signed block $T\ll \sum_w (\Delta/w)\sqrt{U_w}$.
\end{lemma}
\begin{proof}
The first character of $T$ is $e_e(a(we)\lambda/(mn))$. Since $(\lambda,e)=1$ and $n$ is a unit modulo $e$, the congruence $n\equiv j\lambda\bmod e$ makes this $e_e(a(we)/(mj))$. Take absolute values separately for each $w,e,j$. The number of pairs $e,j$ is $O((\Delta/w)^2)$, so Cauchy gives the result. Nonunit $j$ contribute zero.
\end{proof}

\begin{definition}[Input fractions]\label{def:divisor_incidence_input_fractions}
For $f\mid w$, set $V:=Nw/(f q_0\Delta)$. Let $w_2$ be the full part of $|\lambda|$ supported on primes dividing $m$. Write $g:=(w_2,m/q_0)$, $q':=m/(q_0g)$, $\lambda=t w_2 u$ and $e=t E$ for $t\mid (e,\lambda/w_2)$.
\end{definition}

\begin{lemma}[Incidence coordinates]\label{lem:divisor_incidence_coordinates}
After expanding unit masks the rows are $E,j$ with input $(k+\widehat B)/(w_2 u)$ modulo $q'$.
\end{lemma}
\begin{proof}
First remove $(n,e)=1$ by enlarging the sum over $j$ to all residues without that mask. For each unit $j$ the inner sum is unchanged. Expand $(n,w)=1$ by summing $\mu(f)$ over $f\mid(n,w)$, and write $n=f n_1$. Apply divisor Cauchy in $f$. The shared congruence at $q_0$ gives at most $\kappa$ lines $n_1=\zeta e+q_0 n_2$, with $0\le\zeta<q_0$. They are independent of $e$, since after division by $e$ the equation is
$(c_2-c_1)f\zeta\equiv c_1\ell w r_1\bmod q_0$
with the two unit conditions there. Fix also $e\bmod q_0$ and apply Cauchy over the lines. The character modulo $q_0$ now depends on $\lambda$ and the fixed data alone.

Relabel $j$ by multiplication by $(f q_0)^{-1}\bmod e$, and take $n_2=j\lambda+ek$ with $0\le j<e$. On $m/q_0$ define $\widehat B:=(\zeta+Bw/f)/q_0$. Before removing $g$ the character on $m/q_0$ has argument
\[
 \frac{A_0\lambda}{f q_0^2 e(j\lambda+e(k+\widehat B))}.
\]
At primes of $g$ its phase is zero and the mask is $(k+\widehat B,g)=1$, independent of the row. There are $x^{o(1)}$ possible $w_2$. Indeed for $|\lambda|\le x^L$ their number is at most $x^{L\delta}\prod_{p\mid m}(1-p^{-\delta})^{-1}=x^{L\delta+o(1)}$ for every fixed $\delta>0$.

After Cauchy over $w_2$, expand $(e,\lambda/w_2)=1$ by summing $\mu(t)$ over the common divisors. Cauchy costs at most $\tau(e)$ per row. Now $(t,mw)=1$. Removing $g$ and using \DHLdef{def:divisor_incidence_input_fractions} gives
\[
 e_{q'}(\frac{A_0/(f q_0^2 g t)}
 {E j+E^2(k+\widehat B)/(w_2 u)}).
\]
The denominator must be a unit, exactly the remaining pole condition. In each positive square we may now drop the restrictions on $E$ apart from its fixed class modulo $q_0$ and the unit mask in the operator. This last enlargement is made after all row-dependent coprimality tests have been separated.
\end{proof}

\begin{lemma}[Window estimate]\label{lem:divisor_incidence_window_estimate}
$U_w\ll_*\kappa^2(Nw/\Delta) C_w ((\Delta/w)^2+J K^{1/2}\Delta/w+J K^{3/2})$.
\end{lemma}
\begin{proof}
Use the variables of \DLT{divisor_incidence_coordinates}. The range is $|u|\asymp U:=Y/(w w_2 t)$. At most $O(H^2)$ different denominators occur. Since $H\ge1$ in a nonempty block, $q_0\le x^\varepsilon H_0$ and
\[
 \frac{H^2}{V} \le \frac{x^{2\varepsilon}H_0^2\Delta}{q_0N}<1,\qquad
 \frac{UV}{q'}=\frac{YNg}{f w_2 t\Delta m}
 \ll \frac{x^\varepsilon N}{M}.
\]
The second estimate uses $Y\ll HS/v$, the size of $m$ in \DHLdef{def:divisor_incidence_star_convention} and $g\le w_2$. In particular $V\ge1$.

Subdivide $j/e\in[0,1]$ into $O(J_f)$ intervals of width at most $1/J_f$, where $J_f:=1+Y/(wV)\ll x^\varepsilon J$ by $f\le w$, $S\ll S_*$ and $v\ge1$. On an interval of center $\tau$, $k+\tau\lambda+\zeta/q_0=O(V)$. The weight $\Psi(n/N)$ can be separated into bounded row weights and bounded input weights at constant total cost. Indeed, on a fixed compact box its argument before applying $\Psi$ equals
\[
 \frac{we}{\Delta}(\frac{k+\tau\lambda+\zeta/q_0}{V}
    +J_f(j/e-\tau)\frac{w\lambda}{Y}\frac{Y}{w V J_f}).
\]
The last scalar is at most one. Insert smooth compact cutoffs equal to one on the occurring ranges and take a Fourier series in the four bounded variables. Uniform bounds for derivatives of order up to six give a bounded sum of absolute Fourier coefficients. The allowed $k$ intervals depend only on $\lambda$ and the center.

For each separated term the fraction bound in Lemma~\ref{lem:incidence_fraction_bound} gives squared input norm
$\ll_* V\sum_u|c_{w t w_2 u}|^2$,
where $w_2$ is fixed at its exact value. The constant unit $w_2^{-1}$ merely permutes the residues. Sum over $t,w_2$ using uniqueness of $w_2$ and the divisor bound for $t$, giving $\ll_* V C_w$.

Parametrize $E$ in its progression modulo $q_0$. The affine change has determinant $q_0$, a unit modulo $q'$. A nonnegative smooth majorant for the rows has sheared lengths
$\Delta/(w t q_0)$ and $\Delta/(wJ_f)$, since $|j-\tau tE|\ll\Delta/(wJ_f)$. Apply Lemma~\ref{lem:incidence_window_bound}. The areas sum to $O((\Delta/w)^2)$, while the remaining terms cost $\ll_*J(K^{1/2}\Delta/w+K^{3/2})$ since $q'\ll K$. This estimate also covers $q'=1$ by direct row counting. The $e$ classes and the line sums cost at most $q_0\kappa^2$, including Cauchy. Since $q_0V\le Nw/\Delta$, summing over $f\mid w$ proves the bound.
\end{proof}

\begin{lemma}[Saving for the reduced sum]\label{lem:divisor_incidence_saving_for_reduced_sum}
Under \DHLdef{def:divisor_incidence_scale_conditions}, $T\ll x^{-c/4}\Delta q_0\kappa vN$.
\end{lemma}
\begin{proof}
For each signed block apply Lemma~\ref{lem:incidence_divisor_sectors} and Cauchy with weights $1/w$. The resulting square is $\ll_*\Delta^2\sum_w U_w/w$. Divide by $(\Delta q_0\kappa vN)^2$ and insert \DLT{divisor_incidence_window_estimate}. The quotient is
\[
 \ll_*\frac{\sum_w C_w}{q_0^2 v^2 N\Delta}
 (\Delta^2+J K^{1/2}\Delta+J K^{3/2}).
\]
\DLT{divisor_incidence_energy} gives $\sum_w C_w\ll_* q_0 vH^2\ll_* v H_0^2/q_0$. Dropping the favorable $1/(q_0^3 v)$ leaves the last three terms of \DHLdef{def:divisor_incidence_scale_conditions}. The logarithmic number of blocks and the losses allowed by $\ll_*$ are absorbed by half the power saving before taking square roots.
\end{proof}

\subsection{A second profile and its distribution ranges}\label{subsec:distribution_ranges}
\begin{definition}[Profile]\label{def:distribution_ranges_profile}
In Definitions~\ref{def:prime_profile_heights} and~\ref{def:prime_profile} take $H_{36\mathrm v}$. Keep $I,d_i,G,B,P,L$ and set $t_i=ih$, $e=5645$, $K=7135$.
\end{definition}
\begin{definition}[Thresholds]\label{def:distribution_ranges_thresholds}
Keep $S_l,n(u)$ of Definitions~\ref{def:mixed_comparison_small_factors} and~\ref{def:mixed_comparison_size_tests}. Write $J_r(b)$ for the nine inequalities $S_l\ge r b_{l+1}$, with $b_9=b$.
\end{definition}
\begin{definition}[Short classes]\label{def:distribution_ranges_short_classes}
At $e<i\le K$ take $A$ of grade zero passing $J_{1.58}(.059)$ with $n(.059)\le1$. Of the rest take $B'$ of grade at most one passing $J_1(.0669)$ with $n(.0663)\le1$. Call the rest $Z$.
\end{definition}
\begin{definition}[Exterior classes]\label{def:distribution_ranges_exterior_classes}
For $j>K$ take $U$ as in \DHLdef{def:mixed_comparison_exterior_classes} with $J_{1.42}(.059)$ replacing its size test. Of the rest take $V$ of grade at most one passing $J_{.42}(.059)$ and $S_8\ge t_j-.2255$.
\end{definition}
\begin{definition}[Remaining classes]\label{def:distribution_ranges_remaining_classes}
On the remaining exterior take $W$ where $S_8\ge t_j-.2578$ and $W'$ elsewhere. Use masses $m_{ig}$ and forms $[F]$ as in \DHLdef{def:mixed_comparison_mass_and_forms}.
\end{definition}
\begin{definition}[Ranges]\label{def:distribution_ranges}
In order $U,V,W,W'$ put $C=(14664,14482,14394,14019)$, $D=(14623,14482,14394,14019)$ and $E=(14528,14427,14348,14019)$. Assign offsets $o=(0,182,646)$ to $A,B',Z$. Use as rows those with $i+o_g\le K$.
\end{definition}
\begin{lemma}[Partition]\label{lem:distribution_ranges_partition}
These classes split the masses and forms with the stated diagonal measures.
\end{lemma}
\begin{proof}
The change of thresholds in Lemma~\ref{lem:mixed_comparison_splitting_lists} introduces only comparisons of the same sizes and counts with constants or with $t_j$ minus a constant. The same null boundary argument applies.
\end{proof}
\begin{lemma}[Density from two lists]\label{lem:distribution_ranges_density_from_two_lists}
Against $A$, the classes $U,V,W,W'$ give $D(r,H)$ of \DHLdef{def:mixed_comparison_density_condition} for $r=3,2,1,1$, respectively, when $t_i+t_j\le H$ and $H\ge E_g h$.
\end{lemma}
\begin{proof}
At a pivot of exponent $\lambda$ bound the inclusive tail $F$ as in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}. Up to $.059$ the two tests together remove at least $r\lambda$. For higher pivots with $U$ or $V$ the bounds in Lemma~\ref{lem:mixed_comparison_two_sides_of_pairing} are $.5248$ and $.521$ for $F+r\lambda$, respectively. With $W,W'$ use $.296+2(.0985)$ when $A$ contributes and $.296+.1705$ otherwise. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}
\begin{lemma}[Other rows]\label{lem:distribution_ranges_other_rows}
For rows with $t_i+t_j\le H$, $B'U$ gives $D(2,H)$ at $H\ge.52131$. The pairs $B'V,B'W,ZU$ give $D(1,H)$ at $H\ge.51844$.
\end{lemma}
\begin{proof}
Against $B'$ the two tests for $U$ suffice through $.059$. For $.059<\lambda\le.0663$ use
\[
 F+2\lambda\le (K-182)h-.0669+.2043+2(.0663)<.52131.
\]
Here $.2043$ bounds either tail on $U$ above $.059$. At higher pivots use
$\max(4(.1303),.1303+.1303+3(.074),.1303+.0985+3(.0818))=.5212$ when $B'$ contributes, and $.2043+2(.1303)$ otherwise.

For $V,W$ use $B'$ alone through $.0663$. For larger pivots the exterior tail is at most $.2578$, giving $F+\lambda\le .2578+2(.1303)=.5184$ if $B'$ contributes and at most $.296+.1705$ otherwise. Against a $Z$ row, $U$ suffices through $.059$, and the upper bound at larger pivots is $\max((K-646)h+.2783,.296+.1705)<.51844$ by the two-factor calculation of Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}.
\end{proof}
\begin{lemma}[Short moduli]\label{lem:distribution_ranges_short_moduli}
A row against any short piece has degree sum at most $13837$ or satisfies $D(1,.51844)$.
\end{lemma}
\begin{proof}
Two $Z$ pieces have sum at most $2K-646<13837$. A side $A$ or $B'$ suffices through $.059$ or $.0663$, respectively. Above this threshold with a contribution from that side, the tail plus pivot is at most $Kh+2(.1303)<.51844$. Otherwise use $Kh+.1705$.
\end{proof}
\begin{definition}[Tests]\label{def:distribution_ranges_tests}
Take the thirty positions $n$ and tests $\chi_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} with its coefficients and cuts. Append $175,192,209$ with $\chi_n=\psi_n$ from \DHLdef{def:extended_shifts_six_multipliers}. Write $\nu_n$ for the respective ceilings in Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds}.
\end{definition}
\begin{definition}[Sizes]\label{def:distribution_ranges_sizes}
For these positions and $n=0$ use $H_g=(C_g+n)h$, $a=.41959+4nh$, $\lambda_0=1-2a$ and $I_0=.2502+3.5(H_U-.5)$. For short pairs use $H=.51844$, $a=.4$, $\lambda_0=.2$ and $I_0=.35$.
\end{definition}
\begin{definition}[Subdivisions]\label{def:distribution_ranges_subdivisions}
Use $H=H_g$ on the exterior. Subdivide $[.49999,H]$ at spacing at most $10^{-8}$, including $.5,.501$ when present. At a left endpoint $v$ use $\omega=(v-.5)_+/2+10^{-6}$ and $\delta=H-v+.000041$.
\end{definition}
\begin{definition}[Coefficient hypotheses]\label{def:distribution_ranges_coefficient_hypotheses}
Use the discrepancy of \DHLdef{def:divisor_discrepancy_distribution} with coherent units, divisor-bounded coefficients and the auxiliary Siegel--Walfisz condition on the shorter bilinear factor. Smooth factors have derivatives of logarithmic size after scaling.
\end{definition}

\begin{lemma}[Bilinear range]\label{lem:distribution_ranges_bilinear_range}
With the densities of Lemmas~\ref{lem:distribution_ranges_density_from_two_lists} and~\ref{lem:distribution_ranges_short_moduli}, the bilinear estimate holds for $a-10^{-7}\le\gamma\le1/2$ at the levels of \DHLdef{def:distribution_ranges_sizes}.
\end{lemma}
\begin{proof}
For moduli below $x^{.49999}$ use \DLT{divisor_discrepancy_bilinear_estimate}. In each higher cell the density width is smaller than $\delta$ by at least $5\cdot10^{-7}$, allowing dyadic errors. Set $\epsilon=10^{-6}$, $\sigma=.5000001-a$. At order one, use \DLT{divisor_discrepancy_bilinear_estimate}. The bounds for $68\omega+14\delta$ and $54\omega+15\delta+5\sigma$ are $.941$ and $.999$, including short pairs. At order two use the same lemma if $n\le45$ or $v\le.501$. At order three lower to order two for $v\le.501$. On these cells the bounds for $68\omega+14\delta$ and $56\omega+16\delta+4\sigma$ are $.848$ and $.994$.

For the other cells write $\theta$ for the modulus exponent, $|\theta-v|\le\epsilon$. Choose $r$ singly dense at exponent target $\gamma-\epsilon$, with $q$ also singly dense at order three. Put $\log_x r=\gamma-e'$, $h_0=2\theta-1+e'$. Choose $d\mid r$ at target $\gamma-2h_0-\epsilon$, writing its exponent as $\gamma-2h_0-\rho$. Thus $\epsilon\le e',\rho\le\delta+\epsilon$. These choices are interior since $0<2h_0-e'$ and $2h_0+\delta+\epsilon<\gamma$. Subdivide sizes dyadically, fixing the target for $d$ per $r$ in each block up to $O(1/\log x)$.

Write $h_0+\xi$ for the exponent of $v_*w_*$. At order three take both divisors of $q$ at target $h_0/2+\delta+\epsilon$ or both equal to $q$ if smaller. Thus $\epsilon\le\xi\le2(\delta+\epsilon)$ since the whole choice gives $\xi=1-2\gamma+e'$. At order two take $v_*=q$ and take $w_*=1$ for $\gamma\le1-v-.00001$, giving $\xi=1-\theta-\gamma$. Otherwise use $w_*=q$. In both cases $\xi\ge\epsilon$.

Substitution in \DHLdef{def:divisor_incidence_scale_conditions} gives upper exponents for the last two quantities
\[
 4h_0-2\gamma+.5+(3\xi+\rho)/2,\qquad
 10h_0-5\gamma+1.5+2.5(\xi+\rho).
\]
Indeed $J$ costs at most $x^\xi$ up to constants. At orders three and two the pairs are bounded above by $(-.1000,-.00016)$ and $(-.079,-.0098)$. For these checks use $e'=\rho=\delta+\epsilon$, $\theta=v\pm\epsilon$, the lower endpoint of each $\gamma$ interval and the stated upper bounds on $\xi$. All tests are affine on each piece, so evaluate at the subdivision boundaries $.49999,.5,.501,H$ when present and the endpoints in $n$ of each range. Also $\theta-\gamma+e'<\gamma$ and $2\theta-\gamma+e'<.69$. \DLT{divisor_incidence_two_divisors} now applies, since the first two savings are $\xi,\rho$.
\end{proof}

\begin{lemma}[One smooth variable]\label{lem:distribution_ranges_one_smooth_variable}
One smooth factor of exponent $\ge I_0$ suffices, with auxiliary cancellation on its complement for exponents in $(.5,.54]$.
\end{lemma}
\begin{proof}
Through exponent $1/2$ apply Lemma~\ref{lem:single_smooth_factor_estimate}, since
$.25+7\omega+2\delta\le .25+3.5(H_U-.5)+.000089<I_0$ on mixed pairs, and the short bound is below $.315$. For a smooth exponent from $1/2$ to $.54$ apply \DLT{distribution_ranges_bilinear_range} on the complement. Above $.54$ count directly as in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}, using $H_U<.538$. Below the classical cutoff use \DLT{divisor_discrepancy_bilinear_estimate} or direct counting.
\end{proof}

\begin{definition}[Residual limits]\label{def:distribution_profile_residual_limits}
For $n=0$ set $w_*=.129395$. For the thirty positions set $w_*=l_n-\lambda_0+.00001$ with $l_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, and for $175,192,209$ set $w_*=.199-\lambda_0+.00001$. Use $.10001$ on shorts.
\end{definition}
\begin{definition}[Extraction]\label{def:distribution_ranges_extraction}
Take $s_0=.265$ except on $U$, where $s_0=.26173$ for $n=0$ and $s_0=.26142+.000043n$ otherwise. Set $s_0-\delta\le s\le s_0$, $u=\theta-s$, $l=u-s$, $k=1-\theta-s-w$, with $|\theta-v|\le10^{-6}$.
\end{definition}
\begin{lemma}[Power savings]\label{lem:distribution_ranges_power_savings}
For $0\le w\le w_*$ the central and moving powers in the proof are negative, using $\mathcal D_6$ on $U$ and $\mathcal D_4$ otherwise.
\end{lemma}
\begin{proof}
For each choice take the maxima
\[
 \max\{(w+3\theta+s_0)/2-1,w+3\theta/2-1\},\qquad
 \max_{\substack{z\in\{0,2w-s\}\\ d\in\mathcal D_i}}
 (\theta-\tfrac12-\tfrac s4+(2w+z+d)/12).
\]
At each position evaluate both expressions for $v=.49999,.5,H$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$ and $w=0,w_*$. The powers at fixed indices are affine, so these endpoints suffice. The upper bounds in millionths for the first and second maxima are
\[
\begin{array}{c|rr}
U&-6030&-89\\
V&-17399&-5171\\
W,W'&-22168&-8350\\
\text{short}&-30000&-10000
\end{array}
\]
For example, on $U$ at zero the second maximum is $-51827/576000000$. The same substitutions give $k>.079$ and on $U$ give $u-6w/7>.127$.
\end{proof}

\begin{lemma}[Three smooth variables]\label{lem:distribution_ranges_three_smooth_variables}
For three smooth factors with pair sums $\ge1-a-o(1)$ and residual exponent $0\le w\le w_*$ the discrepancy estimate holds on the same families.
\end{lemma}
\begin{proof}
Below the classical cutoff group one smooth factor against the others. Above it use the Fourier scales and extraction of Definitions~\ref{def:fourier_scales} and~\ref{def:fourier_divisor_extraction}. Each smooth exponent is between $1-2a-o(1)$ and $a+o(1)$. Thus the lengths and the three complementary Fourier lengths are positive powers. We specify the extractions and powers to apply the calculation at these levels.

For modulus size $Q=x^\theta$ extract the factor at upper exponent $s_0$ before removing the Fourier radical $b$. Its reduced size $V$ satisfies $x^{s_0-\delta}/b\ll V\ll x^{s_0}$. For the moving terms write $M=x^w$ for the short length, $g$ for the shared gcd, $U'=Q/(bVg)$, $W_1=Vg$ and $K_1=xP U'/(bQ^2M)$ with $P$ the removed prime-power product there.

On the triply dense family leave a doubly dense complement. The original complement exceeds $M^{6/7}$ by \DLT{distribution_ranges_power_savings}. Choose its divisor at this target and divide out the intersection with $bgf$ for the frequency divisor $f$. This supplies a divisor $D'$ in the reduced factor with
\[
 (D')^{-1}+(D'/M)^6\ll bgf x^\delta M^{-6/7}.
\]
Thus Lemma~\ref{lem:sixth_moment_bound} applies with the stated loss, choosing one divisor per reduced modulus before enlarging the positive moments. Elsewhere use the fourth moment on the unique primes in Lemma~\ref{lem:fourth_moment_bound}, requiring only the first extraction.

In the moving terms of Lemmas~\ref{lem:fourth_moment_bound} and~\ref{lem:sixth_moment_bound}, substitute $C=K_1$ in the density monomials. With $b=P=g=1$, the exponents of $U',W_1,K_1$ are $u,s,k$. The two equal-row terms give $2w-k-2l,2w-s-2l$. The zero determinant gives the remaining terms without $j$ in Definitions~\ref{def:distribution_ranges_fourth_moment_powers} and~\ref{def:distribution_ranges_sixth_moment_powers}. Expanding the nonzero determinant term gives the two terms for each $j$ there. The factor $M^2(1+M^2/W_1)$ gives $2w+z$. The prefactor $x^{-1/2}QV^{-1/4}$ and twelfth root now give precisely the moving powers of \DLT{distribution_ranges_power_savings}. For the central terms use the two bounds in \DLT{central_fourier_terms} with the upper extraction $s_0$.

The divisor summations retain their savings. Before the final square root the exponent of $g$ is at most $-5/3$ and the removed-prime powers are at most $-14/9$ or $-37/24$. By Lemma~\ref{lem:frequency_divisor_bound} the frequency gcd carries $e^{-1/6}e_s^{-5/6}$ with $e/e_s\mid g$. These bounds use the two endpoints for $V$ above. \DLT{distribution_ranges_power_savings} absorbs the arbitrarily small Fourier retreats. Fixed divisor weights are permitted by \DLT{divisor_weight_discrepancy}.
\end{proof}

\subsection{Factorizations of the auxiliary tests}\label{subsec:auxiliary_factorizations}
\begin{definition}[Rough factors]\label{def:auxiliary_factorizations_rough_factors}
Put $R_b(m)=\mathbf1_{P^-(m)>x^b}$ with $R_b(1)=1$. In $\chi_n$ take $b=b_n$, $u_n$ from the corresponding row and use sizes $\log_x p$ for primes of the detected integer $m$. Use zero on nonsquarefree integers.
\end{definition}
\begin{definition}[Marked factors]\label{def:auxiliary_factorizations_marked_factors}
Before the cut at $[u_n,1-u_n]$, take the one-, two- and three-block terms of $\chi_n$ with at most two prime factors marked. A mark has exponent $\le.199$ and the marks have total exponent $\le.29$.
\end{definition}
\begin{definition}[Convolution pieces]\label{def:auxiliary_factorizations_convolution_pieces}
Write each block as its marked factors times a rough factor. Split each rough factor into one unrestricted smooth factor and parts of exponent $\le b$. Use $\lambda_0$ of \DHLdef{def:distribution_ranges_sizes} to distinguish large parts, of exponent $>\lambda_0$.
\end{definition}
\begin{lemma}[Mixed alternatives]\label{lem:auxiliary_factorizations_mixed_alternatives}
Each mixed piece admits a subset in $[a,1-a]$, a smooth factor at least $I_0$, or three smooth factors with pair sums above $1-a$ and remainder below $w_*$.
\end{lemma}
\begin{proof}
Normalize the exponents to sum to one. The argument allows $o(1)$ perturbations of endpoints, with the first interval enlarged by $o(1)$. Put $L_0=1-a-I_0$. For the first thirty rows write $t,c,l$ for $t_n,c_n,l_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Direct substitution gives
\[
 b<\lambda_0,\quad t<L_0,\quad l<2\lambda_0,\quad
 c<\min(2L_0,3\lambda_0).
\]
The five gaps exceed $.00018$, $.00018$, $.0025$, $.00051$ and $.00056$, respectively. In the last three tests the smaller two block sums satisfy $x_1<t$, $x_2<2b$ with $t=.17,.17,.16$, respectively, by \DHLdef{def:extended_shifts_counts}. Again $b<\lambda_0$ and $t<\min(L_0,2\lambda_0)$. In all rows $.199<2\lambda_0$ and $.29<\min(3b,2L_0,1-3a/2)$.

Exclude the first two alternatives. A sum below $a$ stays below $a$ on adding any unused small parts, since $a+\lambda_0=1-a$. Thus at least three parts are large. Each block has at most one unmarked large part. With three large parts, each plus the remainder $w$ is below $a$. Each pair therefore exceeds $1-a$ and each part exceeds $\lambda_0+w$. For a marked prime expand its rough indicator as well, counting its unrestricted factor as marked and its other parts as small. If any large part is marked it is at most $.199$. Otherwise three distinct blocks contain the large parts, and the smallest has size at most $l$ or $t$. Since $.199<l$ in the first thirty rows and $t<.199$ in the last three, $w<w_*$.

With four large parts exactly one pair in each complementary pairing exceeds $1-a$ by the small addition rule. These three pairs form a triangle or star. In a triangle each vertex is below $a-\lambda_0$ by pairing with the fourth part, hence above $2\lambda_0$ by its other edges. All three are unmarked, forcing the smallest block above $2\lambda_0$. In a star every part exceeds $L_0$, so at most one is marked. Each of three blocks contains an unmarked large part and one contains at least two large parts. Thus $x_1>L_0$ and the largest block exceeds $2L_0$, excluding both branches in \DHLdef{def:factorization_weights_two_and_three_blocks} and the later pairs.

With five large parts, three unmarked parts occupy distinct blocks. A pair among them exceeds $1-a$, since otherwise summing the three pair bounds after adding the small remainder would give total size below $3a/2+.29$. Each endpoint has a pair below $a$ with at least one mark since two marked neighbors above $L_0$ are impossible. Both endpoints are therefore below $a-\lambda_0$ and above $2\lambda_0$. The middle block exceeds $2\lambda_0$ and the largest exceeds $3\lambda_0$, since either a mark joins an endpoint or both join the third block. This again excludes both branches. More parts are impossible.
\end{proof}

\begin{lemma}[Rough factor expansion]\label{lem:auxiliary_factorizations_rough_factor_expansion}
Products of at most nine rough factors with $b\ge.10$ in the tests below reduce to the stated smooth and small parts with the required auxiliary estimates.
\end{lemma}
\begin{proof}
For Dirichlet convolution define $C_b(p^j)=-1/j$ for $p\le x^b$, $j\ge1$, with zero elsewhere. Euler factors give
\[
 R_b=\mathbf1*\exp_* C_b,\qquad \exp_*|C_b|=\mathbf1_{P^+\le x^b}.
\]
Thus each absolute coefficient after convolution with the constant sequence $\mathbf1$ is divisor bounded. Discard labels $p^j>x^b$, since the integer then has a divisor $p^i$ with $i\ge2$ in $(x^b,x^{2b}]$. There are $O(Y^{1/2}\log x)$ such powers at size $Y$. Summing $2x/(q p^i)+1$ over these powers and the moduli costs $x^{o(1)}(x^{1-b/2}+x^{.538+b})$ including the means.

Separate the labels above $x^{.02}$ by the exponential addition formula. In the ordered list of smaller ones close a block when its product first reaches $x^{.02}$ and restart. Every closed block has exponent at most $.04$. Keep one final piece below $.02$ per rough factor. For lengths $h_i$ of these successive pieces the conditions are internal. Use $1/h_i!$ on each and an outside multiplier $\prod h_i!/(\sum h_i)!\le1$. There are boundedly many blocks and only logarithmic powers of choices of lengths. Their absolute coefficients are at most one.

A separated label or closed block at scale $N'$ has the auxiliary Siegel--Walfisz property. For large logarithmic moduli use the trivial interval bound. For the others set $y=\exp(\sqrt{\log x})$. Contributions with all bases below $y$ are at most
\[
 O((N')^{1-1/\log y}\prod_{p<y}(1-p^{-1+1/\log y})^{-1})
 \ll N'\exp(-.018\sqrt{\log x})
\]
by the prime harmonic sum. Mark the first base at least $y$. Higher powers cost $O(N'\sum_{p\ge y}p^{-2})$ up to logarithmic factors. At exponent one fix the other labels of product $d$. The crossing tests restrict the prime to an interval. The prime Siegel--Walfisz theorem gives every logarithmic saving since $N'/d\gg y$, and removing primes dividing an auxiliary integer costs at most its divisor count. Summing over marked positions replaces $1/h_i!$ by $1/(h_i-1)!$, so the absolute remaining coefficient is at most one and the sum of $1/d$ is logarithmic.

A group of exponent at least $.39$ contains a closed block, separated label or unrestricted factor of exponent at least $.019$, since final pieces total at most $.18$ and there are at most nine unrestricted factors. Fixing complementary factors transfers the estimate to that group. The same argument works with a smooth factor by \DLT{divisor_discrepancy_smooth_cutoffs}.
\end{proof}

\begin{lemma}[Boxes and repeated primes]\label{lem:auxiliary_factorizations_boxes_and_repeated_primes}
In these discrepancy estimates one may use squarefree products, separate the product cuts and pass to the limiting ordered measures.
\end{lemma}
\begin{proof}
All rough thresholds are at least $.10$. On integers with a repeated prime $p>x^{.10}$, sum $2x/(qp^2)+1$ through $p\le x^{.32}$. Above it write $m=vp^2$ with $v\le 2x^{.36}$. For fixed $v$ each primitive residue has at most $2^{\omega(q)}$ roots modulo squarefree $q$. Counting along each progression, including the means, costs at most
\[
 x^{o(1)}(x^{.90}+x^{.538+.32}+x^{.68}+x^{.538+.36}).
\]
This also permits allowing repeated factors between blocks before expanding rough factors.

Subdivide dyadic variables at relative width $\xi=(\log x)^{-A}$ with $A$ arbitrarily large. Smooth partitions and partial summation cost fixed logarithmic powers, absorbed by increasing the discrepancy saving. For the total product use the interval bound $O(x\xi+x^{.538})$ after summing moduli. A boundary involving a proper subproduct can be counted on its smaller side. Here each cut has exponent at most $.458$ or at least $.542$. Indeed the nonzero bins on the smaller arguments end by $.45$, the balanced endpoints satisfy $u_n\le.45$, and the lift cuts are at most $.414$. Reorder equal bins by summing the permutation alternatives, using the original multiplicities. For a lower-side threshold $v'\le.458$ count as follows. There are $O(x^{v'}\xi+1)$ boundary divisors. Fixing one and counting the cofactor costs, up to logarithms,
\[
 x\xi+x^{1-v'}+x^{v'+.538}+x^{.538}.
\]
Use Cauchy--Schwarz and the progression divisor moment of \DLT{divisor_moment_bounds} for fixed divisor weights. All nontrivial thresholds are fixed positive exponents. The absolute majorants in Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} apply before summing boxes. For an upper-side threshold $v\ge .542$ fix each of $O(x^{1-v})$ complementary factors and count the larger product in its relative $\xi$ interval, costing $O(x\xi+x^{1-v+.538})$ up to logarithms. All cuts use base $x$. Only in the ordered mean may we pass to base $m$ by shrinking fixed boundary strips. In the coprime mean a prime $p\mid q$ above $x^{.10}$ costs $O(x^{1+o(1)}/(p\varphi(q)))$. There are boundedly many such primes per modulus. Prime partial summation as in Lemma~\ref{lem:mixed_distribution_short_matrix} gives mass one at the prime and the densities of \DHLdef{def:factorization_weights_ordered_density}.
\end{proof}

\newpage
\section{The loss-to-budget ratio}\label{sec:loss_to_budget_ratio}

\begin{lemma}[Unconditional ratio]\label{lem:unconditional_loss_to_budget_ratio}
For every fixed admissible $36$-tuple, $U'$ of Definition~\ref{def:bm_domain} gives $P>1.000245177$, $.000245177<B<.022861$ and $L/B<.989275$.
\end{lemma}
\begin{proof}
Use $P,B,L$ of Definition~\ref{def:two_list_score} and the forms of Definitions~\ref{def:product_erasure} and~\ref{def:az_unit}. Lemma~\ref{lem:bm_domain} verifies the support conditions. Apply Theorem~\ref{thm:reflected_comparison} with Lemma~\ref{lem:bm_simultaneous} and lower the coefficients by Lemma~\ref{lem:fixed_lower_prices}. The scaling of Lemma~\ref{lem:product_erasure} and its unit-price version in Lemma~\ref{lem:az_budget} give
\[
 P\ge\frac{J(U')}{I(U')},\qquad B=\frac{\Gamma(U')-I(U')}{I(U')}.
\]
As in Theorem~\ref{thm:az_ratio}, each price is at most one, so $\Gamma(U')\ge J(U')$ by the marginal square formula. Thus Lemma~\ref{lem:bm_difference} gives
\[
\begin{aligned}
 \min\{P-1,B\}&\ge\frac{J(U')-I(U')}{I(U')}
    >\frac{.0002451988}{1.00008490}>.000245177,\\
 B&<\frac{.02286172}{1.000066873}<.022861 .
\end{aligned}
\]
Since $L=B-(P-1)$, cancelling the common norm gives
\[
 \frac LB\le 1-\frac{J(U')-I(U')}{\Gamma(U')-I(U')}
 <1-\frac{.0002451988}{.02286172}<.989275,
\]
where the second inequality uses Lemma~\ref{lem:bm_difference} and the last follows by multiplication.
\end{proof}

\newpage
\section{The loss and the choice of the profile}\label{sec:profile_and_loss}

\subsection{Prime counts in residue classes}\label{subsec:large_modulus_loss}

\begin{definition}[Profile notation]\label{def:profile_loss_notation}
In Section~\ref{sec:profile_and_loss} fix the tuple and scale of Definition~\ref{def:harmonic_measure_scale}. For a profile $U$ of Definition~\ref{def:full_weight_outer_profile} write $A_U:=\mathcal A_{\{1,\ldots,36\}}(U)$ and denote its score in Definition~\ref{def:full_weight_prime_score_and_loss} by $P_U$.
\end{definition}

\begin{definition}[Prime interval]\label{def:shifted_prime_interval}
For $1\le i\le36$ put $\beta_i(m):=\mathbf 1_{\mathbb P}(m)\mathbf 1_{[x+h_i,2x+h_i)}(m)$. Use $\Delta$ from Definition~\ref{def:progression_discrepancy}.
\end{definition}

\begin{lemma}[Prime discrepancy]\label{lem:shifted_prime_discrepancy}
For $Q\le x$, $(a,Q)=1$ and $\chi$ nonprincipal modulo $Q$, both $|\Delta(\beta_i;Q,a)|$ and $|\sum_m\beta_i(m)\chi(m)|$ are $O(\sqrt{x}(\log x)^4)$.
\end{lemma}
\begin{proof}
For every nonprincipal character $\chi$ modulo $Q$, Lemma~\ref{lem:dirichlet_nonvanishing} gives $L(w,\chi)\ne0$ for $\Re w>1/2$.

Put $\delta:=1/\log x$. For $w=\sigma+it$ with $\sigma>0$, partial summation over periods gives $|L(w,\chi)|\le Q|w|/\sigma$. On the disk about $2+it$ of radius $3/2-\delta/4$ choose the logarithm given at the center by the Euler product. Its real part is at most $O(\log(2Q(2+|t|)))$ and its value at the center is bounded absolutely. The Borel--Carath\'eodory inequality on the disk of radius $3/2-\delta/2$ and Cauchy's derivative estimate with radius $\delta/4$ give
\[
 |L'(w,\chi)/L(w,\chi)|\ll\delta^{-2}\log(2Q(2+|t|))
 \qquad(1/2+\delta\le\sigma\le2).
\]
For a half-integer $y\in[x/2,3x]$ put $c:=1+1/\log x$ and $H:=x^2$. Truncated Perron inversion gives
\[
 \sum_{m\le y}\Lambda(m)\chi(m)
 =-\frac{1}{2\pi\mathrm i}\int_{c-\mathrm i H}^{c+\mathrm i H}
 \frac{L'(w,\chi)}{L(w,\chi)}\frac{y^w}{w}\,\mathrm dw
 +O(x(\log x)^2/H).
\]
Indeed the truncation error is bounded by a constant times
\[
 H^{-1}\sum_{m\ge2}\frac{(y/m)^c\log m}{|\log(y/m)|}.
\]
On $y/2<m<2y$ use $|\log(y/m)|\gg |y-m|/x$ and sum the reciprocal distances. Off this range use $\sum_{m\ge2}m^{-c}\log m\ll(c-1)^{-2}$.

Shift to $\sigma=1/2+\delta$. The horizontal integrals are $O(x(\log x)^3/H)$. Since $x^\delta=\exp(1)$ and $\int_{-H}^H(1+|t|)^{-1}\,\mathrm dt\ll\log x$, the vertical integral is $O(\sqrt{x}(\log x)^4)$. The prime powers of exponent at least two contribute $O(\sqrt{x}(\log x)^2)$. Subtraction at half-integer endpoints and partial summation therefore give $\sum_m\beta_i(m)\chi(m)\ll\sqrt{x}(\log x)^4$ for Definition~\ref{def:shifted_prime_interval}. Orthogonality cancels the principal character in $\Delta$ and proves the bound.
\end{proof}

\subsection{Distribution with a prescribed divisor}\label{subsec:prescribed_divisor_distribution}

\begin{definition}[Scale convention]\label{def:prescribed_scale_convention}
In Sections~\ref{subsec:prescribed_divisor_distribution}--\ref{subsec:prescribed_prime_application} write $e(t):=\exp(2\pi\mathrm i t)$, $n\sim N$ for $N\le n<2N$, and $\ll_\circ$ for a bound allowing $x^\epsilon$ for every fixed $\epsilon>0$. Scales and moduli are polynomially bounded in $x$. Use Lemma~\ref{lem:dirichlet_nonvanishing} for all conductors, including $1$.
\end{definition}

\begin{definition}[A divisor of the modulus]\label{def:prescribed_modulus_split}
Fix $0<\eta<10^{-3}$. For squarefree $b$ put $\theta:=\log_x b$ and $\lambda:=2\theta-1$. Take $.52\le\theta\le .592$ and require a divisor $r\mid b$ with $\lambda+2\eta\le\log_x r\le\lambda+3\eta$. Write $b=rq$.
\end{definition}

\begin{definition}[Smooth convolution]\label{def:prescribed_smooth_convolution}
Use $\alpha,\psi$ at scales $M,N$ as in Definition~\ref{def:coefficient_sequences}, with $MN\asymp x$ and $\psi$ smooth. Let $\mathcal B(N)$ consist of the moduli in Definition~\ref{def:prescribed_modulus_split} satisfying $\log_x N\ge2\theta-3/4+5\eta$.
\end{definition}

\begin{theorem}[One smooth factor]\label{thm:prescribed_smooth_distribution}
For each fixed $K>0$ the convolutions of Definition~\ref{def:prescribed_smooth_convolution} satisfy $\sum_{b\in\mathcal B(N)}\tau(b)^K\max_{a\in A(b)}|\Delta(\alpha*\psi;b,a)|\ll x^{1-\eta/2}$.
\end{theorem}
\begin{proof}
Use $\Delta$ of Definition~\ref{def:progression_discrepancy} and the residue lists of Definition~\ref{def:distribution_residue_classes} for positive order. Choose one unit independently and uniformly from each nonempty prime list. At any $b$ with nonempty list the maximizing class is selected with probability at least $C^{-\omega(b)}$, where $\omega(b)$ counts distinct prime divisors. Thus a uniform bound for one coherent choice costs at most $x^{o(1)}$ including $\tau(b)^K$. Apply Lemma~\ref{lem:prescribed_poisson_saving} below with this choice, using Definition~\ref{def:prescribed_scale_convention} to absorb the loss.
\end{proof}

\begin{definition}[Smooth weights]\label{def:prescribed_weight_convention}
Allow smooth weights on fixed compact subsets of $(0,\infty)$ with every fixed derivative $\ll_\circ1$. Use the same convention for Schwartz functions, with each fixed Schwartz seminorm $\ll_\circ1$. Write $\widehat w(y):=\int w(u)e(-uy)\,\mathrm du$ on the real line.
\end{definition}

\begin{lemma}[Smooth character sums]\label{lem:prescribed_smooth_character}
For $Y\ge1$, compact weights as in Definition~\ref{def:prescribed_weight_convention} and $|t|\le x^{O(1)}$, $|\sum_{n\ge1} w(n/Y)\chi(n)n^{\mathrm i t}|\ll_\circ \sqrt Y+\mathbf1_{\chi\ {\rm principal}}Y(1+|t|)^{-2}$.
\end{lemma}
\begin{proof}
For a primitive nonprincipal character of conductor $f$ put $G(w):=L(w,\chi)$. For the primitive principal character put $G(w):=(w-1)\zeta(w)/(w+1)$. The factor $w-1$ cancels the simple pole of $\zeta$ at $1$. By Lemma~\ref{lem:dirichlet_nonvanishing}, $G$ is holomorphic and nonvanishing in $\Re w>1/2$ in both cases. Take the logarithm from the line $\Re w=2$. It is bounded there and for $0<\epsilon<1/4$ satisfies
\[
 |\log G(\sigma+\mathrm i v)|\ll_\epsilon \log(2f(2+|v|))
 \qquad(1/2+\epsilon/2\le\sigma\le2).
\]
Apply the disk estimate in the proof of Lemma~\ref{lem:shifted_prime_discrepancy} with fixed radii. For the principal character the required polynomial bound follows by subtracting the integral of $u^{-w}$ from the zeta series, with error $O(1+|w|/\sigma)$ for $\sigma>0$.

Apply the three-lines theorem to $\exp((w-\mathrm i v)^2)\log G(w)$ on this strip. At $\sigma=1/2+\epsilon$ the bound is $O_\epsilon((\log(2f(2+|v|)))^{1-c_\epsilon})$ for some $c_\epsilon>0$. Hence $L(1/2+\epsilon+\mathrm i v,\chi)\ll_\circ1$ for polynomially bounded $v$. Missing Euler factors cost at most the divisor count of the modulus.

In Mellin inversion shift the variable $z$ in $Y^z L(z-\mathrm i t,\chi)\int_0^\infty w(u)u^{z-1}\,\mathrm du$ from real part $2$ to $1/2+\epsilon$. Repeated integration by parts permits truncation at a sufficiently large power of $x$ by the preceding polynomial bounds. The integral is $\ll_\circ Y^{1/2+\epsilon}$ and the possible pole at $1+\mathrm i t$ gives the second term by two integrations by parts. Take $\epsilon$ arbitrarily small.
\end{proof}

\subsection{A mean square with two divisibility conditions}\label{subsec:prescribed_mixed_mean}

\begin{definition}[Twisted sums]\label{def:prescribed_twisted_sum}
For the mean square in Section~\ref{subsec:prescribed_mixed_mean} use $H,M\ge1$, $Z:=HM$, a compact smooth weight $w$ of Definition~\ref{def:prescribed_weight_convention} and $|\alpha_m|\ll_\circ1$ on $m\asymp M$. For positive integers $i,j$ put
\[
 F_{\chi,i,j}(u):=\sum_{i\mid h,\ j\mid m} w(h/H)\overline{\alpha_m}\chi(m)e(uhm).
\]
\end{definition}

\begin{lemma}[Spaced points]\label{lem:prescribed_spaced_points}
For points $u$ separated modulo one by $0<\delta\le1$ and coefficients on an interval of length $L\ge1$, $\sum_u|\sum_n a_n e(nu)|^2\ll(\delta^{-1}+L)\sum_n|a_n|^2$.
\end{lemma}
\begin{proof}
Shift the frequencies to $[0,L]$ and denote the resulting polynomial by $G$. Integrate $|G(u)|^2\le |G(v)|^2+2\int_{I_u}|G G'|$ in $v$ on the interval $I_u$ of length $\delta$ about $u$. Sum over the disjoint intervals, divide by $\delta$ and use Cauchy--Schwarz and Parseval with $\|G'\|_2\le2\pi L\|G\|_2$.
\end{proof}

\begin{lemma}[Fixed conductor factor]\label{lem:prescribed_hybrid_sieve}
Fix an integer $f\ge1$, scales $F,V\ge1$ and coefficients $a_n$ on $n\asymp L$. Then $\sum_{k\sim F}\sum_{\chi\bmod fk}^{\mathrm{prim}}\int_{-V}^V|\sum_n a_n\chi(n)n^{\mathrm i t}|^2\,\mathrm dt\ll (fF^2V+L)\sum_n |a_n|^2$.
\end{lemma}
\begin{proof}
For a primitive character $\rho$ modulo $l$ its Gauss sum satisfies
\[
 \sum_{a\bmod l}\overline{\rho(a)}e(an/l)=\rho(n)\tau(\overline\rho),\qquad |\tau(\overline\rho)|^2=l.
\]
The first identity follows by a change of variable on units. For a nonunit $n$ use a unit congruent to one modulo $l/(n,l)$ on which $\rho$ is nontrivial, which exists by primitivity. Parseval gives the second identity. At fixed $t$, apply these identities and enlarge the orthogonality sum to all characters. This bounds the square sum on any subinterval of length $D\ge1$ by the additive square sum at reduced fractions of denominators $fk$. Distinct fractions are separated by at least $1/(4fF^2)$ since their cross differences are divisible by $f$. Apply Lemma~\ref{lem:prescribed_spaced_points}.

Majorize the integral by a nonnegative Schwartz weight $W(t/V)$ with compactly supported Fourier transform, obtained by squaring the modulus of a rescaled Fourier transform of a smooth bump. Only pairs $|\log(n/n')|\ll1/V$ survive. Split the support into intervals of length $1+L/V$. Each meets only a bounded number of other intervals in these pairs. Cauchy--Schwarz for the integrated cross terms reduces to the separate intervals. The preceding bound with $D=1+L/V$ and $\int W(t/V)\,\mathrm dt\ll V$ proves the claim.
\end{proof}

\begin{definition}[Mean over fractions]\label{def:prescribed_fraction_mean}
For $B,V\ge1$ let $\mathcal M_f(B,V;i,j)$ be the sum over $l\sim B$, $(l,f)=1$, reduced residues $u\bmod l$ and primitive $\chi\bmod f$ of
$\int_{-V}^V|F_{\chi,i,j}(u/l+y/Z)|^2\,\mathrm dy$.
\end{definition}

\begin{lemma}[Mixed mean square]\label{lem:prescribed_fraction_mean}
In Definitions~\ref{def:prescribed_twisted_sum} and~\ref{def:prescribed_fraction_mean}, $\mathcal M_f(B,V;i,j)\ll_\circ Z(fB^2V+Z+fBH)/(ij)$.
\end{lemma}
\begin{proof}
Put $a:=(m,l)$, $b:=(h,l/a)$ and $l=abk$. First separate these divisor choices in the square at cost $\tau(l)^2$. Write $m=am'$, $h=bh'$. Then $(m',bk)=(h',k)=1$ and the additive character is $e(uh'm'/k)$. Expand on the units modulo $k$ in multiplicative characters $\rho$. Orthogonality over $u$ gives a multiplier at most
\[
 ab|\tau(\overline\rho)|^2/\varphi(k)\ll_\circ ab/c
\]
when $\rho$ is induced from conductor $k_0$ and $k=ck_0$. Indeed each residue has at most $ab$ lifts. Inclusion and exclusion on $(n,c)=1$ in the Gauss sum leaves only the divisor $c$ by summing over lifts modulo $k_0$. The magnitude is at most $\sqrt{k_0}$ by the proof of Lemma~\ref{lem:prescribed_hybrid_sieve}.

For fixed $a,b,c$ put $H_b:=H/[i,b]$, $M_a:=M/[j,a]$, where brackets denote least common multiples. Separate $e(yhm/Z)$ by Mellin inversion on the product. More precisely, for any coefficients $z_n$ supported on $n\asymp Z$ and of polynomial size,
\[
 \int_{-V}^V |\sum_n z_n e(yn/Z)|^2\,\mathrm dy
 \ll\int_{|t|\le x^\epsilon V}|\sum_n z_n (n/Z)^{\mathrm i t}|^2\,\mathrm dt+O_A(x^{-A}).
\]
Insert a fixed smooth cutoff in $n/Z$ and truncate its Mellin inversion with the exponential by integration by parts. After interchanging the finite sum and integral, Fourier Plancherel in $y$, then Mellin Plancherel on the fixed support, give the inequality. This applies to $n=hm$.

By Lemma~\ref{lem:prescribed_smooth_character} the squared $h'$ sum costs $\ll_\circ H_b+\mathbf1_{k_0=1}H_b^2(1+|t|)^{-4}$. Here $h'$ runs over multiples of $i/(i,b)$, and nonempty scales below one are bounded below by a positive constant. For the first term the $m'$ sum has the primitive twist modulo $fk_0$ induced by $\chi$ and the primitive part of $\rho$. The remaining mask is $(m',bc)=1$. Its coefficients are common to all $k_0$ and have squared norm $\ll_\circ M_a$ on an interval of length $O(M/a)$. Each product twist determines both factors since $(f,k)=1$. Thus Lemma~\ref{lem:prescribed_hybrid_sieve} bounds this part by
\[
 \ll_\circ\sum_{a,b,c}\frac{ab}{c} H_b M_a
 (f(B/(abc))^2 V+M/a)\ll_\circ \frac{Z}{ij}(f B^2V+Z).
\]
For the last step use $[j,a]=ja/(j,a)$, $[i,b]=ib/(i,b)$, $b\ll H$, and $\sum_{n\le X}(n,i)/n\le\tau(i)(1+\log X)$ by divisor expansion. Apply the same bound with $j$.

For $k_0=1$ use orthogonality modulo $f$ at fixed $t$ on the $m'$ sum. Its square sum is $\ll_\circ(f+M/a)M_a$ by counting terms in each class. Since $c=l/(ab)$, the remaining contribution is
\[
 \ll_\circ\sum_{l\sim B}\sum_{ab\mid l}\frac{(ab)^2}{l}H_b^2(f+M/a)M_a
 \ll_\circ \frac{Z^2}{ij}(1+f B/M).
\]
Indeed $\sum_{l\sim B,\,ab\mid l}1/l\ll1/(ab)$ and $(b,i)^2\le i(b,i)$. This proves the estimate since $Z/M=H$.
\end{proof}

\subsection{A square over the complementary modulus}\label{subsec:prescribed_projective_square}

\begin{definition}[Reciprocal sums]\label{def:prescribed_reciprocal_sum}
In Section~\ref{subsec:prescribed_projective_square} take $r\sim R$, $q\sim Q$, $rq$ squarefree and $a_{rq}$ a unit fixed modulo $r$ at $a_r$. Use Definitions~\ref{def:prescribed_twisted_sum} and~\ref{def:divisor_incidence_conventions} and put
\[
 T_{r,q}:=\sum_{(h,m)=1,\ (m,rq)=1} w(h/H)\alpha_m e_{rq}(a_{rq}h/m).
\]
\end{definition}

\begin{definition}[Sizes of the two moduli]\label{def:prescribed_reciprocal_scales}
Assume $Z\ge R$, $Z\sqrt R\le Q^2$ and $H\sqrt R\le Q$. Put $Y:=\sqrt{Z/R}$ and fix a nonnegative smooth weight $W$ with compact support in $(0,\infty)$ majorizing $\mathbf1_{[1,2]}$.
\end{definition}

\begin{lemma}[Mean square of reciprocal sums]\label{lem:prescribed_reciprocal_square}
Under Definitions~\ref{def:prescribed_reciprocal_sum} and~\ref{def:prescribed_reciprocal_scales}, $\sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2 Z$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:prescribed_projective_majorant} below. Lemma~\ref{lem:prescribed_small_denominators} bounds the principal terms and the cost of dropping the frequency weight on the other terms. Lemma~\ref{lem:prescribed_conductor_average} bounds the resulting nonprincipal sum. The divisibility conditions there cost at most $\sum_{i,j\ll H}1/(ij)\ll_\circ1$.
\end{proof}

\begin{definition}[Frequency weight]\label{def:prescribed_frequency_weight}
For $q\ge1$ and $s\bmod rq$ put $n:=(q,s)$, $t:=q/n$ and
\[
 \omega_q(s):=\prod_{p\mid n,\ p\nmid t}\frac p{p+1}
 \sum_{l\mid n,\ (l,t)=1,\ lt\ge Y}\frac{\mu^2(l)}l.
\]
\end{definition}

\begin{definition}[Product of twisted sums]\label{def:prescribed_twisted_product}
With $F$ from Definition~\ref{def:prescribed_twisted_sum} write $G_{\chi,i,j}(u):=F_{\chi,i,j}(u)\overline{F_{\bar\chi,j,i}(u)}$. Put $G_\chi:=\sum_{i,j\ll H}\mu(i)\mu(j)G_{\chi,i,j}$, including all divisors of the occurring $h$.
\end{definition}

\begin{definition}[Average over frequencies]\label{def:prescribed_frequency_average}
For $\chi\bmod r$ and weights $v_q(s)$ write
\[
 \mathcal A_r(\chi,v,G):=\sum_{q\ge1} W(q/Q)\sum_{s\bmod rq}v_q(s)\chi(s)G(s/(rq)).
\]
\end{definition}

\begin{lemma}[Positive majorant]\label{lem:prescribed_projective_majorant}
With the weights and sums of Definitions~\ref{def:prescribed_frequency_weight}--\ref{def:prescribed_frequency_average}, each squarefree $r\sim R$ satisfies $\sum_q |T_{r,q}|^2\le\varphi(r)^{-1}\sum_{\chi\bmod r}\overline{\chi(a_r)}\mathcal A_r(\chi,\omega,G_\chi)$.
\end{lemma}
\begin{proof}
Write $z=(h,m)$, $z'=(h',m')$, $D:=hm'-h'm$. Initially $(h,m)=(h',m')=1$ and $(mm',r)=1$. Associate to $z$ its projective class $[h:m]$ at each $p\mid q$. The factor of the phase modulo $p$ is a nonconstant additive character of $h/m$ on the $p$ finite classes, extended by zero at infinity. It has sum zero and squared norm $p$. Project off constants in every factor and apply Cauchy--Schwarz. For squarefree $rq$ this bounds $|T_{r,q}|^2$ by the quadratic form in $w(h/H)\alpha_m$ with kernel
\[
 e_r(a_r D/(qmm'))\prod_{p\mid q} p(\mathbf1_{p\mid D}-1/(p+1)).
\]
Here $p\mid D$ is equality of the two classes. We extend the bound to a sum over all $q$ by adding nonnegative forms.

For $p^j\Vert q$, $p\nmid r$, put $c_l(D):=\sum_{u\bmod l}^{*}e_l(uD)$, summing over units. Use the following kernels indexed by $0\le k\le j$,
\[
 K_{p,0}:=p/(p+1),\qquad K_{p,1}:=c_p(D)+1/(p+1),\qquad K_{p,k}:=c_{p^k}(D)\quad(k\ge2).
\]
The first two are positive semidefinite by constancy and the preceding projection. For $k\ge2$ the kernel is $p^k\mathbf1_{p^k\mid D}-p^{k-1}\mathbf1_{p^{k-1}\mid D}$. Each projective class modulo $p^{k-1}$ has $p$ lifts, by normalizing either unit coordinate. Cauchy--Schwarz on these lifts proves positivity.

For $p\mid r$ put $j:=\operatorname{ord}_p q$, $b_p:=rq/p^{j+1}$. Use only index $k=j$, with kernel
\[
 \sum_{s\bmod p^{j+1},\ smm'\equiv a_r\bmod p} e_{p^{j+1}}(sD/b_p)
 =p^j\mathbf1_{p^j\mid D}\,e_{p^{j+1}}(a_r(h/m-h'/m')/b_p).
\]
This is the geometric sum over the lifts of $a_r/(mm')$ modulo $p$. The right side is positive semidefinite by diagonal conjugation of an equality kernel.

Multiply the kernels over primes and sum over index choices with $\prod p^k\ge Y$. Products preserve positivity by tensoring Gram vectors. For squarefree $rq$ with $q\sim Q$ the original term occurs since $Q\ge Y$. Thus we may sum the enlarged forms with weight $W(q/Q)$.

At a prime outside $r$ a nonzero local frequency occurs only at the index of its conductor, with coefficient one. A zero frequency has coefficients $p/(p+1)$ and $1/(p+1)$ at indices zero and one. Consequently the coefficient of $e_{rq}(sD)$ is $\mathbf1_{smm'\equiv a_r\bmod r}\omega_q(s)$ by Definition~\ref{def:prescribed_frequency_weight}. Indeed the obligatory indices give $t=q/(q,s)$, and choosing index one at additional primes gives the divisor $l$ with relative weight $1/l$.

Expand the congruence by character orthogonality. Expand the two coprimality conditions by $i\mid(h,m)$ and $j\mid(h',m')$ with weights $\mu(i)\mu(j)$. Pair $h$ with $m'$ and $h'$ with $m$ in $D$. This gives exactly Definitions~\ref{def:prescribed_twisted_product} and~\ref{def:prescribed_frequency_average}.
\end{proof}

\begin{lemma}[Small denominators]\label{lem:prescribed_small_denominators}
For $r\sim R$ the principal term and the sum over nonprincipal $\chi$ with weight $\omega-1$ in Lemma~\ref{lem:prescribed_projective_majorant} are each $\ll_\circ Q^2Z$ in absolute value.
\end{lemma}
\begin{proof}
For fixed $i,j$ and $t\sim T$, the reduced fractions $u/(rt)$ are spaced by at least $1/(4rT^2)$. The Fourier coefficients of $F_{\chi,i,j}$ have squared sum $\ll_\circ Z/(ij)$ by counting factorizations of $hm$. Thus by Lemma~\ref{lem:prescribed_spaced_points} and Cauchy--Schwarz,
\[
 \sum_{t\sim T}\sum_{u\bmod rt}^{*}|G_{\chi,i,j}(u/(rt))|\ll_\circ (Z+rT^2)Z/(ij).
\]
Put $q=nt$, $s=nu$ with $n=(s,q)$. Nonzero terms have $(n,r)=1$ and $(u,rt)=1$. The weight in Definition~\ref{def:prescribed_frequency_weight} is at most one, equals one for $t\ge Y$ and is $\ll_\circ t/Y$ otherwise, by summing over $l\ge Y/t$. The principal term after division by $\varphi(r)$ is therefore bounded, on each scale, by
\[
 \ll_\circ \frac{Q}{rT}\min(1,T/Y)(Z+rT^2)Z\ll_\circ Q^2Z,
\]
using $Z=RY^2$, $T\ll Q$, $Y\le Q$ and the harmonic sums in $i,j$.

For nonprincipal $\chi$ only $t<Y$ occurs in the difference. At fixed $t,u$, the weight $\omega_{nt}(nu)-1$ equals
\[
 -\prod_{p\mid n,\ p\nmid t}(1-1/(p+1))
 \sum_{l\mid n,\ (l,t)=1,\ lt<Y}\mu^2(l)/l
\]
when $\chi(n)\ne0$. Expand the product by squarefree divisors $v$ of $n$. The coefficients are bounded by $1/v$. For each $l,v$ the sum of $\chi(n)W(nt/Q)$ over multiples of $[l,v]$ is $\ll_\circ\sqrt r$. To see this, remove the extra coprimality masks of the inducing primitive character by inclusion and exclusion. On each progression of multiples, factor out the multiplier. For a primitive nonprincipal character of conductor $f$ and a scale $U$ the Fourier expansion from Lemma~\ref{lem:prescribed_hybrid_sieve} and Poisson summation give the bound
\[
 \frac U{\sqrt f}\sum_{k\ne0}|\widehat W(kU/f)|\ll\sqrt f.
\]
Summing $1/(lv)$ costs $x^{o(1)}$. The spaced point bound with $T\le Y$ now gives $\ll_\circ\sqrt R Z^2$ after averaging over characters and summing $i,j$. This is $\ll_\circ Q^2 Z$ by Definition~\ref{def:prescribed_reciprocal_scales}.
\end{proof}

\subsection{Averaging the remaining characters}\label{subsec:prescribed_remaining_characters}

\begin{definition}[Smoothing a frequency]\label{def:prescribed_frequency_smoothing}
Retain the scales of Section~\ref{subsec:prescribed_projective_square}. Choose an even Schwartz function $K$ with $\widehat K$ smooth, compactly supported and equal to one on $[-C,C]$, where the frequencies of every $G_{\chi,i,j}$ have modulus at most $CZ$.
\end{definition}

\begin{definition}[Induced characters]\label{def:prescribed_induced_characters}
For a nonprincipal character modulo squarefree $r$ let $\chi^*$ have conductor $f>1$ and induce $\chi$. Write $r=fc$. For $l\mid c$ put $a:=c/l$ and
\[
 \Phi(u):=\sum_{q\ge1} W(q/Q)\sum_{n\in\mathbb Z}\chi^*(n)K(Z(n/(faq)-u)).
\]
\end{definition}

\begin{lemma}[Two Poisson summations]\label{lem:prescribed_double_poisson}
For $G=G_{\chi,i,j}$ the contribution of $l$ to $\mathcal A_r(\chi,1,G)$ is $\mu(l)\chi^*(l) Z\int_0^1 G(u)\Phi(u)\,\mathrm du$.
\end{lemma}
\begin{proof}
Convolution on the circle with the periodization of $ZK(Zu)$ fixes $G$ by Definition~\ref{def:prescribed_frequency_smoothing}. Sum over all lifts of $s\bmod rq$ and use
$\chi(s)=\chi^*(s)\sum_{l\mid(c,s)}\mu(l)$. Putting $s=ln$ gives Definition~\ref{def:prescribed_induced_characters} and the asserted formula.

For use in Lemma~\ref{lem:prescribed_rational_arcs} put $T:=Z/(aQ)$. On residue classes modulo $f$ apply Poisson summation in $n$. The Gauss sum identity in the proof of Lemma~\ref{lem:prescribed_hybrid_sieve} gives
\[
 \Phi(u)=\frac{a\tau(\chi^*)}{Z}\sum_{k\ne0}\overline{\chi^*(k)}
 \sum_{q\ge1} q W(q/Q)\widehat K(aqk/Z)e(-akqu).
\]
There is no constant term because $f>1$. Poisson summation in $q$ gives
\[
\begin{aligned}
 \Phi(u)&=\frac{aQ^2\tau(\chi^*)}{Z}\sum_{k\ne0}\sum_{b\in\mathbb Z}\overline{\chi^*(k)}\,W_1(k/T,Q(aku-b)),\\
 W_1(y,z)&:=\int vW(v)\widehat K(yv)e(-zv)\,\mathrm dv.
\end{aligned}
\]
The first argument has bounded support. Integration by parts in $v$ gives rapid decay in the second argument with every fixed derivative.
\end{proof}

\begin{definition}[Reduced centers]\label{def:prescribed_reduced_centers}
In the proof of Lemma~\ref{lem:prescribed_double_poisson} write $(k,b)=n(t,b_1)$ with $t>0$, $(t,b_1)=1$ and $n\ne0$. Put $g:=(a,b_1)$, $d:=a/g$, $v:=b_1/g$. The center is $v/(dt)$, with $(v,dt)=1$ and $(dt,f)=1$ on nonzero terms.
\end{definition}

\begin{definition}[Scales of the centers]\label{def:prescribed_arc_scales}
Use $l\sim L$, $g\sim G$, $d\sim D$, $t\sim B$ and $1+Z|u-v/(dt)|\sim V$ with dyadic scales. Put $P:=Z/(GDQBV)$. Thus $fLGD\asymp R$.
\end{definition}

\begin{lemma}[Cancellation at a reduced center]\label{lem:prescribed_rational_arcs}
Up to negligible errors one may take $x^{-\epsilon}\le P\ll x^\epsilon fD$. In the last sum for $\Phi$, the sum in $n$ at each center is $\ll_\circ\sqrt P$ before the prefactor.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prescribed_reduced_centers} and~\ref{def:prescribed_arc_scales}. The maximum absolute argument of $W_1$ is comparable to
\[
 |n|\max(t/T,Qat|u-v/(dt)|)\asymp |n|/P.
\]
Split the two signs and take a smooth dyadic partition $|n|\asymp U$. After rescaling, every fixed derivative of the weight is $O_{A}((1+U/P)^{-A})$ for each $A>0$, increasing the decay exponent before differentiation. Lemma~\ref{lem:prescribed_smooth_character} gives $\ll_\circ\sqrt U(1+U/P)^{-A}$, since $\chi^*$ is nonprincipal. Summing proves the bound. For $P<x^{-\epsilon}$ the contribution saves every power of $x$. These truncations cost only polynomially many terms since $|k|\ll T$ and rapid decay permits truncating $|b|$ at a sufficiently large power of $x$.

For the upper cutoff return first to the original $\Phi$. Outside the union of the intervals
\[
 |u-m/(faq)|\le x^\epsilon/Z,\qquad (m,f)=1,\quad q\asymp Q,
\]
the entire function is $O_A(x^{-A})$ for all $A$. Restrict the integral to this union before using Poisson summation. On it $mdt-vfaq$ cannot vanish, since it is a unit modulo every prime of $f$. Thus
\[
 \frac1{faqdt}\le |m/(faq)-v/(dt)|\ll x^\epsilon V/Z.
\]
Substitution gives $P\ll x^\epsilon fD$.
\end{proof}

\begin{lemma}[Removing a varying mask]\label{lem:prescribed_mask_average}
In Lemma~\ref{lem:prescribed_fraction_mean} one may restrict $m$ to $(m,c)=1$ with $c$ varying with the fraction and character, provided $c\le x^{C}$ for a fixed $C$.
\end{lemma}
\begin{proof}
Expand the mask by $j'\mid(c,m)$. Apply Cauchy--Schwarz at cost $\tau(c)$, then sum over all $j'\le x^C$ after dropping $j'\mid c$ in the nonnegative sums. Lemma~\ref{lem:prescribed_fraction_mean} now has $[j,j']$ in place of $j$. The extra factor is at most $\sum_{j'\le x^C}(j,j')/j'\le\tau(j)(1+C\log x)$.
\end{proof}

\begin{lemma}[Average at fixed conductor]\label{lem:prescribed_conductor_average}
For fixed $f>1$, the sum of $|\mathcal A_r(\chi,1,G_{\chi,i,j})|/\varphi(r)$ over squarefree $r\sim R$ and characters of conductor $f$ is $\ll_\circ RQ^2 Z/(fij)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:prescribed_double_poisson} and the bounds in Lemma~\ref{lem:prescribed_rational_arcs}. On each block, after the normalization $Z/\varphi(r)$ the factor outside the integral is bounded by
\[
 \ll_\circ \frac{aQ^2\sqrt f}{r}\sqrt P\ll_\circ\frac{Q^2\sqrt P}{L\sqrt f}.
\]
Fix $l,g$ in their blocks. Keep $d$ variable. The reduced denominators $dt\asymp DB$ have at most $\tau(dt)$ decompositions, each determining $a=gd$ and $r=flgd$. Each residue $v\bmod dt$ has $O(x^\epsilon)$ relevant lifts since $V/Z\ll x^\epsilon/(GDQB)$ and $0\le u\le1$. For each lift set $y=Z(u-v/(dt))$, so $|y|\le2V$.

Apply Cauchy--Schwarz to the two factors of $G_{\chi,i,j}$ over $d,t,v,\chi^*,y$. The extra condition $(m,c)=1$ in the inducing character is precisely the mask in Lemma~\ref{lem:prescribed_mask_average}. Hence Lemma~\ref{lem:prescribed_fraction_mean}, with denominator scale comparable to $DB$ and integration length $4V$, bounds the sum of the absolute integrals for these $l,g$ by
\[
 \ll_\circ\frac{fD^2B^2V+Z+fDBH}{ij}.
\]
Here $\mathrm du=\mathrm dy/Z$ cancels the factor $Z$ in the mixed mean. The interchange of $i,j$ and conjugation of the primitive characters preserve the bound.

Sum over $O(LG)$ choices and divide by $RQ^2 Z/(fij)$. Since $R\asymp fLGD$, the three resulting terms are
\[
 \frac{\sqrt{fP}\,DB^2V}{LZ},\qquad
 \frac{\sqrt P}{L\sqrt f D},\qquad
 \frac{\sqrt{fP}\,BH}{LZ}.
\]
Use $P\ge x^{-\epsilon}$ and $BV=Z/(GDQP)$ in the first and third terms. They are at most a constant times
\[
 x^{3\epsilon/2}\frac{\sqrt f Z}{LG^2 DQ^2},\qquad
 x^{\epsilon/2}\frac{\sqrt f H}{LGDQ},
\]
respectively. Both are $\ll_\circ1$ by Definition~\ref{def:prescribed_reciprocal_scales}. For the middle term use $P\ll x^\epsilon fD$. Take $\epsilon$ arbitrarily small and sum the logarithmically many blocks. Finally $\sum_{1<f\le2R}1/f\ll\log(2R)$, giving the nonprincipal estimate used in Lemma~\ref{lem:prescribed_reciprocal_square}.
\end{proof}

\begin{lemma}[Saving for a coherent class]\label{lem:prescribed_poisson_saving}
For Definition~\ref{def:prescribed_smooth_convolution} and one coherent unit class $a_b$, $\sum_{b\in\mathcal B(N)}|\Delta(\alpha*\psi;b,a_b)|\ll x^{1-3\eta/4}$.
\end{lemma}
\begin{proof}
Choose one split per modulus as in Definition~\ref{def:prescribed_modulus_split}. Poisson summation on the progression in the smooth variable gives
\[
 \Delta(\alpha*\psi;b,a_b)=\frac{N}{b}\sum_{(m,b)=1}\alpha_m
 \sum_{h\ne0}\widehat\psi(hN/b)
 (e_b(a_b h/m)-c_b(h)/\varphi(b)).
\]
Here $c_b$ is the sum over units in the proof of Lemma~\ref{lem:prescribed_projective_majorant}. The constant terms cancel. For squarefree $b$, $|c_b(h)|\le(b,h)$ by the prime factors. Expanding the gcd by divisors gives
\[
 \sum_{h\ne0}|\widehat\psi(hN/b)|(b,h)
 \le\sum_{d\mid b}d\sum_{k\ne0}|\widehat\psi(kdN/b)|\ll_\circ b/N.
\]
Thus the terms with $c_b$ cost $\ll_\circ M$ in total by summing $1/\varphi(b)\le\tau(b)/b$.

Fix $\epsilon=\eta/10$. Split $r\sim R$, $q\sim Q$, separate the two signs and take a smooth partition of $|h|$ at scales $1\le H\ll x^\epsilon RQ/N$. The rest costs $O_A(x^{-A})$ for every $A$ by rapid decay. After extracting $N/(RQ)$ the weight at $z=|h|/H$, $y=b/(RQ)$ is
\[
 w_y(z):=\phi(z)y^{-1}\widehat\psi(\pm HNz/(RQy)),\qquad 1\le y\le4,
\]
with a fixed smooth cutoff $\phi$ away from zero. Both $w_y$ and $\partial_y w_y$ satisfy Definition~\ref{def:prescribed_weight_convention} uniformly by rapid decay. Use $w_y=w_1+\int_1^4\mathbf1_{v\le y}\partial_v w_v\,\mathrm dv$. Thus the remaining dependence on $b$ only restricts the set of moduli. The sign may be absorbed into the coherent class.

Write $\rho:=\log_x R$, $\gamma:=\log_x N$. Up to $O(1/\ell)$ in exponents, $\log_x(RQ)=\theta$ and $\lambda+2\eta\le\rho\le\lambda+3\eta$. Hence
\[
\begin{aligned}
 \log_x(HM\sqrt R/Q^2)&\le1-\theta-2\gamma+5\rho/2+\epsilon+o(1)
 \le-5\eta/2+\epsilon+o(1),\\
 \log_x(H\sqrt R/Q)&\le3\rho/2-\gamma+\epsilon+o(1)
 \le\theta-3/4+\epsilon+o(1).
\end{aligned}
\]
Extract $g=(|h|,m)$ and cancel it in the phase, since $(g,b)=1$. This gives Definition~\ref{def:prescribed_reciprocal_sum} at scales $H/g,M/g$ with coefficients $\alpha_{gm}$, imposing $(g,b)=1$ outside. A nonempty scale below one may be replaced by one with a bounded rescaling. Since $g\ll H$ and $M/H\gg x^{1-\theta-\epsilon}\gg R$, all three hypotheses of Definition~\ref{def:prescribed_reciprocal_scales} hold with room for constant factors.

Apply Lemma~\ref{lem:prescribed_reciprocal_square}, with the character average of Section~\ref{subsec:prescribed_remaining_characters}, and Cauchy--Schwarz over the $O(RQ)$ pairs. Summing over $g$ costs a harmonic sum. The resulting bound on each block is
\[
 \ll_\circ\frac{N}{RQ}\sum_{g\ll H}\sqrt{RQ\cdot RQ^2 HM/g^2}
 \ll_\circ x^{(1+\epsilon)/2}RQ/\sqrt R\ll_\circ x^{1-\eta+\epsilon/2}.
\]
Summing the logarithmically many scales proves the assertion.
\end{proof}

\subsection{Prime sums on moduli with specified divisors}\label{subsec:prescribed_prime_application}

\begin{definition}[Divisor requirements]\label{def:prescribed_prime_divisors}
Fix $\eta:=10^{-6}$. For squarefree $b$ retain $\theta,\lambda$ of Definition~\ref{def:prescribed_modulus_split}. A split at $\gamma$ is $b=rq$, $u\mid r$, $v\mid q$ with
\[
 \gamma-\log_x r\in[2,3]\eta,\quad \log_x u-2\lambda\in[6,7]\eta,\quad \log_x v-\lambda/2\in[1.6,1.9]\eta.
\]
\end{definition}

\begin{definition}[Moduli for prime sums]\label{def:prescribed_prime_moduli}
Put $a(\theta):=.30+2\lambda+30\eta$. For $.52\le\Theta\le.52565$ let $\mathcal B_*(\Theta)$ consist of squarefree $b$ with $.52\le\theta\le\Theta$ admitting a split of Definition~\ref{def:prescribed_prime_divisors} for every $a(\theta)\le\gamma\le1/2$.
\end{definition}

\begin{definition}[Discrepancy on a family]\label{def:prescribed_family_estimate}
For a set $\mathcal B$ of squarefree moduli write $f\in\mathcal E(\mathcal B)$ for the bound of Definition~\ref{def:divisor_discrepancy_distribution} with $\mathcal D_j$ replaced by $\mathcal B$ and the residue lists for $j>0$.
\end{definition}

\begin{lemma}[Smooth range]\label{lem:prescribed_smooth_range}
For $\alpha,\psi,M,N$ of Definition~\ref{def:prescribed_smooth_convolution}, $\alpha*\psi\in\mathcal E(\mathcal B_*(\Theta))$ if $\log_x N\ge 2\Theta-3/4+5\eta$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:prescribed_prime_moduli}, $a(\theta)\le .40263<1-\theta\le1/2$. At $\gamma=1-\theta$ the complementary divisor $q$ has exponent in $\lambda+[2,3]\eta$. Use this $q$ as the prescribed divisor in Theorem~\ref{thm:prescribed_smooth_distribution}. Its power saving gives Definition~\ref{def:prescribed_family_estimate}.

At $\Theta=.52565$ the lower endpoint is $.301305$. At this modulus exponent Lemma~\ref{lem:single_smooth_factor_estimate} requires $2\omega>.02565$ by Definition~\ref{def:divisor_discrepancy_moduli}, hence $\log_x N>.25+7\omega+2\delta>.339775$. The present smooth estimate only uses the single divisor $q$ above.
\end{proof}

\begin{lemma}[Bilinear range]\label{lem:prescribed_bilinear_range}
For Definition~\ref{def:divisor_incidence_coefficients}, $\alpha*\beta\in\mathcal E(\mathcal B_*(\Theta))$ if $a(\Theta)\le\gamma:=\log_x N\le1/2$.
\end{lemma}
\begin{proof}
Use one split at $\gamma$ per modulus. In Definitions~\ref{def:divisor_incidence_moduli} and~\ref{def:divisor_incidence_divisors} take $d=r/u$ and $v_*=w_*=v$. Subdivide $r,q,d,v$ dyadically. Within each block we can fix one $d$ per $r$ and one $v$ per $q$ among the choices in the block, since only their sizes and divisibility enter. This changes exponents by $O(1/\ell)$, suppressed below. Write
\[
\begin{aligned}
 e'&:=\gamma-\log_x r, & h_0&:=\lambda+e',\\
 \rho&:=\log_x u-2\lambda-e'\in[3,5]\eta, &
 \xi&:=2\log_x v-h_0\in[.2,1.8]\eta.
\end{aligned}
\]
The exponents of $R,Q$ are $\gamma-e',\theta-\gamma+e'$. Thus $R\ll Nx^{-2\eta}$, $Q\le N$, $RQ^2\le x^{.69}$ and $RQ\gg x^{.52}$ since $\gamma\ge.38003$. The exponents of $H_0,S_*,\Delta$ are $h_0,h_0+\xi,\gamma-2h_0-\rho$. In particular $J=1+O(x^{\xi-\rho})=O(1)$ and $K$ has exponent $1-2\gamma+4h_0+\xi+\rho$.

In Definition~\ref{def:divisor_incidence_scale_conditions} the first two exponents are $-\xi,-\rho$. Since $\gamma\ge .30+2\lambda+30\eta$, the other two satisfy
\[
\begin{aligned}
 4h_0-2\gamma+.5+(\xi+\rho)/2
 &\le-.1+(-60+12+3.4)\eta,\\
 10h_0-5\gamma+1.5+(3\xi+5\rho)/2
 &\le(-150+30+15.2)\eta.
\end{aligned}
\]
Thus $c=\eta/10$ works for large $x$. Lemma~\ref{lem:divisor_incidence_two_divisors} gives arbitrary logarithmic savings for a coherent class, including the sum over blocks.

To insert weights and maxima, first take $\tau(b)\le\ell^D$. The random choice in the proof of Theorem~\ref{thm:prescribed_smooth_distribution} costs at most $\tau(b)^{\log_2 C}$ since $b$ is squarefree. Absorb all fixed logarithmic powers. On the complement, Lemmas~\ref{lem:divisor_discrepancy_convolution} and~\ref{lem:divisor_moment_bounds} bound each discrepancy by $O((x/b)\tau(b)^{C'}\ell^{C'})$, using a constant multiple of $x$ for the support. Insert $\tau(b)\ell^{-D}$ and use $\sum_{b\le x}\tau(b)^E/b\ll_E\ell^{O_E(1)}$ by partial summation of the divisor moments. Take $D$ sufficiently large.
\end{proof}

\begin{definition}[Factor exponents]\label{def:prescribed_local_exponents}
For the convolution $F$ of Definition~\ref{def:divisor_discrepancy_localized_factors} write $N_j\ge1$ for its scales, $X:=\prod_j N_j$ and $t_j:=\log_X N_j$. Thus $\sum_j t_j=1$.
\end{definition}

\begin{lemma}[Two tests for a product]\label{lem:prescribed_local_tests}
We have $F\in\mathcal E(\mathcal B_*(\Theta))$ if some $t_j\ge2\Theta-3/4+6\eta$ or some subsum belongs to $[a(\Theta)+\eta,1/2]$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:prescribed_local_exponents}, the conversion to base $x$ costs $O(1/\ell)$. In the first case a factor with the indicated exponent cannot have a truncated M\"obius multiplier unless the product vanishes. Apply Lemma~\ref{lem:prescribed_smooth_range} with the convolution of the other factors, using the convolution unit for an empty list.

In the second case use the subsum as the scale exponent of $\beta$. Its group contains a factor of scale at least $x^\kappa$ for some fixed $\kappa>0$ since the number of factors is bounded. This factor has property $S$ by Lemma~\ref{lem:divisor_discrepancy_smooth_cutoffs}. Both groups satisfy the coefficient bounds and $\beta$ inherits $S$ by Lemma~\ref{lem:divisor_discrepancy_convolution}. A scale between $\sqrt x$ and $2\sqrt x$ may be taken at $\sqrt x$ by changing the support constants. Apply Lemma~\ref{lem:prescribed_bilinear_range}.
\end{proof}

\begin{lemma}[All products]\label{lem:prescribed_local_products}
Every $F$ of Definition~\ref{def:prescribed_local_exponents} belongs to $\mathcal E(\mathcal B_*(.52499))$.
\end{lemma}
\begin{proof}
Here $2\Theta-3/4+6\eta=.299986$ and $a(\Theta)+\eta=.399991$. By Lemma~\ref{lem:prescribed_local_tests} and complementation we may suppose each $t_j<.3$ and no subsum lies in $[.4,.6]$. Take a largest subsum $t<.4$. The complement has sum $1-t>.6$, hence at least three terms. Each exceeds $.6-t>.2$ by maximality and the excluded interval. Any two then have sum in $(.4,.6)$, a contradiction.
\end{proof}

\begin{definition}[Two exceptional configurations]\label{def:prescribed_exceptions}
For the exponents in Definition~\ref{def:prescribed_local_exponents} consider three terms in $(.29604,.30131)$ with all pair sums $>.59735$, or five in $(.19470,.20795)$ with all pair sums $<.40265$.
\end{definition}

\begin{lemma}[Products through exponent $.52565$]\label{lem:prescribed_upper_products}
Outside Definition~\ref{def:prescribed_exceptions}, $F\in\mathcal E(\mathcal B_*(.52565))$.
\end{lemma}
\begin{proof}
Here $2\Theta-3/4+6\eta=.301306$ and $a(\Theta)+\eta=.402631$. By Lemma~\ref{lem:prescribed_local_tests} we may assume all terms are below $.30131$ and no subsum lies in $[.40265,.59735]$. Take a largest subsum $t<.40265$ and denote the complementary list by $U$. For $y\in U$ we have $t+y>.59735$, hence $y>.19470$ and the other terms of $U$ sum to less than $.40265$. Thus $U$ has two or three terms.

Fix $y\in U$. Starting at $y$, add the terms of the subsum $t$ in decreasing order. The final sum exceeds $.59735$. The step across the excluded interval must add more than $.19470$.

If $U$ has two terms, both exceed $.59735-.30131=.29604$. Let $z$ be the largest term of the subsum. Then $z>.19470$, so its sum with either term of $U$ exceeds $.40265$ and must exceed $.59735$. In particular $z>.29604$, giving the first configuration.

If $U$ has three terms, each pair sums to less than $.40265$. Each term is therefore below $.40265-.19470=.20795$. For any term $z$ of the subsum, $z+y<.30131+.20795<.59735$, hence $z+y<.40265$ and $z<.20795$. The first addition cannot cross the interval. Thus the first two terms added both exceed $.19470$. Together with $U$ they give five terms, every pair summing to less than $.40265$ by exclusion. This is the second configuration. All the indicated factors in either case are smooth on nonzero products by the M\"obius cutoff.
\end{proof}

\begin{lemma}[Passage to primes]\label{lem:prescribed_prime_transfer}
If every localized product of Definition~\ref{def:prescribed_local_exponents} lies uniformly in $\mathcal E(\mathcal B_*(\Theta))$, then so does each $\beta_i$ of Definition~\ref{def:shifted_prime_interval}.
\end{lemma}
\begin{proof}
Take an arbitrary interval in $[x,2x)$ and put $h=\ell^{-D}$. Apply the identity and smooth partition in the proof of Lemma~\ref{lem:divisor_discrepancy_products_with_sharp_cuts} to $\Lambda$ on this interval. In detail, with $\mu_0=\mu\mathbf1_{m\le (2x)^{1/20}}$ use
\[
 \Lambda=\sum_{j=1}^{20}(-1)^{j-1}\binom{20}j
 \mu_0^{*j}*\mathbf1^{*(j-1)}*\log.
\]
Each argument lies within $h$ in logarithm of its scale. On the $\ell^{O_D(1)}$ boxes inside the interval we have the asserted bound by hypothesis with a larger saving exponent. The logarithm belongs to the smooth weight. All boxes meeting an endpoint have product within $O(hx)$ of it. By the nonnegative partition of unity their aggregate absolute contribution at $m$ is at most $O(\tau(m)^{40}\ell)$, independently of $D$.

Each residue class modulo $b$ contains $O(1+hx/b)=O(hx/b)$ integers in these two strips. Cauchy--Schwarz and Lemma~\ref{lem:divisor_moment_bounds} on the full interval up to $3x$ give the bound
\[
 \ll (hx/b)^{1/2}((x/b)\tau(b)^C\ell^C)^{1/2}
\]
for the strips in one class and hence also for their coprime mean. After weighting and summing as in Lemma~\ref{lem:prescribed_bilinear_range}, choose $D$ sufficiently large. This proves the estimate for $\Lambda$ uniformly in the endpoints.

For prime squares in a unit class there are at most $2^{\omega(b)}$ roots modulo squarefree $b$, each contributing $O((1+\sqrt x/b)\ell)$. Higher powers contribute $O(x^{1/3}\ell^2)$ even without a congruence. These bounds also hold for the means. Summed with the weights they cost $\ll_\circ x^{.52565+1/3}$. Partial summation with $1/\log m$ gives the prime indicator. Shifting the endpoints by $h_i$ changes $O(1)$ integers per modulus, which is admissible.
\end{proof}

\begin{theorem}[Prime distribution with specified divisors]\label{thm:prescribed_prime_distribution}
Each $\beta_i$ lies in $\mathcal E(\mathcal B_*(.52499))$, and in $\mathcal E(\mathcal B_*(.52565))$ if both cases of Definition~\ref{def:prescribed_exceptions} satisfy the latter bound uniformly.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:prescribed_prime_transfer} to Lemma~\ref{lem:prescribed_local_products} for the first assertion and to Lemma~\ref{lem:prescribed_upper_products} with the additional hypothesis for the second. At the higher endpoint both exceptions occur in the scale tests. For the lists $(.299,.299,.299,.103)$ and $(.2,.2,.2,.2,.2)$, the largest subsums below $1/2$ are $.402$ and $.4$, respectively. Both are below $a(.52565)=.40263$, and every individual term is below $.301305$. Adding zero exponents leaves these comparisons unchanged.
\end{proof}

\subsection{A triangular range from two ordered lists}\label{subsec:two_ordered_lists}

\begin{definition}[Lengths of a list]\label{def:two_list_lengths}
In Section~\ref{subsec:two_ordered_lists} and below use the scale of Definition~\ref{def:harmonic_measure_scale}. For a list of prime factors of total length $v\le .2852$ set $A(y):=\sum_{p\ge x^y}\log_x p$ on the list with multiplicity. Put $\epsilon:=10^{-9}$.
\end{definition}

\begin{definition}[Ordered lists]\label{def:two_list_condition}
A list of Definition~\ref{def:two_list_lengths} is allowed if its largest length is at most $.15$, $A(.057)\le .1997$ and $A(y)+1.5y\le\max\{v,.23977,.21479+y\}$ for $\epsilon\le y<.057$. The empty list is allowed.
\end{definition}

\begin{definition}[Moduli from two lists]\label{def:two_list_moduli}
For allowed lists of products $d_1,d_2$ with $v_1+v_2\le .52497$ collect all squarefree $b_0\mid W_0d_1d_2$ in $\mathcal Q$. For $b_0\in\mathcal Q$ an enlargement is $b_*=b_0c$ squarefree with every prime of $c$ at most $x^\epsilon$ and $.52497999\le\theta:=\log_x b_*\le .52498$.
\end{definition}

\begin{definition}[Four prescribed lengths]\label{def:two_list_capacities}
For an enlargement of Definition~\ref{def:two_list_moduli} take $\eta=10^{-6}$, $\lambda=2\theta-1$ and $.30+2\lambda+30\eta\le\gamma\le .5$. Set
\[
 (a_1,a_2,a_3,a_4):=(\gamma-2\lambda-9\eta,2\lambda+6.5\eta,.5-\gamma+.75\eta,\lambda/2+1.75\eta).
\]
\end{definition}

\begin{lemma}[Factors of length at least $.057$]\label{lem:two_list_large}
All factors of $b_*$ of length at least $.057$ fit into the first three lengths of Definition~\ref{def:two_list_capacities}.
\end{lemma}
\begin{proof}
By Definition~\ref{def:two_list_moduli}, for large $x$ each such prime comes from the two lists. Assign it to one occurrence. By Definition~\ref{def:two_list_condition} the total is at most $.3994$. In decreasing order $y_1,\ldots,y_m$ we have $y_1\le .15$ when $m>0$. If $m\ge3$ two of the first three come from one list, giving $y_3\le .09985$.

Substitution in Definition~\ref{def:two_list_capacities} gives $a_1\ge .300021$, $.09992646\le a_2\le .0999265$ and $a_1+a_3\ge .40007175$. Thus for $m\le3$ put the first two available factors in the first part and the third, when present, in the second.

Suppose $m\ge4$. If $y_m\le a_3$, put $y_m$ in the third part and $y_{m-1}$ in the second. The remaining total is at most $.3994-2(.057)=.2854$, within the first length. If $y_m>a_3$, put $y_m$ in the second part. The remaining total is less than $.3994-a_3<a_1$ by the lower bound on $a_1+a_3$.
\end{proof}

\begin{lemma}[The smaller factors]\label{lem:two_list_small}
Each enlargement has a factorization $b_*=b_1b_2b_3b_4$ with $|\sum_{j\in J}(\log_x b_j-a_j)|\le4\epsilon$ for every $J\subseteq\{1,2,3,4\}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_list_large}, then insert the remaining primes in decreasing order into any part with enough space. Suppose a prime of length $y$ with $\epsilon<y<.057$ fails to fit. Let $A_1,A_2$ be the two sums of Definition~\ref{def:two_list_lengths}. The assigned length is at most $A_1(y)+A_2(y)-y$, since neither the primes of $W_0$ nor the added primes exceed $x^\epsilon$. All four spaces are less than $y$, and the fourth is at most $a_4$. As the four lengths sum to $\theta$, we obtain
\[
 \theta<A_1(y)+A_2(y)+3y,\qquad
 .49999825<A_1(y)+A_2(y)+2y.
\]
The second inequality uses $\theta-a_4=.49999825$ from Definition~\ref{def:two_list_capacities}.

For $y\le .02498$ the sum of the two maxima in Definition~\ref{def:two_list_condition} is at most $.52497$. Indeed if both totals are used this follows from Definition~\ref{def:two_list_moduli}, and otherwise it follows from $.23977+.2852=.52497$. This contradicts the first inequality. For $y>.02498$ the same contradiction holds if both totals are used. Otherwise $A_1(y)+A_2(y)+2y\le .21479+.2852=.49999$, contradicting the second inequality.

At the first failure with $y\le\epsilon$ all the remaining spaces together are less than $4\epsilon$. Put all remaining primes into the first part. Their total equals the unused space. On any subset of parts both the added length and the previous unused space belong to $[0,4\epsilon]$, proving the asserted error. Without a failure all four lengths are attained exactly.
\end{proof}

\begin{lemma}[Simultaneous divisor conditions]\label{lem:two_list_split}
Every enlargement belongs to $\mathcal B_*(.52499)$ of Definition~\ref{def:prescribed_prime_moduli} for sufficiently large $x$.
\end{lemma}
\begin{proof}
For each $\gamma$ of Definition~\ref{def:two_list_capacities} use Lemma~\ref{lem:two_list_small}. In Definition~\ref{def:prescribed_prime_divisors} take $r=b_1b_2$, $q=b_3b_4$, $u=b_2$ and $v=b_4$. The three differences there are within $4\epsilon$ of $2.5\eta,6.5\eta,1.75\eta$, respectively, by adding the corresponding prescribed lengths. Since $4\epsilon=.004\eta$, each lies strictly in its required interval. The range of $\theta$ in Definition~\ref{def:two_list_moduli} lies inside $[.52,.52499]$.
\end{proof}

\begin{lemma}[Number of enlargements]\label{lem:two_list_enlargements}
Each $b_0\in\mathcal Q$ has $\gg Y/(\log x)^{524980000}$ enlargements, where $Y:=x^{.52498}/b_0$.
\end{lemma}
\begin{proof}
Definition~\ref{def:two_list_moduli} and $\log_x W_0=o(1)$ give $x^{.000009}\le Y\le x^{.52498}$ for large $x$. Put $k:=\lceil (\log_x Y)/\epsilon\rceil$ and $Z:=Y^{1/k}$. Thus $k\le524980000$ and $x^{.9\epsilon}\le Z\le x^\epsilon$. Choose $k$ distinct primes not dividing $b_0$ in $[(1-1/(2k))Z,Z]$. The prime number theorem supplies $\gg Z/\log x$ choices at each step since $k$ is bounded and $b_0$ excludes $O(\log x)$ primes. Their product $c$ lies in $[Y/2,Y]$ by Bernoulli's inequality. Hence $b_0c$ is an enlargement for large $x$. Dividing the count of ordered choices by $k!$ proves the bound.
\end{proof}

\begin{theorem}[Distribution for two lists]\label{thm:two_list_distribution}
For each $i$ we have $\beta_i\in\mathcal E(\mathcal Q)$ in Definition~\ref{def:prescribed_family_estimate}.
\end{theorem}
\begin{proof}
Fix the lists in Definition~\ref{def:distribution_residue_classes}. At each prime up to $x^\epsilon$ adjoin one independent uniform unit to its list. Denote the original and augmented maxima of the absolute discrepancy by $M$ and $M^+$, respectively. For each enlargement $b_0c$ and each original class $a$ modulo $b_0$, Definitions~\ref{def:shifted_prime_interval} and~\ref{def:progression_discrepancy} give
\[
 \Delta(\beta_i;b_0,a)=\sum_{t\bmod c}^{*}\Delta(\beta_i;b_0c,[a,t]).
\]
Here $[a,t]$ combines the classes by the Chinese remainder theorem. Every prime in the interval is coprime to $c$, so both the sum and its mean split over these units.

Take a maximizing $a$. The adjoined units on $c$ give uniform $t$, whence $M(b_0)\le\varphi(c)\mathbb E M^+(b_0c)$. This also holds for an empty original list. Average over the enlargements of Lemma~\ref{lem:two_list_enlargements} and use $\varphi(c)\le Y$. By Lemma~\ref{lem:two_list_split}, counting at most $\tau(b_*)$ choices for $b_0\mid b_*$ gives
\[
 \sum_{b_0\in\mathcal Q}\tau(b_0)^K M(b_0)
 \ll (\log x)^{524980000}\mathbb E\sum_{b_*\in\mathcal B_*(.52499)}\tau(b_*)^{K+1}M^+(b_*).
\]
Apply Theorem~\ref{thm:prescribed_prime_distribution} with $C+1$ choices and exponent $A+524980001$ in Definition~\ref{def:divisor_discrepancy_distribution}. This bounds the left side by $O(x(\log x)^{-A})$ for each fixed $A,K>0$.
\end{proof}

\subsection{Single-prime comparisons on the triangular range}\label{subsec:two_list_comparison}

\begin{definition}[Recorded factors]\label{def:two_list_measure}
In Section~\ref{subsec:two_list_comparison} record with $t$ in Definition~\ref{def:harmonic_measure} the list of $y=\log_x p\ge\epsilon$ for $p\mid r$. Use $\nu$ with marginal $\mathrm dt$ and the law of Lemma~\ref{lem:dense_divisibility_law_of_large_factors} at $v=st$, $c=\epsilon$ for this list.
\end{definition}

\begin{definition}[Permitted profiles]\label{def:two_list_profile}
Use $U,I,A,D_x$ of Definition~\ref{def:full_weight_outer_profile} on the data of Definition~\ref{def:two_list_measure}, with $s\sum_j t_j\le .2852$. At every nonzero value, for each $i$ with $v_i:=s\sum_{j\ne i}t_j>.21476$ require Definition~\ref{def:two_list_condition} on the retained factors at total $v_i$.
\end{definition}

\begin{definition}[Retained intervals]\label{def:two_list_partition}
Choose $0=\xi_0<\cdots<\xi_n=.2852$. Restrict $V_i,V_{i,x}$ of Definition~\ref{def:full_weight_marginals} to $\xi_{l-1}<v_i\le\xi_l$, including zero for $l=1$, to obtain $V_{i,l},V_{i,l,x}$. Put $d_l:=(s/I)\sum_i\int V_{i,l}^2\,\mathrm d\nu^{35}$ and $z_l:=.5-\xi_l$.
\end{definition}

\begin{definition}[Score on the intervals]\label{def:two_list_score}
For Definition~\ref{def:two_list_profile} use $H_x$ of Definition~\ref{def:full_weight_prime_matrix} on the intervals of Definition~\ref{def:two_list_partition}. Take $P,G,L,B$ as in Definition~\ref{def:full_weight_prime_score_and_loss}, with $G=\sum_{l=1}^n d_l$.
\end{definition}

\begin{lemma}[Ordinary bounds on the intervals]\label{lem:two_list_ordinary}
We have $b^{36}D_x\to I$, $P=\liminf H_x[\mathbf1]$ and $\limsup H_x[c]\le\sum_l c_l^2d_l/z_l$ for each fixed $c$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:two_list_measure} the change of scale in Lemma~\ref{lem:dense_divisibility_law_of_large_factors} preserves $\mathrm dy/y$ and the residual length divided by the cutoff. There are at most $.2852/\epsilon$ recorded factors on the support. Thus the convergence on each list size gives convergence on their union. The interval boundaries have zero measure by the marginal $\mathrm dt$. Products of $U$ on two tuples sharing their retained coordinates are continuous almost everywhere since each projection to a full tuple has absolutely continuous marginal relative to $\nu^{36}$ on the bounded region. Lemma~\ref{lem:harmonic_measure_products_of_coordinates} still removes common primes at cost $o(1)$ by boundedness.

Apply Lemma~\ref{lem:admissible_tuple_ordinary_pairing} with both exponents $.2852$. As in Lemma~\ref{lem:full_weight_restriction_to_prime}, on $\pi_i=1$ each factor $1-p\mathbf1_{p\mid n+h_i}$ on the erased root equals one, so $A=\sum_l\mathcal A_{J_i}(V_{i,l,x})$. This gives the two assertions on $D_x$ and $P$ in Definition~\ref{def:two_list_score}. Introducing two independent erased roots gives
\[
 \frac{s}{I}\sum_i\langle V_{i,l,x},V_{i,j,x}\rangle_x\longrightarrow \mathbf1_{l=j}d_l
\]
by the same convergence and disjointness of the intervals.

In the proof of Lemma~\ref{lem:full_weight_ordinary_majorant} take auxiliary lengths $z_l-\delta$ for $0<\delta<.2$. The combined exponent is $\xi_l+z_l-\delta=.5-\delta$, so the counting error tends to zero after normalization. The overlap bound there uses only boundedness and the harmonic denominators, unchanged here. The diagonal above therefore bounds the upper limit by $\sum_l c_l^2d_l/(z_l-\delta)$. Let $\delta$ decrease to zero.
\end{proof}

\begin{lemma}[Exact entries on the triangle]\label{lem:two_list_entries}
If $\xi_l+\xi_j\le .52497$, then $(H_x)_{lj}=\mathbf1_{l=j}d_l+o(1)$.
\end{lemma}
\begin{proof}
Expand Definition~\ref{def:admissible_tuple_divisor_sum} for $V_{i,l,x}$ and $V_{i,j,x}$ at a fixed $i$. A nonzero marginal has a completion with $U\ne0$. The modulus $q$ of a compatible pair divides $W_0$ times the products of the two retained tuples. Each prime outside $W_0$ in $q$ prescribes one of the $35$ units $h_i-h_a$ for $a\ne i$ on $n+h_i$, since the fixed differences are nonzero modulo these primes for large $x$. On $W_0$ the class of Definition~\ref{def:admissible_tuple_averages} gives one unit per prime. By the expansion in Lemma~\ref{lem:admissible_tuple_ordinary_pairing} the total absolute coefficient per modulus is $O(\tau(q)^C)$ for some fixed $C$, since each prime has boundedly many assignments.

If both retained totals exceed $.21476$, the two lists in Definition~\ref{def:two_list_profile} put $q$ in $\mathcal Q$ by Definition~\ref{def:two_list_moduli}. For these moduli Theorem~\ref{thm:two_list_distribution} absorbs the normalization $W_0 b^{36}/x$ with error $o(1)$. All other moduli satisfy $q\le W_0x^{.21476+.2852}=W_0x^{.49996}$. Lemma~\ref{lem:shifted_prime_discrepancy} gives normalized error at most $x^{-.00004+o(1)}$ for their sum.

For the means, all primes counted by $\beta_i$ exceed $q$. The prime number theorem gives the factor $(1+o(1))s/b$. As in Lemma~\ref{lem:prime_pairing}, on excluding the zero residue the local means for a singleton, a match and distinct shifts are $-1/(p-1)$, $p-1/(p-1)$ and $1-2p/(p-1)$, respectively. With the harmonic denominators each change from ordinary pairing is $O((p-1)^{-2})$. The sum over nonempty sets of changed primes is $o(1)$ after normalization by the product estimate in Lemma~\ref{lem:admissible_tuple_ordinary_pairing}. The remaining diagonal gives the assertion by Lemma~\ref{lem:two_list_ordinary}.
\end{proof}

\begin{theorem}[Single-prime matrix]\label{thm:two_list_matrix}
There exists a matrix $0\le H\le\operatorname{diag}(d_l/z_l)$ with $P=H[\mathbf1]$ and $H_{lj}=\mathbf1_{l=j}d_l$ for $\xi_l+\xi_j\le .52497$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:two_list_ordinary} take a sequence along which $H_x[\mathbf1]\to P$. Positivity and the diagonal bounds give bounded entries. Pass to a convergent subsequence as in Lemma~\ref{lem:prime_pairings_limit_matrix}. Lemmas~\ref{lem:two_list_ordinary} and~\ref{lem:two_list_entries} give the two matrix inequalities and the specified entries.
\end{proof}

\begin{lemma}[A fully paired interval]\label{lem:two_list_free}
For $\xi_l\le .23977$ the contribution of interval $l$ to $P$ is exactly $d_l$.
\end{lemma}
\begin{proof}
Every endpoint in Definition~\ref{def:two_list_partition} is at most $.2852$. Since $.23977+.2852=.52497$, Theorem~\ref{thm:two_list_matrix} gives $H_{ll}=d_l$ and $H_{lj}=0$ for every $j\ne l$.
\end{proof}

\subsection{Joint choice of short and exterior coefficients}\label{subsec:joint_interval_coefficients}

\begin{definition}[Reflected intervals]\label{def:reflected_intervals}
In Section~\ref{subsec:joint_interval_coefficients} take $[0,.23977]$ of mass $d_0$ in Definition~\ref{def:two_list_partition}. Divide $(.23977,.262485]$ into $S_1,\ldots,S_m$ from right to left. Reflect their endpoints about $.262485$ for $E_1,\ldots,E_m$ and index $d_l,z_l$ by interval.
\end{definition}

\begin{definition}[Principal forms]\label{def:reflected_forms}
For the matrix of Theorem~\ref{thm:two_list_matrix} use $H_k$ on $S_i,E_i$ for $i\le k$. Take $0\le\rho_{kl}<1<C_{kl}$ with
$\operatorname{diag}(\rho_{kl}d_l)\le H_k\le\operatorname{diag}(C_{kl}d_l)$ on these indices $l$.
\end{definition}

\begin{lemma}[Available bounds]\label{lem:reflected_forms}
Definition~\ref{def:reflected_forms} holds with $\rho_{kl}=0$, $C_{kl}=1/z_l$. Also $H_{S_i E_j}=0$ for $i>j$.
\end{lemma}
\begin{proof}
Use the principal submatrices in Theorem~\ref{thm:two_list_matrix}. For $i>j$ the right endpoint of $S_i$ is at most the left endpoint of $S_j$, whose sum with the right endpoint of $E_j$ is $.52497$ by Definition~\ref{def:reflected_intervals}.
\end{proof}

\begin{definition}[Triangular columns]\label{def:reflected_columns}
For $l=S_i,E_i$ take $u_l,v_l\in\mathbb R^m$ supported on $k\ge i$. Require $v_l^\top v_{E_j}-u_l^\top u_{E_j}=1$ for $l=E_i$ and all $j$, and for $l=S_i$ and $j\ge i$.
\end{definition}

\begin{definition}[Cost of a column]\label{def:reflected_cost}
For the columns in Definition~\ref{def:reflected_columns} put $e_l:=\sum_{k=i}^m\{(1-\rho_{kl})v_l(k)^2+(C_{kl}-1)u_l(k)^2\}$. Use $p:=d_0+\sum_l(1-e_l)d_l$ over the $2m$ columns.
\end{definition}

\begin{lemma}[Comparison of both sets of intervals]\label{lem:reflected_cost}
For the bounds of Definition~\ref{def:reflected_forms} we have $P\ge p$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:two_list_free} the first interval gives $d_0$. On the other intervals consider the difference
\[
 H[\mathbf1]-d_0-\sum_k H_k[(v_l(k))_l]+\sum_k H_k[(u_l(k))_l],
\]
with each row restricted to its own indices. The coefficient of each exterior pair and of $S_i,E_j$ for $i\le j$ vanishes by Definition~\ref{def:reflected_columns}. The other mixed entries vanish by Lemma~\ref{lem:reflected_forms}. All short pairs are specified by Theorem~\ref{thm:two_list_matrix}. Thus the remainder is
\[
 \sum_l (1-\|v_l\|^2+\|u_l\|^2)d_l,
\]
where each exterior term is zero. Restore the subtracted forms using their lower bounds and the added forms with a minus sign using their upper bounds. The result is $p$ of Definition~\ref{def:reflected_cost}.
\end{proof}

\begin{definition}[Parameters for the columns]\label{def:reflected_parameters}
Take $r_k>0$, $Y_k:=1+\sum_{j=k}^m r_j^2$, $Y_{m+1}:=1$. Let $T$ be lower triangular with $T_{kk}=\sqrt{Y_k/Y_{k+1}}$ and $T_{kj}=r_kr_j/\sqrt{Y_kY_{k+1}}$ for $j<k$.
\end{definition}

\begin{definition}[Restrictions to the last indices]\label{def:reflected_suffix}
For $l=S_i,E_i$ use $r^{(i)},T^{(i)}$ on indices $i,\ldots,m$ in Definition~\ref{def:reflected_parameters}. On these indices put $W_l:=\operatorname{diag}(1-\rho_{kl})$ and $D_l:=\operatorname{diag}(C_{kl}-1)$.
\end{definition}

\begin{definition}[Equations for the columns]\label{def:reflected_equations}
With the restrictions of Definition~\ref{def:reflected_suffix} and initial zeros suppressed, impose
\[
 (T^{(i)})^\top v_{S_i}-u_{S_i}=r^{(i)},\quad v_{E_i}=T^{(i)}u_{E_i},\quad (r^{(i)})^\top u_{E_i}=1.
\]
\end{definition}

\begin{lemma}[Compatibility of the columns]\label{lem:reflected_compatibility}
Definition~\ref{def:reflected_equations} implies Definition~\ref{def:reflected_columns}.
\end{lemma}
\begin{proof}
Since $r_k^2/(Y_kY_{k+1})=1/Y_{k+1}-1/Y_k$, Definition~\ref{def:reflected_parameters} gives for $i<j$
\[
 (T^\top T)_{ij}=r_i r_j(1/Y_{j+1}+1-1/Y_{j+1})=r_i r_j.
\]
The diagonal is $Y_i/Y_{i+1}+r_i^2(1-1/Y_{i+1})=1+r_i^2$. Consequently $T^\top T=\mathrm{Id}+rr^\top$, also on each final set of indices by triangularity. For two exterior columns the required difference is $(r^\top u_{E_i})(r^\top u_{E_j})=1$. For $i\le j$ multiply the short equation at $i$ by $u_{E_j}$ on the same indices. Triangularity gives $v_{S_i}^\top v_{E_j}-u_{S_i}^\top u_{E_j}=r^\top u_{E_j}=1$.
\end{proof}

\begin{definition}[Two positive matrices]\label{def:reflected_matrices}
For each $i$ abbreviate $T^{(i)}$ by $T_i$. Define
\[
 M_i:=T_i^\top W_{S_i}^{-1}T_i+D_{S_i}^{-1},\qquad N_i:=T_i^\top W_{E_i}T_i+D_{E_i}.
\]
\end{definition}

\begin{lemma}[Minimum costs at fixed parameters]\label{lem:reflected_minima}
With $a=r^{(i)}$, the minimum $e_{S_i},e_{E_i}$ in Definition~\ref{def:reflected_equations} are $a^\top M_i^{-1}a$ and $1/(a^\top N_i^{-1}a)$, respectively. All minima hold simultaneously.
\end{lemma}
\begin{proof}
The matrices of Definition~\ref{def:reflected_matrices} are positive definite by Definition~\ref{def:reflected_forms}. Put $w=M_i^{-1}a$ and take
\[
 v_{S_i}=W_{S_i}^{-1}T_i w,\qquad u_{S_i}=-D_{S_i}^{-1}w.
\]
They satisfy the short equation and have cost $w^\top M_i w=a^\top M_i^{-1}a$. For a feasible change $(\Delta v,\Delta u)$ the mixed term in the cost is $2w^\top(T_i^\top\Delta v-\Delta u)=0$, leaving a nonnegative square.

For the exterior column minimize $u^\top N_i u$ under $a^\top u=1$. Cauchy--Schwarz gives the second minimum, with equality at $u=N_i^{-1}a/(a^\top N_i^{-1}a)$. The equations involve separate columns, and Lemma~\ref{lem:reflected_compatibility} proves their joint feasibility.
\end{proof}

\begin{lemma}[Reduction to positive parameters]\label{lem:reflected_reduction}
For invertible $(u_{E_j}(k))_{k,j}$ the supremum of $p$ equals that from Lemma~\ref{lem:reflected_minima} over $r_k>0$.
\end{lemma}
\begin{proof}
Let $U_*,V_*$ have the exterior columns $u_{E_j},v_{E_j}$, respectively. Assume $U_*$ invertible. Independently change row signs in the upper and lower forms, including the short columns, so that $r:=U_*^{-\top}\mathbf1$ is nonnegative and $V_*U_*^{-1}$ has positive diagonal. This is possible since $V_*^\top V_*=U_*^\top U_*+\mathbf1\mathbf1^\top$. The costs are unchanged. Then
\[
 (V_*U_*^{-1})^\top(V_*U_*^{-1})=\mathrm{Id}+rr^\top.
\]
By the computation in Lemma~\ref{lem:reflected_compatibility}, valid also for $r_k=0$, we have $V_*U_*^{-1}=T$. Indeed the ratio of two such lower triangular factors is orthogonal with positive diagonal and hence is the identity. For each $i$ the exterior columns $j\ge i$ of $U_*$ span the last $m-i+1$ coordinates. The mixed equations of Definition~\ref{def:reflected_columns} now give the short equation of Definition~\ref{def:reflected_equations}. The minima of Lemma~\ref{lem:reflected_minima} vary continuously as positive parameters approach these values since $r_m\ne0$.

Conversely take positive parameters and the minimizing columns. If $u_{E_i}(i)=0$ for $i<m$, add $\delta$ there and subtract $\delta r_i/r_m$ in row $m$. Keep $v_{E_i}=T_i u_{E_i}$ on the last indices. The equations still hold, and $u_{E_m}(m)=1/r_m\ne0$. Thus the exterior matrix becomes invertible with costs tending to the minima as $\delta\to0$.
\end{proof}

\begin{definition}[Scalar evaluation]\label{def:reflected_scalar}
On $k=i,\ldots,m$ take positive $a_k,b_k$ and $x_k:=r_k^2$. Set $L_k:=(a_k+b_kY_k/Y_{k+1})/x_k$ and $R_k:=(a_k+b_kY_{k+1}/Y_k)/x_k$. Start $h_i=L_i$ and for $k>i$ set $h_k:=(L_k h_{k-1}+a_k b_k/(Y_kY_{k+1}))/(R_k+h_{k-1})$.
\end{definition}

\begin{lemma}[Elimination of one index]\label{lem:reflected_scalar}
For $M=\operatorname{diag}(a_k)+T_i^\top\operatorname{diag}(b_k)T_i$, Definition~\ref{def:reflected_scalar} gives $h_m=1/((r^{(i)})^\top M^{-1}r^{(i)})$.
\end{lemma}
\begin{proof}
Minimize $u^\top M u$ subject to $(r^{(i)})^\top u=1$. By Cauchy--Schwarz the minimum is the stated reciprocal. Put $p_{i-1}=0$ and $p_k:=\sum_{j=i}^k r_j u_j$. Then $p_m=1$ and the other $p_k$ are free. By Definition~\ref{def:reflected_parameters},
\[
 u_k=\frac{p_k-p_{k-1}}{r_k},\qquad
 (T_i u)_k=\frac{Y_k p_k-Y_{k+1}p_{k-1}}{r_k\sqrt{Y_kY_{k+1}}}.
\]
The first contribution is $L_i p_i^2$. If the minimum through $k-1$ is $h_{k-1}p_{k-1}^2$ at fixed $p_{k-1}$, adding the next term gives
\[
 L_k p_k^2-2\frac{a_k+b_k}{x_k}p_k p_{k-1}+(R_k+h_{k-1})p_{k-1}^2.
\]
Since $Y_k-Y_{k+1}=x_k$, expansion gives $L_k R_k-(a_k+b_k)^2/x_k^2=a_k b_k/(Y_kY_{k+1})$. Completing the square leaves $h_k p_k^2$. All denominators are positive, so induction gives the result.
\end{proof}

\begin{definition}[Interval coefficients]\label{def:reflected_credits}
For $S_i$ take $a_k=1/(C_{kS_i}-1)$, $b_k=1/(1-\rho_{kS_i})$ in Definition~\ref{def:reflected_scalar} and set $c_{S_i}:=1-1/h_m$. For $E_i$ take $a_k=C_{kE_i}-1$, $b_k=1-\rho_{kE_i}$ and set $c_{E_i}:=1-h_m$.
\end{definition}

\begin{theorem}[Joint comparison]\label{thm:reflected_comparison}
For each choice of positive $x_k$ we have $P\ge p:=d_0+\sum_l c_l d_l$ with the coefficients of Definition~\ref{def:reflected_credits}.
\end{theorem}
\begin{proof}
Take $r_k=\sqrt{x_k}$. Lemma~\ref{lem:reflected_scalar} computes the reciprocal quadratic forms for $M_i,N_i$ of Definition~\ref{def:reflected_matrices}. The two coefficients are exactly one minus the minimum costs in Lemma~\ref{lem:reflected_minima}. Apply Lemma~\ref{lem:reflected_cost}. By Lemma~\ref{lem:reflected_reduction} varying the positive $x_k$ gives the supremum among the stated invertible triangular choices. For rational inputs the recurrence uses only rational arithmetic.
\end{proof}

\begin{lemma}[Ordinary coefficients]\label{lem:reflected_ordinary}
With Lemma~\ref{lem:reflected_forms} and $X_i:=\sum_{k=i}^m x_k$ the coefficients are $c_{S_i}=1/(1+(1-z_{S_i})X_i)$ and $c_{E_i}=-1/(z_{E_i}X_i)$.
\end{lemma}
\begin{proof}
On the last indices put $a=r^{(i)}$, so $a^\top a=X_i$. Lemma~\ref{lem:reflected_compatibility} gives $T_i^\top T_i=\mathrm{Id}+aa^\top$. Hence $M_i=\mathrm{Id}/(1-z_{S_i})+aa^\top$ and $N_i=\mathrm{Id}/z_{E_i}+aa^\top$. Evaluate both matrices on $a$ and use Lemma~\ref{lem:reflected_minima}.
\end{proof}

\begin{definition}[Ordered parameters]\label{def:reflected_pooling}
For Lemma~\ref{lem:reflected_ordinary} put $f_i(t):=d_{S_i}t/(t+1-z_{S_i})-d_{E_i}t/z_{E_i}$. Fix $Q>0$. Give each consecutive block $J$ the largest maximizer of $\sum_{i\in J}f_i(t)$ on $[0,Q]$.
\end{definition}

\begin{lemma}[Choice of ordinary parameters]\label{lem:reflected_pooling}
Merging adjacent inversions from singletons maximizes $\sum_i f_i(t_i)$ for $0\le t_1\le\cdots\le t_m\le Q$.
\end{lemma}
\begin{proof}
For a block in Definition~\ref{def:reflected_pooling} the derivative is
\[
 \sum_{i\in J}\frac{d_{S_i}(1-z_{S_i})}{(t+1-z_{S_i})^2}-\sum_{i\in J}\frac{d_{E_i}}{z_{E_i}}.
\]
It is decreasing, strictly if the block has positive short mass. Thus each largest maximizer is an endpoint or the unique interior zero of this derivative.

By compactness there is an optimizer. Inductively choose one constant on each current block. For two blocks to be merged, let their largest maximizers be $a>b$ and their assigned values $u\le v$. If $u<v$ and $v>b$, decreasing $v$ slightly strictly improves the sum. If $u<v\le b$, increasing $u$ to $v$ preserves feasibility and cannot decrease the sum since $v<a$. Thus an optimizer constant on the merged block exists. Merge adjacent blocks whenever their values decrease from left to right. Each merge reduces the number of blocks. At termination the separate maxima are jointly feasible, proving the claim.

For $t_i=1/X_i$ the sum equals $p-d_0$ by Lemma~\ref{lem:reflected_ordinary}. Any nondecreasing vector in $[0,Q]$ is a limit of strictly increasing positive vectors there by mixing with $iQ/(m+1)$. Their reciprocals are sums of positive successive differences, using $X_{m+1}=0$. Thus the maximal value plus $d_0$ is a lower bound for $P$ by Theorem~\ref{thm:reflected_comparison}.
\end{proof}

\begin{lemma}[An upper bound for the budget]\label{lem:two_list_budget}
The score $G$ of Definition~\ref{def:two_list_score} satisfies $G<1.052$.
\end{lemma}
\begin{proof}
Fix all coordinates other than $i$ and set $a_i:=.2852/s-\sum_{j\ne i}t_j$. Only $a_i>0$ matters in the integral. By Definition~\ref{def:two_list_measure} the integral of $(a_i+35t_i)^{-1}$ over $0\le t_i\le a_i$ is $(\log36)/35$. Thus Cauchy--Schwarz gives
\[
 V_i^2\le \frac{\log36}{35}\int_{0\le t_i\le a_i}(a_i+35t_i)U^2\,\mathrm d\nu.
\]
Integrate in the other coordinates. On the support $\sum_i(a_i+35t_i)=36(.2852/s)$. By Definition~\ref{def:two_list_partition}, $G=(s/I)\sum_i\int V_i^2\,\mathrm d\nu^{35}$, so $G\le .2852(36/35)\log36$. Since $\sum_{k=0}^{14}3.584^k/k!>36.017$, the claim follows from $.2852(36/35)3.584=1.05136128$.
\end{proof}

\begin{definition}[Comparison value]\label{def:reflected_comparison_value}
In Theorem~\ref{thm:reflected_ratio} take $p$ from Theorem~\ref{thm:reflected_comparison} or $d_0$ plus the maximum in Lemma~\ref{lem:reflected_pooling}.
\end{definition}

\begin{theorem}[Ratio from the interval coefficients]\label{thm:reflected_ratio}
If $p>1$, then $B>0$, $L/B\le1-(p-1)/.052<1$ and infinitely many translates of the tuple contain at least two primes.
\end{theorem}
\begin{proof}
By Definition~\ref{def:reflected_comparison_value} we have $P\ge p$. Each coefficient is at most one by the nonnegative costs of Definition~\ref{def:reflected_cost}, also in the limit, so $G\ge p$. Thus $0<p-1\le B<.052$ by Lemma~\ref{lem:two_list_budget}. Definition~\ref{def:two_list_score} gives
\[
 \frac LB=1-\frac{P-1}{B}\le1-\frac{p-1}{.052}<1.
\]
By Lemma~\ref{lem:two_list_ordinary} the denominator $D_x$ is eventually positive. Apply the argument of Lemma~\ref{lem:degree_masses_criterion_for_two_primes} to the fixed admissible tuple.
\end{proof}

\subsection{A comparison on the central intervals}\label{subsec:central_interval_forms}

\begin{definition}[Central lists]\label{def:central_lists}
In Section~\ref{subsec:central_interval_forms} localize products to $[x/2,3x]$. A central list satisfies Definition~\ref{def:two_list_condition} and $A(.057)\le .191$. Use the family $\mathcal Q_c$ of Definition~\ref{def:two_list_moduli} with central lists and $v_1+v_2\le .52938$ in place of $.52497$.
\end{definition}

\begin{definition}[Central moduli]\label{def:central_moduli}
For $b_0\in\mathcal Q_c$ take $b_*=b_0c$ as in Definition~\ref{def:two_list_moduli} with the new range $.529399\le\theta\le .5294$. Denote the family of these enlargements by $\mathcal B_c$. Keep $\eta=10^{-6}$ and $\lambda=2\theta-1$.
\end{definition}

\begin{lemma}[Divisors on the central intervals]\label{lem:central_divisors}
Each $b_*\in\mathcal B_c$ admits Definition~\ref{def:prescribed_prime_divisors} for $.30+2\lambda+30\eta\le\gamma\le.5$ and a divisor of exponent $.265\pm10^{-6}$.
\end{lemma}
\begin{proof}
Use the four lengths of Definition~\ref{def:two_list_capacities} at the new $\theta$. We have $a_1\ge.300021$, $a_2>.1176$, $a_1+a_3\ge.38239175$ and $\theta-a_4=.49999825$. The large primes in Lemma~\ref{lem:two_list_large} now have total at most $.382$ by Definition~\ref{def:central_lists}. The third largest, when present, has length at most $.0955$. Hence the same placement works. In particular if the smallest of four or more exceeds $a_3$, the rest have total below $.382-a_3<a_1$.

In the failure test of Lemma~\ref{lem:two_list_small}, when both maxima use the two totals their sum is at most $.52938<\theta$. Otherwise the sum is at most $.52497$ for $y\le.02498$ and at most $.49999+y$ for $y>.02498$. These bounds contradict the same two strict inequalities. Using the final error $4\epsilon$ as in Lemma~\ref{lem:two_list_split} gives all the asserted splits.

For the extra divisor use parts of lengths $.265$ and $\theta-.265$. Put the first two available large primes in distinct parts. At a subsequent failure of length $y\ge.057$ the unused space would be less than $2y$, implying $\theta<.382+y\le.4775$. A failure at $\epsilon<y<.057$ would imply $\theta<A_1(y)+A_2(y)+y$, excluded by the preceding bounds on the maxima after subtracting $3y$. At any later failure place the remaining primes in the first part, with error at most $2\epsilon$.
\end{proof}

\begin{lemma}[Transfer for bounded divisor weights]\label{lem:central_transfer}
If $f\in\mathcal E(\mathcal B_c)$ is supported in $[x/2,3x]$ and $|f|\le x^{o(1)}$, then $f\in\mathcal E(\mathcal Q_c)$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:two_list_enlargements} take $Y=x^{.5294}/b_0$. By Definitions~\ref{def:central_lists} and~\ref{def:central_moduli}, $Y\ge x^{.000019}$ for large $x$. The construction gives $\gg Y/(\log x)^{529400000}$ choices with all added primes above $x^{.9\epsilon}$.

The sum over unit lifts in Theorem~\ref{thm:two_list_distribution} now gives the discrepancy of $f\mathbf1_{(\cdot,c)=1}$. For a prime $p\mid c$, each class modulo $b_0$ contains $O(x/(pb_0)+1)$ multiples of $p$ in the support, and the same bound holds for the mean. Since $pb_0<x$ and the number of added primes is bounded, the error on replacing the lifted discrepancy by that of $f$ is $O(x^{1-.9\epsilon+o(1)}/b_0)$. The sum with weights $\tau(b_0)^K$ is $O(x^{1-.9\epsilon+o(1)})$. Average the remaining term exactly as in that theorem with exponent $A+529400001$ in Definition~\ref{def:prescribed_family_estimate}.
\end{proof}

\begin{definition}[Central cutoffs]\label{def:central_cutoffs}
Put $a:=.41765$, $r_*:=.16468$, $b_*':=.21$ and $\sigma:=1-2a=.1647$. For a product $m$ use sizes $\log_m d$ on its divisors $d$. Call sizes below $a$ low and sizes above $1-a$ high.
\end{definition}

\begin{lemma}[One or two groups]\label{lem:central_one_two}
Lemmas~\ref{lem:prescribed_smooth_range} and~\ref{lem:prescribed_bilinear_range} hold on $\mathcal Q_c$ with lower endpoints $.30881$ and $.41764$, respectively.
\end{lemma}
\begin{proof}
First use $\mathcal B_c$. Lemma~\ref{lem:central_divisors} at $\gamma=1-\theta$ gives a complementary divisor of exponent $\lambda+[2,3]\eta$. Since $2\theta-3/4+5\eta\le.308805$, apply Theorem~\ref{thm:prescribed_smooth_distribution}.

For the bilinear estimate the lower endpoint $.30+2\lambda+30\eta$ is at most $.41763$. Use Lemma~\ref{lem:central_divisors} at the smaller scale exponent. In the proof of Lemma~\ref{lem:prescribed_bilinear_range}, $RQ^2$ now has exponent at most $2(.5294)-.41764+3\eta+o(1)<.642$. The exponent of $Q$ is at most $.5294-.41764+3\eta+o(1)<.112$. The four savings there depend only on the split errors and the lower bound $.30+2\lambda+30\eta$. Thus Lemma~\ref{lem:divisor_incidence_two_divisors} applies under the same coefficient hypotheses, with the same passage to the weighted maxima. Apply Lemma~\ref{lem:central_transfer} on the indicated support in both cases.
\end{proof}

\begin{lemma}[Three central smooth factors]\label{lem:central_three}
For three smooth factors with pair sums at least $1-a-o(1)$ and residual coefficient of exponent $0\le w\le .12648$, the estimate of Lemma~\ref{lem:distribution_ranges_three_smooth_variables} holds on $\mathcal Q_c$.
\end{lemma}
\begin{proof}
Take $a$ from Definition~\ref{def:central_cutoffs}. Each smooth exponent lies between $1-2a-o(1)$ and $a+o(1)$, so the complementary Fourier lengths are positive powers. On $\mathcal B_c$ use the divisor of Lemma~\ref{lem:central_divisors} for Definition~\ref{def:fourier_divisor_extraction} with $s_0=.265001$, $\delta=.000002$. In the fourth moment argument of Lemma~\ref{lem:distribution_ranges_three_smooth_variables} this is the only extraction. Choose one such divisor per modulus before summing. After removal of $b$ its size lies between $x^{.264999}/b$ and $x^{.265001}$. The upper target is below $x^{.000002}Q/2$ for large $x$. For each choice of the local primitive residues the classes are coherent on common prime factors. Averaging independent uniform primitive residues prime by prime gives the mean term.

At primes where a label occurs only once up to sign, Lemma~\ref{lem:complete_trace_correlations} gives $K\ll\sqrt p$. Apply Lemma~\ref{lem:central_fourier_terms} to the two central terms. For the moving terms, use the fourth moment bound of Lemma~\ref{lem:fourth_moment_bound} and the frequency divisor bound of Lemma~\ref{lem:frequency_divisor_bound}. In particular, before the square root the density factor and $1+eM^2/W_1$ each grow at most linearly in $e$. The sixth root therefore costs at most $e^{1/3}$ against $e^{-1/2}e_s^{-5/6}$. The ratio $U'/W_1$ may be less than one. Only the original product of the three Fourier lengths needs to exceed one, which holds since $3\theta+w-1>0$.

For the exponents of Definition~\ref{def:distribution_ranges_extraction} take $\theta=.529399,.5294$, $s=.264999,.265001$ and $w=0,.12648$. Substitution in the two maxima of Lemma~\ref{lem:distribution_ranges_power_savings} gives
\[
 \max\{(w+3\theta+s_0)/2-1,w+3\theta/2-1\}<-.01015,
\]
\[
 \max_{z\in\{0,2w-s\},\ d\in\mathcal D_4}
 (\theta-.5-s/4+(2w+z+d)/12)<-.00078.
\]
Indeed $k=1-\theta-s-w\ge.079119$ and $z\le0$. At $w=.12648$ the largest term in Definition~\ref{def:distribution_ranges_fourth_moment_powers} is $w+s/2-k$, giving the second maximum at $\theta=.5294$, $s=.264999$. At $w=0$ the maximum gives a bound below $-.028$. All expressions before maximization are affine, so the endpoint checks suffice. The fourth moment and divisor summations in Lemma~\ref{lem:distribution_ranges_three_smooth_variables} therefore give a power saving on the enlarged family. This absorbs fixed divisor weights and the $x^{o(1)}$ cost of the residue choices as in Theorem~\ref{thm:prescribed_smooth_distribution}. Apply Lemma~\ref{lem:central_transfer}.
\end{proof}

\begin{definition}[Three counts on rough integers]\label{def:central_counts}
On squarefree $m$ in $[x+h_i,2x+h_i)$ with primes above $x^{r_*}$ and no divisor of size in $[a,1-a]$, set $U_0:=\sum_{d\mid m,\,\log_m d<a}\mu(d)$. Let $J_0$ count unordered partitions of its primes into three nonempty low blocks. Use Definition~\ref{def:central_cutoffs}.
\end{definition}

\begin{definition}[Marked triples]\label{def:central_triples}
On the support of Definition~\ref{def:central_counts} let $K_0$ count high triples of primes with every pair low. Extend all three counts by zero and put $\Psi_-:=U_0+2J_0-6K_0$ and $\Psi_+:=U_0+2J_0-(18/5)K_0$.
\end{definition}

\begin{lemma}[The two signs]\label{lem:central_signs}
We have $\Psi_-\le\beta_i\le\Psi_+$. The only nonzero composite values are $-24$ on five low primes for $\Psi_-$ and $12/5$ on four for $\Psi_+$.
\end{lemma}
\begin{proof}
Each prime size exceeds $.16467$ for large $x$. Thus three primes cannot form a low subset. With a high singleton all other primes together are low. The low subsets consist of all subsets of those other primes. Hence $U_0$ is one for a prime and zero for such a composite. Both $J_0,K_0$ vanish.

Otherwise every singleton is low. Two cannot exhaust the total since $2a<1$. There are at most five, since with six or more a triple and its complement would both be high. For three primes every pair is high. For four, exactly one pair from each complementary pair of edges is high. The three high edges intersect pairwise. A triangle of them would have sum of vertex sizes above $3(1-a)/2$, leaving less than $(3a-1)/2=.126475$ for the fourth. Thus all three edges share a vertex.

For five primes every pair is low since its complement is a triple. Consequently the counts of Definitions~\ref{def:central_counts} and~\ref{def:central_triples} are
\[
 \begin{array}{c|rrr|rr}
 \text{number of primes}&U_0&J_0&K_0&\Psi_-&\Psi_+\\ \hline
 3&-2&1&0&0&0\\
 4&0&3&1&0&12/5\\
 5&6&15&10&-24&0
 \end{array}
\]
Indeed with four primes each low pair supplies one partition and the three leaves give the unique marked triple. With five, choose one singleton and pair the others in three ways. Every triple is marked. This proves the inequalities on the support and both weights vanish off it.
\end{proof}

\begin{definition}[Two remaining masses]\label{def:central_masses}
For $j=4,5$ let $m_j$ be the measure of the corresponding row of Lemma~\ref{lem:central_signs} under Definition~\ref{def:factorization_weights_ordered_density}, with lower cutoff $r_*$. Put $\nu_-:=1-24m_5$ and $\nu_+:=1+(12/5)m_4$.
\end{definition}

\begin{lemma}[Mass of the two weights]\label{lem:central_means}
We have $\sum_m\Psi_\pm(m)=(\nu_\pm+o(1))x/\log x$ with $\nu_->.99973$ and $\nu_+<1.01373$.
\end{lemma}
\begin{proof}
For each composite row of Lemma~\ref{lem:central_signs} order the $k=4$ or $5$ primes. Repetitions contribute $O(x\sum_{p>x^{r_*}}p^{-2})=o(x/\log x)$. Put $d:=p_1\cdots p_{k-1}$, $v_j:=\log_x p_j$ for $j<k$ and $v_k:=1-\sum_{j<k}v_j$. On $[x+h_i,2x+h_i)$ we have $\log_m p_j=v_j+O(1/\log x)$ for all $j$. Outside fixed strips about the boundary hyperplanes the cuts are therefore constant as $p_k$ varies in this interval divided by $d$. On the allowed region the prime number theorem gives
\[
 \#\{p_k:x+h_i\le dp_k<2x+h_i\}
 =(1+o(1))\frac{x}{d v_k\log x}
\]
uniformly since $x/d\gg x^{r_*}$. For $r_*\le u<v\le1$, partial summation gives $\sum_{x^u<p\le x^v}1/p=\int_u^v\mathrm dt/t+o(1)$. Applying this to the first $k-1$ primes on boxes yields the ordered density in Definition~\ref{def:factorization_weights_ordered_density}. On the strips meeting the support we have $v_k\ge r_*/2$ for large $x$, so the same count without the cuts bounds their normalized contribution by a constant times their volume in the limit. Let the widths tend to zero. The prime row contributes one by the prime number theorem, giving the means in Definition~\ref{def:central_masses}.

Set $t:=5a-2=.08825$. Work with labelled sizes, dividing by the factorial of their number. With four primes choose the common vertex of the high edges in four ways. Its size is below $a$, so each leaf exceeds $1-2a=\sigma$. Write the leaves as $\sigma+t y_j$. The three low pairs give $y_j+y_k<1$, and the upper bound on the common vertex gives $\sum y_j>1$. This tetrahedron has vertices the three unit vectors and $(1/2,1/2,1/2)$, hence volume $1/12$. The common vertex exceeds $1-3a/2$ by adding the low pair bounds. Therefore
\[
 \frac{12}{5}m_4\le\frac{12}{5}\frac{4t^3}{4!\,12\sigma^3(1-3a/2)}<.01373.
\]

With five primes let $y\ge z$ be the largest two sizes and denote the other three by $z-u_j$. Put $v=a-y-z$ and $w=y-z$. Then $5v+3w+2\sum u_j=t$ with all variables nonnegative. For each of the $20$ choices of the largest two labels the absolute Jacobian in $v,w,u_1,u_2$ is $1/2$. Thus the labelled volume is at most
\[
 \frac{20t^4}{2\cdot4!\cdot5\cdot3\cdot2^2}=\frac{t^4}{144}.
\]
The logarithm of the product of the five sizes is concave. At the vertices the products are $5^{-5}$, $(4a-1)(1-a)^4/3^5$ and $\sigma(a/2)^4$. The last is smallest, giving
\[
 24m_5\le\frac{24t^4}{144\cdot5!\,\sigma(a/2)^4}<.000270.
\]
\end{proof}

\begin{lemma}[Separation on the central moduli]\label{lem:central_separation}
Modulo $\mathcal E(\mathcal Q_c)$ we may drop the exclusion of sizes in $[a,1-a]$ from the three counts and separate the cuts into boxes.
\end{lemma}
\begin{proof}
For the exclusion use at most six ordered primes, since $7r_*>1$. Take boxes of relative width $O(\xi)$, $\xi=(\log x)^{-D}$ with $D$ arbitrarily large. On a box in the excluded region fix a witnessing subset. Both groups have size at least $a-o(1)>.41764$ and each has property $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Thus Lemma~\ref{lem:central_one_two} applies. On these original prime tuples use all counts with their bounded multiplicities. Boxes wholly inside one region have constant combinatorial data.

For the remaining counts allow repeated primes as in Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}, since $r_*>.10$ and $q\le W_0x^{.52938}<x^{.538}$. Use ordered slots with the corresponding factorial divisors. Expand the rough factors by Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion}. Each has a free factor and parts of size at most $r_*+o(1)$, with boundedly many parts, at most one final piece below $.02$ per expansion and at most a fixed power of $\log x$ choices of block lengths. Use smooth partitions for free factors. In any group of size at least $.41764$ there is a prime mark, separated label, closed block or free factor of exponent at least $.019$, since there are at most three expansions. Thus the same property $S$ holds for the groups used below by the proof of that lemma.

For the boundary estimate at a proper subproduct $d$ use its complement if necessary. Each cut is then $d=m^u(1+O(\xi))$ for $0<u\le a$ fixed, or a fixed threshold on a prime. The latter can be imposed on its own variable. For fixed $d\asymp x^u$ the former restricts $m$ to length $O(x\xi)$. In a reduced class modulo $q$ there are no such multiples if $(d,q)>1$. Otherwise the Chinese remainder theorem gives at most $O(1+x\xi/(qd))$ of them. Summing over $d\asymp x^u$ and $q\le x^{.538}$ gives $O(x^{.538+u}+x\xi\log x)$ before divisor weights. For the means sum $(1+x\xi/d)/\varphi(q)$ over the same ranges. Indeed,
\[
 \sum_{q\le Y}\frac1{\varphi(q)}
 =\sum_{b\le Y}\frac{\mu^2(b)}{b\varphi(b)}\sum_{j\le Y/b}\frac1j
 \ll\log(2Y),
\]
by expanding $q/\varphi(q)=\sum_{b\mid q}\mu^2(b)/\varphi(b)$ and using $\prod_p(1+1/(p(p-1)))<\infty$. This gives the same bound since $x^u\log x\ll x^{.538+u}$, and $.538+u\le .95565<1$. The total interval endpoints cost $O(x\xi\log x+x^{.538})$. The absolute divisor majorants and Cauchy--Schwarz of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} give arbitrary logarithmic savings by increasing $D$. These estimates precede the sum over boxes. On the remaining boxes each desired grouping may be chosen at one point, losing $o(1)$ in scale exponents. Take the savings on each box to absorb the fixed logarithmic power of the number of boxes.
\end{proof}

\begin{lemma}[Distribution of the three counts]\label{lem:central_counts}
Each of $U_0,J_0,K_0$ belongs to $\mathcal E(\mathcal Q_c)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:central_separation}. In $U_0$ mark the primes of the low divisor, giving sign $(-1)^j$ for $j$ marks. In $K_0$ take a triple with all pairs low and total high. One of its primes has size below $b_*'$, since $2b_*'>a$. In ordered slots designate the first such prime as the extra mark, keeping the other two as basic marks. For $U_0$ all marks are basic. In either count the product of the basic marks is low. The unmarked cofactor is a single rough factor.

Multiply the basic product successively by the small parts of its expansion. At the first crossing of $a$ the size lies between $a$ and $a+r_*+o(1)<1-a$. Use Lemma~\ref{lem:central_one_two} on this group and its complement. Without a crossing the free factor has size at least $1-a-b_*'-o(1)=.37235-o(1)$, so the smooth estimate of that lemma applies.

For $J_0$ expand each of the three low rough factors separately. The product of any two original blocks is high. If any pair of free factors has size in $[a,1-a]$, apply the bilinear estimate. If a free pair is low, add its two blocks' small parts successively until the first crossing, which occurs since the original pair is high. This again gives the bilinear estimate. In the remaining case all free pairs are high. Summing their three size inequalities shows that the residual size is below
\[
 1-3(1-a)/2=.126475.
\]
Apply Lemma~\ref{lem:central_three}, since the box enlargement and conversion to base $x$ cost $o(1)$. This treats each of the three counts.
\end{proof}

\begin{lemma}[Signed matrix entries]\label{lem:central_entries}
For central retained lists with endpoint sum at most $.52938$, replacing $\pi_i$ by $\Psi_\pm(n+h_i)$ in $H_x$ gives entries $\nu_\pm d_l\mathbf1_{l=j}+o(1)$.
\end{lemma}
\begin{proof}
Use the expansion of Lemma~\ref{lem:two_list_entries} for the indicated intervals. The moduli are in $\mathcal Q_c$ by Definition~\ref{def:central_lists}. Lemma~\ref{lem:central_counts} applies by linearity and the triangle inequality to both weights of Definition~\ref{def:central_triples}.

For the means only primes $p\mid q$ above $x^{r_*}$ can divide an integer of the support. Each costs $O(x/(p\varphi(q)))$ since the counts are bounded. Their number per modulus is bounded, so the weighted sum of these errors is at most $x^{1-r_*+o(1)}$ before normalization. The common mass is given by Lemma~\ref{lem:central_means}. Thus the local calculation of Lemma~\ref{lem:prime_pairing} applies with the multiplier $\nu_\pm$, and the diagonal limit in Lemma~\ref{lem:two_list_ordinary} proves the assertion.
\end{proof}

\begin{definition}[Central indices]\label{def:central_indices}
For the intervals of Definition~\ref{def:reflected_intervals} call $k$ central if the right endpoint of $E_k$ is at most $.26469$ and every retained list from a nonzero value of $U$ on $S_j,E_j$ for $j\le k$ is central.
\end{definition}

\begin{theorem}[Two bounds on a central form]\label{thm:central_forms}
For a central $k$ we have $.99973\operatorname{diag}(d_l)\le H_k\le 1.01373\operatorname{diag}(d_l)$ on the indices of Definition~\ref{def:reflected_forms}.
\end{theorem}
\begin{proof}
By Definition~\ref{def:central_indices}, every pair of these indices has endpoint sum at most $2(.26469)=.52938$. On each shift multiply the inequalities of Lemma~\ref{lem:central_signs} by the square of any real linear combination of the retained divisor sums. Sum, divide by $D_x$ and take the subsequence of Theorem~\ref{thm:two_list_matrix}. Lemma~\ref{lem:central_entries} bounds the limiting form between $\nu_-\operatorname{diag}(d_l)$ and $\nu_+\operatorname{diag}(d_l)$. Apply Lemma~\ref{lem:central_means}.
\end{proof}

\begin{definition}[Central coefficients]\label{def:central_coefficients}
In Theorem~\ref{thm:central_comparison} use $(\rho_{kl},C_{kl})=(.99973,1.01373)$ on central indices by Theorem~\ref{thm:central_forms}, and $(0,1/z_l)$ elsewhere. Use Definition~\ref{def:reflected_credits} with these entries.
\end{definition}

\begin{theorem}[Comparison with the central bounds]\label{thm:central_comparison}
For the coefficients of Definition~\ref{def:central_coefficients} and any positive $x_k$ we have $P\ge d_0+\sum_l c_l d_l$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:reflected_comparison} with Theorem~\ref{thm:central_forms} and Lemma~\ref{lem:reflected_forms}. For a value exceeding one, Theorem~\ref{thm:reflected_ratio} gives the ratio bound.
\end{proof}

\subsection{A mean square after three Poisson summations}\label{subsec:cubic_reciprocal}

\begin{definition}[Cubic sum]\label{def:cubic_sum}
In Section~\ref{subsec:cubic_reciprocal} use Definitions~\ref{def:prescribed_scale_convention} and~\ref{def:divisor_incidence_conventions}. For squarefree $b$ set $\mathcal K_b(y):=(b\varphi(b))^{-1}\sum_{\chi\bmod b}^{\rm prim}\tau_b(\chi)^3\overline{\chi(y)}$, where $\tau_b(\chi):=\sum_{v\bmod b}\chi(v)e_b(v)$. Require both entries of a fraction to be units, with value zero otherwise.
\end{definition}

\begin{lemma}[Local bounds]\label{lem:cubic_local}
For $b=rq$ squarefree, $\mathcal K_b(y)=\mathcal K_r(y/q^3)\mathcal K_q(y/r^3)$. We have $|\mathcal K_b|\ll_\circ1$ and $\sum_{y\bmod b}|\mathcal K_b(y)|^2\le b$.
\end{lemma}
\begin{proof}
The Gauss sum for $\chi_r\chi_q$ is $\chi_r(q)\chi_q(r)\tau_r(\chi_r)\tau_q(\chi_q)$ by the Chinese remainder theorem. Use Definition~\ref{def:cubic_sum}. For a prime $p$ and a unit $y$, adding the principal character gives
\[
 \mathcal K_p(y)=\frac1p\sum_{uvw=y\bmod p} e_p(u+v+w)+\frac1{p(p-1)}.
\]
By Definition~\ref{def:kloosterman_sums}, the first term is $\mathrm{Kl}_{3,p}(y)$. Lemma~\ref{lem:rank_three_kloosterman_bound} bounds its absolute value by $3$. Character orthogonality and $|\tau_p(\chi)|=\sqrt p$ for nonprincipal $\chi$ give $\sum_y|\mathcal K_p(y)|^2=p(p-2)/(p-1)$. Multiply over primes, using $4^{\omega(b)}\ll_\circ1$.
\end{proof}

\begin{definition}[Three frequency factors]\label{def:cubic_coefficients}
Take $H=H_1H_2H_3$, $H_i\ge1$, $M\ge1$ and $Z=HM$. Let $w$ be the Dirichlet convolution of $w_i(n/H_i)\mathbf1_{(n,d_i)=1}$ with fixed integers $d_i$ and compact smooth weights of Definition~\ref{def:prescribed_weight_convention}. Use $|\alpha_m|\ll_\circ1$ on $m\asymp M$.
\end{definition}

\begin{definition}[Reciprocal sum for three factors]\label{def:cubic_reciprocal}
Take $r\sim R$, $q\sim Q$, $rq$ squarefree and $r>1$. With $a_{rq}\equiv a_r\pmod r$ units and the data of Definition~\ref{def:cubic_coefficients} independent of $r,q$, put $T_{r,q}:=\sum_{h,m}w(h)\alpha_m\mathcal K_{rq}(a_{rq}h/m)$. Assume $RZ\le Q^2$ and $R^4M\le Q$.
\end{definition}

\begin{lemma}[Restriction to coprime pairs]\label{lem:cubic_reduction}
To bound $\sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2Z$ it suffices to prove the estimate with $(h,m)=1$ in the inner sum.
\end{lemma}
\begin{proof}
Fix $d=(h,m)$ in Definition~\ref{def:cubic_reciprocal}. Terms with $(d,rq)>1$ vanish. Divide both arguments by $d$, retaining this condition on the moduli. To express $w(dh')$ allocate $d$ successively to the three factors. Starting with $b_1=d$, put $a_i=(n_i,b_i)$, $n_i=a_i n_i'$, $b_{i+1}=b_i/a_i$ for a factorization $n_1n_2n_3=dh'$. Then $b_4=1$ and $(n_i',b_{i+1}d_i)=1$ with $(a_i,d_i)=1$. Conversely these conditions recover the allocation. Thus each of $\ll_\circ1$ choices gives the same type of weights with scales $H_i/a_i$, $M/d$. Scales below one in nonempty sums are bounded below by positive constants and can be taken at one by adjusting the fixed supports. The scale conditions hold up to constant factors throughout, which the bounds below allow. The square root of the new bound is $\ll_\circ\sqrt R Q\sqrt Z/d$. Sum in $d$ by the triangle inequality in the Euclidean norm.
\end{proof}

\begin{definition}[Determinant sum]\label{def:cubic_determinant}
Fix $r$ and let $b(h,m;q):=w(h)\alpha_m\mathcal K_r(a_r h/(q^3m))$ on $(h,m)=1$. Put $D:=hm'-h'm$. For a nonnegative smooth $W\ge1$ on $[1,2]$ supported in $[1/2,3]$, sum over such pairs and all $(q,r)=1$ to define
\[
 \mathcal D_r:=\sum_{q\ge1,\ (q,r)=1}q W(q/Q)\sum_{q\mid D} b(h,m;q)\overline{b(h',m';q)}.
\]
\end{definition}

\begin{lemma}[Passage to the determinant]\label{lem:cubic_positive}
For the coprime restriction of Lemma~\ref{lem:cubic_reduction}, the sum of squares at $r$ is at most $\mathcal D_r$. The part of $\mathcal D_r$ with $D=0$ is $\ll_\circ Q^2Z$.
\end{lemma}
\begin{proof}
At squarefree $q$ separate the factors by Lemma~\ref{lem:cubic_local}. Group the pairs by $[h:m]$ modulo $q$ as in Lemma~\ref{lem:prescribed_projective_majorant}. On classes where both coordinates are units, the squared norm of the $q$ factor is at most $q$, and on the others it is zero. Cauchy--Schwarz gives the summand in Definition~\ref{def:cubic_determinant} before the weight $W$. For every $q$ equality of the two classes is equivalent to $q\mid D$ by primitivity at each prime power. Thus the inner sum is nonnegative and may be extended to all indicated $q$. For $D=0$ the primitive pairs coincide. Use Lemma~\ref{lem:cubic_local}, $|w(h)|\ll_\circ1$ by the divisor bound, and $O(Z)$ pairs.
\end{proof}

\begin{definition}[Complementary variable]\label{def:cubic_complement}
For $D\ne0$ put $t=D/q$, $g=(h,|t|)$, $l=(m,|t|)$, $j=t/(gl)$. Set $(h,m)=(gu,lv)$, $(h',m')=(gu',lv')$, $H'=H/g$, $M'=M/l$, $Z'=H'M'$ and $D'=uv'-u'v$.
\end{definition}

\begin{lemma}[Change of variables]\label{lem:cubic_complement}
For nonzero terms $q=D'/j$, $0<|j|\ll Z'/Q$, $(gl,r)=1$ and $(g,l)=1$. Both reduced pairs satisfy $(u,v)=(u,ljr)=(v,gjr)=1$.
\end{lemma}
\begin{proof}
For each prime power dividing $t$ the two primitive pairs agree up to a unit by $t\mid D$. Hence $(h',|t|)=g$ and $(m',|t|)=l$ in Definition~\ref{def:cubic_complement}. The remaining conditions follow by division and the support of $W$. Conversely take the stated conditions, $j\mid D'$, $D'/j>0$ and $(D'/j,r)=1$. They imply primitivity and the prescribed gcds, since $(u,lj)=(v,gj)=1$. Thus the substitution counts each term once.
\end{proof}

\begin{definition}[Local variables]\label{def:cubic_local_variables}
For $p\mid r$ set $c_p:=a_rg/(l(r/p)^3)\bmod p$, $z:=uv'/(u'v)$ and $y:=v'v^3(u')^2$. Use $\chi$ for a character modulo $p$ and $\eta$ for a character modulo $p^{1+\operatorname{ord}_p j}$, both extended by zero on nonunits.
\end{definition}

\begin{lemma}[Expansion at an unshared prime]\label{lem:cubic_unshared}
If $p\mid r$ and $p\nmid j$, the local factor with $p\nmid q$ is a sum of $\eta(z)\chi(y)$ with coefficient square sum $O(1)$. For $\eta=1$ the absolute coefficient sum is $O(\sqrt p)$.
\end{lemma}
\begin{proof}
Since $D'=u'v(z-1)$, put $w_0=y(z-1)^3/(c_p j^3)$ in Definition~\ref{def:cubic_local_variables}. By Lemma~\ref{lem:cubic_local}, the product at $p$ is
\[
 \mathbf1_{z\ne1}\mathcal K_p(z/w_0)\overline{\mathcal K_p(1/w_0)},
\]
taken as zero at $z=1$. Expand on the two unit groups in $z,y$ using normalized counting measure. Parseval and the local bound give the square sum. Cauchy--Schwarz over the $p-1$ choices of $\chi$ gives the last assertion.
\end{proof}

\begin{lemma}[Expansion at a shared prime]\label{lem:cubic_shared}
For $p\mid r$, $p^e\Vert j$, $e\ge1$, the local factor with $p^e\Vert D'$ expands in $\eta(z)\chi(y)$ with absolute coefficient sum $O(p)$. For $\eta=1$ this sum is $O(p^{-e})$.
\end{lemma}
\begin{proof}
Write $z=1+p^e w_1\bmod p^{e+1}$ with $w_1$ a unit modulo $p$. Since $z=1\bmod p$, the factor on this set is
\[
 |\mathcal K_p(c_p(j/p^e)^3/(y w_1^3))|^2.
\]
Expand $|\mathcal K_p(1/y)|^2=\sum_\chi a_\chi\chi(y)$. The coefficients have square sum $O(1)$ by Lemma~\ref{lem:cubic_local}. For each $\chi$ the coefficient of $\eta(z)\chi(y)$ equals
\[
 \frac{a_\chi\overline{\chi(c_p(j/p^e)^3)}}{\varphi(p^{e+1})}
 \sum_{w_1\bmod p}^* \chi^3(w_1)\overline{\eta(1+p^e w_1)}.
\]
The restrictions of $\eta$ give each additive character $\varphi(p^e)$ times. Summing absolute values in $\eta$ costs at most $2\sqrt p\,|a_\chi|$ by the Gauss sum bound. Since $\sum|a_\chi|\ll\sqrt p$ the first assertion follows. For $\eta=1$ only $\chi^3=1$ contributes, giving the second. For fixed restriction and $\chi$, the extensions carry equal coefficients.
\end{proof}

\begin{definition}[Principal factors]\label{def:cubic_principal}
In the expansions of Lemmas~\ref{lem:cubic_unshared} and~\ref{lem:cubic_shared} the characters on $u,u',v,v'$ are $\eta,\overline\eta\chi^2,\overline\eta\chi^3,\eta\chi$. At $p^e\Vert j$ with $p\nmid r$ use $\varphi(p^e)^{-1}\sum_{\eta\bmod p^e}\eta(z)$ for $p^e\mid D'$. Test principality on $u,u'$ after multiplying over primes.
\end{definition}

\begin{lemma}[Coefficient with two principal factors]\label{lem:cubic_principal}
The part principal on $u,u'$ in Definition~\ref{def:cubic_principal}, times $|j|$, has partial sums $\ll_\circ1$ in $j$ with all other arguments fixed.
\end{lemma}
\begin{proof}
Fix the sign of $j$. Assume the four arguments are units at $r$ and put $A_p=p(p-2)/(p-1)^2$. At $p\mid r$ the only possibilities are $\eta=1$, $\chi^2=1$. For $p\mid j$ Lemma~\ref{lem:cubic_shared} forces $\chi=1$, giving $A_p/p^e$ by the local mean square of Lemma~\ref{lem:cubic_local}. For $p\nmid j$ the coefficient of $\eta=\chi=1$ is $-A_p/(p-1)$, since summation over all $z$ at fixed $w_0$ gives zero before deleting $z=1$ in Lemma~\ref{lem:cubic_unshared}.

For a nontrivial quadratic $\chi$, change $y$ to $w_0$ there. The dependence on $j$ is through $\chi(j)$. The remaining coefficient is $O(p^{-1/2})$. Indeed, expand both cubic sums by Definition~\ref{def:cubic_sum}. Averaging in $w_0$ matches each character in the first with at most one in the second. Their coefficient products have absolute sum at most $A_p$ by Cauchy--Schwarz. For each match the remaining normalized sum has the form
\[
 (p-1)^{-1}\sum_{z\ne0,1}\psi(z)\chi(z-1).
\]
Its absolute value is at most $\sqrt p/(p-1)$ by the Jacobi sum identity, with the principal and inverse cases having numerator of absolute value one.

Let $r_1$ be the product of primes carrying a quadratic character, $r_0=r/r_1$, and $\chi_1$ their product. Up to a fixed factor $\ll_\circ1$, each term after multiplying by $|j|$ is
\[
 \mathbf1_{(j,uv u'v')=1}\prod_{p\mid j,\ p\nmid r}(1-1/p)^{-1}
 \frac{c_{r_0}(j)}{\varphi(r_0)}\frac{\chi_1(j)}{\sqrt{r_1}},
 \qquad c_b(j):=\sum_{d\mid(b,j)}d\mu(b/d).
\]
The coprimality indicator does not change the factors at $r$. Expand it by M\"obius inversion and the product by $\sum_{n\mid j,(n,r)=1}\mu^2(n)/\varphi(n)$. This costs $\ll_\circ1$ in absolute coefficients and restricts $j$ to multiples of an integer coprime to $r$. For each $d\mid r_0$ impose also $d\mid j$. If $r_1>1$ the primitive quadratic sum on the resulting multiples is $O(\sqrt{r_1}\log(2r_1))$ by completion. Otherwise $r_0=r>1$ and the interval length terms cancel by $\sum_{d\mid r}\mu(r/d)=0$. The errors cost $\ll_\circ1$ since $\sum_{d\mid r_0}d/\varphi(r_0)\ll_\circ1$. Summing over $r_1\mid r$ completes the proof.
\end{proof}

\begin{lemma}[Sum with two principal factors]\label{lem:cubic_double}
The part with $D\ne0$ principal on both arguments contributes $\ll_\circ Q^2 Z$ to $\mathcal D_r$.
\end{lemma}
\begin{proof}
Fix $g,l$ as in Lemma~\ref{lem:cubic_complement}. On each signed range $|j|\sim J$ use Lemma~\ref{lem:cubic_principal} by partial summation with weight
\[
 \frac{Q}{|j|}W_2(D'/(jQ)),\qquad W_2(t):=tW(t).
\]
The supremum and total variation are $O(Q/J)$ and only $|D'|\ll JQ$ contributes. The conditions independent of $j$ may be kept. At fixed $u,v,v'$ there are $O(1+JQ/M')=O(JQ/M')$ possible $u'$ by Definition~\ref{def:cubic_reciprocal}. Thus the contribution is $\ll_\circ (Q/J)H'(M')^2 JQ/M'=Q^2 Z'$. Sum over dyadic ranges and use $Z'=Z/(gl)$ from Definition~\ref{def:cubic_complement}.
\end{proof}

\begin{definition}[Separated weight]\label{def:cubic_weight}
For $j$ in Lemma~\ref{lem:cubic_complement} set $\delta:=|j|Q/Z'$, $s:=\log(uv'/(u'v))$ and $t:=\log(u'v/Z')$. Let $\Phi_j(s,t):=W_2(\operatorname{sgn}(j)e^t(e^s-1)/\delta)$ times fixed smooth compact cutoffs equal to one on the occurring ranges.
\end{definition}

\begin{lemma}[Separation by Mellin inversion]\label{lem:cubic_weight}
With frequencies $\xi,\zeta$ for $s,t$, the transform of $\Phi_j$ is $O_A(\delta(1+\delta|\xi|)^{-A}(1+|\zeta|)^{-A})$ for every fixed $A>0$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:cubic_weight}, $\delta\ll1$ and $|s|\ll\delta$ on the support. All fixed derivatives in $\delta\partial_s,\partial_t$ are bounded. Integrate by parts in each variable. Thus the transform has bounded integral in absolute value. Since $1/\delta$ is polynomially bounded we may truncate to polynomial frequencies with error smaller than any prescribed negative power of $x$. With the phase $\exp(\mathrm i(\xi s+\zeta t))$ the twists on $u,v'$ have frequency $\xi$, and those on $u',v$ have frequency $\zeta-\xi$.
\end{proof}

\begin{lemma}[Sums over a frequency argument]\label{lem:cubic_twist}
In $\sum_{(u,d)=1} w(gu)\chi(u)u^{\mathrm i\xi}$ a nonprincipal character gives $\ll_\circ\sqrt{H'}$. For conductor $f>1$ the sum is also $\ll_\circ f^3(1+|\xi|)^3$.
\end{lemma}
\begin{proof}
Here $d$ is polynomially bounded and frequencies are in the truncation of Lemma~\ref{lem:cubic_weight}. Allocate $g$ as in Lemma~\ref{lem:cubic_reduction}. The extra coprimality condition restricts each remaining argument. Apply Lemma~\ref{lem:prescribed_smooth_character} to all three factors at their reduced scales. The sum is zero if a fixed multiplier is a nonunit at the character modulus. For the second bound impose missing coprimalities by M\"obius inversion. On each progression of multiples, a nonzero sum reduces to the primitive character with partial sums bounded by $f$ by periodicity. Partial summation costs $O_\circ(1+|\xi|)$ per factor. For a principal character the same Mellin proof as in Lemma~\ref{lem:prescribed_smooth_character}, integrating by parts arbitrarily often in the pole term, gives $\ll_\circ\sqrt{H'}$ when $|\xi|>x^\epsilon$ for any fixed $\epsilon>0$.
\end{proof}

\begin{lemma}[One principal factor]\label{lem:cubic_single}
The terms principal on exactly one frequency argument contribute $\ll_\circ Q^2Z$ to $\mathcal D_r$.
\end{lemma}
\begin{proof}
Interchanging the pairs and taking $-j$ conjugates the local product, so we may assume principality on $u$. At primes outside $r$ the character enforcing $j\mid D'$ is then trivial. At $p\mid r$ we have $\eta=1$. Thus the character on $u'$ has conductor dividing $r$ by Definition~\ref{def:cubic_principal}. Lemmas~\ref{lem:cubic_unshared} and~\ref{lem:cubic_shared} give a total absolute coefficient bound $\ll_\circ \sqrt R/|j|$.

Use Lemma~\ref{lem:cubic_weight}, retaining the coprimality conditions on $u,u'$ at fixed $v,v'$. For $|\xi|>x^\epsilon$ both sums are $\ll_\circ\sqrt{H'}$ by Lemma~\ref{lem:cubic_twist}. Otherwise restrict also to $|\zeta|\le x^\epsilon$ by rapid decay. Use $O_\circ(H')$ for $u$ and $O_\circ(R^3 x^{3\epsilon})$ for $u'$. Summing the two estimates over $j$ and allowing arbitrarily small $\epsilon$ bounds the contribution by
\[
 O_\circ(Q\sqrt R H'(M')^2(1+R^3))=O_\circ(Q^2 Z')
\]
by $R^4 M\le Q$. Sum over $g,l$ as in Lemma~\ref{lem:cubic_double}.
\end{proof}

\begin{lemma}[Two nonprincipal factors]\label{lem:cubic_nonprincipal}
The terms nonprincipal on both frequency arguments contribute $\ll_\circ Q^2 Z$ to $\mathcal D_r$.
\end{lemma}
\begin{proof}
Fix $g,l,j$ in Definition~\ref{def:cubic_complement} and frequencies as in Lemma~\ref{lem:cubic_weight}. Impose $(u,v)=(u',v')=1$ by M\"obius inversion over common divisors $d,d'$ in the two pairs. These divisors are coprime to $gljr$. After division, the two sums over frequency arguments are $\ll_\circ\sqrt{H'/d}$ and $\ll_\circ\sqrt{H'/d'}$ by Lemma~\ref{lem:cubic_twist} with multipliers $gd,gd'$. The two remaining lengths are $M_1=M'/d$, $M_2=M'/d'$.

Put $r_1=(r,j)$ and $r_2=r/r_1$. At $p\mid r_1$ fix $\chi$ and the restriction of $\eta$ to the kernel of reduction modulo $p^e$ in Lemma~\ref{lem:cubic_shared}. Average over its extensions. Together with the characters at primes of $j$ outside $r$ these give one uniform character $\psi\bmod |j|$, entering the two remaining sums with opposite signs of the character exponent. Summation over the fixed choices costs $\ll_\circ r_1$ outside this average.

The coefficients at $r_2$ have square sum $\ll_\circ1$ by Lemma~\ref{lem:cubic_unshared}. The map from the two characters at $r_2$ to the characters on $v,v'$ is
\[
 (\eta,\chi)\longmapsto(\overline\eta\chi^3,\eta\chi).
\]
Their product determines $\chi^4$, so each fiber has size at most $4^{\omega(r_2)}$. By Cauchy--Schwarz in the two characters, the remaining sum at fixed $\psi$, after the frequency bounds, is at most $O_\circ(r_2)$ times the product of the two root mean squares over characters modulo $r_2$. Indeed the sum of the squared products is bounded by the fiber bound times the product of the two separate square sums. All fixed divisibility multipliers give only unit phases. We may drop the nonprincipality restrictions after the frequency bounds.

Apply Cauchy--Schwarz in $\psi$. Since $(r_2,j)=1$, orthogonality bounds each joint mean square by
\[
 \ll_\circ M_i(1+M_i/(r_2|j|)),
\]
by counting pairs congruent modulo $r_2|j|$. Hence after integration the bound for $d,d'$ is
\[
 \ll_\circ Q\frac{Z'}{dd'}\,r(1+M'/|j|).
\]
Sum over $d,d'$ and $0<|j|\ll Z'/Q$. The result is $\ll_\circ Q Z' R(Z'/Q+M')\ll Q^2Z'$ by Definition~\ref{def:cubic_reciprocal}. Summation over $g,l$ proves the claim.
\end{proof}

\begin{theorem}[Cubic mean square]\label{thm:cubic_reciprocal}
Under Definition~\ref{def:cubic_reciprocal} we have $\sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2 Z$.
\end{theorem}
\begin{proof}
For the coprime sum use Lemma~\ref{lem:cubic_positive} at each $r$. Lemmas~\ref{lem:cubic_double}, \ref{lem:cubic_single} and~\ref{lem:cubic_nonprincipal} exhaust the nonzero determinants. Sum over $r$ and apply Lemma~\ref{lem:cubic_reduction}.
\end{proof}

\subsection{Three smooth factors on a longer range}\label{subsec:longer_central_forms}

\begin{definition}[Extended central lists]\label{def:longer_central_lists}
In Section~\ref{subsec:longer_central_forms} use Definitions~\ref{def:central_lists} and~\ref{def:central_moduli} with $A(.057)\le.1869$, $v_1+v_2\le.5315$ and $.531519\le\theta\le.53152$. Denote the two families by $\mathcal Q_e,\mathcal B_e$. Retain the scale conventions of Definition~\ref{def:prescribed_scale_convention}.
\end{definition}

\begin{definition}[New cutoffs]\label{def:longer_central_cutoffs}
Use Definition~\ref{def:central_cutoffs} with $a=.42613$, $r_*=.14772$, $b_*'=.215$ and $\sigma=.14774$. Put $w_*=.13920$. Use the counts and weights of Definitions~\ref{def:central_counts} and~\ref{def:central_triples} at these cutoffs.
\end{definition}

\begin{lemma}[Splits for the conductor]\label{lem:longer_central_divisors}
Each $b_*\in\mathcal B_e$ admits the splits of Lemma~\ref{lem:central_divisors} at every indicated $\gamma$ and a divisor of exponent within $2\epsilon$ of any $y_0\in[.041,.064]$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:longer_central_lists} the large primes now have total at most $.3738$. In the four parts of Definition~\ref{def:two_list_capacities} we have $a_1\ge.300021$, $a_2>.12608$ and $a_1+a_3\ge.37391175$. The third largest length is at most $.09345$. These bounds suffice for the placement in Lemma~\ref{lem:central_divisors}. At a failure below $.057$ but above $\epsilon$, the sum of the two maxima of Definition~\ref{def:two_list_condition} is at most $.5315$ if both use the totals, and at most $\max(.52497,.49999+y)$ otherwise. As $\theta-a_4=.49999825$ the contradictions in Lemma~\ref{lem:two_list_small} still hold.

For the additional divisor take two parts of lengths $\theta-y_0,y_0$. Put all the large primes in the first part, of length at least $.467519$. A smaller prime of length $y>\epsilon$ cannot fail to fit since $A_1(y)+A_2(y)+y\le\max(.5315,.52497,.49999+y)-2y<\theta$. At a later failure the total remaining space is at most $2\epsilon$.
\end{proof}

\begin{lemma}[Transfer and two groups]\label{lem:longer_central_transfer}
Lemma~\ref{lem:central_transfer} holds for $\mathcal B_e,\mathcal Q_e$. Lemma~\ref{lem:central_one_two} holds on $\mathcal Q_e$ with endpoints $.31305$ and $.42612$.
\end{lemma}
\begin{proof}
Use $Y=x^{.53152}/b_0\ge x^{.000019}$ in Lemma~\ref{lem:central_transfer} and use $531520000$ in place of $529400000$. For the smooth estimate apply Lemma~\ref{lem:longer_central_divisors} at $\gamma=1-\theta$ since $2\theta-.75+5\eta\le.313045$. For the bilinear estimate $.30+2\lambda+30\eta\le.42611$. The upper bounds for the exponents of $RQ^2,Q$ in Lemma~\ref{lem:central_one_two} become $2(.53152)-.42612+3\eta+o(1)<.637$ and $.53152-.42612+3\eta+o(1)<.106$. The other four savings there are unchanged.
\end{proof}

\begin{definition}[Three smooth variables]\label{def:longer_central_smooth}
Use $F=\alpha*\psi_1*\psi_2*\psi_3$ with a coefficient at $M=x^w$, $0\le w\le w_*$, and smooth factors at $N_i$ in Definition~\ref{def:coefficient_sequences}. Require $MN_1N_2N_3\asymp x$ and $N_iN_j\ge x^{1-a-o(1)}$ for $i\ne j$, with Definition~\ref{def:longer_central_cutoffs}.
\end{definition}

\begin{definition}[Primitive part]\label{def:longer_central_conductor}
For $b_*\in\mathcal B_e$ take $b_*=df$ with $f>1$ the conductor of a character on $b_*$. Put $\nu:=\log_x f$, $U:=\theta-\nu$. In a dyadic range $f\sim F_0$ use the same exponents up to $o(1)$.
\end{definition}

\begin{lemma}[Small conductors]\label{lem:longer_central_small}
For Definition~\ref{def:longer_central_smooth} the part with $f\le x^{.4998}$ in the discrepancy sum over $\mathcal B_e$ is $\ll_\circ x^{.9998}$ for one coherent choice of units.
\end{lemma}
\begin{proof}
The principal character cancels by orthogonality. Fix $d,F_0$ in Definition~\ref{def:longer_central_conductor}. For each primitive character modulo $f$ use Lemma~\ref{lem:prescribed_smooth_character} on the three smooth factors with the coprimality restriction at $d$. Their product of sums is $O_\circ((x/M)^{1/2})$. Put $\alpha_d(m):=\alpha(m)\mathbf1_{(m,d)=1}$. The large sieve gives
\[
 \sum_{f\sim F_0}\frac1{\varphi(f)}\sum_{\chi\bmod f}^{\rm prim}
 |\sum_m\alpha_d(m)\chi(m)|^2\ll_\circ (F_0^2+M)M/F_0.
\]
Indeed the Gauss sum reduction and separated fractions in Lemmas~\ref{lem:prescribed_spaced_points} and~\ref{lem:prescribed_hybrid_sieve} give the bound at zero frequency with spacing $\gg F_0^{-2}$. The sum of the weights $1/\varphi(f)$ over these characters is $O(F_0)$. Cauchy--Schwarz gives $O_\circ(\sqrt{x(F_0^2+M)}/\varphi(d))$ for this block. Sum using $M\le x^{.13920}$ and $\sum_{d\le x}1/\varphi(d)\ll_\circ1$.
\end{proof}

\begin{definition}[A conductor factor]\label{def:longer_central_split}
For $f>x^{.4998}$ take a divisor $b'$ of $b_*$ of exponent within $2\epsilon$ of $\lambda-2U/3+.00005$. Put $r=(b',f)$, $q=f/r$, $r\sim R$, $q\sim Q$, and $s'=\log_x r$.
\end{definition}

\begin{lemma}[Conductor margins]\label{lem:longer_central_margins}
Definition~\ref{def:longer_central_split} is possible, $s'>2\nu-1+.000049$ and $5s'+w<\nu$. For $0\le t'\le3U$ we have $3s'+\nu+t'+2w<.9992$.
\end{lemma}
\begin{proof}
Since $0\le U\le.03172$ and $.063038\le\lambda\le.06304$, the requested center lies in $[.041,.064]$. Apply Lemma~\ref{lem:longer_central_divisors}. Only a divisor of $d$ is lost, so
\[
 \lambda-5U/3+.00005-2\epsilon\le s'\le\lambda-2U/3+.00005+2\epsilon.
\]
In particular $r>1$, since the lower bound exceeds $.010$. Use $2\nu-1=\lambda-2U$ and $5(.063091)+.13920<.4998$. Finally
\[
 3s'+\nu+t'+2w\le3(.06304)+.00015+6\epsilon+.53152+2(.13920)<.9992.
\]
\end{proof}

\begin{lemma}[Large conductors]\label{lem:longer_central_large}
Under Definition~\ref{def:longer_central_smooth} the sum over $\mathcal B_e$ of the absolute large-conductor contributions is $\ll_\circ x^{1-.00002}$ for each coherent class.
\end{lemma}
\begin{proof}
Fix $d$ and dyadic ranges as in Definitions~\ref{def:longer_central_conductor} and~\ref{def:longer_central_split}. In each smooth sum use M\"obius inversion on $(n_i,d)=1$, taking $l_i\mid d$. Put $t=l_1l_2l_3$. For $\psi_i(n)=w_i(n/N_i)$ and primitive $\chi$ modulo $f$, Poisson summation gives the term without its M\"obius sign as
\[
 \chi(l_i)\frac{N_i\tau_f(\chi)}{l_i f}\sum_{h_i\ne0}\overline{\chi(h_i)}\widehat w_i(h_iN_i/(l_i f)).
\]
Fix the three signs, with product $\sigma_0$. Each $N_i\le x^{a+o(1)}$ by the complementary pair bound. At $\epsilon_0=10^{-6}$ truncate and partition smoothly into $|h_i|\asymp H_i$ with $1\le H_i\ll x^{\epsilon_0}l_i F_0/N_i$. Rapid decay gives arbitrary power savings in the omitted part. Thus
\[
 Z=M H_1H_2H_3\ll x^{3\epsilon_0}F_0^3t M^2/x.
\]
Separate $f/F_0$ from the three weights by the fundamental theorem of calculus as in Lemma~\ref{lem:prescribed_poisson_saving}. On $1\le y\le2$ each factor $\widehat w_i(\pm H_i zN_i/(l_iF_0 y))$ with its dyadic cutoff in $z$ satisfies Definition~\ref{def:prescribed_weight_convention}, also after one derivative in $y$. Differentiating the product leaves three separated factors in each term. Only a restriction on $f$ remains.

For $h=|h_1h_2h_3|$ the character multiplier besides the Gauss sums is $\chi(tm)\overline{\chi(\sigma_0 a_f h)}$, where $a_f$ is the reduction of the coherent class. Thus the character sum divided by $\varphi(f)$ is $f\mathcal K_f(\sigma_0 a_f h/(tm))$ by Definition~\ref{def:cubic_sum}. The unit $\sigma_0 a_f/t$ is fixed modulo $r$ once $r$ is fixed, since $t$ is fixed and $(d,f)=1$. Take $\alpha_d$ of Lemma~\ref{lem:longer_central_small} in Definition~\ref{def:cubic_reciprocal}. Including the three Poisson factors and the remaining $1/\varphi(d)$ bounds this block by
\[
 \ll_\circ\frac{x}{\varphi(d)M t F_0^2}\sum_{r,q}|T_{r,q}|.
\]
By Lemma~\ref{lem:longer_central_margins}, $R^4 M\le Q$ and, since $\log_x t\le3U$,
\[
 \log_x(R Z/Q^2)\le 3s'+\nu+\log_x t+2w-1+3\epsilon_0+o(1)<0.
\]
Use Cauchy--Schwarz over $O(F_0)$ moduli and Theorem~\ref{thm:cubic_reciprocal}. The square of the block bound divided by $(x/\varphi(d))^2$ is
\[
 \ll_\circ\frac{F_0 RQ^2 Z}{M^2t^2 F_0^4}
 \ll \frac{x^{3\epsilon_0}F_0^2}{xRt}\le x^{-.000046+o(1)}.
\]
There are $\ll_\circ1$ choices of the divisors and scales for fixed $d$. Summing $1/\varphi(d)$ gives the claimed bound.
\end{proof}

\begin{theorem}[Three factors at the extended level]\label{thm:longer_central_smooth}
For $F$ of Definition~\ref{def:longer_central_smooth} we have $F\in\mathcal E(\mathcal Q_e)$.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:longer_central_small} and~\ref{lem:longer_central_large} give a power saving for each coherent choice on $\mathcal B_e$. Use the random choice in Theorem~\ref{thm:prescribed_smooth_distribution} to absorb the divisor weights and maxima. Transfer by Lemma~\ref{lem:longer_central_transfer}, using the localization of Definition~\ref{def:central_lists}.
\end{proof}

\begin{lemma}[Extended counts and means]\label{lem:longer_central_counts}
At the cutoffs of Definition~\ref{def:longer_central_cutoffs}, $\Psi_\pm\in\mathcal E(\mathcal Q_e)$ and $\Psi_-\le\beta_i\le\Psi_+$. Their means as in Lemma~\ref{lem:central_means} satisfy $\nu_->.99867$ and $\nu_+<1.06390$.
\end{lemma}
\begin{proof}
The table of Lemma~\ref{lem:central_signs} applies since $3(.14771)>a$, $7(.14771)>1$ and $(3a-1)/2=.139195<.14771$, a strict lower bound on each prime size for large $x$. With $t=5a-2=.13065$ the smallest vertex product for five factors is again $\sigma(a/2)^4$, since
\[
 .00030447<\sigma(a/2)^4<.000305<(4a-1)(1-a)^4/3^5<5^{-5}.
\]
Substitute in the two simplex bounds of Lemma~\ref{lem:central_means} to obtain
\[
 24m_5\le \frac{t^4}{720\sigma(a/2)^4}<.00133,
 \qquad (12/5)m_4\le\frac{t^3}{30\sigma^3(1-3a/2)}<.06390.
\]
For Lemma~\ref{lem:central_separation} the proper boundaries have $.538+a<1$ and $r_*>.10$. Both bilinear groups at a crossing have size at least $a-o(1)>.42612$ since $a+r_*=.57385<1-a$. For a marked triple $2b_*'>a$. The remaining smooth size in the absence of a crossing is at least $1-a-b_*'-o(1)>.31305$. Thus the one- and two-group steps of Lemma~\ref{lem:central_counts} follow from Lemma~\ref{lem:longer_central_transfer}. For the three free factors in the last step the pair sums exceed $1-a-o(1)$ and the residual size is at most $.139195+o(1)<w_*$. Apply Theorem~\ref{thm:longer_central_smooth} and combine the counts.
\end{proof}

\begin{definition}[Extended indices]\label{def:longer_central_indices}
In Theorem~\ref{thm:longer_central_comparison} use Definition~\ref{def:central_coefficients}, replacing the ordinary entries by $(.99867,1.06390)$ when the right endpoint of $E_k$ is at most $.26575$ and all retained lists of nonzero values on $S_j,E_j$ for $j\le k$ satisfy Definition~\ref{def:longer_central_lists}.
\end{definition}

\begin{theorem}[Extended comparison]\label{thm:longer_central_comparison}
With Definition~\ref{def:longer_central_indices} the estimate $P\ge d_0+\sum_l c_l d_l$ holds for every choice of positive $x_k$.
\end{theorem}
\begin{proof}
For each replacement the sum of any two endpoints is at most $2(.26575)=.5315$. Use Lemma~\ref{lem:longer_central_counts} in the proof of Lemma~\ref{lem:central_entries}. The coprime mean error remains $x^{1-r_*+o(1)}$ with the new $r_*$. As in Theorem~\ref{thm:central_forms} the resulting two inequalities hold on the whole principal form. On unchanged indices retain the bounds of Theorem~\ref{thm:central_comparison}. Apply Theorem~\ref{thm:reflected_comparison}.
\end{proof}

\subsection{Products on the short and exterior intervals}\label{subsec:interval_products}

\begin{definition}[Pairs of intervals]\label{def:interval_product_moduli}
In Section~\ref{subsec:interval_products} use Definition~\ref{def:reflected_intervals} and let $T_l$ be the right endpoint of $l$. For $.52497\le t\le.5704$ let $\mathcal Q(t)$ be the family of Definition~\ref{def:two_list_moduli} with $v_1+v_2\le t$ in place of $.52497$.
\end{definition}

\begin{definition}[Exterior levels]\label{def:interval_product_levels}
Put $b_1:=b/s$ and $y_l:=.87498-2T_l$ for exterior $l$. On short intervals put $y_l:=z_l$. For $J_i$ of Definition~\ref{def:full_weight_marginals} put $X_{il}:=\mathcal A_{J_i}(V_{i,l,x})$ and $m_i:=n+h_i$.
\end{definition}

\begin{lemma}[Smooth completion for pairs]\label{lem:interval_product_smooth}
On $[x/2,3x]$ the convolution of Definition~\ref{def:prescribed_smooth_convolution} lies in $\mathcal E(\mathcal Q(t))$ if $\log_x N\ge2t-.74997$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_list_enlargements} with $Y=x^{t+.00001}/b_0$ and at most $570410000$ added primes. By Definition~\ref{def:interval_product_moduli} we have $Y\ge x^{.000009}$ for large $x$. The resulting $b_*$ have exponents $t+.000009\le\theta\le t+.00001$. With $\lambda=2\theta-1$ and $\eta=10^{-6}$ prescribe lengths $\lambda+2.5\eta$ and $1-\theta-2.5\eta$. The second exceeds $.42958$, so it takes all factors of length at least $.057$ by Definition~\ref{def:two_list_condition}.

At a failure for $\epsilon<y<.057$ in Lemma~\ref{lem:two_list_small}, the two unused spaces give
\[
 \theta<A_1(y)+A_2(y)+y\le\max\{t,.52497,.49999+y\}-2y<\theta.
\]
Thus the first length is attained within $2\epsilon$ by the final placement in that lemma. This gives Definition~\ref{def:prescribed_modulus_split}. We have $2\theta-.75+5\eta\le 2t-.749975$. Apply Theorem~\ref{thm:prescribed_smooth_distribution} and transfer as in Lemma~\ref{lem:central_transfer}, with $570410000$ in the bound on the number of added factors. The convolution is bounded by $x^{o(1)}$ by the coefficient bounds.
\end{proof}

\begin{definition}[Factors above a cutoff]\label{def:interval_product_sizes}
Fix $0<c<.14$. For squarefree $m$ with all primes at least $x^c$ use the ordered sizes $\mathbf u(m)=(\log_m p)_{p\mid m}$ in increasing order. On these lists take $\mu$ equal to the measure of Definition~\ref{def:factorization_weights_ordered_density} on $u_1\ge c$, with mass one at $(1)$.
\end{definition}

\begin{definition}[Weights on the factors]\label{def:interval_product_functions}
Let $F$ be bounded and continuous $\mu$-almost everywhere on the ordered simplices of Definition~\ref{def:interval_product_sizes}, defined also down to $u_1=c/2$. Put $F_x(m)=F(\mathbf u(m))$ there with the cutoff $p\ge x^c$, and zero for other integers.
\end{definition}

\begin{lemma}[Localized products on the short intervals]\label{lem:interval_product_boxes}
On $[x+h_i,2x+h_i)$ any fixed convolution of prime indicators weighted by $f_j(\log_x p)$, $f_j\in C_c^\infty((c/2,2))$, lies in $\mathcal E(\mathcal Q(.52497))$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:prescribed_family_estimate}. First replace each prime indicator by $\Lambda(m)/\log m$. A product with a proper prime power in one position is divisible by a prime square. For a square power in a position of dyadic scale $N$, the other factors have product $d\ll x/N$. In a unit class modulo $b_0$, the base of the square lies in $\le 2^{\omega(b_0)}$ classes at each $d$. This gives $\ll_\circ x/(\sqrt N b_0)+x/N$ terms per modulus. For the small scales we instead sum over the base first, with $O(1+x/(Nb_0))$ choices of $d$ per base and $\ll_\circ1$ factorizations. This gives $\ll_\circ x/(\sqrt N b_0)+\sqrt N$. Use the latter estimate for $N\le x^{.8}$ and the former otherwise. For powers of order $j\ge3$ the corresponding bound by summing over the base is $\ll_\circ x N^{1/j-1}/b_0+N^{1/j}$. All these estimates include the means and save a power after summing over $b_0\le W_0 x^{.52497}$.

Use the identity of Lemma~\ref{lem:prescribed_prime_transfer} in each position with the same cutoff $(2x)^{1/20}$, enlarged to $(3x)^{1/20}$ for the interval here. On boxes of logarithmic width $h=(\log x)^{-D}$ replace each reciprocal logarithm by its value at a representative point. The error has the majorant $O(h\tau(m)^C(\log x)^C)$ at the full product $m$, with $C$ independent of $D$. Lemma~\ref{lem:divisor_moment_bounds} summed as in Lemma~\ref{lem:prescribed_prime_transfer} absorbs this error. Endpoints of the total interval are treated there by strips of length $O(hx)$.

The smooth weights on the prime positions have bounded derivatives in $\log_x p$. Freezing them as well costs the same error. On each remaining box use Lemma~\ref{lem:prescribed_local_products} on the enlargements of Lemma~\ref{lem:two_list_split}. Indeed the subsum proof only uses positivity of the scales, their normalized sum one in logarithms and the smoothness of any factor of exponent at least $.3$. For a group of exponent at least $.4$ the number of factors is bounded, so a factor has scale $\ge x^\kappa$ for a fixed $\kappa>0$, as required in Lemma~\ref{lem:prescribed_local_tests}. Transfer by the proof of Lemma~\ref{lem:central_transfer} with $Y=x^{.52498}/b_0$ and Lemma~\ref{lem:two_list_enlargements}. The estimate permits any fixed logarithmic power for the number of boxes. Choose $D$ for the preceding errors first.
\end{proof}

\begin{lemma}[Products of two short sums]\label{lem:interval_product_short}
For short $l,j$ we have $D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}F_x(m_i))\to\mathbf1_{l=j}d_l\int F\,\mathrm d\mu$.
\end{lemma}
\begin{proof}
First take a fixed number $p$ of labelled prime factors and a product of smooth functions of their lengths $\log_x p_j$, supported away from zero in $(c/2,2)$. Give each labelling weight $1/p!$. By Definition~\ref{def:interval_product_levels} the endpoint sum is at most $.52497$. Apply Lemma~\ref{lem:interval_product_boxes} to the retained expansion of Lemma~\ref{lem:two_list_entries}. Repeated primes can be removed with the square-divisibility bound in Lemma~\ref{lem:interval_product_boxes}, using a dyadic partition of the repeated prime. The coprime mean and the retained diagonal are as in Lemma~\ref{lem:central_entries}, with $c/2$ in place of $r_*$. Prime partial summation as in Lemma~\ref{lem:central_means} gives the integral over the simplex divided by $p!$ before ordering. For $p=1$ use the prime number theorem.

For fixed real coefficients on the short sums, their square gives a positive measure on these labelled sizes. Its mass on the region of minimum length at least $3c/4$ is bounded by using smooth majorants in each variable. Products of smooth functions approximate continuous functions uniformly on the compact region, using also a smooth cutoff equal to one there and supported above $c/2$. Thus we have weak convergence after insertion of that cutoff. Ordering is continuous. Replacing $\log_x p_j$ by $\log_{m_i} p_j$ in the recorded data changes each coordinate by $o(1)$ uniformly. Keep also the original coordinates for the lower cutoff $p_j\ge x^c$. The limiting measure gives zero mass to the boundary $u_1=c$ and to the discontinuities allowed in Definition~\ref{def:interval_product_functions}. Hence convergence holds for this test by upper and lower continuous approximation. Sum over the finitely many sizes and polarize to obtain the entry.
\end{proof}

\begin{definition}[Lists of auxiliary factors]\label{def:interval_auxiliary_lists}
For a finite list $A$ of lengths at least $c$ put $|A|_1:=\sum_{u\in A}u$. Use $\mathrm d\omega(A):=\prod_{u\in A}(\mathrm du/u)/j!$ on $j$ labelled lengths, including mass one on the empty list. All functions of such lists are symmetric.
\end{definition}

\begin{definition}[Smooth length]\label{def:interval_smooth_length}
With $D$ of Lemma~\ref{lem:dense_divisibility_law_of_large_factors} put $w(v):=\int_0^{\max(v,0)}D(t/c)\,\mathrm dt$. For a squarefree integer $r$ let $A_r$ consist of $\log_x p$ for $p\mid r$, $p\ge x^c$.
\end{definition}

\begin{definition}[Auxiliary sum]\label{def:interval_auxiliary_sum}
For bounded $h$ continuous $\omega$-almost everywhere put
\[
 Y(y,h;m):=b_1^{-1}\sum_{r\le x^y,\,(r,W_0)=1}\frac{\mu^2(r)h(A_r)}{\varphi(r)}\prod_{p\mid r}(1-p\mathbf1_{p\mid m}).
\]
\end{definition}

\begin{lemma}[Auxiliary measure]\label{lem:interval_auxiliary_measure}
Restricting the sum in Definition~\ref{def:interval_auxiliary_sum} to $(r,m)=1$ for a prime $m> x^{.4}$ gives limit $\int h(A)w(y-|A|_1)\,\mathrm d\omega(A)$ for $0\le y\le.4$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:harmonic_measure_scale} and~\ref{def:interval_product_levels} the marginal in physical length $\log_x r$ is Lebesgue measure when the harmonic weight is divided by $b_1$. Apply Lemma~\ref{lem:dense_divisibility_law_of_large_factors} as in Lemma~\ref{lem:two_list_ordinary}, using Definitions~\ref{def:interval_auxiliary_lists} and~\ref{def:interval_smooth_length}. Integrating the residual length gives $w$. The total mass with $h=1$ is $y$. For any fixed $h$ the convergence is uniform in $y$ by subdivision into intervals of arbitrarily small mass and boundedness. In particular the harmonic sum on $A_r=\varnothing$ divided by $b_1$ converges uniformly to $w(y)$, positive for $y>0$.
\end{proof}

\begin{definition}[Exterior coefficients]\label{def:interval_exterior_coefficients}
Fix $k$ in Definition~\ref{def:reflected_forms}. Put $y=y_{E_k}$. Take $h$ as in Definition~\ref{def:interval_auxiliary_sum}, zero for $|A|_1\ge y$, with $\int h(A)w(y-|A|_1)\,\mathrm d\omega(A)=1$. For $l=E_j$, $j\le k$, put $h_l(A)=h(A)w(y-|A|_1)/w(y_l-|A|_1)$, with $0/0=0$.
\end{definition}

\begin{definition}[Finite smooth length]\label{def:interval_finite_length}
Let $w_x(v):=b_1^{-1}\sum_{r\le x^v,\,(r,W_0)=1,\,A_r=\varnothing}\mu^2(r)/\varphi(r)$. Use $h_{l,x}$ for the coefficient of Definition~\ref{def:interval_exterior_coefficients} with $w_x$ in both positions of the quotient.
\end{definition}

\begin{definition}[First coordinate]\label{def:interval_first_coordinate}
Let $Y_l(m)$ be $Y(y_l,h_{l,x};m)$ divided by its value at any prime exceeding $x^{.4}$. For short $l$ use $h_l=h_{l,x}=1$ instead. Denote the denominator by $e_l$.
\end{definition}

\begin{definition}[Additional coordinates]\label{def:interval_extra_coordinates}
Take a bounded nonnegative $f$ continuous $\omega$-almost everywhere and supported on $0<|A|_1\le.51$. For exterior $l$ and squarefree $d>1$ with all primes at least $x^c$ put $z_{ld}:=y_l-(\log_x d)/2$ when $f(A_d)>0$.
\end{definition}

\begin{definition}[Vectors on integers]\label{def:interval_lift_vectors}
Start $\mathbf Y_l$ with $Y_l$. On the indices of Definition~\ref{def:interval_extra_coordinates} adjoin $\sqrt{f(A_d)}\mathbf1_{d\mid m}Y(z_{ld},\mathbf1_{A=\varnothing};m)$ divided by the value of the auxiliary sum at a prime above $x^{.4}$. Use zero in the remaining coordinates.
\end{definition}

\begin{definition}[Exterior costs]\label{def:interval_exterior_costs}
For exterior $l$ put
\[
 C_l^*:=\int h_l(A)^2 w(y_l-|A|_1)\,\mathrm d\omega(A)+\int_{0<|A|_1\le .51}\frac{f(A)}{w(y_l-|A|_1/2)}\,\mathrm d\omega(A).
\]
\end{definition}

\begin{lemma}[Normalization of the vectors]\label{lem:interval_vector_normalization}
For exterior $l$, $e_l\to1$. All denominators are bounded away from zero and every $\mathbf Y_l(m_i)$ is the first unit vector on $\pi_i=1$.
\end{lemma}
\begin{proof}
For short $l$, Lemma~\ref{lem:interval_auxiliary_measure} gives $e_l\to y_l>0$. For exterior $l$, $.30458\le y\le y_l<.351$ and $|h_l|,|h_{l,x}|\le |h|$. By Definition~\ref{def:interval_finite_length} and Lemma~\ref{lem:interval_auxiliary_measure}, $h_{l,x}-h_l\to0$ uniformly on $|A|_1\le y-\delta$ for any fixed $\delta>0$. The remaining strip up to $y$ has limiting harmonic mass tending to zero with $\delta$, since $y>0$ and the nonempty lists have a density. Thus Definitions~\ref{def:interval_exterior_coefficients} and~\ref{def:interval_first_coordinate} give $e_l\to1$. In Definition~\ref{def:interval_lift_vectors}, $z_{ld}\ge.04958$, so the other denominators have uniform positive lower bounds by the same lemma. None of the marked $d\le x^{.51}$ divides a detected prime. This proves the assertion.
\end{proof}

\begin{lemma}[Completion for two vectors]\label{lem:interval_vector_completion}
In $\sum_i\mathcal E(X_{il}X_{ij}\langle\mathbf Y_l(m_i),\mathbf Y_j(m_i)\rangle)$ the ordinary local means give the value up to $o(D_x)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:interval_vector_normalization} and expand the retained sums as in Lemma~\ref{lem:two_list_entries}. Fix two intervals and put $t:=\max(.52497,T_l+T_j)$. By Definition~\ref{def:two_list_profile} each modulus belongs to $\mathcal Q(t)$, since every retained total on these intervals exceeds $.23977$. Expand the two first coordinates as divisor sums on $m_i$. For each auxiliary divisor $a$ the absolute coefficient is $O(a/\varphi(a))$ by removing $a$ from its root in Definition~\ref{def:interval_auxiliary_sum} and using Lemma~\ref{lem:interval_auxiliary_measure}. Thus the coefficient of a least common multiple $M_0$ is divisor bounded and independent of the retained assignments. The same holds for the additional coordinates. Both marks must be the same $d$, and the two remaining divisors have only primes below $x^c$. Hence $M_0$ determines $d$ in these terms and
\[
 M_0\le d x^{z_{ld}+z_{jd}}=x^{y_l+y_j}.
\]
This bound also holds for the first coordinates. For two exterior intervals $y_l+y_j=1.74996-2t$. With a short interval the same upper bound holds since $y_l+2T_l=.5+T_l$ on that side, and if $T_l+T_j<.52497$ the sum of the two levels is at most $.261+.351<1.74996-2(.52497)$.

Use fixed smooth upper and lower bounds on $m_i/x$ supported in $[1/2,3]$ as in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. Separate the smooth function of $M_0 b'/x$ on dyadic blocks with $m_i=M_0 b'$ by Fourier inversion in the logarithm. Truncation at a sufficiently large logarithmic power gives arbitrary logarithmic saving by rapid decay, using the divisor bound per integer and Lemma~\ref{lem:divisor_moment_bounds}. The smooth factor on $b'$ has exponent at least $2t-.74996-o(1)$. Lemma~\ref{lem:interval_product_smooth} applies, absorbing the logarithmic powers in the separated weights. The dyadic cutoffs may be taken smooth and sufficiently narrow so that the products lie in $[x/2,3x]$, using initial smooth bounds supported in $(.6,2.7)$.

At a unit class modulo $q$ the mean vanishes for $(M_0,q)>1$. Otherwise summing over $b'$ coprime to $q$ gives the ordinary density $1/(qM_0)$ with integrated smooth weight, up to $O(\tau(q)/\varphi(q))$ by inclusion and exclusion. The sum of these errors before normalization is $\ll_\circ x^{y_l+y_j}$, with $y_l+y_j<.701$. These estimates apply simultaneously to all entries of the vector square. As the local means after normalization are bounded by the diagonal calculation of Lemma~\ref{lem:interval_vector_diagonal} below, squeeze each square by taking the integrals to one and polarize.
\end{proof}

\begin{lemma}[Ordinary diagonal for the vectors]\label{lem:interval_vector_diagonal}
After division by $D_x$ the local means in Lemma~\ref{lem:interval_vector_completion} tend to $\mathbf1_{l=j}d_l C_l^*$, with $C_l^*=1/z_l$ on short intervals.
\end{lemma}
\begin{proof}
Consider just the independent local averages, before passing from smooth bounds to the interval. For the first coordinates the overlap calculation of Lemma~\ref{lem:full_weight_ordinary_majorant} applies since the auxiliary coefficients in the harmonic sums are bounded. The retained diagonal is zero between distinct intervals. In a square the auxiliary mean is
\[
 \frac1{b_1^2 e_l^2}\sum_{r\le x^{y_l},\,(r,W_0)=1}\frac{\mu^2(r)h_{l,x}(A_r)^2}{\varphi(r)}.
\]
Multiply by $b_1$ and use Lemmas~\ref{lem:interval_auxiliary_measure} and~\ref{lem:interval_vector_normalization}. This gives $1/z_l$ on short intervals and the first integral of Definition~\ref{def:interval_exterior_costs} on exterior intervals. The factor $1/b_1=s/b$ is the same as for the prime mean in Lemma~\ref{lem:two_list_entries}.

For a common mark $d$ the density is $1/d$. At primes of $d$ both remaining auxiliary sums omit the prime. Each retained local factor is one on the prescribed residue, since the shifts are distinct there. Thus any occurrence of such a prime in a retained root costs $O(1/(p-1))$ in addition to the density. There are boundedly many marked primes, all at least $x^c$. The total error from deleting these occurrences, or restoring them in the independent retained diagonal, is $o(D_x)$ since $\sum_d 1/d=O_c(1)$ over the marks by Mertens' theorem. At other primes the first-coordinate overlap estimate applies uniformly in $d$.

For $j=l$ the remaining auxiliary diagonal equals the reciprocal harmonic sum on roots $r\le x^{z_{ld}}$ with $A_r=\varnothing$ and $(r,W_0)=1$. After multiplication by $b_1$ it is $1/w(z_{ld})+o(1)$ uniformly by Lemma~\ref{lem:interval_auxiliary_measure}. Sum with weight $f(A_d)/d$ and use Mertens' theorem on the marked primes. Repetitions have vanishing mass. This gives the second integral of Definition~\ref{def:interval_exterior_costs}. The retained limit in Lemma~\ref{lem:two_list_ordinary} completes the calculation.
\end{proof}

\begin{lemma}[Products with ordinary vectors]\label{lem:interval_vector_products}
We have $D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}\langle\mathbf Y_l(m_i),\mathbf Y_j(m_i)\rangle)\to\mathbf1_{l=j}d_l C_l^*$.
\end{lemma}
\begin{proof}
Combine the independent calculation of Lemma~\ref{lem:interval_vector_diagonal} with the smooth upper and lower bounds of Lemma~\ref{lem:interval_vector_completion}.
\end{proof}

\begin{lemma}[A common value on rough integers]\label{lem:interval_common_vector}
On $m$ of Definition~\ref{def:interval_product_sizes} in $[x/2,3x]$ all exterior vectors $\mathbf Y_l(m)$ for $l=E_j$, $j\le k$, coincide.
\end{lemma}
\begin{proof}
For the additional coordinates every prime of the auxiliary root is below $x^c$, so its factors are one. This gives $\sqrt{f(A_d)}\mathbf1_{d\mid m}$ independently of $l$. For the first coordinate group the roots by their part $d$ composed of primes at least $x^c$. The remaining factors are again one. Summing over this remaining part in Definition~\ref{def:interval_first_coordinate} gives
\[
 h_{l,x}(A_d)w_x(y_l-|A_d|_1)=h(A_d)w_x(y-|A_d|_1)
\]
by Definition~\ref{def:interval_finite_length}. The other factors are $\mu^2(d)\varphi(d)^{-1}\prod_{p\mid d}(1-p\mathbf1_{p\mid m})$. They do not depend on $l$. The denominators $e_l$ therefore coincide as well, by taking $m$ prime.
\end{proof}

\begin{definition}[Values on a list]\label{def:interval_list_values}
For a sublist $B$ set $g(B):=(-1)^{\#B}\int h(B\cup A)w(y-|B|_1-|A|_1)\,\mathrm d\omega(A)$. For an ordered list $U'$ of Definition~\ref{def:interval_product_sizes} put $Z(U'):=\sum_{B\subseteq U'}g(B)$ and $J(U'):=Z(U')^2+\sum_{B\subseteq U'}f(B)$. Use subsets of positions.
\end{definition}

\begin{lemma}[Limit of the common value]\label{lem:interval_list_limits}
At $\mu$-almost every $U'$ the first coordinate and squared norm in Lemma~\ref{lem:interval_common_vector} tend to $Z(U')$ and $J(U')$ whenever $\mathbf u(m)\to U'$.
\end{lemma}
\begin{proof}
Expand the product in the proof of Lemma~\ref{lem:interval_common_vector}. Fix the sublist $B$ of primes of $m$ selected from the factors $-p\mathbf1_{p\mid m}$. Its product $d_0$ contributes $(-1)^{\# B} d_0/\varphi(d_0)$, tending to $(-1)^{\#B}$. The remaining marked primes in $d$ have harmonic weights $1/(p-1)$. Their joint measures converge to $\mathrm d\omega(A)$ by Mertens' theorem. Excluding primes of $d_0$ and repetitions costs $O_c(x^{-c})$ in this bounded sum, since $\sum_{p\ge x^c}(p-1)^{-2}=O(x^{-c})$. The smooth length converges uniformly by Lemma~\ref{lem:interval_auxiliary_measure}.

Each nonempty proper sublist of $U'$ has an absolutely continuous marginal on its coordinates by Definition~\ref{def:factorization_weights_ordered_density}. Thus for almost every such list $h$ is continuous at $B\cup A$ for $\omega$-almost every $A$ by Fubini, including the atom at the empty list. For $B=\varnothing$ use the hypothesis on $h$ directly. For the full list the size tends to one and the summand vanishes. Since $\log_x m=1+o(1)$, weak convergence on adjoining the convergent coordinates of $B$ now gives $g(B)$ of Definition~\ref{def:interval_list_values}. The denominator tends to one by Lemma~\ref{lem:interval_vector_normalization}. Applying the same continuity argument to $f$ on the additional coordinates gives the assertion for the squared norm. All these sums are uniformly bounded on the indicated integers by the same harmonic estimates.
\end{proof}

\begin{definition}[Restricted pairs]\label{def:interval_restricted_pairs}
For the chosen tests require $A(.057)\le.1869$ for every retained list on $S_j,E_j$, $j\le k$, at a nonzero value of $U$. Denote by $\mathcal Q^*(t)$ the family of Definition~\ref{def:interval_product_moduli} with this extra bound on both lists.
\end{definition}

\begin{definition}[Shifted classes]\label{def:interval_shifted_classes}
For each $i$ use $\mathcal E_i(\mathcal B)$ for Definition~\ref{def:prescribed_family_estimate} with the fixed lists of Lemma~\ref{lem:two_list_entries}, using the shifted residue of Definition~\ref{def:admissible_tuple_averages} on $W_0$.
\end{definition}

\begin{definition}[Short test functions]\label{def:interval_short_tests}
For any chosen short $l$ in $H_k$ take $F_l$ as in Definition~\ref{def:interval_product_functions} with $F_l((1))=1$. Require $F_{l,x}\mathbf1_{[x+h_i,2x+h_i)}\in\mathcal E_i(\mathcal Q^*(T_l+T_{E_k}))$ for each $i$.
\end{definition}

\begin{definition}[Short costs]\label{def:interval_short_costs}
For a chosen short $l$ put $C_l^*:=1+\int_{\#U'\ge2}F_l(U')^2/J(U')\,\mathrm d\mu(U')$. Use $0/0=0$ and require finiteness. For unchosen short intervals retain $C_l^*=1/z_l$.
\end{definition}

\begin{lemma}[Entry against an exterior interval]\label{lem:interval_short_exterior}
For chosen $l$ and exterior $j$ in $H_k$ we have $D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}F_{l,x}(m_i))\to0$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_list_entries} with the family of Definitions~\ref{def:interval_restricted_pairs} and~\ref{def:interval_short_tests}. The sum of endpoints is at most $T_l+T_{E_k}$, and $T_l+T_{E_k}>.52497$ by reflection. The discrepancy estimate of Definition~\ref{def:interval_shifted_classes} gives $o(1)$ after normalization. The bounded weight has mean given by prime partial summation as in Lemma~\ref{lem:central_entries}, using Definition~\ref{def:interval_product_functions} and the cutoff $c$. Excluding prime divisors of the modulus from its support costs $\ll_\circ x^{1-c}$ before normalization as in that lemma. The ordinary retained diagonal is zero since the intervals are disjoint.
\end{proof}

\begin{definition}[Regularized mark]\label{def:interval_regularized_mark}
Add $0<\delta<1$ to $f$ on all singleton lists of length at most $.51$. Use $\mathbf Y^\delta$ for the common exterior vector of Lemma~\ref{lem:interval_common_vector} after this replacement, and $J_\delta$ for the new $J$.
\end{definition}

\begin{definition}[Short vectors]\label{def:interval_short_vectors}
For chosen $l$ set $\mathbf V_l:=F_{l,x}\mathbf Y^\delta/\|\mathbf Y^\delta\|^2$ on the domain of Lemma~\ref{lem:interval_common_vector} and zero elsewhere. On all other intervals use $\mathbf V_l:=\mathbf Y_l$ with Definition~\ref{def:interval_regularized_mark}.
\end{definition}

\begin{definition}[Vector entries]\label{def:interval_vector_entries}
For Definition~\ref{def:interval_short_vectors} put
\[
 H^\delta_{lj}:=D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}\langle\mathbf V_l(m_i),\mathbf V_j(m_i)\rangle).
\]
\end{definition}

\begin{lemma}[Short entries]\label{lem:interval_short_products}
For chosen $l$ we have $H^\delta_{lj}\to\mathbf1_{l=j}d_l\int F_l^2/J_\delta\,\mathrm d\mu$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:interval_vector_entries}, by Lemma~\ref{lem:interval_vector_normalization} the common vector is the first unit vector on primes. On each composite of its domain the smallest prime is at most $\sqrt{3x}\le x^{.51}$, so the squared norm is at least $\delta$ by Definition~\ref{def:interval_regularized_mark}. Against an exterior interval the inner product in Definition~\ref{def:interval_short_vectors} is exactly $F_{l,x}(m_i)$, including outside the common domain. Use Lemma~\ref{lem:interval_short_exterior}.

Against a chosen short interval the multiplier on the common domain is $F_{l,x}F_{j,x}/\|\mathbf Y^\delta\|^2$. Against an unchosen short interval it is $F_{l,x}$ times the first coordinate of $\mathbf Y^\delta$ times $Y_j$, divided by the same squared norm. These multipliers are uniformly bounded for fixed $\delta$. For $Y_j$ this follows by expansion on subsets of the bounded list of prime factors of $m_i$. At a divisor of length $t$ the coefficient tends to $(-1)^{\#B}(y_j-t)_+/y_j$ for the corresponding subset $B$, by Lemma~\ref{lem:harmonic_measure_limit} and removal of its primes as in Lemma~\ref{lem:interval_list_limits}. The convergence holds along every sequence of lists tending to a fixed limit.

By Lemma~\ref{lem:interval_list_limits} the multipliers converge along lists approaching almost every limiting list. The positive measures used in Lemma~\ref{lem:interval_product_short} still give the corresponding integrals. Indeed for each tolerance cover a compact set of continuity and convergence of arbitrarily large limiting measure by finitely many open balls of limiting null boundary on which the oscillations about the center values are below that tolerance for large $x$. Such balls exist by the sequential convergence just proved. Take successive differences of the balls and use the uniform bound on the complement. Polarization then gives zero between distinct short intervals and the stated integral on the diagonal.
\end{proof}

\begin{theorem}[Bound from the exterior vector]\label{thm:interval_vector_bound}
With Definitions~\ref{def:interval_exterior_costs} and~\ref{def:interval_short_costs} one has $H_k\le\operatorname{diag}(C_l^*d_l)$.
\end{theorem}
\begin{proof}
Each $\mathbf V_l$ equals the first unit vector on the detected primes by Lemma~\ref{lem:interval_vector_normalization} and Definition~\ref{def:interval_short_tests}. For real $a_l$ on the indices of $H_k$, positivity gives
\[
 H_x[a]\le D_x^{-1}\sum_i\mathcal E(\|\sum_l a_l X_{il}\mathbf V_l(m_i)\|^2),
\]
where $a$ is extended by zero. In the subsequence of Theorem~\ref{thm:two_list_matrix} use Lemma~\ref{lem:interval_short_products} on entries involving a chosen interval and Lemma~\ref{lem:interval_vector_products} elsewhere. The additional exterior cost is $O(\delta)$ by $y_l-.51/2\ge.04958$. On chosen short intervals $J_\delta((1))=1$ and on composites $J_\delta\downarrow J$ as $\delta\downarrow0$. Monotone convergence gives Definition~\ref{def:interval_short_costs}.
\end{proof}

\begin{theorem}[Comparison with mixed entries]\label{thm:interval_mixed_comparison}
In Theorem~\ref{thm:longer_central_comparison} one may use $C_{kl}>1$ with $C_{kl}\ge C_l^*$ on any further row satisfying Theorem~\ref{thm:interval_vector_bound}.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:interval_vector_bound} provides the upper inequality of Definition~\ref{def:reflected_forms} separately at each such $k$. Keep the lower inequality there with $\rho_{kl}=0$. Use Theorem~\ref{thm:reflected_comparison} with the remaining rows unchanged.
\end{proof}

\subsection{An exterior weight with a prescribed value on five factors}\label{subsec:exterior_five_factors}

\begin{definition}[Single factor values]\label{def:interval_single_values}
In Section~\ref{subsec:exterior_five_factors} use $c=.0799$, $y$ of Definition~\ref{def:interval_exterior_coefficients} and $b_2:=13/4$. For $c\le u<y$ set $g_1(u)$ equal to $-3.15(y-u),2u-.92,0,2.5(y-u)$ on the successive intervals cut at $.14,.24,.26$. Set $g_1(u)=0$ for $u\ge y$.
\end{definition}

\begin{definition}[Coefficients on auxiliary factors]\label{def:interval_prescribed_coefficients}
For $|A|_1<y$ take $h(A)=b_2$ when $\#A\ge2$ and $h(\{u\})=-(g_1(u)+b_2(y-u-w(y-u)))/w(y-u)$. Choose $h(\varnothing)$ by Definition~\ref{def:interval_exterior_coefficients}. Take $h(A)=0$ for $|A|_1\ge y$.
\end{definition}

\begin{definition}[Weights of the marks]\label{def:interval_mark_weights}
For a single length $u$ put $f(\{u\})=.03$ on $[c,.12)$ and $.45(.41-u)/.23$ on $[.26,.41]$. For three lengths all at least $.12$ with sum at most $.46004$ put $f(A)=1/2$. Take $f=0$ elsewhere.
\end{definition}

\begin{lemma}[Values of the first coordinate]\label{lem:interval_prescribed_values}
In Definition~\ref{def:interval_list_values}, $g(\varnothing)=1$, $g(\{u\})=g_1(u)$ and $g(B)=(-1)^{\#B}b_2(y-|B|_1)_+$ for $\#B\ge2$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:interval_single_values}, $g_1(u)=O(y-u)$ for $u<y$ near $y$. Since $w(v)=v$ for $0\le v\le c$, the singleton coefficient in Definition~\ref{def:interval_prescribed_coefficients} is bounded. The coefficient of $h(\varnothing)$ in the normalizing condition is $w(y)>0$. All nonempty terms are bounded and integrable, so there is a unique choice. By Lemma~\ref{lem:interval_auxiliary_measure} with constant coefficient one,
\[
 \int w(v-|A|_1)\,\mathrm d\omega(A)=v\qquad(0\le v\le y).
\]
For $B=\{u\}$ with $u<y$ the integral over nonempty $A$ without the sign is therefore $b_2(y-u-w(y-u))$. The empty term gives the required value after negation. For larger $B$ with $|B|_1<y$ use the whole integral at $v=y-|B|_1$. For $|B|_1\ge y$ every term vanishes. Normalization gives the empty value.
\end{proof}

\begin{lemma}[Five low primes]\label{lem:interval_five_value}
On the five-prime row of Lemma~\ref{lem:central_signs} at either cutoff of Definitions~\ref{def:central_cutoffs} and~\ref{def:longer_central_cutoffs}, $Z=-1.6$ and $J=2.56$.
\end{lemma}
\begin{proof}
Every pair has sum below $a\le.42613$. The sum of four sizes is below $2a$, so each size exceeds $1-2a\ge.14774$. For any one size $u$ the four pairs containing it give $1+3u<4a$, whence $u<.235$. Any triple has sum below $3a/2$ by adding its three pair inequalities. Thus each pair exceeds $1-3a/2\ge.360805>y$. A triple has sum above $1-a>.46004$ by the complementary pair. Hence Definition~\ref{def:interval_mark_weights} gives no additional coordinates, and by Lemma~\ref{lem:interval_prescribed_values}
\[
 Z=1+\sum_{i=1}^5(2u_i-.92)=1+2-4.6=-1.6.
\]
Apply Definition~\ref{def:interval_list_values}.
\end{proof}

\begin{lemma}[Short costs on two ranges]\label{lem:interval_five_costs}
Under Definition~\ref{def:interval_restricted_pairs} one may use $C_l^*\le1.002522$ for $T_l+T_{E_k}\le.52938$ and $C_l^*\le1.012461$ for $T_l+T_{E_k}\le.5315$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:interval_short_costs} at the corresponding $a$ take $F_l=1$ on primes, $-24$ on the five-prime row with every pair low and zero elsewhere. This keeps precisely the two nonzero rows for $\Psi_-$ in Lemma~\ref{lem:central_signs}. Indeed each of the five sizes exceeds $1-2a>r_*$ by Lemma~\ref{lem:interval_five_value}. Thus on $[x+h_i,2x+h_i)$ $F_{l,x}$ with cutoff $x^c$ reproduces $\Psi_-$ exactly for sufficiently large $x$. Its boundaries are null, so it satisfies Definition~\ref{def:interval_short_tests} by Lemmas~\ref{lem:central_counts} and~\ref{lem:longer_central_counts} and inclusion of the modulus families.

Only the five-prime row contributes to the excess over one. By Lemmas~\ref{lem:interval_five_value}, \ref{lem:central_means} and~\ref{lem:longer_central_counts} this excess is at most
\[
 \frac{24^2 m_5}{2.56}\le \frac{(5a-2)^4}{30(1-2a)(a/2)^4\cdot2.56}.
\]
At the two cutoffs the right side equals
\[
 \begin{cases}
 60653917503906250/24053860032301059021 & (a=.41765),\\
 303505400503652343750/24357714698440066985707 & (a=.42613).
 \end{cases}
\]
The fractions are less than $.002522$ and $.012461$, respectively.
\end{proof}

\begin{theorem}[Comparison with the five-prime costs]\label{thm:interval_five_comparison}
Under Definition~\ref{def:interval_restricted_pairs}, Theorem~\ref{thm:interval_mixed_comparison} holds with the two short bounds of Lemma~\ref{lem:interval_five_costs}.
\end{theorem}
\begin{proof}
Use Definitions~\ref{def:interval_prescribed_coefficients} and~\ref{def:interval_mark_weights} for every further row of Theorem~\ref{thm:interval_mixed_comparison}. The exterior entries are given by Definition~\ref{def:interval_exterior_costs}. For the selected short intervals apply Lemma~\ref{lem:interval_five_costs} and for the other short intervals use the unchosen cost.
\end{proof}

\subsection{Dependence on the sum of the endpoints}\label{subsec:interval_variable_range}

\begin{definition}[Variable endpoint]\label{def:interval_variable_range}
In Section~\ref{subsec:interval_variable_range} take $.525\le t_0\le.54$ and $\mathcal Q^*(t_0-.000002)$ from Definition~\ref{def:interval_restricted_pairs}. For each $b_0$ in this family take enlargements of Definition~\ref{def:two_list_moduli} with $t_0-10^{-7}\le\theta\le t_0$. Denote their family by $\mathcal B(t_0)$.
\end{definition}

\begin{lemma}[Placement for variable endpoints]\label{lem:interval_variable_placement}
Each $b_*\in\mathcal B(t_0)$ admits the splits of Definition~\ref{def:prescribed_prime_divisors} whenever $.30+2\lambda+30\eta\le\gamma\le.5$.
\end{lemma}
\begin{proof}
Use the four lengths of Definition~\ref{def:two_list_capacities}. Put $D'=a_2$. Then $a_1\ge.300021$, $D'>.1$ and $a_1+a_3=.49999825-D'$. By Definition~\ref{def:interval_variable_range} the primes of length at least $.057$ have total at most $.3738$. Up to three such primes fit by the first placement of Lemma~\ref{lem:two_list_large}, since the third has length at most $.09345$. With four or more and $D'\le.12615$, the same lemma applies since $a_1+a_3\ge.37384825$. In detail, put the smallest into the third part if it fits and the next smallest into the second. Otherwise put the smallest into the second and all others into the first.

Suppose $D'>.12615$ and there are at least four such primes. Assign one occurrence per prime to the two lists. If one list has three such primes, its two smallest have total at most $2(.1869)/3=.1246$. Put them into the second part. The remaining total is at most $.3738-2(.057)=.2598$. Otherwise each list has two. If the larger prime of either list fits in the second part, place it there. The remaining total is at most $.1869+.09345$. If neither fits, the two smaller primes together have length below $.3738-2(.12615)=.1215$ and the two larger together have length at most $.30$. Thus the first two parts suffice.

For $\epsilon<y'<.057$ the sum of the two maxima in Definition~\ref{def:two_list_condition} is at most
\[
 \max(t_0-.000002,.52497,.49999+y').
\] The first two alternatives are below $\theta$ and the third gives $A_1(y')+A_2(y')+2y'\le.49999$. The two failure inequalities in Lemma~\ref{lem:two_list_small} exclude all alternatives. Use the final placement there and Lemma~\ref{lem:two_list_split} for the three required differences.
\end{proof}

\begin{lemma}[One and two groups at a variable endpoint]\label{lem:interval_variable_groups}
On the family of Definition~\ref{def:interval_variable_range}, Lemma~\ref{lem:central_one_two} holds with endpoints $2t_0-.749993$ and $.30+4(t_0-.5)+.000030$.
\end{lemma}
\begin{proof}
For $b_*\in\mathcal B(t_0)$ we have $2\theta-.75+5\eta\le2t_0-.749995$. To obtain Definition~\ref{def:prescribed_modulus_split} use the two-part proof of Lemma~\ref{lem:interval_product_smooth} at the present $\theta$, with $t_0-.000002$ in place of $t$ in its failure estimate. The larger part has length above $.45999$. Apply Theorem~\ref{thm:prescribed_smooth_distribution}.

For two groups, the lower endpoint dominates $.30+2\lambda+30\eta$. Use Lemma~\ref{lem:interval_variable_placement} in Lemma~\ref{lem:prescribed_bilinear_range}. The exponents of $RQ^2$ and $Q$ in that proof are at most $2t_0-.30-4(t_0-.5)-.000027+o(1)<.651$ and $t_0-.30-4(t_0-.5)-.000027+o(1)<.126$. The four scale inequalities there only use the split differences and the lower endpoint. Hence the same conclusion holds on the enlarged family.

For transfer use $Y=x^{t_0}/b_0\ge x^{.0000019}$ and at most $540000000$ added primes in the proof of Lemma~\ref{lem:central_transfer}. The interval $[Y/2,Y]$ in Lemma~\ref{lem:two_list_enlargements} gives the required lower endpoint of $\theta$ for large $x$.
\end{proof}

\begin{definition}[Moving five-prime cutoff]\label{def:interval_variable_five}
For $.52497<t\le.5315$ put $t_0:=\max(t,.525)+.000002$, $a:=.30+4\max(t-.5,.025)+.00004$ and $r_*:=1-2a-.00002$. Use $b_*'=.215$ and the counts of Definitions~\ref{def:central_counts} and~\ref{def:central_triples}.
\end{definition}

\begin{lemma}[Moving three-factor estimate]\label{lem:interval_variable_cubic}
Theorem~\ref{thm:longer_central_smooth} holds on $\mathcal Q^*(t)$ at the cutoff of Definition~\ref{def:interval_variable_five}, with $w_*=.13920$.
\end{lemma}
\begin{proof}
Use $\mathcal B(t_0)$ with $.5250019\le\theta\le.531502$. For the conductor $f$ and $U=\theta-\nu$ of Definition~\ref{def:longer_central_conductor}, the small conductor bound of Lemma~\ref{lem:longer_central_small} is unchanged. For $\nu>.4998$ the target $\lambda-2U/3+.00005$ lies between $.033$ and $.064$, since it is $4\theta/3+2\nu/3-1+.00005$. In two parts with this target and its complement, the complement exceeds $.461$ and takes all large factors. The small-factor argument of Lemma~\ref{lem:longer_central_divisors} now uses the maxima in Lemma~\ref{lem:interval_variable_placement}. Thus the target is attained within $2\epsilon$.

In Definition~\ref{def:longer_central_split} the exponent $s'$ still lies between $\lambda-5U/3+.00005-2\epsilon$ and $\lambda-2U/3+.00005+2\epsilon$. The lower bound exceeds $.008$ since $\lambda-5U/3=\theta/3+5\nu/3-1$. In particular $s'>2\nu-1+.000049$. The upper bounds on $\lambda,\theta$ are smaller than in Lemma~\ref{lem:longer_central_margins}, so $5s'+w<\nu$ and $3s'+\nu+3U+2w<.9992$ as there. As $a\le.42604$, the frequency truncation in Lemma~\ref{lem:longer_central_large} still has $N_i\le x^{.42604+o(1)}$. The proof of that lemma applies, and transfer as in Lemma~\ref{lem:interval_variable_groups} gives the result since $t\le t_0-.000002$.
\end{proof}

\begin{lemma}[A variable cost for the short intervals]\label{lem:interval_variable_cost}
Under Definition~\ref{def:interval_restricted_pairs} one may use $C_l^*\le1+(5a-2)^4/(76.8(1-2a)(a/2)^4)$ for $t=T_l+T_{E_k}\le.5315$ in Definition~\ref{def:interval_variable_five}.
\end{lemma}
\begin{proof}
Take the prime and five-prime values in Lemma~\ref{lem:interval_five_costs}. Since $.40004\le a\le.42604$ and $r_*\ge.14790$, we have $3r_*>a$, $7r_*>1$ and $r_*>(3a-1)/2$. Lemma~\ref{lem:central_signs} applies. For the separation in Lemma~\ref{lem:central_separation}, $a+.538<1$ and $r_*>.10$. The bilinear endpoint in Lemma~\ref{lem:interval_variable_groups} is $a-.000002$. At a crossing we have $a+r_*<1-a$ with fixed slack. In the marked triple $2b_*'>a$ and the remaining free factor without a crossing has exponent at least $1-a-.215-o(1)>.358$, exceeding $2t_0-.749993$. The last case in Lemma~\ref{lem:central_counts} has residual exponent at most $(3a-1)/2+o(1)\le.13906+o(1)$. Apply Lemma~\ref{lem:interval_variable_cubic}. These estimates give Definition~\ref{def:interval_short_tests}.

For the five-prime mass, the ratio of the second to the third vertex product in Lemma~\ref{lem:central_means} is one at $a=.4$. Its logarithmic derivative is
\[
 \frac{2(5a-2)(3a-1)}{a(4a-1)(1-a)(1-2a)}\ge0.
\]
The third product $(1-2a)(a/2)^4$ is at most $5^{-5}$ by the arithmetic-geometric mean inequality. Hence the same volume bound gives $24m_5\le(5a-2)^4/(720(1-2a)(a/2)^4)$. The estimates of Lemma~\ref{lem:interval_five_value} use only $a\le.42613$ and every pair low. They give $J=2.56$ on this row. Multiplication by $24/2.56$ gives the excess in Definition~\ref{def:interval_short_costs}.
\end{proof}

\begin{theorem}[Comparison at each endpoint]\label{thm:interval_variable_comparison}
Theorem~\ref{thm:interval_five_comparison} holds with the short cost of Lemma~\ref{lem:interval_variable_cost} at each eligible endpoint sum.
\end{theorem}
\begin{proof}
For each $k$ the exterior vector in Lemma~\ref{lem:interval_common_vector} is independent of the chosen short functions. For each chosen $l$ use the cutoff of Definition~\ref{def:interval_variable_five} with $t=T_l+T_{E_k}$. Lemma~\ref{lem:interval_variable_cost} applies separately to every such $l$. Use Theorems~\ref{thm:interval_vector_bound} and~\ref{thm:interval_mixed_comparison}.
\end{proof}

\subsection{A quadratic bound for the exterior costs}\label{subsec:interval_quadratic_bound}

\begin{definition}[Two levels]\label{def:interval_quadratic_variables}
In Section~\ref{subsec:interval_quadratic_bound} put $z=y_l$ for exterior $l$ and take $.304\le y\le z\le.35$. Use $c,b_2,g_1,h,f$ of Definitions~\ref{def:interval_single_values}--\ref{def:interval_mark_weights}. Put $r=(.35-y)/.046$, $s'=(.35-z)/.046$.
\end{definition}

\begin{definition}[Quadratic polynomial]\label{def:interval_quadratic_cost}
For Definition~\ref{def:interval_quadratic_variables} put $C(y,z):=4.025-.285r+.329s'+.198r^2-.184rs'+.260(s')^2$. View the cost in Definition~\ref{def:interval_exterior_costs} as a function $C^*(y,z)$.
\end{definition}

\begin{definition}[Mass of nonempty lists]\label{def:interval_nonempty_mass}
For $d>0$ let $M_{d,j}(t)$ be the $\omega$-mass of lists of $j$ lengths at least $d$ and sum at most $t$, using $d$ in place of $c$ in Definition~\ref{def:interval_auxiliary_lists}. Put $M_d=\sum_{j\ge1}M_{d,j}$ and $M=M_c$.
\end{definition}

\begin{lemma}[List densities]\label{lem:interval_list_densities}
For $t>d$ one has $tM_{d,j}'(t)=M_{d,j-1}(t-d)$ for $j\ge1$ and $tM_d'(t)=1+M_d(t-d)$.
\end{lemma}
\begin{proof}
Use the simplex of sum $t$ in Definition~\ref{def:interval_nonempty_mass}. Multiplying by the sum of the lengths cancels one denominator at a time. Symmetry gives $j$ equal integrals, so $1/j!$ becomes $1/(j-1)!$. The cancelled length is at least $d$ precisely when the remaining sum is at most $t-d$. This proves both identities, including the unit mass at the empty list. In particular $M_{d,1}(t)=\log(t/d)$ for $t\ge d$.
\end{proof}

\begin{definition}[Empty and single terms]\label{def:interval_quadratic_numerators}
For $q=y-u$ put $p_1(u):=g_1(u)+b_2(q_+-w(q))$ and
\[
 p_0:=1+\int_c^y g_1(u)\frac{\mathrm du}u+b_2(y\log(y/c)-2y+c+w(y)).
\]
\end{definition}

\begin{lemma}[Five integrals]\label{lem:interval_quadratic_terms}
With $d=.12$, $C^*(y,z)$ is the sum of the five terms below.
\end{lemma}
\begin{proof}
The five terms, with $q$ as in Definition~\ref{def:interval_quadratic_numerators}, are
\[
\begin{aligned}
 C_0&=p_0^2/w(z),& C_1&=\int_c^y\frac{p_1(u)^2}{w(z-u)}\frac{\mathrm du}u,\\
 C_2&=b_2^2\int_{2c}^y\frac{M(u-c)w(q)^2}{w(z-u)}\frac{\mathrm du}u,&
 C_3&=\int_c^{.41}\frac{f(\{u\})}{w(z-u/2)}\frac{\mathrm du}u,\\
 C_4&=\frac12\int_{3d}^{.46004}\frac{M_{d,2}(u-d)}{w(z-u/2)}\frac{\mathrm du}u.
\end{aligned}
\]
Here and below an endpoint quotient $0/0$ is zero. Split the first integral in Definition~\ref{def:interval_exterior_costs} by list sizes zero, one and at least two. Lemma~\ref{lem:interval_list_densities} gives the density $M(u-c)/u$ for the last part, so the transfer of Definition~\ref{def:interval_exterior_coefficients} gives $C_2$. The singleton coefficient of Definition~\ref{def:interval_prescribed_coefficients} gives $C_1$.

For $C_0$ use the identity $\int w(y-|A|_1)\,\mathrm d\omega(A)=y$ from Lemma~\ref{lem:interval_prescribed_values}. In the normalization of $h$, the part of size at least two is
\[
 b_2(y-w(y)-\int_c^y w(y-u)\,\mathrm du/u).
\]
The last integral cancels the corresponding singleton term. Since $\int_c^y(y-u)\,\mathrm du/u=y\log(y/c)-y+c$, this gives $h(\varnothing)w(y)=p_0$. Finally the additional coordinates of Definition~\ref{def:interval_mark_weights} give $C_3,C_4$ by Lemma~\ref{lem:interval_list_densities} for lists of sizes one and three.
\end{proof}

\begin{definition}[Integration mesh]\label{def:interval_integral_mesh}
Put $e=10^{-5}$, $m=c/e$, $n=.12/e$. Use indices $i$ at $ie$. In bounding $w',M,M_{.12,1},M_{.12,2}$ round lower values down and upper values up to multiples of $10^{-10}$ after each recurrence.
\end{definition}

\begin{lemma}[Rational bounds for the densities]\label{lem:interval_mesh_densities}
The recurrences below bound all five terms of Lemma~\ref{lem:interval_quadratic_terms} through their density factors.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:interval_integral_mesh}. By Definition~\ref{def:interval_smooth_length} the function $w'$ is one up to $c$, nonincreasing and satisfies $tw''(t)=-w'(t-c)$ above $c$ by the Dickman equation. Start $v_i^-=v_i^+=1$ for $0\le i\le m$. For $i>m$ use
\[
 v_i^-=\max(0,v_{i-1}^- -v_{i-1-m}^+/(i-1)),\qquad
 v_i^+=v_{i-1}^+ -v_{i-m}^-/i.
\]
The integrand $w'(t-c)/t$ is decreasing. Thus $v_i^-\le w'(ie)\le v_i^+$ by induction. Bound $w(ie)$ below by $W_i^-=e\sum_{j=1}^i v_j^-$ and above by $W_i^+=e\sum_{j=0}^{i-1}v_j^+$.

Start $M_i^+,A_i^+,B_i^+$ at zero through $m,n,2n$ respectively. Beyond these indices put
\[
 M_i^+=M_{i-1}^++\frac{1+M_{i-m}^+}{i-1},\qquad
 A_i^+=A_{i-1}^++\frac1{i-1},\qquad
 B_i^+=B_{i-1}^++\frac{A_{i-n}^+}{i-1}.
\]
The numerators in Lemma~\ref{lem:interval_list_densities} are increasing. Using their right endpoints and the left endpoint in the denominator gives upper bounds on $M,M_{.12,1},M_{.12,2}$ respectively.
\end{proof}

\begin{lemma}[Bound at the mesh points]\label{lem:interval_quadratic_nodes}
For $y,z\in.304+.002\{0,\ldots,23\}$ with $y\le z$ we have $C^*(y,z)\le C(y,z)-.00225$.
\end{lemma}
\begin{proof}
Use the bounds of Lemma~\ref{lem:interval_mesh_densities}. For $C_0$ in Lemma~\ref{lem:interval_quadratic_terms} integrate the three nonzero pieces of $g_1(u)/u$. Their sum is
\[
 -3.15(y\log(.14/c)-.14+c)+.2-.92\log(.24/.14)
 +2.5(y\log(y/.26)-y+.26).
\]
For $a'\ge1$, $v=(a'-1)/(a'+1)$, bound $\log a'$ by $2\sum_{j=0}^{44}v^{2j+1}/(2j+1)$ below and add $2v^{91}/(91(1-v^2))$ above by the geometric series. Use upper bounds for positive log terms and lower bounds for negative ones. This bounds $p_0$ from above with $W_{y/e}^+$ in place of $w(y)$. For positivity note that
\[
 y\log(y/c)-2y+c+w(y)=\int_c^y\frac{y-u}{u}\,\mathrm du-(y-w(y))\ge0,
\]
by counting each nonempty list of total mass $y-w(y)$ at least once, marking a single length and integrating the remaining list as in Lemma~\ref{lem:interval_prescribed_values}. The negative terms from $g_1$ have absolute sum at most $.852\log(.14/c)+.64\log(.24/.14)<.83$. Divide the squared upper bound by $W_{z/e}^-$.

For the other four terms sum on cells $[u,u+e]$ in their respective ranges. Use $1/u$ at the left endpoint. In $C_1$ bound $g_1$ by its two one-sided endpoint values and $q-w(q)$ by
\[
 [\max(0,q-e-W^+_{q/e-1}),q-W^-_{q/e}].
\]
Square the larger absolute endpoint for $p_1$. Divide by $W^-_{(z-u)/e-1}$. For $u\ge.26$ and $q\le c$ use $6.25q^2/W^-_{(z-u)/e}$ instead. Indeed for $a'\ge0$, $w(q)^2/w(q+a')$ increases with $q>0$ by positivity and concavity of $w$ there. Thus in $C_2$ use $(W^+_{q/e})^2/W^-_{(z-u)/e}$ and $M^+_{(u-c)/e+1}$. For $C_3,C_4$ use $W^-_{\lfloor(z-(u+e)/2)/e\rfloor}$, the right limit of $f$ at $u$ for $C_3$ and $B^+_{(u-.12)/e+1}$ for $C_4$.

Multiply each cell bound by $e$ and round up to a multiple of $10^{-14}$. Round the bound for $C_0$ up to the same unit. Subtract their sum from the polynomial of Definition~\ref{def:interval_quadratic_cost} rounded down to the same unit. Taking the minimum over $z\ge y$ and rounding down in units of $10^{-6}$ gives, in increasing order of $y$,
\[
\begin{array}{rrrrrrrr}
3182&3714&3258&2947&2909&3003&3306&3805\\
4394&5118&5936&6791&6484&5799&5126&4486\\
3899&3382&2952&2619&2390&2266&2251&2344.
\end{array}
\]
This proves the bound at all $300$ points.
\end{proof}

\begin{lemma}[Interpolation on the mesh]\label{lem:interval_quadratic_interpolation}
On each mesh triangle $C^*(y,z)$ exceeds its affine interpolant by at most $.00071$.
\end{lemma}
\begin{proof}
Divide the squares of side $a'=.002$ along the diagonals parallel to $y=z$. Regard a point as the mean of the three vertices with its barycentric weights. Each level has variance at most $(a')^2/4$. By Lemma~\ref{lem:interval_mesh_densities}, $-1/c\le w''\le0$ on the positive axis away from $c$, and $w'$ is continuous there. Thus the value of $w$ at a nonnegative mean is at most the mean of the values plus $(a')^2/(8c)$ by convexity after adding $t^2/(2c)$.

In Lemma~\ref{lem:interval_quadratic_terms} extend the integrands of $C_1,C_2$ by zero for $u\ge y$. Use $p^2/b'=\sup_{t\in\mathbb R}(2tp-t^2b')$ for $b'>0$. When $p\ge0$ one may restrict to $t\ge0$. For $C_0$ the numerator before squaring is positive by Lemma~\ref{lem:interval_quadratic_nodes}, whose positivity argument holds on the entire interval. It is convex since the integral of $g_1$ with measure $\mathrm du/u$ has second derivative $2.5/y$ and $1/y+w''(y)\ge0$. The denominator is positive and concave. Thus $C_0$ is convex. The two marked integrals $C_3,C_4$ are convex by the same formula with constant numerator.

For $C_1$ with $u<.26$ the denominator is positive and concave. The numerator before squaring is convex in $y$. Only a negative maximizing $t$ requires an error term. Its absolute value is at most $10$ since on $[.14,.24)$ the negative part is at most $.64$ and $w(z-u)\ge.064$. For $u<.14$ use $.852/w(.164)<10$, from Lemma~\ref{lem:interval_mesh_densities}. Thus $2tp_1$ at the mean exceeds the corresponding mean by at most $10b_2(a')^2/(4c)$. For $u\ge.26$ the numerator before squaring is convex and nonnegative. For $C_2$ the maximizing parameter for $w(q)^2/w(z-u)$ is between zero and one, so the error is at most $(a')^2/(4c)$ where $q\ge0$ throughout the triangle.

If $y-u$ changes sign, or $z-u$ changes sign with $y-u$ positive somewhere, every positive $q$ is below $c$. In this case $u>.26$. When $z-u$ stays positive, $w(q)=q_+$ is convex on the triangle. If $z-u$ also crosses zero, the common quotient of the positive parts is
\[
 \frac{(y-u)_+^2}{(z-u)_+}=\sup_{0\le t\le1}(2t(y-u)-t^2(z-u)).
\]
Indeed $y\le z$, and a nonpositive denominator on the left gives zero on both sides. This proves convexity at these boundaries, with the factor $6.25$ for $C_1$.

Finally $M(t)\le t/c-1$ for $t\ge c$ by integrating Lemma~\ref{lem:interval_list_densities} successively on intervals of length $c$. Hence $\int_{2c}^{.35}M(u-c)\,\mathrm du/u\le.35/c-1-\log(.35/c)$ using $M(u-c)\le u/c-1$. The total error is at most
\[
 \frac{(a')^2}{4c}\{10b_2\log(.24/c)+b_2^2(.35/c-1-\log(.35/c))\}<.00071.
\]
\end{proof}

\begin{theorem}[Quadratic exterior bound]\label{thm:interval_quadratic_cost}
In Theorem~\ref{thm:interval_variable_comparison} one may take $C_{kl}=C(y,y_l)$ for the further exterior entries with $y_l\le.35$.
\end{theorem}
\begin{proof}
In Definition~\ref{def:interval_quadratic_variables} both $r,s'$ lie in $[0,1]$ and change by at most $1/23$ on each mesh triangle. Thus both variances and the absolute covariance are bounded by $1/(4\cdot23^2)$. The affine interpolant of $C$ differs from $C$ by at most $(.198+.184+.260)/(4\cdot23^2)<.000304$. Combine Lemmas~\ref{lem:interval_quadratic_nodes} and~\ref{lem:interval_quadratic_interpolation} to obtain $C^*\le C-.00225+.00071+.000304<C$. Since $C>1$, Theorem~\ref{thm:interval_vector_bound} permits this enlargement.
\end{proof}

\subsection{Short tests from minimal high subsets}\label{subsec:interval_high_subsets}

\begin{definition}[Cutoffs for the short tests]\label{def:interval_high_cutoffs}
In Section~\ref{subsec:interval_high_subsets} take $0\le j\le34$ integral, $t_0=.5315+.00025j$, $a=.42603+.001j$, $\sigma=1-2a$ and $\beta=.2609-.0015j$. Use Definition~\ref{def:interval_variable_range} with these endpoints.
\end{definition}

\begin{definition}[Unbalanced lists]\label{def:interval_high_lists}
Use sizes $u_i$ of Definition~\ref{def:interval_product_sizes} with $c=.0799$. For a subset $S$ put $u(S)=\sum_{i\in S}u_i$ and $v_S=1-u(S)$. Require $u_i\ge\sigma$ and every subset low or high as in Definition~\ref{def:central_cutoffs} at the new $a$.
\end{definition}

\begin{definition}[Minimal high subsets]\label{def:interval_minimal_subsets}
Denote by $\mathcal K$ the high subsets $S$ of Definition~\ref{def:interval_high_lists} with $\#S\ge2$, all proper subsets low and $\min_{i\in S}u_i<\beta$. Let $r$ be a bounded step function with finitely many intervals and $r(u)=0$ for $u<\beta$.
\end{definition}

\begin{definition}[Pair contribution]\label{def:interval_pair_term}
For $S\in\mathcal K$ of size two with lengths $u\le v$ put $k(S):=\mathbf1_{u<v_S<v}(2-r(v)-r(v_S))$. For larger $S$ put $I(S):=\{i\in S:u_i<\beta,\ u_i<u(S)-u_i<v_S\}$.
\end{definition}

\begin{definition}[Larger subsets]\label{def:interval_larger_term}
For $S\in\mathcal K$ of cardinality $b'\ge3$ put
\[
 k(S):=1+(-1)^{b'}-r(v_S)-(-1)^{b'}\sum_{i\in S}r(u_i)-\sum_{i\in I(S)}(2-r(v_S)-r(u(S)-u_i)).
\]
\end{definition}

\begin{definition}[Short test]\label{def:interval_high_test}
On the lists of Definition~\ref{def:interval_high_lists} put $F:=\sum_{u(S)<a}(-1)^{\#S}(1-\sum_{i\in S}r(u_i))+\sum_{S\in\mathcal K}k(S)$, with Definitions~\ref{def:interval_minimal_subsets}--\ref{def:interval_larger_term}. Use zero elsewhere.
\end{definition}

\begin{lemma}[Slack in the bilinear range]\label{lem:interval_high_slack}
At the cutoffs of Definition~\ref{def:interval_high_cutoffs}, Lemma~\ref{lem:interval_variable_groups} holds with the second endpoint reduced to $a-.000001$.
\end{lemma}
\begin{proof}
Use the four lengths of Definition~\ref{def:two_list_capacities} for $\gamma\ge a-.000001$. Since $a=.30+4(t_0-.5)+30\eta$, the first length remains at least $.300020$. The proof of Lemma~\ref{lem:interval_variable_placement} only needs it to exceed $.30$. The two bounds on $RQ^2,Q$ in Lemma~\ref{lem:interval_variable_groups} still hold with $.000026$ in place of $.000027$. In the last two exponent tests of Lemma~\ref{lem:prescribed_bilinear_range} the new upper bounds are
\[
 -.1+(-58+12+3.4)\eta,\qquad (-145+30+15.2)\eta.
\]
Both are below $-\eta/10$. The first two tests and the transfer are unchanged.
\end{proof}

\begin{lemma}[Boundary terms]\label{lem:interval_high_boundaries}
In Definition~\ref{def:interval_high_test} repeated large primes and sufficiently thin boundary strips have arbitrary logarithmic saving for Definition~\ref{def:interval_shifted_classes}.
\end{lemma}
\begin{proof}
Set $\xi=(\log x)^{-D}$ and restrict to $m\in[x/2,3x]$. Here a large prime is at least $x^{.079}$ and the strips are of width $O(\xi)$ in the natural logarithms of the products in a defining equality. For $m$ in one of the shifted classes modulo $b_0$ one has
\[
 b_0\mid W_0\prod_{a'\ne i}(m-h_i+h_{a'}).
\]
Indeed each prime outside $W_0$ selects one of the differences of Lemma~\ref{lem:two_list_entries}. Thus the sum of any fixed divisor weights over all such $b_0$ at $m$ is bounded by $\tau(W_0)^C\prod_{a'\ne i}\tau(m-h_i+h_{a'})^C$. We have $\tau(W_0)\ll\log x$. For the means use $\sum_{b_0\le x}\tau(b_0)^C/\varphi(b_0)\ll(\log x)^{O_C(1)}$. By H\"older and the ordinary divisor moments in Lemma~\ref{lem:divisor_moment_bounds}, even with a further factor $\tau(m)^C(\log x)^C$ the total on a set of size $E$ is at most $O((xE)^{1/2}(\log x)^{O_C(1)})$. The exponent here is independent of $D$.

An integer with a repeated large prime belongs to a set of size $O(x^{1-.079})$ by summing multiples of squares. A nonconstant boundary involves a bounded number of disjoint integer factors of product $m$. It restricts a fixed linear combination of their logarithms to an interval of length $O(\xi)$. For ordered prime factors, fix all but one with nonzero coefficient. After subdivision into dyadic intervals its length is at least a constant times $x^{.079}$, so the count is at most $O(\xi)$ times the product of the scales per box. The same argument applies with a nontrivial rough cofactor, of size at least $x^{.079}$, and with that cofactor equal to one by omitting it. Identically constant tests are imposed directly. Total endpoints cost $O(1+\xi x)$. Summation of the dyadic ranges costs a fixed logarithmic power. These bounds precede subdivision into the finer boxes. Increasing $D$ gives the required saving.
\end{proof}

\begin{lemma}[Removal of the balanced products]\label{lem:interval_high_remove}
Modulo $\mathcal E_i(\mathcal Q^*(t_0-.000002))$ the test of Definition~\ref{def:interval_high_test} may omit the condition that every subset is low or high.
\end{lemma}
\begin{proof}
Retain the individual tests on $S$ and on its proper subsets in Definition~\ref{def:interval_minimal_subsets}. Work on $[x+h_i,2x+h_i)$. Any difference has at most twelve prime factors, since $13\sigma>1$. Subdivide the ordered prime variables into boxes of relative width $O(\xi)$ as in Lemma~\ref{lem:interval_high_boundaries}. Away from its strips all decisions are constant. In a box with a balanced subset fix one witness. Both groups have scale exponent at least $a-o(1)$, and both have property $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. The smaller group satisfies Lemma~\ref{lem:interval_high_slack}. As in Lemma~\ref{lem:central_separation}, scales comparable to $\sqrt x$ can use that scale with adjusted support constants. Take the logarithmic saving on each box large enough to sum over the boxes. The boundary errors have arbitrary saving by the preceding lemma.
\end{proof}

\begin{lemma}[Expansion at the varying roughness threshold]\label{lem:interval_high_expansion}
Each summand after Lemma~\ref{lem:interval_high_remove} reduces to prime marks, parts of exponent at most $\sigma+o(1)$ and one smooth factor.
\end{lemma}
\begin{proof}
Use ordered slots for the primes of $S$ and divide by $(\#S)!$, with $0!=1$. In the low sum of Definition~\ref{def:interval_high_test} all tests now depend only on the marks and the total product. For the second sum this follows from Definitions~\ref{def:interval_pair_term} and~\ref{def:interval_larger_term}, since $v_S$ is the size of the entire remaining factor. Hence the unmarked integer is subject only to the roughness bound and the resulting cuts on its total size. We may allow repeated primes by Lemma~\ref{lem:interval_high_boundaries}.

Partition $m$ into intervals $[M_0,(1+\xi)M_0)$ and use $M_0^\sigma$ for the prime threshold in each. For the original rough integers any change requires a prime with $|\log p-\sigma\log m|=O(\xi)$. This is one strip for the union of the intervals and has the required bound by Lemma~\ref{lem:interval_high_boundaries}. To avoid errors at the new internal interval endpoints, localize the individual convolution variables to relative width $O(\xi^2)$ after fixing $M_0$. The union of the resulting endpoint strips contains $O(\xi x+1/\xi)$ integers.

Apply the expansion of Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} to the single unmarked integer with the fixed threshold on its interval. The proof applies since $.079<\sigma\le.14794$. In detail, the exponential of the prime-power labels has absolute convolution coefficients bounded by one. A discarded power gives an integer divisor $p^j$ with $j\ge2$ and $p^j\ge x^{.079}$. The number of such integers is $O(x^{1-.079/2}\log x)$ by summing $3x/p^j$ on dyadic scales and counting $O(\sqrt Y\log x)$ powers at $Y$. Apply the divisor-moment argument of Lemma~\ref{lem:interval_high_boundaries}. The closed blocks in the expansion still have exponents at most $.04<\sigma$, and only one final part can have exponent below $.02$. All separated labels, closed blocks and smooth factors of exponent at least $.019$ have property $S$ by the same proof. The absolute divisor bounds there hold before separating boxes, including the factorial multipliers.

In these products the unmarked integer cannot equal one. Otherwise the low sum would require the entire list low. In the second sum two nonempty complementary proper subsets of $S$ would both be low, impossible since $2a<1$. Thus before expansion require the unmarked integer to be at least $M_0^\sigma$. Keep this product cut through the expansion. Its boundary lies in $|\log d-\sigma\log m|=O(\xi)$ for the unmarked product $d$, also when the fine boxes cross the cutoff. Lemma~\ref{lem:interval_high_boundaries} applies to these original marks and the unmarked product by the absolute divisor majorant. This proves the reduction.
\end{proof}

\begin{theorem}[Distribution of the short tests]\label{thm:interval_high_distribution}
The test of Definition~\ref{def:interval_high_test} satisfies Definition~\ref{def:interval_short_tests} if $T_l+T_{E_k}\le t_0-.000002$.
\end{theorem}
\begin{proof}
For a prime the empty subset gives one and $\mathcal K$ is empty. There are boundedly many factors. The cuts on each simplex have null boundaries, with any constant tests fixed. The cutoff $p\ge x^c$ is automatic for $u_i\ge\sigma\ge.07994>c$. It remains to verify the discrepancy estimate.

Use Lemmas~\ref{lem:interval_high_remove} and~\ref{lem:interval_high_expansion}. For the low sum begin with all marked primes. For $S\in\mathcal K$ first set aside the smallest marked prime, of exponent less than $\beta+o(1)$, and begin with the remaining ones. In each case the initial size is below $a$. Multiply successively by the small parts of the expansion. At a first crossing of $a$ the size is between $a-o(1)$ and $a+\sigma+o(1)=1-a+o(1)$. Both groups have exponent at least $a-o(1)$, so each contains a factor of exponent at least $.019$ with property $S$, since at most one final small part occurs. Lemma~\ref{lem:interval_high_slack} applies by convolution.

Without a crossing the remaining smooth factor has exponent at least
\[
 1-a-\beta-o(1)=2t_0-.74993-o(1)>2t_0-.749993.
\]
Use Lemma~\ref{lem:interval_variable_groups}. In both cases the savings absorb the logarithmic number of terms. This proves the estimate on the full family of Definition~\ref{def:interval_variable_range}, hence on the required subfamily.
\end{proof}

\subsection{A lower bound on the intermediate principal forms}\label{subsec:interval_signed_lower}

\begin{definition}[High pairs]\label{def:interval_high_pairs}
For Definition~\ref{def:interval_high_lists} with $n$ lengths, join two positions when their pair is high. Call $y$ a center if its position is joined to every other position. Put $R_S:=\sum_{i\in S}r(u_i)$ and $U_1:=\sum_{u(S)<a}(-1)^{\#S}(1-R_S)$.
\end{definition}

\begin{lemma}[High singleton]\label{lem:interval_small_lists}
With a high singleton, $F$ is one on primes, $r(u)$ on two factors of smaller length $u$, and zero on three or more factors.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:interval_high_test}. A high singleton leaves total below $a$. The low subsets are all subsets of the remaining positions and $\mathcal K$ is empty. Alternating summation of the constant term gives one just for the empty remainder. Each linear term survives just for a remainder of one position.
\end{proof}

\begin{lemma}[Three low singletons]\label{lem:interval_three_low}
On three low singletons, $F=\mathbf1_{\min u_i\ge\beta}(-2+\sum_i r(u_i))$.
\end{lemma}
\begin{proof}
With three low singletons every pair is high. For the ordered lengths $u<v<y$ only the pair $\{u,y\}$ can contribute under Definition~\ref{def:interval_pair_term}. When $u<\beta$ it adds $2-r(y)-r(v)$, cancelling $U_1=-2+r(u)+r(v)+r(y)$. Equalities between distinct disjoint nonempty products do not occur for squarefree integers and are null for the density. All list identities below are understood off these equalities.
\end{proof}

\begin{lemma}[Cancellation at a center]\label{lem:interval_center}
With all singletons low and $n\ge4$, any nonzero pair contribution requires a center. At a center $y$ with remaining set $S$ we have $F=0$ if $\min_{i\in S}u_i<\beta$.
\end{lemma}
\begin{proof}
In a contributing pair $u<y$ we have $u<\beta$ and $1-u-y<y$. Thus $y>(1-\beta)/2>a-\sigma$ throughout Definition~\ref{def:interval_high_cutoffs}, by checking $j=0,34$. Every other length is at least $\sigma$, so its sum with $y$ exceeds $a$ and is high by the list condition.

At a center each proper subset of $S$ is low by complementation, and $S$ itself is high. Each member of $S$ is smaller than $y$ by comparing its sum with a second member to the corresponding high pair. The only minimal high subsets are the pairs with $y$ and $S$. With $b'=\#S$, Definition~\ref{def:interval_high_pairs} gives
\[
 U_1=-1+r(y)-(-1)^{b'}(1-R_S).
\]
If $S\in\mathcal K$, the first terms of Definition~\ref{def:interval_larger_term} cancel this expression. For each $i\in S$ the pair $\{u_i,y\}$ has complementary size $u(S)-u_i$, so the remaining terms cancel the pair contributions exactly.
\end{proof}

\begin{lemma}[Four low singletons]\label{lem:interval_four_low}
For four low singletons $F$ vanishes except possibly at a center $y$ with all three other lengths at least $\beta$. There it equals $r(y)-R_S$.
\end{lemma}
\begin{proof}
In each of the three complementary pairs of edges exactly one is high. The three high edges intersect pairwise, hence form a star or a triangle. In a star use Lemma~\ref{lem:interval_center}, noting that when the remaining $S$ is omitted from $\mathcal K$ no pair contributes either. For a triangle the fourth length $u$ is less than $(3a-1)/2$ by adding its three opposite high edges. This is at most $.190045<\beta$, and $U_1=-2r(u)=0$ from the three low pairs containing $u$. No triple has every pair low and there is no center.
\end{proof}

\begin{definition}[Signed test]\label{def:interval_signed_parameters}
In the rest of Section~\ref{subsec:interval_signed_lower} take $j=18$ and $r=0$ in Definition~\ref{def:interval_high_test}. Thus $a=.44403$, $\sigma=.11194$, $\beta=.2339$. Set $d:=7a-3=.10821$ and $D':=5a-2=.22015$.
\end{definition}

\begin{lemma}[Five low singletons in the signed test]\label{lem:interval_signed_five}
For five low singletons $F\in[-24,0]$ with no high pair and $F\in[-14,0]$ with one high pair. In all other cases $F=0$.
\end{lemma}
\begin{proof}
Two high pairs must meet since $2(1-a)>1$. When two share the length $y$, adding their inequalities gives $y>1-2a+2\sigma=3\sigma$ since the remaining two lengths have sum at least $2\sigma$. Thus $y$ is a center as $4\sigma>a$. Among the four remaining lengths any three are low, so at least one is less than $a/3<\beta$. Use Lemma~\ref{lem:interval_center}.

Without a high pair all triples are high, $U_1=6$, and only triples can be minimal high. For a distinguished length $u<\beta$ split the other four into two pairs. The smaller pair and $u$ contribute $-2$ in Definition~\ref{def:interval_larger_term} precisely when both pair sums exceed $u$. For the smallest length all three splittings contribute, since this length is at most $.2<\beta$. At most $5\cdot3$ contribute in all. This proves the first interval.

With one high pair we have $U_1=4$ since there are nine low pairs and one low triple. The minimal high triples consist of one endpoint and two others. The high pair contributes zero by Lemma~\ref{lem:interval_center}. Each length outside it gives at most two splittings, since the two endpoints must be separated. Each endpoint exceeds $2\sigma$, as the other is below $a-\sigma$ and their sum exceeds $1-a$. The three remaining lengths sum to less than $a$, so the smallest is below $a/3<\beta$ and both its separated splittings contribute. At most one endpoint is below $\beta$, since $2\beta<1-a$. Even counting three splittings for it, there are at most $3\cdot2+3=9$. This gives the second interval.
\end{proof}

\begin{lemma}[Larger signed lists]\label{lem:interval_signed_large}
With all singletons low in Definition~\ref{def:interval_signed_parameters} one has $F=-30$ for six factors and $F=-90$ for seven. There are at most seven factors.
\end{lemma}
\begin{proof}
Any four lengths have sum at least $4\sigma>a$, hence are high. Two disjoint sets of four are impossible. With seven lengths every triple is low by complementation and each length is below $a-2\sigma<\beta$. Thus $U_1=1-7+21-35=-20$. All $35$ quadruples are minimal high. For each distinguished length there are ten splittings of the other six into two triples. Both exceed the distinguished length since $3\sigma>\beta$. Exactly the smaller triple gives a subtraction in Definition~\ref{def:interval_larger_term}, so $F=-20+70-2\cdot70=-90$.

With six lengths every pair is low. Let $y$ be the largest length. If a low triple contained $y$, then $y<a-2\sigma<2\sigma$. Exchanging one member of a triple would change its sum by less than $\sigma$, so could not change its status. This contradicts opposite statuses for complementary triples. Thus the ten triples containing $y$ are high and the other ten are low. In particular $U_1=1-6+15-10=0$. Summing the ten low inequalities gives $y>1-5a/3>\beta$. Each other length is below $a-2\sigma<\beta$.

The minimal high sets are the ten triples containing $y$ and the five quadruples avoiding it. Choose a distinguished length other than $y$ and a second one to pair with $y$. Compare this pair with the three remaining lengths. Both sums exceed the distinguished length. Exactly the smaller side gives one subtraction, and these are all subtractions. Thus $F=2\cdot5-2\cdot5\cdot4=-30$.
\end{proof}

\begin{definition}[Signed losses]\label{def:interval_signed_losses}
For $n\ge2$ put $E_n:=\int_{\#U'=n}(-F)\,\mathrm d\mu$ for Definition~\ref{def:interval_signed_parameters}, with $\mu$ as in Definition~\ref{def:interval_product_sizes}. Split $E_5$ into $E_{50},E_{51}$ according to zero or one high pair, using Lemma~\ref{lem:interval_signed_five}.
\end{definition}

\begin{lemma}[Third and fifth losses]\label{lem:interval_signed_first_losses}
We have $E_3<.316600$, $E_{50}<.011996$ and $E_{51}<.005326$.
\end{lemma}
\begin{proof}
Use labelled sizes and divide by $n!$ in Definition~\ref{def:interval_signed_losses}. By Lemma~\ref{lem:interval_three_low}, on three low singletons the loss is two when all three lengths exceed $\beta$ and zero otherwise, up to null sets. In two coordinates the hexagon $\beta\le u_i\le a$ has area
\[
 ((1-3\beta)^2-3(1-a-2\beta)^2)/2
\]
by cutting off three disjoint corners. Its vertices are permutations of $(\beta,1-a-\beta,a)$. Join them to $(1/3,1/3,1/3)$. The reciprocal of the product is convex by logarithmic convexity, so its mean on each triangle is at most the mean at its three vertices by barycentric integration. Hence
\[
 E_3\le\frac{((1-3\beta)^2-3(1-a-2\beta)^2)(2+27a\beta(1-a-\beta))}{18a\beta(1-a-\beta)}<.316600.
\]

With no high pair the volume and vertex argument of Lemma~\ref{lem:central_means} still gives volume at most $(D')^4/144$. The logarithmic derivative in Lemma~\ref{lem:interval_variable_cost} remains nonnegative through $.44403$. Thus the least vertex product is $\sigma(a/2)^4$. By Lemma~\ref{lem:interval_signed_five},
\[
 E_{50}\le\frac{(D')^4}{720\sigma(a/2)^4}<.011996.
\]

For one high pair write its lengths as $2\sigma+Y,2\sigma+Z$ and the others as $\sigma+t_i$. Set $T=\sum t_i$. The three latter lengths form a low triple, so $T<d$. Also $Y+Z=2d-T$ and $Y,Z\le d-\max t_i$ by the low pairs. At fixed $t_i$ the interval of $Y$ has length at most $(T-2\max t_i)_+$. Substituting $v_i=T/2-t_i$ gives an upper bound for the volume at a fixed pair of labels of
\[
 4\int_{v_i\ge0,\,\sum v_i\le d/2}\min v_i\,\mathrm d\mathbf v
 =4\int_0^{d/6}\frac{(d/2-3z)^3}{6}\,\mathrm dz=\frac{d^4}{288}.
\]
Both $Y,Z$ are positive by the endpoint bound in Lemma~\ref{lem:interval_signed_five} and their sum exceeds $d$. There are ten choices of labels. Thus
\[
 E_{51}\le\frac{14d^4}{12\cdot288\sigma^3\cdot2\sigma(2\sigma+d)}<.005326.
\]
\end{proof}

\begin{lemma}[Last two losses]\label{lem:interval_signed_last_losses}
We have $E_6<.015034$ and $E_7<.000274$.
\end{lemma}
\begin{proof}
For six lengths take the five other than the largest in Lemma~\ref{lem:interval_signed_large}. For seven take any fixed six. After subtracting $\sigma$ from each of these $m=5,6$ lengths, the largest three have sum below $a-3\sigma=d$. Order these excesses decreasingly and use successive differences, with the last measured from zero. The resulting variables are nonnegative with coefficients $1,2,3,\ldots,3$ in the sum of the largest three. The transformation has determinant one in absolute value. Including the $m!$ orders gives volume at most $d^m/(6\cdot3^{m-3})$.

In the first case the largest length is above $1-5a/3$. In the second the sum of all seven excesses is $1-7\sigma=2d$, so the product of the lengths is at least $\sigma^6(\sigma+2d)$ by expansion. There are six choices for the largest in the first case. Applying Lemma~\ref{lem:interval_signed_large} gives
\[
 E_6\le\frac{30d^5}{120\cdot54\sigma^5(1-5a/3)}<.015034,\qquad
 E_7\le\frac{90d^6}{5040\cdot162\sigma^6(\sigma+2d)}<.000274.
\]
\end{proof}

\begin{theorem}[Lower bound on an intermediate form]\label{thm:interval_signed_lower}
Under Definition~\ref{def:interval_restricted_pairs}, $2T_{E_k}\le.535998$ implies $H_k\ge .65\operatorname{diag}(d_l)$.
\end{theorem}
\begin{proof}
Use Definition~\ref{def:interval_signed_parameters}. On primes $F=1$. On composites $F\le0$ by Lemmas~\ref{lem:interval_small_lists}, \ref{lem:interval_three_low}, \ref{lem:interval_four_low}, \ref{lem:interval_signed_five} and~\ref{lem:interval_signed_large}, including zero outside the specified support. For two low singletons the total would be below $2a<1$, so $E_2=0$. Also $E_4=0$. By Lemmas~\ref{lem:interval_signed_first_losses} and~\ref{lem:interval_signed_last_losses},
\[
 \int F\,\mathrm d\mu>1-(316600+11996+5326+15034+274)10^{-6}=.650770.
\]
Every endpoint sum in the form is at most $.535998$. The proof of Theorem~\ref{thm:interval_high_distribution} therefore gives the required discrepancy estimate for every pair, regardless of which side its intervals occupy. Apply the retained expansion and mean calculation of Lemma~\ref{lem:central_entries} with cutoff $c$ and multiplier $\int F\,\mathrm d\mu$. Bounding the prime indicator below by this test in each square and passing to the subsequence of Theorem~\ref{thm:two_list_matrix} proves the result.
\end{proof}

\begin{theorem}[Two bounds on the intermediate forms]\label{thm:interval_signed_comparison}
In Theorem~\ref{thm:interval_quadratic_cost} one may take $\rho_{kl}=.65$ on the further rows with $2T_{E_k}\le.535998$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:interval_signed_lower} gives the lower inequality of Definition~\ref{def:reflected_forms}. Keep the upper inequality from Theorem~\ref{thm:interval_quadratic_cost} and apply Theorem~\ref{thm:reflected_comparison}.
\end{proof}

\subsection{Costs for the minimal high subsets}\label{subsec:interval_subset_costs}

\begin{definition}[Four values of the test]\label{def:interval_four_values}
In Section~\ref{subsec:interval_subset_costs} use Definitions~\ref{def:interval_high_cutoffs}--\ref{def:interval_high_test}. Above $\beta$ take $r$ constant with successive values $r_1,r_2,r_3,r_4\in[0,1]$ on the intervals cut by $.24,.26,.30$, intersected with $[\beta,1]$. Use right limits at the cuts.
\end{definition}

\begin{definition}[Contributions to a short cost]\label{def:interval_cost_parts}
Use $J$ of Definition~\ref{def:interval_list_values} with Definitions~\ref{def:interval_single_values}--\ref{def:interval_mark_weights}, $.30455\le y\le.35$. Put $Q_n:=\int_{\#U'=n}F^2/J\,\mathrm d\mu$ for $n\ge2$. Use $Q_{50}$ for the part of $Q_5$ with all pairs low and $Q_*$ for all other contributions with $n\ge5$.
\end{definition}

\begin{definition}[Single intervals]\label{def:interval_single_cells}
Cut $[\beta,a]$ at multiples of $.001$ and at $.30455$. On $I=[l,h)$ put $b_I=r(l)$, $m_I=\mathbf1_{l\ge.26}(.45/.23)(.41-h)_+$ and $g_I=2l-.92,0,2.5(.30455-h)_+$ according as $l<.24$, $.24\le l<.26$ or $l\ge.26$.
\end{definition}

\begin{definition}[Cell denominator]\label{def:interval_cell_lower}
For a tuple $\mathcal I=(I_i)$ of Definition~\ref{def:interval_single_cells} set $W(\mathcal I)=(1+\sum_i g_{I_i})^2+\sum_i m_{I_i}$. Put $e(\mathcal I)=\prod_I(\#\{i:I_i=I\})!$.
\end{definition}

\begin{lemma}[Two and three lengths]\label{lem:interval_two_three_cells}
The sums in the proof bound $Q_2,Q_3$ of Definition~\ref{def:interval_cost_parts} from above.
\end{lemma}
\begin{proof}
With two lengths the shorter $u$ is low. By Lemma~\ref{lem:interval_small_lists} only $u\ge\beta$ contributes. The other length exceeds $1-a>.53$, so only the shorter one affects $Z$ in Definition~\ref{def:interval_list_values}. With three lengths a high singleton gives zero. Otherwise by Lemma~\ref{lem:interval_three_low} all three must be in $[\beta,a]$ for a nonzero contribution. Every pair is high. At most one length is below $.24$ since $.48+a<1$. Thus $1+\sum_i g_{I_i}>0$ on all contributing cells. Lemma~\ref{lem:interval_prescribed_values} and the singleton marks give $J\ge W(\mathcal I)$ in both cases. Since $u(1-u)$ increases up to $.5$, we get
\[
 Q_2\le\sum_{I=[l,h)}\frac{(h-l)b_I^2}{l(1-l)W((I))}.
\]

For $\mathcal I=(I_1,I_2,I_3)$ in nondecreasing order, $I_i=[l_i,h_i)$, put
\[
 A(\mathcal I)=\sum_{S\subseteq\{1,2,3\}}(-1)^{\#S}
 (1-\sum_i l_i-\sum_{i\in S}(h_i-l_i))_+^2.
\]
Translate the lower endpoints to zero and use inclusion and exclusion at the upper endpoints. The resulting slice in the first two coordinates has area $A(\mathcal I)/2$. Ordering within repeated intervals divides the area by $e(\mathcal I)$ of Definition~\ref{def:interval_cell_lower}. Hence
\[
 Q_3\le\sum_{\mathcal I:\,A(\mathcal I)>0}\frac{A(\mathcal I)(2-\sum_i b_{I_i})^2}{2e(\mathcal I)W(\mathcal I)\prod_i l_i}.
\]
\end{proof}

\begin{lemma}[Four lengths]\label{lem:interval_four_cells}
If $2\beta\ge a$ then $Q_4=0$. Otherwise the bound below holds with $m=1-3a/2$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:interval_small_lists} and~\ref{lem:interval_four_low}, only a center and three other lengths at least $\beta$ can contribute. Their three pair sums are below $a$, proving vanishing for $2\beta\ge a$. The center lies in $[m,1-3\beta]\subset[.309955,.3703]$. Each other length is below $a-\beta\le.25013$, and at most one is above $.24$. Put $V=|r_4-3r_1|$ if $a-\beta\le.24$ and $V=\max(|r_4-3r_1|,|r_4-2r_1-r_2|)$ otherwise. By Definition~\ref{def:interval_four_values}, $|F|\le V$.

Subtract $\beta$ from each of the three smaller lengths and put $w_0=a-2\beta$. Their labelled volume is $3\int_0^{w_0}\min(t,w_0-t)^2\,\mathrm dt=w_0^3/4$ by choosing the largest excess $t$. Divide by $3!$ and keep just the singleton mark at the center in $J$. This gives
\[
 Q_4\le\frac{w_0^3 V^2}{24\beta^3 m\cdot(.45/.23)(.41-1+3\beta)}.
\]
\end{proof}

\begin{definition}[Five ordered lengths]\label{def:interval_five_ordered}
For $Q_{50}$ put $p=u_1\le\cdots\le u_5=z$ and $k=\#\{i:u_i\ge\beta\}$. Require $r_4\le.67$ and $r_1\le r(u)\le.35$ on $[\beta,(4a-1)/3]$ when this interval is nonempty.
\end{definition}

\begin{lemma}[The five residuals]\label{lem:interval_five_residuals}
For $k=0,1,2,3,4$ in Definition~\ref{def:interval_five_ordered} one has $|F|\le B_k$, where $(B_k)=(24-20r_4,18-14r_4-3r_1,12-8r_4-6r_1,6-3r_4-6r_1,0)$.
\end{lemma}
\begin{proof}
Every singleton is at most $(4a-1)/3\le.28004$ by summing its four pair inequalities. Any pair exceeds $1-3a/2>.30$ by summing the three inequalities on its complement. Thus all pairs receive $r_4$. Set $s_1=\sum_i r(u_i)$. By Definition~\ref{def:interval_high_pairs}, $U_1=6-3s_1$. All ten triples are minimal high before the cutoff at $\beta$. Their initial terms in Definition~\ref{def:interval_larger_term} sum to $-10r_4+6s_1$. The omitted triples have initial terms summing to $-\binom{k}{3}r_4+\binom{k-1}{2}s_1$, with the last coefficient taken as zero for $k=0$.

For each length below $\beta$ there are three splittings of the other four into pairs. Both pairs exceed this length. Exactly the smaller pair contributes a subtraction of $2-2r_4$ with the distinguished length. Hence
\[
 F=-24+20r_4+6k(1-r_4)+\binom{k}{3}r_4+(3-\binom{k-1}{2})s_1.
\]
Since $5\beta>1$, $k\le4$. For $k=4$ the expression vanishes. For $k\le3$ it is nonpositive even with $s_1=.35k$, $r_4=.67$. Substitute $s_1\ge kr_1$ to obtain the bounds.
\end{proof}

\begin{definition}[Cells for five lengths]\label{def:interval_five_partition}
In Definition~\ref{def:interval_five_ordered} cut the ordered simplex with $u_4+u_5<a$ by $k$, by $p<.14$ and by the intervals of $z$ cut at $.24,.26$. Evaluate each formula on the closure of its own cell. Put $L(\mathbf u)=\max_{y=.30455,.35} Z(\mathbf u)$.
\end{definition}

\begin{lemma}[Convexity on the five-length cells]\label{lem:interval_five_convex}
On each cell in Definition~\ref{def:interval_five_partition} we have $Z\le L<0$ and $1/(L^2\prod_i u_i)$ is convex.
\end{lemma}
\begin{proof}
Two lengths below $.14$ would leave a triple of sum above $.72>3a/2$, impossible since its pairs are low. Two lengths above $.24$ would give a pair of sum above $a$. Every triple is high and $z\le.28004$ by Lemma~\ref{lem:interval_five_residuals}. Thus Lemma~\ref{lem:interval_prescribed_values} gives
\[
\begin{aligned}
 Z={}&-1.6+\mathbf1_{p<.14}(.92+1.15p-3.15y)\\
 &+\mathbf1_{z\ge.24}(.92-2z+2.5\mathbf1_{z\ge.26}(y-z))
 +3.25\sum_{i<j}(y-u_i-u_j)_+.
\end{aligned}
\]
This is jointly convex in the lengths and $y$ on each cell. In particular $Z\le L$. Two disjoint pairs contributing to the last sum would leave a length above $1-2y\ge.30$. A pairwise intersecting collection of pairs either has a common position or consists of the three pairs in a triangle. Indeed for two intersecting pairs the only pair meeting both away from the intersection joins their other two positions. Thus at most four pairs contribute. Each pair exceeds $.309955$ on the interior. It follows that
\[
 L\le-1.6+.92+1.15(.14)-3.15(.30455)+.625+13(.35-.309955)<-.33.
\]
Since $-L$ is positive and concave, $-2\log(-L)-\sum_i\log u_i$ is convex. Exponentiation proves the claim.
\end{proof}

\begin{lemma}[Simplex sum for five lengths]\label{lem:interval_five_sum}
The simplex sum below bounds $Q_{50}$ from above.
\end{lemma}
\begin{proof}
In each cell of Definition~\ref{def:interval_five_partition}, $u_1\ge1-2a$ follows by bounding the other four in pairs. Use the four ordering inequalities, the bound on $u_4+u_5$, the cuts on $p,z$, and $u_{5-k}\le\beta\le u_{6-k}$ with a nonexistent index omitted. Discard $k=4$ by Lemma~\ref{lem:interval_five_residuals}. Intersect each four independent boundary equations with $\sum_i u_i=1$, retaining feasible vertices once. For each full dimensional cell recursively join its lexicographically first vertex to every distinct facet not containing that vertex, stopping at simplices. The facets are the intersections with the bounding hyperplanes of dimension one less than the current face. A ray from the chosen vertex terminates on one such facet except on common boundaries, so the interiors partition the volume up to null sets.

Take the five vertices as rows of $\mathcal T$. Adding the first four columns to the fifth gives a column of ones. Thus $|\det\mathcal T|/24$ is the volume in the first four coordinates. No factorial for orderings remains. Use $J\ge L^2$ by Lemma~\ref{lem:interval_five_convex}, the bound $B_k$ of Lemma~\ref{lem:interval_five_residuals}, and the mean of the five vertex values as an upper bound for the integral average of the convex function. Thus
\[
 Q_{50}\le\frac1{120}\sum_{\mathcal T}|\det\mathcal T|B_k^2\sum_{v\in\mathcal T}\frac1{L(v)^2\prod_i v_i}.
\]
\end{proof}

\begin{definition}[Bins for the remaining lists]\label{def:interval_bin_ranges}
For $Q_*$ in Definition~\ref{def:interval_cost_parts} put $N=300$, $b_i=\lfloor Nu_i\rfloor$, $d=N-\sum_i b_i$. For a subset $S$ of size $k$ put $b_S=\sum_{i\in S}b_i$, $L_S=b_S+(d-n+k)_+$ and $U_S=b_S+\min(k,d)$.
\end{definition}

\begin{lemma}[Tests on a bin]\label{lem:interval_bin_ranges}
Up to null sets, $Q_*$ uses only $5\le n\le11$ and the bins retained below. Each subset has a fixed classification on the contributing part of each bin.
\end{lemma}
\begin{proof}
A high singleton contributes zero by Lemma~\ref{lem:interval_small_lists}. Two disjoint groups of six would both be high since $6\sigma>a$, which is impossible. Enumerate nondecreasing integers $b_i$ from $\lfloor N\sigma\rfloor$ to $\lceil Na\rceil-1$ with $1\le d\le n-1$. For each proper nonempty $S$, the fractional parts in $S$ sum to a number between $(d-n+k)_+$ and $\min(k,d)$. Hence $Nu(S)\in(L_S,U_S)$ off the boundaries, in the notation of Definition~\ref{def:interval_bin_ranges}. Discard the bin if $L_S\ge Na$ and $U_S\le N(1-a)$ for any $S$. Since $U_S-L_S<N\sigma$, each remaining subset is low if $L_S<Na$ and high otherwise on the required support.

For $n=5$ omit the bins with the largest pair low. Also discard bins where $\{1,n\}$ is high. Indeed in this case position $n$ is a center and the remaining $n-1$ lengths sum to less than $a+u_1$. Thus $u_1<a/(n-2)<\beta$ and Lemma~\ref{lem:interval_center} gives zero. On every remaining bin the same lemma eliminates the pair terms of Definition~\ref{def:interval_pair_term}.
\end{proof}

\begin{definition}[Clipped volume]\label{def:interval_clipped_volume}
For $1\le k<n$ put $D_k(h,z)=\sum_{l=k}^{n-1}\binom{n-1}{l}z^l(h-z)^{n-1-l}/(n-1)!$ for $0\le z\le h$. Use $0^0=1$. Put $m_b=\#\{i:b_i=b\}$.
\end{definition}

\begin{lemma}[Volume in an ordered bin]\label{lem:interval_clipped_volume}
The volume in the first $n-1$ coordinates is at most $V/(N^{n-1}\prod_b m_b!)$, with $V$ given below.
\end{lemma}
\begin{proof}
First remove ordering within repeated bins, multiplying the required volume by $\prod_b m_b!$ since the restrictions are symmetric. The classification in Lemma~\ref{lem:interval_bin_ranges} depends only on the bin sums and cardinalities. In fractional parts the full slice has volume
\[
 V_0=\sum_{i<d}(-1)^i\binom ni(d-i)^{n-1}/(n-1)!,
\]
where $i$ starts at zero. This follows by inclusion and exclusion of the upper faces of the unit cube. Impose just the low inequality for a single nonempty low $S$ of size $k$, and take $v=Na-b_S$. With $i$ selected upper faces in $S$ and $j$ outside it, translate these positions by one. The new total is $h=d-i-j$ and the available sum in $S$ is at most $v-i$. For $h>0$ the volume after translation is
\[
 \int_0^{\min(h,(v-i)_+)}\frac{t^{k-1}(h-t)^{n-k-1}}{(k-1)!(n-k-1)!}\,\mathrm dt
 =D_k(h,\min(h,(v-i)_+))
\]
by differentiation in Definition~\ref{def:interval_clipped_volume}. Hence take the minimum $V$ of $V_0$ and, for each such $S$,
\[
 \sum_{i=0}^k\sum_{\substack{0\le j\le n-k\\i+j<d}}(-1)^{i+j}\binom ki\binom{n-k}j D_k(d-i-j,\min(d-i-j,(v-i)_+)).
\]
Rescaling the first $n-1$ coordinates gives the bound.
\end{proof}

\begin{definition}[Intervals for the step values]\label{def:interval_bin_steps}
On a bin of Lemma~\ref{lem:interval_bin_ranges} use a variable $r_S$ for $r(u(S))$, enclosed by the least and greatest values on $(L_S/N,U_S/N)$. Call $i$ certain if $b_i+1\le N\beta$, possible if $b_i<N\beta$.
\end{definition}

\begin{lemma}[Numerator on a bin]\label{lem:interval_bin_steps}
The interval procedure below gives an upper bound $A$ for $|F|$ on the bin.
\end{lemma}
\begin{proof}
Start with $U_1$ of Definition~\ref{def:interval_high_pairs} using the variables of Definition~\ref{def:interval_bin_steps}. For each high $S$ of size $k\ge3$, require deletion of its smallest position to leave a low set. This suffices for minimality by ordering. Skip $S$ if its smallest position is not possible. With $T=S^c$ add
\[
 1+(-1)^k-r_T-(-1)^k\sum_{i\in S}r_{\{i\}}
\]
subject to the subtractions below. For each possible $i\in S$ put $D=S\setminus\{i\}$. Whenever $u_i<\beta$ we have $u(D)>1-a-\beta>\beta$. Thus the remaining comparison in Definition~\ref{def:interval_pair_term} is $u(D)<u(T)$.

If $i$ is certain and $T\cup\{i\}$ is also minimal high of size at least three, take the two occurrences together. Subtract $2-r_T-r_D$ just once, since exactly one of the strict comparisons holds off a null set. Otherwise subtract this expression if $i$ is certain and $b_D+\#D\le b_T$. In the other cases add the interval $[-2+\inf r_T+\inf r_D,0]$ if $b_D<b_T+\#T$, and zero otherwise. These intervals include the signed subtractions by Definition~\ref{def:interval_four_values}.

When the smallest position in $S$ is possible but not certain, enclose its entire term separately and take the interval hull with zero. This includes the case where $S$ fails the last test in Definition~\ref{def:interval_minimal_subsets}. In the definite terms collect equal variables before interval evaluation. The resulting interval encloses Definition~\ref{def:interval_high_test} by Lemma~\ref{lem:interval_bin_ranges} and Definition~\ref{def:interval_larger_term}. Take $A$ to be the larger absolute endpoint.
\end{proof}

\begin{definition}[Spans for the denominator]\label{def:interval_bin_spans}
Divide $[.30455,.35]$ at $.308,.312,\ldots,.348$. On a span $[l,h]$ use $p_S=10^{-5}\lfloor10^5 b_S/N\rfloor$, $q_S=10^{-5}\lceil10^5(b_S+\#S)/N\rceil$ and $D_S=[(l-q_S)_+,(h-p_S)_+]$.
\end{definition}

\begin{lemma}[Integral on a bin]\label{lem:interval_bin_integral}
For the positive lower bound $J_0$ below, a bin contributes at most $NV A^2/(J_0\prod_i b_i\prod_b m_b!)$.
\end{lemma}
\begin{proof}
Start an interval at $[1,1]$ on each span of Definition~\ref{def:interval_bin_spans}. Add $3.25(-1)^{\#S}D_S$ for each subset of size at least two. For a singleton add respectively $-3.15D_S$, $2[p_S,q_S]-.92$, zero or $2.5D_S$ on the bands cut by $.14,.24,.26$. These are bin boundaries. Round each summand out to multiples of $10^{-6}$. By Lemma~\ref{lem:interval_prescribed_values} the sum encloses $Z$. Take the least squared distance of these intervals from zero, capped above at $1000$.

To this minimum add $.03$ for each $b_i+1\le.12N$, and $.45(.41-(b_i+1)/N)/.23$ for each bin wholly in $[.26,.41]$, rounding each mark down to a multiple of $10^{-12}$. Add $.5$ for each low triple with all $b_i\ge.12N$. Since $\sigma>.0799$ and $a<.46004$, Definition~\ref{def:interval_mark_weights} gives $J\ge J_0$ for this sum $J_0$. Use $1/u_i\le N/b_i$ in the density, Lemma~\ref{lem:interval_clipped_volume} for the volume and Lemma~\ref{lem:interval_bin_steps} for the numerator. In fact $J_0\ge.03$. If no small mark occurs then all lengths are at least $.12$. Four positions always form a high set, so $n<8$. For $n=7$ take the complement of four positions, for $n=6$ the low side of a split into triples, and for $n=5$ the complement of a high pair. In each case a low triple supplies a mark.
\end{proof}

\begin{lemma}[Joint cost bounds]\label{lem:interval_bin_totals}
For $0\le j\le34$ the short tests can be chosen with $10^6(C_l^*-1)$ below the corresponding entry of the second array in the proof.
\end{lemma}
\begin{proof}
For $j=0,\ldots,34$ in row order, use the four consecutive pairs of digits in each entry as $100r_1,\ldots,100r_4$ of Definition~\ref{def:interval_four_values}.
\[
 \begin{array}{rrrrr}
 34343429&30303530&30303531&30303531&29293532\\
 29293533&29293533&29293534&29293535&29293535\\
 29293536&29293537&29293538&29293439&28283439\\
 23283441&22283343&22273344&21273346&21263247\\
 21263248&21253250&20253151&21263351&20263353\\
 20263354&20263355&20263456&19263458&19263459\\
 18263461&18273462&17273464&17283466&16283567
 \end{array}
\]
Each row satisfies Definition~\ref{def:interval_five_ordered} by comparing $\beta,(4a-1)/3$ with the three cuts. For each $j$ sum the bounds of Lemmas~\ref{lem:interval_two_three_cells}, \ref{lem:interval_four_cells}, \ref{lem:interval_five_sum} and~\ref{lem:interval_bin_integral}. Round up in units of $10^{-16}$ once per single interval, triple of intervals, four-length bound, simplex or ordered bin. For the bins one may stop extending a prefix as soon as a subset has $b_S\ge Na$ and $b_S+\#S\le N(1-a)$ by Lemma~\ref{lem:interval_bin_ranges}. For all remaining bins with $A>0$ one obtains $J_0>0$.

The numbers of positive-area triples, four-dimensional simplices and bins with positive charge over all $j$ are respectively $394658,1453,977786$. Summing the rounded bounds over $j$ in the same units gives
\[
 \begin{array}{c|r@{\qquad}c|r}
 Q_2&55571559333279828&Q_3&26297956399880065\\
 Q_4&7244834037323&Q_{50}&10122866661793289\\
 Q_*&5534309474865409&&
 \end{array}
\]
Adding the five bounds separately for each $j$ and dividing by $10^{10}$ gives upper bounds strictly below
\[
 \begin{array}{rrrrrrr}
 135457&140028&145366&150809&156381&162098&167947\\
 173943&180157&186581&193196&200053&207147&214457\\
 222223&234314&246519&258621&270799&282921&295049\\
 307192&319328&331521&343626&356001&368346&382083\\
 395550&411412&426581&444859&460963&481301&500617
 \end{array}
\]
By Definitions~\ref{def:interval_cost_parts} and~\ref{def:interval_short_costs} these are the required comparisons.
\end{proof}

\begin{definition}[Short multipliers]\label{def:interval_short_multipliers}
For $0\le j\le34$ let $D_j$ be $10^{-5}$ times the corresponding entry in the array in the proof of Theorem~\ref{thm:interval_bin_costs}, read along successive rows.
\end{definition}

\begin{theorem}[Upper bounds beyond the central range]\label{thm:interval_bin_costs}
Under Definition~\ref{def:interval_restricted_pairs} one may use $C_{kl}=1/(1-D_j)$ on short $l$ if $T_l+T_{E_k}\le .531498+.00025j$ and $.30455\le y\le.35$.
\end{theorem}
\begin{proof}
For Definition~\ref{def:interval_short_multipliers} take
\[
 \begin{array}{rrrrrrr}
 11931&12284&12693&13106&13525&13950&14381\\
 14818&15267&15726&16193&16672&17161&17660\\
 18183&18985&19778&20549&21311&22054&22784\\
 23502&24205&24899&25576&26255&26920&27647\\
 28345&29150&29904&30791&31553&32493&33362
 \end{array}
\]
If $q_j$ denotes the corresponding entry of the second array of Lemma~\ref{lem:interval_bin_totals}, multiplication gives $10^6 D_j-(q_j+13)(1-D_j)>0$ at each index. Thus $1+10^{-6}q_j<1/(1-D_j)$. Theorem~\ref{thm:interval_high_distribution} gives the required distribution at the stipulated endpoint sum. Apply Theorem~\ref{thm:interval_vector_bound} with the choices of Lemma~\ref{lem:interval_bin_totals} on these short indices. Keep the other entries and the lower bound of Theorem~\ref{thm:interval_signed_comparison} on the rows to which it applies.
\end{proof}

\subsection{A fixed choice of interval coefficients}\label{subsec:fixed_interval_coefficients}

\begin{definition}[Reflected mesh]\label{def:fixed_reflected_mesh}
In Section~\ref{subsec:fixed_interval_coefficients} take $m=909$ and $e_k=\min(.2852,.262485+.000025k)$ for $0\le k\le m$. In Definition~\ref{def:reflected_intervals} use $E_k=(e_{k-1},e_k]$. Require Definition~\ref{def:interval_restricted_pairs} on all rows.
\end{definition}

\begin{definition}[Four groups of rows]\label{def:fixed_row_groups}
In Definition~\ref{def:fixed_reflected_mesh} use groups ending at $88$, $130$, $220$ and $909$. Take $\rho_{kl}$ respectively equal to $.99973$, $.99867$, $.65$ and $0$. Set $C_{kl}$ to $1.01373$ and $1.06390$ in the first and second groups.
\end{definition}

\begin{definition}[Remaining exterior entries]\label{def:fixed_exterior_entries}
In the last two groups of Definition~\ref{def:fixed_row_groups} use $C_{kE_i}=C(y_{E_k},y_{E_i})$ of Definitions~\ref{def:interval_product_levels} and~\ref{def:interval_quadratic_cost}. For $S_i$ put $t=e_k+.52497-e_{i-1}+.000002$.
\end{definition}

\begin{definition}[Remaining short entries]\label{def:fixed_short_entries}
For $t$ of Definition~\ref{def:fixed_exterior_entries} up to $.5315$ use the upper bound in Lemma~\ref{lem:interval_variable_cost} at $t$. For $.5315<t\le.54$ use $C_{kS_i}=1/(1-D_j)$ with $j=\lceil(t-.5315)/.00025\rceil$. Above $.54$ take $1/z_{S_i}$.
\end{definition}

\begin{lemma}[Comparison on the mesh]\label{lem:fixed_mesh_forms}
Definitions~\ref{def:fixed_row_groups}--\ref{def:fixed_short_entries} satisfy Definition~\ref{def:reflected_forms}.
\end{lemma}
\begin{proof}
The first three groups end at twice the exterior endpoint equal to $.52937,.53147,.53597$, respectively. Apply Theorem~\ref{thm:longer_central_comparison} with Definitions~\ref{def:central_indices} and~\ref{def:longer_central_indices} on the first two groups. Theorem~\ref{thm:interval_signed_comparison} gives the third lower bound, and positivity gives the fourth. In the last two groups $y_{E_k}\ge.30458$ and $y_{E_i}\le.34996$ by Definition~\ref{def:interval_product_levels}. Apply Theorem~\ref{thm:interval_quadratic_cost}. On short intervals $T_{S_i}=.52497-e_{i-1}$ in Definition~\ref{def:interval_product_moduli}. Thus $t$ exceeds the endpoint sum by $.000002$. The bound of Lemma~\ref{lem:interval_variable_cost} increases with $t$, since $(1-2a)(a/2)^4$ decreases for $a>.4$. Theorem~\ref{thm:interval_bin_costs} applies in the next range. The remaining short entries are allowed by Definition~\ref{def:interval_short_costs} and Theorem~\ref{thm:interval_vector_bound}.
\end{proof}

\begin{definition}[Block parameters]\label{def:fixed_block_parameters}
Use $x_k$ of Definition~\ref{def:reflected_scalar} constant on successive blocks, with end indices and $10^5x_k$ given in the proof of Lemma~\ref{lem:fixed_block_parameters}. Use $Y_k$ of Definition~\ref{def:reflected_parameters}.
\end{definition}

\begin{lemma}[Sums of the parameters]\label{lem:fixed_block_parameters}
We have $Y_1=259.04292$ and $\sum_{k=1}^m kx_k=43444.49702$.
\end{lemma}
\begin{proof}
Take the following pairs for Definition~\ref{def:fixed_block_parameters}, read along each row.
\[
 \begin{array}{rr|rr|rr|rr|rr}
 87&55332&88&2925282&129&1&130&1455180&219&69559\\
 220&8936566&260&1&300&1&340&9629&380&8306\\
 420&5189&460&3541&500&2532&540&1898&580&1376\\
 620&1161&660&783&700&661&740&536&780&433\\
 820&362&860&309&900&284&908&1&909&2500
 \end{array}
\]
For consecutive ends $a,b$, starting at $a=0$, sum $(b-a)x_b$ and $(a+b+1)(b-a)x_b/2$, respectively. The first sum is $258.04292$ and the second is $43444.49702$.
\end{proof}

\begin{definition}[Grouped sums]\label{def:fixed_grouped_sums}
For $l=S_i,E_i$ use $a_k,b_k$ of Definition~\ref{def:reflected_credits}. Intersect the groups of Definition~\ref{def:fixed_row_groups} with $[i,m]$ and omit empty groups. For each remaining group $[u,v]$ put $M=\sum_{k=u}^v x_k/(a_k+b_k)$ and $b=b_u$.
\end{definition}

\begin{lemma}[Evaluation by groups]\label{lem:fixed_grouped_sums}
The following recurrence gives $h_m=1+z$ in Definition~\ref{def:reflected_scalar}.
\end{lemma}
\begin{proof}
For the first group in Definition~\ref{def:fixed_grouped_sums} take $z=1/M$. For each subsequent group with preceding value $b'$ replace $z$ by
\[
 z_0=z+(b'-b)/Y_u,\qquad z_{\rm new}=z_0/(1+Mz_0).
\]
Indeed put $w=(a_k+b_k)/x_k$. Then $L_k=w+b_k/Y_{k+1}$ and $R_k=w-b_k/Y_k$. By the square completion of Lemma~\ref{lem:reflected_scalar},
\[
 h_k-b_k/Y_{k+1}=w-\frac{w^2}{w+h_{k-1}-b_k/Y_k}.
\]
The first value on the left is $w$ at $k=i$. The map $z\mapsto z/(1+z/w)$ composes by adding the reciprocals of $w$, with positive denominators by the same lemma. On changing groups subtract the new $b/Y_u$ in place of $b'/Y_u$. At the last index $b_m=Y_{m+1}=1$, proving the formula.
\end{proof}

\begin{definition}[Lower interval coefficients]\label{def:fixed_lower_prices}
In Lemma~\ref{lem:fixed_grouped_sums} replace each summand of $M$ by $10^{-22}$ times its floor in units of $10^{-22}$, adding $10^{-22}$ on $S_i$ only. Put $p(v)=z/(1+z)$ on $S_i$, $p(v)=-z$ on $E_i$ and $p(v)=1$ for $0\le v\le.23977$.
\end{definition}

\begin{lemma}[Bounds for the interval coefficients]\label{lem:fixed_lower_prices}
On each $l$ we have $p\le c_l$ and $|p|<174$. If $|p(v)|>1$ then $|p(v)|(.2852-v)<.037719$.
\end{lemma}
\begin{proof}
Use the blocks in Lemma~\ref{lem:fixed_block_parameters}. For each group evaluate $M$ twice with both adjacent mesh bounds for each summand, using the floor and the floor plus one in the indicated units. For example, on $S_1$ the four upper sums in these units are
\[
 \begin{array}{rr}
 204927587704285714299&189598140620879963216\\
 7011504794398228222181&37129588813946182653271
 \end{array}
\]
The starts of the groups have $Y_u=259.04292,181.65126,167.09905,15.82588$. For $i>1$ start at $i$ within its group. Apply the recurrence with each set of sums, using rational division. In the first group $z$ decreases with $M$. Thereafter the derivatives of $z_0/(1+Mz_0)$ in $z_0,M$ are $1/(1+Mz_0)^2,-z_0^2/(1+Mz_0)^2$, respectively. For positive denominators the lower and upper sums therefore give opposite bounds on $z$.

For each $i=1,\ldots,909$ test $1+Mz_0$ at the four corners of each successive pair of intervals. All are positive, and the final $1+z$ is positive. Thus Definition~\ref{def:fixed_lower_prices} uses the smaller coefficient in both cases by Definition~\ref{def:reflected_credits}. The widths in the two coefficients are below $3\cdot10^{-17}$. Substitution gives
\[
 \begin{aligned}
 .185662215133&<p|_{S_1}<.185662215134,\\
 .051550520201&<p|_{E_1}<.051550520202,\\
 -173.423168500&<p|_{E_{909}}<-173.423168498.
 \end{aligned}
\]
Taking minima and maxima over $i$ gives $0<p|_{S_i}<1$, $-174<p|_{E_i}<1$ and $\max_i(-p|_{E_i})(.2852-e_{i-1})<.037719$.
\end{proof}

\begin{theorem}[Comparison with the fixed coefficients]\label{thm:fixed_lower_prices}
Under Definition~\ref{def:fixed_reflected_mesh}, $P\ge d_0+\sum_l p|_l d_l$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:fixed_mesh_forms} in Theorem~\ref{thm:reflected_comparison} and decrease the coefficients by Lemma~\ref{lem:fixed_lower_prices} since each $d_l$ is nonnegative.
\end{proof}

\subsection{A profile with fifteen products}\label{subsec:fifteen_products}

\begin{definition}[Lengths of the roots]\label{def:product_root_lengths}
In Section~\ref{subsec:fifteen_products} and below put $w_i=st_i$, $w=\sum_i w_i$, $v_i=w-w_i$ and $R_0=.2852$. Use $\mathrm d\tau=s\,\mathrm d\nu$ of Definition~\ref{def:two_list_measure} restricted to $0\le w_i\le R_0$ and all prime lengths at most $.15$.
\end{definition}

\begin{lemma}[Marginal of one length]\label{lem:product_root_density}
The marginal of $\tau$ in Definition~\ref{def:product_root_lengths} is $m(t)\,\mathrm dt$ with $m(t)=1-\log\max(1,t/.15)$.
\end{lemma}
\begin{proof}
Before the prime restriction the marginal is $\mathrm dt$ in the physical length $t$. Since $R_0<2(.15)$ there is at most one excluded prime. By Lemma~\ref{lem:dense_divisibility_law_of_large_factors} its density for $.15<u<t$ is $\mathrm du/u$, as $t-u<.15$. Subtract its integral.
\end{proof}

\begin{definition}[Product factors]\label{def:product_factors}
For $1\le l\le15$ put $g_l(t)=\sqrt{a_l}(1+a_lt)^{-p_l}+b_l$ on $[0,R_0]$. Use the parameters $a_l,b_l,p_l,q_l,H_l$ in the proof of Lemma~\ref{lem:product_factors}.
\end{definition}

\begin{lemma}[Bounds on each factor]\label{lem:product_factors}
All $g_l$ are decreasing with $0<g_l<40$ and $\int_0^{R_0}g_l^2<2.787$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:product_factors} use consecutive indices down the two halves, starting the second at $l=9$.
\[
 \begin{array}{rrrrr|rrrrr}
 a_l&b_l&p_l&q_l&H_l&a_l&b_l&p_l&q_l&H_l\\ \hline
 340&.1&1&4&2.3&900&1.5&1&8&.0009\\
 490&.5&1&5&1&1400&2&1&10&.000009\\
 720&.7&1&6&.06&600&.3&.9&6&.025\\
 490&.9&1&5&.2&900&.5&.85&8&.00025\\
 690&0&1&5&.75&400&.1&1.2&3&67\\
 410&.28&1&4&2.7&365&.65&.95&5&.5\\
 800&-.12&1&5&.65&560&.6&1.1&4&1.2\\
 290&.8&1&5&.7&&&&&
 \end{array}
\]
The derivative is negative. Evaluating the endpoints gives a minimum above $.003$ and a maximum below $39.42$. For the integral take $10^{-5}\sum_{j=0}^{28519}g_l(j10^{-5})^2$. Enclose each power by adjacent multiples of $10^{-12}$ by comparing twentieth powers. Substitution gives a maximum below $2.787$.
\end{proof}

\begin{definition}[Radial knots]\label{def:product_radial_knots}
Concatenate the equally spaced grids of $12,11,10$ points respectively on $[.055,.212]$, $[.222,.260]$ and $[.263,R_0]$, including both endpoints of each. Denote the resulting knots by $w_j^*$ for $1\le j\le33$.
\end{definition}

\begin{definition}[Radial functions]\label{def:product_radial_functions}
Let $h_l$ be linear between consecutive knots of Definition~\ref{def:product_radial_knots} and zero outside their span. Use the three consecutive rows for $10^{q_l}h_l(w_j^*)$ in the proofs of Lemmas~\ref{lem:product_first_knots}--\ref{lem:product_last_knots}.
\end{definition}

\begin{definition}[Changes of slope]\label{def:product_slope_changes}
Use $\Delta h_l$ and $\Delta h_l'$ for the right limit minus the left limit at a knot, taking exterior slopes zero. Set $D_l=\sum_{j=1}^{33}|\Delta h_l'(w_j^*)|/H_l$.
\end{definition}

\begin{lemma}[Radial functions 1 to 5]\label{lem:product_first_knots}
For $1\le l\le 5$ we have $|h_l|\le H_l$ and $D_l\le 495$.
\end{lemma}
\begin{proof}
Take the following values in Definition~\ref{def:product_radial_functions}.
\[
 \setlength{\arraycolsep}{2pt}
 \begin{array}{r|rrrrrrrrrrr}
 1&6569&4557&-21967&-22516&-22308&-22201&-21814&-21194&-20439&-19566&-18611\\
 &-17831&-16818&-15619&-15095&-14436&-13736&-13084&-12057&-11445&-10128&-9952\\
 &-8574&-8815&-7108&-7573&-4690&-4680&-3040&-2450&-1765&-1464&-1114\\
 2&94677&58849&1251&-6701&-13805&-23393&-33009&-41442&-48240&-53398&-57109\\
 &-59624&-59892&-58779&-58465&-57831&-57008&-56205&-54516&-53517&-50070&-48063\\
 &-42555&-41412&-36908&-37699&-31387&-30808&-26395&-23373&-19373&-15531&-10985\\
 3&55269&18984&11973&7941&6177&4787&3588&1982&-278&-2976&-5880\\
 &-8887&-10783&-11910&-12644&-13374&-14115&-14597&-15566&-15521&-16297&-15009\\
 &-15160&-13301&-14328&-12444&-13926&-12896&-12991&-11996&-10819&-8752&-6000\\
 4&-18578&-17318&-9538&-8067&-6720&-5094&-3495&-2092&-941&-26&695\\
 &1240&1516&1565&1637&1693&1734&1774&1772&1794&1723&1703\\
 &1528&1480&1300&1293&1042&1017&869&789&683&578&435\\
 5&-47849&-56297&-53430&-57862&-63122&-67072&-69652&-70817&-71212&-71201&-70309\\
 &-67309&-64874&-64019&-62539&-61059&-59369&-57478&-55946&-52823&-50708&-48000\\
 &-49142&-47116&-47380&-40571&-32920&-22644&-13700&-5600&-1121&1282&1898
 \end{array}
\]
For each $l$ the largest absolute entry is at most $10^{q_l}H_l$. Divide successive differences by $10^{q_l}(w_{j+1}^*-w_j^*)$, adjoining zero at both ends. Summing the absolute successive differences of this list and dividing by $H_l$ as in Definition~\ref{def:product_slope_changes} gives the respective upper integers $495,260,250,87,201$.
\end{proof}

\begin{lemma}[Radial functions 6 to 10]\label{lem:product_middle_knots}
For $6\le l\le 10$ we have $|h_l|\le H_l$ and $D_l\le 1765$.
\end{lemma}
\begin{proof}
Take the following values in Definition~\ref{def:product_radial_functions}.
\[
 \setlength{\arraycolsep}{2pt}
 \begin{array}{r|rrrrrrrrrrr}
 6&-26142&-10377&9684&10875&11221&11924&12571&13092&13494&13768&13943\\
 &14168&13988&13441&13280&13024&12730&12465&11917&11649&10720&10547\\
 &9373&9542&8279&8755&6577&6545&5164&4470&3601&2951&2188\\
 7&6099&9558&8291&9945&11961&13467&14410&14860&15369&16413&17805\\
 &17814&19162&22736&23495&24935&26705&27401&32759&30248&37781&30060\\
 &45590&35752&58729&39486&62742&44658&49870&40214&37628&29743&21147\\
 8&-69415&-60323&1138&762&-1218&-1901&-2027&-1856&-1542&-1171&-764\\
 &-323&-96&-105&-29&29&83&144&159&227&211&321\\
 &293&415&322&447&254&331&252&260&246&250&234\\
 9&-82650&-56532&-51262&-45883&-42802&-40003&-36966&-33179&-28853&-24393&-19996\\
 &-15897&-13226&-11832&-10831&-9817&-8791&-7976&-6733&-6167&-4667&-5155\\
 &-4546&-6078&-4807&-5970&-2406&-1951&424&1489&2248&2078&1490\\
 10&79424&77416&85424&81557&78278&75160&71091&65431&58519&51019&43431\\
 &36306&31268&29105&27346&25553&23755&22270&20102&19050&16246&16233\\
 &14009&15721&13349&15192&10145&9796&6154&4226&2165&1133&370
 \end{array}
\]
The absolute entries are bounded by $10^{q_l}H_l$. Applying the successive differences of Lemma~\ref{lem:product_first_knots} gives the upper integers $329,1765,139,149,185$ for $D_l$.
\end{proof}

\begin{lemma}[Radial functions 11 to 15]\label{lem:product_last_knots}
For $11\le l\le 15$ we have $|h_l|\le H_l$ and $D_l\le 358$.
\end{lemma}
\begin{proof}
Take the following values in Definition~\ref{def:product_radial_functions}.
\[
 \setlength{\arraycolsep}{2pt}
 \begin{array}{r|rrrrrrrrrrr}
 11&-23269&-14681&-7855&-6589&-5231&-3495&-1782&-226&1126&2286&3269\\
 &4050&4339&4475&4574&4643&4705&4732&4755&4759&4479&3889\\
 &3156&2975&3183&3891&4889&5478&5904&5746&5068&4025&2769\\
 12&7042&23544&21603&21156&20373&19348&18181&17018&16076&15346&14700\\
 &14195&13834&13381&13147&12872&12557&12267&11819&11374&10618&10903\\
 &11090&12019&11274&11281&7361&5956&2968&1259&213&37&96\\
 13&30662&4606&-265&365&4814&12278&22496&33814&44564&54004&61534\\
 &64870&66027&65714&65046&64135&62715&61236&58871&56558&52923&49709\\
 &44520&39389&33505&26549&17368&9868&3334&-1118&-3053&-3363&-2762\\
 14&47477&30110&6118&5220&5271&4802&4145&3428&2725&2065&1445\\
 &865&523&432&315&209&110&10&-60&-154&-186&-281\\
 &-284&-379&-343&-447&-345&-408&-364&-364&-340&-318&-276\\
 15&-73&8789&10621&11208&11337&11315&11114&10861&10682&10570&10483\\
 &10457&10309&10198&10123&10019&9903&9760&9586&9361&8997&8585\\
 &7941&7514&6967&6616&5770&5374&4630&4024&3318&2567&1677
 \end{array}
\]
The absolute entries are bounded by $10^{q_l}H_l$. Applying the successive differences of Lemma~\ref{lem:product_first_knots} gives the upper integers $140,358,201,79,226$ for $D_l$.
\end{proof}

\begin{definition}[Unrestricted product profile]\label{def:product_unrestricted}
Use Definitions~\ref{def:product_factors} and~\ref{def:product_radial_functions} on the domain of $\tau^{36}$. Put $F=\sum_{l=1}^{15}h_l(w)\prod_{i=1}^{36}g_l(w_i)$ for $w\le R_0$ and extend by zero elsewhere.
\end{definition}

\begin{definition}[Norm and prime form]\label{def:product_erasure}
On the same domain put $M_i f=\int f\,\mathrm d\tau_i$, $Tf=\sum_i p(v_i)M_i f$ with Definition~\ref{def:fixed_lower_prices}. Use the inner product for $\tau^{36}$ on $w\le R_0$. Set $I(f)=\langle f,f\rangle$ and $J(f)=\langle f,Tf\rangle$.
\end{definition}

\begin{lemma}[Scaling of the comparison]\label{lem:product_erasure}
For an admissible $U$ of Definition~\ref{def:two_list_profile} on this domain satisfying Definition~\ref{def:fixed_reflected_mesh}, we have $P\ge J(U)/I(U)$.
\end{lemma}
\begin{proof}
For functions extended by zero as in Definition~\ref{def:product_unrestricted}, Fubini's theorem gives
\[
 \langle f,Tg\rangle=\sum_i\int p(v_i)(M_i f)(M_i g)\,\mathrm d\tau^{35}.
\]
In particular $T$ is self-adjoint. The square integral in Definition~\ref{def:product_erasure} is $s^{36}I$, and the two marginals supply $s^2$ in addition to $s^{35}$ on the retained coordinates. Thus $J(U)/I(U)=d_0+\sum_l p|_l d_l$ by Definition~\ref{def:two_list_partition}. Apply Theorem~\ref{thm:fixed_lower_prices}.
\end{proof}

\begin{definition}[One-dimensional functions]\label{def:product_convolutions}
With $m$ of Lemma~\ref{lem:product_root_density} set $K_{lr}=g_lg_r m$ on $[0,R_0]$. Put $\Phi_l(v)=\int_0^{R_0-v}h_l(v+t)g_l(t)m(t)\,\mathrm dt$ there. Extend both by zero.
\end{definition}

\begin{lemma}[Convolution identities]\label{lem:product_convolutions}
The unrestricted integrals of Definition~\ref{def:product_erasure} are given by the following two sums.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:product_first_knots}, \ref{lem:product_middle_knots} and~\ref{lem:product_last_knots} all radial factors are bounded. Expand $F^2$ and integrate on $w=v$. For $J$ first erase one coordinate, replacing $h_l$ and its erased factor by $\Phi_l$ of Definition~\ref{def:product_convolutions}. Each erasure has the same integral. By the product measure and Lemma~\ref{lem:product_root_density} the remaining factors give the convolution densities. Hence
\[
 \begin{aligned}
 I(F)&=\sum_{l,r}\int_0^{R_0}K_{lr}^{*36}(v)h_l(v)h_r(v)\,\mathrm dv,\\
 J(F)&=36\sum_{l,r}\int_0^{R_0}K_{lr}^{*35}(v)p(v)\Phi_l(v)\Phi_r(v)\,\mathrm dv.
 \end{aligned}
\]
\end{proof}

\subsection{Evaluation before the ordered restrictions}\label{subsec:product_evaluation}

\begin{definition}[Damped transforms]\label{def:product_damped_transform}
In Section~\ref{subsec:product_evaluation} fix $K=K_{lr}$ of Definition~\ref{def:product_convolutions}. Put $s_n=90+2\pi\mathrm i n$, $H_n^*=\int_0^{R_0}K(t)e^{-s_nt}\,\mathrm dt$ and $D_d(v)=\sum_{|n|\le3900}(H_n^*)^d e^{s_nv}$ for $d=35,36$.
\end{definition}

\begin{lemma}[Truncation of the transform]\label{lem:product_damped_transform}
On $[0,R_0]$ we have $|D_d-K^{*d}|<3.75\cdot10^{-18}$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:product_factors} and~\ref{lem:product_root_density}, $K$ decreases on its support, $K(0)<1600$ and $\int K<3$ by Cauchy--Schwarz. Integrating against the derivative of the exponential in Definition~\ref{def:product_damped_transform} gives $|s_nH_n^*|\le2K(0)$. Periodize $e^{-90v}K^{*d}(v)$ with period one. Its Fourier series has coefficients $(H_n^*)^d$ by convolution and converges absolutely. After multiplying by $e^{90v}$ the extra translates are bounded by
\[
 \sum_{j\ge1}e^{-90j}K^{*d}(v+j)\le\frac{1600\cdot3^{35}}{e^{90}-1}<6.56\cdot10^{-20}.
\]
Integrating the decreasing power from $3900$ to infinity bounds the omitted frequencies by
\[
 e^{90R_0}\frac{7800}{34}(\frac{3200}{2\pi\cdot3900})^{35}<3.68\cdot10^{-18}.
\]
Adding proves the assertion.
\end{proof}

\begin{definition}[Integration nodes]\label{def:product_transform_nodes}
Use the $56$-point Gauss--Legendre rule on twenty equal intervals up to $.004$ starting at zero, on intervals of width $.002$ from $.004$ to $.284$ and on $[.284,R_0]$. For each $H_n^*$ use the sum on these $9016$ nodes.
\end{definition}

\begin{lemma}[Forward quadrature]\label{lem:product_transform_nodes}
The error in Definition~\ref{def:product_transform_nodes} is below $10^{-52}$ and $H_0^*<1.16$ for every pair.
\end{lemma}
\begin{proof}
On an interval of center $b$ and half length $h$ use $t=b+h(z+z^{-1})/2$ with $|z|=8$. The smallest real part is at least $-.000307$ on the first twenty intervals and at least $.000937$ on the rest. Thus the powers in Definition~\ref{def:product_factors} have analytic branches there. The cut $.15$ is an endpoint, so use either $1$ or $1-\log(t/.15)$ throughout each ellipse. On the logarithmic branch $\Re t>.146$. We have $|g_l|<100$, $|m|<3$ and $|\Im t|\le.0039375$, giving $|Ke^{-s_nt}|<10^{47}$ for $|n|\le3900$.

On an ellipse of parameter $r>1$ and modulus bound $M$, truncation at degree $j-1$ has uniform error at most $2Mr^{-j}/(1-1/r)$ on the real interval. Indeed pair the opposite Laurent coefficients on $|z|=1$ and bound them by Cauchy's formula. Positive weights and exactness through degree $111$ give a total error at most $4R_0\cdot10^{47}8^{-112}/(1-1/8)<10^{-52}$.

At $n=0$ evaluate just the fifteen diagonal sums. For each root $u$ of the Legendre polynomial $P_{56}$ normalized at one use the weight $2h/((1-u^2)P_{56}'(u)^2)$. Substitution gives a maximum below $1.14582$. Cauchy--Schwarz gives the result for all pairs.
\end{proof}

\begin{definition}[Two primitives]\label{def:product_primitives}
For $x>0$ put $A_l(x)=\int_0^x g_l(t)m(t)\,\mathrm dt$ and $B_l(x)=\int_0^x (x-t)g_l(t)m(t)\,\mathrm dt$. Use zero for $x\le0$.
\end{definition}

\begin{lemma}[Radial integrals]\label{lem:product_primitives}
We have $\Phi_l(v)=\sum_j(\Delta h_l'(w_j^*)B_l(w_j^*-v)-\Delta h_l(w_j^*)A_l(w_j^*-v))$.
\end{lemma}
\begin{proof}
Working backwards from the zero extension beyond the last knot gives, off the knots,
\[
 h_l(t)=\sum_j(\Delta h_l'(w_j^*)(w_j^*-t)_+-\Delta h_l(w_j^*)\mathbf1_{t<w_j^*})
\]
by Definition~\ref{def:product_slope_changes}. Substitute $t=v+u$ and integrate against $g_l(u)m(u)$ using Definition~\ref{def:product_primitives}.

For the two primitives one needs the integrals of $g_l(t)$ and $tg_l(t)$, with the logarithmic correction on $[.15,x]$ if $x>.15$. In the first two integrals substitute $1+a_lt$ and integrate powers, using the logarithm for exponent $-1$. For the correction put $z=(t-.2176)/.2176$, $\alpha=.2176a_l/(1+.2176a_l)$. Multiply the series of $(1+\alpha z)^{-p_l}$ and $\log(.2176/.15)+\log(1+z)$ with the constants of Definition~\ref{def:product_factors}, then integrate the polynomial terms. The binomial coefficient of order $k$ in absolute value is at most $k+1$ since $p_l\le2$. Thus the product for $g_l m$ has coefficients bounded by $100(k+1)^2$. On $|z|\le.311$ the tail from degree $160$ is below $10^{-73}$ by geometric summation.
\end{proof}

\begin{definition}[Outer panels]\label{def:product_outer_panels}
Cut $[0,R_0]$ at $.23977$, at each knot $w_j^*$ and at each positive $w_j^*-.15$. Subdivide each piece from the right, first with width $.0008$, then with width $.002$, shortening the last panel to fit.
\end{definition}

\begin{definition}[Outer rule]\label{def:product_outer_rule}
In Lemma~\ref{lem:product_convolutions} replace $K^{*d}$ by $D_d$. On panels below $.23977$ use $52$ Gauss--Legendre nodes. Above it use $104$ nodes, integrating the interpolant of degree at most $103$ of the smooth factor against $1$ or $p$ respectively.
\end{definition}

\begin{lemma}[Analytic bounds on the panels]\label{lem:product_panel_bounds}
On each panel ellipse of parameter $4$, the continued factors have $|D_d|<5\cdot10^{19}$ and $|h_l|,|\Phi_l|<10^9$.
\end{lemma}
\begin{proof}
There are $203$ panels of Definition~\ref{def:product_outer_panels}. We have $|\Im v|\le.001875$ and $\Re v\le.286325$. For $\omega=2\pi|n|$ bound the coefficient times its oscillatory factor by
\[
 e^{.001875\omega}\min(1.16,3200/\omega)^d
\]
by Lemmas~\ref{lem:product_damped_transform} and~\ref{lem:product_transform_nodes}, omitting the quotient at zero. The logarithm is convex on each of the two ranges. Testing $0,3200/1.16,7800\pi$ gives a maximum below $40000$. Multiply by $7801e^{90\cdot.286325}$.

The ellipse extends horizontally past the right endpoint by $.5625$ times the panel width. For an active knot the first width below it is at most $.0008$. A panel of width up to $.002$ farther to the left has at least $.0008$ clearance in the same piece. Thus $\Re(w_j^*-v)\ge-.00045$ on each active branch, and at least $.15-.00045$ for the logarithmic correction. The same bounds hold across any intervening cuts by starting afresh at the right endpoint of each piece. On the straight segments from zero for the power primitives, $|g_l|<120$ by Definition~\ref{def:product_factors}. On the segments from $.15$ for the correction, $|g_l|<4$ and $|\log(t/.15)|<1$. Each segment has length below $.30$. Thus $|A_l|,|B_l|<100$. Lemma~\ref{lem:product_primitives} gives the bound from $\sum_j|\Delta h_l'|\le1765H_l$ and $\sum_j|\Delta h_l|\le2H_l$. The same slope bound controls the linear continuation of $h_l$.
\end{proof}

\begin{lemma}[Error of the outer rule]\label{lem:product_outer_rule}
Before arithmetic rounding the errors of Definition~\ref{def:product_outer_rule} in $I(F)$ and $J(F)$ are each below $5\cdot10^{-11}$.
\end{lemma}
\begin{proof}
On the real axis $|\Phi_l|\le H_l\sqrt{2.787R_0}<H_l$ by Lemma~\ref{lem:product_factors}. Since $\sum_l H_l<80$, the convolution replacement costs at most
\[
 36\cdot174R_0\cdot80^2\cdot3.75\cdot10^{-18}<4.3\cdot10^{-11}
\]
by Lemmas~\ref{lem:fixed_lower_prices} and~\ref{lem:product_damped_transform}. On each ellipse the product of the three smooth factors has modulus at most $5\cdot10^{37}$ by Lemma~\ref{lem:product_panel_bounds}. Its degree $103$ approximation error is at most $E=(8/3)5\cdot10^{37}4^{-104}$ by the Laurent estimate in Lemma~\ref{lem:product_transform_nodes}.

On $[-1,1]$ let $u_j,\omega_j$ be the $104$ nodes and weights. The cardinal polynomials are
\[
 L_j(u)=\omega_j\sum_{k=0}^{103}(k+1/2)P_k(u_j)P_k(u)
\]
by discrete orthogonality. Cauchy--Schwarz and exactness through degree $206$ give $\sum_j|L_j(u)|\le(\sum_{k=0}^{103}(2k+1)P_k(u)^2)^{1/2}\le104$. Hence interpolation costs at most $105E$ pointwise. Below $.23977$ the positive rule is exact through degree $103$ and costs at most $2E$ per unit length. The additional error is at most $36\cdot225\cdot174R_0\cdot105E<2\cdot10^{-17}$.
\end{proof}

\begin{definition}[Grouping of the two sums]\label{def:product_integral_rows}
In Definition~\ref{def:product_outer_rule} group by $l$ with $r\ge l$ and double terms with $r>l$. Denote the resulting fifteen pairs of sums by $I_l,J_l$, including the factor $36$ in $J_l$.
\end{definition}

\begin{lemma}[Finite evaluation]\label{lem:product_integral_rows}
Each of $10^{12}I_l,10^{12}J_l$ lies within $100$ of the respective integer in the proof.
\end{lemma}
\begin{proof}
For Definition~\ref{def:product_integral_rows} use the following sums. On a panel $v=b+hu$ above $.23977$ the weight for $J_l$ at $u_j$ is
\[
 h\sum_{[a,c]}p|_{[a,c]}\int_{(a-b)/h}^{(c-b)/h}L_j(u)\,\mathrm du,
\]
where $[a,c]$ runs over the intersections with the intervals of Definition~\ref{def:fixed_lower_prices}, ignoring endpoints. Use $P_0=1$, $P_1=u$, $(k+1)P_{k+1}=(2k+1)uP_k-kP_{k-1}$ and the primitive $(P_{k+1}-P_{k-1})/(2k+1)$ for $k>0$ in Lemma~\ref{lem:product_outer_rule}. At each node sum $D_d$ from Definition~\ref{def:product_damped_transform} by pairing opposite frequencies. Multiply by the two radial values or the two expressions from Lemma~\ref{lem:product_primitives} and sum with the indicated weights. In order of $l$ the integers for the two sums are
\[
 \begin{array}{r|rr}
 1&554775632006&584069159244\\
 2&-31446319221194&-30240573708958\\
 3&-3891871574301&-3351479469927\\
 4&9881548012509&8469120598494\\
 5&-3775519780611&-3850330504673\\
 6&24815200960312&24595172675386\\
 7&223144228340&218727810907\\
 8&-152945492988&-156719633556\\
 9&-833910343426&-845922599358\\
 10&104856802434&104419451071\\
 11&1315749366551&1343975549821\\
 12&1244072276996&1243983723814\\
 13&557720825105&551915311857\\
 14&952227076258&908669168305\\
 15&1451356121197&1425382327106
 \end{array}
\]
For precision, bracket each Legendre root between consecutive multiples of $10^{-68}$ by sign, checking the full degree of disjoint brackets. Use the weight formula of Lemma~\ref{lem:product_transform_nodes}. Evaluate the recurrence at interval endpoints by rational arithmetic, allowing $k(k+1)/2$ times the root width in $P_k$ by the derivative bound. For powers use twentieth powers to bracket the result. For logarithms reduce by factors of two to $1\le x\le2$ and sum $2\sum_{j=0}^{99}((x-1)/(x+1))^{2j+1}/(2j+1)$ with error below $10^{-95}$. For exponentials reduce to modulus at most one by halving, use degree $100$ with remainder $3/101!$, then square back. For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ with $80$ terms each and the first omitted terms.

More explicitly let $\eta=2^{-144}$. Enclose the weighted forward amplitudes and real and imaginary parts of the phases to error $\eta$. Phase powers may first use $184$ fractional binary places, with accumulated error at most $4\cdot3900\cdot2^{-184}$. Sum products before rounding each component to mesh $\eta$. By Lemma~\ref{lem:product_transform_nodes} the transform error is at most $4\cdot9016\eta+10^{-52}<2\cdot10^{-39}$. Use repeated multiplication with the same mesh for the powers, and sum the inverse products before multiplying by $e^{90v}$. The error in $D_d$ is bounded by
\[
 7801e^{90R_0}(36\cdot1.16^{35}\cdot2.1\cdot10^{-39}+500\eta)<2\cdot10^{-20}.
\]
The remaining weights and radial values can be enclosed within $10^{-50}$ using the brackets above and the series in Lemma~\ref{lem:product_primitives}. Use exact products and sums thereafter. Even with $|D_d|<5\cdot10^{19}$ this last rounding costs below $10^{-17}$ over all nodes. By the cardinal sum in Lemma~\ref{lem:product_outer_rule} the transform errors contribute at most $36\cdot174R_0\cdot104\cdot80^2\cdot2\cdot10^{-20}<2.4\cdot10^{-11}$. These allowances are included in the stated intervals.
\end{proof}

\begin{theorem}[Unrestricted integrals]\label{thm:product_integrals}
The norm satisfies $1.00008488<I(F)<1.00008490$. The prime form satisfies $1.00040984<J(F)<1.00040988$.
\end{theorem}
\begin{proof}
The two columns of Lemma~\ref{lem:product_integral_rows} sum to $1000084889188$ and $1000409859533$. Divide by $10^{12}$ and allow $1500\cdot10^{-12}+5\cdot10^{-11}$ on each side by Lemma~\ref{lem:product_outer_rule}.
\end{proof}

\subsection{Loss from the ordered restrictions}\label{subsec:product_ordered_loss}

\begin{definition}[Small and large parts]\label{def:product_ordered_parts}
In Section~\ref{subsec:product_ordered_loss} and below use $A_i(a)$ for $A(a)$ of Definition~\ref{def:two_list_lengths} in root $i$, $B_i(a)=w_i-A_i(a)$ and $A_{-r}(a)=\sum_{i\ne r}A_i(a)$. Put $T_*(a)=\max(.23977-1.5a,.21479-.5a)$.
\end{definition}

\begin{definition}[Small lengths to exclude]\label{def:product_small_exclusion}
Let $E_0$ consist of the points with $v_r>.21476$ and $A_{-r}(y)+1.5y>\max(v_r,.23977,.21479+y)$ for some $r$ and some $\epsilon\le y<.008$ in Definition~\ref{def:product_ordered_parts}.
\end{definition}

\begin{definition}[Strips of larger lengths]\label{def:product_large_strips}
Take $\delta=.001$ and consecutive endpoints $a,b$ of the list $\delta(8,11,14,17,20,23,26,29,32,35,38,41,44,47,50,53,57)$. Put $q_i(a)=\lceil A_i(a)/\delta\rceil$ and $Q(a)=\sum_i q_i(a)$.
\end{definition}

\begin{definition}[Larger lengths to exclude]\label{def:product_large_exclusion}
Let $E_1$ be the union of $\delta Q(a)>T_*(b)$ in Definition~\ref{def:product_large_strips}. For each strip put $\mathcal J_a=\{q\in\mathbb Z:T_*(b)<\delta q\le T_*(a)\}$, replacing the upper test by $q\le323$ for $a=.008$.
\end{definition}

\begin{definition}[Restricted profile]\label{def:product_restricted_profile}
For Theorem~\ref{thm:product_restricted_ratio} put $E=E_0\cup E_1$ with Definitions~\ref{def:product_small_exclusion} and~\ref{def:product_large_exclusion}. Take $U=F\mathbf1_{E^c}$ with $F$ of Definition~\ref{def:product_unrestricted}.
\end{definition}

\begin{lemma}[Support and first violated restriction]\label{lem:product_restricted_profile}
The support conditions of Lemma~\ref{lem:product_erasure} hold for $U$. On $E_1$ with $w\le R_0$ some $Q(a)$ belongs to $\mathcal J_a$.
\end{lemma}
\begin{proof}
At a nonzero value of Definition~\ref{def:product_restricted_profile} the maximum prime length is at most $.15$. The small-length condition holds by exclusion of $E_0$. For $a\le y\le b$ the complementary condition to $E_1$ gives
\[
 A_{-r}(y)\le\sum_i A_i(a)\le\delta Q(a)\le T_*(b)\le T_*(y).
\]
In particular $A_{-r}(.057)\le.18629<.1869$. This proves both Definition~\ref{def:two_list_condition} and the restriction of Definition~\ref{def:fixed_reflected_mesh}. We have $w\le R_0<s$. The list lengths are bounded in number since $\epsilon=10^{-9}$. Between successive prime lengths the left side minus the right side of the test for $E_0$ increases, so test the prime lengths and the limit at $.008$ from below. On each list these decisions and the rounding in $E_1$ partition the domain into finitely many polyhedra. The boundaries have measure zero by Definition~\ref{def:two_list_measure}, omitting identically constant tests. Thus $U$ is bounded and almost everywhere continuous.

On $E_1$ take the first violating strip. If it is not the first strip, $Q(a)$ is at most the preceding value by monotonicity, so $\delta Q(a)\le T_*(a)$. Always $Q(a)\le R_0/\delta+36<323$. This proves the second assertion.
\end{proof}

\begin{definition}[Loss integral]\label{def:product_loss_integral}
Use $W=TF$ from Definition~\ref{def:product_erasure} and $N=\sum_i(-p(v_i))_+(R_0-v_i)$. For $D\subseteq\{w\le R_0\}$ put $\mathcal L(D)=\int_D(W^2+NF^2)\,\mathrm d\tau^{36}$, restricting all sets to this domain.
\end{definition}

\begin{lemma}[Loss in the difference]\label{lem:product_loss_integral}
We have $N<1.37$ and $J(U)-I(U)\ge J(F)-I(F)-\mathcal L(E_0)-\mathcal L(E_1)$.
\end{lemma}
\begin{proof}
By the proof of Lemma~\ref{lem:fixed_lower_prices} negative entries occur only on the exterior intervals. There $R_0-v_i\le.022715$, so even for $|p|\le1$ each summand in $N$ is at most $.037719$. Multiply by $36$. For $f=F\mathbf1_E$ use self-adjointness from Lemma~\ref{lem:product_erasure} to get
\[
 J(F)-I(F)-J(U)+I(U)=2\langle f,W\rangle-I(f)-J(f).
\]
The first two terms are bounded by $\int_E W^2$ on the domain since $2FW-F^2\le W^2$. By Lemma~\ref{lem:product_root_density}, $|M_i f|^2\le(R_0-v_i)M_i(f^2)$. Thus $-J(f)\le\int_E NF^2$. Apply subadditivity in Definition~\ref{def:product_loss_integral}.
\end{proof}

\begin{definition}[Density of the large part]\label{def:product_rough_density}
For $a\ge\epsilon$ put $\Omega_a(z)=M_a'(z)$ from Lemma~\ref{lem:interval_list_densities}, zero for $z<a$. Denote the analogous density with each prime length at most $.15$ by $\Omega_a^0$. Keep the empty list separate.
\end{definition}

\begin{lemma}[Density bounds]\label{lem:product_rough_density}
We have $\Omega_a(z)=1/z$ on $(a,2a)$ and $.5\le a\Omega_a(z)\le.568$ for $z>2a$.
\end{lemma}
\begin{proof}
For $u=z/a$ put $f(u)=a\Omega_a(au)$. By Definition~\ref{def:product_rough_density} and Lemma~\ref{lem:interval_list_densities}, $uf(u)=1$ for $1<u\le2$ and $(uf(u))'=f(u-1)$ for $u>2$. Hence $uf(u)=1+\log(u-1)$ up to $3$. The lower bound follows by $1/(u-1)\ge.5$ there. The maximum of $1+\log(u-1)-.568u$ occurs at $u=1+1/.568$ and equals $\log(1/.568)-.568<0$. Integrating the derivative identity on successive unit intervals propagates both bounds.
\end{proof}

\begin{definition}[Small strips]\label{def:product_small_strips}
For $[l,h]$ subdivide $[0,.008]$ at each multiple of $.001$ and also at $.0075$. Starting at $\max(l,\epsilon)$, multiply by $1.02$ until reaching $h$, clipping the last endpoint. Denote successive endpoints by $\alpha,\gamma$.
\end{definition}

\begin{definition}[Discounted masses]\label{def:product_discounted_masses}
For Definition~\ref{def:product_small_strips} put $Z(t)=e^{-18t/h}+(1.02/18)\mathbf1_{t\ge l}$, $Z_*=h/18+1.02R_0/18$, $Z_j=\int_0^{R_0}g_j^2 Z$ and $T_j=\int_0^{R_0}g_j^2$.
\end{definition}

\begin{lemma}[Discount on the small part]\label{lem:product_discounted_masses}
Under $e^{-18 B_i(\alpha)/\gamma}\,\mathrm d\tau_i$ the marginal density of $w_i$ is at most $Z$ of Definition~\ref{def:product_discounted_masses}.
\end{lemma}
\begin{proof}
Use the factor law of Lemma~\ref{lem:dense_divisibility_law_of_large_factors} at cutoff $\alpha$. Bound the smooth density by one and omit the cap on prime lengths. By Lemma~\ref{lem:product_rough_density} the positive part of the large sum has density at most $1/\alpha$. Including the empty list gives the bound at $t$
\[
 e^{-18t/\gamma}+\mathbf1_{t\ge\alpha}\int_\alpha^t e^{-18(t-z)/\gamma}\frac{\mathrm dz}{\alpha}
 \le e^{-18t/h}+\mathbf1_{t\ge l}\frac{\gamma}{18\alpha}\le Z(t).
\]
\end{proof}

\begin{definition}[Three sums of masses]\label{def:product_small_sums}
With Definition~\ref{def:product_discounted_masses} put $A_0=\sum_j H_j\sqrt{T_j Z_j^{35}}$, $A_1^*=\sum_j H_j\sqrt{Z_j^{35}}$ and $A_2^*=\sum_j H_j\sqrt{T_j Z_j^{34}}$.
\end{definition}

\begin{lemma}[Charge on one small strip]\label{lem:product_small_sums}
The part of $\mathcal L(E_0)$ with a violation at $\alpha\le y\le\gamma$ is at most the expression below.
\end{lemma}
\begin{proof}
At such a violation $\sum_{i\ne r}B_i(\alpha)\le v_r-A_{-r}(y)<1.5\gamma$. Thus for this $r$ the indicator is at most $e^{27}\prod_{i\ne r}e^{-18B_i(\alpha)/\gamma}$. In this product measure, extend the range of the length integrals to the whole cube after bounding $|h_j|$ by $H_j$. By the triangle inequality in the square norm, Lemma~\ref{lem:product_discounted_masses} bounds the norm of $F$ by $A_0$ of Definition~\ref{def:product_small_sums}.

For the $i$-th term of $W$ we have $|p(v)\Phi_j(v)|\le1.52H_j$. Indeed when $|p|\le1$ use $\sqrt{R_0 T_j}<1$ by Lemma~\ref{lem:product_factors}. Otherwise use $40\cdot.037719<1.52$ by Lemma~\ref{lem:fixed_lower_prices}. If $i=r$ the erased coordinate has mass at most $R_0$ and the remaining $35$ are discounted. Otherwise the erased mass is at most $\int Z\le Z_*$ and $34$ remaining coordinates are discounted. Apply $(\sum W_i)^2\le36\sum W_i^2$ to the summands of $W$ and sum over all $36$ deletions. Using $e^{27}<6\cdot10^{11}$ and $N<1.37$ by Lemma~\ref{lem:product_loss_integral} gives
\[
 6\cdot10^{11}\{1.37\cdot36 A_0^2+1.52^2\cdot36^2(R_0(A_1^*)^2+35 Z_*(A_2^*)^2)\}.
\]
\end{proof}

\begin{lemma}[Total for small lengths]\label{lem:product_small_total}
We have $\mathcal L(E_0)<.000018$.
\end{lemma}
\begin{proof}
For $T_j$ and $\int_l^{R_0}g_j^2$ use the upper rectangles of width $10^{-5}$ from Lemma~\ref{lem:product_factors}, starting at $0$ and $l$ respectively. For the exponential part of $Z_j$ put $r=1000/1001$ and use
\[
 \frac h{18000}\{\sum_{k=0}^{17999}r^k g_j(kh/18000)^2+1001r^{18000}g_j(0)^2\}.
\]
Indeed $e^{-.001}<r$, so decreasing rectangles up to $h$ and the geometric tail beyond $h$ suffice. Bound the values of $g_j$ upwards to multiples of $10^{-12}$ by powers of order twenty. Round $Z_j,T_j$ up to multiples of $10^{-10}$ and the square roots in Definition~\ref{def:product_small_sums} up to multiples of $10^{-25}$. For the nine ranges of Definition~\ref{def:product_small_strips}, multiplying Lemma~\ref{lem:product_small_sums} by the strip counts gives the following upper bounds in units of $10^{-12}$.
\[
 \begin{array}{c|rrrrr}
 \text{Count}&698&36&21&15&12\\
 \text{Bound}&1&1&13&510&13460\\ \hline
 \text{Count}&10&8&4&4&\\
 \text{Bound}&225400&2456200&3686400&11398000&
 \end{array}
\]
The sum is below $18000000$ in these units.
\end{proof}

\subsection{The integral on the larger strips}\label{subsec:product_strip_integral}

\begin{definition}[Smooth majorant]\label{def:product_strip_smooth}
In Section~\ref{subsec:product_strip_integral} fix $[a,b]$ from Definition~\ref{def:product_large_strips}. Let $r(t)$ interpolate $1-\log\min(2,\max(1,t/a))$ linearly on multiples of $\delta$ up to $.320$.
\end{definition}

\begin{definition}[Rough majorant]\label{def:product_strip_rough}
For $l=(q-1)\delta$, $1\le q\le286$, put $c_l=0$ for $l<a$. Otherwise take $c_l=1/l$ for $l<2a$ and $.568/a$ for $l\ge2a$, subtracting $1/(l+\delta)+\log\max(1,(l-a)/.15)/(2a)$ when $l\ge.15$.
\end{definition}

\begin{definition}[Densities on a strip]\label{def:product_strip_measures}
For $0\le t\le.320$ set $m_0(t)=r(t)$ and $m_q(t)=c_l\int_l^{\min(t,l+\delta)}r(t-z)\,\mathrm dz$ for $q,l$ of Definition~\ref{def:product_strip_rough}, taking zero for $t<l$. Use zero outside these ranges.
\end{definition}

\begin{lemma}[Domination of the coordinate law]\label{lem:product_strip_measures}
The marginal of $\tau$ at $q_i(a)=q$ is bounded by $m_q(t)\,\mathrm dt$ in Definition~\ref{def:product_strip_measures}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:dense_divisibility_law_of_large_factors} the residual smooth density is the Dickman function at $t/a$. This function is one up to $t=a$, is $1-\log(t/a)$ to $2a$ and decreases thereafter. Since $a,2a$ are grid points, convexity on the middle range gives the upper bound of Definition~\ref{def:product_strip_smooth}. This proves the assertion at zero large sum.

For $z\le.286$ the large lengths contain at most one prime above $.15$. For $z>.15$ removing that prime gives
\[
 \Omega_a(z)-\Omega_a^0(z)=\frac1z+\int_{.15}^{z-a}\Omega_a(z-u)\frac{\mathrm du}{u},
\]
with empty integrals zero. Indeed for $j$ positions the $j$ choices cancel the factor $j$ in $j!$. On $l<z\le l+\delta$ with $l\ge.15$, Lemma~\ref{lem:product_rough_density} bounds this difference below by the subtraction in Definition~\ref{def:product_strip_rough}. The same lemma bounds the unrestricted density by the initial value there. Thus $c_l\ge\Omega_a^0(z)$ almost everywhere. Integrate against the smooth density at $t-z$. No larger index is needed since $t\le R_0$ on the original domain.
\end{proof}

\begin{definition}[Matrix densities]\label{def:product_strip_matrix}
Write $g,h,\Phi$ for the columns with entries $g_l,h_l,\Phi_l$. Extend $g$ by its formula through $.286$, then constantly to $.320$. Set $K_q=m_qgg^\top$. Let $K_q^{(d)}$ be the coefficient of $Z^q$ in the $d$-fold convolution of $\sum_jK_jZ^j$, taken entry by entry.
\end{definition}

\begin{definition}[Two matrix weights]\label{def:product_strip_weights}
For $0\le v\le R_0$ set $A_{36,q}(v)=1.37\mathbf1_{q\in\mathcal J_a}h(v)h(v)^\top$. Put $C_q(v)=\sum_{q+j\in\mathcal J_a}\int_0^{R_0-v}m_j(t)/(t+.002)\,\mathrm dt$ and $A_{35,q}(v)=36(R_0+.072)p(v)^2 C_q(v)\Phi(v)\Phi(v)^\top$.
\end{definition}

\begin{lemma}[Integral for one strip]\label{lem:product_strip_weights}
The sum over strips of $\sum_{d=35}^{36}\sum_{q=0}^{323}\int_0^{R_0}\operatorname{tr}(A_{d,q}K_q^{(d)})(v)\,\mathrm dv$ bounds $\mathcal L(E_1)$ from above.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:product_restricted_profile} it suffices to sum over the events $Q(a)\in\mathcal J_a$. In Definition~\ref{def:product_loss_integral} bound $N$ by $1.37$. For $W=\sum_i W_i$ use
\[
 W^2\le (w+.072)\sum_i\frac{W_i^2}{w_i+.002},\qquad
 W_i=p(v_i)\sum_l\Phi_l(v_i)\prod_{j\ne i}g_l(w_j).
\]
Here $w+.072\le R_0+.072$. For each of the resulting nonnegative squares use Lemma~\ref{lem:product_strip_measures} in every coordinate. In $W_i^2$ first integrate the erased coordinate, giving $C_q(v)$ of Definition~\ref{def:product_strip_weights} for retained length $v$ and retained index sum $q$. Then expand the squares. By Definition~\ref{def:product_strip_matrix}, the products on the retained coordinates have densities $K_q^{(35)}$, and all $36$ choices give equal integrals. In $F^2$ use all $36$ factors instead. Taking the two traces gives exactly these sums.
\end{proof}

\begin{definition}[Period and damping]\label{def:product_strip_period}
Put $P_0=.14$, $\omega_n=2\pi n/P_0$ and use $\lambda$ in strip order from the list
$(270,230,210,190,180,170,160,145,145,140,135,135,130,130,130,125)$.
\end{definition}

\begin{definition}[Strip transforms]\label{def:product_strip_transforms}
Set $H_{n,j}=\int_0^{.320}e^{-(\lambda+\mathrm i\omega_n)t+(\lambda-20)\delta j}K_j(t)\,\mathrm dt$. For $d=35,36$ let $X_{d,n,q}$ be the coefficient of $Z^q$ in $(\sum_{j=0}^{286}H_{n,j}Z^j)^d$, with powers taken entry by entry.
\end{definition}

\begin{definition}[Positive upper matrices]\label{def:product_strip_upper}
Use $\|M\|_*$ for the sum of singular values. Take real symmetric upper bounds
\[
 B_{d,q}\succeq P_0^{-1}\int_0^{R_0}e^{\lambda v+(20-\lambda)\delta q}A_{d,q}(v)\,\mathrm dv.
\]
\end{definition}

\begin{lemma}[Fourier estimate on a strip]\label{lem:product_strip_period}
For each $d,q$ the integral in Lemma~\ref{lem:product_strip_weights} is at most $\sum_{n\in\mathbb Z}\|B_{d,q}^{1/2}X_{d,n,q}B_{d,q}^{1/2}\|_*$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:product_strip_period}--\ref{def:product_strip_upper} and suppress $d,q$. The convolution density in Definition~\ref{def:product_strip_matrix} is positive semidefinite pointwise, since each integrand is an outer product of the coordinatewise products of real vectors times nonnegative scalar densities. Periodize
\[
 e^{-\lambda v+(\lambda-20)\delta q}K_q^{(d)}(v)
\]
with period $P_0$. Its Fourier coefficients are $X_n/P_0$ by convolution. The entries of the individual damped densities have bounded variation, so the series after convolution converges absolutely. Every additional translate has nonnegative trace against $A(v)$. Thus the required integral is bounded above by $\sum_n\operatorname{tr}(X_n D_n)$, where
\[
 D_n=P_0^{-1}\int_0^{R_0}e^{(\lambda+\mathrm i\omega_n)v+(20-\lambda)\delta q}A(v)\,\mathrm dv.
\]
Cauchy--Schwarz for this integral gives $|u^*D_n v|^2\le(u^*Bu)(v^*Bv)$. Thus $D_n=B^{1/2}V_nB^{1/2}$ with $\|V_n\|\le1$, by restricting to the range of $B$ and extending by zero. Apply the singular value decomposition to $B^{1/2}X_nB^{1/2}$ and bound each diagonal pairing with $V_n$ by one.
\end{proof}

\begin{definition}[Majorant for absolute errors]\label{def:product_strip_mass}
For each $d,q$ use $B=B_{d,q}$ and set $M_{d,q}=\sum_{l,r}\sqrt{B_{ll}B_{rr}}(X_{d,0,q})_{lr}$. Let $M_*$ be the sum over all strips, both $d$ and $0\le q\le323$.
\end{definition}

\begin{lemma}[Comparison by entries]\label{lem:product_strip_mass}
If $|Y_{lr}|\le c(X_{d,0,q})_{lr}$, then $\|B^{1/2}YB^{1/2}\|_*\le cM_{d,q}$.
\end{lemma}
\begin{proof}
The matrix unit in position $(l,r)$ gives the outer product of columns $l,r$ of $B^{1/2}$. Its only possible nonzero singular value is $\sqrt{B_{ll}B_{rr}}$. Sum by the triangle inequality and Definition~\ref{def:product_strip_mass}.
\end{proof}

\begin{definition}[Upper integration panels]\label{def:product_strip_panels}
Cut $[0,R_0]$ at multiples of $.000025$, the endpoints of Definition~\ref{def:fixed_reflected_mesh}, the knots of Definition~\ref{def:product_radial_knots} and their positive translates by $-.15$. For a panel $[u,v]$ denote the four normalized Gauss--Legendre nodes and weights on it by $t_j,\alpha_j$, with $\sum_j\alpha_j=1$.
\end{definition}

\begin{lemma}[An upper matrix on a panel]\label{lem:product_strip_panels}
The panel average of $\Phi\Phi^\top$ is bounded above by $1.01\sum_j\alpha_j\Phi(t_j)\Phi(t_j)^\top+1515\cdot10^{-12}\operatorname{diag}(H_l^2)$.
\end{lemma}
\begin{proof}
For $f_l=g_l m$ we have $|f_l''|\le2.2\cdot10^8$ and $|f_l'''|\le10^{12}$ on both smooth pieces. Indeed the absolute derivative of order $k>0$ of $g_l$ is $\sqrt{a_l}a_l^k p_l\cdots(p_l+k-1)/(1+a_lt)^{p_l+k}$, and on the second piece the derivatives of $m$ of orders $1,2,3$ have absolute values $1/t,1/t^2,2/t^3$. Insert the parameters of Lemma~\ref{lem:product_factors} at the left endpoints. By Lemma~\ref{lem:product_primitives} and Definition~\ref{def:product_strip_panels},
\[
 |\Phi_l^{(4)}|\le(1765\cdot2.2\cdot10^8+2\cdot10^{12})H_l<1.4\cdot10^{13}H_l
\]
on every panel. Interpolate at the four nodes. The remainder in coordinate $l$ is at most $.000025^4\cdot1.4\cdot10^{13}H_l/24<10^{-6}H_l$. For the scalar product with a real vector use $(x+y)^2\le1.01x^2+101y^2$ for the interpolant and remainder. Cauchy--Schwarz on the $15$ remainder terms gives the diagonal correction, and the square of the cubic integrates exactly by the four-node rule.
\end{proof}

\begin{definition}[Choice of the upper matrices]\label{def:product_strip_choice}
On $[u,v]$ of Definition~\ref{def:product_strip_panels} take the exponential in Definition~\ref{def:product_strip_upper} at $v$. In $C_q$ use the value at $u$ with $1/(t+.002)$ replaced by its secants on multiples of $\delta$. Use the rule below for the outer products.
\end{definition}

\begin{lemma}[Evaluation of the upper matrices]\label{lem:product_strip_choice}
Definition~\ref{def:product_strip_choice} gives valid upper matrices using the following panel sums.
\end{lemma}
\begin{proof}
In Definition~\ref{def:product_strip_weights} the scalar $C_q$ decreases and the reciprocal is convex. The price is constant on each open panel. Thus for $d=35$ use the right side of Lemma~\ref{lem:product_strip_panels} for the average of the outer product. For $d=36$ use $\sum_j\alpha_j h(t_j)h(t_j)^\top$ exactly, by linearity of $h$ on the panel. Multiply by the scalar bounds, the panel width and $1/P_0$, then sum.

For the secant integrals put $r_i=r(i\delta)$. In the coordinate $x\in[0,1]$ within a mesh interval use the basis $(1-x)^2,2x(1-x),x^2$. By Definition~\ref{def:product_strip_measures} the coefficients for $m_q$, $q>0$, on the interval starting at $l+i\delta$ are $\delta c_l$ times
\[
 (0,1/2,1)\quad(i=0),\qquad
 ((r_{i-1}+r_i)/2,r_i,(r_i+r_{i+1})/2)\quad(i\ge1).
\]
Indeed differentiate the moving integral and match its endpoint values. For $q=0$ use linear interpolation. Multiply by the linear secant and integrate each resulting power up to the clipped endpoint. Substitution of the sixteen values of $a$ gives $.00310<\delta c_l\le.125$ for $l\ge a$ by Definition~\ref{def:product_strip_rough}. Each nonzero polynomial has coefficients in $[0,1]$ with at least one at least $.001$.

For rational upper matrices enclose each entry of the sum within $10^{-30}$ of a symmetric rational approximation and add $15\cdot10^{-30}$ to each diagonal. The error matrix after this addition is positive semidefinite by diagonal dominance. Keep identically zero matrices zero. Use these $B_{d,q}$ below.
\end{proof}

\begin{definition}[Finite strip transforms]\label{def:product_strip_nodes}
Use $16$ Gauss--Legendre nodes per interval of width $\delta$ in Definition~\ref{def:product_strip_transforms}, dividing each interval below $.008$ into four equal pieces first. For $|n|\le43$ denote the resulting transforms rounded within $10^{-70}$ by $\widehat H_{n,j}$. Denote their coefficient powers by $\widehat X_{d,n,q}$.
\end{definition}

\begin{lemma}[Accuracy of the finite strip transforms]\label{lem:product_strip_nodes}
Entrywise $|\widehat H_{n,j}-H_{n,j}|\le10^{-8}H_{0,j}$ and $|\widehat X_{d,n,q}-X_{d,n,q}|\le10^{-6}X_{d,0,q}$.
\end{lemma}
\begin{proof}
Remove the positive exponential at the center of a panel of half length $h$. On the complex disk of radius $s$ suppose $|g_l|\le G$, $|m_j|\le D$. For $h<s$ Taylor truncation at degree $31$ and positivity of the rule in Definition~\ref{def:product_strip_nodes} bound the error relative to the zero-frequency integral by
\[
 \frac{2G^2D e^{s(270+|\omega_n|)+270h}}{.003^2 c}\frac{(h/s)^{32}}{1-h/s},
\]
where $c$ bounds the average of $m_j$ below. Indeed $g_l>.003$ even at $.286$ by the parameters of Lemma~\ref{lem:product_factors}. Ignore identically zero panels.

From $.008$ onwards take $(h,s,G,D,c)=(.0005,.004,40,81,.001/3)$. The interval of constant extension starts at a mesh point. The disk has $\Re t>0$, and the quadratic basis of Lemma~\ref{lem:product_strip_choice} has sum of absolute values at most $9^2$. Below $.008$ only $j=0$ contributes and $m_0=1$. Take $(.000125,.00060,200,1,1)$, using $\Re t\ge-.000475$. Substitution of $|\omega_n|\le86\pi/.14$ gives less than $10^{-11}$ in both cases. Each nonzero zero-frequency entry exceeds $10^{-51}$ by one panel of length at least $.00025$, the lower average, and $e^{-270\cdot.320}$. Preserve exact zeros. This gives the first claim including rounding.

Use the entrywise convolution of coefficients, truncating after degree $323$ at every multiplication. Since $|H_{n,j}|\le H_{0,j}$, the difference of the powers is bounded by $((1+10^{-8})^{36}-1)X_{d,0,q}$ by expansion. This proves the second claim.
\end{proof}

\begin{lemma}[Decay at positive indices]\label{lem:product_strip_positive_decay}
For $j>0$ and $|n|\ge44$, $|H_{n,j}|\le(1153/|\omega_n|)H_{0,j}$ entrywise.
\end{lemma}
\begin{proof}
By Definition~\ref{def:product_strip_measures} fix $z$ in the integral over the large part, so $.008\le z\le.286$. For an entry $l,k$ consider
\[
 f(t)=e^{-\lambda(t-z)}g_l(t)g_k(t)r(t-z)\quad(z\le t\le.320).
\]
It is decreasing there. On the first $.008$ we have $r=1$ by Definition~\ref{def:product_strip_smooth}. The logarithmic derivatives of $g_l$ on $[.008,.286]$ have absolute value at most $150$. For $b_l\ge0$ use $p_l/t$. For $b_l=-.12$ the absolute value is
\[
 \frac{800}{(1+800t)(1-.12(1+800t)/\sqrt{800})}.
\]
The denominator is concave and its endpoint values give a bound below $140$ for the quotient. The constant extension also obeys the bound. Hence $f(z+u)\ge f(z)e^{-570u}$ for $0\le u\le.008$. Its integral is at least $f(z)(1-e^{-4.56})/570$. The absolute Fourier integral is at most $2f(z)/|\omega_n|$ by variation including the endpoints. Divide, then integrate in $z$ with the remaining positive factors from Definition~\ref{def:product_strip_transforms}.
\end{proof}

\begin{lemma}[Decay at the empty index]\label{lem:product_strip_empty_decay}
Entrywise $|H_{n,0}|/H_{0,0}\le.55$ for $44\le|n|\le220$ and at most $.37\cdot220/|n|$ thereafter.
\end{lemma}
\begin{proof}
Use $16$ Gauss--Legendre nodes on every interval of width $.0005$. With $m_0=r$ all cuts are endpoints. In the disk of radius $.0008$ about each midpoint, $\Re t\ge-.00055$, $|g_l|<200$ and $|r|\le2$ for the piece in question. As in Lemma~\ref{lem:product_strip_nodes}, the absolute error through $n=220$ is bounded by
\[
 .320\cdot 2\cdot200^2\cdot2e^{.0008(270+440\pi/.14)}\frac{(5/16)^{32}}{1-5/16}<2\cdot10^{-8}.
\]
For each strip and $1\le l\le k\le15$ sum $\omega e^{-\lambda t}g_l(t)g_k(t)r(t)$ at nodes $t$ with integration weights $\omega$. Denote the sum by $S_0$ and the corresponding sums after multiplication by $e^{-\mathrm i\omega_n t}$ by $S_n$. Taking the minimum or maxima over these pairs and the indicated positive frequencies gives
\[
 \min S_0>.09,\qquad \max_{44\le n\le220}\frac{|S_n|}{S_0}<.532,\qquad
 \max\frac{2g_l(0)g_k(0)}{\omega_{220}S_0}<.357.
\]
Use the brackets of Lemma~\ref{lem:product_integral_rows} to absolute error $10^{-12}$ in the sums. The last test and the variation of the decreasing amplitude, including both endpoints, prove the assertion for $|n|>220$. Negative frequencies follow by conjugation.
\end{proof}

\begin{lemma}[Total frequency tail]\label{lem:product_strip_tail}
If $M_*<.02$ then the total contribution of $|n|\ge44$ in Lemma~\ref{lem:product_strip_period} is below $.00000021$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:product_strip_positive_decay} and~\ref{lem:product_strip_empty_decay} each individual transform is bounded entrywise by its zero-frequency value times $.6$ up to $220$, then times $.4\cdot220/|n|$. Each coefficient is a sum of products of at least $35$ entries. Use $34$ of these savings and Lemma~\ref{lem:product_strip_mass}, integrating the decreasing power beyond $220$. The sum is at most
\[
 2M_* (177\cdot.6^{34}+220\cdot.4^{34}/33)<.00000021.
\]
\end{proof}

\begin{definition}[Polynomial for the singular values]\label{def:product_strip_polynomial}
For $X=\widehat X_{d,n,q}$ and $B=B_{d,q}$ put $R_*=X^*BXB$, $s_*=\operatorname{tr}R_*$ and $f(t)=\det(tI-R_*)$. For $u\ge0$ let $V(u)$ count sign changes in $(f^{(k)}(u))_{k=0}^{15}$ after zeros are deleted.
\end{definition}

\begin{lemma}[Rational singular value bound]\label{lem:product_strip_polynomial}
The upper bound below for $\|B^{1/2}XB^{1/2}\|_*$ has relative excess at most $15/65536$ when $s_*>0$.
\end{lemma}
\begin{proof}
By $\det(I+AB)=\det(I+BA)$ the roots in Definition~\ref{def:product_strip_polynomial} are the squared singular values, including zeros. Thus $s_*=0$ gives zero norm. Since $f(t+u)$ has only real roots, Descartes' rule counts its positive roots exactly. Indeed applying the rule at both signs bounds the two counts by numbers whose sum is at most the degree after removing powers of $t$, so equality holds. Thus $V(u)$ counts the roots above $u$ with multiplicity. All are at most $s_*$. For $1\le i\le15$ take the least integer $0\le j_i\le65536$ with $V(s_*j_i^2/2^{32})<i$. The $i$-th largest singular value is therefore rounded up with error at most $\sqrt{s_*}/65536$. Summing gives
\[
 \|B^{1/2}XB^{1/2}\|_*\le\frac{\sqrt{s_*}}{65536}\sum_{i=1}^{15}j_i
 \le\|B^{1/2}XB^{1/2}\|_*+\frac{15\sqrt{s_*}}{65536}.
\]
The sum of singular values is at least $\sqrt{s_*}$, giving the stated relative bound.
\end{proof}

\begin{lemma}[Finite sums on the strips]\label{lem:product_strip_totals}
We have $M_*<.02$. Summed over the strips, $d,q$ and $|n|\le43$, the norms with $\widehat X_{d,n,q}$ total less than $.0002075$.
\end{lemma}
\begin{proof}
For each strip use Lemma~\ref{lem:product_strip_choice} for $B$. Compute the coefficients in Definition~\ref{def:product_strip_nodes} by the following finite sums. For each $l,r,n$ start at $Y_{1,j}=(\widehat H_{n,j})_{lr}$, zero above $286$. For $u+v=2,4,8,16,32,34,35,36$ use
\[
 Y_{u+v,q}=\sum_{j=0}^qY_{u,j}Y_{v,q-j},\qquad 0\le q\le323,
\]
using equal halves through $32$, then $32+2,34+1,35+1$. Use rational real and imaginary parts with exact sums and products. To enclose the inputs use the recurrences of Lemma~\ref{lem:product_integral_rows} with root brackets of width $10^{-110}$, $160$ terms for the logarithm, arctangent and exponential, and $240$ terms for the correction of Lemma~\ref{lem:product_primitives}. Bracket real powers by twentieth powers within $10^{-105}$. For the exponential square back at most $14$ times after reduction to modulus at most one. These give the indicated input precisions by interval substitution.

At $n=0$ sum $\sqrt{B_{ll}B_{rr}}Y_{d,q}$ over both indices, both powers, $q$ and the strips. Rounding square roots upwards to $30$ significant decimal digits gives a sum below $.0151$. Divide by $1-10^{-6}$ by Lemma~\ref{lem:product_strip_nodes} to bound Definition~\ref{def:product_strip_mass}.

For the second sum form $R_*$ of Definition~\ref{def:product_strip_polynomial} from the entries $Y_{d,q}$. Use $c_0=1$ and
\[
 c_k=-\frac1k\sum_{j=1}^kc_{k-j}\operatorname{tr}(R_*^j),\qquad f(t)=\sum_{k=0}^{15}c_kt^{15-k}
\]
by the logarithmic derivative of the determinant. Use exact signs in Lemma~\ref{lem:product_strip_polynomial}, bisecting the integer range for each $i$. Round $\sqrt{s_*}$ upwards as above. Sum over $d=35,36$, $0\le q\le323$ and $0\le n\le43$ with multiplicity two for $n>0$. The upper bounds in units of $10^{-6}$ are
\[
 \begin{array}{c|rrrrrrrr}
 1000a&8&11&14&17&20&23&26&29\\
 \text{Bound}&58&19.5&12&16&15.5&19&5&8.5\\ \hline
 1000a&32&35&38&41&44&47&50&53\\
 \text{Bound}&4.5&8&4.5&8.5&5&9&5&9.5
 \end{array}
\]
Each comparison is strict. Adding the two rows of bounds gives $207.5$.
\end{proof}

\begin{theorem}[Loss on the larger strips]\label{thm:product_strip_loss}
We have $\mathcal L(E_1)<.000210$.
\end{theorem}
\begin{proof}
Use Lemmas~\ref{lem:product_strip_weights} and~\ref{lem:product_strip_period}. At each of the $87$ retained frequencies, Lemmas~\ref{lem:product_strip_nodes} and~\ref{lem:product_strip_mass} give an error at most $10^{-6}M_*$. Thus Lemmas~\ref{lem:product_strip_totals} and~\ref{lem:product_strip_tail} give
\[
 \mathcal L(E_1)<.0002075+87\cdot10^{-6}\cdot.02+.00000021<.000210.
\]
\end{proof}

\begin{lemma}[Difference for the restricted profile]\label{lem:product_restricted_difference}
The profile of Definition~\ref{def:product_restricted_profile} satisfies $0<I(U)<1.00008490$ and $J(U)-I(U)>.00009694$.
\end{lemma}
\begin{proof}
Combine Lemma~\ref{lem:product_loss_integral}, Theorem~\ref{thm:product_integrals}, Lemma~\ref{lem:product_small_total} and Theorem~\ref{thm:product_strip_loss} to obtain
\[
 J(U)-I(U)>1.00040984-1.00008490-.000018-.000210=.00009694.
\]
If $I(U)=0$ then $U=0$ almost everywhere, hence $J(U)=0$ by Fubini's theorem, a contradiction. Restriction gives $I(U)\le I(F)<1.00008490$.
\end{proof}

\begin{lemma}[Prime score for the restricted profile]\label{lem:product_restricted_score}
The comparison value of Theorem~\ref{thm:reflected_comparison} for the parameters of Lemma~\ref{lem:fixed_block_parameters} exceeds $1.000096$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:product_restricted_profile} and~\ref{lem:product_restricted_difference}, $U$ has positive norm and satisfies all the profile conditions of Lemma~\ref{lem:product_erasure}. In the notation of Definition~\ref{def:two_list_partition} we have
\[
 \begin{aligned}
 d_0+\sum_l c_l d_l&\ge d_0+\sum_l p|_l d_l=\frac{J(U)}{I(U)}\\
 &>1+\frac{.00009694}{1.00008490}>1.000096.
 \end{aligned}
\]
Here we used Lemma~\ref{lem:fixed_lower_prices} for the first inequality and Lemma~\ref{lem:product_erasure} for the equality.
\end{proof}

\begin{theorem}[Loss and budget for the restricted profile]\label{thm:product_restricted_ratio}
For every fixed admissible $36$-tuple, the restricted profile gives $P>1.000096$, $B>.000096$ and $L/B<.9982$.
\end{theorem}
\begin{proof}
Let $p_*$ be the comparison value in Lemma~\ref{lem:product_restricted_score}. By Theorem~\ref{thm:reflected_comparison}, $P\ge p_*$. Since $c_l\le1$ and $d_l\ge0$, Definition~\ref{def:two_list_score} gives $G\ge p_*$ and $B=G-1>.000096$. By Lemma~\ref{lem:two_list_budget} and Theorem~\ref{thm:reflected_ratio},
\[
 \frac LB=1-\frac{P-1}{B}<1-\frac{.000096}{.052}<.9982.
\]
Theorem~\ref{thm:reflected_ratio} therefore gives infinitely many translates containing at least two primes.
\end{proof}

\subsection{A smaller charge for the restricted product profile}\label{subsec:rc_product}

\begin{definition}[Charges on the two excluded sets]\label{def:rc_sets}
In Section~\ref{subsec:rc_product} use $F,U,E_0,E_1$ of Definition~\ref{def:product_restricted_profile} and $W,N$ of Definition~\ref{def:product_loss_integral}. Restrict integrals to $w\le R_0$ and put
\[
 D_0:=\int_{E_0}(2|FW|+.37F^2)\,\d\tau^{36},\qquad
 D_1:=\int_{E_1}(W^2+1.37F^2)\,\d\tau^{36}.
\]
\end{definition}

\begin{lemma}[Separate bounds for the change of the quadratic form]\label{lem:rc_charge}
We have $J(U)-I(U)\ge J(F)-I(F)-D_0-.995D_1$.
\end{lemma}
\begin{proof}
Put $E:=E_0\cup E_1$ and $f:=F\mathbf1_E$. By Lemma~\ref{lem:product_loss_integral} and its proof,
\[
\begin{aligned}
 J(F)-I(F)-J(U)+I(U)
 &=2\langle f,W\rangle-I(f)-J(f)\\
 &\le\int_E(2FW+(N-1)F^2)\,\d\tau^{36},
\end{aligned}
\]
where the first step follows from self-adjointness and the second follows from Cauchy--Schwarz on each negative marginal. By Lemma~\ref{lem:fixed_lower_prices}, $N\le36(.037719)=1.357884$. In fact for negative prices of magnitude at most one use $R_0-v_i\le.022715$ on the exterior. On $E_0$ use the first integrand of Definition~\ref{def:rc_sets}. On $E_1\setminus E_0$ use $2FW\le.995W^2+F^2/.995$ and $.357884+1/.995<.995(1.37)$. Both majorants are nonnegative.
\end{proof}

\begin{definition}[Geometric intervals for the small lengths]\label{def:rc_lengths}
Use consecutive endpoints $l,h$ from $10^{-3}(0,2,4,5,6,7,7.5,8)$. Starting at $\max(l,\epsilon)$ multiply by $1.1$, clipping at $h$. Write $\alpha,\gamma$ for successive points. On $[l,R_0]$ set $b_h(t):=1$ for $t\le h$ and $b_h(t):=\max(.568,h/t)$ for $t>h$.
\end{definition}

\begin{definition}[Discounted integrals]\label{def:rc_discount}
For a nonnegative decreasing $g$ on $[0,R_0]$ put
\[
 Z(g):=\int_0^{R_0}e^{-16t/h}g(t)\,\d t+
 c\int_l^{R_0}b_h(t)g(t)\,\d t .
\]
Here $c:=\min(1.1,h/\max(l,\epsilon))/16$. Use $Z_j:=Z(g_j^2)$ and $Z_*:=Z(1)$ with the factors of Definition~\ref{def:product_factors}.
\end{definition}

\begin{lemma}[One discounted coordinate]\label{lem:rc_discount}
For $g$ of Definition~\ref{def:rc_discount} and each $i$,
\[
 \int e^{-16B_i(\alpha)/\gamma}g(w_i)\,\d\tau_i\le Z(g).
\]
\end{lemma}
\begin{proof}
Use the factor law of Lemma~\ref{lem:dense_divisibility_law_of_large_factors} at $\alpha$, omitting the upper cap on individual primes. The residual smooth density is at most one. For an empty list the integral is at most the first term of $Z(g)$ since $\gamma\le h$. For a positive rough sum $z$ first integrate over the residual length $u$. Replacing $g(z+u)$ by $g(z)$ bounds this contribution by
\[
 \frac{\gamma}{16}\int_\alpha^{R_0}\Omega_\alpha(z)g(z)\,\d z .
\]
For $z\le h$ use $\alpha\Omega_\alpha(z)\le1$. For $z>h$ use $\alpha/z\le h/z$ below $2\alpha$ and $.568$ thereafter by Lemma~\ref{lem:product_rough_density}. Hence $\alpha\Omega_\alpha(z)\le b_h(z)$ throughout. Extend the lower endpoint to $l$ and use $\gamma/(16\alpha)\le c$.
\end{proof}

\begin{definition}[Two norm bounds]\label{def:rc_norms}
Use $T_j$ of Definition~\ref{def:product_discounted_masses} and $Z_j,Z_*$ of Definition~\ref{def:rc_discount}. Put
\[
\begin{aligned}
 K&:=\sum_j H_j\sqrt{T_jZ_j^{35}},\\
 V&:=1.52(\sqrt{R_0}\sum_j H_j\sqrt{Z_j^{35}}
       +35\sqrt{Z_*}\sum_j H_j\sqrt{T_j Z_j^{34}}).
\end{aligned}
\]
\end{definition}

\begin{lemma}[The mixed integral on one small interval]\label{lem:rc_one}
For a fixed $[\alpha,\gamma]$ the contribution to $D_0$ from violations there is at most $36e^{24}(2KV+.37K^2)$.
\end{lemma}
\begin{proof}
Fix the exceptional root $r$ in Definition~\ref{def:product_small_exclusion}. The violating event requires $\sum_{i\ne r}B_i(\alpha)<1.5\gamma$ by monotonicity of the large sum. Thus its indicator is at most $e^{24}\prod_{i\ne r}e^{-16B_i(\alpha)/\gamma}$. Use these last $35$ weights on the product measure, restricting to $w\le R_0$ for the norms.

The triangle inequality and Lemma~\ref{lem:rc_discount} give $\|F\|_2\le K$ by extending the integrals of the nonnegative squared products to the cube. For the summand of $W$ erasing coordinate $i$ use $|p(v_i)\Phi_j(v_i)|\le1.52H_j$ as in Lemma~\ref{lem:product_small_sums}. If $i=r$ its squared product integral after dropping that coefficient is at most $R_0 Z_j^{35}$. Otherwise it is at most $Z_*T_jZ_j^{34}$, since the erased coordinate still carries the discount and $r$ is retained. Thus $\|W\|_2\le V$ by the triangle inequality. Cauchy--Schwarz gives $\int |FW|\le KV$ in this measure. Sum over $36$ choices of $r$.
\end{proof}

\begin{lemma}[Charge for small lengths]\label{lem:rc_small}
We have $D_0<.000000063$.
\end{lemma}
\begin{proof}
For $T_j$ and the second integral in $Z(g)$ take upper rectangles of width $10^{-5}$ beginning at $0$ and $l$ respectively. All integrands decrease. Put $u_0:=1$ and $u_{i+1}:=10^{-18}\lceil10^{18}(1000/1001)u_i\rceil$. Use the upper bound
\[
 \frac h{16000}(\sum_{i=0}^{15999}u_i g(ih/16000)+1001u_{16000}g(0))
\]
for the first integral. Indeed $e^{-.001}<1000/1001$ gives the rectangle bound through $h$ and the geometric tail beyond it. For $Z_*$ one can instead use $h/16$ for this integral.

Round $b_h$ up to multiples of $10^{-18}$ and $g_j$ up to multiples of $10^{-10}$ before squaring. At $t$ the latter uses the least nonnegative integer $m$ with
\[
 m^{20}(1+a_j t)^{20p_j}\ge 10^{200}a_j^{10},
\]
giving $10^{-10}m+b_j$. Round $T_j,Z_j,Z_*$ upwards to multiples of $10^{-10}$ and each square root in Definition~\ref{def:rc_norms} upwards to multiples of $10^{-25}$. Use $e^{24}<26500000000$ by summing through degree $120$ and adding $5/4$ times the next term.

For each $l,h$ the count is the least $n$ with $1.1^n\max(l,\epsilon)\ge h$. Substitution into Lemma~\ref{lem:rc_one} gives the counts and upper bounds for the corresponding sums in units of $10^{-12}$.
\[
\begin{array}{c|rrrrrrr}
 10^3 h&2&4&5&6&7&7.5&8\\ \hline
 n&153&8&3&2&2&1&1\\
 \text{Bound}&1&4&22&438&8097&12256&42096
\end{array}
\]
Their sum is $62914<63000$.
\end{proof}

\begin{lemma}[Error for the retained frequencies]\label{lem:rc_nodes}
For $|n|\le43$ we have entrywise
$|\widehat X_{d,n,q}-X_{d,n,q}|\le10^{-9}X_{d,0,q}$.
\end{lemma}
\begin{proof}
Retain the panel estimates in the proof of Lemma~\ref{lem:product_strip_nodes}. Its two relative bounds, in the order there, are below $9.49\cdot10^{-12}$ and $6.90\cdot10^{-12}$. To check these substitute $22/7$ for $\pi$, and for the exponential of argument $u<9$ sum through degree $50$ and add $2u^{51}/51!$. Each nonzero entry at zero frequency exceeds $10^{-51}$ by that proof, and identically zero entries stay zero. Thus rounding within $10^{-70}$ gives $|\widehat H_{n,j}-H_{n,j}|\le2\cdot10^{-11}H_{0,j}$. Expand each coefficient of the $d$-th power using $|H_{n,j}|\le H_{0,j}$. The relative majorant is $(1+2\cdot10^{-11})^{36}-1<10^{-9}$.
\end{proof}

\begin{lemma}[Charge for larger lengths]\label{lem:rc_large}
We have $D_1<.000207508$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:product_strip_weights} majorizes $D_1$ itself, since its $36$-variable weight already uses $1.37$ everywhere. In Lemma~\ref{lem:product_strip_period} use Lemma~\ref{lem:product_strip_totals} for the finite sum. The error there is at most $87\cdot10^{-9}M_*$ by Lemmas~\ref{lem:rc_nodes} and~\ref{lem:product_strip_mass}.

For positive frequencies $44,45,46$, $47$ through $220$, and above $220$, take the respective entrywise factors
\[
 .585,\quad .573,\quad .56,\quad .55,\quad .37\cdot220/n
\]
relative to zero frequency. These follow from Lemmas~\ref{lem:product_strip_positive_decay} and~\ref{lem:product_strip_empty_decay} with $\pi>3.14$. Each monomial uses at least $35$ factors. By Lemma~\ref{lem:product_strip_mass} and conjugation the whole tail is bounded by
\[
 2M_*(.585^{35}+.573^{35}+.56^{35}+174(.55)^{35}
       +220(.37)^{35}/34)<6.18\cdot10^{-9}.
\]
Here the sum beyond $220$ uses the decreasing integral and $M_*<.02$. Adding $.0002075$, $87\cdot10^{-9}(.02)$ and $6.18\cdot10^{-9}$ proves the claim.
\end{proof}

\begin{lemma}[Difference after both exclusions]\label{lem:rc_difference}
For the restricted product profile $0<I(U)<1.000084890738$ and $J(U)-I(U)>.000118433785$.
\end{lemma}
\begin{proof}
In Theorem~\ref{thm:product_integrals} retain the integer sums of Lemma~\ref{lem:product_integral_rows} and the error of Lemma~\ref{lem:product_outer_rule}. The errors in units of $10^{-12}$ total less than $15\cdot100+50=1550$ per sum. Thus $I(F)<1.000084890738$ and $J(F)>1.000409857983$. We obtain
\[
\begin{aligned}
 J(U)-I(U)&\ge J(F)-I(F)-D_0-.995D_1\\
 &>.000324967245-D_0-.995D_1\\
 &>.000324967245-.000000063-.995(.000207508)\\
 &=.000118433785 ,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:rc_charge}, the second follows from the two integral bounds, the third follows from Lemmas~\ref{lem:rc_small} and~\ref{lem:rc_large}, and the fourth is exact subtraction. Restriction gives $I(U)\le I(F)$, and a zero norm would give $J(U)=0$ by Fubini's theorem.
\end{proof}

\begin{theorem}[Ratio with separate charges for the two exclusions]\label{thm:rc_ratio}
For every fixed admissible $36$-tuple the profile of Definition~\ref{def:product_restricted_profile} gives
\[
 P>1.000118423,\qquad B>.000118423,\qquad L/B<.997688 .
\]
\end{theorem}
\begin{proof}
The support check is Lemma~\ref{lem:product_restricted_profile}. We have
\[
\begin{aligned}
 P&\ge J(U)/I(U)\\
  &>1+.000118433785/1.000084890738\\
  &>1.000118423 ,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:product_erasure}, the second follows from Lemma~\ref{lem:rc_difference}, and the third follows by multiplication. Since $p(v)\le1$, the same marginal identity gives $G\ge J(U)/I(U)$. In the proof of Lemma~\ref{lem:two_list_budget} use $\log36<3.58352$, since $\sum_{j=0}^{20}3.58352^j/j!>36$. Thus $B=G-1$ lies between $.000118423$ and $.2852(36/35)3.58352-1<.05122048$. The identity of Theorem~\ref{thm:reflected_ratio} gives
\[
 L/B=1-(P-1)/B<1-.000118423/.05122048<.997688 ,
\]
where the first inequality uses the bounds for $P,B$ and the second follows by cross multiplication with positive margin $.00000000125024$.
\end{proof}

\subsection{Signed integration and the budget of the restricted profile}\label{subsec:az_profile}

\begin{definition}[The form with unit prices]\label{def:az_unit}
In Section~\ref{subsec:az_profile} use the domain and operators of Definition~\ref{def:product_erasure}. Extend functions by zero beyond $w=R_0$. For square integrable real $V$ put
\[
 \Gamma(V):=\sum_{i=1}^{36}\int(M_i V)^2\,\d\tau^{35},\qquad
 D(V):=1.05122048 I(V)-\Gamma(V).
\]
\end{definition}

\begin{lemma}[Budget after a restriction]\label{lem:az_budget}
The form $D$ is positive semidefinite. For $f:=F-U$ with $U$ of Definition~\ref{def:product_restricted_profile} we have
\[
 \sqrt{D(U)}\ge\sqrt{D(F)}-\sqrt{1.05122048 I(f)}.
\]
For $I(U)>0$ the budget is $B=\Gamma(U)/I(U)-1$.
\end{lemma}
\begin{proof}
For fixed retained coordinates put $a_i:=R_0-v_i$. When $a_i>0$ the marginal density in Lemma~\ref{lem:product_root_density} is bounded by one. Therefore the integral of $1/(a_i+35w_i)$ up to $a_i$ against $\tau_i$ is at most $(\log36)/35$. Cauchy--Schwarz bounds $(M_i V)^2$ by this constant times $M_i((a_i+35w_i)V^2)$. For $a_i\le0$ the marginal is zero. Integrate and sum over $i$. Since $\sum_i(a_i+35w_i)=36R_0$ on the domain, the multiplier of $I(V)$ is at most $36R_0(\log36)/35<1.05122048$, using $\log36<3.58352$ as in Theorem~\ref{thm:rc_ratio}. Thus $\sqrt D$ is a seminorm. Apply the triangle inequality to $F=U+f$ and use $D(f)\le1.05122048 I(f)$. The marginal scaling of Lemma~\ref{lem:product_erasure} with every price set to one gives $G=\Gamma(U)/I(U)$.
\end{proof}

\begin{lemma}[Evaluation at unit prices]\label{lem:az_unit}
For the unrestricted function of Definition~\ref{def:product_unrestricted},
$\Gamma(F)<1.02283474$.
\end{lemma}
\begin{proof}
In the second sum of Lemma~\ref{lem:product_convolutions} replace $p$ by one. The proof there now gives $\Gamma(F)$. Retain Definition~\ref{def:product_outer_rule}. Above $.23977$ the integral of the interpolant is the ordinary $104$-point Gauss--Legendre sum since its degree is at most $103$. The error in Lemma~\ref{lem:product_outer_rule} remains below $5\cdot10^{-11}$ since the price bound there still holds.

For each outer node $v$ of weight $\omega$ and $l\le r$ sum
\[
 36(2-\mathbf1_{l=r})\omega\Phi_l(v)\Phi_r(v)e^{90v}
 \{(H_0^*)^{35}+2\sum_{n=1}^{3900}\Re((H_n^*)^{35}e^{2\pi\mathrm i nv})\}
\]
using the forward rule of Definition~\ref{def:product_transform_nodes} for the pair $l,r$. Grouping by $l$, the sums in units $10^{-12}$ are within $100$ of the following integers in row order.
\[
\begin{array}{rrr}
594644561726&-31880632583111&-3792218623738\\
9495113502971&-3904142453164&25520807911380\\
231751911485&-136988627533&-850289478299\\
107135121780&1447273785061&1264473611114\\
555668034084&890111758784&1480126298388
\end{array}
\]
For these evaluations take the primitives of Lemma~\ref{lem:product_primitives} and the rational enclosures in the proof of Lemma~\ref{lem:product_integral_rows}. Use the ordinary node weights on both sides of $.23977$. The integer sum is $1022834730928$. Adding $1500+50$ in the same units gives the claim.
\end{proof}

\begin{definition}[Two integrals on the large strips]\label{def:az_large}
For $E_1,W$ of Definition~\ref{def:rc_sets} put
\[
 T_{35}:=\int_{E_1}W^2\,\d\tau^{36},\qquad
 T_{36}:=1.37\int_{E_1}F^2\,\d\tau^{36}.
\]
Use the strips, densities and transforms of Definitions~\ref{def:product_large_strips}, \ref{def:product_strip_measures} and~\ref{def:product_strip_transforms}.
\end{definition}

\begin{definition}[Constant upper weights]\label{def:az_weights}
Put $i(v):=\lfloor1000(R_0-v)\rfloor$. On $0\le i\le285$ put
\[
 C_{iq}:=\sum_{0\le j\le286,\ q+j\in\mathcal J_a}
 \int_0^{(i+1)\delta}m_j(t)S(t)\,\d t ,
\]
where $S$ interpolates $1/(t+.002)$ linearly on multiples of $\delta=.001$.
\end{definition}

\begin{definition}[Scalar factors]\label{def:az_scalar}
Use $V_{35}:=\Phi$, $V_{36}:=h$ of Definition~\ref{def:product_strip_matrix}. Set
\[
 c_{35,q}(v):=36(R_0+.072)p(v)^2 C_{i(v),q},\qquad
 c_{36,q}(v):=1.37\mathbf1_{q\in\mathcal J_a}.
\]
Put $z_q(v):=e^{\lambda v+(20-\lambda)\delta q}/P_0$ with Definition~\ref{def:product_strip_period}.
\end{definition}

\begin{definition}[Signed sums]\label{def:az_signed}
For one strip and a family of matrices $X$ write
\[
 S_{d,n}(X):=\sum_{q=0}^{323}\int_0^{R_0}
 z_q(v)c_{d,q}(v)e^{\mathrm i\omega_n v}
 V_d(v)^\top X_{d,n,q}V_d(v)\,\d v .
\]
Let $\Sigma$ denote summation over the sixteen strips.
\end{definition}

\begin{lemma}[Signed Fourier comparison]\label{lem:az_signed}
For $d=35,36$ we have
\[
 T_d\le\Sigma(S_{d,0}(X)+2\sum_{n\ge1}\Re S_{d,n}(X)).
\]
\end{lemma}
\begin{proof}
The two estimates in Lemma~\ref{lem:product_strip_weights} bound $T_{35}$ and $T_{36}$ of Definition~\ref{def:az_large} separately. For $d=35$ the upper integration endpoint in Definition~\ref{def:az_weights} is at least $R_0-v$ and the secants majorize the reciprocal. This increases the weight on a nonnegative square. For $d=36$ the weight already includes $1.37$.

For each $q$ use the periodization in the proof of Lemma~\ref{lem:product_strip_period}. Each translate is positive semidefinite pointwise. Its pairing with the real outer product $c_{d,q}V_d V_d^\top$ is nonnegative. The zero translate contributes the required integral. Integration of the full absolutely convergent series gives Definition~\ref{def:az_signed} summed over all frequencies. Pair the opposite frequencies by conjugation.
\end{proof}

\begin{definition}[Outer integration rule]\label{def:az_rule}
Cut $[0,R_0]$ at multiples of $.0005$, at $R_0-i\delta$ for $0\le i\le285$, at all endpoints of Definition~\ref{def:fixed_lower_prices}, at all radial knots and at their positive translates by $-.15$. Use $32$ Gauss--Legendre nodes on each panel below $.23977$ and $14$ above. Write $\widehat S$ for $S$ with this outer rule and $\widehat X$ for the powers from Definition~\ref{def:product_strip_nodes}, using exact quadrature values before rounding.
\end{definition}

\begin{definition}[Two absolute majorants]\label{def:az_majorants}
Let $A_d(X),B_d(X)$ denote $\Sigma S_{d,0}(X)$ after replacing each $V_{d,l}V_{d,r}$ respectively by
\[
 (H_r V_{d,l}^2/H_l+H_l V_{d,r}^2/H_r)/2,\qquad H_lH_r .
\]
Use hats for the same replacements in $\Sigma\widehat S_{d,0}$.
\end{definition}

\begin{lemma}[Error of the outer integration]\label{lem:az_outer}
For $|n|\le43$, the absolute error from the outer rule in $\Sigma S_{d,n}(\widehat X)$ is at most $10^{-31}\widehat B_d(\widehat X)$. The same error bound holds for $A_d(\widehat X)$.
\end{lemma}
\begin{proof}
On each open panel the scalar $c_{d,q}$ is constant. The panel widths below and above $.23977$ are at most $.0005$ and $.000025$, respectively. Take ellipse parameters $5$ and $64$ as in the Laurent estimate of Lemma~\ref{lem:product_transform_nodes}. The real extensions past either endpoint are at most $.0004$ and the imaginary parts at most $.0006$ in magnitude. As in Lemma~\ref{lem:product_panel_bounds}, the active primitives have modulus below $100$ since their arguments have real part at least $-.0004$ and at least $.15-.0004$ for the logarithmic correction. The bounds on the changes of slope and the two endpoint jumps give $|V_{d,l}|<180000H_l$ there. The bound for the linear pieces of $h_l$ follows directly from their slopes.

The exponential with frequency divided in modulus by the minimum of $z_q$ on the panel is bounded by $e^{270(.0009)+1930(.0006)}<5$, including $z_q$ in the numerator. With $(r,m)=(5,32),(64,14)$ the relative error coefficient against the constant product $H_lH_r$ is bounded by
\[
 4\cdot5\cdot180000^2 r^{-2m}/(1-1/r)<10^{-31}.
\]
Indeed the rule has positive weights, is exact through degree $2m-1$, and the sum of its weights times $z_q$ bounds the panel length times the minimum from below. Apply the same argument to the scaled squares. Sum using $|\widehat X_{d,n,q}|\le\widehat X_{d,0,q}$ entrywise by positivity of the inner quadrature.
\end{proof}

\begin{lemma}[Finite sums with their signs]\label{lem:az_finite}
Put $Y_d:=\widehat S_{d,0}(\widehat X)+2\sum_{n=1}^{43}\Re\widehat S_{d,n}(\widehat X)$ on each strip. Then
\[
 \Sigma Y_{35}<.000142670,\qquad \Sigma Y_{36}<.000033708 .
\]
Both $\widehat A_d(\widehat X)<.019$ and $\widehat B_d(\widehat X)<3765$ hold.
\end{lemma}
\begin{proof}
Use the polynomial coefficients of $m_j$ in Lemma~\ref{lem:product_strip_choice}. More explicitly, if the three Bernstein coefficients on the interval starting at $k\delta$ are $u,v,w$, its contribution to $C_{iq}$ for $k\le i$ and $q+j\in\mathcal J_a$ is
\[
 \frac1{12}(\frac{3u+2v+w}{k+2}+\frac{u+2v+3w}{k+3}).
\]
This follows by integrating against the secant. At $j=0$ the three coefficients are the two endpoint values of $r$ with their mean between them. Include zero coefficients before the support. Use $0\le q\le323$. The successive lower endpoints of $\mathcal J_a$ are
\[
 224,219,215,210,206,202,201,199,198,196,195,193,192,190,189,187.
\]
The first upper endpoint is $323$ and each later one is one less than the preceding lower endpoint.

For each $n,l,r$ take the coefficients of degrees $0$ through $286$ from the inner rule in Definition~\ref{def:product_strip_nodes}. Multiply by convolution through degree $323$, squaring to powers $2,4,8,16,32$ and using $32+2,34+1,35+1$. At an outer node $v$ of weight $b$, for each $l\le r$ add
\[
 (2-\mathbf1_{l=r})b V_{d,l}(v)V_{d,r}(v)
 \Re\{e^{\mathrm i\omega_n v}\sum_{q=0}^{323}z_q(v)c_{d,q}(v)(\widehat X_{d,n,q})_{lr}\}.
\]
Double this contribution at $n>0$. The outer rule has $51542$ nodes. At $n=0$ also use the two replacements of Definition~\ref{def:az_majorants}. The resulting upper bounds for $10^9Y_d$ in strip order are
\[
\begin{array}{c|rrrrrrrr}
 d&1&2&3&4&5&6&7&8\\ \hline
 35&45464&15013&8846&11350&10574&12425&2998&5338\\
 36&8171&3000&1888&2620&2630&3306&828&1509\\ \hline
 d&9&10&11&12&13&14&15&16\\ \hline
 35&2490&4861&2446&5090&2590&5227&2636&5322\\
 36&721&1444&744&1588&828&1713&886&1832
\end{array}
\]
The zero frequency replacements give respectively $(.018965,.007461)$ and $(3764.61,.300)$ as upper bounds in order $35,36$.

For arithmetic details use Definition~\ref{def:fixed_lower_prices} with the integer floors taken before summation. Take the root brackets and weights of Lemma~\ref{lem:product_integral_rows} with the indicated degrees. Use intervals for the real and imaginary parts. Enclose powers by comparing twentieth powers, integrate the series of Lemma~\ref{lem:product_primitives} through degree $159$ and allow $10^{-70}$ on either primitive. For exponential and trigonometric factors halve the complex argument to modulus at most one, sum through degree $100$, add radius $3/101!$ and square back. Use the logarithm and $\pi$ series of Lemma~\ref{lem:product_integral_rows}. One can use rational interval operations, bisecting the root brackets further as needed. The comparisons above hold allowing absolute error $10^{-12}$ in each $Y_d$ and $10^{-7}$ in the summed replacements.
\end{proof}

\begin{lemma}[Large strips with the two integrals separated]\label{lem:az_bounds}
We have $T_{35}<.000142678$ and $T_{36}<.000033716$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:rc_nodes} gives $|X_{d,n,q}-\widehat X_{d,n,q}|\le10^{-9}X_{d,0,q}$ entrywise through $|n|=43$. In particular $X_{d,0,q}\le(1+2\cdot10^{-9})\widehat X_{d,0,q}$. By Lemmas~\ref{lem:az_outer} and~\ref{lem:az_finite},
\[
 A_d(X)\le(1+2\cdot10^{-9})(.019+3765\cdot10^{-31}).
\]
This controls absolute errors against the zero frequency since $|V_{d,l}V_{d,r}|$ is bounded by the first replacement of Definition~\ref{def:az_majorants}.

Apply the entrywise factors of Lemmas~\ref{lem:product_strip_positive_decay} and~\ref{lem:product_strip_empty_decay} to every product contributing to a coefficient. As in Lemma~\ref{lem:rc_large}, the tail in Lemma~\ref{lem:az_signed} is bounded by
\[
 2A_d(X)(.585^{35}+.573^{35}+.56^{35}+174(.55)^{35}
       +220(.37)^{35}/34)<3.09\cdot10^{-7} A_d(X).
\]
The retained frequencies cost at most $87(10^{-9}A_d(X)+3765\cdot10^{-31})$ in errors, the second term coming from the outer rule. These errors and the tail sum to less than $8\cdot10^{-9}$. Add this to each signed bound in Lemma~\ref{lem:az_finite}.
\end{proof}

\begin{lemma}[Cost and norm of the discarded part]\label{lem:az_difference}
We have $I(F-U)<.000024781$ and $J(U)-I(U)>.000197583245$.
\end{lemma}
\begin{proof}
Put $u:=.000142678$ and $v:=.000033716/1.37$. By Lemma~\ref{lem:az_bounds} these bound the integrals of $W^2,F^2$ on $E_1$. On $E_0$ the integral of $F^2$ is at most $D_0/.37$. The sum $v+.000000063/.37$ is below $.000024781$, proving the first claim by Lemma~\ref{lem:rc_small}.

In the first display of the proof of Lemma~\ref{lem:rc_charge}, retain $2FW$ on $E_1\setminus E_0$. Its integral there is at most $2\sqrt{uv}$ by Cauchy--Schwarz. Since $N\le1.357884$, the cost on that set is below $.000127321$, as is seen by squaring $2\sqrt{uv}<.000127321-.357884v$. On $E_0$ use $D_0$. The unrestricted difference exceeds $.000324967245$ by the proof of Lemma~\ref{lem:rc_difference}. Subtracting $.000000063$ and $.000127321$ gives the second claim.
\end{proof}

\begin{theorem}[Prime score and budget from signed integration]\label{thm:az_ratio}
For every fixed admissible $36$-tuple the profile of Definition~\ref{def:product_restricted_profile} gives
\[
 P>1.00019756,\qquad .00019756<B<.024445,\qquad L/B<.991919 .
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:product_restricted_profile} verifies the support conditions. Since $U$ and $F-U$ have disjoint supports up to null sets, $I(F)-I(U)=I(F-U)$. Theorem~\ref{thm:product_integrals} and Lemma~\ref{lem:az_difference} give
\[
 1.00008488<I(F)<1.00008490,\qquad 0\le I(F)-I(U)<.000024781.
\]
Thus $0<I(U)\le I(F)$ and
\[
\begin{aligned}
 P&\ge J(U)/I(U)\\
 &>1+.000197583245/1.00008490\\
 &>1.00019756 ,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:product_erasure}, the second follows from Lemma~\ref{lem:az_difference} and the norm bound, and the third follows by multiplication. The same quotient bounds $G$ from below since every price is at most one.

For $D$ of Definition~\ref{def:az_unit} we have $D(F)>.168745^2$ by Lemma~\ref{lem:az_unit} and the lower bound for $I(F)$. Also $1.05122048 I(F-U)<.005104^2$ by Lemma~\ref{lem:az_difference}. Consequently
\[
\begin{aligned}
 B&=.05122048-D(U)/I(U)\\
 &<.05122048-(.168745-.005104)^2/1.00008490\\
 &<.024445 ,
\end{aligned}
\]
where the first step is the budget identity of Lemma~\ref{lem:az_budget}, the second follows from its seminorm inequality with the preceding bounds, and the third is a rational comparison. The identity $L/B=1-(P-1)/B$ now gives the result since $.00019756-.008081(.024445)=.000000019955$.
\end{proof}

\begin{definition}[Weights of common and exceptional primes]\label{def:bm_primes}
Use Definition~\ref{def:harmonic_measure_scale} and set $z:=\log\log\log x$, $h_*(n):=n/\varphi(n)^2$. For two retained roots at a fixed erased position, let $m$ be the product of primes assigned to the same position in both roots. Let $d$ be the product of the other primes occurring in their union, each taken once.
\end{definition}

\begin{lemma}[Mass in a short interval of lengths]\label{lem:bm_local}
For $x^{.005}\le Y\le x$, we have
\[
 \sum_{Y<n\le2Y,(n,W_0)=1}h_*(n)\ll b/\log x,\qquad \sum_{n\le x,(n,W_0)=1}h_*(n)\ll b.
\]
\end{lemma}
\begin{proof}
Define $g$ multiplicatively on squarefree integers by $g(p):=(1-1/p)^{-2}-1$, and set it to zero on other integers. Then $nh_*(n)=\sum_{a\mid n}g(a)$. Since $0<g(p)\le 6/p$, we have $g(a)\ll a^{-1/2}$ and $\sum_a g(a)/a<\infty$. Consequently
\[
 \sum_{Y<n\le2Y,(n,W_0)=1} h_*(n)
 \le \sum_{a\le 2Y,(a,W_0)=1}\frac{g(a)}Y
   (\frac{Y\varphi(W_0)}{aW_0}+O(\tau(W_0)))
 \ll \frac{\varphi(W_0)}{W_0}+\frac{\tau(W_0)}{\sqrt Y},
\]
where the first step follows by counting multiples coprime to $W_0$ by inclusion and exclusion and the second follows from the two estimates on $g$. The error is absorbed since $W_0=x^{o(1)}$. For the full sum, the Euler product over $z<p\le x$ has factors $1+1/p+O(1/p^2)$. Mertens' theorem bounds it by $O(b)$.
\end{proof}

\begin{lemma}[The mixed local mean]\label{lem:bm_means}
In the notation of Definition~\ref{def:interval_product_levels}, fix $l=S_u$, $j=E_v$ and an erased position $i$. Average $X_{il}X_{ij}$ with $m_i$ uniform on the units independently at each prime outside $W_0$. The absolute value of the mean is $O(b^{-35}/(z\log x))$. If $u+v>2$ it is $O(b^{-35}x^{-.0000125})$.
\end{lemma}
\begin{proof}
For sufficiently large $x$, the $35$ roots of the remaining shifts are distinct units at every prime $p>z$. In the local expansion of Lemma~\ref{lem:two_list_entries}, a matched prime costs at most $h_*(p)$ including the two harmonic denominators. A prime occurring once costs $1/(p-1)^2$ and a prime assigned to different shifts costs at most $3/(p-1)^2$. The two marginal arrays are uniformly bounded by Lemma~\ref{lem:harmonic_measure_limit}.

Sum first over the assignments at $d$ using the majorant $a_d:=C^{\omega(d)}/\varphi(d)^2$ for squarefree $d$ coprime to $W_0$, with an absolute constant $C$ accounting for all positions. We have
\[
 \sum_d d^{1/2}a_d\ll1,\qquad
 \sum_{d>1}a_d\log d\ll\sum_{p>z}\frac{\log p}{p^2}\ll 1/z,
\]
where the first bound follows by the convergent Euler product, the second by expanding $\log d$ over the primes in $d$, and the third by partial summation with the prime number theorem.

In Definition~\ref{def:bm_primes} the two retained products are between $m$ and $md$. Summing the $35$ common coordinates without their mutual coprimalities costs $O(b^{35})$ by Lemma~\ref{lem:bm_local}. The factor from the two arrays is $b^{-70}$. For $u+v>2$ the endpoint separation is at least $.000025$, hence $d\ge x^{.000025}$. The bound for the moment of order $1/2$ suffices. It also disposes of $d>x^{.05}$ for the adjacent pair.

Otherwise $x^{.262485}/d<m\le x^{.262485}$ and $d\ge2$. Some common coordinate exceeds $x^{.006}$ since $35(.006)<.262485-.05$. Fix the other $34$ coordinates and cover the permitted range of this one by $O(\log d)$ dyadic intervals meeting $[x^{.006},x]$. Lemma~\ref{lem:bm_local} bounds their total by $O(b\log d/\log x)$. Sum over the choice of coordinate and use the logarithmic moment of $a_d$.
\end{proof}

\begin{lemma}[Uniform error in mixed entries]\label{lem:bm_error}
For every chosen $l=S_u$ and exterior $j=E_v$ of Definition~\ref{def:interval_short_vectors} on the fixed mesh, uniformly for $0<\delta<1$,
\[
 |H^\delta_{lj}|\ll_A\frac{\mathbf1_{u=v=1}}{z\log x}+(\log x)^{-A}
 \qquad(A>0).
\]
\end{lemma}
\begin{proof}
For a prime the common exterior vector is the first unit vector. For a composite in its domain its squared norm is at least $\delta$ by the mark on the smallest prime. Hence its scalar product with the chosen vector equals $F_{l,x}$ exactly, with both sides zero off that domain. In particular the mixed multiplier is independent of $\delta$.

Fix the erased position $i$. The expansion of $X_{il}X_{ij}$ over congruences has total absolute coefficient $O(\tau(q)^C)$ at modulus $q$ including $W_0$. Indeed, in either root sum the coefficient of a selected divisor tuple of product $a$ is $O(a/\varphi(a))$ after the other primes are summed by Lemma~\ref{lem:harmonic_measure_limit}. At each selected prime there are at most $36^2$ assignments. A nonzero marginal supplies a completion on each side. Thus $q\in\mathcal Q^*(T_l+T_{E_k})$ and each class on $m_i$ is among those of Definition~\ref{def:interval_shifted_classes}. By Definition~\ref{def:interval_short_tests} the discrepancies after multiplication by $W_0/(x D_x)$ are $O_A((\log x)^{-A})$, since $W_0 b^{36}$ is bounded by a fixed power of $\log x$.

In the coprime mean replace the sum of the multiplier over integers coprime to $q$ by its unrestricted sum. Each excluded prime is at least $x^c$ and there are $O_c(1)$ of these in $q$. The error after normalization is $O(x^{-c+o(1)})$ by $\sum_{q\le x}\tau(q)^C/\varphi(q)\ll (\log x)^{O_C(1)}$. The unrestricted sum is $O(x/\log x)$ since there are boundedly many prime factors, each at least $x^c$. Fix all but one, apply the prime number theorem as an upper bound and sum the reciprocals of the others by Mertens' theorem.

The remaining factor $1/\varphi(q/W_0)$ is exactly the probability of the selected congruences in Lemma~\ref{lem:bm_means}. By Lemma~\ref{lem:two_list_ordinary} the multiplier of the local mean is $O(b^{35})$ since $b^{36}D_x$ has a positive limit and $W_0/(\varphi(W_0)\log x)=s/b$. Apply Lemma~\ref{lem:bm_means} and sum over $i$.
\end{proof}

\begin{lemma}[One family for the three free factors]\label{lem:bm_discrepancy}
All the chosen short tests of Definition~\ref{def:fixed_short_entries} satisfy the discrepancy requirement in Definition~\ref{def:interval_short_tests}. For terms with three free factors it suffices throughout to use Theorem~\ref{thm:longer_central_smooth} on the single family $\mathcal Q_e$.
\end{lemma}
\begin{proof}
Fix $k$ and $l=S_u$, $u\le k$. Put $t:=T_l+T_{E_k}$. Thus $t>.52497$ and the argument of the cost in Definition~\ref{def:fixed_short_entries} is $t+.000002$. For $t+.000002>.5315$ with a chosen test, take
$j:=\lceil(t+.000002-.5315)/.00025\rceil$.
Then $1\le j\le34$ and $t\le .531498+.00025j$. Theorem~\ref{thm:interval_high_distribution} applies. In particular the balanced products use a smaller scale at least $a-o(1)$ in Lemma~\ref{lem:interval_high_slack}. In the unbalanced expansion of Lemma~\ref{lem:interval_high_expansion} the first crossing leaves two groups of size at least $a-o(1)$ since $a+\sigma=1-a$. Without a crossing the free exponent is at least $1-a-\beta-o(1)=2t_0-.74993-o(1)$. These cases need only two groups or one smooth factor.

In the other range use Definition~\ref{def:interval_variable_five} at $t$. Then $t\le t_0-.000002$ and the bilinear threshold in Lemma~\ref{lem:interval_variable_groups} is $a-.000002$. Use the value $1$ at a prime and $-24$ on the five-prime row of Lemma~\ref{lem:interval_variable_cost}, zero elsewhere. This is $\Psi_-$ by the counting argument of Lemma~\ref{lem:central_signs}, since $3r_*>a$, $7r_*>1$, $r_*>(3a-1)/2$ with fixed slack and the five-prime row requires every size above $1-2a$.

In Lemma~\ref{lem:central_separation} the exclusion of a balanced subset uses the preceding bilinear threshold. The repeated-prime and boundary estimates there apply since $r_*>.10$ and $W_0x^t<x^{.538}$. For the rough expansion there are at most three final parts below $.02$. A group of size $\ge a-o(1)$ therefore contains a factor of scale at least $x^{.019}$ with property $S$ by Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} and the prime and smooth estimates there. Lemma~\ref{lem:divisor_discrepancy_convolution} gives the property for the group. Arbitrary logarithmic savings on each separated box absorb the fixed powers of $\log x$ counting the boxes.

For the basic marks in $U_0,K_0$ of Lemma~\ref{lem:central_counts}, any crossing ends below $a+r_*+o(1)<1-a$. Otherwise the smooth exponent is at least $1-a-.215-o(1)>.358$. This exceeds $2t_0-.749993$. In $J_0$ a balanced pair of free factors gives the bilinear estimate. A low pair can be increased to a crossing by restoring the two blocks' small parts, since the omitted original block was low. Thus it remains to consider three high pairs. For their scales we have
\[
 \min_{i\ne j}\log_x(N_iN_j)\ge .57396-o(1),\qquad
 \log_x M\le .13906+o(1),
\]
where the first bound follows from $a\le.42604$ and the second follows by summing all three pair inequalities. The required thresholds in Definition~\ref{def:longer_central_smooth} are $.57387$ and $.13920$. Since $\mathcal Q^*(t)\subseteq\mathcal Q_e$ by Definition~\ref{def:longer_central_lists}, Theorem~\ref{thm:longer_central_smooth} finishes the argument.
\end{proof}

\begin{lemma}[Slack in each short cost]\label{lem:bm_costs}
Let $q_j$ be the integer used in Theorem~\ref{thm:interval_bin_costs} at $0\le j\le34$. The tests there give
\[
 C_l^*\le 1+10^{-6}(q_j-1).
\]
\end{lemma}
\begin{proof}
Keep the four values for each $j$ in Lemma~\ref{lem:interval_bin_totals}. In units of $10^{-16}$ let $T_j$ be the sum of the five upper bounds, with the rounding in that lemma. It suffices to compute these $35$ sums separately.

For the last contribution enumerate the nondecreasing bin indices of Lemma~\ref{lem:interval_bin_ranges}, with $1\le d<n$. When a subset of an initial segment satisfies $b_S\ge Na$ and $b_S+\#S\le N(1-a)$ discard the segment. This is valid for every completion by the bounds on the fractional parts. Apply the remaining tests of that lemma to completed lists. Use open intervals for the step ranges of Definition~\ref{def:interval_bin_steps}, including every value attained on an open subinterval. For a possible but uncertain least position take the interval hull with zero before adding to the definite terms. For each size $k$ of low subset retain just the largest $b_S$ in the volume calculation, since this gives the smallest available sum $Na-b_S$. With $A,J_0,V$ as in Lemma~\ref{lem:interval_bin_integral}, add the integer
\[
 \lceil 10^{16} N V A^2/(J_0\prod_i b_i\prod_b m_b!)\rceil .
\]
For the other four contributions use Lemmas~\ref{lem:interval_two_three_cells}, \ref{lem:interval_four_cells} and~\ref{lem:interval_five_sum}. Subtracting all five sums from $10^{10}q_j$ and dividing by $10^9$ gives the following lower bounds in increasing order of $j$,
\[
\begin{array}{rrrrrrr}
14&10&12&19&15&17&10\\
17&17&10&17&14&17&13\\
18&12&14&17&15&13&11\\
18&17&10&11&13&14&12\\
15&16&12&14&12&19&18
\end{array}
\]
For instance $10^{10}q_1-T_1\ge10226091414$. Each lower bound is at least ten. Hence $T_j\le10^{10}(q_j-1)$, as required.
\end{proof}

\begin{lemma}[Simultaneous inequalities on the fixed mesh]\label{lem:bm_simultaneous}
Every subsequential limit $H$ of the prime matrices along a sequence with $H_x[\mathbf1]\to P$ satisfies all the principal inequalities of Definition~\ref{def:fixed_row_groups} and Definitions~\ref{def:fixed_exterior_entries} and~\ref{def:fixed_short_entries} for profiles of Definition~\ref{def:fixed_reflected_mesh}.
\end{lemma}
\begin{proof}
The matrices are bounded by positivity and Lemma~\ref{lem:two_list_ordinary}. The entries in Lemma~\ref{lem:two_list_entries} converge along the entire sequence. On the first two groups the largest doubled endpoints are $.52937$ and $.53147$. For the first group the three free factors in Lemma~\ref{lem:central_counts} may also use Theorem~\ref{thm:longer_central_smooth} directly. The lists are in $\mathcal Q_e$, the pair exponents exceed $.58235-o(1)$ and the residual exponent is at most $.126475+o(1)$. The two signed comparisons of Theorems~\ref{thm:central_forms} and~\ref{thm:longer_central_comparison} use the inequalities for the prime indicator on each square, followed by entrywise convergence of the signed forms. They therefore hold for every such limit. On the third group $2T_{E_k}\le.53597<.535998$, so Theorem~\ref{thm:interval_signed_lower} gives the lower inequality in the same way. Positivity suffices in the fourth.

For the last two groups fix $k$ and a regularization $0<\delta<1$. The mixed block between the selected short and the exterior indices has operator norm
\[
 O(1/(z\log x))+O_A((\log x)^{-A}),
\]
by Lemmas~\ref{lem:bm_error} and~\ref{lem:bm_discrepancy}, since there are at most $909$ indices per side. All other off-diagonal entries tend to zero by Lemmas~\ref{lem:interval_vector_products} and~\ref{lem:interval_short_products}. These lemmas also give the diagonal limits. For each fixed $\delta$ this is convergence in operator norm by the fixed dimension. The comparison with $H_k$ follows by taking the limit in the inequality for the vector square of Theorem~\ref{thm:interval_vector_bound}.

Now let $\delta$ decrease to zero in the diagonal limits. The exterior correction is $O(\delta)$ by $y_l-.51/2\ge .04958$. The selected diagonal integrands increase to $F_l^2/J$ with the zero convention of Definition~\ref{def:interval_short_costs}. Apply Theorem~\ref{thm:interval_quadratic_cost}, Lemma~\ref{lem:interval_variable_cost} and Theorem~\ref{thm:interval_bin_costs} at the respective endpoints of Lemma~\ref{lem:fixed_mesh_forms}. For the last cost bound Lemma~\ref{lem:bm_costs} suffices at each index separately. No change of subsequence was made.
\end{proof}

\begin{definition}[Revised restrictions]\label{def:bm_domain}
In Definitions~\ref{def:product_small_exclusion}--\ref{def:product_restricted_profile} replace the dividing length $.008$ by $.009$. For the large strips take the endpoints
\[
 \delta(9,10,\ldots,24,25,27,29,\ldots,55,57)
\]
with $\delta:=.001$, using upper index $323$ on the first strip. Write $E'_0,E'_1$ for the two exclusions and $U':=F\mathbf1_{(E'_0\cup E'_1)^c}$.
\end{definition}

\begin{lemma}[Support of the revised profile]\label{lem:bm_domain}
The support of $U'$ meets the requirements of Lemma~\ref{lem:product_erasure}. Each point in $E'_1$ on $w\le R_0$ satisfies $Q(a)\in\mathcal J_a$ on at least one revised strip.
\end{lemma}
\begin{proof}
For $a\le y\le b$ outside $E'_1$, monotonicity gives $A_{-r}(y)\le\delta Q(a)\le T_*(b)\le T_*(y)$. At $.057$ this gives $.18629<.1869$. Below $.009$ the ordered test follows from the definition of $E'_0$. The finite partition argument of Lemma~\ref{lem:product_restricted_profile} applies with the new cuts. On the first violating strip use the preceding upper test and the monotonicity of $Q$. On the initial strip use $Q(a)\le w/\delta+36<323$.
\end{proof}

\begin{definition}[Four integrands]\label{def:bm_integrands}
Use $W,N$ from Definition~\ref{def:product_loss_integral} and set
\[
 W_*:=\sum_i M_i F,\qquad
 n(w):=36\sup_{0\le t\le w}(-p(t))_+(R_0-t).
\]
Write $U_1,U_2,U_3,U_4$ for the integrals over $E'_1$ on $w\le R_0$ of $W^2,F^2,W_*^2,n(w)F^2$, respectively, against $\tau^{36}$.
\end{definition}

\begin{lemma}[Cost below the first revised strip]\label{lem:bm_small}
On $E'_0$ within $w\le R_0$, the integral of $F^2$ is below $.000000038$. The integrals of $2|FW|$ and $2|FW_*|$ are each below $.000000798$.
\end{lemma}
\begin{proof}
Extend Definition~\ref{def:rc_lengths} by four intervals of length $.00025$ starting at $.008$. The discounted norm of $W_*$ is at most $V$ since the unit prices in the proof of Lemma~\ref{lem:rc_one} satisfy $|\Phi_j|\le\sqrt{R_0T_j}H_j<1.52H_j$. For a range of $n$ geometric intervals use $36n\exp(24)K^2$ and $72n\exp(24)KV$, respectively. At a violation the other smooth parts sum to less than $1.5\gamma$.

With the upward rounding of Lemma~\ref{lem:rc_small}, including $26500000000$ for $\exp(24)$, the ceilings in units of $10^{-12}$ are
\[
\begin{array}{c|rrrrrr}
 10^3 h&2&4&5&6&7&7.5\\ \hline
 F^2&1&1&1&20&357&548\\
 2KV&1&3&22&431&7966&12053\\ \hline
 10^3 h&8&8.25&8.5&8.75&9&\\ \hline
 F^2&1897&3020&5411&9522&16476&\\
 2KV&41394&64989&116013&203447&350794&
\end{array}
\]
The four new counts are all one. Summation gives $37254$ and $797113$.
\end{proof}

\begin{definition}[Smooth density on the revised strips]\label{def:bm_rho}
On the strip starting at $a=k\delta$, keep Definition~\ref{def:product_strip_smooth} through $2a$. Set $r_i:=r(i\delta)$ and then use
\[
 r_i:=r_{i-1}-r_{i-k}/i\quad (2k<i\le3k).
\]
Interpolate linearly and continue constantly beyond $3a$. Use this $r$ in Definition~\ref{def:product_strip_measures}.
\end{definition}

\begin{lemma}[Upper density through three times the cutoff]\label{lem:bm_rho}
The majorization in Lemma~\ref{lem:product_strip_measures} holds with Definition~\ref{def:bm_rho}. Each nonzero panel of $m_j$ has average at least $.00013/3$.
\end{lemma}
\begin{proof}
Write $D$ for the Dickman function. For $2k<i\le3k$ the decrement of $D$ between $(i-1)/k$ and $i/k$ is
\[
 \int_{(i-1)/k}^{i/k} D(u-1)\,\frac{\d u}{u}\ge D(i/k-1)/i=r_{i-k}/i.
\]
The inequality follows by monotonicity and the equality holds because the argument is between one and two. Thus the upper bounds persist at the nodes. The function is convex on $[1,3]$ since $D(u-1)/u$ decreases there. Chords and the final constant still majorize it. The rough bound in Definition~\ref{def:product_strip_rough} is unchanged.

For the $32$ starting indices the recurrence gives $r_{3k}>.045$, and for $k\le i\le285$ the coefficient $\delta c_{i\delta}$ lies between $.00294$ and $.125$. These comparisons follow by substitution, using for $1\le u\le2$ the first $40$ terms of $2\sum_{j\ge0}v^{2j+1}/(2j+1)$ with $v:=(u-1)/(u+1)$ and remainder at most $3v^{81}$. The panel coefficients in Lemma~\ref{lem:product_strip_choice} therefore have a maximum of at least $.00013$ on every nonzero panel. The three basis functions each have average $1/3$.
\end{proof}

\begin{definition}[Four signed sums]\label{def:bm_four}
Use Definitions~\ref{def:az_weights}--\ref{def:az_majorants} with the revised strips and densities. Take $d=35,36,35,36$ respectively. In the scalar $c_{35,q}$ use $p(v)^2$ in the first sum and $1$ in the third. In $c_{36,q}$ replace $1.37$ by $1$ in the second and by $n(v)$ in the fourth.
\end{definition}

\begin{definition}[Damping parameters]\label{def:bm_damping}
Use $P_0:=.14$ and the successive values of $\lambda$ in row order
\[
\begin{array}{rrrrrrrr}
270&250&230&220&215&210&205&200\\
190&185&180&180&175&175&170&170\\
165&150&145&145&140&140&135&135\\
135&130&130&130&130&125&125&125
\end{array}
\]
in Definitions~\ref{def:product_strip_transforms} and~\ref{def:az_scalar}.
\end{definition}

\begin{lemma}[Bounds from the four sums]\label{lem:bm_errors}
Choose any subcollection of strips. Restrict $U_j$ to points whose first violation in $E'_1$ is on a chosen strip. Let $Y$ be the corresponding sum over these strips by Definition~\ref{def:az_rule} through $|n|=43$, with absolute majorants $\widehat A,\widehat B$. Then
\[
 U_j\le Y+7\cdot10^{-7}\widehat A+10^{-28}\widehat B.
\]
\end{lemma}
\begin{proof}
Use the first violated strip as in Lemma~\ref{lem:bm_domain}. On each selected strip apply Lemma~\ref{lem:bm_rho} to the four nonnegative integrands of Definition~\ref{def:bm_integrands}. The signed estimate of Lemma~\ref{lem:az_signed} holds for each. The running supremum changes only at a price change. Hence the fourth scalar is constant on each open outer panel and Lemma~\ref{lem:az_outer} applies.

For the inner rule use $.00013/3$ in place of $.001/3$ in Lemma~\ref{lem:product_strip_nodes}. The polynomial coefficients are still between zero and one and the disk estimates are unchanged. The relative errors on the two types of panel are below $7.4\cdot10^{-11}$ and $7\cdot10^{-12}$ respectively. Thus the entrywise error after powering is at most $4\cdot10^{-9}X_{d,0,q}$ by the binomial expansion.

The variation proof of Lemma~\ref{lem:product_strip_positive_decay} holds since $a\ge.009$ and the new $r$ decreases from its initial plateau. For the empty index repeat the sums of Lemma~\ref{lem:product_strip_empty_decay} with the present $r,\lambda$. For $32$ strips and $120$ pairs, summing the $16$ nodes on each of the $640$ panels gives
\[
 \min S_0>.418,\qquad
 \max_{44\le n\le220}|S_n|/S_0<.532,\qquad
 \max 2g_l(0)g_r(0)/(\omega_{220}S_0)<.357.
\]
The slopes of $r$ have absolute value at most $1/a$, so the same disk bound and quadrature error hold. This proves both stated decay estimates there for the new strips.

By the tail calculation in Lemma~\ref{lem:az_bounds}, the tail and inner errors together cost at most $(3.09\cdot10^{-7}+87\cdot4\cdot10^{-9})A(X)$. The zero frequency estimate gives $A(X)\le(\widehat A+10^{-31}\widehat B)/(1-4\cdot10^{-9})$. Adding $87\cdot10^{-31}\widehat B$ for the outer errors gives the claimed inequality.
\end{proof}

\begin{definition}[Grouping by the first violation]\label{def:bm_groups}
Number the revised strips in increasing order, starting at one. Let $D_g$ consist of the points in $E'_1$ with $w\le R_0$ whose first violated strip has number from $4g-3$ through $4g$. Write $U_{jg}$ for the integral defining $U_j$ restricted to $D_g$, for $1\le g\le8$.
\end{definition}

\begin{lemma}[Four sums on each group]\label{lem:bm_four_sums}
With the integers $t_{gj}$ in the proof, there are $e_{gj}\ge0$ such that
\[
 10^{10}U_{jg}\le t_{gj}+e_{gj},\qquad
 (\sum_g e_{gj})_{j=1}^4\le(101,32,73,19)
\]
coordinatewise.
\end{lemma}
\begin{proof}
For each group $g$ in Definition~\ref{def:bm_groups} evaluate the four sums of Definition~\ref{def:bm_four} with the parameters of Definition~\ref{def:bm_damping}. The first four entries after $g$ are the $t_{gj}$. The final two specify positive rationals $a_g,b_g$ for the two quadratic estimates below.
\[
\begin{array}{c|rrrr|rr}
g&t_{g1}&t_{g2}&t_{g3}&t_{g4}&100a_g&100b_g\\ \hline
1&240428&31336&178952&30315&36&42\\
2&95655&14445&71756&12762&39&45\\
3&107556&18080&81954&14750&41&47\\
4&148356&27763&115737&20684&43&49\\
5&104118&21083&82826&14594&45&50\\
6&91123&19727&73887&12763&47&52\\
7&97034&22448&80403&13478&48&53\\
8&100241&24770&84824&13742&50&54
\end{array}
\]
Here are the finite operations giving the bounds. On each strip use the lower endpoint $\lfloor T_*(b)/\delta\rfloor+1$ for $\mathcal J_a$. The successive lower endpoints are
\[
\begin{array}{rrrrrrrr}
225&224&222&221&219&218&216&215\\
213&212&210&209&207&206&204&203\\
202&201&200&199&198&197&196&195\\
194&193&192&191&190&189&188&187 .
\end{array}
\]
The first upper endpoint is $323$, and each subsequent one is the preceding lower endpoint minus one. Compute $C_{iq}$ by the secant integral in Lemma~\ref{lem:az_finite} with the coefficients from Definition~\ref{def:bm_rho}. On a price interval starting at $u$ with value $p_0$, update the previous maximum, initially zero, by taking its maximum with $36(-p_0)_+(R_0-u)$. This gives $n$ on the interior since $R_0-v$ decreases in $v$.

For each $0\le n\le43$ and $1\le l\le r\le15$ form the powers $35,36$ through degree $323$ as in Lemma~\ref{lem:az_finite}. At each of the $51542$ outer nodes take the term there with the four indicated scalars. Include both frequencies for $n>0$. Sum over the four strips before rounding upward in units $10^{-10}$ to obtain $t_{gj}$. At zero frequency the two replacements in Definition~\ref{def:az_majorants} give the following upper bounds after summing over all groups, in order of $j$,
\[
 (.01432,.00444,.01030,.00259),\qquad (2558,1,6,1).
\]
Use the interval operations of Lemma~\ref{lem:az_finite}. The upper comparisons hold allowing absolute error $10^{-14}$ in each group sum and $10^{-8}$ in each total for the replacements.

Take $e_{gj}$ equal to $10^{10}$ times the two error terms of Lemma~\ref{lem:bm_errors} for the group. They add over disjoint groups of strips. Multiplying the two displayed upper bounds by $7000$ and $10^{-18}$ respectively and adding gives the claimed ceilings.
\end{proof}

\begin{lemma}[Two charges for the same discarded part]\label{lem:bm_charges}
Put $f:=F-U'$. We have $I(f)<.000018007$, $2|\langle f,W_*\rangle|<.0000749193$ and
\[
 J(F)-I(F)-J(U')+I(U')<.000000798+.357884(.000000038)+.0000789568 .
\]
\end{lemma}
\begin{proof}
Use $a_g,b_g$ in the proof of Lemma~\ref{lem:bm_four_sums}. By Lemmas~\ref{lem:bm_small} and~\ref{lem:bm_four_sums} the squared norm is at most $.000000038+179684\cdot10^{-10}$, counting the intersection of the exclusions twice.

The identity and the negative marginal estimate of Lemma~\ref{lem:product_loss_integral} give
\[
\begin{aligned}
 J(F)-I(F)-J(U')+I(U')
 &=2\langle f,W\rangle-I(f)-J(f)\\
 &\le\int_{E'_0\cup E'_1}(2|FW|+(N-1)F^2)\,\d\tau^{36},
\end{aligned}
\]
where the first step follows from self-adjointness and the second follows from Cauchy--Schwarz on each negative marginal. All sets here are restricted to $w\le R_0$. On $E'_0$ use $N\le1.357884$ from the proof of Lemma~\ref{lem:rc_charge} and Lemma~\ref{lem:bm_small}. On $D_g\setminus E'_0$ we have
\[
 2|FW|+(N-1)F^2\le a_gW^2+(1/a_g-1+n(w))F^2,
\]
by the square inequality and $v_i\le w$. The right side is nonnegative since $a_g\le1$, so we may integrate over all of $D_g$. For the second charge use Lemma~\ref{lem:bm_small} on $E'_0$ and $2|FW_*|\le b_gW_*^2+F^2/b_g$ on $D_g$.

In units of $10^{-10}$ the large-strip contributions are bounded respectively by
\[
\begin{aligned}
 &\sum_g(a_g t_{g1}+(1/a_g-1)t_{g2}+t_{g4})
       +.50(101)+(1/.36-1)32+19,\\
 &\sum_g(b_g t_{g3}+t_{g2}/b_g)+.54(73)+32/.42 .
\end{aligned}
\]
Here we used the largest multiplier of each column of errors in Lemma~\ref{lem:bm_four_sums}. Substituting the eight rows gives sums below $789441$ and $741097$ before the errors. The errors are below $127$ and $116$. Adding the two small-strip charges separately proves both assertions.
\end{proof}

\begin{lemma}[Difference and budget before normalization]\label{lem:bm_difference}
We have $1.000066873<I(U')<1.00008490$ and
\[
 J(U')-I(U')>.0002451988,\qquad \Gamma(U')-I(U')<.02286172 .
\]
\end{lemma}
\begin{proof}
The norm follows from $I(U')=I(F)-I(f)$ by Theorem~\ref{thm:product_integrals} and Lemma~\ref{lem:bm_charges}. From the unrestricted difference in the proof of Lemma~\ref{lem:rc_difference} subtract the first charge of Lemma~\ref{lem:bm_charges}. This leaves more than
\[
 .000324967245-.000000798-.357884(.000000038)-.0000789568=.000245198845408.
\]
For the budget take $f:=F-U'$. We have
\[
\begin{aligned}
 \Gamma(U')-I(U')&=\Gamma(F)-I(F)-2\langle f,W_*\rangle+\Gamma(f)+I(f)\\
 &\le \Gamma(F)-I(F)+2|\langle f,W_*\rangle|+2.05122048 I(f)\\
 &<1.02283474-1.00008488+.0000749193+2.05122048(.000018007)\\
 &<.02286172,
\end{aligned}
\]
where the first step follows by expansion of the unit-price marginals and disjointness of $f,U'$, the second follows from positive semidefiniteness in Lemma~\ref{lem:az_budget}, the third follows from Lemma~\ref{lem:az_unit}, Theorem~\ref{thm:product_integrals} and Lemma~\ref{lem:bm_charges}, and the fourth is a rational comparison.
\end{proof}

\begin{theorem}[Two primes in an admissible tuple]\label{thm:two_primes_in_admissible_tuple}
For every admissible $36$-tuple of distinct integers, infinitely many translates contain at least two primes.
\end{theorem}
\begin{proof}
Fix the tuple and take $U'$ of Definition~\ref{def:bm_domain}. In the notation of Definition~\ref{def:profile_loss_notation}, use the weight $A_{U'}^2$. Its mean is eventually positive by Lemma~\ref{lem:two_list_ordinary}, since the squared norm is positive by Lemmas~\ref{lem:product_erasure} and~\ref{lem:bm_difference}. With $\mathcal E,\pi_i$ of Definition~\ref{def:admissible_tuple_averages}, Definitions~\ref{def:prime_score_criterion} and~\ref{def:two_list_score} give
\[
 \liminf_{x\to\infty}
 \frac{\mathcal E(A_{U'}^2\sum_{i=1}^{36}\pi_i)}{\mathcal E(A_{U'}^2)}
 = P_{U'}=1+B-L>1
\]
by Lemma~\ref{lem:unconditional_loss_to_budget_ratio}. The weights are nonnegative, so for every sufficiently large $x$ some $n\in[x,2x)$ has $\sum_i\pi_i\ge2$. Taking disjoint dyadic intervals gives infinitely many translates.
\end{proof}

\begin{theorem}[Formal version of Theorem~\ref{thm:intro_hereditary_two_primes}]\label{thm:hereditary_two_primes}
We have $H_1\le162$.
\end{theorem}
\begin{proof}
Starting with $\{0,\ldots,162\}$, delete the residue class $a_p\bmod p$ for each prime $p\le36$ in increasing order. The last row gives the number $N_p$ of integers left after the deletion at $p$.
\[
 \begin{array}{c|rrrrrrrrrrr}
 p&2&3&5&7&11&13&17&19&23&29&31\\
 \hline
 a_p&1&1&4&3&5&1&7&9&11&5&13\\
 N_p&82&55&45&39&37&36&36&36&36&36&36
 \end{array}
\]
The remaining set $\mathcal H=\{h_1<\cdots<h_{36}\}$ misses a residue class modulo each prime $p\le36$ by construction and modulo each prime $p>36$ by its cardinality. Thus $\mathcal H$ is admissible.

By Theorem~\ref{thm:two_primes_in_admissible_tuple}, arbitrarily large $n$ give at least two primes in $[n,n+162]$. The two smallest primes in this interval are consecutive and differ by at most $162$. Hence $H_1=\liminf_{j\to\infty}(p_{j+1}-p_j)\le162$.
\end{proof}

\newpage
\appendix
\section{Prime gaps of at most 160}\label{sec:prime_gaps_with_endpoint_penalty}

\subsection{Two profiles on an admissible tuple}\label{subsec:two_root_lift}

\begin{definition}[Prime translates]\label{def:admissible_prime_count}
In Appendix~\ref{sec:prime_gaps_with_endpoint_penalty} fix $\mathcal A=\{\alpha_1<\cdots<\alpha_{35}\}\subset\mathbb Z$ omitting a residue modulo every prime. Put $\beta_i(n):=\mathbf1_{n+\alpha_i\ {\rm prime}}$ and $r_{\mathcal A}:=\sum_i\beta_i$.
\end{definition}

\begin{definition}[Small primes]\label{def:admissible_small_primes}
For large $x$ put $w:=\lfloor\log\log\log x\rfloor$, $W:=\prod_{p\le w}p$ and $B_0:=\varphi(W)(\log x)/W$. For an integer $r\ge1$ put $t(r):=\log r/\log x$.
\end{definition}

\begin{lemma}[Harmonic measure]\label{lem:translate_harmonic}
Uniformly for $0\le u\le1$, $B_0^{-1}\sum_{r\le x^u,(r,W)=1}\mu(r)^2/\varphi(r)=u+o(1)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:admissible_small_primes}. We have $W\le w^w$ and $\varphi(W)/W\ge\prod_{j=2}^w(1-1/j)=1/w$. Inclusion-exclusion and the integral estimate for the harmonic sum give, for $y\ge1$,
\[
 \sum_{n\le y,(n,W)=1}\frac1n=\frac{\varphi(W)}W\log y+O((1+\log W)^2).
\]
Indeed for each $d\mid W$ the sum over multiples differs from $(\log y)/d$ by $O((1+\log d)/d)$, also when $d>y$.

Let $c$ be multiplicative with $c(p)=-c(p^2)=1/(p(p-1))$ and $c(p^j)=0$ for $j>2$. At each prime power direct substitution gives $\mu^2/\varphi=c*(n\mapsto 1/n)$. The product for $\sum_d |c(d)|d^{1/4}$ converges by comparison with $\sum_{n\ge2}n^{-3/2}$, and $\sum_{(d,W)=1}c(d)=1$. Convolve the preceding estimate with $c$ on integers coprime to $W$. The logarithms of $d$ cost $O(1)$ and the omitted tail costs $O(y^{-1/4}\log y)$. Take $y=x^u$ and divide by $B_0\ge(\log x)/w$.
\end{proof}

\begin{definition}[Two supports]\label{def:two_root_supports}
Use $35$ copies of $\tau$ in Definition~\ref{def:product_root_lengths}, with $w_i=t(r_i)$ of Definition~\ref{def:admissible_small_primes}. Put $Y_*=.2852$ and $X_*=.262485$. Take real smooth $F,U$ of the lengths with compact supports in $\sum_i w_i<Y_*,X_*$, respectively.
\end{definition}

\begin{definition}[Retained lists]\label{def:two_root_lists}
Test the full list and each list omitting one position. At retained total $v$ require Definition~\ref{def:two_list_condition} if $v+d>.21476$, and $A(.057)\le.1869$ if $v+d>.23977$. Let $\mathcal C_d$ be the event that all tests pass, for $0\le d<\epsilon$ of Definition~\ref{def:two_list_lengths}.
\end{definition}

\begin{definition}[Restricted profiles]\label{def:two_root_profiles}
In Definitions~\ref{def:two_root_supports} and~\ref{def:two_root_lists} put $G_d=F\mathbf1_{\mathcal C_d}$, $Z_d=U\mathbf1_{\mathcal C_d}$, $B_d=F-G_d$, $C_d=U-Z_d$ and $R=F-U$. Omit the subscript at $d=0$. Extend all profiles by zero when any prime length exceeds $.15$.
\end{definition}

\begin{definition}[Additional position]\label{def:two_root_position}
To Definition~\ref{def:admissible_prime_count} adjoin $\alpha_{36}=\alpha_1+q\prod_{p\le36}p$ with $q$ a positive integer large enough that $\alpha_{36}>\alpha_{35}$. Use $h_i=\alpha_i$, $\beta_{36}=\mathbf1_{n+\alpha_{36}\ {\rm prime}}$ and $\langle H\rangle_x=B_0^{36}\mathcal E(H)$ with Definition~\ref{def:admissible_tuple_averages}.
\end{definition}

\begin{definition}[Extension of a profile]\label{def:two_root_extension}
Take $0<d<\epsilon$ smaller than both support margins in Definition~\ref{def:two_root_supports}. For real $e_d\in C_c^\infty(0,d)$ with $\int e_d^2=1$ put $f^+=f e_d(w_{36})$. Write $L_f=s^{36}\mathcal A_{\{1,\ldots,36\}}(f^+;n)$ in Definition~\ref{def:admissible_tuple_divisor_sum}.
\end{definition}

\begin{lemma}[Ordinary normalization]\label{lem:two_root_normalization}
For fixed $d$ one has $\langle L_f L_g\rangle_x\to\langle f,g\rangle_{L^2(\tau^{35})}$.
\end{lemma}
\begin{proof}
Take $f,g$ from Definition~\ref{def:two_root_profiles} for the comparison in Section~\ref{subsec:two_root_cost}. The new residue in Definition~\ref{def:two_root_position} coincides with the first for $p\le36$. For $p>36$ the enlarged tuple misses a residue by cardinality. Thus Definition~\ref{def:harmonic_measure_scale} applies with $W_0=W$ and $b=sB_0$ by Definition~\ref{def:admissible_small_primes}. In particular each root in Definition~\ref{def:two_root_extension} carries the normalization $B_0^{-1}$ in each coordinate.

On each list size the conditions in Definition~\ref{def:two_root_lists} have null boundary. Indeed, between jumps of $A(y)$ the difference of the left and right sides in Definition~\ref{def:two_list_condition} increases. Test the jumps and the left limit at $.057$. The only possible changes lie on finitely many proper hyperplanes in the lengths and recorded prime lengths. These have measure zero by the density in Lemma~\ref{lem:dense_divisibility_law_of_large_factors} and Definition~\ref{def:two_list_measure}. There are at most $Y_*/\epsilon$ recorded lengths. In particular $\mathbf1_{\mathcal C_d}\to\mathbf1_{\mathcal C_0}$ almost everywhere as $d\downarrow0$.

Apply Lemma~\ref{lem:admissible_tuple_ordinary_pairing} at exponents $Y_*,Y_*$. The product restriction of Definition~\ref{def:admissible_tuple_roots} costs $o(1)$ in the harmonic pairing by Lemma~\ref{lem:harmonic_measure_products_of_coordinates}. As in Lemma~\ref{lem:two_list_ordinary}, the result is $s^{36}\int f^+g^+\,\mathrm d\nu^{36}+o(1)$. The last coordinate has no recorded factor and $s\,\mathrm d\nu=\mathrm dw_{36}$ there, giving the assertion.
\end{proof}

\begin{definition}[Erasing a position]\label{def:two_root_erasure}
Let $\mathcal T_i$ integrate position $i$ against $\tau$ and $\mathcal T$ collect these integrals in the orthogonal direct sum over positions. Restricting each output to retained total in interval $l$ of Definitions~\ref{def:reflected_intervals} and~\ref{def:fixed_reflected_mesh} gives $\mathcal T_l^{\rm int}$. Write $0$ for $[0,.23977]$.
\end{definition}

\begin{definition}[Prime columns]\label{def:two_root_columns}
Use $V_{i,l,x}$ of Definitions~\ref{def:full_weight_marginals} and~\ref{def:two_list_partition} for $f^+$. Put $L_{il}(f)=s^{36}\mathcal A_{J_i}(V_{i,l,x};n)$ and $K_x(f,l;g,j)=\sum_{i=1}^{36}\langle\beta_i L_{il}(f)L_{ij}(g)\rangle_x$.
\end{definition}

\begin{lemma}[Contribution of the additional position]\label{lem:two_root_extra}
On $\beta_i=1$ one has $L_f=\sum_l L_{il}(f)$. Also $\limsup_{x\to\infty}\langle\beta_{36}L_f^2\rangle_x\le5d\|f\|^2$.
\end{lemma}
\begin{proof}
On this event $n+\alpha_i>x^{Y_*}$ for large $x$. The factors $1-p\mathbf1_{p\mid n+\alpha_i}$ on the erased root equal one. Its harmonic sum with the coprimality restriction gives exactly Definition~\ref{def:two_root_columns} by Lemma~\ref{lem:full_weight_restriction_to_prime}.

For a single $i$ use the auxiliary sum $S_l$ in the proof of Lemma~\ref{lem:full_weight_ordinary_majorant} with the same length $.2$ on every interval. This sum is one at a prime. Multiply the sum of columns by it and drop the prime indicator from the square. The ordinary expansion there applies since $2(Y_*+.2)<1$. The auxiliary diagonal contributes $1/(.2+o(1))$ in physical length by Lemma~\ref{lem:translate_harmonic}. Two independent erased roots yield the squared marginal, with common primes costing $o(1)$ as in Lemma~\ref{lem:two_list_ordinary}. Thus
\[
 \limsup_{x\to\infty}\langle\beta_i L_f^2\rangle_x\le5\|\mathcal T_i f^+\|^2.
\]
The same argument bounds individual columns with the corresponding interval restriction. For $i=36$, Definition~\ref{def:two_root_erasure} gives $\mathcal T_{36} f^+=f\int e_d$, and Cauchy's inequality gives $(\int e_d)^2\le d$.
\end{proof}

\subsection{Mixed prime products}\label{subsec:two_root_products}

\begin{definition}[Limiting prime form]\label{def:two_root_limit}
In Section~\ref{subsec:two_root_products}, for $f,g\in\{G_d,Z_d\}$ let $K$ be any joint subsequential limit of Definition~\ref{def:two_root_columns} at fixed $d$. Write $N_l(f)=\|\mathcal T_l^{\rm int} f^+\|$ and let $T_l$ be the right endpoint of $l$.
\end{definition}

\begin{lemma}[Entries below the distribution level]\label{lem:two_root_entries}
For $T_l+T_j\le.52497$ the entries satisfy $K(f,l;g,j)=\mathbf1_{l=j}\langle\mathcal T_l^{\rm int} f^+,\mathcal T_j^{\rm int} g^+\rangle$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:two_root_limit} the column estimate in Lemma~\ref{lem:two_root_extra} and Cauchy's inequality give bounded entries, hence convergent subsequences. The lifts in Section~\ref{subsec:two_root_lift} satisfy the support conditions of Definition~\ref{def:two_list_profile}. Indeed the extra coordinate adds less than $d$ to the retained total and no recorded factor. Increasing the total only increases the right side in Definition~\ref{def:two_list_condition}. Erasing the extra position leaves the full list already tested. The stronger condition of Definition~\ref{def:interval_restricted_pairs} holds on every $S_i,E_i$ by the second cutoff in Definition~\ref{def:two_root_lists}.

Expand the $f$ column on the left and the $g$ column on the right as in Lemma~\ref{lem:two_list_entries}. Each nonzero marginal has its own permitted completion. Hence the same coefficient bound holds with the product of the two profile bounds. For both retained totals above $.21476$ use Theorem~\ref{thm:two_list_distribution}. Otherwise the modulus is at most $Wx^{.21476+Y_*}$ and Lemma~\ref{lem:shifted_prime_discrepancy} applies. The local mean calculation of Lemma~\ref{lem:two_list_entries} leaves the harmonic pairing of the two retained arrays times the prime density $1/B_0$. After the normalization of Lemma~\ref{lem:two_root_normalization} its factor against $\nu^{35}$ is $s^{37}$, with $s^{35}$ for the retained coordinates and $s$ for each erasure. The two erased roots vary independently. The retained intervals are disjoint unless $l=j$, proving the formula.
\end{proof}

\begin{definition}[A mixed principal matrix]\label{def:two_root_matrix}
Use the columns $(Z_d,S_i),(G_d,E_i)$ for $i\le k$ in $K$, dividing each by its $N_l(f)$ when positive. Write $H_k$ for this Gram matrix, filling a zero column by a new orthogonal unit vector. Write $\rho_k,C_{kl}$ for the entries in Lemma~\ref{lem:fixed_mesh_forms}.
\end{definition}

\begin{lemma}[Simultaneous comparison]\label{lem:two_root_comparison}
For every $k$, $\rho_k I\le H_k\le\operatorname{diag}(C_{kl})$. The short block is $I$ and the mixed block is upper triangular.
\end{lemma}
\begin{proof}
We first justify using Lemma~\ref{lem:fixed_mesh_forms} along the sequence in Definition~\ref{def:two_root_limit}. For a single fixed combination $f$ of the profiles the columns before division by $N_l(f)$ have prime form $\langle L_f^2\rangle_x H_x$ in Definition~\ref{def:full_weight_prime_matrix}. The limiting diagonal masses after multiplication by $\|f\|^2$ are $N_l(f)^2$ by Definition~\ref{def:two_list_partition}. If $\|f\|=0$, all columns tend to zero in prime norm by the proof of Lemma~\ref{lem:two_root_extra}.

For nonzero norm, only the identity with the lower limit of the score in Theorem~\ref{thm:two_list_matrix} uses the minimizing sequence. The entry estimates of Theorem~\ref{thm:central_forms} and the proof of Theorem~\ref{thm:longer_central_comparison} hold before restriction to a sequence. The lower bound of Theorem~\ref{thm:interval_signed_lower} compares each fixed linear combination on primes. For the upper bound of Theorem~\ref{thm:interval_vector_bound}, apply Lemmas~\ref{lem:interval_short_products} and~\ref{lem:interval_vector_products} along the chosen sequence, then let the auxiliary error tend to zero. These are the form bounds used in Lemma~\ref{lem:fixed_mesh_forms}, with the last lower bound given by positivity. They therefore apply to every such limit.

Now use $f=Z_d+tG_d$ for fixed $t>0$. On $E_i$ the $Z_d$ column vanishes by the support margin in Definition~\ref{def:two_root_extension}. Give the $S_i$ columns arbitrary coefficients $u_i$ and the $E_i$ columns coefficients $v_i/t$. The latter columns with their coefficients are exactly $v_i$ times the $G_d$ columns. Let $t\downarrow0$ in both form inequalities. The short columns converge to the $Z_d$ columns, and their harmonic norms converge as well. Division by the positive lengths gives Definition~\ref{def:two_root_matrix}. Null columns may be filled as stated since $\rho_k<1<C_{kl}$. Finally apply Lemma~\ref{lem:two_root_entries}, using $T_{S_i}+T_{E_j}=.52497-e_{i-1}+e_j\le.52497$ for $i>j$.
\end{proof}

\begin{definition}[Weights for the two blocks]\label{def:two_root_weights}
Choose $x_k>0$. For $i,j\le k$ set $a_{ki}=(1-\rho_k)(C_{kS_i}-1)/(C_{kS_i}-\rho_k)$ and $c_{kj}=C_{kE_j}-\rho_k$. Put $\alpha=\sum_{k\ge i}x_k a_{ki}$ on $S_i$, $\gamma=(\sum_{k\ge j}x_k/c_{kj})^{-1}$ on $E_j$, each zero elsewhere.
\end{definition}

\begin{lemma}[Mixed term]\label{lem:two_root_mixed}
For the short by exterior block $D$ of $H_{909}$ and real vectors $u,v$ one has $2u^\top Dv\ge-\sum_i\alpha(S_i)u_i^2-\sum_j\gamma(E_j)v_j^2$.
\end{lemma}
\begin{proof}
Write $D_k$ for the leading $k$ by $k$ block and $J_k$ for the exterior block of $H_k$. Completing squares in the two inequalities of Lemma~\ref{lem:two_root_comparison} gives
\[
 \rho_k I+\frac{D_k^\top D_k}{1-\rho_k}\le J_k
 \le\operatorname{diag}(C_{kE_j})-D_k^\top\operatorname{diag}((C_{kS_i}-1)^{-1})D_k.
\]
Consequently $\operatorname{diag}(a_{ki}^{-1/2})D_k\operatorname{diag}(c_{kj}^{-1/2})$ has norm at most one by Definition~\ref{def:two_root_weights}. Apply its transpose to $(\sqrt{a_{ki}}u_i)_{i\le k}$. Triangularity gives
\[
 \sum_{j\le k}\frac{(D^\top u)_j^2}{c_{kj}}\le\sum_{i\le k}a_{ki}u_i^2.
\]
Multiply by $x_k$ and sum. Adding $\sum_j\gamma(E_j)v_j^2$ to the resulting left side and completing squares proves the claim.
\end{proof}

\begin{definition}[Prime functional]\label{def:two_root_prime}
With weights of Definition~\ref{def:two_root_weights} acting on the retained total put $\mathcal J(f,g)=2\langle\mathcal T f,\mathcal T g\rangle-\|\sqrt{1+\alpha}\,\mathcal T g\|^2-\|\sqrt\gamma\,\mathcal T f\|^2$. Set $H_d=2L_{G_d}L_{Z_d}-L_{Z_d}^2$.
\end{definition}

\subsection{Ordinary products with divisor sums}\label{subsec:two_root_ordinary}

\begin{definition}[Auxiliary divisor sums]\label{def:two_root_probes}
For $i\le35$ put $P_i(h)=\sum_{a\mid n+\alpha_i,(a,W)=1}\mu(a)h(t(a))$. Take smooth real $h$ supported on $[0,b_h]$ on the half-line, with $b_h<.15$. All smooth functions of lengths admit smooth compactly supported extensions across the coordinate planes.
\end{definition}

\begin{definition}[Ordinary matrix]\label{def:two_root_ordinary}
Let $P$ be a finite column starting with $1$. Other entries are sums of products of at most two factors from Definition~\ref{def:two_root_probes} at distinct positions with $\sum b_h<.2148$ per product. Put $X=\binom{L_F P}{L_R P}$ in two column blocks and $M=\lim_{d\downarrow0}\lim_{x\to\infty}\langle XX^\top\rangle_x$.
\end{definition}

\begin{definition}[Transform of a weight]\label{def:two_root_transform}
For a smooth weight $f$ on $m$ lengths use $z_j=1+\mathrm i\xi_j$ and $\widehat f(\xi)=(2\pi)^{-m}\int_{\mathbb R^m}f(u)e^{z\cdot u}\,\mathrm du$. In a product use independent variables for each weight and bilinear pairings without conjugation.
\end{definition}

\begin{lemma}[Exponential expansion]\label{lem:two_root_inversion}
For Definition~\ref{def:two_root_transform}, $f(u)=\int\widehat f(\xi)e^{-z\cdot u}\,\mathrm d\xi$ and $\widehat f$ decreases faster than any power.
\end{lemma}
\begin{proof}
Repeated integration by parts in a coordinate maximizing $|\xi_j|$ gives the decay. Insert $e^{-a|\xi|^2}$ with $a>0$ in the proposed integral. Integrating first in $\xi$ gives the convolution of $f(v)e^{\sum v_j}$ with $(4\pi a)^{-m/2}e^{-|v|^2/(4a)}$ at $u$, multiplied by $e^{-\sum u_j}$. Indeed the one-dimensional Gaussian transform has value $\sqrt{\pi/a}$ at zero by squaring and using polar coordinates, and derivative $-t/(2a)$ times itself by integration by parts at frequency $t$. Rescaling the convolution gives the claim as $a\downarrow0$ by dominated convergence on both sides.
\end{proof}

\begin{definition}[Local factors]\label{def:two_root_factors}
Write $s_1,s_2$ for the two root variables at one position, $S=s_1+s_2$ and $r(u)=u(S+u)/((s_1+u)(s_2+u))$. For zero, one or two auxiliary variables $u,v$ set the local factors to $1/S$, $r(u)/S$, $r(u)r(v)/(S r(u+v))$, respectively.
\end{definition}

\begin{definition}[Unrestricted integral]\label{def:two_root_integral}
For two length weights $f,g$ and an auxiliary product $\eta$ from expanding $PP^\top$, let $I_{\eta}(f,g)$ integrate the product of the transforms in Definition~\ref{def:two_root_transform} times the factors of Definition~\ref{def:two_root_factors} over all real frequencies. Use one factor per position.
\end{definition}

\begin{lemma}[Residue calculation]\label{lem:two_root_residues}
For $f,g\in\{F,R\}$, $\langle L_f L_g\eta\rangle_x$ equals $B_0^{36}$ times the mean over independent uniform residues above $w$, up to $o(1)$.
\end{lemma}
\begin{proof}
Use $w$ of Definition~\ref{def:admissible_small_primes}. Expand the root factors $\chi_{p,i}=(1-p\mathbf1_{p\mid n+\alpha_i})/(p-1)$ and the divisibilities of Definition~\ref{def:two_root_probes}. Every compatible term occupies one progression by the Chinese remainder theorem. Its normalized counting error before multiplication by $B_0^{36}$ is at most $W/x$. Incompatible terms vanish for either average. Each root tuple has product at most $x^{Y_*}$ and the number of assignments of its distinct prime factors is at most $36^{\omega(r)}=x^{o(1)}$ for product $r$, since $\omega(r)!\le r$. The absolute expansion costs at most $3^{\omega(r)}$ per tuple apart from bounded weights at fixed $d$. The two auxiliary products have strictly less than $.4296$ total length. Since $2Y_*+.4296=1$, multiplying the count by $WB_0^{36}/x=x^{-1+o(1)}$ gives $o(1)$. The argument also applies without the restriction on individual prime lengths.
\end{proof}

\begin{definition}[Harmonic product]\label{def:two_root_euler}
For $\ell=\log x$, $\Re z>0$ put $X_z(p)=p^{-z/\ell}$ and $Z_x(z)=\prod_{p>w}(1-X_z(p)/p)^{-1}$.
\end{definition}

\begin{lemma}[Harmonic limits]\label{lem:two_root_harmonic}
For fixed $\Re z>0$, $Z_x(z)/B_0\to1/z$. On compact subintervals of $(0,\infty)$ the measures $\sum_{p>w}p^{-1}\delta_{t(p)}$ converge against continuous functions to $\mathrm dt/t$.
\end{lemma}
\begin{proof}
The full product in Definition~\ref{def:two_root_euler} is $\sum_{n\ge1}n^{-1-z/\ell}$ by absolute convergence and unique factorization. Comparison with the integral on $[1,\infty)$ gives $\ell/z+O_z(1)$ since the derivative is absolutely integrable with bounded integral. Removing the primes through $w$ multiplies this by $\varphi(W)/W$ times $1+o(1)$, since $\sum_{p\le w}(\log p)/(\ell(p-1))=o(1)$.

Push the measures multiplied by $e^{-t}-e^{-2t}$ to $[0,1]$ by $t\mapsto e^{-t}$. For each integer $j\ge0$ their $j$th moments are
\[
 \log\frac{Z_x(j+1)}{Z_x(j+2)}+O(\sum_{p>w}p^{-2})\longrightarrow\log\frac{j+2}{j+1}.
\]
These are the corresponding moments for $\mathrm dt/t$ by integrating $e^{-ut}$ over $j+1\le u\le j+2$ first. Total masses are bounded. Continuous functions are uniformly approximated by their Bernstein polynomials, since the binomial proportion at parameter $v$ has mean $v$ and variance at most $1/(4n)$ for $n$ trials. Hence the weighted measures converge weakly. Approximate the interval endpoints from both sides by linear ramps and divide by the positive continuous weight there.
\end{proof}

\begin{lemma}[Unrestricted calculation]\label{lem:two_root_unrestricted}
Without the individual prime restriction, the limit in Lemma~\ref{lem:two_root_residues} is $I_{\eta}(f,g)$ on $35$ positions for every fixed $d$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:two_root_inversion} to the two extended length weights and all auxiliary factors. For fixed $x$ the resulting sums converge absolutely after taking the mean of the absolute terms. Indeed a nonempty choice at a prime $p>w$ has mean absolute coefficient $O(1/p)$ since $|\chi_{p,i}|\le1$ and its mean absolute value is $2/p$. Each such choice supplies at least $p^{-1/\ell}$. This justifies inversion before summing over all squarefree products.

At $p$ the root factors are $1+\sum_i X_{s_{1i}}\chi_{p,i}$ and $1+\sum_i X_{s_{2i}}\chi_{p,i}$ by product squarefreeness. Without auxiliary factors the local mean is $1+\sum_i X_{S_i}/p+O(p^{-2})$, since a match has mean $1/(p-1)$, distinct positions have product mean $-1/(p-1)^2$, and single factors have mean zero. In this calculation $S_i=s_{1i}+s_{2i}$. On the exceptional residue at $i$ the root product is $(1-X_{s_{1i}})(1-X_{s_{2i}})+O(1/p)$. Thus the correction to the local mean is
\[
 \frac1p\sum_i(1-X_{s_{1i}})(1-X_{s_{2i}})
 (\prod_{u\text{ at }i}(1-X_u)-1)+O(p^{-2}).
\]
All errors are uniform in the frequencies. Replace each first order monomial $cX_z/p$ by the factor $(1-X_z/p)^{-c}$. This changes the product by a relative $1+O(\sum_{p>w}p^{-2})$. The base term gives $Z_x(S_i)/B_0$ per position after normalization. A single correction $-X_u(1-X_{s_1})(1-X_{s_2})$ gives
\[
 \frac{Z_x(s_1+u)Z_x(s_2+u)}{Z_x(u)Z_x(S+u)}\longrightarrow r(u)
\]
by Lemma~\ref{lem:two_root_harmonic}. Two insertions multiply the two corrections in the product and divide by the factor for $u+v$ by expansion. This gives Definition~\ref{def:two_root_factors}.

For domination put $T=1+\sum|\xi_j|$ over all frequencies. The normalized base product is bounded by $(Z_x(2)/B_0)^{36}$. In the logarithm the corrections are bounded in absolute value by a constant times
\[
 1+\sum_p p^{-1-1/\ell}\min(1,T\log p/\ell)
 \ll 1+\log\frac{\sum_{n\ge1} n^{-1-1/\ell}}{\sum_{n\ge1}n^{-1-(1+T)/\ell}}
 \ll 1+\log(1+T).
\]
Use $\min(1,u)\ll1-e^{-u}$ in the Euler products and integral comparison for the two sums. The resulting polynomial bound is integrable against the rapidly decreasing transforms. At position $36$ the factor $1/S$ integrates to $\int e_d^2=1$ by $1/S=\int_0^\infty e^{-St}\,\mathrm dt$. Dominated convergence gives Definition~\ref{def:two_root_integral} on the other positions.
\end{proof}

\begin{lemma}[Removing large primes]\label{lem:two_root_cap}
The entry of $M$ in Definition~\ref{def:two_root_ordinary} for $f,g,\eta$ equals $I_{\eta}(f,g)-\sum_{i=1}^{35}\int_{.15}^{Y_*} I_{\eta}(f(\cdot+t e_i),g(\cdot+t e_i))\,\mathrm dt/t$, with $e_i$ a coordinate vector.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:two_root_residues} a root product has at most one prime $q>x^{.15}$, since $Y_*<.30$. This prime cannot occur in an auxiliary divisor or in the last position. If present on just one side it has zero mean. If present on both sides, all remaining roots have total length below $.15$ on each side. Removing $q$ thus leaves an unrestricted average with the two arguments translated by $t(q)$ in the chosen coordinates. Distinct positions contribute $O(\sum_{q>x^{.15}}q^{-2})$ by the distinct-position mean in Lemma~\ref{lem:two_root_unrestricted}. Equal positions contribute $1/(q-1)$, which may be replaced by $1/q$ with the same total error.

The transform of each translated extension acquires the factor $e^{-s_{ji}t(q)}$ in root $j$. Its modulus is at most one. The integrable bound in Lemma~\ref{lem:two_root_unrestricted} therefore gives uniform convergence in both translations, with continuous limiting integrals. Apply Lemma~\ref{lem:two_root_harmonic} to the sum of equal-position terms and subtract them. The resulting limit is independent of $d$ and of the shifts. In particular $M$ exists and is positive semidefinite as a limit of Gram matrices.
\end{proof}

\begin{definition}[One-position operator]\label{def:two_root_operator}
On the half-line set $f_y(t)=f(y+t)$ and $T_h f(t)=-\frac12\int_0^\infty(h'(|t-z|)+h'(t+z))f(z)\,\mathrm dz$. Use $\langle\cdot,\cdot\rangle_+$ for integration of the product on the half-line.
\end{definition}

\begin{lemma}[One auxiliary divisor]\label{lem:two_root_single}
In $I_{\eta}$ a position with no auxiliary factor pairs by $\langle f,g\rangle_+$, and one with weight $h$ pairs by $\langle T_h f,g\rangle_+$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_root_inversion} in this coordinate. For $f(t)=e^{-s_1t}$, $g(t)=e^{-s_2t}$ the first integral is $1/S$. For $h(t)=e^{-ut}$, split the first kernel in Definition~\ref{def:two_root_operator} at $t=z$. Integrating over the two triangles and then the second kernel gives
\[
 \frac u2(\frac1{S(s_1+u)}+\frac1{S(s_2+u)}+\frac1{(s_1+u)(s_2+u)})=\frac{r(u)}S.
\]
These agree with Definition~\ref{def:two_root_factors}. The exponentials have real decay rate one, and the extra frequency factor from differentiation is integrable against the transforms. Thus the identity can be integrated with all other positions held fixed.
\end{proof}

\begin{lemma}[Two auxiliary divisors]\label{lem:two_root_double}
The local pairing for weights $h,k$ equals
\[
 \langle T_h f,T_k g\rangle_++\int_0^\infty y\langle(T_{h_y}f_y)',(T_{k_y}g_y)'\rangle_+\,\mathrm dy.
\]
\end{lemma}
\begin{proof}
Use the exponentials in Lemma~\ref{lem:two_root_single} with $k(t)=e^{-vt}$. Put $A=\langle T_h f,T_k g\rangle_+$ and $C=\langle(T_h f)',(T_k g)'\rangle_+$. Differentiating the two integrals split at $t=z$ gives $(T_h f)'(0)=0$ and $(T_h f)''=u^2(T_h f-f)$, with the analogous identities for $T_k g$. Integration by parts and symmetry of each kernel yield
\[
 A+C/v^2=r(u)/S,\qquad A+C/u^2=r(v)/S.
\]
Translation multiplies the derivative pairing by $e^{-(S+u+v)y}$. With $D=S+u+v$, eliminate $A,C$ to obtain
\[
 A+C/D^2=\frac{u^2(D^2-v^2)r(v)-v^2(D^2-u^2)r(u)}{S D^2(u^2-v^2)}
 =\frac{r(u)r(v)}{S r(u+v)}.
\]
The last equality follows by substituting $r$ and clearing denominators, with equality at $u=v$ by continuity. The differentiated kernels have polynomial frequency bounds times the integrable exponential factors as in Lemma~\ref{lem:two_root_single}. Inverting in all variables proves the formula.
\end{proof}

\begin{definition}[Triangular weights]\label{def:two_root_triangle}
For $0<b<.15$ use $h(t)=(1-t/b)_+$ in the limiting forms of Section~\ref{subsec:two_root_ordinary}, with $b_h=b$. Allow $F,U$ in $L^2$ of ordinary length measure supported on the closed simplices of Definition~\ref{def:two_root_supports}.
\end{definition}

\begin{lemma}[Approximation of the forms]\label{lem:two_root_approximation}
For Definition~\ref{def:two_root_triangle}, the entries of $M$, the restricted inner products and $\mathcal J(G,Z)$ are limits of their smooth counterparts.
\end{lemma}
\begin{proof}
For triangular $h$, Definition~\ref{def:two_root_operator} gives
\[
 T_h f(t)=\frac1{2b}\int_{t-b}^{t+b} f(|z|)\,\mathrm dz,\qquad
 (T_{h_y}f_y)'(t)=\frac{\mathbf1_{y<b}}{2b}(f(t+b)-f(y+|t-b+y|)).
\]
The first map has norm at most one by averaging translations of the even extension. The second has norm at most $1/b$ by subtracting two translations of the even extension of $f_y$ and restricting the odd difference to the positive half-line. Thus the double pairing in Lemma~\ref{lem:two_root_double} has norm at most $1+\min(b,b_k)^2/(2b b_k)\le3/2$. The estimates hold for functions taking values in any real Hilbert space by the same integrations. Applying them one coordinate at a time bounds the whole product pairing. The translations in Lemma~\ref{lem:two_root_cap} are contractions and $\int_{.15}^{Y_*}\mathrm dt/t$ is finite.

Average the triangles against smooth probability densities on $(b-\eta,b)$ with $0<\eta<b/2$, supported away from the endpoints. The resulting weights are smooth on the half-line and linear near zero. Translation continuity in $L^2$ gives convergence in the two displayed formulas for almost every $y$. The norm bounds give dominated convergence in all pairings, first on finite sums of products, then by density. Approximate the two length functions by truncation inside the open simplices followed by smooth convolution. The marginal density of Lemma~\ref{lem:product_root_density} is at most one. Restriction is a contraction, and erasure and the finitely many interval weights are bounded. This proves the remaining convergences. Each smooth choice is fixed before taking the arithmetic limits.
\end{proof}

\subsection{A comparison for every admissible tuple}\label{subsec:two_root_cost}

\begin{definition}[Two quadratic forms]\label{def:two_root_forms}
Let $J=\operatorname{diag}(1,-1)$, $\Lambda X=(L_F,L_R)^\top$ selecting the constant entries of Definition~\ref{def:two_root_ordinary}, and $q_d=(L_{B_d},L_{B_d-C_d})^\top$. Put $N=\int (B,B-C)^\top(B,B-C)\,\mathrm d\tau^{35}$.
\end{definition}

\begin{definition}[Majorant parameters]\label{def:two_root_parameters}
Take a real $2$ by $2$ matrix $A$ and symmetric $D$ with $D,D-J$ positive definite. For a skew-symmetric $V$ of order $\dim P$, put $V_*$ with block rows $(0,V)$ and $(-V,0)$ and $S_0=\Lambda^\top A D^{-1} A^\top\Lambda$.
\end{definition}

\begin{definition}[Ordinary cost]\label{def:two_root_cost}
Put $S_1=\Lambda^\top(J+(A+J)(D-J)^{-1}(A+J)^\top)\Lambda+V_*$. For symmetric $T$ write $T_+$ for its positive part. Set $\mathcal D=\operatorname{tr}(S_0M)+\operatorname{tr}((M^{1/2}(S_1-S_0)M^{1/2})_+)+\operatorname{tr}((D+A+A^\top)N)$.
\end{definition}

\begin{lemma}[Pointwise majorant]\label{lem:two_root_majorant}
For $Q\ge S_0,S_1$ in the order of quadratic forms, $D_d=X^\top QX+2(\Lambda X)^\top A q_d+q_d^\top D q_d$ satisfies $D_d\ge\max(0,H_d)$.
\end{lemma}
\begin{proof}
Write $z=\Lambda X$ in Definition~\ref{def:two_root_forms}. By linearity $H_d=(z-q_d)^\top J(z-q_d)$ since the two coordinates are $L_{G_d}$ and $L_{G_d}-L_{Z_d}$. Also $X^\top V_*X=2L_FL_R P^\top V P=0$ by Definition~\ref{def:two_root_parameters}. Thus
\[
 \begin{aligned}
 D_d&=X^\top(Q-S_0)X+\|D^{1/2}q_d+D^{-1/2}A^\top z\|^2,\\
 D_d-H_d&=X^\top(Q-S_1)X\\
 &\quad+\|(D-J)^{1/2}q_d+(D-J)^{-1/2}(A+J)^\top z\|^2.
 \end{aligned}
\]
Both expressions are nonnegative by the two inequalities on $Q$.
\end{proof}

\begin{lemma}[Minimum ordinary charge]\label{lem:two_root_charge}
The infimum over $Q\ge S_0,S_1$ of $\lim_{d\downarrow0}\lim_{x\to\infty}\langle D_d\rangle_x$ is $\mathcal D$ of Definition~\ref{def:two_root_cost}.
\end{lemma}
\begin{proof}
The integrals of $q_d q_d^\top$ and $q_d(\Lambda X)^\top$ both tend to $N$ by Lemma~\ref{lem:two_root_normalization}, since $B_d$ and $B_d-C_d$ are $F$ and $R$ restricted to the same event. By Lemma~\ref{lem:two_root_cap} the remaining term tends to $\operatorname{tr}(QM)$.

Write $T=M^{1/2}(S_1-S_0)M^{1/2}$. Then $M^{1/2}(Q-S_0)M^{1/2}$ dominates both zero and $T$. Taking its diagonal in an eigenbasis of $T$ gives trace at least $\operatorname{tr}(T_+)$. For positive definite $M$, $Q=S_0+M^{-1/2}T_+M^{-1/2}$ attains the bound. For singular $M$ take this choice for $M+\eta I$, $\eta>0$. It is feasible for the same inequalities, and $Q\ge S_0\ge0$ gives $\operatorname{tr}(QM)\le\operatorname{tr}(Q(M+\eta I))$. The latter optimum converges to the claimed expression by continuity of the square root and positive part on their respective domains. This proves the infimum formula.
\end{proof}

\begin{definition}[Linear restriction terms]\label{def:two_root_residuals}
For a direct sum $h$ set $\mathcal T^* h=\sum_i h_i$ with the $i$th argument omitted from $h_i$. Put $h_F=\mathcal TU-\gamma\mathcal TF$, $h_U=\mathcal TF-(1+\alpha)\mathcal TU$. Put $\Delta=\mathcal J(F,U)-\mathcal J(G,Z)$, $m=\|B\|^2$, $n=\|C\|^2$, $j=\|B-C\|^2$.
\end{definition}

\begin{lemma}[Exact restriction loss]\label{lem:two_root_restriction}
One has $\Delta=2\langle B,\mathcal T^*h_F\rangle+2\langle C,\mathcal T^*h_U\rangle-\mathcal J(B,C)$.
\end{lemma}
\begin{proof}
By integration in position $i$, Definition~\ref{def:two_root_residuals} gives $\langle\mathcal T f,h\rangle=\langle f,\mathcal T^*h\rangle$. Insert $G=F-B$ and $Z=U-C$ in Definition~\ref{def:two_root_prime}. The two linear terms from the mixed product are $2\langle\mathcal T B,\mathcal T U\rangle$ and $2\langle\mathcal T C,\mathcal T F\rangle$. Those from the squares are $-2\langle\mathcal TB,\gamma\mathcal TF\rangle$ and $-2\langle\mathcal TC,(1+\alpha)\mathcal TU\rangle$. The remaining quadratic terms give $-\mathcal J(B,C)$.
\end{proof}

\begin{definition}[Excluded mass]\label{def:two_root_charges}
For $a>0$ and $r\in\{X_*,Y_*\}$ put $c(r)=35r-34(.21476)$ and $b(r,p)=35\sup_{0\le v\le r}(r-v)p(v)$. Set
\[
 R_{a,r}(h)=\int_{\mathcal C_0^c\cap\{\sum_i w_i\le r\}}(\sum_i w_i+35a)\sum_i \frac{|h_i|^2}{w_i+a}\,\mathrm d\tau^{35}.
\]
\end{definition}

\begin{definition}[Quadratic charges]\label{def:two_root_quadratic}
For $t>0$ put $k_F=b(Y_*,\gamma)+t c(Y_*)$ and $k_U=b(X_*,\alpha)+(1+t^{-1})c(X_*)$ in Definition~\ref{def:two_root_charges}.
\end{definition}

\begin{lemma}[Upper bound on the restriction loss]\label{lem:two_root_charges}
For $a,b,t>0$, $\Delta\le 2\sqrt{m R_{a,Y_*}(h_F)}+2\sqrt{n R_{b,X_*}(h_U)}+k_F m+k_U n$.
\end{lemma}
\begin{proof}
Use Cauchy's inequality with weights $w_i+a$ in $\mathcal T^*h_F$, then with $B$ on $\mathcal C_0^c\cap\{\sum_i w_i\le Y_*\}$. Indeed $B$ vanishes off this set by Definitions~\ref{def:two_root_supports} and~\ref{def:two_root_profiles}. The first linear term in Lemma~\ref{lem:two_root_restriction} is at most $2\sqrt{mR_{a,Y_*}(h_F)}$ by Definition~\ref{def:two_root_charges}. For the second term use $b,C$ and $\sum_i w_i\le X_*$ instead.

For $f=B,C$ and corresponding support $r=Y_*,X_*$, Cauchy's inequality on the erased coordinate bounds $|\mathcal T_i f|^2$ by $(r-v_i)_+\mathcal T_i(f^2)$ by Lemma~\ref{lem:product_root_density}, where $v_i=\sum_{j\ne i} w_j$. Multiplying by $p(v_i)\ge0$ and integrating gives $\|\sqrt p\,\mathcal T f\|^2\le b(r,p)\|f\|^2$. Without the weight, on the support of $f$ one has $\sum_i w_i>.21476$ by Definition~\ref{def:two_root_lists}. Hence $\sum_i(r-v_i)=35r-34\sum_i w_i\le c(r)$. Finally
\[
 -2\langle\mathcal TB,\mathcal TC\rangle\le t\|\mathcal TB\|^2+t^{-1}\|\mathcal TC\|^2.
\]
Substitute into $-\mathcal J(B,C)$ to get the coefficients of Definition~\ref{def:two_root_quadratic}.
\end{proof}

\begin{definition}[Small factors in a list]\label{def:two_root_tail}
For a set of positions $I$ write $v_I=\sum_{i\in I} w_i$, $A_I(y)$ for $A(y)$ on these positions and $T_I(y)=v_I-A_I(y)$. Omit $I$ on the full set. Put $u(y)=\max(.23977-1.5y,.21479-.5y)$.
\end{definition}

\begin{definition}[Subdivision of prime lengths]\label{def:two_root_bands}
Partition $[\epsilon,.057]$ into consecutive intervals $[a,b]$ with a common endpoint $h$ of two successive intervals. Above $h$ let $E_{ab}$ denote $A(a)>u(b)$ and $T(a)<2b$, excluding $A(a)>u(a)$ and $T(a)<2a$ jointly when $a>h$.
\end{definition}

\begin{definition}[Omitted position]\label{def:two_root_exception}
For $I$ omitting position $i$ and $a\ge h$ let $E_{ab,i}$ require $v_I>.21476$, $A_I(a)>u(b)$, $T_I(a)<1.5b$, $w_i>.5a$ and $v_I+w_i>u(a)+2a$. For $b\le h$ let $E_{ab,i}$ require only $T_I(a)<1.5b$.
\end{definition}

\begin{lemma}[Cover of excluded lists]\label{lem:two_root_cover}
For $\sum_i w_i\le Y_*$, $\mathcal C_0^c$ is contained in the union of $A(.057)>.1869$ and all $E_{ab},E_{ab,i}$ of Definitions~\ref{def:two_root_bands} and~\ref{def:two_root_exception}.
\end{lemma}
\begin{proof}
This cover bounds the nonnegative integrals in Lemma~\ref{lem:two_root_charges} and the three squared norms of Definition~\ref{def:two_root_residuals}. A failure at $.057$ implies the first event since the omitted lengths are nonnegative. Otherwise Definition~\ref{def:two_root_lists} and Definition~\ref{def:two_root_tail} give a full or retained list $I$ and $y\in[\epsilon,.057)$ such that
\[
 v_I>.21476,\qquad A_I(y)>u(y),\qquad T_I(y)<1.5y.
\]
For $y\le h$ use a band containing $y$ below $h$. Omitting any one position from the full list can only decrease $T$, so the small band event suffices.

For $y>h$ one has $A(y)>u(y)$. If $T(y)<2y$, the band containing $y$ satisfies $A(a)>u(b)$ and $T(a)<2b$ by monotonicity. Use the first band above $h$ satisfying these two inequalities. If its left endpoint exceeds $h$, the two excluded inequalities there would imply the same band test for the preceding interval, a contradiction. In the case $T(y)\ge2y$, the violating list must omit a position $i$. Then $w_i\ge T(y)-T_I(y)>.5y$ and $v_I+w_i>u(y)+2y\ge u(a)+2a$ since $u(y)+2y$ increases. This gives the stated exceptional event.
\end{proof}

\begin{lemma}[Density of the residual length]\label{lem:two_root_density}
Under $p(w_i)\,\mathrm d\tau$ for bounded nonnegative $p$, the density of $T_{\{i\}}(a)$ is bounded by $\|p\|_\infty+\|p\|_1/a$ for $\epsilon\le a\le.057$, with Lebesgue norms on $[0,Y_*]$.
\end{lemma}
\begin{proof}
Drop the prime cap for an upper bound. In Lemma~\ref{lem:dense_divisibility_law_of_large_factors} use cutoff $a$. The residual factor $D(t/a)$ is at most one since it is the probability of an empty list at length $t$. With no recorded prime above $a$ the density contribution is at most $p(t)$. For a nonempty list let $g_a(z)$ be the sum of the convolution powers of $\mathbf1_{[a,\infty)}(z)/z$ divided by the factorial of the order, starting at order one. The sum is locally finite. Multiplication by $z$ splits into the sum of the individual lengths. Symmetry of the factors cancels the order against the factorial, giving for $z\ge a$
\[
 zg_a(z)=1+\int_0^{z-a}g_a(v)\,\mathrm dv.
\]
Since $g_a$ vanishes below $a$, induction on consecutive intervals of length $a$ gives $g_a(z)\le1/a$. Integrating $p(t+z)g_a(z)$ for $0\le z\le Y_*-t$ contributes at most $\|p\|_1/a$ as required.
\end{proof}

\subsection{Numerical bounds for the restriction loss}\label{subsec:two_root_prices}

\begin{definition}[Scaled interval weights]\label{def:two_root_scaled}
In Section~\ref{subsec:two_root_prices} take $x_k:=17u_k/10$ in Definition~\ref{def:two_root_weights}, where $u_k$ is the value of $x_k$ in Definition~\ref{def:fixed_block_parameters}. Use $t=1/4$ in Definition~\ref{def:two_root_quadratic}.
\end{definition}

\begin{lemma}[Two uniform bounds]\label{lem:two_root_uniform}
For Definition~\ref{def:two_root_scaled}, $b(X_*,\alpha)\le.328384$ and $b(Y_*,\gamma)\le.776554$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:two_root_charges} take the values approached from above at the left endpoints, since the weights are constant there. The two suprema are the maxima over $1\le i\le909$ of
\[
 35(e_i-X_*)\alpha(S_i),\qquad 35(Y_*-e_{i-1})\gamma(E_i),
\]
respectively, using $2X_*=.52497$ and Definition~\ref{def:fixed_reflected_mesh}. For integer upper bounds put $H=10^{10}$. Start $P_i=Q_i=0$ separately at each $i$. For $k=i,\ldots,909$ add to $P_i,Q_i$, respectively,
\[
 \lceil H x_k\frac{(1-\rho_k)(C_{kS_i}-1)}{C_{kS_i}-\rho_k}\rceil,
 \qquad \lfloor\frac{H x_k}{C_{kE_i}-\rho_k}\rfloor.
\]
Here $Q_i>0$ from $k=909$ alone. For example $x_{909}=.0425$ and at $i=k=909$ the short argument is $.524987$, giving $a=.40004$ in Lemma~\ref{lem:interval_variable_cost}. The first increment is $1$. The second is the floor of $425000000/(4.025+.044r+.274r^2)$ with $r=2271/2300$ by Definition~\ref{def:interval_quadratic_cost}.

Put $d_i=10^6 e_i=\min(285200,262485+25i)$. For positive integers $p,q$ use $R_*(p,q)=\lfloor(p+q-1)/q\rfloor$. For each indicated range the two columns give the maxima of $R_*(35(d_i-262485)P_i,H)$ and $R_*(35(285200-d_{i-1})H,Q_i)$, respectively.
\[
 \begin{array}{c|rr}
 i & S_i & E_i\\ \hline
 1\text{--}88 &317891&180\\
 89\text{--}130 &328384&1554\\
 131\text{--}220 &324706&11843\\
 221\text{--}909 &271789&776554
 \end{array}
\]
To compute the entries use $10^6 x_k=17(10^5 u_k)$ from Lemma~\ref{lem:fixed_block_parameters}. In the first two groups insert the constants in Definition~\ref{def:fixed_row_groups}. In the other two groups substitute $(2d_k-524980)/46000$ and $(2d_i-524980)/46000$ in the exterior polynomial of Definition~\ref{def:fixed_exterior_entries}. For the short cost use Definition~\ref{def:fixed_short_entries} with argument $(d_k+524972-d_{i-1})/10^6$. In the middle range its index is $R_*(d_k-d_{i-1}-6528,250)$, starting the array of Definition~\ref{def:interval_short_multipliers} at zero. Take the larger of the current value and the new integer at each $i$ in the range, starting both columns at zero. Since $\alpha(S_i)\le P_i/H$ and $\gamma(E_i)\le H/Q_i$, dividing the column maxima by $10^6$ gives the bounds.
\end{proof}

\begin{definition}[Fixed majorant]\label{def:two_root_fixed}
In Definition~\ref{def:two_root_parameters} take
\[
 A=10^{-5}\begin{pmatrix}-99255&-4154\\7767&8883\end{pmatrix},\qquad
 D=10^{-3}\begin{pmatrix}44526&-32487\\-32487&46486\end{pmatrix}.
\]
\end{definition}

\begin{definition}[Cost before restriction]\label{def:two_root_base}
Let $\mathcal D_0$ be the sum of the first two traces in Definition~\ref{def:two_root_cost} with Definition~\ref{def:two_root_fixed}. Put $K_0=11.536624m+42.204929n+14.21279j$.
\end{definition}

\begin{lemma}[Combined charge]\label{lem:two_root_combined}
With $a=.0015$ and $b=.02$, one has $\mathcal D-\mathcal D_0+\Delta\le K_0+2\sqrt{mR_{a,Y_*}(h_F)}+2\sqrt{nR_{b,X_*}(h_U)}$.
\end{lemma}
\begin{proof}
For the choice in Definition~\ref{def:two_root_fixed} the upper left entries of $D$ and $D-J$ are positive. The determinants are $1014.430467$ and $1011.470467$, respectively, by Definition~\ref{def:two_root_fixed}. Thus both are positive definite. For the difference from Definition~\ref{def:two_root_base} use the matrix
\[
 D+A+A^\top=10^{-5}\begin{pmatrix}4254090&-3245087\\-3245087&4666366\end{pmatrix}.
\]
The off-diagonal entry of $N$ is $(m+j-n)/2$ by Definition~\ref{def:two_root_forms}. Taking the trace of the product gives
\[
 \mathcal D-\mathcal D_0=10.09003m+32.45087n+14.21279j.
\]
In Definition~\ref{def:two_root_charges} one has $c(Y_*)=2.68016$ and $c(X_*)=1.885135$. By Lemma~\ref{lem:two_root_uniform} we have $k_F\le.776554+2.68016/4=1.446594$ and $k_U\le.328384+5(1.885135)=9.754059$. Add Lemma~\ref{lem:two_root_charges} to the trace identity to obtain the bound.
\end{proof}

\subsection{Two profiles on a common mesh}\label{subsec:paired_mesh_profiles}

\begin{definition}[Factors on one coordinate]\label{def:paired_mesh_factors}
Put $h=10^{-4}$ and $[z]=10^{-10}\lfloor10^{10}z+1/2\rfloor$. On $[rh,(r+1)h)$ for $0\le r<2852$ set $g_l=[\sqrt{a_l}(1+a_l(r+1/2)h)^{-p_l}+b_l]$ with the entries of Lemma~\ref{lem:paired_mesh_factors}.
\end{definition}

\begin{lemma}[Size of the factors]\label{lem:paired_mesh_factors}
The factors of Definition~\ref{def:paired_mesh_factors} are nonincreasing and satisfy $.003<g_l<32$.
\end{lemma}
\begin{proof}
Use the columns in order from $l=1$ to $10$.
\[
 \begin{array}{c|rrrrrrrrrr}
 a_l&340&490&720&690&800&900&600&900&365&560\\
 b_l&.1&.5&.7&0&-.12&1.5&.3&.5&.65&.6\\
 p_l&1&1&1&1&1&1&.9&.85&.95&1.1
 \end{array}
\]
All exponents are positive, and rounding preserves order. The left endpoint values before rounding are at most $30+1.5$. For the lower bound use $\sqrt{340}/(1+900Y_*)^{1.1}>.03$ when $b_l\ge0$ and $\sqrt{800}/(1+800Y_*)-.12>.0034$ otherwise. Both estimates survive rounding. For $p_l=c/e$ the integer $10^{10}(g_l-b_l)$ can be found by comparing the $2e$th powers of its two half-integer endpoints with $10^{20e}a_l^e/(1+a_l(r+1/2)h)^{2c}$.
\end{proof}

\begin{definition}[Radial knots]\label{def:paired_mesh_knots}
For $f=F,U$ take $r_F=Y_*$ and $r_U=X_*$ from Definition~\ref{def:two_root_supports}. Round $.072+(r_f-.072)(1-(1-i/39)^{27/20})$ to the nearest multiple of $h$ for $0\le i<39$, and use $r_f$ itself at $i=39$.
\end{definition}

\begin{definition}[Radial values]\label{def:paired_mesh_heights}
On the knots of Definition~\ref{def:paired_mesh_knots} take $10^{10}H_{f,l}$ from Tables~\ref{tab:outer_initial_heights}, \ref{tab:outer_final_heights}, \ref{tab:inner_initial_heights} and~\ref{tab:inner_final_heights}. Read across rows, then down, with $40$ entries per $l$ in increasing $l$. Interpolate linearly and extend by zero off the knot interval.
\end{definition}

\begin{definition}[Pair of trial profiles]\label{def:paired_mesh_profiles}
In Definition~\ref{def:two_root_triangle} take $f=\sum_{l=1}^{10} H_{f,l}(w)\prod_{i=1}^{35}g_l(w_i)$ for $f=F,U$ from Definitions~\ref{def:paired_mesh_factors} and~\ref{def:paired_mesh_heights}. Use the prices of Definition~\ref{def:two_root_scaled}.
\end{definition}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{F,l}$ for $1\le l\le5$ in increasing knot order.}\label{tab:outer_initial_heights}
\begin{tabular}{rrrrr}
\hline
$-35963927696$&$-11855822513$&$-15002968223$&$-13842737649$&$-14768975357$\\
$-15960116497$&$-16475191192$&$-16774102099$&$-17326579542$&$-17651316631$\\
$-17550206285$&$-17238590617$&$-16823014013$&$-16279524806$&$-15573735924$\\
$-14730248866$&$-13887745853$&$-13003527506$&$-12075013456$&$-11127476765$\\
$-10019153082$&$-9036345104$&$-7849969954$&$-6772729474$&$-5720879847$\\
$-4961596478$&$-4093024079$&$-3986993787$&$-3179113816$&$-3171619528$\\
$-3124957810$&$-3513500002$&$-4223515246$&$-5042900607$&$-5064377524$\\
$-4310590607$&$-2762542861$&$-790596904$&$-877740663$&$1751517703$\\
$1387081596$&$1510326856$&$2729310500$&$2699651861$&$3263828862$\\
$3636054823$&$3763057026$&$3836813860$&$3944365596$&$4026670526$\\
$4077207952$&$4114485272$&$4136704335$&$4144590101$&$4130052382$\\
$4092003218$&$4047063135$&$3984708217$&$3909712953$&$3830488446$\\
$3720742432$&$3630037784$&$3481296534$&$3306976745$&$3103765126$\\
$2920953437$&$2647940728$&$2475906139$&$2148518614$&$1963044920$\\
$1756254371$&$1642531523$&$1724582339$&$1881467441$&$2097973362$\\
$2041392817$&$1825981967$&$1374971052$&$1341952975$&$160229542$\\
$174183063$&$334478349$&$403696553$&$348952921$&$388227731$\\
$394501186$&$383629564$&$353623936$&$327624471$&$305425518$\\
$290720515$&$281812029$&$274572491$&$270880184$&$270382321$\\
$273299082$&$279488913$&$289924096$&$302141285$&$314982940$\\
$327950673$&$339462035$&$348715858$&$348017239$&$348655325$\\
$358701915$&$364800343$&$353930152$&$337062752$&$330878500$\\
$333823507$&$311966693$&$296273727$&$221106980$&$141051884$\\
$70775551$&$2626734$&$-27421562$&$-4282691$&$7058199$\\
$-8125509647$&$-7709583417$&$-6416103297$&$-7781173010$&$-8038997354$\\
$-7443967669$&$-7093751440$&$-7154388286$&$-6954006555$&$-6787220263$\\
$-6552353959$&$-6405126405$&$-6078038930$&$-5702014397$&$-5272582991$\\
$-4720732451$&$-4158015087$&$-3469867404$&$-2769234118$&$-2125372649$\\
$-1478701445$&$-855767309$&$-96820604$&$619096465$&$1461314608$\\
$2562939325$&$3559812454$&$4130953945$&$3863024122$&$3845598841$\\
$3774970414$&$3105333004$&$2656348589$&$964432145$&$-1385018554$\\
$-2524402613$&$-4366508729$&$-5191389585$&$-4684531465$&$923810136$\\
$2388745848$&$2540211306$&$2190617941$&$3058895567$&$3368946644$\\
$3158262540$&$3041303089$&$3266523526$&$3385357003$&$3504779298$\\
$3556993878$&$3631030764$&$3567274201$&$3416981292$&$3160925544$\\
$2734501715$&$2192946698$&$1399705480$&$469970504$&$-554162180$\\
$-1689795235$&$-2932168453$&$-4472986345$&$-5958747406$&$-7648739264$\\
$-10066817345$&$-12466769580$&$-14038932939$&$-14287463326$&$-15246982326$\\
$-16892478859$&$-17011525094$&$-18764766214$&$-15714991828$&$-11198260653$\\
$-7298670937$&$-807261430$&$3657710234$&$734802178$&$-3207196436$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{F,l}$ for $6\le l\le10$ in increasing knot order.}\label{tab:outer_final_heights}
\begin{tabular}{rrrrr}
\hline
$-8947619$&$-9450515$&$-9240340$&$-9209441$&$-9332945$\\
$-8542573$&$-7630359$&$-6997424$&$-6396620$&$-5823029$\\
$-5296516$&$-4885230$&$-4489372$&$-4152734$&$-3864610$\\
$-3610909$&$-3417718$&$-3239432$&$-3100481$&$-3018233$\\
$-2969707$&$-2967144$&$-2914063$&$-2807357$&$-2678422$\\
$-2531053$&$-2257229$&$-1990942$&$-1750432$&$-1587190$\\
$-1424744$&$-1256849$&$-1209317$&$-1093372$&$-1224163$\\
$-1211452$&$-1283226$&$-1260654$&$-1366365$&$-420672$\\
$-101561228$&$-41519825$&$-138404005$&$-135967511$&$-182844112$\\
$-216820892$&$-227270417$&$-234854715$&$-245290310$&$-253290051$\\
$-258112603$&$-262839493$&$-266634717$&$-269863852$&$-271688641$\\
$-271664343$&$-271831383$&$-270413711$&$-268430133$&$-267169376$\\
$-263419898$&$-262705162$&$-255902381$&$-247146001$&$-234266337$\\
$-222122608$&$-198883782$&$-188886946$&$-161944221$&$-148966910$\\
$-131665270$&$-126333995$&$-144661216$&$-176062616$&$-222168094$\\
$-233039299$&$-226995350$&$-184070000$&$-188168624$&$-27483587$\\
$8498020$&$6399213$&$5967472$&$6746933$&$6964483$\\
$6848465$&$6613493$&$6660219$&$6658543$&$6607030$\\
$6470405$&$6346500$&$6181534$&$6007075$&$5813740$\\
$5586836$&$5374267$&$5114381$&$4853665$&$4637454$\\
$4422308$&$4292341$&$4077293$&$3871759$&$3607410$\\
$3260842$&$2681886$&$2332237$&$1900586$&$1601068$\\
$1175191$&$1010247$&$1147020$&$1716286$&$2796875$\\
$3315052$&$3815222$&$3617925$&$3610930$&$825739$\\
$2051950075$&$563564549$&$546777144$&$453089923$&$420546194$\\
$420389691$&$403945113$&$383450678$&$370140108$&$350908782$\\
$322152027$&$291718566$&$262277552$&$233514641$&$204941347$\\
$177084759$&$152486291$&$129795059$&$108985836$&$90383417$\\
$71712365$&$56789567$&$40958436$&$28507817$&$17435828$\\
$10243049$&$2648516$&$4312256$&$-412247$&$2246277$\\
$3580783$&$8733107$&$15677231$&$24065888$&$27468346$\\
$24951197$&$17417730$&$5508084$&$8862009$&$-12244996$\\
$4924328671$&$44208879$&$-3785813996$&$-2635341855$&$-4229106405$\\
$-5632172378$&$-6296993978$&$-6359432649$&$-6649274855$&$-6879823516$\\
$-7182735288$&$-7440780220$&$-7741900113$&$-8035406024$&$-8310850599$\\
$-8611346603$&$-8891316986$&$-9203934662$&$-9470950707$&$-9665222651$\\
$-9794875527$&$-9879373981$&$-9879105234$&$-9706940723$&$-9610004223$\\
$-9716341058$&$-9628773816$&$-9325893308$&$-8596466022$&$-8229567761$\\
$-7778215226$&$-6846278944$&$-5907386432$&$-4038842960$&$-2046964177$\\
$-556325993$&$940738081$&$1685803594$&$1321401732$&$104200614$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{U,l}$ for $1\le l\le5$ in increasing knot order.}\label{tab:inner_initial_heights}
\begin{tabular}{rrrrr}
\hline
$5228571880$&$-145727350694$&$-106767718337$&$-62762694410$&$-23581638673$\\
$-17499894728$&$-24208123147$&$-28643595000$&$-29035193056$&$-28356835246$\\
$-27944631377$&$-27431986693$&$-26254892864$&$-24680242812$&$-23089233474$\\
$-21663917180$&$-19995106307$&$-18642766014$&$-17163431331$&$-15439441926$\\
$-14008409122$&$-12243434870$&$-10780814985$&$-9424272626$&$-7601736740$\\
$-6776096044$&$-4899532922$&$-3796110567$&$-2012006515$&$-963969521$\\
$106890670$&$561173389$&$1703474146$&$3260088260$&$3464397359$\\
$4341853868$&$519319617$&$3711963127$&$-1561478768$&$1383419707$\\
$-1577108476$&$1658977151$&$113798102$&$6212467241$&$4580601586$\\
$3803128182$&$4506728287$&$4708007508$&$4825093552$&$4865740178$\\
$4928341099$&$4990411618$&$4961668461$&$4916270808$&$4862659943$\\
$4812156617$&$4736485141$&$4694370152$&$4624422596$&$4516065908$\\
$4430128850$&$4288918967$&$4169385651$&$4086112711$&$3880569541$\\
$3846789798$&$3599018992$&$3474941568$&$3207140709$&$3062583233$\\
$2820415775$&$2671716312$&$2225573421$&$2063013155$&$1849620066$\\
$1349667470$&$1599936570$&$22236610$&$1420877623$&$-394558500$\\
$393034565$&$-481385583$&$-118735317$&$1179688979$&$1043939922$\\
$813549179$&$629649519$&$423126604$&$375549932$&$319560030$\\
$281933706$&$241072063$&$211857589$&$200091021$&$198238611$\\
$197954756$&$213063585$&$227310244$&$247645662$&$274880146$\\
$297471094$&$330092152$&$362946947$&$397308697$&$443671260$\\
$476022520$&$509589062$&$535111743$&$563700478$&$588776994$\\
$579658622$&$566178811$&$510981950$&$537708792$&$533637660$\\
$547891527$&$502257560$&$274670116$&$370277789$&$181163796$\\
$-8916593937$&$-6085955388$&$-15975832226$&$-14177593757$&$-21754195655$\\
$-22351533227$&$-17524765139$&$-14207320740$&$-13217106518$&$-13361108079$\\
$-12305672912$&$-11859100956$&$-10486037498$&$-9626211071$&$-8833458080$\\
$-7805463314$&$-6701537538$&$-5748544787$&$-4498612767$&$-3258593324$\\
$-2037174286$&$-673016178$&$749066634$&$2001998648$&$3717810468$\\
$4841288513$&$5790990642$&$6781921427$&$7648935178$&$8690270180$\\
$9079729322$&$9603053018$&$8987407302$&$10070187950$&$10933867691$\\
$12339282836$&$14269496707$&$7109369887$&$10633293415$&$13224151483$\\
$3975896925$&$2158681189$&$6617324607$&$4156878569$&$7213994605$\\
$8552294044$&$7307435724$&$6583771941$&$6540920763$&$7085063458$\\
$6973352154$&$7214071658$&$6757279033$&$6508745124$&$6196077558$\\
$5651453886$&$4848234246$&$4063764299$&$2899851322$&$1502272545$\\
$51066319$&$-1887904287$&$-4060400103$&$-6328656255$&$-9516315831$\\
$-12111820980$&$-14760919310$&$-17446566858$&$-20272412623$&$-23556945868$\\
$-25424609881$&$-27685048622$&$-26498986655$&$-30051695737$&$-32460560574$\\
$-36154091850$&$-39773058473$&$-20762601929$&$-32656424447$&$-24411934863$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{U,l}$ for $6\le l\le10$ in increasing knot order.}\label{tab:inner_final_heights}
\begin{tabular}{rrrrr}
\hline
$-15437966$&$-4059322$&$-10798742$&$-18505104$&$-19561965$\\
$-16841472$&$-13825396$&$-10870685$&$-9373388$&$-8421113$\\
$-7278654$&$-6425449$&$-5382132$&$-4679300$&$-4168245$\\
$-3701260$&$-3367461$&$-3183874$&$-3015772$&$-2953644$\\
$-2910166$&$-2938076$&$-2943176$&$-3102968$&$-3126803$\\
$-3265966$&$-3360590$&$-3497649$&$-3588636$&$-3684864$\\
$-3604231$&$-3617530$&$-3242586$&$-3549023$&$-3390310$\\
$-3045438$&$-2366123$&$-752544$&$-1582026$&$406005$\\
$262794156$&$-264856047$&$12611082$&$-424584705$&$-331735588$\\
$-251112155$&$-316643831$&$-336397127$&$-337562663$&$-340121979$\\
$-340767798$&$-345023764$&$-338186145$&$-332087182$&$-326902688$\\
$-322820130$&$-316740428$&$-316781767$&$-313603038$&$-308146588$\\
$-305498533$&$-298087391$&$-292178063$&$-292088227$&$-275848464$\\
$-281675505$&$-264702143$&$-262180333$&$-242389597$&$-236920524$\\
$-220933087$&$-220975415$&$-179543331$&$-172297716$&$-155486399$\\
$-100103523$&$-139169308$&$40878448$&$-138108330$&$72110284$\\
$4647751$&$12947622$&$12078996$&$7763089$&$10585030$\\
$10385723$&$10073635$&$9925539$&$9429161$&$9450465$\\
$9016290$&$8869412$&$8329625$&$7874322$&$7467892$\\
$7064975$&$6601133$&$6305454$&$5933893$&$5565434$\\
$5279968$&$4937465$&$4579125$&$4435070$&$3918593$\\
$3812984$&$3445421$&$3335013$&$2996467$&$2822239$\\
$2596798$&$2695975$&$2242345$&$2469956$&$2132723$\\
$1171328$&$1012421$&$-1363044$&$1000016$&$-2347233$\\
$272426857$&$8008341922$&$5359916190$&$2381854311$&$764528818$\\
$509035773$&$696530833$&$797966292$&$747265952$&$677883740$\\
$619423444$&$565433727$&$500124100$&$433277826$&$373645892$\\
$323415718$&$273536064$&$235320639$&$198181832$&$161362266$\\
$132445102$&$101730545$&$77695471$&$57708783$&$32383760$\\
$22603817$&$1472208$&$-8807336$&$-26314801$&$-34428083$\\
$-41820223$&$-40009737$&$-47249051$&$-58426298$&$-56012179$\\
$-62486833$&$-22801677$&$-47866661$&$77464$&$-17955380$\\
$1275859283$&$12440016573$&$15273136829$&$-9436069550$&$276274242$\\
$2184295957$&$-1315542892$&$-2162730034$&$-3277866947$&$-3201707100$\\
$-4120851329$&$-4489772108$&$-5311362762$&$-5928541085$&$-6526297502$\\
$-7154519090$&$-7900747282$&$-8478804352$&$-9192312882$&$-9832318566$\\
$-10404236158$&$-10987689906$&$-11602091072$&$-12149367613$&$-12836975105$\\
$-13266401163$&$-13428032057$&$-13641509955$&$-13655698561$&$-13734528387$\\
$-13085758647$&$-12490152056$&$-11062010562$&$-11384159407$&$-11214665339$\\
$-11183942261$&$-10994738239$&$-4892856602$&$-7918741687$&$-5223452159$\\
\hline
\end{tabular}
\end{table}

\begin{definition}[Upper marginal]\label{def:paired_upper_marginal}
Put $e=10^{-54}$. Take $m_r=1$ for $0\le r\le1500$. For $1500<r\le2852$ set $z=(r-1500)/(r+1500)$ and $m_r=1-e\lfloor10^{-12}\sum_{j=0}^{64}\lfloor 2\cdot10^{66}z^{2j+1}/(2j+1)\rfloor\rfloor$. Let $m^+$ interpolate $m_r$ at $rh$.
\end{definition}

\begin{lemma}[Comparison of marginal products]\label{lem:paired_upper_marginal}
For $\delta=1.6\cdot10^{-7}$ and $w\le Y_*$ we have $(1-\delta)\prod_i m^+(w_i)\le\prod_i m(w_i)\le\prod_i m^+(w_i)$.
\end{lemma}
\begin{proof}
For the marginal $m$ in Lemma~\ref{lem:product_root_density}, expand $\log((1+z)/(1-z))$ in odd powers. In Definition~\ref{def:paired_upper_marginal} we have $0<z<.311$. The omitted terms sum to at most $2(.311)^{131}/(131(1-.311^2))<10^{-66}$. Both floors together cost at most $e+65\cdot10^{-66}$. Thus $0\le m_r-m(rh)<2e$. On cells above $.15$ convexity and the bound $m''(t)\le.15^{-2}$ give
\[
 0\le m^+(t)-m(t)\le2e+h^2/(8\cdot.15^2)<.35\delta\le\delta m^+(t),
\]
where $1-\log(.2852/.15)>.35$. On all other cells both functions equal one. At most one coordinate exceeds $.15$ since $Y_*<.30$, so the product obeys the same relative bounds.
\end{proof}

\begin{definition}[Erased heights]\label{def:paired_erased_heights}
For $f$ in Definition~\ref{def:paired_mesh_profiles} put $H_{f,l}^*(v)=\int_0^{Y_*} g_l(t)m^+(t)H_{f,l}(v+t)\,\mathrm dt$. Use $\mathcal T^+$ and $\|\cdot\|_+$ for erasure and norms with the upper marginal of Definition~\ref{def:paired_upper_marginal}.
\end{definition}

\begin{lemma}[Integration in the erased coordinate]\label{lem:paired_erased_heights}
Each $H_{f,l}^*(h(q+s))$ is a polynomial of degree at most three in $s$ on $(0,.85)$ and $(.85,1)$ for integers $q\ge0$.
\end{lemma}
\begin{proof}
For a fixed height $H=H_{f,l}$ write $H_j(t)=H(h(j+t))$ on $0<t<1$. By Definition~\ref{def:paired_mesh_knots}, only the last cell for $U$ has an interior break, at $t=.85$. Put $P_j(s)=\int_0^s H_j(t)\,\mathrm dt$ and $D_j(s)=\int_0^s tH_j(t)\,\mathrm dt$. On an affine piece $H_j(t)=a+bt$ take differences of $at+bt^2/2$ and $at^2/2+bt^3/3$ at the endpoints, respectively. Splitting at $1-s$ gives
\[
 \begin{aligned}
 G_j(s)&=\int_0^1 H(h(j+s+t))\,\mathrm dt=P_j(1)-P_j(s)+P_{j+1}(s),\\
 K_j(s)&=\int_0^1 tH(h(j+s+t))\,\mathrm dt\\
 &=D_j(1)-D_j(s)+D_{j+1}(s)+P_{j+1}(s)-sG_j(s).
 \end{aligned}
\]
Writing $g_{l,r}$ for the cell values of Definition~\ref{def:paired_mesh_factors}, Definition~\ref{def:paired_erased_heights} gives
\[
 H_{f,l}^*(h(q+s))=h\sum_{r=0}^{2851}g_{l,r}\{m_r G_{r+q}(s)-(m_r-m_{r+1})K_{r+q}(s)\}.
\]
Each $G_j$ has degree at most two and each $K_j$ has degree at most three on both intervals. This proves the claim for every $q$.
\end{proof}

\begin{definition}[Cell weights for a pair]\label{def:paired_cell_weights}
For $1\le l,p\le10$ let $L,D$ be polynomials whose coefficients at $r=0,\ldots,2851$ are $hg_{l,r}g_{p,r}m_r$ and $hg_{l,r}g_{p,r}(m_r-m_{r+1})$. Write $(P)_j$ for the coefficient of degree $j$, zero for $j<0$.
\end{definition}

\begin{definition}[Density of a cell sum]\label{def:paired_fractional_density}
For $k=34,35$ set $B_k(t)=\sum_{a=0}^k(-1)^a\binom{k}{a}(t-a)_+^{k-1}/(k-1)!$. Write $W_{lp,k}(q,s)$ for the density in $s$ of $\sum_{i=1}^k w_i=h(q+s)$ under $\prod_{i=1}^k g_l(w_i)g_p(w_i)m^+(w_i)\,\mathrm dw_i$.
\end{definition}

\begin{lemma}[Cell sum formula]\label{lem:paired_fractional_density}
For $0<s<1$ and $0\le q<2852$, $W_{lp,k}(q,s)=\sum_{b=0}^{k-1} B_k(b+s)\{(L^k)_{q-b}-(b+s)(L^{k-1}D)_{q-b}\}$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_fractional_density} write $w_i=h(r_i+t_i)$ with $0<t_i<1$. For Lebesgue measure on the unit cube, inclusion and exclusion on $t_i>1$ gives the volume below sum $x$ as $\sum_{a=0}^k(-1)^a\binom{k}{a}(x-a)_+^k/k!$. Differentiation gives $B_k$. Conditional on sum $b+s$, the mean of any $t_i$ is $(b+s)/k$ by symmetry.

The site weights in Definition~\ref{def:paired_cell_weights} are $(L)_{r_i}-t_i(D)_{r_i}$. Two nonzero slopes would force $\sum_i r_i\ge3000>q$. Thus the constant term gives $(L^k)_{q-b}$. The $k$ choices of a single slope give $-(b+s)(L^{k-1}D)_{q-b}$ after averaging. Summation against $B_k(b+s)$ gives the formula.
\end{proof}

\begin{definition}[Prime integrals for the upper marginal]\label{def:paired_prime_integrals}
For $f,g=F,U$ put $I_f=\|f\|_+^2$ and $T_{fg}(p)=\langle\mathcal T^+ f,p\mathcal T^+ g\rangle_+$. Write $T_f=T_{ff}(1)$, $C_*=2T_{FU}(1)$, $G_*=T_{FF}(\gamma)$ and $A_*=T_{UU}(1+\alpha)$ with Definition~\ref{def:two_root_weights}.
\end{definition}

\begin{definition}[Cell integral]\label{def:paired_cell_integral}
With Definition~\ref{def:paired_fractional_density} let $\mathcal I_k(Z)$ sum $\int_0^1 Z_{lp}(h(q+s))W_{lp,k}(q,s)\,\mathrm ds$ over $1\le l,p\le10$ and $0\le q<2852$.
\end{definition}

\begin{lemma}[Reduction to one variable]\label{lem:paired_prime_integrals}
For $Z_{lp}=H_{f,l}H_{f,p}$ and $Z'_{lp}=aH^*_{f,l}H^*_{g,p}$ we have $I_f=\mathcal I_{35}(Z)$ and $T_{fg}(a)=35\mathcal I_{34}(Z')$.
\end{lemma}
\begin{proof}
Expand the product of the two sums in Definition~\ref{def:paired_mesh_profiles} with the norm in Definition~\ref{def:paired_prime_integrals}. The factors on the $35$ coordinates give exactly the density in Definition~\ref{def:paired_cell_integral}. For an erasure the integral over the missing coordinate changes each height into the function of Lemma~\ref{lem:paired_erased_heights}. There are $35$ equal contributions with $34$ retained factors, giving both identities.

For each $q$ split $[0,1]$ at $.85$, and for $q\ge2397$ also at $.10,.35,.60,.70$. This includes every price endpoint by Definitions~\ref{def:fixed_reflected_mesh} and~\ref{def:reflected_intervals}. Take each price at the midpoint of the subinterval. For $0\le a<c\le1$ on one such piece, the moments for Lemma~\ref{lem:paired_fractional_density} are
\[
 \int_a^c s^j B_k(b+s)\,\mathrm ds=
 \sum_{t=0}^b\frac{(-1)^t\binom{k}{t}}{(k-1)!}
 \sum_{i=0}^{k-1}\binom{k-1}{i}(b-t)^{k-1-i}\frac{c^{i+j+1}-a^{i+j+1}}{i+j+1}.
\]
This follows by the binomial theorem with $0^0=1$. The degree of the two erased heights together is at most six. The single slope increases the required order to seven, so the moments through $j=7$ evaluate both cell integrals.
\end{proof}

\begin{definition}[Erasure errors]\label{def:paired_erasure_errors}
With $\delta$ of Lemma~\ref{lem:paired_upper_marginal} put $d_f=\delta\sqrt{(r_f-.15)I_f}$ for the two radii in Definition~\ref{def:paired_mesh_knots}. Set $J^+=C_*-G_*-A_*$.
\end{definition}

\begin{lemma}[Change of the erased measure]\label{lem:paired_erasure_errors}
For $f=F,U$ one has $\|\mathcal T f-\mathcal T^+ f\|_+\le d_f$, with the difference supported on retained totals at most $r_f-.15$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:two_root_erasure} only erased lengths $t>.15$ contribute to the difference. The support bound follows from $v+t\le r_f$. By Lemma~\ref{lem:paired_upper_marginal}, $0\le m^+-m\le\delta m^+$ and $m^+\le1$. Cauchy's inequality bounds the squared difference at position $i$ by $\delta^2(r_f-.15)\mathcal T_i^+(f^2\mathbf1_{w_i>.15})$. The events $w_i>.15$ are disjoint on the support. After summation and integration the upper bound is $d_f^2$ by Definition~\ref{def:paired_erasure_errors}.
\end{proof}

\begin{lemma}[Change of prime integral]\label{lem:paired_prime_error}
We have $J^+-\mathcal J(F,U)\le 2\delta\sqrt{T_FT_U}+2d_F\sqrt{T_U}+2d_U\sqrt{T_F+T_U-C_*}+2d_Fd_U+d_U^2$.
\end{lemma}
\begin{proof}
First change the retained measure in Definition~\ref{def:two_root_prime}, keeping $\mathcal T^+$ in both slots. Each subtracted square decreases. Lemma~\ref{lem:paired_upper_marginal} and Cauchy's inequality bound the loss on the mixed term by $2\delta\sqrt{T_FT_U}$.

Next put $e_f=\mathcal T f-\mathcal T^+f$. On the support of either error both prices vanish since $Y_*-.15<.23977$. The second change is therefore
\[
 2\langle e_F,\mathcal T^+U\rangle+2\langle e_U,\mathcal T^+(F-U)\rangle+2\langle e_F,e_U\rangle-\|e_U\|^2.
\]
The true norms are bounded by the upper marginal norms. Apply Lemma~\ref{lem:paired_erasure_errors} to the errors and use $\|\mathcal T^+(F-U)\|_+^2=T_F+T_U-C_*$ for the second term. Adding the first loss gives the inequality.
\end{proof}

\begin{lemma}[Values for the upper marginal]\label{lem:paired_prime_values}
In Section~\ref{subsec:paired_mesh_profiles}, $J^+>.9984762623$, $I_F<1.011414$ and $I_U<1.170488$.
\end{lemma}
\begin{proof}
For each $l,p$ form $L,D$ of Definition~\ref{def:paired_cell_weights}. Starting at $P=1$ repeat $P\gets PL$ through power $35$, keeping degrees below $2852$. At powers $33,34$ also take $PD$. For each product use $(AB)_r=\sum_{i=0}^r(A)_i(B)_{r-i}$. For the two erased heights use the sums of Lemma~\ref{lem:paired_erased_heights}. Substitute the resulting coefficients and the moments of Lemma~\ref{lem:paired_prime_integrals} in Lemma~\ref{lem:paired_fractional_density}. For each radial product $\sum_j z_j s^j$ and moment $M_j=\int_a^c s^j B_k(b+s)\,\mathrm ds$, add
\[
 \sum_{j=0}^6 z_j\{(L^k)_{q-b}M_j-(L^{k-1}D)_{q-b}(bM_j+M_{j+1})\}.
\]
Use $z_j=0$ beyond the degree and include the price in $z_j$. Sum over pieces, $b,q$ and ordered pairs, multiplying by $35$ only for $k=34$. With the prices of Definition~\ref{def:two_root_scaled} this gives the following values, each within $2\cdot10^{-11}$.
\[
 \begin{array}{c|rc|r}
 I_F&1.011413465790&I_U&1.170487494835\\
 T_F&1.030384210588&T_U&1.102845824343\\
 C_*&2.109716225752&G_*&.004328536735\\
 A_*&1.106911426571&J^+&.998476262446
 \end{array}
\]
Here are integer rounding details for these sums. Use the unit $e$ in Definition~\ref{def:paired_upper_marginal}. Round the coefficients of $H_j,G_j,K_j$ toward zero. Round down the site arrays $L,D$, their single-factor versions with $g_{p,r}$ replaced by one, each polynomial convolution, each of the two sums for an erased height, and the moments after rational evaluation. Round down each summand of $\alpha$ and $1/\gamma$ on its intervals and the final reciprocal defining $\gamma$. Keep the remaining sums and products exact.

The sums of the absolute site coefficients are below $4$, and below $2$ for single factors, by summing $hg_{l,r}^2$ and $hg_{l,r}$ for each column. Thus the coefficient sum error at power $t\le35$ is at most $(2t-1)2852\cdot4^{t-1}e<6\cdot10^{25}e$ by the product rule for errors. The moment sums over $b$ are at most one, or $35$ with the factor $b+s$. For each piece and order the resulting vector over $q$ has absolute sum below $36\cdot4^{35}<5\cdot10^{22}$ and error below $3\cdot10^{27}e$, including the $35$ moment roundings.

The cell coefficients for $H_j$ have modulus below $15$, and for $G_j,K_j$ below $128$ by the displayed primitives. The two sums for an erased coefficient have error below $(2\cdot2852\cdot128+6)e<10^6e$ and combined modulus below $513$. In the price sums the rounded denominator exceeds $1/200$ by the last summand, so price errors are below $(909\cdot200^2+1)e<4\cdot10^7e$. With $\alpha<8$ and $\gamma<103$ by the same interval sums, a coefficient of a priced product has modulus below $2\cdot10^8$. Its error is below $6\cdot10^{13}e$ by multiplying out at most four terms. For each of the six later and two earlier pieces, sum the errors over the seven orders. The total per integral is less than
\[
 35\cdot100\cdot7\cdot8(2\cdot10^8\cdot3\cdot10^{27}+5\cdot10^{22}\cdot6\cdot10^{13})e<10^{-12}.
\]
Even after doubling the mixed integral and subtracting the two squares, these errors and decimal rounding are below the indicated tolerance. The first and last rows give the asserted inequalities.
\end{proof}

\begin{lemma}[Prime score before restriction]\label{lem:paired_prime_lower}
The pair of Definition~\ref{def:paired_mesh_profiles} satisfies $\mathcal J(F,U)>.99847577$.
\end{lemma}
\begin{proof}
From Lemma~\ref{lem:paired_prime_values} one has $d_F<5.917\cdot10^{-8}$ and $d_U<5.806\cdot10^{-8}$. Its table gives $T_F<1.030385$, $T_U<1.102846$ and $T_F+T_U-C_*<.023514$. Hence Lemma~\ref{lem:paired_prime_error} gives
\[
 \begin{aligned}
 10^7(J^+-\mathcal J(F,U))&<3.2\sqrt{1.030385\cdot1.102846}+1.1834\sqrt{1.102846}\\
 &\quad+1.1612\sqrt{.023514}+.000001<4.84.
 \end{aligned}
\]
Thus $\mathcal J(F,U)>.9984762623-.000000484>.99847577$.
\end{proof}

\subsection{An ordinary majorant for the pair of profiles}\label{subsec:paired_ordinary_majorant}

\begin{definition}[Six triangular weights]\label{def:paired_probe_radii}
Take $b_l$ in the order $.0128,.026,.0448,.0768,.0908,.1468$ for $1\le l\le6$. Write $P_{il}=P_i((1-t/b_l)_+)$ with Definitions~\ref{def:two_root_probes} and~\ref{def:two_root_triangle}.
\end{definition}

\begin{definition}[Column of ordinary probes]\label{def:paired_probe_column}
For $P$ of Definition~\ref{def:two_root_ordinary} use $1$, then $\sum_i P_{il}$ in the order of Definition~\ref{def:paired_probe_radii}, then $\sum_{i\ne j}P_{il}P_{jp}$ for $l\le p$ with $b_l+b_p<.2148$ in lexicographic order. Both position indices range from $1$ to $35$.
\end{definition}

\begin{definition}[Ordinary coefficient matrix]\label{def:paired_ordinary_matrix}
Let $Q$ be symmetric of order $50$. Read the upper triangle of $10^{15}Q$ across successive matrix rows from Tables~\ref{tab:ordinary_leading_outer}, \ref{tab:ordinary_upper_outer}, \ref{tab:ordinary_middle_outer}, \ref{tab:ordinary_lower_outer}, \ref{tab:ordinary_final_outer}, \ref{tab:ordinary_leading_difference}, \ref{tab:ordinary_middle_difference}, \ref{tab:ordinary_final_difference} in order, reading across each printed line before moving down.
\end{definition}

\begin{definition}[Skew coupling]\label{def:paired_skew_matrix}
Use the same order as in Definition~\ref{def:paired_ordinary_matrix} for the strict upper triangle of $10^{15}V$ in Tables~\ref{tab:coupling_initial} and~\ref{tab:coupling_final}. Take $V$ skew-symmetric of order $25$ in Definition~\ref{def:two_root_parameters}.
\end{definition}

\begin{lemma}[Two positive differences]\label{lem:paired_ordinary_matrix}
For Definitions~\ref{def:two_root_fixed}, \ref{def:paired_ordinary_matrix} and~\ref{def:paired_skew_matrix}, both $Q-S_0$ and $Q-S_1$ are positive definite.
\end{lemma}
\begin{proof}
The pair counts for successive first indices in Definition~\ref{def:paired_probe_column} are $6,5,4,2,1,0$. Thus $P$ has $25$ entries, with both orders of the positions included also for $l=p$. The two constant coordinates selected by $\Lambda$ are $1,26$. By Definitions~\ref{def:two_root_parameters} and~\ref{def:two_root_cost}, for $u=0,1$ subtract $uV_*$ from $Q$ and subtract
\[
 uJ+(A+uJ)(D-uJ)^{-1}(A+uJ)^\top
\]
on the two constant coordinates to obtain $Q-S_u$. The inverse is the adjugate divided by the corresponding determinant in Lemma~\ref{lem:two_root_combined}.

Use the common denominators $d_0=338143489\cdot10^{15}$ and $d_1=1011470467\cdot10^{15}$. Starting at $W=d_u(Q-S_u)$ and $p=1$, take $z=W_{kk}$ at step $k=1,\ldots,50$. Before setting $p=z$, record $\lfloor10^{16}z/(pd_u)\rfloor$ and replace the trailing entries simultaneously by
\[
 W_{ij}\gets(zW_{ij}-W_{ik}W_{kj})/p\qquad(i,j>k).
\]
Taking the least recorded integer in each consecutive group of ten gives
\[
 \begin{array}{c|rrrrr}
 u &1\text{--}10&11\text{--}20&21\text{--}30&31\text{--}40&41\text{--}50\\ \hline
 0&1321&1428&1880&1011&1113\\
 1&1319&1427&1879&1118&1274
 \end{array}
\]
Indeed, division of the updated submatrix by $zd_u$ gives the Schur complement of the previous matrix divided by $pd_u$. Thus $z/(pd_u)$ is the next diagonal pivot of $Q-S_u$. The displayed positive minima prove positive definiteness in both cases.
\end{proof}

\begin{lemma}[A trace bound]\label{lem:paired_ordinary_trace}
For the profiles of Definition~\ref{def:paired_mesh_profiles} and the matrices of Section~\ref{subsec:paired_ordinary_majorant}, $\mathcal D_0\le\operatorname{tr}(QM)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:paired_ordinary_matrix} in the infimum of Lemma~\ref{lem:two_root_charge}. Subtract the common term $\operatorname{tr}((D+A+A^\top)N)$ to obtain the claim by Definition~\ref{def:two_root_base}. Lemma~\ref{lem:two_root_approximation} justifies the limiting triangular weights.
\end{proof}

\begin{table}[p]
\centering
\caption{Entries $1$ through $160$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_leading_outer}
\begin{tabular}{rrrr}
\hline
$1046363096763006$&$7643129293889$&$-7978675619018$&$-10547237488851$\\
$-7396637458389$&$-3655879693209$&$10519744810718$&$-63302736150$\\
$-205995944236$&$-90895960231$&$223539361146$&$24197220147$\\
$-303964503555$&$416918922222$&$-358947960091$&$-263238214744$\\
$255452564117$&$292829646716$&$722849933336$&$-556772790417$\\
$594518580824$&$-238018081930$&$1573119269407$&$-1854823145702$\\
$690530436781$&$-215074827835313$&$-36060917620866$&$37634792183315$\\
$49364451930088$&$34343879133104$&$16804263328268$&$-48520984236824$\\
$293491304751$&$989322410963$&$422241857291$&$-1054387193228$\\
$-96089614549$&$1406838356316$&$-1968114648517$&$1660434444147$\\
$1182665132919$&$-1171876445889$&$-1321600310308$&$-3385922501109$\\
$2654641434935$&$-2738738523379$&$1045757957951$&$-7354427055928$\\
$8733073000845$&$-3315500928957$&$1302998579736$&$-1359948768247$\\
$-1734473697101$&$-1171238538262$&$-556513090084$&$1624975638396$\\
$-9855812920$&$-38312108802$&$-14269042929$&$38270062223$\\
$1259406248$&$-47815975709$&$71760706984$&$-56526227720$\\
$-36660100242$&$38462536615$&$42079622602$&$119287714499$\\
$-100183942857$&$93864012852$&$-30285915390$&$258628341995$\\
$-313107660367$&$124492638540$&$-1187303444941$&$-437088353680$\\
$451779154320$&$246848521612$&$-76051967358$&$-175905873950$\\
$366007518420$&$-1348918390$&$28637767298$&$-1251506265$\\
$-13104340928$&$14724889181$&$-6023538230$&$-26383597246$\\
$-7203129375$&$-34435943792$&$14535407920$&$32040316726$\\
$-19376866814$&$58982655572$&$16608791199$&$-49689824890$\\
$-33130512067$&$89619174296$&$-84384568285$&$1419584388004$\\
$1811479995439$&$1223931407172$&$582757688936$&$-1700602211739$\\
$10287166139$&$39990792192$&$14889067314$&$-39971655440$\\
$-1371818475$&$50036356994$&$-74964818286$&$59181994112$\\
$38611778449$&$-40277402637$&$-44335765818$&$-124572502394$\\
$104592398175$&$-98585884493$&$32119954845$&$-270306969891$\\
$326820588172$&$-129433158651$&$1238848167354$&$455994659487$\\
$-471310408508$&$-257280568075$&$79569046343$&$183886029757$\\
$-382772670860$&$1409990473$&$-29885685041$&$1310471984$\\
$13657574116$&$-15373325538$&$6319410497$&$27523750052$\\
$7541430723$&$36028581580$&$-15192342846$&$-33567090258$\\
$20214086349$&$-61496855498$&$-17556276508$&$51998430786$\\
$34485252218$&$-93562624780$&$88254663160$&$2407272695051$\\
$1696995323432$&$846995571583$&$-2430058562081$&$14496239335$\\
$46326487465$&$20782412388$&$-50847057654$&$-6125891550$\\
$70103414004$&$-94802611542$&$82881883323$&$62427488895$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $161$ through $320$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_upper_outer}
\begin{tabular}{rrrr}
\hline
$-59241286305$&$-69429479125$&$-164856480116$&$125830063187$\\
$-138815774130$&$57729622567$&$-359926936600$&$421344625874$\\
$-153402517816$&$1614858025152$&$573004691811$&$-588122302758$\\
$-317816428557$&$103300813086$&$251367092532$&$-526999201940$\\
$1486973888$&$-36450947902$&$1184409140$&$16445457325$\\
$-19639344807$&$9529202208$&$32919145201$&$11979517449$\\
$50377793653$&$-20368728778$&$-48979844573$&$25179562124$\\
$-74785455624$&$-33596146103$&$73388789847$&$38218365424$\\
$-118233716754$&$120115188891$&$1246240803323$&$648363593928$\\
$-1833259837189$&$10803707474$&$27833075062$&$15355251702$\\
$-34229848687$&$-7362275214$&$51962379918$&$-63420102378$\\
$61418765508$&$51833112289$&$-45801638245$&$-56320716752$\\
$-115736093836$&$79360926014$&$-103271511724$&$51275185685$\\
$-254212716179$&$287892953026$&$-95084811496$&$1116313148941$\\
$380636893936$&$-387590457858$&$-207033576067$&$71063976103$\\
$182120959234$&$-384413908148$&$774079709$&$-23386169363$\\
$440530010$&$10388449226$&$-13284668809$&$7514968502$\\
$20619308388$&$9826647259$&$37276212686$&$-14482955452$\\
$-37611267185$&$16560891882$&$-47816939176$&$-30927195382$\\
$54758456368$&$21564069114$&$-79023793606$&$86659914508$\\
$354473030319$&$-986842807656$&$5638747392$&$11533860621$\\
$7936117845$&$-16351351042$&$-5349399464$&$27572003737$\\
$-30135830544$&$32703740245$&$31021497609$&$-25231471060$\\
$-33366220951$&$-57478334644$&$35109133348$&$-56690043849$\\
$32800993590$&$-128001867220$&$138510976518$&$-38592389666$\\
$541427022218$&$176838997303$&$-178453357441$&$-93007109348$\\
$35312457168$&$94009121459$&$-200278490428$&$263765875$\\
$-10487137514$&$50174379$&$4493742845$&$-6346203524$\\
$4254038646$&$8941122867$&$5639254504$&$19720268670$\\
$-7343135052$&$-20691075564$&$7605219997$&$-21101496420$\\
$-19783204188$&$29214076857$&$7724154220$&$-37272244213$\\
$44757519737$&$2760966171617$&$-15904599273$&$-35562465703$\\
$-22457025124$&$47705228347$&$13662641496$&$-77541500044$\\
$88107671648$&$-91901772152$&$-84116876995$&$70054909772$\\
$90863926784$&$165184729218$&$-105482982583$&$158233625528$\\
$-87342960419$&$366407529111$&$-402535700974$&$119040562731$\\
$-1567938940832$&$-520462697549$&$527021560178$&$276897157715$\\
$-101753123156$&$-266733343398$&$566602190231$&$-889704436$\\
$31309048971$&$-330482664$&$-13578470105$&$18501898796$\\
$-11721358560$&$-27034934453$&$-15433055990$&$-55506575798$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $321$ through $480$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_middle_outer}
\begin{tabular}{rrrr}
\hline
$20969006010$&$57511044050$&$-22481597108$&$63297885908$\\
$52512870053$&$-81998559210$&$-25189667922$&$109191494561$\\
$-127042319489$&$95243164$&$219014118$&$135198459$\\
$-285452467$&$-71469434$&$447313288$&$-525908646$\\
$526176260$&$451549747$&$-400209632$&$-483342200$\\
$-987391401$&$641699493$&$-863876608$&$446086330$\\
$-2158806424$&$2434436940$&$-800613482$&$9529942736$\\
$3190773720$&$-3236556456$&$-1736563167$&$589175234$\\
$1563947406$&$-3299725616$&$5364183$&$-191784962$\\
$1831451$&$85813152$&$-111523887$&$65429262$\\
$167553582$&$88425015$&$321077081$&$-123394712$\\
$-326483220$&$138179240$&$-395627507$&$-279014145$\\
$472843589$&$170248815$&$-659514238$&$739440646$\\
$1368751573$&$326151904$&$-1139907064$&$173073637$\\
$1117064128$&$-2169877116$&$1330505326$&$492726639$\\
$-761268628$&$-685650506$&$-3218522008$&$3343737413$\\
$-2252748703$&$164085030$&$-6923271625$&$8981096511$\\
$-4127358832$&$33020624704$&$13240117071$&$-13895057627$\\
$-7693631438$&$2194558500$&$4382821631$&$-8968351185$\\
$56282331$&$-926861210$&$63051481$&$430218474$\\
$-432609270$&$110164706$&$884858729$&$96414069$\\
$807937043$&$-382050857$&$-658228059$&$598125749$\\
$-1905079902$&$29441663$&$1133509598$&$1246081935$\\
$-2698706420$&$2140786986$&$192303224$&$-413237708$\\
$-94168170$&$633720689$&$-762067644$&$744887398$\\
$623797959$&$-562311429$&$-669737052$&$-1416819364$\\
$943748929$&$-1218115308$&$607031968$&$-3091099610$\\
$3514855099$&$-1187411976$&$13732068531$&$4638659495$\\
$-4713758677$&$-2538807174$&$847230610$&$2227875872$\\
$-4691977654$&$8350098$&$-280962622$&$3543764$\\
$126392659$&$-161346631$&$91457928$&$247006073$\\
$123146012$&$455099444$&$-176454840$&$-459066740$\\
$201340722$&$-580690942$&$-379337339$&$669066509$\\
$258920348$&$-956710808$&$1053595842$&$1129906713$\\
$33212808$&$-1407816972$&$2121012604$&$-1668324848$\\
$-1097833444$&$1128245470$&$1271096531$&$3496315089$\\
$-2973155496$&$2829273996$&$-928645361$&$7613444530$\\
$-9182297179$&$3599108797$&$-34694100982$&$-12829200486$\\
$13270995524$&$7220708391$&$-2262727650$&$-5167039316$\\
$10764672264$&$-40933562$&$845498627$&$-38907629$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $481$ through $640$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_lower_outer}
\begin{tabular}{rrrr}
\hline
$-384554558$&$433261264$&$-178101117$&$-779254219$\\
$-208703897$&$-1012930072$&$427798499$&$944109334$\\
$-569212126$&$1732399342$&$492121967$&$-1461501442$\\
$-974643567$&$2640544961$&$-2487311171$&$202392115$\\
$-338878212$&$38126859$&$-401513896$&$-654775379$\\
$401342165$&$651775598$&$389473226$&$241186626$\\
$726040055$&$-821938014$&$960932474$&$-507732440$\\
$-442987466$&$-2687805084$&$-22099198$&$-163615467$\\
$-252488626$&$-169901034$&$-949614873$&$2157617050$\\
$12541047$&$-47506604$&$20373420$&$32594026$\\
$16046292$&$-74381339$&$73744802$&$-114950811$\\
$-239036559$&$60342474$&$317977484$&$9055907$\\
$-111875300$&$536807612$&$-376383659$&$234299750$\\
$39334308$&$-435167579$&$2194180539$&$-2607960757$\\
$2601837491$&$2296679272$&$-1949620627$&$-2504899632$\\
$-4773254170$&$3222080883$&$-4498352436$&$2347652338$\\
$-10572725951$&$11773768644$&$-3645108484$&$45581541636$\\
$15432848815$&$-15691453228$&$-8284154858$&$2978666053$\\
$7612303890$&$-16130261710$&$31003192$&$-946194863$\\
$17262839$&$413211499$&$-544248516$&$324588218$\\
$827729092$&$420034659$&$1571324119$&$-603421447$\\
$-1606313784$&$670018803$&$-1913998599$&$-1388704153$\\
$2313812608$&$823100294$&$-3231468577$&$3634909505$\\
$3989553954$&$-3095955494$&$-1996328490$&$2074476187$\\
$2325797592$&$6524024318$&$-5623570688$&$5257103413$\\
$-1665789176$&$14206400581$&$-17199207458$&$6799173443$\\
$-64814798671$&$-24098694713$&$24955763198$&$13578768919$\\
$-4243931555$&$-9596236142$&$19985162324$&$-79018934$\\
$1596381842$&$-76710174$&$-725917211$&$812516542$\\
$-326644761$&$-1474959070$&$-376816430$&$-1876843810$\\
$796909725$&$1738960308$&$-1070717478$&$3267971282$\\
$864929205$&$-2703980467$&$-1858580524$&$4959971852$\\
$-4626929269$&$3091781224$&$2742280933$&$-2311009514$\\
$-2997416348$&$-5643966300$&$3824783520$&$-5380956204$\\
$2818903327$&$-12528642233$&$13920524224$&$-4262873474$\\
$53779925151$&$18230724521$&$-18542454650$&$-9757158812$\\
$3545822649$&$9009747409$&$-19111933201$&$37565505$\\
$-1121199845$&$22078616$&$487248263$&$-644020480$\\
$385871627$&$980758845$&$495287085$&$1862688421$\\
$-714551067$&$-1906506200$&$791811175$&$-2259919555$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $641$ through $800$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_final_outer}
\begin{tabular}{rrrr}
\hline
$-1654054255$&$2742819969$&$969545956$&$-3825661481$\\
$4309916564$&$3122984189$&$-2234065275$&$-3328278748$\\
$-4188964183$&$1915158873$&$-5072157343$&$3597340115$\\
$-9640102161$&$9387246405$&$-1387500800$&$37304973700$\\
$10975125129$&$-10810899842$&$-5213003754$&$2611054839$\\
$7433406413$&$-16125267710$&$1362415$&$-591361798$\\
$-21191504$&$222625835$&$-424470810$&$394505023$\\
$451140519$&$529972536$&$1632784404$&$-561259073$\\
$-1832765018$&$457319040$&$-1121980897$&$-2149870791$\\
$2455402015$&$92980694$&$-2418142797$&$3550277922$\\
$1799816391$&$2391942561$&$4015854226$&$-2368098886$\\
$3999567311$&$-2379608396$&$8950947918$&$-9606031033$\\
$2592656433$&$-37695375807$&$-12162531483$&$12240915206$\\
$6360223376$&$-2448664544$&$-6617131388$&$14114896661$\\
$-15787542$&$712198126$&$386701$&$-303746139$\\
$438706984$&$-304238096$&$-601663605$&$-407086665$\\
$-1394061010$&$514451564$&$1473272781$&$-521321603$\\
$1432485023$&$1446099175$&$-2068891789$&$-492683457$\\
$2566869370$&$-3145528340$&$3590225028$&$4668439244$\\
$-2404204233$&$5639066217$&$-3820082655$&$10758990744$\\
$-10654664437$&$1763941807$&$-41823649304$&$-12771394138$\\
$12691827364$&$6168431536$&$-2996814422$&$-8170509486$\\
$17690245922$&$-10019029$&$720499035$&$11025056$\\
$-276175530$&$487565140$&$-422657032$&$-570710452$\\
$-553756592$&$-1780454177$&$624124442$&$1974467169$\\
$-538004138$&$1366632845$&$2231425787$&$-2668342973$\\
$-233412576$&$2810622925$&$-3923929329$&$11295671407$\\
$-8702177525$&$9428574938$&$-3834092614$&$24637018833$\\
$-28951259682$&$10655952987$&$-110846729717$&$-39474790986$\\
$40545733584$&$21940797591$&$-7083625122$&$-17159458746$\\
$35948622999$&$-104333617$&$2518551025$&$-84736569$\\
$-1138358282$&$1350247780$&$-644030633$&$-2279591024$\\
$-806456160$&$-3431170645$&$1393037612$&$3321476858$\\
$-1736275302$&$5170847671$&$2225157570$&$-4993648684$\\
$-2671391926$&$8137562176$&$-8201714961$&$8372914538$\\
$-6503182327$&$1223144795$&$-18819174457$&$23686961317$\\
$-10233468373$&$88075551047$&$34212513852$&$-35705667306$\\
$-19642348168$&$5814645294$&$12278703630$&$-25314216152$\\
$131404645$&$-2340707641$&$139829728$&$1078630337$\\
$-1132499764$&$358295715$&$2205779282$&$368840274$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $801$ through $960$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_leading_difference}
\begin{tabular}{rrrr}
\hline
$2324583705$&$-1047186318$&$-2016649812$&$1534757726$\\
$-4805634575$&$-461057739$&$3303318483$&$2980419388$\\
$-7001311724$&$5958957715$&$9993703051$&$-5469788937$\\
$21322289881$&$-23057606480$&$6202680000$&$-88227466290$\\
$-29990864398$&$30514045971$&$15668251158$&$-6231049583$\\
$-15353797958$&$32769074691$&$-68824079$&$1868961266$\\
$-47493986$&$-783823854$&$1078244442$&$-686343920$\\
$-1623535993$&$-847515051$&$-3208811150$&$1218790378$\\
$3337208156$&$-1302022049$&$3670073415$&$3045619733$\\
$-4736130577$&$-1495783752$&$6415086927$&$-7420817672$\\
$4330378364$&$-9100541143$&$7996287397$&$-44567996$\\
$32276258646$&$8433582567$&$-8049778155$&$-3439573252$\\
$2435364773$&$7299785313$&$-16067254137$&$-13261505$\\
$-397537433$&$-39419869$&$115153552$&$-356975738$\\
$433179053$&$245839655$&$584526049$&$1661416867$\\
$-536457820$&$-1954305556$&$337071769$&$-676475070$\\
$-2568927713$&$2525440202$&$-311092992$&$-1966430903$\\
$3499021608$&$54016404177$&$-62831675908$&$22367290545$\\
$-240311594468$&$-85256774546$&$87504042568$&$47047362551$\\
$-15602235626$&$-37745235890$&$79280579210$&$-224719790$\\
$5435486043$&$-182110136$&$-2434594016$&$2933491753$\\
$-1451088871$&$-4900527898$&$-1805322188$&$-7591197513$\\
$3057567546$&$7418976940$&$-3745865118$&$11094236680$\\
$5211482516$&$-11067029604$&$-5616910328$&$17661319205$\\
$-18081261339$&$75485950637$&$-29470104089$&$287121241159$\\
$104649785184$&$-107969531502$&$-58868955217$&$18325523145$\\
$43029833938$&$-89707296879$&$308730153$&$-6801777582$\\
$276895529$&$3104465270$&$-3538965254$&$1513295996$\\
$6236524379$&$1839845413$&$8476097673$&$-3536293303$\\
$-7977946614$&$4628981881$&$-14007237956$&$-4497669979$\\
$12261343612$&$7696007024$&$-21475353643$&$20611751532$\\
$14272754724$&$-110861987164$&$-43067517433$&$44956279745$\\
$25404545002$&$-6638827772$&$-14441427082$&$29350720823$\\
$-155584064$&$2912897443$&$-160186186$&$-1392415996$\\
$1392394679$&$-354756991$&$-2770643465$&$-394274867$\\
$-2651344876$&$1238188297$&$2159192226$&$-1934240169$\\
$6145282467$&$-36015003$&$-3732022086$&$-3951455366$\\
$8608251199$&$-6891222630$&$44736805944486$&$7485353349602$\\
$-7815299470974$&$-10362002339159$&$-7288169133809$&$-3619037441164$\\
$10398524089333$&$-62367769946$&$-200512892487$&$-89484919091$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $961$ through $1120$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_middle_difference}
\begin{tabular}{rrrr}
\hline
$219095957453$&$25185159773$&$-300154786004$&$408464721816$\\
$-354551281050$&$-263485955661$&$253047872111$&$292897554858$\\
$709862371595$&$-543616148301$&$589831074439$&$-240792361060$\\
$1546881045027$&$-1817583645630$&$669713515004$&$1328077661600$\\
$-1386384060721$&$-1772422598180$&$-1199957330306$&$-572867077680$\\
$1670189368027$&$-10091112836$&$-38901631329$&$-14598299256$\\
$39038237759$&$1493539535$&$-49096716531$&$73194503287$\\
$-58072444005$&$-38214227559$&$39616967582$&$43812754432$\\
$121859575290$&$-101907941830$&$96849090346$&$-32028907994$\\
$264544922107$&$-319302712302$&$125895453346$&$1447442819496$\\
$1851445403784$&$1254159112301$&$599937150893$&$-1748120108038$\\
$10535224338$&$40611877448$&$15236315185$&$-40780425920$\\
$-1616899424$&$51382334858$&$-76473897503$&$60806051170$\\
$40239046306$&$-41490195692$&$-46149533696$&$-127281324738$\\
$106408418982$&$-101712761024$&$33941205132$&$-276531807355$\\
$333349789714$&$-130927592429$&$2463195988105$&$1738323178167$\\
$870110464509$&$-2494388409586$&$14832935193$&$47283571897$\\
$21256422416$&$-52013835154$&$-6412508996$&$71946654845$\\
$-96975601562$&$85099211446$&$64583830361$&$-60866249153$\\
$-71870739477$&$-168649402843$&$128566259590$&$-143164334726$\\
$60123758224$&$-368638611080$&$430612732299$&$-155659485693$\\
$1276100994748$&$664797491667$&$-1879283080095$&$11045107235$\\
$28602656591$&$15697012232$&$-35116742751$&$-7534457227$\\
$53296265396$&$-65069579435$&$63018992282$&$53341703074$\\
$-46951861162$&$-58056455008$&$-118541085815$&$81520032124$\\
$-106465632952$&$52935714977$&$-260652159213$&$294836261927$\\
$-96870620850$&$363292677989$&$-1011729402045$&$5772928210$\\
$11982270517$&$8127265286$&$-16853525374$&$-5428134234$\\
$28298140706$&$-31066069039$&$33568752033$&$31801270633$\\
$-25847679492$&$-34269755937$&$-59048570611$&$36357850526$\\
$-58401095118$&$33638424954$&$-131576910404$&$142439432271$\\
$-39694443911$&$2831016564615$&$-16279982108$&$-36787773018$\\
$-22990710218$&$49094478626$&$13899651069$&$-79579442685$\\
$90683508251$&$-94333866007$&$-86340725925$&$71795409045$\\
$93430959717$&$169553496991$&$-108907789517$&$163043332342$\\
$-89747791334$&$376372085219$&$-413424027911$&$122024441323$\\
$97157179$&$225550045$&$137907609$&$-292810593$\\
$-72802246$&$458265521$&$-539612437$&$539359563$\\
$464170848$&$-409572864$&$-498050085$&$-1010226088$\\
$659899561$&$-891110340$&$460214160$&$-2211738543$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $1121$ through $1275$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_final_difference}
\begin{tabular}{rrrr}
\hline
$2491040283$&$-814379813$&$1379164423$&$335196438$\\
$-1157418687$&$164670532$&$1150680948$&$-2202650606$\\
$1371195899$&$535616736$&$-793296031$&$-731286883$\\
$-3283339427$&$3377301956$&$-2324942650$&$212160946$\\
$-7070799079$&$9131892863$&$-4158764041$&$196131300$\\
$-423541291$&$-96164058$&$649253179$&$-781266001$\\
$763605457$&$641923780$&$-575662449$&$-690795099$\\
$-1448955042$&$969035982$&$-1256778252$&$627416512$\\
$-3165710481$&$3594226508$&$-1206224422$&$1153256737$\\
$40566237$&$-1447037728$&$2164476890$&$-1715519307$\\
$-1144993398$&$1163764645$&$1323321313$&$3575387995$\\
$-3024922572$&$2918730701$&$-981100327$&$7794332345$\\
$-9372452741$&$3643569661$&$201523589$&$-346532954$\\
$51623034$&$-410377993$&$-660372414$&$406602247$\\
$659640736$&$409030019$&$219405325$&$746068615$\\
$-827070724$&$1005187453$&$-560791263$&$-423648673$\\
$2253112794$&$-2680652002$&$2672186219$&$2361969734$\\
$-2000540585$&$-2579569025$&$-4898376035$&$3317031519$\\
$-4635918774$&$2418475034$&$-10857871600$&$12083624061$\\
$-3728482608$&$4070538502$&$-3183430168$&$-2082986771$\\
$2140261304$&$2421594563$&$6671384199$&$-5720055245$\\
$5421559666$&$-1761687360$&$14542697449$&$-17554334840$\\
$6884372646$&$3175667263$&$2819029136$&$-2371654123$\\
$-3085103606$&$-5794576704$&$3939363079$&$-5543472695$\\
$2901406280$&$-12870721810$&$14294549078$&$-4366523169$\\
$3187685108$&$-2288538070$&$-3403586149$&$-4335551102$\\
$2034532668$&$-5220150118$&$3663653832$&$-9969066792$\\
$9758028509$&$-1503500268$&$1842825121$&$2455341901$\\
$4126239764$&$-2457025202$&$4120363542$&$-2438130167$\\
$9202509984$&$-9882760483$&$2670419338$&$3676453270$\\
$4834300266$&$-2533189954$&$5804364550$&$-3897371739$\\
$11129999480$&$-11070709093$&$1892862753$&$11552948050$\\
$-8887388327$&$9723710203$&$-3996919776$&$25228044150$\\
$-29579765679$&$10808686243$&$8477933298$&$-6712832687$\\
$1357061513$&$-19242192946$&$24122148645$&$-10325987987$\\
$10293496414$&$-5625525315$&$21983942342$&$-23784339195$\\
$6412628761$&$4395805365$&$-9462406954$&$8410687178$\\
$-182574109$&$55367281237$&$-64277341833$&$22732035924$\\
$77009851028$&$-29825833456$&$14318335198$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $1$ through $152$ of the strict upper triangle of $10^{15}V$.}\label{tab:coupling_initial}
\begin{tabular}{rrrr}
\hline
$-34782517725674$&$36299922248765$&$47600907253387$&$33108008533848$\\
$16192095071637$&$-46760169547880$&$282942989986$&$954720431052$\\
$407097235755$&$-1016924187295$&$-92062519029$&$1355914754586$\\
$-1898227580202$&$1600257633193$&$1138289423889$&$-1129119250085$\\
$-1272095498796$&$-3265076098684$&$2561173782650$&$-2638299745539$\\
$1005350733219$&$-7091005246068$&$8423006567497$&$-3200816557971$\\
$-4333579813$&$-332082861598$&$-464947375374$&$-359294916398$\\
$902881892914$&$-4618475662$&$15663461336$&$-5991399150$\\
$-273448270$&$15015626570$&$-21857749172$&$-2308952854$\\
$-25916773141$&$-46276960155$&$27190952756$&$45681964197$\\
$20462707254$&$25193477569$&$47545728216$&$-59245635788$\\
$53114984919$&$-15299368176$&$-42144074980$&$336842099281$\\
$475634456946$&$369094758336$&$-926698804326$&$4727453884$\\
$-16270065819$&$6128015185$&$388376036$&$-15488695963$\\
$22423427568$&$2599231474$&$26580704144$&$47735432356$\\
$-27941991317$&$-47158588395$&$-20700025657$&$-26240467062$\\
$-49043502637$&$61210780004$&$-54022698846$&$14658867178$\\
$44167343781$&$315957745263$&$350675106322$&$-818598987264$\\
$3281092216$&$-29276030636$&$3789332867$&$9389930367$\\
$-19739359621$&$18141072023$&$19687008299$&$22137648804$\\
$56615213899$&$-27217205898$&$-56170620954$&$3298403166$\\
$-56135267396$&$-50195677679$&$78247772280$&$-9002436010$\\
$-60448590499$&$96461403041$&$149369807141$&$-287568179144$\\
$190511656$&$-26051919040$&$-410358518$&$12883005065$\\
$-13351063437$&$4611999087$&$25324174932$&$6380613353$\\
$35270534188$&$-12246719826$&$-35212860624$&$24073970695$\\
$-54612590306$&$-25095443362$&$53235406590$&$37863892422$\\
$-99115977346$&$94953920520$&$67655279231$&$-1320487068$\\
$-15160043792$&$-2212561382$&$9845579030$&$-5500539443$\\
$-3423375133$&$18894156786$&$-3440270428$&$12496432497$\\
$-741301048$&$-12721669813$&$25217619112$&$-34028559281$\\
$-4446273172$&$22286347980$&$46329057227$&$-81781029102$\\
$60247044188$&$2446469062$&$41052918932$&$4430279551$\\
$-24805659541$&$16653929402$&$4498274902$&$-47918521036$\\
$3765237017$&$-40065928522$&$6982824421$&$40485628323$\\
$-59498568405$&$90313261284$&$19962230883$&$-67070696759$\\
$-106442737036$&$202556658934$&$-159173595575$&$-252381370$\\
$-6621017$&$128938819$&$-126143269$&$34913880$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $153$ through $300$ of the strict upper triangle of $10^{15}V$.}\label{tab:coupling_final}
\begin{tabular}{rrrr}
\hline
$250946656$&$51509574$&$325025945$&$-109323054$\\
$-321765156$&$246870472$&$-536026383$&$-213675794$\\
$494248409$&$402211755$&$-985392509$&$910560616$\\
$349902196$&$-422760766$&$-392799752$&$1076679344$\\
$-724963593$&$1241859302$&$1428751079$&$-1115450203$\\
$-1408429380$&$-1955110654$&$442759805$&$-1879445292$\\
$1564951988$&$-4267959164$&$4175694773$&$-779359175$\\
$168106439$&$-184746596$&$75365615$&$329359959$\\
$102553802$&$484306598$&$-179705061$&$-478122415$\\
$291200008$&$-732603621$&$-337696040$&$720510449$\\
$448995976$&$-1255319576$&$1234949199$&$408255816$\\
$-602600411$&$-54012385$&$-709617122$&$-1260013705$\\
$745439564$&$1244837142$&$579333396$&$665858356$\\
$1302577619$&$-1608377460$&$1487683860$&$-471320020$\\
$-1118314015$&$478885042$&$-753047043$&$539611700$\\
$190502626$&$-385555078$&$-175013187$&$-1365588201$\\
$1040420711$&$-555504766$&$-16994955$&$-2750130610$\\
$3643393226$&$-1857712392$&$1176382343$&$34743046$\\
$1198320594$&$-305005893$&$-1204713497$&$1338195456$\\
$-2316120702$&$-712993531$&$1914691689$&$2316951095$\\
$-4832654124$&$4062193162$&$-1384148187$&$-2373992156$\\
$1425365639$&$2355663937$&$1230555096$&$1083315319$\\
$2538647791$&$-3008887183$&$3098823868$&$-1297280262$\\
$-1896177445$&$1357155199$&$-313842437$&$-1376440831$\\
$1627686744$&$-2681345250$&$-817078547$&$2197256262$\\
$2827808826$&$-5771304864$&$4789495587$&$846624593$\\
$-51020947$&$3960027559$&$-3518519659$&$1086891387$\\
$807308239$&$7829172490$&$-11097716641$&$6313320781$\\
$862373450$&$-1949330027$&$2527398201$&$226605021$\\
$-1557943751$&$-3617235508$&$6215214982$&$-4460902869$\\
$-3930853767$&$3456027731$&$-1132332187$&$-729146150$\\
$-7796461684$&$10992277084$&$-6196405614$&$3701564048$\\
$3593473071$&$-5429008957$&$1094856381$&$3572584197$\\
$-6383150511$&$-4223090445$&$4066504198$&$-8267495442$\\
$7129192150$&$-173361660$&$-2218039123$&$-6833073402$\\
$11124821407$&$-7532452266$&$10958894005$&$-14495225253$\\
$7362785789$&$10152582229$&$-14395465526$&$12231779712$\\
\hline
\end{tabular}
\end{table}

\subsection{Excluded lists for the pair of profiles}\label{subsec:paired_excluded_lists}

\begin{definition}[Location of a failed test]\label{def:paired_failed_test}
Use Definition~\ref{def:two_root_tail}. Call $y<.057$ a failure if some tested $I$ has $v_I>.21476$, $A_I(y)>u(y)$ and $T_I(y)<1.5y$. Also count $.057$ if $A(.057)>.1869$. Let $E(J)$ denote a failure in $J\subset[\epsilon,.057]$.
\end{definition}

\begin{definition}[Rounded large factors]\label{def:paired_large_cells}
Put $d=4h$. For $a=.004,.006,\ldots,.056$ set $b=\min(a+.002,.057)$ and $q_I(a)=\sum_{i\in I}\lceil A_{\{i\}}(a)/d\rceil$. Write $q(a)$ for the full sum. Put $p_{kt}=\max(0,4(k-1)+t)$ for $0\le t\le3$.
\end{definition}

\begin{definition}[Upper masses of large factors]\label{def:paired_large_masses}
For $a$ of Definition~\ref{def:paired_large_cells} take $c_0=1$, $c_k=0$ for $1\le k\le a/d$. For $a/d<k\le748$ round the following value up to a multiple of $10^{-18}$, in increasing order of $k$.
\[
 c_k=\min\{d/a,(\mathbf1_{k\le375}+\sum_{j=\max(1,k-375)}^{k-a/d} c_j)/(k-1)\}.
\]
\end{definition}

\begin{lemma}[Joint density of a length and its index]\label{lem:paired_large_masses}
At $q_{\{i\}}(a)=k$, the joint measure in $w_i$ is bounded by $c_k\sum_{t=0}^3\mathbf1_{w_i\ge hp_{kt}}\,\mathrm dw_i/4$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:two_list_measure} retain just the prime lengths at least $a$. By the large-factor law used in Lemma~\ref{lem:two_root_density}, the residual density is at most one. The sum of the retained lengths has a unit atom at zero before multiplication by that density. Its positive part has density
\[
 g_a(x)=\sum_{n\ge1}\frac1{n!}(\mathbf1_{[a,.15]}(x)/x)^{*n},
\]
where the convolution is in $x$. Multiplication by the sum of the $n$ lengths cancels the factor $n$ in $n!$, giving
\[
 xg_a(x)=\mathbf1_{[a,.15]}(x)+\int_{\max(0,x-.15)}^{x-a}g_a(z)\,\mathrm dz\qquad(x\ge a).
\]
As in Lemma~\ref{lem:two_root_density}, $g_a\le1/a$. For $(k-1)d<x\le kd$ the integral uses only cells $\max(1,k-375)$ through $k-a/d$. Induction gives $dg_a(x)\le c_k$ almost everywhere by Definition~\ref{def:paired_large_masses}. For $x\le w_i$ each of the four parts of this cell contributes at most $c_k/4$, and contributes only if its left endpoint is at most $w_i$. The atom at zero gives the case $k=0$.
\end{proof}

\begin{definition}[Full and retained intervals]\label{def:paired_cover_intervals}
For $qd>u(b)$ let $J_{aq}=[0,\min(Y_*,qd+2b)]$. If $a>.004$ and $qd>u(a)$ intersect it with $[qd+2a,\infty)$. Put $J'_{aq}=[.2147,\min(Y_*-a/2,qd+1.5b)]$. Discard intervals of zero length or with $qd\le u(b)$.
\end{definition}

\begin{lemma}[Cover by rounded lengths]\label{lem:paired_cover_intervals}
On $E([.004,.057])$ with $w\le Y_*$ either $w\in J_{a,q(a)}$ or some omission $i$ gives $v_I\in J'_{a,q_I(a)}$, $w_i>a/2$ and $w>u(a)+2a$ for some $a$.
\end{lemma}
\begin{proof}
Work on $w\le Y_*$ as in Lemma~\ref{lem:two_root_cover}. For every tested list, $A_I(a)\le q_I(a)d\le v_I+35d$, so $q_I(a)\le748$. If $A(.057)>.1869$, then the last band satisfies $q(a)d>u(.057)=.18629$ and $w<q(a)d+.114$.

For an earlier failure of Definition~\ref{def:paired_failed_test} take $a\le y\le b$. If $T(y)<2y$, then $q(a)d\ge A(y)>u(b)$ and $w<q(a)d+2b$. In either case take the first band satisfying these last two tests. If $a>.004$ and $q(a)d>u(a)$ then $w<q(a)d+2a$ would give both tests on the preceding band by monotonicity of $q$. Hence $w\in J_{a,q(a)}$ by Definition~\ref{def:paired_cover_intervals}.

If $T(y)\ge2y$ then $I$ omits $i$ and $w_i\ge T(y)-T_I(y)>.5y$. Also $w>u(y)+2y\ge u(a)+2a$. Now $q_I(a)d\ge A_I(y)>u(b)$ and $.21476<v_I<q_I(a)d+1.5b$, proving the second alternative. For failures confined to $[.004,.010]$ the same proof uses only $a=.004,.006,.008$.
\end{proof}

\begin{definition}[Smallest bands]\label{def:paired_tiny_bands}
Use $b=.004(50/51)^j$ for $0\le j<768$, $a=50b/51$, $r_b=\exp(-19h/b)$ and $E_0=E([\epsilon,.004])$ from Definition~\ref{def:paired_failed_test}. Put $m_F=575$ and $m_U=348$.
\end{definition}

\begin{definition}[Tilted site sums]\label{def:paired_tiny_weights}
For $f=F,U$ write $H_l^{\max}$ for the largest absolute height at knots from the last one at most $.22777$ onward. Put $Q_l=h\sum_{t<m_f}g_{l,t}^2$ and
\[
 P_{lb}=\sum_{t=0}^{2851} g_{l,t}^2\{b(1-r_b)r_b^t/19+(51h/950)\mathbf1_{t\ge\lfloor a/h\rfloor}\}.
\]
\end{definition}

\begin{lemma}[Loss on the smallest bands]\label{lem:paired_tiny_bands}
We have $\|F\mathbf1_{E_0}\|^2<2.68\cdot10^{-14}$ and $\|U\mathbf1_{E_0}\|^2<7.93\cdot10^{-14}$.
\end{lemma}
\begin{proof}
Since $.004(50/51)^{768}<10^{-9}$, Definition~\ref{def:paired_tiny_bands} covers all failures up to $.004$. At a failure $v_I>u(y)\ge.23377$. If the full list fails, omit a smallest coordinate of length at most $Y_*/35$. In either case the omitted coordinate is below $m_fh$ and $w>.22777$. On the retained positions $T_I(a')<1.5b$ with $a'=\max(a,\epsilon)$ by monotonicity.

Majorize the event by $\exp(28.5-19T_I(a')/b)$. At one retained position of length $x$, the empty list above $a'$ contributes density at most $\exp(-19x/b)$. For a nonempty list use the density bound $1/a'$ in the proof of Lemma~\ref{lem:paired_large_masses}, valid for every $a'\ge\epsilon$ here. The contribution vanishes for $x<a'$ and otherwise is at most $\int_0^\infty\exp(-19t/b)\,\mathrm dt/a'\le51/950$. Integration on the cells gives $P_{lb}$ of Definition~\ref{def:paired_tiny_weights}. For the omitted position use $m(x)\le1$. The triangle inequality in $L^2$ and the sum over $35$ omissions give
\[
 \|f\mathbf1_{E_0}\|\le\sum_l H_l^{\max}\sqrt{35\cdot2384474784799\, Q_l\sum_b P_{lb}^{34}}.
\]
For the exponential bounds put $R=10^{12}$ and $T(x)=\sum_{i=0}^{140}x^i/i!$. On $[0,30]$ the remainder is below $10^{-20}$ by the geometric tail starting at $i=141$. In particular $\exp(28.5)<2384474784799$. For $x=19h/b<30$ take $c=\lceil R/T(10^{-9}\lfloor10^9x\rfloor)\rceil$, and otherwise take $c=1$. Since $\exp(-x)$ has derivative of modulus at most one and $\exp(-30)<1/R$, we have $\max(0,c-1002)\le Rr_b\le c$.

Use the lower endpoint in $1-r_b$ and bound $Rr_b^t$ above by $z_t$ with $z_0=R$, $z_{t+1}=\lceil cz_t/R\rceil$. Round $RP_{lb}$ up before taking powers. Using knots starting at indices $24,27$ for $F,U$ respectively, round each summand multiplied by $R$ up by comparing squares. This gives the upper bounds
\[
 \begin{array}{c|rrrrr}
 l&1&2&3&4&5\\ \hline
 F&13&1627&15371&5813&71523\\
 U&10&1783&24271&15850&150828\\ \hline
 l&6&7&8&9&10\\ \hline
 F&55189&1376&5943&15&6543\\
 U&73048&1508&5074&33&9081
 \end{array}
\]
Squaring the row sums divided by $R$ gives the claimed bounds.
\end{proof}

\begin{definition}[Radial products for the excluded sets]\label{def:paired_mask_radial}
For $f=F,U,F-U$ take $H_{F-U,l}=H_{F,l}-H_{U,l}$. For fixed $l,p$ put $G=g_lg_p$, $H=H_{f,l}H_{f,p}$ and $H_{35}=H$. Extend $G$ by zero outside $[0,Y_*]$.
\end{definition}

\begin{definition}[Integrated omitted coordinate]\label{def:paired_mask_omission}
With $t_a=h\lfloor (u(a)+2a)/h\rfloor$ let $H_{34}(s)=35\int_{a/2}^{Y_*} G(x)H(s+x)\mathbf1_{s+x\ge t_a}\,\mathrm dx$ in Definition~\ref{def:paired_mask_radial}. Write $J_{35,q}=J_{aq}$ and $J_{34,q}=J'_{aq}$.
\end{definition}

\begin{definition}[Transform of one site]\label{def:paired_mask_transform}
Put $P=2048h$, $z_n=\lambda+2\pi\mathrm in/P$ and work modulo $Z^{2048}-1$. For Definition~\ref{def:paired_large_cells} set
\[
 B_n(Z)=\sum_{k=0}^{748}\frac{c_k Z^k}4\sum_{t=0}^3\int_{hp_{kt}}^{Y_*}G(x)\exp(z_n(kd-x))\,\mathrm dx,
\]
with empty integrals zero.
\end{definition}

\begin{definition}[Finite sum for one band]\label{def:paired_mask_sum}
Using Definitions~\ref{def:paired_mask_omission} and~\ref{def:paired_mask_transform}, put
\[
 S_a(f,N)=\frac1P\sum_{l,p=1}^{10}\sum_{k=34}^{35}\sum_{q=0}^{748}\sum_{|n|\le N}(B_n^k)_q\int_{J_{k,q}} H_k(s)\exp(z_n(s-qd))\,\mathrm ds.
\]
\end{definition}

\begin{lemma}[Positive translates]\label{lem:paired_mask_sum}
For $b_*=.010,.057$, $\|f\mathbf1_{E([.004,b_*])}\|^2\le\sum_{a<b_*} S_a(f,\infty)$ for each $f$ of Definition~\ref{def:paired_mask_radial}.
\end{lemma}
\begin{proof}
Take the union bound on the sets in Lemma~\ref{lem:paired_cover_intervals}. On a full set replace all $35$ joint measures by Lemma~\ref{lem:paired_large_masses}. On an omission use it on the $34$ retained positions and bound the omitted density by one. These replacements apply to the entire square before expansion. The inequality $w>u(a)+2a$ permits the cutoff $w\ge t_a$ in Definition~\ref{def:paired_mask_omission}. By symmetry the $35$ omitted positions give the same integral.

For each choice of $k_i,t_i$ multiply the density at $x_i$ by $\exp(\lambda(k_id-x_i))$. Periodize the convolution of these measures in the sum of $x_i-k_id$ with period $P$. Its Fourier coefficients, with the factor $1/P$ left outside, are the products in Definition~\ref{def:paired_mask_transform}. Each site has bounded variation, so after at least $34$ convolutions the Fourier series converges absolutely and represents the continuous periodization.

At argument $s-qd$ the term with $\sum k_i=q$ and zero translation is the original density after multiplication by $\exp(\lambda(s-qd))$. Reduction modulo $Z^{2048}-1$ includes every $\sum k_i\equiv q$ modulo $2048$. For any such sum $q'$ and translation $jP$, the coordinate lengths total $s+(q'-q)d+jP$ and the remaining weight is $\exp(-\lambda jP)$. The radial heights are still evaluated at $s$ or $s+x$ for the omitted length $x$. Summing over $l,p$ gives a square for each translate, with a common positive weight. Keeping all of them gives the upper bound of Definition~\ref{def:paired_mask_sum}.
\end{proof}

\begin{definition}[Majorants of the site transform]\label{def:paired_mask_norms}
For each term $k,t$ of $B_n$ let $j=p_{kt}$, $G_i=G(ih)$ and $v=c_k\exp(\lambda kd)/4$. Let $S,L$ be the sums over $k,t$ of $vh\sum_{i=j}^{2851}G_i\exp(-\lambda ih)$ and $vG_j\exp(-\lambda jh)$ respectively, taking $G_j=0$ for $j\ge2852$.
\end{definition}

\begin{lemma}[Decay in the length variable]\label{lem:paired_mask_norms}
The sum of absolute coefficients of $B_n$ is at most $S$ and, for $n\ne0$, at most $LP/(\pi|n|)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:paired_mesh_factors} the integrand without its phase is decreasing from its left endpoint. Left sums yield $S$ of Definition~\ref{def:paired_mask_norms}. With zero extension on either side the total variation is twice the first value. Integration by parts against $\exp(-2\pi\mathrm inx/P)$ therefore gives the second bound after summation.
\end{proof}

\begin{lemma}[Radial integration on one cell]\label{lem:paired_mask_radial}
In Definition~\ref{def:paired_mask_sum} each radial integrand before the exponential is piecewise cubic or of lower degree, with the only possible interior break at $.85$ in cell units.
\end{lemma}
\begin{proof}
For $H_{35}$ use products of the affine pieces in Definition~\ref{def:paired_mesh_heights}. For $H_{34}$ let $V_j(t)=H(h(j+t))\mathbf1_{jh\ge t_a}$, $P_j(s)=\int_0^s V_j(t)\,\mathrm dt$ and $p_i=35hG_i\mathbf1_{ih\ge a/2}$, zero outside $0\le i<2852$. Splitting the omitted integral at fractional part $s$ in the total length gives
\[
 H_{34}(h(r+s))=\sum_{j=r}^{2851}\{p_{j-r}P_j(1)+(p_{j-r-1}-p_{j-r})P_j(s)\}.
\]
Indeed, the two omitted cell indices are $j-r-1$ before the split and $j-r$ after it. On the last cell for $U$ use a quadratic $A(t)$ plus $\mathbf1_{t>.85}D(t)$, where $D$ is the right polynomial minus the left. Thus $P_j(s)$ uses the primitive of $A$ from zero plus the primitive of $D$ from $.85$ when $s>.85$. This gives the asserted degrees and break.
\end{proof}

\begin{definition}[Absolute coefficients]\label{def:paired_mask_absolute}
For $H_k(h(r+s))$ let $M_{kr}$ sum the absolute monomial coefficients in Lemma~\ref{lem:paired_mask_radial}, replacing each subtraction by addition of absolute inputs, starting at the affine coefficients of $F,U$. For $P_j(1)$ use the positive factors $(1-.85^{i+1})/(i+1)$ on the correction monomials.
\end{definition}

\begin{definition}[Size of a radial sum]\label{def:paired_mask_exposure}
In Definition~\ref{def:paired_mask_absolute} put $r_{35}=0$, $r_{34}=2147$. For $k=34,35$ take
\[
 D_k=\frac hP\sum_{q:J_{k,q}\ne\varnothing}\exp(-\lambda qd)\sum_{r=r_k}^{\sup J_{k,q}/h-1}M_{kr}\exp(\lambda h(r+1)).
\]
\end{definition}

\begin{definition}[Frequency error sums]\label{def:paired_mask_errors}
Sum over ordered pairs and $k=34,35$ in Definition~\ref{def:paired_mask_exposure}. Put
\[
 W_a=\sum_{l,p,k}D_k S^k,\qquad T_a=\frac{2N}{33}\sum_{l,p,k}D_k(LP/(\pi N))^k.
\]
\end{definition}

\begin{lemma}[Tail and arithmetic bounds]\label{lem:paired_mask_errors}
For $0<\lambda\le550$ and $1\le N\le192$, the omitted frequencies cost at most $T_a$ and rounding costs at most $5\cdot10^{-11}(2N+1)W_a$.
\end{lemma}
\begin{proof}
The endpoints of nonempty $J_{k,q}$ are cell boundaries. The integral of the absolute radial weight times the real exponential is bounded by the corresponding sum in $PD_k$. Here we extend each lower endpoint back to $hr_k$. Lemma~\ref{lem:paired_mask_norms} and $\sum_{n>N}n^{-k}\le N^{1-k}/(k-1)$ give $T_a$ in Definition~\ref{def:paired_mask_errors}.

For the finite sum, use $53$ significant binary digits with nearest rounding and unit $u=2^{-53}$. Use powers $\exp(\lambda jh)$, roots $\exp(2\pi\mathrm ij/2048)$ and the integrals
\[
 h\int_b^1 t^i\exp(z_n ht)\,\mathrm dt
 =h\sum_{r\ge0}\frac{(z_n h)^r(1-b^{i+r+1})}{r!(i+r+1)}
 \quad(b=0,.85,\ 0\le i\le3).
\]
For a site cell use the zeroth integral from zero times $\exp(-z_n h(j+1))$ by reflection. For a radial cell use $\exp(z_n hj)$ and the moments as written. The constants can be formed to error $4u$ times the positive majorant. Indeed $|z_n h|<.60$, so the tail past $30$ is below $10^{-38}$ before the factor $h$. For the roots take $40$ terms at $2\pi\mathrm i/2048$ and successive powers. For real exponentials divide the argument by $512$, take terms through $50$ and square nine times. At $65$ decimal digits the propagated error is less than $10^{-50}$ relative to the absolute majorants, by the geometric series bound for each tail and fewer than $10^5$ operations. One may enclose $\pi$ by the alternating series in $16\arctan(1/5)-4\arctan(1/239)$ through $55$ terms.

Use balanced sums for site suffixes and radial prefixes, of depth at most $12$. With $j$ consecutive rounding steps the error against an absolute sum is at most $ju/(1-ju)$, by expanding the product of the rounding factors. A complex multiplication costs at most $6u$ times the product of moduli by its four real products and two additions. Allowing $200u$ for the site cells, suffixes, four starting points and scaling bounds the total input error by $200u S$.

For multiplication modulo $Z^{2048}-1$ use the $11$ stages of the binary Fourier transform, combining $x,y$ as $x\pm\omega y$ for a root $\omega$. Each stage adds at most $20u$ times the absolute input sum on its block. Thus the error before powering is below $500uS$. Repeated squaring and multiplication to power $k$ cost at most $k$ copies of this input error and $k-1$ multiplication errors, with products of error factors bounded by $(1+510u)^{35}$. Inverting with the same stages and dividing by $2048$ gives error below $3\cdot10^{-12}S^k$ per coefficient.

Use the formula of Lemma~\ref{lem:paired_mask_radial} with at most $705$ summands per coefficient. Direct dot products, primitives and multiplication by the exponential moments cost fewer than $5000$ real rounding steps on any path, counting input errors and complex operations with the factors above. The absolute majorants in $D_k$ include both sides of each subtraction. Subtracting two prefixes costs at most twice the prefix error. With balanced addition over at most $100\cdot749$ terms per $k$ and then the frequencies, the error per frequency is bounded by $(2\cdot3\cdot10^{-12}+2\cdot10^4u)W_a<5\cdot10^{-11}W_a$. Summing gives the claim.
\end{proof}

\begin{lemma}[Three excluded masses]\label{lem:paired_mask_values}
In Section~\ref{subsec:paired_excluded_lists}, $10^6(m,n,j)\le(16.55,1.47,17.43)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:paired_mask_sum} with $b_*=.057$. For each band form $c_k$ in increasing order, then $B_n$ by the four suffixes of Definition~\ref{def:paired_mask_transform}. For $n=0,\ldots,N$ multiply cyclically to powers $34,35$ and pair with the prefix differences in Definition~\ref{def:paired_mask_sum}. Take the real part twice for $n>0$ and once at zero. The rows below give upper bounds on $10^6\sum_a S_a(f,N)$ before the error terms, in groups $A\le a/h<B$.
\[
 \begin{array}{rr|rr|rrr}
 A&B&\lambda&N&F&U&F-U\\ \hline
 40&80&550&192&.000001&.0000022&.000001\\
 80&140&440&192&.000456&.000695&.000345\\
 140&180&340&160&.005798&.006121&.004168\\
 180&260&251&160&.116692&.086114&.136158\\
 260&380&165&160&3.493472&.275494&3.612386\\
 380&570&105&160&12.566475&.842368&12.775495
 \end{array}
\]
For the same rows sum the nonnegative quantities of Definition~\ref{def:paired_mask_errors}. The first three columns bound $\sum W_a$ and the last bounds $10^{12}\sum T_a$ for each profile. Use the site sums of Definition~\ref{def:paired_mask_norms} and the radial prefixes of Definition~\ref{def:paired_mask_exposure}, increasing the positive sums by a factor $1+10^{-8}$ to cover rounding. Indeed each site or radial sum uses fewer than $3000$ consecutive additions and the powers use at most $35$ copies of their errors.
\[
 \begin{array}{r|rrr|r}
 A&F&U&F-U&10^{12}\sum T_a\\ \hline
 40&.000137&.000188&.000562&.029\\
 80&.000734&.001549&.003899&.128\\
 140&.010216&.021289&.053581&45\\
 180&.512799&.972147&2.501589&92\\
 260&8.698029&6.379463&22.229350&19\\
 380&12.641530&8.064031&30.040787&1
 \end{array}
\]
Thus $\sum(2N+1)W_a$ is bounded by $7019,4957,17602$ respectively. Lemma~\ref{lem:paired_mask_errors} gives a total error in millionths below $(.352,.249,.881)$, including the tails. The first table sums to less than $(16.183,1.211,16.529)$ componentwise. By Lemma~\ref{lem:paired_tiny_bands} the contribution below $.004$ is less than $.000001$ millionths also for $F-U$ by the triangle inequality. By Lemma~\ref{lem:two_root_cover} every exclusion gives a failure in Definition~\ref{def:paired_failed_test}. Using Definition~\ref{def:two_root_residuals} now gives all three bounds.
\end{proof}

\begin{lemma}[Initial part of the excluded set]\label{lem:paired_initial_mass}
For $E_*=E([\epsilon,.010])$, $10^{12}(\|F\mathbf1_{E_*}\|^2,\|U\mathbf1_{E_*}\|^2)\le(14,27)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:paired_cover_intervals} only up to $.010$. Retain the first row in the proof of Lemma~\ref{lem:paired_mask_values} and the single band $a=.008$ of its second row. At $a=.008$, taking $\lambda=440$ and $N=192$ gives
\[
 \begin{array}{c|rrr}
 &10^{12}S_a(f,N)& W_a&10^{12}T_a\\ \hline
 F&<7.767&<.000097&<.002\\
 U&<16.082&<.000183&<.005
 \end{array}
\]
Adding Lemmas~\ref{lem:paired_mask_errors} and~\ref{lem:paired_tiny_bands}, the respective bounds in the stated units are
\[
 \begin{aligned}
 1+7.767+50\cdot385(.000137+.000097)+.029+.002+.027&<14,\\
 2.2+16.082+50\cdot385(.000188+.000183)+.029+.005+.080&<27.
 \end{aligned}
\]
This proves both initial bounds.
\end{proof}

\begin{definition}[Later residuals]\label{def:paired_later_residuals}
Restrict $R_{\beta,r}(h_f)$ of Definition~\ref{def:two_root_charges} to $E([.010,.057])$ and call it $R_f'$. Use $(\beta,r)=(.0015,Y_*)$ for $F$ and $(.02,X_*)$ for $U$. Write $R_f^+$ for the same integral with $\mathcal T^+$ in $h_f$ only.
\end{definition}

\begin{definition}[Heights after an erasure]\label{def:paired_residual_heights}
For $v\le r$ of Definition~\ref{def:paired_later_residuals} put $Z_{F,l}=H_{U,l}^*-\gamma H_{F,l}^*$ and $Z_{U,l}=H_{F,l}^*-(1+\alpha)H_{U,l}^*$. Extend by zero for $v>r$. Write $Z_l=Z_{f,l}$ when $f$ is fixed.
\end{definition}

\begin{definition}[Index interval for a later band]\label{def:paired_residual_band}
For $a\ge.010$ of Definition~\ref{def:paired_large_cells} put $L=1+\lfloor u(b)/d\rfloor$, $U_0=\lfloor u(a)/d\rfloor$ except that $U_0=748$ at $.010$. Use Definition~\ref{def:paired_large_masses} with upward rounding to multiples of $10^{-8}$.
\end{definition}

\begin{definition}[Site polynomial]\label{def:paired_residual_polynomial}
For $l,p$ put $P(x,z)=\sum_{j,k} hc_k g_{l,j}g_{p,j}\min(1,(t+1)/4)x^tz^k$ with $t=j+4-4k$. Use $0\le j<2852$, $0\le k\le748$ and $t\ge0$.
\end{definition}

\begin{definition}[Weight of the missing coordinate]\label{def:paired_residual_weight}
Put $A=\beta/h$, $T=\lceil r/h\rceil$. For $0\le m<T$ and $0\le k\le748$ take
\[
 W_k(m)=\frac h4\sum_{i=0}^3\sum_{j=p_{ki}}^{T-m-1}(1+(m+34+34A)/(j+A)).
\]
Round $1/(j+A)$ up to multiples of $2^{-39}$ and $W_k$ up to multiples of $1/(40000\cdot4096)$.
\end{definition}

\begin{definition}[Remaining weights]\label{def:paired_residual_moments}
Set $V_q(m)=\sum_{k:L\le q+k\le U_0} c_k W_k(m)$ in Definition~\ref{def:paired_residual_weight}. For Definition~\ref{def:paired_residual_heights} put
\[
 \Psi_{lp}(m)=\int_0^{34} B_{34}(s)Z_l(h(m+s))Z_p(h(m+s))\,\mathrm ds.
\]
\end{definition}

\begin{lemma}[Residual sum]\label{lem:paired_residual_sum}
With $t=m+136-4q$, $R_f^+\le35\sum_{a,l,p,m,q} [x^tz^q]P^{34}\,V_q(m)\Psi_{lp}(m)$ for $0\le q\le U_0$ and $0\le m<T$.
\end{lemma}
\begin{proof}
For every later failure, $q(a)d>u(b)$ for some $a\ge.010$ by the proof of Lemma~\ref{lem:paired_cover_intervals}. This also holds at $.057$. Take the first such $a$. Since $q(a)$ is nonincreasing, the full index lies between $L$ and $U_0$ in Definition~\ref{def:paired_residual_band}.

Use the joint majorant of Lemma~\ref{lem:paired_large_masses} in all positions before expanding the squared residual. In the $j$th cell at index $k$ its density is $c_k$ times the proportion of $i$ with $p_{ki}\le j$, namely $\min(1,(j+5-4k)/4)_+$. Thus Definition~\ref{def:paired_residual_polynomial} gives the weights of each retained site after expansion. The sum of the $34$ retained cell indices is $m=t+4q-136$. Conditional on these cells the fractional parts are uniform and independent under the majorant. Their sum has density $B_{34}$ by Lemma~\ref{lem:paired_fractional_density}, giving the weight $\Psi_{lp}(m)$ of Definition~\ref{def:paired_residual_moments}.

The retained total is between $mh$ and $(m+34)h$. On the omitted cell $j$ the condition $w\le r$ implies $j<T-m$. Also
\[
 \frac{w+35\beta}{w_i+\beta}=1+\frac{v_i+34\beta}{w_i+\beta}\le1+\frac{m+34+34A}{j+A}.
\]
Integration over the missing coordinate gives at most $V_q(m)$, a bound independent of $l,p$ multiplying the entire square. Each omitted position gives the same integral, proving the inequality.
\end{proof}

\begin{definition}[Damped coefficients]\label{def:paired_damped_residual}
Let $M_0=2048$, $u=.986$, $v=.996$, $\omega=\exp(-2\pi\mathrm i/M_0)$ and $B_{nk}=[z^k]P(u\omega^n,vz)$ in Definition~\ref{def:paired_residual_polynomial}. Put $C_{nj}=\sum_k B_{nk}\omega^{jk}$.
\end{definition}

\begin{definition}[Retained coefficient sum]\label{def:paired_retained_residual}
For $0\le n\le96$ put $s_n=1.000001\sum_k |B_{nk}|+\mathbf1_{n>0}10^{-12}s_0$, starting at $n=0$. Set
\[
 D_{tq}=M_0^{-2}\sum_{|n|\le96}\sum_{j=0}^{M_0-1} C_{nj}^{34}\omega^{-nt-jq}.
\]
\end{definition}

\begin{definition}[Coefficient error]\label{def:paired_residual_error}
Put $b=1.000001\sum_k\max_{97\le n\le1024}|B_{nk}|+10^{-12}s_0$. Set $e_1=b^{34}$ and $e_2=2\cdot10^{-10}s_0\sum_{n=0}^{96}s_n^{33}/M_0$.
\end{definition}

\begin{lemma}[Upper bound from retained coefficients]\label{lem:paired_retained_residual}
In Lemma~\ref{lem:paired_residual_sum} one may replace the coefficient times $\Psi_{lp}$ by $u^{-t}v^{-q}(D_{tq}\Psi_{lp}+(e_1+e_2)|\Psi_{lp}|)$ with the rounding below.
\end{lemma}
\begin{proof}
Terms with $t<0$ vanish. If $V_q(m)>0$, then $4k\le T-m+3$ for some $k$ with $k+q\ge L$, so $t\le T+139-4L<2048$. Also $q\le748$. Use the full transform in both variables of Definition~\ref{def:paired_damped_residual}. The orthogonality identity $\sum_{n=0}^{M_0-1}\omega^{an}=M_0\mathbf1_{M_0\mid a}$ gives the coefficient at $(t,q)$ plus translates by positive multiples of $M_0$ in either index, after dividing by $u^tv^q$. For each translate the weight $V_q(m)$ and damping are independent of the angular pair, and $\Psi_{lp}(m)$ uses the same $m$ for every pair. Summing over $l,p$ gives the integral of a square with nonnegative cell weights. All translates can therefore be retained.

For each $n$ compute the $B_{nk}$ by the four starting indices $p_{ki}$, summing the cells $j\ge p_{ki}$ with the factor $u^{j+4-4k}\omega^{n(j+4-4k)}v^k$. Evaluate the roots by the series in Lemma~\ref{lem:paired_mask_errors} or by repeated half angles and multiplication with $50$ decimal places, and round each root and rational damping power once to $53$ significant binary digits. Summing at most $2852$ cells gives absolute error at most $6\cdot10^{-13}B_{0k}$ since $2852\cdot2^{-53}<3.17\cdot10^{-13}$. Hence $b$ of Definition~\ref{def:paired_residual_error} bounds every omitted transform by conjugacy. The normalized sum of omitted powers has modulus at most $e_1$.

For the retained modes the $11$ binary stages in $k$ add less than $3\cdot10^{-14}s_0$ by the same stage estimate. Thus the error in $C_{nj}$ is at most $10^{-12}s_0$, and both moduli are bounded by $s_{|n|}$ of Definition~\ref{def:paired_retained_residual}. The difference of powers identity and $33$ complex product errors bound the error after powering by $4\cdot10^{-11}s_0s_{|n|}^{33}$. The normalized inverse stages in $j$ and the final sum of $193$ phases in $n$ give total error below $e_2$ by the triangle inequality. Multiplying by $|\Psi_{lp}|$ proves the stated replacement after summation.
\end{proof}

\begin{lemma}[Weighted residual bounds]\label{lem:paired_later_residuals}
In Definition~\ref{def:paired_later_residuals}, $10^6R_F'<125$ and $10^6R_U'<.16$.
\end{lemma}
\begin{proof}
At each of the $24$ left endpoints $a=.010,.012,\ldots,.056$ form the weights in Definition~\ref{def:paired_residual_weight} by prefix sums of the rounded reciprocals. For $0\le m<T$ evaluate $\Psi_{lp}(m)$ by adding the integrals at $m+b+s$ for $b=0,\ldots,33$, using $B_{34}(b+s)$ and the pieces and moments of Lemma~\ref{lem:paired_prime_integrals}. Use the prices and rounding in Lemma~\ref{lem:paired_prime_values}. For each $0\le q\le U_0$ with $t=m+136-4q\ge0$ put $A=35\cdot10^6 V_q(m)u^{-t}v^{-q}$. Apply Lemma~\ref{lem:paired_retained_residual}. Starting four sums at zero, add the following entries over $a,l,p,m,q$, counting both orders of the angular pair. The columns give upper endpoints in millionths with $B=|\Psi_{lp}(m)|+10^{-30}$.
\[
 \begin{array}{c|rr}
 &F&U\\ \hline
 AD_{tq}\Psi_{lp}(m)&124.097&.14824\\
 Ae_1 B&.000001&.000001\\
 Ae_2 B&.02902&.002035\\
 A|D_{tq}\Psi_{lp}(m)|&35670&232
 \end{array}
\]
Here $s_0<1.032$ and $\sum c_k<14.027$ by the positive sums in Definitions~\ref{def:paired_retained_residual} and~\ref{def:paired_residual_band}. The coefficients of $Z_l$ have modulus below $60000$ and errors below $1.1\cdot10^{10}e$ by the single-height and price bounds of Lemma~\ref{lem:paired_prime_values}. Thus each $\Psi_{lp}$ has error below $10^{-34}$ by multiplying the cubics and integrating with the nonnegative moments. Since $V_q(m)<160$ by the same prefix sums, $t\le1128$ and $q\le748$, the error in millionths is less than
\[
 35\cdot10^6\cdot24\cdot100\cdot2852\cdot749\cdot160\,u^{-1128}v^{-748}(1.032)^{34}10^{-34}<.00001.
\]
Sum in blocks of $1024$ terms. Even summing the block totals in order costs less than $10^{-9}$ times the last row since there are fewer than $6\cdot10^6$ blocks. The first three rows with these errors give $10^6(R_F^+,R_U^+)<(124.13,.151)$.

By Lemma~\ref{lem:paired_erasure_errors}, changing $\mathcal T^+$ back to $\mathcal T$ affects only retained totals below $.23977$, where both prices vanish. Drop the restriction for these errors, bound $w+35\beta$ by $r+35\beta$ and integrate $\mathrm dw_i/(w_i+\beta)$ up to $r$. The triangle inequality gives
\[
 \sqrt{R_f'}\le\sqrt{R_f^+}+\sqrt{(r+35\beta)\log(1+r/\beta)}
 \begin{cases}d_U& f=F,\\ d_F+d_U& f=U.\end{cases}
\]
The square root factors are below $1.333$ and $1.597$, respectively. Using $d_F,d_U<6\cdot10^{-8}$ from Lemma~\ref{lem:paired_prime_lower} proves the two bounds.
\end{proof}

\begin{lemma}[Total charge of excluded lists]\label{lem:paired_excluded_charge}
For the trial of Definition~\ref{def:paired_mesh_profiles}, $\mathcal D-\mathcal D_0+\Delta<.000609$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:two_root_restriction} split $B,C$ in the two linear terms between $E_*$ of Lemma~\ref{lem:paired_initial_mass} and its complement. Keep the quadratic terms intact. Their sum with $\mathcal D-\mathcal D_0$ is bounded by $K_0$ as in Lemma~\ref{lem:two_root_combined}. By Lemma~\ref{lem:paired_mask_values},
\[
 10^6 K_0\le11.536624(16.55)+42.204929(1.47)+14.21279(17.43)<500.702.
\]
Every excluded list outside $E_*$ has a failure counted in Definition~\ref{def:paired_later_residuals}. The weighted Cauchy inequalities of Lemma~\ref{lem:two_root_charges} on this part give, by Lemma~\ref{lem:paired_later_residuals},
\[
 2\cdot10^6(\sqrt{mR_F'}+\sqrt{nR_U'})\le 2\sqrt{16.55\cdot125}+2\sqrt{1.47\cdot.16}<91.938.
\]
On the initial part put $B_*=B\mathbf1_{E_*}$ and $C_0'=C\mathbf1_{E_*}$. For these use the bounds on $\mathcal T$ with and without prices in the proof of Lemma~\ref{lem:two_root_charges}. From Lemmas~\ref{lem:paired_upper_marginal}, \ref{lem:paired_erasure_errors} and~\ref{lem:paired_prime_values} we get
\[
 \begin{aligned}
 \|\mathcal TU\|^2&\le(\sqrt{T_U}+d_U)^2<1.102846,\\
 \|\mathcal T(F-U)\|^2&\le(\sqrt{T_F+T_U-C_*}+d_F+d_U)^2<.023514,\\
 \|\sqrt\gamma\,\mathcal TF\|^2&\le G_*<.004329,\qquad
 \|\sqrt\alpha\,\mathcal TU\|^2\le A_*-T_U<.004066.
 \end{aligned}
\]
The last two inequalities use the vanishing of the prices on the erasure errors. By Lemma~\ref{lem:two_root_uniform} and Definition~\ref{def:two_root_residuals},
\[
 \begin{aligned}
 |\langle\mathcal TB_*,h_F\rangle|&\le\|B_*\|(\sqrt{2.68016\cdot1.102846}+\sqrt{.776554\cdot.004329})\le1.78\|B_*\|,\\
 |\langle\mathcal TC_0',h_U\rangle|&\le\|C_0'\|(\sqrt{1.885135\cdot.023514}+\sqrt{.328384\cdot.004066})\le.25\|C_0'\|.
 \end{aligned}
\]
By Lemma~\ref{lem:paired_initial_mass} the initial contribution in millionths is at most $2(1.78\sqrt{14}+.25\sqrt{27})<15.919$. Adding gives $10^6(\mathcal D-\mathcal D_0+\Delta)<500.702+91.938+15.919<609$.
\end{proof}

\subsection{One-coordinate measures for the ordinary trace}\label{subsec:paired_trace_measures}

\begin{definition}[Local measures]\label{def:paired_local_measures}
Write $T=Y_*$, $\eta=.15$ and use coordinates $x,z\in[0,T]$. Let $K_0,K_b,K_{bc}$ be the bilinear measures for zero, one and two triangular probes of Definition~\ref{def:paired_probe_radii}, subtracting the simultaneous translations of Lemma~\ref{lem:two_root_cap} in this coordinate.
\end{definition}

\begin{lemma}[Product of the local measures]\label{lem:paired_local_measures}
For the probes of Definition~\ref{def:paired_probe_column}, each entry of $M$ uses the product measures of Definition~\ref{def:paired_local_measures}.
\end{lemma}
\begin{proof}
Take a term in the expansion of the probes in Definition~\ref{def:paired_probe_column}. Lemmas~\ref{lem:two_root_single} and~\ref{lem:two_root_double} give independent pairings before subtraction. Expand the product of the corrected measures. Two or more subtractions translate both profiles by total length at least $2\eta>T$, giving zero. The remaining terms are precisely Lemma~\ref{lem:two_root_cap}. Lemma~\ref{lem:two_root_approximation} extends this identity to the indicated trial.
\end{proof}

\begin{lemma}[Positivity without a total cutoff]\label{lem:paired_local_positive}
On $[0,T]^{35}$ the product pairings in Lemma~\ref{lem:paired_local_measures} give a positive semidefinite Gram matrix for arbitrary square-integrable profiles.
\end{lemma}
\begin{proof}
First use a single position. Form the Gram matrix of a root sum times either one or one auxiliary divisor sum for the independent residues in Lemma~\ref{lem:two_root_residues}. Restrict every root prime to length at most $\eta$. For smooth weights supported below $T$ the one-coordinate calculation in Lemma~\ref{lem:two_root_unrestricted} has base factor $Z_x(S)/B_0$ and the same corrections at that position. No passage from a residue mean to an interval average is required. A root contains at most one prime above the cap before restriction. Such a prime has zero mean unless the other root contains it as well, since the auxiliary lengths are strictly less than $\eta$. When shared it contributes $1/(p-1)$ times the translated pairing. Thus the subtraction in Lemma~\ref{lem:two_root_cap} applies on this one coordinate and proves positivity of the limiting matrix.

Tensor products of these positive forms are positive on sums of products, by taking tensor products of their Gram vectors. The bilinear bounds in Lemma~\ref{lem:two_root_approximation} apply on the whole interval $[0,T]$ in each coordinate. Approximation in squared norm and passage to triangular weights prove the assertion on the box.
\end{proof}

\begin{definition}[Translated powers]\label{def:paired_translated_powers}
Put $L(t)=\log\max(1,t/\eta)$, $J_0(t)=\mathbf1_{t\ge0}-L(t)$, $J_1(t)=t_+-tL(t)+(t-\eta)_+$ and $J_2(t)=t_+^2-t^2L(t)+(t-\eta)_+(3t-\eta)/2$. Write $y=\min(x,z)$ and $d=|z-x|$.
\end{definition}

\begin{lemma}[At most one probe]\label{lem:paired_single_measure}
We have $K_0=J_0(x)\,\mathrm dx\,\delta_x(\mathrm dz)$ and $2bK_b=\mathbf1_{d<b}(2J_0(y)-J_0(y-(b-d)/2))\,\mathrm dx\,\mathrm dz$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_translated_powers} each $J_i(t)$ equals $t_+^i-\int_\eta^\infty(t-s)_+^i\,\mathrm ds/s$ with $t_+^0=\mathbf1_{t\ge0}$. This follows by integrating $1/s$, $1$ and $s$ from $\eta$ to $t$ when $t>\eta$. Lemma~\ref{lem:two_root_single} gives the diagonal measure without a probe. With one probe the numerator of the density before subtraction is $\mathbf1_{d<b}+\mathbf1_{x+z<b}$ by Definition~\ref{def:two_root_operator}. For $d<b$ this is $2\mathbf1_{y\ge0}-\mathbf1_{y\ge(b-d)/2}$ on the quadrant, and it vanishes otherwise. Apply the translation formula in $y$ to get both measures.
\end{proof}

\begin{definition}[Two probe lengths]\label{def:paired_probe_lengths}
Order the two lengths as $b\ge c$ and put $a=b-c$, $l=b+c$, $u=(l-d)/2$, $v=(a-d)/2$. Write $\delta_{x\pm z=t}$ for integration with respect to $x$ along the indicated line in the square. Use $B_c(y)=(J_2(y)-J_2(y-c))/2-cJ_1(y-c)$.
\end{definition}

\begin{definition}[Regular part with two probes]\label{def:paired_double_regular}
Let $D(y,d)$ vanish for $d\ge l$. In the two open ranges of Definition~\ref{def:paired_probe_lengths} put
\[
 D(y,d)=\begin{cases}
 4cJ_0(y)-3(J_1(y-v)-J_1(y-u))/2-cJ_0(y-u)/2&d<a,\\
 4uJ_0(y)-2J_1(y)+2J_1(y-u)-uJ_0(y-u)/2&a<d<l.
 \end{cases}
\]
\end{definition}

\begin{lemma}[Two-probe density]\label{lem:paired_double_regular}
The density of $4bcK_{bc}$ off the singular lines is $D(y,d)+\mathbf1_{d<l,\,y-u\ge\eta}\min(u,c)^2/(4(y-u))$, taking the second term only on its indicated set.
\end{lemma}
\begin{proof}
Before subtracting translations, $4bc$ times the first term of Lemma~\ref{lem:two_root_double} is the overlap of the two averaging intervals and its reflection, with density
\[
 (l-d)_+-(a-d)_++(l-x-z)_+-(a-x-z)_+.
\]
For the derivative term in Lemma~\ref{lem:two_root_approximation} use translation $s\in[0,c]$ and put $r=t+s\ge s$. With measure $s\,\mathrm ds\,\mathrm dr$ the two choices for $x$ are $r-s+b$ and $s+|r-b|$ with signs $+,-$. The choices for $z$ replace $b$ by $c$.

When both signs are negative and $c<r<b$, we have $x+z=2s+a$ and $|x-z|<a$. The absolute Jacobian is $2$, giving density $(y-v)\mathbf1_{v<y<u}/2$. For opposite signs, the negative choice on its increasing branch gives $d=l-2s$ and $y\ge s$, also with Jacobian $2$. For each orientation this gives $-u\mathbf1_{y\ge u}/2$ on $a<d<l$. The other branches are singular. Adding the overlap, use
\[
 (y-v)\mathbf1_{v<y<u}=(y-v)_+-(y-u)_+-c\mathbf1_{y\ge u}.
\]
Subtraction on these densities now gives Definition~\ref{def:paired_double_regular} by the translated powers in Lemma~\ref{lem:paired_single_measure}.

For the opposite signs on the decreasing branch the sum is $x+z=l$. Integrating $s$ up to $\min(y,c)$ gives line weight $-\min(y,c)^2/2$. Indeed for $x=r-s+b$ the segment has $x\ge b$, and for $z=r-s+c$ it has $z\ge c$, partitioning the line. In the subtracted integral the line equation is $x+z-2s=l$, so $s=y-u$ with Jacobian factor $1/2$. This gives the additional positive density in the assertion.
\end{proof}

\begin{lemma}[Singular part with two probes]\label{lem:paired_double_lines}
The singular part of $4bcK_{bc}$ equals $B_c(y)(\delta_{x-z=a}+\delta_{x-z=-a})-\min(y,c)^2\delta_{x+z=l}/2$.
\end{lemma}
\begin{proof}
Use the branches in Lemma~\ref{lem:paired_double_regular}. The positive choices give $x-z=a$ with $y\ge c$ and weight $c^2/2$. Both negative choices with $s\le r\le c$ give the same line for $0\le y\le c$ and weight $\int_0^y s\,\mathrm ds=y^2/2$. For $r\ge b$ they give $x-z=-a$ with weight $\int_0^{\min(y,c)}s\,\mathrm ds$. Count both lines when $a=0$. The translation leaves the difference fixed and replaces $\min(y,c)^2/2$ by $B_c(y)$ since
\[
 \min(y,c)^2/2=(y^2-(y-c)_+^2)/2-c(y-c)_+.
\]
The remaining line and the effect of its translations were computed in Lemma~\ref{lem:paired_double_regular}. This gives the formula.
\end{proof}

\begin{definition}[Two Fourier variables]\label{def:paired_trace_frequencies}
Use $P=.4096$, $N=8192$, $\lambda_n=47+2\pi\mathrm in/P$ and $\xi_k=2\pi k/N$ for integers $n,k$. For $A=F,R$ write $H_{R,i}=H_{F,i}-H_{U,i}$ and $A_i^\pm=\int H_{A,i}(v)\exp((\lambda_n/2\pm\mathrm i\xi_k/h)v)\,\mathrm dv$.
\end{definition}

\begin{definition}[Site transforms]\label{def:paired_trace_transforms}
For $1\le i,j\le10$ multiply each measure of Definition~\ref{def:paired_local_measures} by $g_i(x)g_j(z)\exp(-\lambda_n(x+z)/2)$ and project to $\delta=z-x$. Denote the integrals against $\exp(-\mathrm i\xi_k\delta/h)$ by $D_n,S_b,B_{bc}$ respectively.
\end{definition}

\begin{definition}[Partial matchings]\label{def:paired_trace_matchings}
For entries $p,q$ of the column of Definition~\ref{def:paired_probe_column}, match any subset of the radius slots of $p$ bijectively to a subset of $q$. Each matched pair gives $B_{bc}$, each unmatched slot gives $S_b$. Write $r$ for the number of resulting factors and $V$ for their product.
\end{definition}

\begin{definition}[Radial pairing]\label{def:paired_trace_radial}
In Definition~\ref{def:paired_trace_frequencies} write $Q_{A p,C q}$ for the entry of $Q$ in blocks $A,C\in\{F,R\}$ and positions $p,q$. Put $Z_{pq}=\sum_{A,C}Q_{A p,C q} A_i^- C_j^+$.
\end{definition}

\begin{definition}[Series for the trace]\label{def:paired_trace_series}
For Definition~\ref{def:paired_trace_matchings} put $(35)_r=35!/(35-r)!$ and
\[
 \mathcal S=\frac1{NhP}\sum_{i,j=1}^{10}\sum_{n,k\in\mathbb Z}\sum_{p,q=1}^{25} Z_{pq}\sum_{\rm matchings}(35)_r D_n^{35-r}V.
\]
\end{definition}

\begin{lemma}[Two Fourier sums]\label{lem:paired_trace_series}
In Section~\ref{subsec:paired_trace_measures} one has $\operatorname{tr}(QM)\le\mathcal S$.
\end{lemma}
\begin{proof}
Each occurrence of a probe in an ordinary product uses a position distinct from the others on its own side. The coincidences across the two sides form exactly one matching of Definition~\ref{def:paired_trace_matchings}. The $r$ marked positions can be assigned in $(35)_r$ ways. For an ordered pair $i,j$ of factors, the remaining $35-r$ positions use $D(x)=g_i(x)g_j(x)J_0(x)$ by Lemma~\ref{lem:paired_single_measure}. Their total has density $D^{*(35-r)}$. Write $x_s,z_s$ for the two lengths at each marked position.

For $t\le T<P$ periodization after multiplication by $\exp(-47t)$ gives
\[
 \frac1P\sum_{n\in\mathbb Z}D_n^{35-r}\exp(\lambda_n t)
 =\sum_{a\ge0}\exp(-47aP)D^{*(35-r)}(t+aP).
\]
Here $D_n$ is as in Definition~\ref{def:paired_trace_transforms}. The series converges absolutely since $D$ has bounded variation and $35-r\ge31$. Insert $t=v-\sum_s x_s$, where $v$ is the argument of the first height. The term $a=0$ gives the original pairing. For each $a>0$ both height arguments are shifted down by $aP$ from their actual totals. After summation these terms are nonnegative by Lemma~\ref{lem:paired_local_positive} applied to the shifted profiles and $Q\ge0$ by Lemma~\ref{lem:paired_ordinary_matrix}.

Now $\delta=\sum_s(z_s-x_s)$ and the two heights give
\[
 W(\delta)=\int H_{A,i}(v)H_{C,j}(v+\delta)\exp(\lambda_n(v+\delta/2))\,\mathrm dv.
\]
The remaining exponentials are precisely those of the projected measures. By Lemmas~\ref{lem:paired_single_measure}, \ref{lem:paired_double_regular} and~\ref{lem:paired_double_lines}, the difference has modulus at most the sum of the probe radii, below $2(.2148)$. Since $T+2(.2148)<Nh$, periodizing $W(\delta)$ with period $Nh$ adds no translate on this range. Its Fourier series is $\sum_k A_i^- C_j^+\exp(-\mathrm i\xi_k\delta/h)/(Nh)$ by changing variables to $v,v+\delta$. The sum of absolute products is bounded uniformly in $n$ by Cauchy's inequality and Parseval applied to the heights times $\exp(\lambda_n v/2)$. This also justifies summing the two series in either order. Integrating against the marked measures and using Definition~\ref{def:paired_trace_radial} gives Definition~\ref{def:paired_trace_series} and proves the inequality.
\end{proof}

\subsection{Truncation of the ordinary trace}\label{subsec:paired_trace_truncation}

\begin{definition}[Weighted norms]\label{def:paired_trace_norms}
For $t=0,\ldots,2851$ let $w_t=\exp(-47th/2)$. Set $d_i^2=h\sum_t g_{i,t}^2w_t^2$ and $p_{it}=hg_{i,t}w_t/d_i$. For $A=F,U,R$ let $L_{i,A}^2$ sum the integrals of $H_{A,i}^2$ on its affine pieces, each times $\exp(47v)$ at the right endpoint $v$. Write $U_{i,A}=d_i^{35}L_{i,A}$.
\end{definition}

\begin{definition}[Strip sums]\label{def:paired_trace_strips}
Let $A(s),B(s)$ sum $p_{it}p_{ju}$ from Definition~\ref{def:paired_trace_norms} over $h|t-u|\le s$, $h(t+u)<s$, respectively. For $b\ge c$ put $\kappa_b=(A(b)+B(b))/(2b)$ and $\kappa_{bc}=(9A(b+c)+8B(b+c))/(16b)+3c/(8b)$.
\end{definition}

\begin{lemma}[Variation of projected measures]\label{lem:paired_trace_strips}
The two marked measures of Definition~\ref{def:paired_trace_transforms} have variation at most $d_i d_j$ times $\kappa_b,\kappa_{bc}$ respectively.
\end{lemma}
\begin{proof}
The single density has modulus at most $(1+\mathbf1_{x+z<b})/(2b)$ for $d<b$ by Lemma~\ref{lem:paired_single_measure} and monotonicity of $J_0$ on the positive half-line. For the double density, $0\le J_1(t)-J_1(t-s)\le s$ for $t\le T$, $s\ge0$, since $J_1'=J_0$ almost everywhere. In Definition~\ref{def:paired_double_regular} the total subtracted from $4\min(c,u)J_0(y)$ is between zero and $2.5\min(c,u)$. Since $J_0(y)>.35$ this gives $|D(y,d)|\le4c$.

If $x+z\ge l$ then $y\ge u$. In the first range the difference of the two $J_1$ terms is at least $cJ_0(y)$ and $J_0(y-u)\ge J_0(y)$. In the second range the corresponding difference is at least $uJ_0(y)$. Thus the upper bound improves to $2c$ in either range, and the lower bound is at least $-1.1c$. The extra density from the translated line in Lemma~\ref{lem:paired_double_regular}, after division by $4bc$, is at most $1/(16b)$ since $c<\eta$. These terms give the strip sums of Definition~\ref{def:paired_trace_strips} by using left exponential values on every cell.

Integrating $J_2'=2J_1$ gives $B_c(y)=\int_0^c(c-t)J_0(y-c+t)\,\mathrm dt$, which lies between zero and $c^2/2$. Cauchy's inequality on each of the three lines of Lemma~\ref{lem:paired_double_lines} therefore bounds its variation by $c d_i d_j/(8b)$. Addition proves the bounds. Also $A(s)\le 2s+h$ by summing over differences and $B(s)\le s$ by Cauchy's inequality. In particular one may use $2$ and $4.625$ in place of the two strip bounds for these radii.
\end{proof}

\begin{definition}[Frequency cutoffs]\label{def:paired_trace_cutoffs}
Let $n_{ij}=n_{ji}$ have the following entries across successive upper triangular rows, reading across the printed lines in order.
\[
 \begin{array}{rrrrrrrrrrr}
 44&55&59&62&69&53&55&55&41&59&65\\
 74&77&86&67&67&69&50&73&79&87&97\\
 75&74&77&53&81&88&102&79&78&81&56\\
 85&111&90&87&91&62&95&65&67&69&47\\
 74&65&69&50&73&68&49&76&36&53&77
 \end{array}
\]
\end{definition}

\begin{definition}[Size of an unmarked transform]\label{def:paired_trace_spectral}
Let $a_{ijt}=\lfloor10^8h g_{i,t}g_{j,t}w_t^2\rfloor$ and $d'_i=\sum_t a_{iit}$. For $0\le n<1024$ take $S_{ijn}=\sum_t a_{ijt}\exp(2\pi\mathrm i nt/4096)$ with the rounding in Lemma~\ref{lem:paired_trace_spectral}.
\end{definition}

\begin{definition}[Spectral upper endpoints]\label{def:paired_trace_spectral_upper}
With Definition~\ref{def:paired_trace_spectral} put $m_{ijn}=\min(1,.001+10^{-5}\lfloor10^5|S_{ijn}|/\sqrt{d'_i d'_j}\rfloor)$ and $m_n=\max_{i,j}m_{ijn}$.
\end{definition}

\begin{lemma}[Unmarked frequencies]\label{lem:paired_trace_spectral}
For $0\le n<1024$ one has $|D_n|\le d_i d_j m_{ijn}$. For $n\ge1024$ one has $|D_n|\le170d_i d_j/n$.
\end{lemma}
\begin{proof}
Use $E=10^{15}$ and let $a$ be the nearest integer to $E\sum_{j=0}^9(-.0047)^j/j!$. Starting with $e_0^\pm=E$, multiply successively by $(a\pm1)/E$ rounding down for $-$ and up for $+$. The alternating remainder places $E\exp(-.0047t)$ between $e_t^-$ and $e_t^+$ with difference at most $4t$ by induction. Use $e_t^-/E$ in $a_{ijt}$. For the phases reduce by quadrant symmetry and round the Taylor polynomials through degree $22$ at $\pi=3.141592653589793$ to $10^{-9}$. The remainder is at most $(\pi/2)^{23}/23!$, so the complex error is below $3\cdot10^{-9}$.

Summing gives $.77<10^{-8}d'_i\le d_i^2<1.233$ and $\max_i g_{i,1500}<2$. Without the cap correction the common factor on each cell in $D_n$ is $\int_0^1\exp(-\lambda_n ht)\,\mathrm dt$ of modulus at most one. The errors in the sum from the site coefficients and phases are below $.00003$ since $2852\cdot10^{-8}+4\cdot10^{-8}<.00003$. The cap costs at most $4\exp(-47\eta)/47<.0001$. Dividing by $.77$ and allowing the last floor in Definition~\ref{def:paired_trace_spectral_upper} costs less than $.001$. The bound one follows from Cauchy's inequality. For larger $n$, integrate by parts with decreasing density as in Lemma~\ref{lem:paired_mask_norms}. The variation including the initial jump is at most $2(31.5)^2<2000$, so the bound is $2000P/(2\pi\cdot.77n)<170/n$ after normalization.

For use below, compute the floors by squaring and take maxima. In consecutive groups of ten from $0$ through $219$, upper bounds on $100m_n$ are
\[
 \begin{array}{rrrrrrrrrrr}
 100&92&81&73&67&61&56&52&49&46&43\\
 41&39&37&35&33&32&30&29&28&27&26
 \end{array}
\]
From $220,270,320,370$ up to the next start or $1024$ the bounds are $25,21,19,17$, respectively.
\end{proof}

\begin{definition}[Absolute matching sum]\label{def:paired_trace_envelope}
For each $i,j,n$ let $E_{ijn}(m,\kappa)$ sum the following quantities over $A,C,p,q$ and matchings of Definition~\ref{def:paired_trace_matchings}, using the corresponding $\kappa$ for each of the $r$ marks.
\[
 \frac{2}{P}|Q_{A p,C q}|(35)_r U_{i,A}U_{j,C} m^{35-r}\prod_{s=1}^r\kappa_s.
\]
\end{definition}

\begin{lemma}[Cost of omitting length frequencies]\label{lem:paired_trace_tail}
Removing $|n|\ge n_{ij}$ from $\mathcal S$ of Definition~\ref{def:paired_trace_series} changes it by less than $.0000011$.
\end{lemma}
\begin{proof}
By Parseval in the proof of Lemma~\ref{lem:paired_trace_series}, the sum over $k$ of $|A_i^-C_j^+|/(Nh)$ is at most $L_{i,A}L_{j,C}$. Thus Lemmas~\ref{lem:paired_trace_strips} and~\ref{lem:paired_trace_spectral} bound the terms at $\pm n$ by Definition~\ref{def:paired_trace_envelope} with $m=m_{ijn}$. For the matching sum, remove the first slot of $p$ and either keep it single or pair it with each slot of $q$ in turn, removing that slot too. When $p$ is empty take all remaining slots of $q$ singly. This counts the empty matching once. Summing just $|Q_{A p,C q}|(35)_r$ gives a number between $8835$ and $8836$.

For the finite sums bound $d_i^2$ above with $e_t^+/E$ from Lemma~\ref{lem:paired_trace_spectral}. Bound $p_{it}$ above by rounding $hg_{i,t}\sqrt{10^8e_t^+/(Ed'_i)}$ up to $10^{-9}$. On an affine piece $[x,y]$ with one-sided heights $a,b$ use $(y-x)(a^2+ab+b^2)/3$ for the squared integral in Definition~\ref{def:paired_trace_norms}, taking the union of the knots for $R$. Bound $\exp(47y)$ by the sum through degree $100$ plus $10^{-30}$ by the geometric tail. Round $U_{i,A}$ and $\kappa$ up to multiples of $10^{-6}$ by integer comparisons. The sums give
\[
 \begin{aligned}
 \sum_i(U_{i,F}+U_{i,U})&<48,\qquad .086<\kappa_s<1.673,\\
 \sum_{i,j}\sum_{n=n_{ij}}^{219}E_{ijn}(m_{ijn},\kappa)&<10^{-6}.
 \end{aligned}
\]
Here and below one may use $52$ in place of $48$ also with the larger squared endpoint on each piece. For the second sum use Definition~\ref{def:paired_trace_cutoffs}, raising $m_{ijn}$ to powers $31$ through $35$ and weighting each by the matching sum for $r=4$ through zero.

The product of mark bounds is at most $22$ since there are at most four slots and a double mark uses two. By Lemma~\ref{lem:paired_trace_spectral}, the remaining tail is at most
\[
 \frac{2\cdot9000\cdot52^2\cdot22}{P}\{50(.25^{31}+.21^{31}+.19^{31})+654(.17)^{31}+\frac{170^{31}}{30\cdot1023^{30}}\}<3\cdot10^{-8}.
\]
The last term uses the integral from $1023$ to infinity. Addition proves the bound.
\end{proof}

\begin{definition}[Projected cells]\label{def:paired_trace_cells}
For $\delta/h=j+t$ with $j\ge0$ integral and $0<t<1$ use $q=0,1$, $k=j+q$, $e=t-q$ and $s=2p+k+1$ for $0\le p<2852-k$. Put $w=h(s/2+r)$, $x=w-\delta/2$, $z=w+\delta/2$ with $2|r|\le1-|e|$. For negative differences interchange the two arguments.
\end{definition}

\begin{lemma}[Projection to difference cells]\label{lem:paired_trace_cells}
For a regular density $K$, the projected density in $t$ is $h^2\sum_{q,p}g_{i,p}g_{j,p+k}\int K(x,z)\exp(-\lambda_n w)\,\mathrm dr$ on the positive side.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_trace_cells}, $x/h=p+1/2+r-e/2$ and $z/h=p+k+1/2+r+e/2$. The cell intersection gives exactly the stated limits and the absolute Jacobian from $t,r$ is $h^2$. This proves the formula by Definition~\ref{def:paired_trace_transforms}. For negative differences interchange the angular indices.

For Lemma~\ref{lem:paired_double_lines} the line $x+z=l$ has $w=l/2$, so retain $s=l/h$ and add
\[
 -\frac{h\min(u,c)^2}{16bc}g_{i,p}g_{j,p+k}\exp(-\lambda_n l/2)
\]
from $|\mathrm dx/\mathrm dt|=h/2$. On $\delta=\pm a$ the atoms have weights given by integration in $y$, with integrand $B_c(y)g_i(y)g_j(y+a)\exp(-\lambda_n(y+a/2))/(4bc)$ for the positive sign and interchanged factors for the other. The breakpoints of $B_c$ and these cell factors are grid points.

In the regular terms all cutoffs in $d$ are cell endpoints. The cutoff $y=\eta$ is also a cell boundary. The arguments $y-u,y-v$ equal $w-l/2,w-a/2$, respectively. Their cutoffs at zero and $\eta$ occur only at endpoints or $r=0$ because $2w/h=s+2r$. Thus each open half in $r$ has a single analytic expression.
\end{proof}

\begin{definition}[Polynomial approximation of a projection]\label{def:paired_trace_nodes}
In Lemma~\ref{lem:paired_trace_cells} interpolate the regular density in $t$ at eight Gauss--Legendre nodes on $[0,1]$. Use the six-point Gauss--Legendre rule on each half in $r$, and the five-point rule on each cell for an atom. Keep the reflected line as a quadratic.
\end{definition}

\begin{definition}[Local expansions]\label{def:paired_trace_log}
For the regular part in Definition~\ref{def:paired_trace_nodes} expand each active logarithm and reciprocal through order four at $h(p+1/2)$ in $y$ or $hs/2$ in $w$. Use the exact central value and the primitive of the resulting $J_0$ polynomial for $J_1$.
\end{definition}

\begin{definition}[Quadrature error factors]\label{def:paired_trace_remainders}
Put $\eta_n=|\lambda_n|h/2$, $T_j(v)=\sum_{i=0}^j v^i400^{i-j}/i!$ and $E_n=(T_8(\eta_n)+T_7(\eta_n))/12870$. Set
\[
 e_n=810 E_n+1.1\cdot10^{-17}+\frac{810 T_{12}(\eta_n)}{13\cdot924^2}+\frac{610 T_{10}(2\eta_n)}{11\cdot252^2}.
\]
\end{definition}

\begin{lemma}[Accuracy on a projected cell]\label{lem:paired_trace_remainders}
For each marked measure the total variation error of Definitions~\ref{def:paired_trace_nodes} and~\ref{def:paired_trace_log} is at most $d_i d_j e_n$.
\end{lemma}
\begin{proof}
On $[0,1]$ the monic shifted Legendre polynomial of degree $m$ has maximum modulus $1/\binom{2m}m$ and squared norm $1/((2m+1)\binom{2m}m^2)$ by Rodrigues' formula and the Legendre integral representation. Thus interpolation at its roots costs the former factor times $\sup|f^{(m)}|/m!$. Applying the Hermite remainder with double nodes and integrating gives the latter factor times $\sup|f^{(2m)}|/(2m)!$ for quadrature. These bounds for complex values follow by taking real projections. An interpolant $p$ of degree below $m$ satisfies $\int|p|\le(\sum w_j|p(t_j)|^2)^{1/2}$ by exact quadrature on $|p|^2$.

Scale each half in $r$ to $[0,1]$. In either normalized variable the slope of $w$ has modulus at most $h/2$, that of $y$ at most $h$. Continue the fixed branch of each formula to radius $400$ about the point of differentiation. An active logarithm at $x_0\ge\eta$ changes by at most $-\log(1-.04/\eta)<.311$. Thus $|J_0|\le1.5$, $|J_1|\le.35$, $|J_2|\le.11$ by integrating the derivatives over displacements at most $.04$. The reciprocal is bounded by $1/(.15-.04)$. In Lemmas~\ref{lem:paired_single_measure} and~\ref{lem:paired_double_regular} use $|u|\le c+.02$ on $d>a$, $c\ge.0128$ and the same estimates to get $|K|\le100/b$. For an atom $|B_c|/(4bc)\le(.11+.15\cdot.35)/(4\cdot.0128^2)<300$.

Cauchy's estimate for the kernel and the exponential series give the normalized derivative bounds $100 T_j(\eta_n)/b$ after removing the real exponential at the evaluation point. In $t$ the affine half-width contributes the additional preceding coefficient, giving $E_n$ of Definition~\ref{def:paired_trace_remainders}. Summing over the strip $|x-z|\le2b$ costs at most $4bd_i d_j$ by Cauchy's inequality on translates. Replacing each variable width by its maximum costs at most $2\exp(.0047)<2.02$ since its mean is half its maximum. Hence $810$ suffices for both the interpolation and the six-point term. On the two atoms the exponential slope is $h|\lambda_n|$, and $600\exp(.0047)<610$ suffices by the line estimate of Lemma~\ref{lem:paired_trace_strips}.

Finally put $q=1/3000$. The logarithm tail is at most $q^5/(5(1-q))$, its integrated error at most $h q^5/(10(1-q))$ and the reciprocal relative error at most $q^5$. Substituting in the two densities gives error below $1.25\cdot10^{-18}/b$. Multiplication by $4b\cdot2.02$ costs less than $1.1\cdot10^{-17}$. The reflected line is exact by Lemma~\ref{lem:paired_trace_cells}. Adding proves the assertion.
\end{proof}

\begin{lemma}[Integrated approximation error]\label{lem:paired_trace_quadrature}
After the cutoff in Lemma~\ref{lem:paired_trace_tail}, the polynomial approximation changes $\mathcal S$ by less than $.00000054$.
\end{lemma}
\begin{proof}
In Section~\ref{subsec:paired_trace_truncation} telescope the product over the $r$ marked positions. The coefficient of $e_n$ is at most $33$ including higher terms since the three largest products are $2^4$, $4.625\cdot2^2$ and $4.625^2$, and $e_n<10^{-9}$ for $n\le219$. By Lemma~\ref{lem:paired_trace_remainders} and the proof of Lemma~\ref{lem:paired_trace_tail}, the cost is bounded by
\[
 \frac{2\cdot9000\cdot52^2\cdot33}{P}\sum_{n=0}^{219} m_n^{31} e_n<5.4\cdot10^{-7}.
\]
For the last inequality use the ten-frequency upper bounds of Lemma~\ref{lem:paired_trace_spectral}, inserting $\eta_n\le h(47^2+(2(3.141593)n/P)^2)^{1/2}/2$ in each summand and rounding the root up to $10^{-9}$.
\end{proof}

\subsection{Summation in the difference variable}\label{subsec:paired_trace_angles}

\begin{definition}[Groups of angular frequencies]\label{def:paired_angle_groups}
Write $k=k_0+Nm$ with $-N/2\le k_0<N/2$ and $\theta=2\pi k_0/N$ in Definition~\ref{def:paired_trace_frequencies}. Put $e=\lambda_n h/2$ and $y_m=\pi/(\mathrm i(\theta+2\pi m))$ for $m\ne0$.
\end{definition}

\begin{definition}[Endpoint differences]\label{def:paired_angle_jumps}
After Definition~\ref{def:paired_trace_nodes} let $p_j(t)$ be the density of one mark in $\delta/h=j+t$, $0<t<1$, for all integral $j$, zero off its support. Put $b_{jr}=p_j^{(r)}(0)-p_{j-1}^{(r)}(1)$ and $B_r=\pi^{-r-1}\sum_j|b_{jr}|$ for $0\le r\le7$.
\end{definition}

\begin{lemma}[Polynomial form of a marked factor]\label{lem:paired_angle_jumps}
For $m\ne0$ each mark is the transform of its atoms at $\theta$ plus $\sum_{r=0}^7(y_m/\pi)^{r+1}\sum_j b_{jr}\exp(-\mathrm ij\theta)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_angle_jumps} integrate $p_j(t)\exp(-\mathrm i(\theta+2\pi m)(j+t))$ by parts eight times. The last derivative vanishes. The two terms at $j$ have the common phase $\exp(-\mathrm ij\theta)$ since $j$ is integral. This gives the formula, including the atoms at integral multiples of $h$ by Lemma~\ref{lem:paired_trace_cells}. For $m=0$ integrate directly, using the moments
\[
 \int_0^1 t^r\exp(-\mathrm i\theta t)\,\mathrm dt=\sum_{a\ge0}\frac{(-\mathrm i\theta)^a}{a!(a+r+1)}.
\]
\end{proof}

\begin{lemma}[Radial transform at the other frequencies]\label{lem:paired_angle_radial}
For $\sigma=\pm1$ and $m\ne0$, $A_i^\sigma/y_m$ is a sum over the radial knots of rational functions of $y_m$ times phases $\exp(2\pi\mathrm i\sigma m v/h)$.
\end{lemma}
\begin{proof}
Write $H=H_{A,i}$ and let $\Delta$ denote the right limit minus the left limit at a knot $v$, including both endpoints with zero extension. Integrating the affine pieces of Definition~\ref{def:paired_mesh_heights} twice gives, for $z=e+\mathrm i\sigma(\theta+2\pi m)$,
\[
 A_i^\sigma=h\sum_v\exp(zv/h)(-\Delta H(v)/z+h\Delta H'(v)/z^2).
\]
Since $z=(\sigma\pi+ey_m)/y_m$ by Definition~\ref{def:paired_angle_groups}, after division by $y_m$ the rational factor at $v$ is
\[
 h\exp((e+\mathrm i\sigma\theta)v/h)\{ -\Delta H(v)/(\sigma\pi+ey_m)+hy_m\Delta H'(v)/(\sigma\pi+ey_m)^2\}.
\]
Only $X_*/h=2624.85$ is nonintegral among all knots. In a product with opposite signs the possible phase indices modulo one are therefore $0,.85,.15$.
\end{proof}

\begin{definition}[Angular summand]\label{def:paired_angle_summand}
At fixed $i,j,n,k_0$ express the sum over $p,q$ and matchings in Definition~\ref{def:paired_trace_series} as $y_m^2\sum_{a=0,.85,.15}\exp(2\pi\mathrm i am)G_a(y_m)$ by Lemmas~\ref{lem:paired_angle_jumps} and~\ref{lem:paired_angle_radial} for $m\ne0$.
\end{definition}

\begin{definition}[Twelve evaluation points]\label{def:paired_angle_weights}
Put $\zeta=\exp(2\pi\mathrm i/12)$, $M_{s,a}=\sum_{m\ne0}y_m^s\exp(2\pi\mathrm i am)$ for $s\ge2$ and $W_{ja}=\sum_{r=0}^{11}\zeta^{-jr} M_{r+2,a}/12$ for $0\le j<12$.
\end{definition}

\begin{lemma}[Summing the angular translates]\label{lem:paired_angle_weights}
Replacing the $m\ne0$ terms by $\sum_{j,a}W_{ja}G_a(\zeta^j)$ costs at most $3\sum_a\sum_{r\ge12}|[y^r]G_a(y)|$.
\end{lemma}
\begin{proof}
Here $|e|/\pi<.028$ by Definition~\ref{def:paired_trace_cutoffs}. The functions in Definition~\ref{def:paired_angle_summand} therefore have absolutely convergent expansions on the closed unit disk. In Definition~\ref{def:paired_angle_weights} summing $\zeta^{j(r-t)}$ over $j$ selects $r\equiv t$ modulo $12$. Thus each monomial of degree $r$ is weighted by $M_{2+(r\bmod12),a}$ in place of $M_{2+r,a}$. Since $|y_m|\le1$, both weights are bounded in modulus by $\sum_{m\ne0}|y_m|^2$. Pairing $m$ and $-m$ gives an increasing function of $|\theta|$ with endpoint value $\pi^2/4-1<1.468$ at $\pi$, by summing reciprocal odd squares. This proves the estimate.

To evaluate the weights define $B_l(a)$ by $t\exp(at)/(\exp(t)-1)=\sum_l B_l(a)t^l/l!$. The derivative identity $B_l'=lB_{l-1}$ and $B_l(1)-B_l(0)=\mathbf1_{l=1}$ give Fourier coefficients $-l!/(2\pi\mathrm i m)^l$ for $m\ne0$ by integration by parts. The constant coefficient vanishes for $l\ge1$. Expanding $(1+\theta/(2\pi m))^{-s}$ gives
\[
 M_{s,a}=-\pi^s\sum_{l\ge s}\binom{l-1}{s-1}(-\mathrm i\theta)^{l-s}B_l(a)/l!.
\]
For $2\le s\le13$ the tail after $143$ has modulus at most $4\sum_{l\ge144}\binom{l-1}{s-1}2^{-l}<4\cdot10^{-26}$ since $|B_l(a)|/l!\le4/(2\pi)^l$. For the last inequality majorize by the first term times $1/(1-72/132)$ at $s=13$.
\end{proof}

\begin{definition}[Products of two transforms]\label{def:paired_trace_vector}
For the six radii of Definition~\ref{def:paired_probe_radii} let $V_{\circ}$ have four groups $D_n^2$, $(D_n S_b)_b$, $(S_bS_c)_{b\ge c}$ and $(D_n B_{bc})_{b\ge c}$. Include every pair of radii in the last two groups, with repetitions allowed.
\end{definition}

\begin{lemma}[Three symmetric matrices]\label{lem:paired_trace_vector}
The sum over matchings and columns in Definition~\ref{def:paired_trace_series} is $D_n^{31}\sum_{i'=0}^2 H_{i'}V_{\circ}^\top C_{i'}V_{\circ}$ for symmetric matrices of order $49$.
\end{lemma}
\begin{proof}
Use $H_0=F_i^- F_j^+$, $H_1=(F_i^- R_j^++R_i^-F_j^+)/2$ and $H_2=R_i^-R_j^+$. Start three zero matrices. For each ordered $p,q$ use the recursion in Lemma~\ref{lem:paired_trace_tail}. With no matching place the single factors of each column on its own side. Otherwise place one double factor on one side and all remaining factors on the other. Pad each side to degree two with $D_n$. This gives two indices of Definition~\ref{def:paired_trace_vector}, as each side has at most two singles or a single double factor. At these indices add $(35)_r$ times the three entries
\[
 Q_{Fp,Fq},\qquad Q_{Fp,Rq}+Q_{Rp,Fq},\qquad Q_{Rp,Rq}
\]
to the respective matrices and finally average each matrix with its transpose. Exchanging $p,q$ preserves the matching product and interchanges the mixed entries by symmetry of $Q$. Thus the two mixed radial products may be averaged. The padding supplies $4-r$ unmarked factors, giving the stated identity.

For the absolute sums, add the absolute entries of $2\cdot10^{15}C_{i'}$ over the three matrices. The total is $16743414282962555626$. Summing in each pair of groups and dividing by $2\cdot10^{15}$ gives the entrywise upper bounds
\[
 M_*=\begin{pmatrix}2&12&71&3\\12&138&885&45\\71&885&5546&327\\3&45&327&10\end{pmatrix}.
\]
\end{proof}

\begin{definition}[Majorant of the endpoint differences]\label{def:paired_angle_majorant}
Use the polynomial $J$ with zero constant term and coefficients of degrees one through eight equal to $.008,.002,4\cdot10^{-6},2\cdot10^{-6},8\cdot10^{-9},4\cdot10^{-9},4\cdot10^{-10},4\cdot10^{-10}$ in this order.
\end{definition}

\begin{lemma}[Cost of the twelve evaluations]\label{lem:paired_angle_majorant}
If $B_r\le [x^{r+1}]J$ for all marks and retained $n$, the substitution of Lemma~\ref{lem:paired_angle_weights} costs less than $1.74\cdot10^{-7}$ in the trace.
\end{lemma}
\begin{proof}
In Section~\ref{subsec:paired_trace_angles}, majorize absolute coefficients term by term. The atom sum is at most $cd_id_j/(4b)<1$ by Lemma~\ref{lem:paired_trace_strips}, and $|D_n|\le d_id_j<1.3$. Thus the four groups in Lemma~\ref{lem:paired_trace_vector} have the column of majorants $z=(1.3^2,1.3J,J^2,1.3(1+J))^\top$ by Definition~\ref{def:paired_angle_majorant}.

For each $i$ sum $\exp(47v/2)(|\Delta H(v)|,h|\Delta H'(v)|)$ at the knots of $F$ and $U$ to get $(a_i,b_i)$. Use slope $(H(t)-H(s))/(t-s)$ on $[s,t]$ and zero outside the support. In the order of Definition~\ref{def:paired_mesh_knots} this gives
\[
 \frac{\sqrt{225h/P}}{\pi}\sum_i d_i^{31}(a_i,b_i/\pi)\le(14.036,1.289).
\]
The two upper bounds follow by the exponential and square root bounds in Lemma~\ref{lem:paired_trace_tail}, with $\pi>3.14159$. The factor $225$ bounds the number of retained signed $n$ and the $N$ choices of $k_0$ cancel the $N$ in Definition~\ref{def:paired_trace_series}. Since $|e|/\pi<.028$, the two radial factors in Lemma~\ref{lem:paired_angle_radial}, summed with $D_n^{31}$ and the normalization, have majorant
\[
 (14.1/(1-.028x)+1.3x/(1-.028x)^2)^2.
\]
Multiply this expression by $z^\top M_*z$ to obtain $G(x)$. Starting with the coefficients $.028^j$ and $(j+1).028^j$ of the two denominators inverted, multiply through degree $11$. Subtract these coefficients from the value at one. By Lemma~\ref{lem:paired_angle_weights} the total error is at most
\[
 3(G(1)-\sum_{j=0}^{11}[x^j]G)<.000000173797<.000000174.
\]
This proves the bound.
\end{proof}

\subsection{Evaluation of the ordinary trace}\label{subsec:paired_trace_evaluation}

\begin{definition}[Increments for the matching sum]\label{def:paired_trace_increments}
Use $\epsilon=10^{-12}$, $T=.2852$ and the upper endpoints of Lemma~\ref{lem:paired_trace_tail}. Set $v_b=5\kappa_b$ and $v_{bc}=(4+3T/c)\kappa_{bc}+3$ for $b\ge c$. Write $\mathbf1$ for the constant increment one on the marks.
\end{definition}

\begin{definition}[Sum of absolute terms]\label{def:paired_trace_sensitivity}
Let $E(a,v)$ sum $E_{ijn}(m_{ijn}+a,\kappa+v)$ of Definition~\ref{def:paired_trace_envelope} over all ordered $i,j$ and $0\le n<220$. The increments may depend on $i,j$ and the mark.
\end{definition}

\begin{lemma}[Errors before angular summation]\label{lem:paired_trace_sensitivity}
We have $E(0,0)<1180000$, $E(10^{-14},\epsilon v)-E(0,0)<.0000278$ and $E(0,\epsilon\mathbf1)-E(0,0)<.000011$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:paired_trace_increments} in Definition~\ref{def:paired_trace_sensitivity}. For each list of marks accumulate the four sums of $(35)_r|10^{15}Q_{Ap,Cq}|$ indexed by $A,C$ using Lemma~\ref{lem:paired_trace_tail}. Sorting the lists gives $885$ distinct lists. For each $i,j$ multiply these four sums by $10^{12}U_{i,A}U_{j,C}$, respectively, and add. Call the result $q_{ij}(s)$ for list $s$.

With $R=10^{20}$ round each increment up to a multiple of $1/R$. For $r=0,\ldots,4$ multiply
\[
 \sum_{|s|=r}q_{ij}(s)\prod_{l\in s}R(\kappa_l+v'_l)
 \quad\text{by}\quad \sum_{n=0}^{219}(R(m_{ijn}+a))^{35-r}.
\]
Sum over $r,i,j$ and multiply by $2/(P10^{27}R^{35})$. With $\sum_i10^6(U_{i,F}+U_{i,U})=47131794$ and extreme rounded $10^6\kappa_l$ equal to $86991,1672096$, this gives the following upper endpoints, subtracting the zero increment before division in the last three rows.
\[
 \begin{array}{ccr}
 a&v'&\text{upper endpoint}\\ \hline
 0&0&1179385.24\\
 10^{-14}&\epsilon v&.000027792\\
 0&\epsilon\mathbf1&.000010915\\
 10^{-14}&0&.000000388
 \end{array}
\]
The differences bound changes of the corresponding products by expansion and the triangle inequality, with Parseval as in Lemma~\ref{lem:paired_trace_tail}. For increments applied successively or doubled, evaluate the first derivatives along the segment of increase. The other factors in each derivative grow in product by less than $1.0001$, since $m_{ijn}\ge.001$, $\kappa_l>.086$, $c\ge.0128$ and the degree is $35$. This remains true if each marked bound already includes the error $e_n<10^{-9}$ of Lemma~\ref{lem:paired_trace_remainders}.
\end{proof}

\begin{definition}[Bounds at the twelve points]\label{def:paired_trace_other_norms}
For $A=F,U$ use the jumps of $H=H_{A,i}$ in Lemma~\ref{lem:paired_angle_radial}. Put $G_{i,A}=h\sum_v\exp(47v/2)(|\Delta H(v)|+h|\Delta H'(v)|/3.05)/3.05$ and $G_{i,R}=G_{i,F}+G_{i,U}$.
\end{definition}

\begin{definition}[Absolute sum at the twelve points]\label{def:paired_trace_other_sum}
In $E(0,0)$ retain $0\le n\le110$, replace $U_{i,A}$ by $d_i^{35}G_{i,A}$ and use $\kappa_b=(.0110001+t)/(d_i d_j)$, $\kappa_{bc}=\kappa_b+c/(4b)$. Multiply by $5.1/h$ and call the result $E_*(t)$.
\end{definition}

\begin{lemma}[Errors at the twelve points]\label{lem:paired_trace_other_sum}
We have $E_*(0)<19$ and $E_*(10^{-7})-E_*(0)<.000063$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_angle_weights}, Parseval on the twelve points and Cauchy's inequality give
\[
 \sum_j|W_{ja}|\le(\sum_{r=0}^{11}|M_{r+2,a}|^2)^{1/2}\le\sqrt{12}(\pi^2/4-1)<5.1.
\]
The denominators in Lemma~\ref{lem:paired_angle_radial} have modulus at least $\pi-.085>3.05$. Definition~\ref{def:paired_trace_other_norms} bounds the sum of the absolute knot contributions, including the split into phases. Hence summing over $k_0$ gives the multiplier of Definition~\ref{def:paired_trace_other_sum}. For marks with the bounds of Lemma~\ref{lem:paired_angle_majorant}, use $J(1)<.011$ and the two atoms of Lemma~\ref{lem:paired_trace_strips}. The extra $10^{-7}$ in the numerator covers rounding the atoms.

Use the integer sums of Lemma~\ref{lem:paired_trace_sensitivity} with $10^9$ in place of $10^6$ for the norms. For $d_i^{35}$ round the upper bound up to $10^{-21}$ before multiplication. Round the product and $10^8/\sqrt{d'_i d'_j}$ up to $10^{-9}$. Use this last bound for $1/(d_i d_j)$ and round the two mark bounds at $t=0$ up to $10^{-9}$ before adding the $t$ term. For example the ten upper endpoints of $10^9d_i^{35}G_{i,F}$ are
\[
 70415,105171,19444,170011,416002,22754,164351,106127,36898,18436.
\]
Before multiplication by $5.1/h$ the sum is below $.000372$ and the increase below $1.231\cdot10^{-9}$. The claimed bounds follow. Since all coefficients are nonnegative the increase at $t=5\cdot10^{-8}$ is below $.0000315$.
\end{proof}

\begin{definition}[Arithmetic for the finite sum]\label{def:paired_trace_precision}
Round real operations to nearest with $53$ binary digits, ties to even. Write $u_0=2^{-53}$ and $\gamma_j=ju_0/(1-ju_0)$. Use separate real and imaginary parts. In a table with $d$ decimal places use multiples of $10^{-d}$, rounding divisions down in the fixed point products.
\end{definition}

\begin{lemma}[Elementary factors]\label{lem:paired_trace_tables}
The error in $D_n$ is at most $10^{-14}d_i d_j$. The half-cell exponential and angular powers have absolute errors below $3u_0$ after conversion.
\end{lemma}
\begin{proof}
Use Section~\ref{subsec:paired_trace_evaluation} and Definition~\ref{def:paired_trace_precision}. A path of $j$ real products and additions contributes at most $\gamma_j$ times the corresponding sum of moduli, by expanding the rounding factors and using $(1+u_0)^j\le(1-ju_0)^{-1}$. A complex product costs at most $5u_0$ times the product of moduli by resolving the four products and two sums. These bounds allow one rounding of a product and sum together. At underflow one may add $10^{-300}$ per operation. Fewer than $10^{18}$ operations occur, with subsequent amplification less than $10^{100}$ by the bounds on the factors and sums below, so this costs less than $10^{-100}$.

Use $38$ decimal places for the tables of powers of $\exp(-\lambda_n h/2)$ and $\exp(-2\pi\mathrm i/N)$. Start with the exponential through degree $29$ and multiply successively. Here $|\lambda_n h/2|<.085$ by Definition~\ref{def:paired_trace_cutoffs}. The initial remainder is at most $2(.085)^{30}/30!$. The error before conversion is below $10^{-29}$ since at most $8192$ steps of modulus at most one each introduce less than $10^{-35}$. For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ through $60$ terms of each alternating series, by the tangent addition law.

On cell $p$ write $x=h(p+1/2+v)$ with $|v|\le1/2$. In Lemma~\ref{lem:paired_single_measure} integrate the product of the degree $28$ exponential in $v$ and degree six expansion of $J_0$ about the midpoint. For logarithms at $t\ge\eta$ take $z=(t-\eta)/(t+\eta)$ and sum $2z^{2j+1}/(2j+1)$ from $j=0$ through $35$. The tail is at most $2(.311)^{73}/(73(1-.311^2))$. The other two tails together are below $10^{-24}$ by $|hv/t|\le1/3000$. Odd powers integrate to zero and degree $2r$ gives $4^{-r}/(2r+1)$. Form the moments before conversion, using $38$ places or rational arithmetic. The sum of moduli of the integrated series is below $1.1$ by $\exp(.085)/(1-1/3000)<1.1$.

Include $h$ and the midpoint exponential before conversion, then multiply by $g_{i,p}g_{j,p}$. Add adjacent pairs, retaining an unpaired last term, through twelve levels. The error per cell including these additions is at most $\gamma_{60}$ times $1.1hg_{i,p}g_{j,p}w_p^2$ by the product bound. Sum by Cauchy's inequality and Definition~\ref{def:paired_trace_norms}.
\end{proof}

\begin{definition}[Weights in a projected cell]\label{def:paired_trace_bin_weights}
For each orientation of Definition~\ref{def:paired_trace_cells} put $a_p=g_{i,p}g_{j,p+k}\exp(-\lambda_n hs/2)$ and $\rho_k=\sum_p|a_p|$. Use the indicated exchange of $i,j$ on reflection.
\end{definition}

\begin{lemma}[Errors of the regular terms]\label{lem:paired_trace_regular_precision}
In units $h^2\epsilon(1-|e|)\rho_k$, errors for $J_0,J_1$ at $y$ are at most $1,T$ and at $w-L$ at most $1.8,1.8T$ for $2L=b,a,l$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:paired_trace_bin_weights} with $e=t-q$ as in Definition~\ref{def:paired_trace_cells}. Sum first against $a_p$, removing the common exponential $\exp(-\lambda_n hr)$. For $y$ the center is $h(p+1/2)$ and the displacement is $h(r-e/2)$. For $w-L$ they are $hs/2-L$ and $hr$. Use Definition~\ref{def:paired_trace_log}, adding the corrections from the logarithm only on the active part. For $J_1$ include its exact central value before integrating the $J_0$ polynomial.

For clarity, at a threshold $H=2L/h$ start with the full sums against $1,hs/2$. Subtract the sums on $s\le H$, add back equality on $r>0$ and form the shifted first moment by subtracting $L$ times the zeroth. For the logarithmic correction use $s>H+3000$, with equality again on $r>0$. These tests are on integers. Accumulate the prefixes by the distinct thresholds $b/h,(b+c)/h,|b-c|/h$ in increasing order. At fixed $k$ their successive differences contain at most $280$ values of $p$, with at most $41$ blocks by Definition~\ref{def:paired_probe_radii}. For the full sums one may split the phase at $2p$ and $k+1$ by Lemma~\ref{lem:paired_trace_tables}.

For the quadrature data use the roots of the shifted Legendre polynomials $P_m(2t-1)$ with $P_m(1)=1$ and weights $1/(t(1-t)(2P'_m(2t-1))^2)$ for $m=5,6,8,18$. Enclose the roots by bisection between consecutive roots of the preceding degree, adjoining both endpoints and using Rodrigues' formula. Refine to width $10^{-80}$ and take $68$ decimal places for nodes, weights and cardinal polynomials before conversion.

In units of $\rho_k$ the errors of a full and a prefix sum together cost $\gamma_{2852}+\gamma_{330}<3.54\cdot10^{-13}$ times the largest coefficient. For the shifted first moment the two coefficients together cost at most $T+.1468<1.52T$. Corrections at the cap have at most $1352$ terms and cost $\gamma_{1352}<1.51\cdot10^{-13}$ times their respective bounds $.65,.30T$. Indeed $\log(T/\eta)<.643$ and $T\log(T/\eta)-T+\eta<.17T$, with displacements at most $h/2$. For the active reciprocal the bound is $1.001/\eta$.

For the remaining scalar operations use $31$ terms of the logarithm series of Lemma~\ref{lem:paired_trace_tables} and degree $18$ for the local exponential of argument at most $.17$ in modulus. The tails are below $10^{-30}$. The positive logarithm series has sum below $.65$ and weighted sum of absolute terms times their degrees at most $2(.311)/(1-.311^2)<.69$. Thus rounding the ratio and forming the powers by multiplication costs less than $110u_0$ in absolute value, including the additions. Use grid differences before scaling by $h$.

For the exponential the corresponding sums are at most $1.19,.21$. Multiplying each degree by ten rounding units for complex arithmetic and allowing $20$ additions costs below $40u_0$. For the degree five polynomials the absolute sums after the constant term are bounded by $2/3000$ in units $1,T,1/\eta$, respectively. Allow $50u_0$ for forming each argument and its first five powers, $60u_0$ for the two phases and products with the site weights and $100u_0$ for weights, products and addition over the twelve nodes. Even doubling the sum of these scalar allowances costs less than $10^{-13}$ in the same units. Multiplying by the total width $1-|e|$ gives the stated bounds and the bound $\epsilon(1-|e|)\rho_k/\eta$ for the active reciprocal.
\end{proof}

\begin{lemma}[Rounding the marked measures]\label{lem:paired_trace_round_projection}
Rounding the ordinates before interpolation and the weights of the atoms changes each projected measure by at most $2\epsilon v_s d_i d_j$ in variation.
\end{lemma}
\begin{proof}
For the regular terms use Lemma~\ref{lem:paired_trace_regular_precision}. Passing to the interpolant costs at most $2/\sqrt3$ relative to the full strip sum. Indeed for each $q$ the width is $t$ or $1-t$, of squared integral $1/3$ in the eight-node rule. Apply the interpolant inequality of Lemma~\ref{lem:paired_trace_remainders}. Each ordered pair of grid cells occurs at most twice, counting both orientations at $k=0$, and $h^2\rho_k$ uses midpoint weights bounded by the left weights of Definition~\ref{def:paired_trace_strips}.

The numerator in Lemma~\ref{lem:paired_single_measure} costs $2+1.8$ in the units of Lemma~\ref{lem:paired_trace_regular_precision}. In Lemma~\ref{lem:paired_double_regular} the coefficients of the errors in the two $J_1$ terms give at most $\max(3\cdot1.8,2+2\cdot1.8)T$. The remaining terms give at most $4c+.9c+c^2/(4\eta)<5.2c$. Thus the multipliers of $\epsilon\kappa_b,\epsilon\kappa_{bc}$ are at most
\[
 \frac{2(2+1.8)}{\sqrt3}<5,\qquad
 \frac2{\sqrt3}\frac{16}{9}\frac{5.2+5.6T/c}{4}<4+3T/c.
\]
Here $16/9$ converts the full strip into the double bound. Form $u$ from $(l/h-j-t)h/2$ and use the integer cell for each test. The remaining products and additions in each density use fewer than $100$ real operations per term with coefficients bounded by the same absolute sums, so doubling these bounds suffices.

For the atoms in Lemma~\ref{lem:paired_trace_cells} evaluate $B_c$ of Definition~\ref{def:paired_probe_lengths} on the five nodes in each cell, including both orientations for $a=0$. The arguments $y,y-c$ cost at most $8u_0T$ in absolute error. Their active logarithms at the rounded arguments cost at most $40u_0$ since the ratio costs at most $5u_0$ relatively, the weighted sum of powers is below $.69$ and $31$ additions cost at most $.65\gamma_{31}$. Use the active branch from the grid. Since $J'_2=2J_1$ and $J'_1=J_0$, argument perturbations cost at most $16u_0T^2,8u_0T$ respectively. The formulas in Definition~\ref{def:paired_translated_powers} give further errors below $100u_0T^2,70u_0T$ including logarithms. Indeed the absolute terms sum to less than $4T^2,3T$, with at most twelve remaining operations per term. Thus $B_c$ costs at most $180u_0T^2$ using $c/T<.52$.

The two line sums together therefore cost at most
\[
 d_i d_j(\frac{360u_0 T^2}{4(.0128)^2}+\gamma_{16000}/4)<6\epsilon d_i d_j.
\]
For this bound allow $5\cdot2852$ additions for the atoms in each orientation, use the local exponential as in Lemma~\ref{lem:paired_trace_regular_precision} and apply Cauchy's inequality on each translate. The second term uses the total atom bound $cd_i d_j/(4b)$. The reflected quadratic on $x+z=l$ has only one $p$ for each $k$ and costs less than $\gamma_{100}d_i d_j$ by the same line bound. The strict inequality above absorbs this term as well. Combining with Definition~\ref{def:paired_trace_increments} gives the result.
\end{proof}

\begin{definition}[Rounded projections]\label{def:paired_rounded_projections}
Use $i\le j$ and $0\le n<n_{ij}$, with multiplicity $(1+\mathbf1_{i<j})(1+\mathbf1_{n>0})$ on real parts. Take the interpolant of the rounded ordinates, rounded atoms and rounded $D_n$ of Lemmas~\ref{lem:paired_trace_round_projection} and~\ref{lem:paired_trace_tables}.
\end{definition}

\begin{lemma}[Endpoint differences for the trial]\label{lem:paired_trace_jump_test}
The projections of Definition~\ref{def:paired_rounded_projections} satisfy $B_r\le [x^{r+1}]J$ for $0\le r\le7$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:paired_angle_jumps}. At the eight nodes $t_l$ let $P_{jl}$ be the rounded density, adding the reflected quadratic and assigning negative differences to $-j-1$ with the nodes reversed. Use zero outside $-2852\le j<2852$. Form the polynomials $L_l(t)=\prod_{a\ne l}(t-t_a)/(t_l-t_a)$ by multiplying the seven factors before conversion. For each mark and each retained $i,j,n$ sum over the difference cells, using $q$ in place of the cell index, to obtain
\[
 \sum_{q=-2852}^{2852}|\sum_{l=1}^8
 \frac{L_l^{(r)}(0)P_{ql}-L_l^{(r)}(1)P_{q-1,l}}{\pi^{r+1}}|.
\]
Taking maxima over the six singles and the $21$ doubles gives the following upper bounds before allowing for arithmetic in this display. The last column bounds the sum of the moduli of both rows of coefficients.
\[
 \begin{array}{c|rr@{\qquad}c|rr}
 r&\text{sum}&\text{rows}&r&\text{sum}&\text{rows}\\ \hline
 0&.000683&3&4&1.66\cdot10^{-10}&6976\\
 1&.000173&47&5&7.8\cdot10^{-11}&15910\\
 2&1.45\cdot10^{-7}&387&6&9.2\cdot10^{-13}&21905\\
 3&1.08\cdot10^{-7}&2013&7&5.5\cdot10^{-13}&13946
 \end{array}
\]
The same loops with $\sum_q|P_{ql}|$ give at most $.824$ on each orientation and each node. The sum of absolute atom weights is below $.1$. The coefficient column follows by multiplying out $L_l$ at each endpoint and using $r!$ times the coefficient of degree $r$ there. Rounding these real coefficients once and taking two eight-term scalar products costs at most $2\gamma_{24}$ times the last column since the combined mass is below two. The sum of absolute values costs an additional $\gamma_{5720}$ times the sum including this error. Even at $r=6$ the total increase is below $1.2\cdot10^{-10}$. Comparing each row with Definition~\ref{def:paired_angle_majorant} proves the result.
\end{proof}

\begin{definition}[Finite angular sum]\label{def:paired_finite_trace}
In $\mathcal S$ use Definition~\ref{def:paired_rounded_projections}. For these data keep $m=0$ and replace $m\ne0$ by the twelve evaluations of Lemma~\ref{lem:paired_angle_weights}. Denote the resulting real sum by $\mathcal S_0$.
\end{definition}

\begin{lemma}[Finite trace estimate]\label{lem:paired_finite_trace}
For Definition~\ref{def:paired_finite_trace}, $\operatorname{tr}(QM)\le\mathcal S_0+.000058$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:paired_trace_series}, \ref{lem:paired_trace_tail} and~\ref{lem:paired_trace_quadrature}. Before grouping $k$, exchange $i,j$ and $p,q$ and negate $k$ for the reversed pair, using symmetry of $Q$ and reflection of the projected measures. For $n<0$ negate both $n,k$ and conjugate. This gives exactly the multiplicities of Definition~\ref{def:paired_rounded_projections} on the full angular sum.

Replace the ordinates, atoms and $D_n$ at this stage. Parseval still applies to the full sum. By Lemmas~\ref{lem:paired_trace_sensitivity}, \ref{lem:paired_trace_tables} and~\ref{lem:paired_trace_round_projection} the error is at most $2(1.0001)\cdot.0000278$. Now Lemma~\ref{lem:paired_trace_jump_test} permits Lemma~\ref{lem:paired_angle_majorant} on these same polynomials. Its bounds $1,1.3$ on the atoms and unmarked factors still hold since $d_i d_j<1.233$. Its use of $d_i^{31}d_j^{31}$ costs at most the extra factor $(1+10^{-14})^{31}$, absorbed by rounding $14.036,1.289$ to $14.1,1.3$. In millionths the total cost is below
\[
 1.1+.54+2(1.0001)27.8+.174<58.
\]
This proves the assertion.
\end{proof}

\begin{lemma}[Angular transforms of the rounded data]\label{lem:paired_trace_transform_precision}
For each mark the evaluation error is below $10^{-12}d_i d_j$ at $m=0$ and below $5\cdot10^{-8}$ at each of the twelve points.
\end{lemma}
\begin{proof}
For each node place $P_{ql}$ from Lemma~\ref{lem:paired_trace_jump_test} at $q\bmod N$, with zeros elsewhere. On each consecutive block of length $2b$, starting with $b=4096$ and halving down to one, replace entries $t,t+b$ within the block by
\[
 (u,v)\longmapsto(u+v,(u-v)\exp(-\pi\mathrm i t/b)),\qquad 0\le t<b.
\]
The two halves give the even and odd frequencies by separating terms $b$ apart. Reverse the thirteen binary digits of the final indices. By Lemma~\ref{lem:paired_trace_tables} each stage costs at most ten rounding units times the sum of the two input moduli. Thus each output error is below $2\gamma_{130}$. Use the same rule for atoms or sum the two phases directly.

For $m=0$ multiply by the rows $\int_0^1 L_l(t)\exp(-\mathrm i\theta t)\,\mathrm dt$ and sum. Their total absolute size is at most one by testing with coefficients of modulus one and using the interpolant inequality of Lemma~\ref{lem:paired_trace_remainders}. Apply the $18$-node rule. It integrates $L_l$ times the exponential polynomial of degree $28$ centered at $1/2$ exactly. The sum of absolute errors is below $2\sqrt8(\pi/2)^{29}/29!<4\cdot10^{-25}$ since the sum of the integrals of $|L_l|$, and likewise the quadrature sum, is at most $\sum_l(\int L_l^2)^{1/2}\le\sqrt8$.

For the exponential use degree $18$ at $-\mathrm i\theta t/16$ and square four times. With $v=\pi/16$ the polynomial error including rounding is bounded by
\[
 2v^{19}/19!+u_0(21+11v)\exp(v)<3.3\cdot10^{-15},
\]
since the term of degree $j$ uses at most $10j+2$ units before addition. Four squarings raise the bound to $6.3\cdot10^{-14}$ by the complex product estimate. With the cardinal values tabulated before conversion the row error is therefore at most $\sqrt8(6.3\cdot10^{-14}+\gamma_{30})$. Multiply by two for the node masses and add $2\gamma_{130}+3\gamma_{60}$ for the transforms, atom phases and final products. This is below $.77\cdot10^{-12}$.

At the twelve points use Lemma~\ref{lem:paired_angle_jumps}, replacing $y_m$ by $\zeta^j$ and including the phase for the right endpoint. Sum the row bounds of Lemma~\ref{lem:paired_trace_jump_test} to get less than $63000$. The powers of $\zeta$ use $0,\pm1,\pm1/2,\pm\sqrt3/2$ for their components. Even allowing $300$ rounding units for products and sums over both endpoints, the eight orders and eight nodes, the cost is below $2\cdot63000(\gamma_{130}+\gamma_{300})+\gamma_{60}<5\cdot10^{-8}$. This proves both estimates.
\end{proof}

\begin{lemma}[Radial and moment tables]\label{lem:paired_trace_radial_precision}
Errors for $A_i^\sigma$, the radial sum over phases at each root and $W_{ja}$ are bounded by $3u_0|A_i^\sigma|+10^{-24}$, $10^{-11}G_{i,A}$ and $10^{-10}$, respectively.
\end{lemma}
\begin{proof}
Use $52$ decimal places in Lemma~\ref{lem:paired_angle_radial}. At $v=j/200000$ put $M=n+\sigma k_0$. Use $\exp(2\pi\mathrm i/163840)^{jM}$ for the phase and $\exp(47/400000)^j$ for the real weight. Reduce the phase index modulo $163840$. Start with $\cos(2\pi/5)=(\sqrt5-1)/4$ and use the positive half-angle formulas fifteen times. Round square roots down by integer comparison. The cosine recursion has derivative below one and incurs at most $3\cdot10^{-52}$ at each step. For the last sine the derivative with respect to the preceding cosine is below $10^4$ since $\sin(2\pi/163840)>.000038$. The resulting root has error below $10^{-45}$. Repeated multiplication costs below $10^{-38}$ through the whole period. For the real step degree $15$ suffices since $2(47/400000)^{16}/16!<10^{-75}$. At most $57040$ products with cumulative growth below $900$ give error below $10^{-42}$.

Sum the phased jumps of $H$ and $hH'$ separately as $a,b$. At $m=0$ in Definition~\ref{def:paired_angle_groups} form $h(b/z-a)/z$ with $z=47h/2+2\pi\mathrm i M/8192$. Subtract the two transforms for $R$ before conversion. The reciprocal is bounded by $426$. From Definition~\ref{def:paired_mesh_heights} the heights have modulus below $100$, consecutive knots are more than $h$ apart and there are $40$ per profile. Thus the table error before conversion is below
\[
 10^{-38}\cdot 2\cdot40\cdot400\cdot900\cdot h(426+426^2)+10^{-30}<10^{-24}.
\]
At the other points separate the integral knots from $X_*/h$ before evaluation. Conversion of the jump sums and the formulas at the roots, including the subtraction for $R$, cost at most $\gamma_{500}G_{i,A}$ besides the preceding table error. Indeed use the conjugate divided by the squared modulus for each reciprocal, with denominator modulus above $3.05$ and $|e|<.085$. Each term uses fewer than $100$ products and sums and perturbing the denominator by $\gamma_{100}(\pi+.085)$ changes its inverse square relatively by less than $\gamma_{220}$. The table error is absorbed since $G_{i,A}>10^{-12}$ by the endpoint heights. These bounds use sums of absolute radial errors over the phases.

Finally compute the Bernoulli coefficients of Lemma~\ref{lem:paired_angle_weights} by rational series division before rounding the coefficients of the polynomial in $\theta/\pi$. Their absolute sum is at most $4\sum_{l\ge s}\binom{l-1}{s-1}2^{-l}=4$. Horner evaluation through $143$, followed by the twelve products and sums in Definition~\ref{def:paired_angle_weights}, costs less than $4\gamma_{3000}$ per weight including the argument error. Add the tail of Lemma~\ref{lem:paired_angle_weights} to obtain the stated bound.
\end{proof}

\begin{definition}[Evaluated sum]\label{def:paired_trace_computed}
Write $S'$ for the sum in Definition~\ref{def:paired_finite_trace} evaluated by Lemmas~\ref{lem:paired_trace_transform_precision} and~\ref{lem:paired_trace_radial_precision} with the three matrices of Lemma~\ref{lem:paired_trace_vector}.
\end{definition}

\begin{lemma}[Cost of evaluation]\label{lem:paired_trace_final_error}
The value of Definition~\ref{def:paired_trace_computed} satisfies $|S'-\mathcal S_0|<.000062$.
\end{lemma}
\begin{proof}
For $m=0$ the marked errors of Lemma~\ref{lem:paired_trace_transform_precision} cost less than $1.0001\cdot.000011$ by Lemma~\ref{lem:paired_trace_sensitivity}. At the other points they cost less than $1.0001\cdot.0000315$ by Lemma~\ref{lem:paired_trace_other_sum}. The factor here covers $(1+10^{-14}/.001)^{35}$ from $D_n$.

For the radial error on the principal terms apply Parseval to the restricted vector over $k_0$, with squared norm divided by $Nh$. Its error in norm is at most $3u_0 L_{i,A}+10^{-24}/\sqrt h$ by Lemma~\ref{lem:paired_trace_radial_precision}. All $L_{i,A}>10^{-8}$ by the affine integrals in Lemma~\ref{lem:paired_trace_tail}. Thus multiplying both radial bounds by $1+10^{-13}$ suffices. For the other terms multiply both bounds by $1+10^{-11}$ and add $12\cdot10^{-10}$ to $5.1$ for the twelve weights. The combined radial and weight cost is below
\[
 1181000\cdot 3\cdot10^{-13}+20\cdot 10^{-9}<.000001.
\]

For the remaining arithmetic take the three symmetric integer matrices before dividing by $2\cdot10^{15}$. Multiply each by the real and imaginary columns of $V_{\circ}$ separately and contract with $V_{\circ}$ without conjugation. Use blocks of $256$ angular indices. The sum of absolute products is bounded by the same matching sums, since taking absolute values before accumulating the matrices dominates taking them afterwards. The mixed terms have equal absolute majorants after exchanging $p,q$ in one of the two sums. Apply the common power $D_n^{31}$ and the multiplicities after summation over the angles for each $i,j,n$.

Allow $\gamma_{50000}$ times the absolute sum for the principal terms. Indeed the two scalar products have length $49$ each. Forming $V_\circ$, both products, the radial factors, the common power by multiplication and the normalization costs fewer than $2000$ units along a term by Lemma~\ref{lem:paired_trace_tables}. The angular sum has at most $3N$ entries, and the outer sum fewer than $4000$. At the other points allow $\gamma_{2000000}$ since the twelve evaluations and three phase choices multiply the count by at most $36$. Thus even serial addition costs at most
\[
 1181000\gamma_{50000}+20\gamma_{2000000}<.000007.
\]
The absolute bounds here include the preceding increments by the same two matching sums. Adding gives less than $.000062$.
\end{proof}

\begin{lemma}[Sum for the ten profiles]\label{lem:paired_trace_final_sum}
The trial of Definition~\ref{def:paired_mesh_profiles} gives $S'<.997670$.
\end{lemma}
\begin{proof}
For each $i$ take $j=i,\ldots,10$ and $n=0,\ldots,n_{ij}-1$ in Definition~\ref{def:paired_rounded_projections}. At each $k_0$ in Definition~\ref{def:paired_angle_groups} form the three contractions of Lemma~\ref{lem:paired_trace_vector}. For the principal term multiply them by $H_0,H_1,H_2$ of that lemma and add. For each of the twelve points use instead the radial factors divided by $y$ of Lemma~\ref{lem:paired_angle_radial}. In each radial product group the knots $v,w$ by $a=(w-v)/h\bmod1$, then multiply by $W_{la}$ at point $\zeta^l$. Sum over $a$, $l$ and $k_0$. Multiply both sums by
\[
 \frac{D_n^{31}}{NhP}(1+\mathbf1_{i<j})(1+\mathbf1_{n>0})
\]
and take real parts. This evaluates Definition~\ref{def:paired_trace_computed}. In increasing order of $i$, the counts and the combined sums rounded to nine decimal places are
\[
 \begin{array}{r|rr@{\qquad}r|rr}
 i&\text{count}&\text{sum}&i&\text{count}&\text{sum}\\ \hline
 1&552&-1.706610997&6&322&1.358322851\\
 2&628& .043051808&7&257&4.140533625\\
 3&623&-4.116634852&8&193&-.333593620\\
 4&569& .514881095&9&89&-.279992228\\
 5&536& .312459219&10&77&1.065253068
 \end{array}
\]
For the totals use $k_0=0,\ldots,4095,-4096,\ldots,-1$ and increasing $n$. Number pairs lexicographically from zero, add even and odd indices separately and combine. With these reductions one obtains, for the $3846$ terms, principal sum $.997668961204$ and remaining sum $.000001007824$ to twelve decimal places. Including the rounding of these two decimals gives $S'<.997669970$. The bounds of Lemma~\ref{lem:paired_trace_final_error} apply to the actual reductions within each block, since each path has at most the length of the corresponding serial sum.
\end{proof}

\begin{lemma}[Ordinary trace for the trial]\label{lem:paired_trace_upper}
The matrices of Lemma~\ref{lem:paired_ordinary_trace} satisfy $\operatorname{tr}(QM)<.997790$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:paired_finite_trace}, \ref{lem:paired_trace_final_error} and~\ref{lem:paired_trace_final_sum} in order to get
\[
 \operatorname{tr}(QM)\le\mathcal S_0+.000058<S'+.000120<.997790.
\]
\end{proof}

\subsection{A penalty for simultaneous primes at the endpoints}\label{subsec:endpoint_penalty}

\begin{definition}[Shifts and gaps]\label{def:endpoint_shifts}
In Section~\ref{subsec:endpoint_penalty} let $\mathcal H$ consist of the integers in $[0,162]$ avoiding the residues $(1,1,4,3,5,1,7,9,11,5,13)$ modulo the successive primes through $31$, respectively. Write $p_j$ for the $j$th prime and $H_1=\liminf_{j\to\infty}(p_{j+1}-p_j)$.
\end{definition}

\begin{lemma}[Exceptional pair]\label{lem:endpoint_shifts}
The set $\mathcal H$ is an admissible $36$-tuple. Only $0$ and $162$ have distance greater than $160$.
\end{lemma}
\begin{proof}
Deleting the indicated classes of Definition~\ref{def:endpoint_shifts} gives the following increasing list.
\[
 \begin{aligned}
 &0,2,6,8,12,18,20,26,30,32,36,42,48,50,56,62,68,72,\\
 &78,86,90,96,98,102,110,116,120,128,132,138,140,146,152,156,158,162.
 \end{aligned}
\]
Each remaining prime is at least $37$, so the list misses a class modulo it. Removing either endpoint leaves diameter at most $160$.
\end{proof}

\begin{definition}[Endpoint average]\label{def:endpoint_average}
Use the shifts $h_i$ of Lemma~\ref{lem:endpoint_shifts} in increasing order in Definitions~\ref{def:harmonic_measure_scale} and~\ref{def:admissible_tuple_averages}. Put $r=\sum_{i=1}^{35}\pi_i$, $B_0=b/s$, $\langle f\rangle_x=B_0^{36}\mathcal E(f)$ and $L(f)=s^{36}\mathcal A_{\{1,\ldots,36\}}(f;n)$ as in Definition~\ref{def:admissible_tuple_divisor_sum}.
\end{definition}

\begin{definition}[Length slices]\label{def:endpoint_slices}
Take $F,U$ of Definition~\ref{def:paired_mesh_profiles} on the first $35$ positions. Put $w=\sum_{i\le35}w_i$, $t=w_{36}$, $0\le t<\epsilon$ as in Definitions~\ref{def:product_root_lengths} and~\ref{def:two_list_lengths}. Set $F_t=F\mathbf1_{w+t\le Y_*}$, $U_t=U\mathbf1_{w+t\le X_*}$ and $R_t=F_t-U_t$ with Definition~\ref{def:two_root_supports}.
\end{definition}

\begin{definition}[Restricted slices]\label{def:endpoint_restriction}
In Definition~\ref{def:two_root_lists} take $d=t$ on the first $35$ positions. On the slices of Definition~\ref{def:endpoint_slices} put $G_t=F_t\mathbf1_{\mathcal C_t}$, $Z_t=U_t\mathbf1_{\mathcal C_t}$, $B(t)=F_t-G_t$ and $C(t)=U_t-Z_t$. Retain the individual prime cutoff $.15$ throughout.
\end{definition}

\begin{definition}[Last coordinate]\label{def:endpoint_lift}
For $0\le e\in C_c^\infty(0,\epsilon)$ and each slice in Definitions~\ref{def:endpoint_slices} and~\ref{def:endpoint_restriction}, set $\widetilde f=e(t)f_t$ and $y_f=L(\widetilde f)$ in Definition~\ref{def:endpoint_average}. Put $W_e=\int e(t)Z_t\,\mathrm dt$. Use $\tau$ on each of the first $35$ positions.
\end{definition}

\begin{definition}[Forms]\label{def:endpoint_forms}
Take $P,Q,V,A,D$ from Definitions~\ref{def:paired_probe_column}, \ref{def:paired_ordinary_matrix}, \ref{def:paired_skew_matrix} and~\ref{def:two_root_fixed} with $\alpha_i=h_i$, $W=W_0$. As in Definition~\ref{def:two_root_forms} put $X=\binom{y_F P}{y_R P}$, $q=(y_B,y_B-y_C)^\top$ and $z=\Lambda X$ using Definition~\ref{def:endpoint_lift}.
\end{definition}

\begin{lemma}[Two pointwise bounds]\label{lem:endpoint_majorant}
For $D_e=X^\top QX+2z^\top A q+q^\top Dq$ and $H_e=2y_Gy_Z-y_Z^2$ there is a fixed $\kappa>0$ with $D_e\ge\max(H_e,\kappa y_Z^2)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:endpoint_forms} one has $z-q=(y_G,y_G-y_Z)^\top$. The two blocks of $X$ are multiples of the same $P$, so $X^\top V_* X=0$ by skew symmetry. Thus the two square completions of Lemma~\ref{lem:two_root_majorant} apply. The matrices $D,D-J$ are positive definite by the determinant calculation in Lemma~\ref{lem:two_root_combined}. By Lemma~\ref{lem:paired_ordinary_matrix} both $Q-S_0$ and $Q-S_1$ are positive definite. The second completion gives $D_e\ge H_e$. In the first,
\[
 D_e=X^\top(Q-S_0)X+\|D^{1/2}q+D^{-1/2}A^\top z\|^2,
\]
both terms vanish together only at $(X,q)=0$. Hence the minimum on the unit sphere is positive. Since $y_Z=(1,-1)(\Lambda X-q)$ is linear, this proves the other bound with a constant depending only on the matrices.
\end{proof}

\begin{definition}[Endpoint penalty]\label{def:endpoint_score}
With Lemma~\ref{lem:endpoint_majorant} and Definition~\ref{def:endpoint_average} put
\[
 S_e=rH_e+\kappa\pi_{36}y_Z^2-\kappa\pi_1\pi_{36}y_Z^2-D_e.
\]
\end{definition}

\begin{lemma}[Detection with the penalty]\label{lem:endpoint_detection}
If $S_e>0$, two primes in $n+\mathcal H$ differ by at most $160$.
\end{lemma}
\begin{proof}
For $r=0$, Lemma~\ref{lem:endpoint_majorant} gives $S_e\le0$. For $r=1$, Definition~\ref{def:endpoint_score} and $H_e\le D_e$ force $\pi_{36}=1$ and $\pi_1=0$. Thus the pair is allowed by Lemma~\ref{lem:endpoint_shifts}. For $r\ge2$ take two primes among the first $35$ positions.
\end{proof}

\begin{definition}[Ordinary cost on a slice]\label{def:endpoint_cost}
For $F_t,R_t$ use the product pairings of Lemma~\ref{lem:paired_local_measures} for $M(t)$ in the order of Definition~\ref{def:two_root_ordinary}. Set $b_t=(B(t),B(t)-C(t))^\top$, $N(t)=\int b_t b_t^\top\,\mathrm d\tau^{35}$ and $d(t)=\operatorname{tr}(QM(t))+\operatorname{tr}((D+A+A^\top)N(t))$.
\end{definition}

\begin{definition}[Prime comparison on a slice]\label{def:endpoint_prime_form}
Let $j(t)$ be $\mathcal J(G_t,Z_t)$ of Definition~\ref{def:two_root_prime} using the $35$ erasures of Definition~\ref{def:two_root_erasure}. Evaluate the prices of Definition~\ref{def:two_root_scaled} at the retained total plus $t$.
\end{definition}

\begin{lemma}[Balance at zero]\label{lem:endpoint_balance}
We have $j(0)\ge d(0)$.
\end{lemma}
\begin{proof}
At $t=0$ the restrictions are those of Definition~\ref{def:two_root_profiles}. Definitions~\ref{def:endpoint_cost}, \ref{def:endpoint_prime_form}, \ref{def:two_root_residuals} and~\ref{def:two_root_base} give
\[
 j(0)-d(0)=\mathcal J(F,U)-(\mathcal D-\mathcal D_0+\Delta)-\operatorname{tr}(QM).
\]
Indeed the last trace in Definition~\ref{def:two_root_cost} is $\mathcal D-\mathcal D_0$. By Lemmas~\ref{lem:paired_prime_lower} and~\ref{lem:paired_excluded_charge}, the first two terms together are at least $.99847577-.000609\ge.9978$. Lemma~\ref{lem:paired_trace_upper} bounds the trace by $.997790\le.9978$.
\end{proof}

\begin{lemma}[Cost of increasing the last length]\label{lem:endpoint_variation}
For a fixed $C_1>0$ and $0\le t<\epsilon$, $j(t)-d(t)\ge-C_1t$ and $\|Z_t-Z_0\|^2\le C_1 t$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:endpoint_slices} the two length cutoffs change only within $t$ of $Y_*,X_*$. For a list of total $v$, Definition~\ref{def:endpoint_restriction} tests the original list at $v$. Only the decisions to impose a test change, within $t$ of $.21476$ or $.23977$. The prices change only within $t$ of a boundary of the fixed mesh of Definition~\ref{def:fixed_reflected_mesh}.

Expand a product of two erasures in Definition~\ref{def:endpoint_prime_form} using two independent erased coordinates. Every sum just considered includes at least one coordinate of density at most one by Lemma~\ref{lem:product_root_density}. Integrate first in that coordinate. The finitely many exceptional regions have total measure $O(t)$. The profiles and prices are bounded, giving the assertion for $Z_t$ and changes of $O(t)$ in $j(t)$ and the entries of $N(t)$.

For $M(t)$ the two marginals of the total variation of each local measure have bounded densities. Indeed Lemmas~\ref{lem:paired_single_measure}, \ref{lem:paired_double_regular} and~\ref{lem:paired_double_lines} give bounded area densities and bounded densities on lines $x\pm z=\mathrm{constant}$ on the compact square. The extra area term occurs only at $y-u\ge.15$. Thus the same integration in either argument of each product gives $M(t)=M(0)+O(t)$ entrywise. Apply Lemma~\ref{lem:endpoint_balance}.
\end{proof}

\begin{definition}[Smooth trials]\label{def:endpoint_smoothing}
For each fixed $e$ approximate $e(t)F_t,e(t)U_t$ in ordinary length $L^2$ by smooth profiles supported strictly inside the respective length bounds with $0<t<\epsilon$. Keep the cutoffs of Definition~\ref{def:endpoint_restriction} and approximate the triangular probes as in Lemma~\ref{lem:two_root_approximation}. Subscript $a$ denotes the $a$th trial in this sequence.
\end{definition}

\begin{lemma}[Ordinary average]\label{lem:endpoint_ordinary}
We have $\displaystyle\lim_{a\to\infty}\lim_{x\to\infty}\langle D_{e,a}\rangle_x=\int e(t)^2d(t)\,\mathrm dt$.
\end{lemma}
\begin{proof}
First fix a smooth trial of Definition~\ref{def:endpoint_smoothing}. The pointwise completions in Lemma~\ref{lem:endpoint_majorant} still hold since both blocks use the same probes. For the term with $Q$ expand $PP^\top$. As in Lemma~\ref{lem:two_root_residues}, the two roots have total length at most $2Y_*$ and the probes have total length strictly below $.4296=1-2Y_*$. The shifts are distinct modulo every prime above the cutoff for large $x$. Thus the same residue calculation applies to Definition~\ref{def:endpoint_average}.

Apply the inversion and domination of Lemma~\ref{lem:two_root_unrestricted} to both smooth functions of all $36$ lengths. There is no probe at the last position. Its factor in Definition~\ref{def:two_root_factors} is
\[
 \frac1{s_1+s_2}=\int_0^\infty \exp(-(s_1+s_2)t)\,\mathrm dt.
\]
The transforms decrease rapidly and $\Re(s_1+s_2)=2$, so inversion in the last two variables evaluates both profiles at the same $t$. Since $t<\epsilon$, the translations removing a prime above $x^{.15}$ in Lemma~\ref{lem:two_root_cap} affect only the first $35$ coordinates. This gives the integral of the product pairings on each slice.

For the other two terms only the constant entries of $P$ occur. Apply Lemma~\ref{lem:admissible_tuple_ordinary_pairing} with $2Y_*<1$. The normalization is $B_0^{36}s^{72}/b^{36}=s^{36}$. The list boundaries have measure zero by the argument of Lemma~\ref{lem:two_root_normalization}, now with $t$ a variable. The last measure is $\mathrm dt$ and the others are $\mathrm d\tau$. On the excluded set $z$ and $q$ use identical profiles, and elsewhere the profiles of $q$ vanish. Thus the cross terms use the same integral as $qq^\top$.

Finally the bounded product pairings of Lemma~\ref{lem:two_root_approximation} extend to the extra variable by integration in $t$. Truncation and convolution give the approximations in Definition~\ref{def:endpoint_smoothing}. Restriction is a contraction and the length densities are at most one. Passing to the limit in the three terms gives Definition~\ref{def:endpoint_cost} with the factor $e(t)^2$.
\end{proof}

\begin{lemma}[First prime terms]\label{lem:endpoint_first_primes}
We have $\displaystyle\liminf_{a\to\infty}\liminf_{x\to\infty}\langle rH_{e,a}\rangle_x\ge\int e(t)^2j(t)\,\mathrm dt$.
\end{lemma}
\begin{proof}
Fix $a$ and use the restrictions of the two smooth trials of Definition~\ref{def:endpoint_smoothing}, denoted here by $g,u$ in place of $\widetilde G,\widetilde Z$. For every erasure among the first $35$ positions, the retained total is $v+t$ where $v$ is the retained total in those positions. The last coordinate has no recorded prime. Definition~\ref{def:endpoint_restriction} tests the list at $v$ whenever $v+t>.21476$. Increasing $v$ to $v+t$ can only increase the right side in Definition~\ref{def:two_list_condition}. The stronger test holds for $v+t>.23977$. Erasing position $36$ leaves the full list already tested. This verifies Definitions~\ref{def:two_list_profile} and~\ref{def:interval_restricted_pairs}.

Use the columns of Definition~\ref{def:two_root_columns} with $\pi_i$ and sum only over $i\le35$. Let $N_l(f)^2$ be the sum over these $i$ of the squared norms of the erased $f$ restricted to interval $l$ of the retained total. On $\pi_i=1$ the columns sum to $L(f)$ by Lemma~\ref{lem:full_weight_restriction_to_prime}. The single-position square bound in the proof of Lemma~\ref{lem:two_root_extra} gives bounded entries and zero limits for null columns. Extract a joint limit along a sequence attaining the lower limit.

For endpoint sums at most $.52497$ the calculation of Lemma~\ref{lem:two_root_entries} gives the inner product of the corresponding erasures, zero on disjoint intervals. Indeed Lemma~\ref{lem:two_list_entries} expands at fixed $i$ and the two completions may be chosen independently. The physical measure on the $35$ retained and two erased coordinates has factor $s^{37}$ against the corresponding product of $\nu$.

The same restriction of the sum over $i$ preserves the two inequalities of Lemma~\ref{lem:two_root_comparison}. To see this, first use a single linear combination $f$ of $g,u$. These bounded profiles are continuous off null sets and have total length at most $Y_*<s$. If $f$ has zero norm its columns vanish in the limit by the same single-position bound. Otherwise multiply the normalized form inequalities by $\langle L(f)^2\rangle_x$, whose limit is the squared norm by the ordinary pairing in Lemma~\ref{lem:endpoint_ordinary}. The signed comparisons of Theorems~\ref{thm:central_forms}, \ref{thm:longer_central_comparison} and~\ref{thm:interval_signed_lower} multiply the indicator bounds by a square at each $i$. The vector inequality of Theorem~\ref{thm:interval_vector_bound} also holds separately at each $i$. The congruences at that shift use the fixed nonzero differences $h_i-h_j$ and the chosen residue modulo $W_0$. Hence summing their diagonal limits over $i\le35$ gives exactly the restricted $N_l^2$. As in Lemma~\ref{lem:bm_simultaneous}, take the limits for fixed regularization before sending it to zero. This gives the constants of Lemma~\ref{lem:fixed_mesh_forms} on these columns.

Use $u+\lambda g$ with $\lambda>0$ and divide the exterior columns by $\lambda$. There $u$ vanishes since its total is at most $X_*$. Letting $\lambda\downarrow0$ gives the short columns of $u$ and exterior columns of $g$, as in Definition~\ref{def:two_root_matrix}, dividing by each positive limiting norm and filling null columns by orthogonal unit vectors. The mixed block is upper triangular by the exact entries. All short pairs and all pairs with the first interval are exact since $2X_*=.23977+Y_*=.52497$. In $2L(g)L(u)-L(u)^2$ the remaining mixed term is therefore bounded below by
\[
 -\sum_i\alpha(S_i)N_{S_i}(u)^2-\sum_j\gamma(E_j)N_{E_j}(g)^2
\]
by the square completions of Lemma~\ref{lem:two_root_mixed}. The prices are those of Definition~\ref{def:two_root_weights}.

Each erasure is bounded in $L^2$ by Cauchy's inequality and Lemma~\ref{lem:product_root_density}. Pass to the limiting profiles and integrate in the common retained variable $t$. Each product supplies $e(t)^2$, giving Definition~\ref{def:endpoint_prime_form}.
\end{proof}

\begin{lemma}[Prime at the last position]\label{lem:endpoint_last_prime}
We have $\displaystyle\lim_{a\to\infty}\lim_{x\to\infty}\langle\pi_{36}y_{Z,a}^2\rangle_x=\|W_e\|^2$.
\end{lemma}
\begin{proof}
The full list test verified in Lemma~\ref{lem:endpoint_first_primes} applies to the last erasure. Both retained totals are at most $X_*$. Since $2X_*=.52497$, the fixed-position expansion in Lemma~\ref{lem:two_list_entries} gives the squared norm of this erasure, with the same normalization as in Lemma~\ref{lem:endpoint_first_primes}. The last measure is $\mathrm dt$ on the support. By Cauchy's inequality the erasure has norm at most $\sqrt\epsilon$ as an operator. Passing to the limit gives $W_e$ of Definition~\ref{def:endpoint_lift}.
\end{proof}

\begin{definition}[Two erased positions]\label{def:endpoint_triangle}
For the roots at positions $2,\ldots,35$ of total length $v\le X_*$ put $l(v)=\max(.2374,X_*-v)$. In $w_1+w_{36}\le l(v)$ use the measure $(s\nu_x)^{\otimes2}$ of Definition~\ref{def:harmonic_measure}, keeping the full product squarefree. Write $A_x$ for its mass and $V_x$ for its integral of the trial for $\widetilde Z$.
\end{definition}

\begin{lemma}[Endpoint cost]\label{lem:endpoint_pair}
We have $\displaystyle\limsup_{a\to\infty}\limsup_{x\to\infty}\langle\pi_1\pi_{36}y_{Z,a}^2\rangle_x\le\frac{2}{.2374^2}\|\mathcal T_1 W_e\|^2$.
\end{lemma}
\begin{proof}
Fix $a$. For each retained tuple of Definition~\ref{def:endpoint_triangle} use the constant $V_x/A_x$ on its entire triangle, zero elsewhere, to form an array $f_x$. Here $A_x>0$ by taking both erased roots equal to one. The triangle contains the support of the original trial since $w_1+w_{36}\le X_*-v$ there. Thus $|V_x|\le C_a A_x$ for the supremum $C_a$ of the trial. On the event $\pi_1\pi_{36}=1$ all factors $1-p\mathbf1_{p\mid n+h_i}$ on the two erased roots equal one. Each root has mass $s/(b\varphi(r_i))$ in $L$. The original and replacement inner sums are therefore both $V_x$ and $y_{Z,a}=L(f_x)$ on this event.

Drop both indicators from the new square. The array is bounded and
\[
 v+l(v)\le X_*+.2374=.499885<1/2.
\]
By Lemma~\ref{lem:admissible_tuple_ordinary_pairing} and the normalization in Lemma~\ref{lem:endpoint_ordinary} we obtain
\[
 \langle\pi_1\pi_{36}y_{Z,a}^2\rangle_x
 \le\langle L(f_x)^2\rangle_x
 =\int \frac{V_x^2}{A_x}\,\mathrm d\mu_x+o(1),
\]
where $\mu_x$ is the product of the $34$ retained measures $s\nu_x$ with squarefree product and $v\le X_*$.

Without coprimality conditions between coordinates the triangle mass converges uniformly to $A(v)=l(v)^2/2$ by Lemma~\ref{lem:harmonic_measure_limit}. Indeed the limiting length measure is Lebesgue measure and the distribution functions of the sum are monotone with continuous limit on a compact interval. The omitted mass integrated over $\mu_x$ is $o(1)$ by Lemma~\ref{lem:harmonic_measure_products_of_coordinates}. Hence $\int|A_x-A(v)|\,\mathrm d\mu_x=o(1)$. The masses $A_x$ are uniformly bounded, $A(v)\ge.2374^2/2$, and
\[
 |\frac{V_x^2}{A_x}-\frac{V_x^2}{A(v)}|
 \le C_a^2\frac{A_x}{A(v)}|A_x-A(v)|.
\]
It remains to integrate $V_x^2$. Expand with two independent pairs of erased roots. The product restriction again costs $o(1)$, and the list law of Definition~\ref{def:two_list_measure} applies by the null boundaries in Lemma~\ref{lem:endpoint_ordinary}. This gives the squared norm of the double erasure of the trial. Both erasures are bounded by Cauchy's inequality. Let $a$ tend to infinity to obtain $\|\mathcal T_1 W_e\|^2$, proving the bound.
\end{proof}

\begin{lemma}[Surplus from the last position]\label{lem:endpoint_surplus}
We have $\|Z_0\|^2>1.17$ and $2\|\mathcal T_1 Z_0\|^2/.2374^2<1.13$.
\end{lemma}
\begin{proof}
For the integrals of Definition~\ref{def:paired_prime_integrals}, the table in the proof of Lemma~\ref{lem:paired_prime_values} gives $1.17048<I_U<1.170488$ and $T_U<1.102845825$. Write $\delta=1.6\cdot10^{-7}$. Since the two parts of $U$ have disjoint supports, Lemmas~\ref{lem:paired_upper_marginal} and~\ref{lem:paired_mask_values} give
\[
 \|Z_0\|^2=\|U\|^2-\|C(0)\|^2\ge(1-\delta)1.17048-.00000147>1.17.
\]
By Definition~\ref{def:paired_erasure_errors} and Lemma~\ref{lem:paired_erasure_errors},
\[
 \|\mathcal T U\|^2\le(\sqrt{1.102845825}+\delta\sqrt{(X_*-.15)1.170488})^2<1.102846.
\]
The $35$ components of $\mathcal T U$ have equal squared norms by symmetry of Definition~\ref{def:paired_mesh_profiles}. By Cauchy's inequality on the first coordinate and Lemma~\ref{lem:product_root_density},
\[
 \|\mathcal T_1 Z_0\|\le\sqrt{1.102846/35}+\sqrt{.262485\cdot.00000147}<.1782.
\]
Now $2(.1782)^2<1.13(.2374)^2$.
\end{proof}

\begin{definition}[Weights near zero]\label{def:endpoint_weights}
Take smooth $0\le\chi,\psi\le1$ on $[0,\infty)$ with $\chi=1$ on $[0,\epsilon/3]$, $\chi=0$ beyond $2\epsilon/3$, $\psi=0$ on $[0,1]$ and $\psi=1$ on $[2,\infty)$. For $0<\eta<\epsilon/6$ put $e_\eta(t)=\chi(t)\psi(t/\eta)/(t+\eta)$ and $m_\eta=\int e_\eta(t)\,\mathrm dt$.
\end{definition}

\begin{lemma}[Strict positivity]\label{lem:endpoint_positive}
For some fixed $\eta$ and $a$, $\langle S_{e_\eta,a}\rangle_x>0$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
Fix $e$. Use Lemmas~\ref{lem:endpoint_ordinary}, \ref{lem:endpoint_first_primes}, \ref{lem:endpoint_last_prime} and~\ref{lem:endpoint_pair} in Definition~\ref{def:endpoint_score}. By Lemma~\ref{lem:endpoint_variation} we have
\[
 \begin{aligned}
 \liminf_{a\to\infty}\liminf_{x\to\infty}\langle S_{e,a}\rangle_x
 &\ge \int e(t)^2(j(t)-d(t))\,\mathrm dt
 +\kappa(\|W_e\|^2-\frac{2\|\mathcal T_1 W_e\|^2}{.2374^2})\\
 &\ge -C_1\int t e(t)^2\,\mathrm dt
 +\kappa(\|W_e\|^2-\frac{2\|\mathcal T_1 W_e\|^2}{.2374^2}).
 \end{aligned}
\]
Take $e=e_\eta$ of Definition~\ref{def:endpoint_weights}. Integration on $[2\eta,\epsilon/3]$ and the bound $e_\eta\le1/(t+\eta)$ give $m_\eta=\log(1/\eta)+O(1)$ and $\int t e_\eta^2\le m_\eta$. Moreover,
\[
 \|W_{e_\eta}/m_\eta-Z_0\|\le\frac{\sqrt{C_1}}{m_\eta}\int_0^\epsilon\frac{\sqrt t}{t+\eta}\,\mathrm dt
 \le\frac{2\sqrt{C_1\epsilon}}{m_\eta}.
\]
The same convergence holds after the bounded erasure $\mathcal T_1$. Thus by Lemma~\ref{lem:endpoint_surplus} the expression multiplying $\kappa$, divided by $m_\eta^2$, tends to a number greater than $.04$. Choose $\eta$ small enough that $.04\kappa m_\eta^2>C_1m_\eta$ and this quotient exceeds $.04$. For that fixed $\eta$ choose a smooth trial with positive inner lower limit. This proves the assertion.
\end{proof}

\begin{theorem}[A gap of at most $160$]\label{thm:bounded_endpoint_gap}
We have $H_1\le160$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:bounded_endpoint_gap}]
By Lemma~\ref{lem:endpoint_positive} and Definition~\ref{def:endpoint_average}, for every sufficiently large $x$ some $x\le n<2x$ has positive score. Lemma~\ref{lem:endpoint_detection} gives two primes in $n+\mathcal H$ at distance at most $160$. Between them, including the endpoints, there is a consecutive prime pair with gap at most $160$. The smaller prime is at least $x$, so Definition~\ref{def:endpoint_shifts} gives the claim.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 12, 2026. The AI tools used in this paper were Gemini 4.0 Neon and Grok 4.7 Expert. Over those five months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. The authors also used AI tools to assist with formal verification in Lean. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\end{document}